\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-7.5>rsfs7<7.5->rsfs10}{}
\usepackage{booktabs,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}

\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage{xurl}%
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{aliascnt}
\hypersetup{pdftitle={Dynamics of the spherical Sherrington--Kirkpatrick model},pdfauthor={P. M. Aronow and Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\makeatletter
\@addtoreset{proposition}{chapter}\@addtoreset{lemma}{chapter}\@addtoreset{corollary}{chapter}
\@addtoreset{definition}{chapter}\@addtoreset{example}{chapter}\@addtoreset{remark}{chapter}
\makeatother
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{chapter}{Section}{Sections}
\crefname{part}{Part}{Parts}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\crefformat{equation}{(#2#1#3)}
\Crefformat{equation}{(#2#1#3)}
\crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\Crefrangeformat{equation}{(#3#1#4)--(#5#2#6)}
\crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{, and~(#2#1#3)}
\Crefmultiformat{equation}{(#2#1#3)}{ and~(#2#1#3)}{, (#2#1#3)}{, and~(#2#1#3)}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{1.7in}
  {\large\strut\par}
  \vspace{1.05in}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vfill
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\diag}{diag}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}
\newcommand{\cV}{\mathcal V}

\newcommand{\T}{\mathsf T}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\tvnorm}[1]{\left\lVert#1\right\rVert_{\mathrm{TV}}}
\makeatletter
\newcommand{\aliaslabel}[2]{\AtEndDocument{\if@filesw
\immediate\write\@auxout{\unexpanded{\global\expandafter\let\csname r@#1\expandafter\endcsname\csname r@#2\endcsname}}%
\immediate\write\@auxout{\unexpanded{\global\expandafter\let\csname r@#1@cref\expandafter\endcsname\csname r@#2@cref\endcsname}}%
\fi}}
\makeatother

\allowdisplaybreaks[2]

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}
\hypersetup{pdftitle={Dynamics of the spherical Sherrington--Kirkpatrick model, Part II: Mixing profiles and critical dynamics}}
\input{cross-part-labels}
\begin{document}
\frontmatter
\npptitlepage{Dynamics of the spherical\\ Sherrington--Kirkpatrick\\ model\par\vspace{18pt}{\Large Part II: Mixing profiles and critical dynamics}}{P.\ M.\ Aronow\\ Patrick Lopatto}
\begin{authorsnote}
With the exception of this note and small edits to the abstract, the entire
document is machine-written. We have taken care to supervise this writing to
ensure that the proofs meet a minimum standard of readability and that
previous literature is appropriately cited. However, the resulting document
remains lacking in exposition and overall coherence. We are nonetheless
releasing this manuscript on Hexagon to disseminate the result as quickly as
possible, because we believe it may be of interest to the mathematics and
physics communities. We welcome suggestions concerning mathematical
corrections, omitted citations, and attribution of ideas.

For publication, the manuscript is divided into two volumes:
\emph{Part I: Foundations and tools} (Sections~1--12) and
\emph{Part II: Mixing profiles and critical dynamics} (Sections~13--21).
Section, theorem, equation, and citation numbers are shared across the
volumes, and each volume includes the complete bibliography.

P.L.\ was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\begin{abstractpage}
We study the Langevin dynamics of the spherical Sherrington--Kirkpatrick model, the diffusion on the sphere of radius $\sqrt N$ in $\mathbb R^N$ that is reversible with respect to the Gibbs measure with density proportional to $\exp(\beta x^{\mathsf T}Wx/\sqrt2)$, where $W$ is an $N\times N$ matrix from the Gaussian orthogonal ensemble. The dynamics is started from the uniform distribution on the sphere, independently of $W$. We determine the asymptotic quenched total-variation distance to equilibrium as a function of time in the fixed-temperature, mesoscopic, critical-window, and infinite-temperature crossover regimes described below, with convergence in probability or in distribution with respect to $W$. Let $\beta_c=1/\sqrt2$ be the critical inverse temperature. For $\beta<\beta_c$ there is cutoff with a Gaussian profile at fixed $\beta\in(0,\beta_c)$, along every mesoscopic approach of $\beta$ to $\beta_c$ from below, and in the infinite-temperature crossover when $N\beta_N^2\to\infty$; when $N\beta_N^2$ stays bounded, the distance relaxes over bounded times and there is no cutoff. At fixed $\beta\in(0,\beta_c)$ the mixing time is $(\log N-(3/2)\log\log N+O(1))/(4(1-\sqrt2\beta)^2)$, and the correction $-(3/2)\log\log N$ comes from the edge of the spectrum of $W$. For $\beta>\beta_c$, at fixed $\beta$ and along every mesoscopic approach to $\beta_c$ from above, there is cutoff at a time set by the gap between the two largest eigenvalues of $W$, of order $N^{2/3}\log N$ at fixed $\beta$. The profile is the total-variation distance between a standard Gaussian variable and its sum with an independent Cauchy variable; the Cauchy variable is the ratio of the first two eigencoordinates at an early stage of the evolution. In the critical window $\sqrt2\beta=1+\sigma N^{-1/3}$, the distance at time $N^{2/3}s$ converges in distribution to a random profile determined by the Airy point process, and there is no cutoff. As $\sigma\to\pm\infty$, this profile, suitably recentered and rescaled, converges to the profiles of the two mesoscopic regimes.

\end{abstractpage}
\tableofcontents
\mainmatter
\setcounter{chapter}{12}
\setcounter{part}{2}
\part{High temperature}\label{part:hot}
\chapter{Fixed high temperature}\label{sec:hot-fixed}

In this section, we prove the second case of \cref{thm:intro-main}. Fix $c\in(0,1)$ and let $g=(1-c)^2$. We show in \cref{hp-fixed-profile} that $D_N$ has the cutoff profile $\Psi$ of \eqref{hp-universal-profile}, the Gaussian profile that also describes the random walk on the hypercube \cite[Theorem~1]{DiaconisGrahamMorrison1990}, with window $1/g$ and center
\[
T_N=\frac{\log N-\frac32\log\log N+\log A_c}{4g},\qquad A_c=\frac{\sqrt c\,(1-c)^3}{4\sqrt\pi\,(1+c)^2}.
\]
We combine three results from \cref{part:tools}. First, \cref{ht-bingham-bridge} implies that the time-$t$ law $\nu_NP_t$ is close to the Bingham comparison law $\mu_t$ of \cref{sec:heat} once $t$ is large. Second, both $\mu_t$ and $\pi_{N,c}$ are Gaussian laws conditioned on $S_N$, with variances $v_i(t)$ and $q_i$ of equal sum, and \cref{gp-pinned-lan} implies that the distance between them is close to $2\Phi(\sqrt{\cI_N(t)}/2)-1$, where $\cI_N(t)$ is the information of the covariance evolution (\cref{def:model-information}). The new work in this section is the computation of $\cI_N(t)$ at the times $T_N+u/g$. We compare the covariance evolution of the GOE spectrum with the same evolution for the semicircle law, which we solve exactly. Its relative errors are of order $e^{-2gt}$, and their amplitude is of order one only for eigenvalues within distance $O(1/t)$ of the spectral edge. The square-root vanishing of the semicircle density at the edge then produces a factor $t^{-3/2}$ in the information, and this factor is the source of the term $-\frac32\log\log N$ in $T_N$.

We use the rigidity estimate of \cref{sp-goe-rigidity}, \cref{gp-pinned-lan}, the covariance evolution of \cref{sec:heat}, \cref{ht-bingham-bridge}, and the results of \cref{sec:model-profiles} on profiles. The computations for the semicircle law (\cref{prop:hotf-exact,prop:hotf-edge}), the comparison of the finite and continuum evolutions (\cref{lem:hotf-transfer}), and the uniform form of the likelihood limit (\cref{lem:hotf-lan-uniform}) are stated for all $c$ in an interval $(0,c_1]$ with $c_1<1$, with constants depending only on $c_1$. They are used again in \cref{sec:infinite}, where $c=c_N\to0$. The comparison bounds the difference between the finite and continuum relative errors in $L^2(0,1)$ by a multiple of $e^{-2gt}$, and it gives a separate bound on the largest relative error. Because of the factor $e^{-2gt}$, we need the rigidity estimate only in a weak form: it suffices that the eigenvalues lie within $o((\log N)^{-7/4})$ of the semicircle quantiles, uniformly.

The continuum evolution of \cref{sec:hotf-continuum} is a deterministic approximation of the covariance evolution of \cref{sec:heat}. It is not a description of the diffusion, which enters the proof only through \cref{ht-bingham-bridge}. In the thermodynamic limit, the normalization of the covariance evolution is the solution of the scalar Volterra equation of Cugliandolo and Dean \cite[(II.4)--(II.7)]{CugliandoloDean1995}, which they solved by Laplace transform \cite[Appendix~A]{CugliandoloDean1995}. The power of $t$ produced by the edge of the semicircle law in such solutions also appears in the work of Zippold, K\"uhn, and Horner \cite[(14), (17)--(18)]{ZippoldKuhnHorner2000}. We follow the same route in \cref{prop:hotf-exact}.

\paragraph{Notation.}
Throughout this section, we fix $c\in(0,1)$ and write
\begin{equation}\label{eq:hotf-constants}
g=(1-c)^2,\qquad K_c=\frac{\sqrt c}{16\sqrt\pi\,(1+c)^2},\qquad A_c=4K_cg^{3/2}=\frac{\sqrt c\,(1-c)^3}{4\sqrt\pi\,(1+c)^2}.
\end{equation}
Let $\gamma:[0,1]\to[-2,2]$ be the decreasing quantile function of the semicircle law, defined by $\int_{\gamma(\omega)}^2\rho_{\mathrm{sc}}(\lambda)\,d\lambda=\omega$, so that $\gamma(0)=2$ and $\gamma(1)=-2$. Then $\gamma(i/N)=\gamma_i$ is the $i$th semicircle quantile of \cref{sec:spectral}, and $\int_0^1F(\gamma(\omega))\,d\omega=\int F(\lambda)\rho_{\mathrm{sc}}(\lambda)\,d\lambda$ for every bounded measurable $F$. We identify a vector $f\in\R^N$ with the step function on $(0,1)$ equal to $f_i$ on $((i-1)/N,i/N]$, so that $N^{-1}\sum_if_ig_i=\int_0^1fg\,d\omega$. For real numbers $\lambda_1\ge\cdots\ge\lambda_N$, we write $\ell_N$ for the step function equal to $\lambda_i$ on $((i-1)/N,i/N]$.

For $I\in[0,\infty)$, let
\begin{equation}\label{eq:hotf-gaussian-tv}
\mathcal G(I)=2\Phi\big(\sqrt I/2\big)-1=\big\|\cN(\sqrt I,1)-\cN(0,1)\big\|_{\TV},
\end{equation}
where the second equality is the last part of \cref{lem:model-tv}. The function $\mathcal G$ is continuous and increasing, $\mathcal G(I)\to1$ as $I\to\infty$, and $\Psi(u)=\mathcal G(e^{-4u})$. The derivative of $x\mapsto2\Phi(x/2)$ is at most $(2\pi)^{-1/2}$, and we have
\begin{equation}\label{eq:hotf-G-lipschitz}
|\mathcal G(I)-\mathcal G(I')|\le\big|\sqrt I-\sqrt{I'}\big|\qquad(I,I'\ge0).
\end{equation}

For a real symmetric matrix $A$, we use the Lagrange multiplier $z$, the precisions $p_i$, the variances $q_i$, and the smallest precision $d$ of \cref{def:model-multiplier}, together with the covariance evolution of \cref{sec:heat}: the variances $v_i(t)$, the relative errors $e_i(t)=v_i(t)/q_i-1$, the information $\cI_N(t)=\frac12\sum_ie_i(t)^2$, and the Bingham comparison law $\mu_t$. Recall that $\sum_iv_i(t)=\sum_iq_i=N$, and that $\mu_t=\mu_{v(t)}$ and $\pi_A=\mu_q$ are the Gaussian laws with variances $v_i(t)$ and $q_i$ conditioned on $S_N$ (\cref{def:cond-finite,prop:cond-bingham}). For the model, $A=cW_N$, and we write $z_N$ and $d_N$ as in \eqref{sp-canonical-definition}.

\section{The main result}\label{sec:hotf-main}

\begin{theorem}[Fixed high temperature]\label{hp-fixed-profile}
Fix $0<c<1$, let $g=(1-c)^2$, and define
\begin{equation}\label{hp-fixed-center}
A_c=\frac{\sqrt c\,(1-c)^3}{4\sqrt\pi\,(1+c)^2},\qquad
T_N=\frac{\log N-\frac32\log\log N+\log A_c}{4g}.
\end{equation}
Then for every compact set $K\subset\R$, in probability,
\[
\sup_{u\in K}\big|D_N(T_N+u/g)-\Psi(u)\big|\longrightarrow0 .
\]
For each $\eps\in(0,1)$, we have $g\,(t_N(\eps)-T_N)\to u_\eps$ in probability, where $u_\eps=\Psi^{-1}(\eps)$ is given in \eqref{hp-universal-profile}. In particular, $t_N(\eps)/\log N\to(4g)^{-1}$ in probability, and there is cutoff with window $1/g$. For finitely many fixed values $c\in(0,1)$, these conclusions hold simultaneously for the same matrices $W_N$.
\end{theorem}

As in \cref{def:model-cutoff}, a supremum over $u\in K$ of the distance at a time such as $T_N+u/g$ is taken over those $u$ for which the time is nonnegative, and an empty supremum is zero. This convention is used throughout this section and \cref{sec:infinite}; for each compact $K$, the restriction is void for $N$ large or with probability tending to one.

The constant in the center comes from the following computation, which is made precise in \cref{prop:hotf-edge}. At large times, the continuum approximation to the information of the covariance evolution is asymptotic to $\frac N2K_ct^{-3/2}e^{-4gt}$, with $K_c$ as in \eqref{eq:hotf-constants}. At $t=T_N+u/g$, we have $Ne^{-4gt}=(\log N)^{3/2}e^{-4u}/A_c$ and $t^{-3/2}\sim(4g)^{3/2}(\log N)^{-3/2}$, so that the information tends to $\frac12K_c(4g)^{3/2}A_c^{-1}e^{-4u}=e^{-4u}$. Then $2\Phi(\sqrt{e^{-4u}}/2)-1=\Psi(u)$.

The proof of \cref{hp-fixed-profile} is given in \cref{sec:hotf-proof}. Its steps are as follows.
\begin{enumerate}
\item By \cref{ht-bingham-bridge}, $\|\nu_NP_t-\mu_t\|_{\TV}\le Ce^{-gt/4}$ on an event of probability tending to one, on which $d_N\ge g/2$.
\item By \cref{lem:hotf-lan-uniform}, a uniform form of \cref{gp-pinned-lan}, the distance $\|\mu_t-\pi_{N,c}\|_{\TV}$ is close to $\mathcal G(\cI_N(t))$, because $\max_i|e_i(t)|$ and $\max_iq_i/(2\sum_iq_i^2)^{1/2}$ tend to zero.
\item By the first bound of \cref{lem:hotf-transfer}, which compares the relative errors with those of the semicircle law in $L^2(0,1)$, $\cI_N(t)$ is close to $\frac N2\int\eta_t^2\rho_{\mathrm{sc}}$, where $\eta_t$ is the relative error of the covariance evolution of the semicircle law (\cref{sec:hotf-continuum}). \Cref{prop:hotf-edge} evaluates this integral.
\item The pointwise profile implies the locally uniform profile and the convergence of the mixing times, by \cref{hp-monotone-profile-transfer}.
\end{enumerate}

\section{Total variation between Gaussian laws with equal traces}\label{sec:hotf-lan}

The following lemma is a uniform version of \cref{gp-pinned-lan}. It covers all values of the information at once, including large values.

\begin{lemma}[A uniform form of the likelihood limit]\label{lem:hotf-lan-uniform}
For every $\kappa>0$, there exists $\delta>0$ with the following property. Let $n\ge1$, and let $v,\tilde v\in(0,\infty)^n$ satisfy $\sum_iv_i=\sum_i\tilde v_i$. Write $\tilde v_i=v_i(1+e_i)$ and $I=\frac12\sum_ie_i^2$, and let $\eta_v$ be as in \eqref{gp-standardization}. If $\max_i|e_i|\le\delta$ and $\eta_v\le\delta$, then
\[
\Big|\big\|\mu_{\tilde v}-\mu_v\big\|_{\TV}-\mathcal G(I)\Big|\le\kappa .
\]
\end{lemma}

\begin{proof}
Suppose that the claim fails for some $\kappa>0$. Then for every $k\ge1$, there exist $n_k\ge1$ and sequences $v^{(k)},\tilde v^{(k)}\in(0,\infty)^{n_k}$ with equal sums, whose relative differences $e^{(k)}$ and information $I_k$ satisfy $\max_i|e_i^{(k)}|\le1/k$ and $\eta_{v^{(k)}}\le1/k$, and
\begin{equation}\label{eq:hotf-lan-contra}
\Big|\big\|\mu_{\tilde v^{(k)}}-\mu_{v^{(k)}}\big\|_{\TV}-\mathcal G(I_k)\Big|>\kappa .
\end{equation}
Passing to a subsequence, we may assume that $I_k\to I\in[0,\infty]$. The sequences $v^{(k)}$ and $\tilde v^{(k)}$ satisfy the hypotheses \eqref{gp-lan-assumptions} of \cref{gp-pinned-lan}, with $k$ in place of $N$. If $I<\infty$, then \eqref{gp-lan-tv} implies that $\|\mu_{\tilde v^{(k)}}-\mu_{v^{(k)}}\|_{\TV}\to\mathcal G(I)$, and $\mathcal G(I_k)\to\mathcal G(I)$ by continuity. If $I=\infty$, then the last part of \cref{gp-pinned-lan} implies that $\|\mu_{\tilde v^{(k)}}-\mu_{v^{(k)}}\|_{\TV}\to1$, and $\mathcal G(I_k)\to1$. In both cases, the left side of \eqref{eq:hotf-lan-contra} tends to zero, a contradiction.
\end{proof}

\section{The covariance evolution for the semicircle law}\label{sec:hotf-continuum}

We first write the covariance evolution of \cref{sec:heat} as an evolution of functions on $(0,1)$, so that a finite spectrum and the semicircle law can be compared directly. Let $L^\infty(0,1)$ be the space of essentially bounded functions on $(0,1)$, with the norm $\|\cdot\|_\infty$. For $a\in L^\infty(0,1)$, let $\mathcal L_a$ be the bounded operator on $L^\infty(0,1)$ defined by
\[
\mathcal L_af=2c\,af+2\Big(\int_0^1f\,d\omega\Big)\ind,
\]
and set
\begin{equation}\label{hp-linear-system}
M^a_t=e^{t\mathcal L_a}\ind,\qquad \bar M^a_t=\int_0^1M^a_t\,d\omega,\qquad v^a_t=\frac{M^a_t}{\bar M^a_t}\qquad(t\ge0).
\end{equation}
Equivalently, $M^a$ is the unique solution of $\partial_tM^a_t=2c\,aM^a_t+2\bar M^a_t$ with $M^a_0=\ind$.

Two choices of $a$ are used. First, let $\lambda_1\ge\cdots\ge\lambda_N$ be real and $a=\ell_N$. Let $A=\diag(c\lambda_i)$. The operator $\mathcal L_{\ell_N}$ maps step functions to step functions, and on them it acts as the matrix $2\diag(c\lambda_i)+(2/N)\ind\ind^\T$ of \eqref{ht-covariance-ode}, with $\alpha_i=c\lambda_i$. We conclude that $M^{\ell_N}_t$ is the step function of the solution $m(t)$ of \eqref{ht-covariance-ode}, and that $v^{\ell_N}_t$ is the step function of the variances $v_i(t)=Nm_i(t)/\sum_jm_j(t)$ of the covariance evolution of $A$ (\cref{def:heat-covariance}).

Second, let $a=\gamma$. Functions of the form $F\circ\gamma$ form an invariant subspace of $\mathcal L_\gamma$, and we have $M^\gamma_t=M_t\circ\gamma$ and $v^\gamma_t=v_t\circ\gamma$, where $M_t$ and $v_t$ are functions on $[-2,2]$ with
\[
\partial_tM_t(\lambda)=2c\lambda M_t(\lambda)+2\bar M_t,\qquad \bar M_t=\int M_t(\lambda)\rho_{\mathrm{sc}}(\lambda)\,d\lambda,\qquad M_0=1,\qquad v_t=\frac{M_t}{\bar M_t}.
\]
We call this the continuum covariance evolution. The Lagrange multiplier of the semicircle law is $1+c^2$. Indeed, with the Stieltjes transform $\mathfrak m_{\mathrm{sc}}$ of \eqref{eq:spec-stieltjes},
\begin{equation}\label{eq:hotf-sc-multiplier}
\int\frac{\rho_{\mathrm{sc}}(\lambda)\,d\lambda}{1+c^2-c\lambda}=\frac1c\,\mathfrak m_{\mathrm{sc}}\Big(c+\frac1c\Big)=\frac1c\cdot\frac{c+c^{-1}-(c^{-1}-c)}2=1,
\end{equation}
since $(c+c^{-1})^2-4=(c^{-1}-c)^2$. Accordingly, we define the continuum precision and relative error by
\begin{equation}\label{eq:hotf-continuum-precision}
p(\lambda)=1+c^2-c\lambda,\qquad \eta_t(\lambda)=p(\lambda)v_t(\lambda)-1 .
\end{equation}
Note that $p(\lambda)\ge p(2)=g>0$ on $[-2,2]$.

The multiplication operator $f\mapsto2c\,af$ does not preserve positivity when $a$ takes negative values. The positivity of $e^{t\mathcal L_a}$ comes instead from the positivity of $e^{2cat}$ and of the averaging term, as follows.

\begin{lemma}[Positivity and comparison]\label{lem:hotf-positive}
Let $a,a'\in L^\infty(0,1)$.
\begin{enumerate}
\item For every $t\ge0$, the operator $e^{t\mathcal L_a}$ maps nonnegative functions to nonnegative functions, and $M^a_t\ge e^{2cat}>0$.
\item Suppose that $\|a-a'\|_\infty\le E$. Then for all $t\ge0$,
\begin{equation}\label{hp-positive-comparison}
e^{-2cEt}M^{a'}_t\le M^a_t\le e^{2cEt}M^{a'}_t,\qquad e^{-4cEt}v^{a'}_t\le v^a_t\le e^{4cEt}v^{a'}_t .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part, write $\mathcal L_a=\mathcal D+\mathcal P$ with $\mathcal Df=2c\,af$ and $\mathcal Pf=2(\int_0^1f\,d\omega)\ind$. The operator $e^{s\mathcal D}$ is multiplication by $e^{2cas}>0$, and $\mathcal P$ maps nonnegative functions to nonnegative constants. Define $S_0(t)=e^{t\mathcal D}$ and $S_{n+1}(t)=\int_0^te^{(t-s)\mathcal D}\mathcal PS_n(s)\,ds$. By induction, each $S_n(t)$ maps nonnegative functions to nonnegative functions, and $\|S_n(t)\|\le e^{t\|\mathcal D\|}(2t)^n/n!$. The Dyson expansion $e^{t\mathcal L_a}=\sum_{n\ge0}S_n(t)$ converges in operator norm, which proves the first claim, and $M^a_t\ge S_0(t)\ind=e^{2cat}$.

For the second part, let $U_t=e^{2cEt}M^{a'}_t$. Then
\[
\partial_tU_t=\mathcal L_{a'}U_t+2cEU_t=\mathcal L_aU_t+F_t,\qquad F_t=2c\,(E+a'-a)\,U_t\ge0,
\]
where $F_t\ge0$ because $U_t\ge0$ and $E+a'-a\ge0$. Since $U_0=M^a_0=\ind$, we find by variation of constants that
\[
U_t-M^a_t=\int_0^te^{(t-s)\mathcal L_a}F_s\,ds\ge0,
\]
by the first part. This is the upper bound for $M^a_t$, and exchanging the roles of $a$ and $a'$ proves the lower bound. Integrating over $(0,1)$ yields the same bounds for $\bar M^a_t$, and the bounds for $v^a_t$ follow by division.
\end{proof}

We now solve the continuum covariance evolution. Let
\begin{equation}\label{eq:hotf-j-phi}
\begin{gathered}
\varphi(t)=\int e^{2c\lambda t}\rho_{\mathrm{sc}}(\lambda)\,d\lambda,\qquad
j(t)=c^2\int\frac{e^{-2p(\lambda)t}}{p(\lambda)}\,\rho_{\mathrm{sc}}(\lambda)\,d\lambda,\\
K(w)=\int e^{-2(2-\lambda)w}\rho_{\mathrm{sc}}(\lambda)\,d\lambda,
\end{gathered}
\end{equation}
for $t,w\ge0$. Note that $j(0)=c^2$ by \eqref{eq:hotf-sc-multiplier}, and that $0\le j(t)\le c^2e^{-2gt}$ because $p\ge g$.

\begin{proposition}[The continuum covariance evolution]\label{prop:hotf-exact}
Let $c\in(0,1)$. For all $t\ge0$ and $\lambda\in[-2,2]$,
\begin{gather}
\bar M=\varphi+2\varphi*\bar M,\qquad
v_t(\lambda)=\frac{e^{2c\lambda t}+2\int_0^te^{2c\lambda(t-s)}\bar M_s\,ds}{\bar M_t},\label{hp-renewal}\\
\bar M_t=e^{2(1+c^2)t}\big(1-c^2+j(t)\big),\label{hp-exact-renewal}\\
\eta_t(\lambda)=\frac{e^{-2p(\lambda)t}}{1-c^2+j(t)}\Big[p(\lambda)-1+2c^2\int_0^te^{2p(\lambda)s}\int e^{-2p(a)s}\rho_{\mathrm{sc}}(a)\,da\,ds\Big],\label{hp-exact-deficit}
\end{gather}
where $(\varphi*\bar M)(t)=\int_0^t\varphi(t-s)\bar M_s\,ds$. Moreover, with $\tilde t=ct$, for all $y\in[0,4]$,
\begin{equation}\label{wf-rescaled-edge-deficit}
\eta_t(2-y)=\frac{c\,e^{-2gt}e^{-2y\tilde t}}{1-c^2+j(t)}\Big[c-2+y+2\int_0^{\tilde t}e^{2yw}K(w)\,dw\Big].
\end{equation}
\end{proposition}

The first identity in \eqref{hp-renewal} is the scalar Volterra equation of \cite[(II.7)]{CugliandoloDean1995}, and \eqref{hp-exact-renewal} is its explicit solution for the semicircle law.

\begin{proof}
The proof has three steps: the renewal equation, its solution by Laplace transform, and an integration by parts.

\paragraph{Step 1: the renewal equation.}
Solving the equation for $M_t(\lambda)$ by variation of constants, with the forcing $2\bar M_t$, we find
\[
M_t(\lambda)=e^{2c\lambda t}+2\int_0^te^{2c\lambda(t-s)}\bar M_s\,ds .
\]
The first identity in \eqref{hp-renewal} follows by integrating against $\rho_{\mathrm{sc}}$, and the second by dividing by $\bar M_t$.

\paragraph{Step 2: the Laplace transform.}
The operator $\mathcal L_\gamma$ has norm at most $4c+2$, so $0<\bar M_t\le e^{(4c+2)t}$, and $\varphi(t)\le e^{4ct}$. For $\zeta>4c+2$, let $\hat f(\zeta)=\int_0^\infty e^{-\zeta t}f(t)\,dt$. By Tonelli's theorem,
\[
\hat\varphi(\zeta)=\int\frac{\rho_{\mathrm{sc}}(\lambda)\,d\lambda}{\zeta-2c\lambda}=\frac1{2c}\,\mathfrak m_{\mathrm{sc}}\Big(\frac\zeta{2c}\Big)\le\frac1{\zeta-4c}<\frac12 .
\]
Recall that $\mathfrak m=\mathfrak m_{\mathrm{sc}}(E)$ solves $\mathfrak m^2-E\mathfrak m+1=0$. With $E=\zeta/(2c)$ and $\mathfrak m=2c\hat\varphi(\zeta)$, this equation becomes
\begin{equation}\label{eq:hotf-quadratic}
4c^2\hat\varphi(\zeta)^2-\zeta\hat\varphi(\zeta)+1=0 .
\end{equation}
The Laplace transform of the renewal equation is $\hat{\bar M}=\hat\varphi+2\hat\varphi\hat{\bar M}$, that is, $\hat{\bar M}=\hat\varphi/(1-2\hat\varphi)$. Next, since $(\zeta-2c\lambda)-2p(\lambda)=\zeta-2(1+c^2)$, we have the partial fraction decomposition
\[
\frac1{p(\lambda)(\zeta-2c\lambda)}=\frac1{\zeta-2(1+c^2)}\Big[\frac1{p(\lambda)}-\frac2{\zeta-2c\lambda}\Big].
\]
Integrating against $\rho_{\mathrm{sc}}$ and using \eqref{eq:hotf-sc-multiplier}, we obtain
\[
\int\frac{\rho_{\mathrm{sc}}(\lambda)\,d\lambda}{p(\lambda)(\zeta-2c\lambda)}=\frac{1-2\hat\varphi(\zeta)}{\zeta-2(1+c^2)} .
\]
We conclude that
\begin{equation}\label{hp-renewal-transform}
\frac{1-c^2}{\zeta-2(1+c^2)}+c^2\int\frac{\rho_{\mathrm{sc}}(\lambda)\,d\lambda}{p(\lambda)(\zeta-2c\lambda)}
=\frac{1-2c^2\hat\varphi}{\zeta-2(1+c^2)}
=\frac{\hat\varphi}{1-2\hat\varphi}=\hat{\bar M}(\zeta).
\end{equation}
For the second equality, cross-multiplication shows that it is equivalent to $\zeta\hat\varphi=1+4c^2\hat\varphi^2$, which is \eqref{eq:hotf-quadratic}. Note that $e^{2(1+c^2)t}j(t)=c^2\int p(\lambda)^{-1}e^{2c\lambda t}\rho_{\mathrm{sc}}(\lambda)\,d\lambda$, because $2(1+c^2)-2p(\lambda)=2c\lambda$. This implies that the left side of \eqref{hp-renewal-transform} is the Laplace transform of $e^{2(1+c^2)t}(1-c^2+j(t))$. Both this function and $\bar M$ are continuous and bounded by $e^{(4c+2)t}$, and their Laplace transforms agree for $\zeta>4c+2$. We now check that they are equal, using the compactification-and-moments proof of uniqueness of Laplace transforms in \cite[Chapter~XIII, Section~1, Theorem~1 and its second proof, pp.~429--430]{Feller1971}. Let $f$ be their difference, and fix $b>4c+2$. The push-forward of the finite signed measure $e^{-bt}f(t)\,dt$ under the map $t\mapsto x=e^{-t}$ is a finite signed measure on $[0,1]$, whose $n$th moment is $\hat f(b+n)=0$ for every integer $n\ge0$. Since polynomials are dense in $C([0,1])$, this measure is zero. Then $f=0$ almost everywhere, and $f=0$ everywhere by continuity. This proves \eqref{hp-exact-renewal}.

\paragraph{Step 3: the relative error.}
Fix $\lambda$ and write $p=p(\lambda)$. Inserting \eqref{hp-exact-renewal} into \eqref{hp-renewal}, dividing the numerator and the denominator by $e^{2(1+c^2)t}$, and using $2c\lambda-2(1+c^2)=-2p$, we find
\[
\big(1-c^2+j(t)\big)v_t(\lambda)=e^{-2pt}+2\int_0^te^{-2p(t-s)}\big(1-c^2+j(s)\big)\,ds .
\]
We have $2\int_0^te^{-2p(t-s)}ds=(1-e^{-2pt})/p$, and integrating by parts, we find
\[
2\int_0^te^{-2p(t-s)}j(s)\,ds=\frac{j(t)-e^{-2pt}j(0)}p-\frac1p\int_0^te^{-2p(t-s)}j'(s)\,ds .
\]
Multiplying by $p$, subtracting $1-c^2+j(t)$, and using $j(0)=c^2$, we obtain
\[
\big(1-c^2+j(t)\big)\eta_t(\lambda)=e^{-2pt}\Big[p-1-\int_0^te^{2ps}j'(s)\,ds\Big].
\]
This is \eqref{hp-exact-deficit}, because $j'(s)=-2c^2\int e^{-2p(a)s}\rho_{\mathrm{sc}}(a)\,da$.

Finally, let $\lambda=2-y$. Then $p(2-y)=g+cy$ and $p(2-y)-1=c(c-2+y)$. For every $a$, we have $p(a)=g+c(2-a)$, which gives $\int e^{-2p(a)s}\rho_{\mathrm{sc}}(a)\,da=e^{-2gs}K(cs)$. The integral in \eqref{hp-exact-deficit} becomes
\[
2c^2\int_0^te^{2(g+cy)s}e^{-2gs}K(cs)\,ds=2c\int_0^{\tilde t}e^{2yw}K(w)\,dw,
\]
where we substituted $w=cs$. Together with $e^{-2p(2-y)t}=e^{-2gt}e^{-2y\tilde t}$, this yields \eqref{wf-rescaled-edge-deficit}.
\end{proof}

The kernel $K$ in \eqref{wf-rescaled-edge-deficit} carries the edge behavior of the semicircle law. We record its two properties that are used below.

\begin{lemma}[The edge kernel]\label{lem:hotf-kernel}
For all $w\ge0$, we have $0\le K(w)\le3(1+w)^{-3/2}$, and $\int_0^\infty K(w)\,dw=1/2$.
\end{lemma}

\begin{proof}
We have $K(w)\le1$, because $e^{-2(2-\lambda)w}\le1$ on $[-2,2]$. For $0\le y\le4$, we have $\rho_{\mathrm{sc}}(2-y)=(2\pi)^{-1}\sqrt{y(4-y)}\le\pi^{-1}\sqrt y$. For $w>0$, this gives
\[
K(w)=\int_0^4e^{-2yw}\rho_{\mathrm{sc}}(2-y)\,dy\le\frac1\pi\int_0^\infty\sqrt y\,e^{-2yw}\,dy=\frac{\sqrt\pi}{2\pi(2w)^{3/2}}=\frac1{2\sqrt\pi\,(2w)^{3/2}} .
\]
We use $K(w)\le1\le2^{3/2}(1+w)^{-3/2}$ for $w\le1$, and $2w\ge1+w$ for $w\ge1$. Finally, Tonelli's theorem and monotone convergence give $\int_0^\infty K(w)\,dw=\frac12\int(2-\lambda)^{-1}\rho_{\mathrm{sc}}(\lambda)\,d\lambda=\frac12\lim_{E\downarrow2}\mathfrak m_{\mathrm{sc}}(E)=\frac12$.
\end{proof}

\begin{lemma}[An exponential convolution bound]\label{hp-edge-convolution-bound}
There exists a universal constant $C$ such that for all $b,T\ge0$,
\[
\int_0^Te^{bs}(1+s)^{-3/2}\,ds\le C\Big[1+\frac{e^{bT}(1+T)^{-1/2}}{1+bT}\Big].
\]
\end{lemma}

\begin{proof}
We consider three cases. If $bT\le2$, then $e^{bs}\le e^2$ on $[0,T]$, and the integral is at most $e^2\int_0^\infty(1+s)^{-3/2}ds=2e^2$.

If $T\le1$ and $bT>2$, then the integral is at most $\int_0^Te^{bs}ds\le e^{bT}/b=Te^{bT}/(bT)\le e^{bT}/(bT)$. Using $1+bT\le2bT$ and $(1+T)^{-1/2}\ge2^{-1/2}$, we see that this is at most $2^{3/2}e^{bT}(1+T)^{-1/2}/(1+bT)$.

Let $T>1$ and $bT>2$. Then $1/b<T/2$. We split the integral at $s=1/b$. On $[0,1/b]$, we have $e^{bs}\le e$, and this part is at most $2e$. On $[1/b,T]$, we substitute $s=x/b$ and use $(1+x/b)^{-3/2}\le b^{3/2}x^{-3/2}$, to find
\[
\int_{1/b}^Te^{bs}(1+s)^{-3/2}\,ds\le b^{1/2}\int_1^{bT}e^xx^{-3/2}\,dx .
\]
For $S\ge2$, we have $\int_{S/2}^Se^xx^{-3/2}dx\le2^{3/2}e^SS^{-3/2}$ and $\int_1^{S/2}e^xx^{-3/2}dx\le2e^{S/2}$. Both are at most $C_0e^SS^{-3/2}$ with $C_0=2^{3/2}+2(3/e)^{3/2}$, because $\sup_{x>0}x^{3/2}e^{-x/2}=(3/e)^{3/2}$. With $S=bT$, the second part of the integral is at most $C_0e^{bT}/(bT^{3/2})$. Since $T>1$ and $bT>2$, we have $(1+T)^{1/2}\le(2T)^{1/2}$ and $1+bT\le2bT$, which give $e^{bT}/(bT^{3/2})\le2^{3/2}e^{bT}(1+T)^{-1/2}/(1+bT)$. This completes the proof.
\end{proof}

We now evaluate the relative errors of the continuum evolution. The following proposition holds uniformly in $c\in(0,c_1]$ for every fixed $c_1<1$, so that it applies both at a fixed temperature and in \cref{sec:infinite}, where $c\to0$. All limits are taken as $\tilde t=ct\to\infty$. For a fixed $c$, this means $t\to\infty$.

\begin{proposition}[Edge asymptotics of the continuum relative errors]\label{prop:hotf-edge}
Let $0<c_1<1$. There exists $C_1$ depending only on $c_1$ such that, for all $c\in(0,c_1]$, $t\ge0$ and $y\in[0,4]$, with $\tilde t=ct$,
\begin{equation}\label{hp-deficit-envelope}
|\eta_t(2-y)|\le C_1c\,e^{-2gt}\Big[e^{-2y\tilde t}+\frac{(1+\tilde t)^{-1/2}}{1+y\tilde t}\Big].
\end{equation}
In particular, $\sup_\lambda|\eta_t(\lambda)|\le2C_1ce^{-2gt}$. Moreover, for all $L,\kappa>0$, there exists $T_0$ depending only on $c_1$, $L$ and $\kappa$ such that, for all $c\in(0,c_1]$ and all $t$ with $\tilde t=ct\ge T_0$,
\begin{equation}\label{hp-edge-amplitude}
\sup_{0\le y\le L/\tilde t}\Big|\frac{1+c}c\,e^{2gt}\eta_t(2-y)+e^{-2y\tilde t}\Big|\le\kappa,
\end{equation}
and, for all $\kappa>0$, there exists $T_0'$ depending only on $c_1$ and $\kappa$ such that, for all $c\in(0,c_1]$ and $ct\ge T_0'$,
\begin{equation}\label{hp-continuum-information}
\bigg|\frac{\int\eta_t(\lambda)^2\rho_{\mathrm{sc}}(\lambda)\,d\lambda}{K_c\,t^{-3/2}e^{-4gt}}-1\bigg|\le\kappa .
\end{equation}
\end{proposition}

For a fixed $c$, \eqref{hp-edge-amplitude} states that $e^{2gt}\eta_t(2-y)=-c(1+c)^{-1}e^{-2cyt}+o(1)$ as $t\to\infty$, uniformly for $yt$ in compact sets. The relative errors of eigenvalues at distance of order $1/t$ from the edge are of order $e^{-2gt}$, while \eqref{hp-deficit-envelope} shows that the other relative errors are smaller. The computation in \eqref{hp-continuum-information} is of Laplace type, as in Watson's lemma \cite[\S2.3(ii)]{OlverLozierBoisvertClark2010}.

\begin{proof}
Throughout the proof, $C$ denotes a constant depending only on $c_1$, whose value may change from line to line. We use \eqref{wf-rescaled-edge-deficit}, whose prefactor is at most $Cce^{-2gt}e^{-2y\tilde t}$, because $1-c^2+j(t)\ge1-c_1^2$. Note also that $t\ge\tilde t$ and $g\ge(1-c_1)^2$, which give
\begin{equation}\label{eq:hotf-j-small}
0\le j(t)\le c^2e^{-2gt}\le e^{-2(1-c_1)^2\tilde t}.
\end{equation}

\paragraph{Step 1: the global bound.}
In the bracket of \eqref{wf-rescaled-edge-deficit}, we have $|c-2+y|\le3$. By \cref{lem:hotf-kernel,hp-edge-convolution-bound} with $b=2y$,
\[
2\int_0^{\tilde t}e^{2yw}K(w)\,dw\le6\int_0^{\tilde t}e^{2yw}(1+w)^{-3/2}\,dw\le C\Big[1+\frac{e^{2y\tilde t}(1+\tilde t)^{-1/2}}{1+2y\tilde t}\Big].
\]
Multiplying by the prefactor and using $1+2y\tilde t\ge1+y\tilde t$, we obtain \eqref{hp-deficit-envelope}. The bound on $\sup_\lambda|\eta_t(\lambda)|$ follows because both terms in the bracket of \eqref{hp-deficit-envelope} are at most one.

\paragraph{Step 2: the amplitude at the edge.}
Let $\mathcal E(\tilde t,y)=2\int_0^{\tilde t}e^{2yw}K(w)\,dw-1$. Since $2\int_0^\infty K=1$ by \cref{lem:hotf-kernel}, we have, for $0<R\le\tilde t$,
\[
\mathcal E(\tilde t,y)=2\int_0^R\big(e^{2yw}-1\big)K(w)\,dw+2\int_R^{\tilde t}e^{2yw}K(w)\,dw-2\int_R^\infty K(w)\,dw .
\]
For $0\le y\le L/\tilde t$, we have $e^{2yw}-1\le e^{2LR/\tilde t}-1$ for $w\le R$, and $e^{2yw}\le e^{2L}$ for $w\le\tilde t$. We obtain
\begin{equation}\label{eq:hotf-D-bound}
\sup_{0\le y\le L/\tilde t}|\mathcal E(\tilde t,y)|\le\big(e^{2LR/\tilde t}-1\big)+2\big(e^{2L}+1\big)\int_R^\infty K(w)\,dw .
\end{equation}
Taking first $R$ large and then $\tilde t$ large, we see that the right side of \eqref{eq:hotf-D-bound} tends to zero as $\tilde t\to\infty$, at a rate depending only on $L$. The bracket in \eqref{wf-rescaled-edge-deficit} equals $-(1-c)+y+\mathcal E(\tilde t,y)$, and we find
\[
\frac{1+c}c\,e^{2gt}\eta_t(2-y)+e^{-2y\tilde t}
=e^{-2y\tilde t}\Big[\frac{(1+c)\big(y+\mathcal E(\tilde t,y)\big)}{1-c^2+j(t)}+\frac{j(t)}{1-c^2+j(t)}\Big],
\]
where we used $(1+c)(1-c)=1-c^2$. For $0\le y\le L/\tilde t$, the absolute value of the right side is at most $(1-c_1^2)^{-1}[2(L/\tilde t+|\mathcal E(\tilde t,y)|)+j(t)]$. Using \eqref{eq:hotf-D-bound} and \eqref{eq:hotf-j-small}, we see that this tends to zero as $\tilde t\to\infty$, uniformly in $c\in(0,c_1]$. This proves \eqref{hp-edge-amplitude}.

\paragraph{Step 3: the information.}
Let $\Theta=c^2(1+c)^{-2}e^{-4gt}\tilde t^{-3/2}$. Note that $K_ct^{-3/2}e^{-4gt}=\Theta/(16\sqrt\pi)$, since $c^2\tilde t^{-3/2}=\sqrt c\,t^{-3/2}$. Also
\[
\frac1\pi\int_0^\infty\sqrt x\,e^{-4x}\,dx=\frac{\sqrt\pi}{2\cdot4^{3/2}\pi}=\frac1{16\sqrt\pi} .
\]
It therefore suffices to show that $\Theta^{-1}\int\eta_t^2\rho_{\mathrm{sc}}\to(16\sqrt\pi)^{-1}$ as $\tilde t\to\infty$, uniformly in $c\in(0,c_1]$. Fix $L>0$ and $\kappa\in(0,1]$, let $\tilde t\ge\max\{T_0,L\}$ with $T_0$ as in \eqref{hp-edge-amplitude}, and split $\int\eta_t^2\rho_{\mathrm{sc}}=\int_0^4\eta_t(2-y)^2\rho_{\mathrm{sc}}(2-y)\,dy$ at $y=L/\tilde t$.

On $[0,L/\tilde t]$, we write $\eta_t(2-y)=-c(1+c)^{-1}e^{-2gt}(e^{-2y\tilde t}+\varrho)$, where $|\varrho|\le\kappa$ by \eqref{hp-edge-amplitude}, and $\rho_{\mathrm{sc}}(2-y)=\pi^{-1}\sqrt y\,\sqrt{1-y/4}$. The substitution $y=x/\tilde t$ yields
\[
\Theta^{-1}\int_0^{L/\tilde t}\eta_t(2-y)^2\rho_{\mathrm{sc}}(2-y)\,dy=\frac1\pi\int_0^L\big(e^{-2x}+\varrho\big)^2\sqrt x\,\sqrt{1-x/(4\tilde t)}\,dx .
\]
For $x\le L$, we have $|(e^{-2x}+\varrho)^2-e^{-4x}|\le3\kappa$ and $1-\sqrt{1-x/(4\tilde t)}\le L/(4\tilde t)$. It follows that the right side differs from $\pi^{-1}\int_0^L\sqrt xe^{-4x}dx$ by at most $C_L(\kappa+\tilde t^{-1})$, with $C_L$ depending only on $L$.

On $[L/\tilde t,4]$, we use \eqref{hp-deficit-envelope}, $(\alpha+\beta)^2\le2\alpha^2+2\beta^2$, and $\rho_{\mathrm{sc}}(2-y)\le\pi^{-1}\sqrt y$. Substituting $y=x/\tilde t$ again, we have
\[
\begin{gathered}
\int_{L/\tilde t}^4e^{-4y\tilde t}\sqrt y\,dy\le\tilde t^{-3/2}\int_L^\infty\sqrt x\,e^{-4x}\,dx,\\
\int_0^4\frac{\sqrt y\,dy}{(1+y\tilde t)^2}\le\tilde t^{-3/2}\int_0^\infty\frac{\sqrt x\,dx}{(1+x)^2}=\frac\pi2\,\tilde t^{-3/2} .
\end{gathered}
\]
Since $(1+c)^2\le4$, this gives
\[
\Theta^{-1}\int_{L/\tilde t}^4\eta_t(2-y)^2\rho_{\mathrm{sc}}(2-y)\,dy\le\frac{8C_1^2}\pi\Big[\int_L^\infty\sqrt x\,e^{-4x}\,dx+\frac\pi2(1+\tilde t)^{-1}\Big].
\]
Combining the two parts, we have shown that
\[
\limsup_{\tilde t\to\infty}\,\sup_{c\in(0,c_1]}\Big|\Theta^{-1}\int\eta_t^2\rho_{\mathrm{sc}}-\frac1{16\sqrt\pi}\Big|\le C_L\kappa+C\int_L^\infty\sqrt x\,e^{-4x}\,dx .
\]
Letting $\kappa\to0$ and then $L\to\infty$, we obtain \eqref{hp-continuum-information}.
\end{proof}

\section{Comparison of the finite and continuum evolutions}\label{sec:hotf-transfer}

We now compare the covariance evolution of a finite spectrum with the continuum evolution, at times up to a multiple of $\log N$. The comparison is made on the common parameter space $(0,1)$. Let $E=\|\ell_N-\gamma\|_\infty$. In \cref{lem:hotf-transfer}, we show that the difference between the finite and continuum relative errors has norm at most $C_2cE(1+t)e^{-2gt}$ in $L^2(0,1)$, and we bound the largest relative error by a separate argument. We first bound $E$ for the GOE. We then prove two lemmas on operators on $L^2(0,1)$: the gap of the operator that generates the covariance evolution, on the orthogonal complement of its stationary vector (\cref{lem:hotf-energy}), and a comparison of the decaying parts of two such evolutions (\cref{lem:hotf-transient}).

\begin{lemma}[Semicircle quantiles and rigidity]\label{lem:hotf-grid}
For all $\omega,\omega'\in[0,1]$, we have $|\gamma(\omega)-\gamma(\omega')|\le(4\sqrt2\,\pi|\omega-\omega'|)^{2/3}$. Let $\lambda_1\ge\cdots\ge\lambda_N$ be the eigenvalues of $W_N$, and fix $C\ge1$. There exists $N_C$ depending only on $C$ such that, on the event $F_C$ of \eqref{sgl-rigidity-input} and for $N\ge N_C$,
\[
\|\ell_N-\gamma\|_\infty\le(C+7)N^{-5/12},\qquad \max_i|\lambda_i|\le3,\qquad \Big|\frac1N\sum_i\lambda_i\Big|\le(C+7)N^{-5/12}.
\]
For each fixed confidence $1-\eta$, \Cref{sp-goe-rigidity} supplies such a $C$ for all sufficiently large $N$.
\end{lemma}

\begin{proof}
Let $J=[\alpha,\alpha+h]\subset[-2,2]$. The set of $\lambda\in J$ with $2-|\lambda|<h/4$ has length at most $h/2$. For the other points of $J$, we have $\rho_{\mathrm{sc}}(\lambda)=(2\pi)^{-1}\sqrt{(2-\lambda)(2+\lambda)}\ge(2\pi)^{-1}\sqrt{2(2-|\lambda|)}\ge(2\pi)^{-1}\sqrt{h/2}$. Hence the semicircle mass of $J$ is at least $(h/2)^{3/2}/(2\pi)=h^{3/2}/(4\sqrt2\,\pi)$. If $|\gamma(\omega)-\gamma(\omega')|=h$, then $|\omega-\omega'|$ is the mass of an interval of length $h$, which proves the first claim.

On $F_C$, we have $|\lambda_i-\gamma_i|\le C N^{-5/12}$ for all $i$. For $\omega\in((i-1)/N,i/N]$, we have $\gamma_i=\gamma(i/N)$, and by the first claim,
\[
\begin{split}
|\ell_N(\omega)-\gamma(\omega)|&\le|\lambda_i-\gamma_i|+|\gamma(i/N)-\gamma(\omega)|\\
&\le C N^{-5/12}+(4\sqrt2\,\pi)^{2/3}N^{-2/3}\le(C+7)N^{-5/12}.
\end{split}
\]
This is at most $1/2$ for $N$ large depending on $C$. The other two bounds follow from $|\gamma|\le2$, $\int_0^1\gamma\,d\omega=\int\lambda\rho_{\mathrm{sc}}(\lambda)\,d\lambda=0$, and $N^{-1}\sum_i\lambda_i=\int_0^1\ell_N\,d\omega$.
\end{proof}

For the two lemmas on operators, we write $\langle f,f'\rangle=\int_0^1ff'\,d\omega$ and $\|f\|_2=\langle f,f\rangle^{1/2}$ for the inner product and the norm of $L^2(0,1)$, and $\|\cdot\|$ for the norm of an operator on it. For background on orthogonal projections in Hilbert spaces, see \cite[Section~5.1]{Brezis2011}, and for exponentials of bounded operators, see \cite[Chapter~I, Section~3]{EngelNagel2000}. For $p\in L^\infty(0,1)$, let $H_p$ be the operator on $L^2(0,1)$ defined by
\[
H_pf=-2pf+2\langle\ind,f\rangle\ind .
\]
If $p$ is the step function of precisions $p_1,\dots,p_N$ satisfying \eqref{eq:heat-trace}, then $H_p$ maps step functions to step functions, and on them it acts as the heat matrix $H$ of \eqref{eq:heat-objects}. In the proof of \cref{lem:hotf-transfer}, we write the covariance evolutions of $\ell_N$ and of $\gamma$ through two such operators.

\begin{lemma}[The gap on the orthogonal complement of the stationary vector]\label{lem:hotf-energy}
Let $0<d\le s$, and let $p$ be a measurable function on $(0,1)$ such that $d\le p\le s$ almost everywhere and $\int_0^1p^{-1}\,d\omega=1$. Let $q=p^{-1}$, and let $P_q$ be the orthogonal projection onto the span of $q$ in $L^2(0,1)$. Then $H_p$ is a bounded self-adjoint operator with $\|H_p\|\le2s+2$, and its kernel is spanned by $q$. For every $f\in L^2(0,1)$ with $\langle f,q\rangle=0$,
\[
\langle f,H_pf\rangle\le-2d\|f\|_2^2 .
\]
For every $t\ge0$,
\[
\|e^{tH_p}\|\le1,\qquad\|e^{tH_p}(I-P_q)\|\le e^{-2dt},\qquad\|H_pe^{tH_p}\|\le(2s+2)e^{-2dt}.
\]
Finally, $1\le\|q\|_2\le d^{-1}$, and for every $t\ge0$,
\[
\langle\ind,e^{tH_p}\ind\rangle=\big\|e^{tH_p/2}\ind\big\|_2^2\ge\|q\|_2^{-2}\ge d^2 .
\]
\end{lemma}

\begin{proof}
Multiplication by $p$ is self-adjoint with norm at most $s$, and the map $f\mapsto\langle\ind,f\rangle\ind$ is self-adjoint with norm $\|\ind\|_2^2=1$. This proves the first claim. Since $pq=1$ and $\langle\ind,q\rangle=\int_0^1p^{-1}\,d\omega=1$, we have $H_pq=-2\ind+2\ind=0$. Conversely, if $H_pf=0$, then $pf=\langle\ind,f\rangle\ind$, that is, $f=\langle\ind,f\rangle q$.

Next, let $\langle f,q\rangle=0$, let $\bar f=\langle\ind,f\rangle$, and let $\tilde f=f-\bar fq$. All integrals below are finite, because $p$ and $q$ are bounded. Using $pq=1$, $\langle\ind,q\rangle=1$, and $\langle f,q\rangle=0$, we find
\[
\int_0^1p\tilde f^2\,d\omega=\int_0^1pf^2\,d\omega-2\bar f^2+\bar f^2=\int_0^1pf^2\,d\omega-\bar f^2,\qquad
\|\tilde f\|_2^2=\|f\|_2^2+\bar f^2\|q\|_2^2 .
\]
By the definition of $H_p$, we have $\langle f,H_pf\rangle=-2\int_0^1pf^2\,d\omega+2\bar f^2$, and the first identity gives
\[
\langle f,H_pf\rangle=-2\int_0^1p\tilde f^2\,d\omega\le-2d\|\tilde f\|_2^2\le-2d\|f\|_2^2 .
\]
In the last inequality, we used the second identity.

For the bounds on the exponential, we use only that $H_p$ is bounded and self-adjoint, that $H_pq=0$, and the inequality just proved. Since $H_p$ is self-adjoint and $H_pq=0$, the orthogonal complement $q^\perp$ of $q$ is invariant under $H_p$ and under $e^{tH_p}$, which is defined by a power series that converges in norm. Let $f\in q^\perp$ and $f_t=e^{tH_p}f$. The map $t\mapsto e^{tH_p}$ is differentiable in the operator norm, with derivative $H_pe^{tH_p}$ \cite[Chapter~I, Proposition~3.5]{EngelNagel2000}, and we have
\[
\frac d{dt}\Big(e^{4dt}\|f_t\|_2^2\Big)=e^{4dt}\Big(4d\|f_t\|_2^2+2\langle f_t,H_pf_t\rangle\Big)\le0 .
\]
We conclude that $\|f_t\|_2\le e^{-2dt}\|f\|_2$, which is the second bound. Since $e^{tH_p}q=q$, the orthogonal decomposition $f=P_qf+(I-P_q)f$ of an arbitrary $f\in L^2(0,1)$ gives $\|e^{tH_p}f\|_2^2=\|P_qf\|_2^2+\|e^{tH_p}(I-P_q)f\|_2^2\le\|f\|_2^2$, which is the first bound. Further, $H_pe^{tH_p}P_q=e^{tH_p}H_pP_q=0$, so that $H_pe^{tH_p}=H_pe^{tH_p}(I-P_q)$, and the third bound follows from the second and $\|H_p\|\le2s+2$.

Finally, $1=\langle\ind,q\rangle\le\|q\|_2$ by the Cauchy--Schwarz inequality, and $\|q\|_2\le d^{-1}$ because $0<q\le d^{-1}$. Since $e^{tH_p/2}$ is self-adjoint and $e^{tH_p/2}q=q$, we have
\[
\langle\ind,e^{tH_p}\ind\rangle=\big\|e^{tH_p/2}\ind\big\|_2^2,\qquad
\big\langle e^{tH_p/2}\ind,q\big\rangle=\langle\ind,q\rangle=1 .
\]
By the Cauchy--Schwarz inequality, we have $1\le\|e^{tH_p/2}\ind\|_2\|q\|_2$, which proves the last claim.
\end{proof}

The next lemma compares the decaying parts of two such evolutions whose stationary vectors are close. It is stated on a real Hilbert space, with inner product $\langle\cdot,\cdot\rangle$ and norm $\|\cdot\|$, and its constants do not depend on the space.

\begin{lemma}[Comparison of the decaying parts of two evolutions]\label{lem:hotf-transient}
Let $H_1$ and $H_2$ be bounded self-adjoint operators on a real Hilbert space, and let $u_1,u_2$ be unit vectors with $\langle u_1,u_2\rangle>0$ and $H_1u_1=H_2u_2=0$. Suppose that there exist $d>0$ and $B\ge0$ such that $\|H_1\|,\|H_2\|\le B$ and, for $j=1,2$,
\[
\langle f,H_jf\rangle\le-2d\|f\|^2\qquad\text{for all }f\text{ with }\langle f,u_j\rangle=0 .
\]
Let $a=\|H_1-H_2\|$ and $b=\|u_1-u_2\|$. Then for all $t\ge0$,
\[
\big\|H_1e^{tH_1}-H_2e^{tH_2}\big\|\le20(1+B)^2(a+b)(1+t)e^{-2dt}.
\]
Moreover, let $x$ be a unit vector, let $t\ge0$, and suppose that $m_j(t)=\langle x,e^{tH_j}x\rangle$ satisfies $m_j(t)\ge\delta$ for $j=1,2$, for some $\delta>0$. Then
\[
\Big\|\frac{H_1e^{tH_1}x}{m_1(t)}-\frac{H_2e^{tH_2}x}{m_2(t)}\Big\|\le\Big(\frac{20(1+B)^2(a+b)}\delta+\frac{Ba}{\delta^2}\Big)(1+t)e^{-2dt}.
\]
\end{lemma}

\begin{proof}
The proof of the bounds on the exponential in \cref{lem:hotf-energy} uses only that the operator is bounded and self-adjoint, that it annihilates a given vector, and the inequality on the orthogonal complement of that vector. The same argument applies to $H_1$ and $H_2$. For $j=1,2$ and $t\ge0$, we obtain that $e^{tH_j}$ is a contraction, that $\|e^{tH_j}f\|\le e^{-2dt}\|f\|$ whenever $\langle f,u_j\rangle=0$, and that $\|H_je^{tH_j}\|\le Be^{-2dt}$.

We begin by rotating $u_1$ onto $u_2$. Let $\alpha=\langle u_1,u_2\rangle\in(0,1]$. If $u_1=u_2$, let $U=I$. Otherwise, $\alpha<1$, and we let $\beta=(1-\alpha^2)^{1/2}>0$ and $w=\beta^{-1}(u_2-\alpha u_1)$, which is a unit vector orthogonal to $u_1$. We define $U$ by
\[
Uu_1=\alpha u_1+\beta w=u_2,\qquad Uw=-\beta u_1+\alpha w,
\]
and $Uf=f$ for $f$ orthogonal to $u_1$ and $w$. Then $U$ is orthogonal, that is, $U^*=U^{-1}$. On the span of $u_1$ and $w$, we have $(U-I)^*(U-I)=2(1-\alpha)I$, and $U-I$ vanishes on the orthogonal complement of this span. This implies that
\[
\|U-I\|=\|U^{-1}-I\|=\sqrt{2(1-\alpha)}=\|u_1-u_2\|\le2b .
\]
This is the case of one-dimensional subspaces of the classical construction of a unitary operator that maps one projection onto a nearby one \cite[Chapter~I, Section~6.8, Theorem~6.32]{Kato1995}; we use only the explicit bound above.

Let $\tilde H_1=UH_1U^{-1}$. Then $\tilde H_1$ is self-adjoint, $\|\tilde H_1\|\le B$, and $\tilde H_1u_2=UH_1u_1=0$. If $\langle f,u_2\rangle=0$, then $\langle U^{-1}f,u_1\rangle=\langle f,Uu_1\rangle=0$, and the inequality for $H_1$ implies that $\langle f,\tilde H_1f\rangle=\langle U^{-1}f,H_1U^{-1}f\rangle\le-2d\|f\|^2$. We have shown that $\tilde H_1$ satisfies the hypotheses imposed on $H_2$, with the same vector $u_2$. From the identity $\tilde H_1-H_1=(U-I)H_1U^{-1}+H_1(U^{-1}-I)$, we find
\[
\|\tilde H_1-H_1\|\le4Bb,\qquad\|\tilde H_1-H_2\|\le a+4Bb .
\]

Next, we compare $\tilde H_1$ with $H_2$, which annihilate the same vector $u_2$. The operator $\tilde H_1-H_2$ maps every vector into the orthogonal complement of $u_2$, since $\langle(\tilde H_1-H_2)f,u_2\rangle=\langle f,(\tilde H_1-H_2)u_2\rangle=0$. Let $\langle f,u_2\rangle=0$. Differentiating $s\mapsto e^{(t-s)H_2}e^{s\tilde H_1}f$ and integrating over $[0,t]$, we obtain the variation of constants formula \cite[Chapter~III, Corollary~1.7]{EngelNagel2000}
\[
\big(e^{t\tilde H_1}-e^{tH_2}\big)f=\int_0^te^{(t-s)H_2}\big(\tilde H_1-H_2\big)e^{s\tilde H_1}f\,ds .
\]
The integrand is continuous in $s$. The vector $e^{s\tilde H_1}f$ is orthogonal to $u_2$ and has norm at most $e^{-2ds}\|f\|$, and $(\tilde H_1-H_2)e^{s\tilde H_1}f$ is orthogonal to $u_2$. The integrand has norm at most $e^{-2d(t-s)}\|\tilde H_1-H_2\|e^{-2ds}\|f\|$, and we find $\|(e^{t\tilde H_1}-e^{tH_2})f\|\le t\|\tilde H_1-H_2\|e^{-2dt}\|f\|$. Now
\[
\tilde H_1e^{t\tilde H_1}-H_2e^{tH_2}=\big(\tilde H_1-H_2\big)e^{t\tilde H_1}+H_2\big(e^{t\tilde H_1}-e^{tH_2}\big),
\]
and both sides vanish at $u_2$. Applying the bounds above to $f-\langle f,u_2\rangle u_2$, whose norm is at most $\|f\|$, we obtain
\[
\big\|\tilde H_1e^{t\tilde H_1}-H_2e^{tH_2}\big\|\le\|\tilde H_1-H_2\|(1+Bt)e^{-2dt}\le(a+4Bb)(1+Bt)e^{-2dt}.
\]

We now return to $H_1$. By the power series of the exponential, we have $\tilde H_1e^{t\tilde H_1}=UH_1e^{tH_1}U^{-1}$. As above, $\|UXU^{-1}-X\|\le4b\|X\|$ for $X=H_1e^{tH_1}$, whose norm is at most $Be^{-2dt}$. Combining this with the last display, we find
\[
\big\|H_1e^{tH_1}-H_2e^{tH_2}\big\|\le\big(4Bb+(a+4Bb)(1+Bt)\big)e^{-2dt}.
\]
Using $4Bb\le4(1+B)(a+b)$, $a+4Bb\le4(1+B)(a+b)$, and $1+Bt\le(1+B)(1+t)$ bounds the prefactor by $8(1+B)^2(a+b)(1+t)$, and hence by the stated $20(1+B)^2(a+b)(1+t)$.

For the second claim, the variation of constants formula for $H_1$ and $H_2$ on the whole space, together with the contraction bound, gives $\|e^{tH_1}-e^{tH_2}\|\le ta$, which implies that $|m_1(t)-m_2(t)|\le ta$. Let $X_j=H_je^{tH_j}x$, so that $\|X_2\|\le Be^{-2dt}$. We have
\[
\frac{X_1}{m_1(t)}-\frac{X_2}{m_2(t)}=\frac{X_1-X_2}{m_1(t)}+\frac{m_2(t)-m_1(t)}{m_1(t)m_2(t)}\,X_2 ,
\]
and the right side has norm at most $\delta^{-1}\|X_1-X_2\|+\delta^{-2}taBe^{-2dt}$. The first claim and $t\le1+t$ complete the proof.
\end{proof}

\begin{lemma}[Comparison with the continuum evolution]\label{lem:hotf-transfer}
Let $0<c_1<1$. There exists $C_2$ depending only on $c_1$ such that the following holds. Let $c\in(0,c_1]$, $N\ge1$, and $\lambda_1\ge\cdots\ge\lambda_N$, and suppose that $E=\|\ell_N-\gamma\|_\infty\le(1-c_1)^2/4$. Let $A=\diag(c\lambda_i)$, with Lagrange multiplier $z$ and smallest precision $d$, and let $e_i(t)$ and $\cI_N(t)$ be the relative errors and the information of its covariance evolution. Then $|z-(1+c^2)|\le cE$ and $d\ge g/2$. Moreover, let $e_N(t,\cdot)$ be the step function of $(e_i(t))_i$. For all $t\ge0$ with $cEt\le1/4$,
\begin{equation}\label{hp-finite-transfer}
\big\|e_N(t,\cdot)-\eta_t\circ\gamma\big\|_2\le C_2\,cE\,(1+t)\,e^{-2gt}.
\end{equation}
Further, for such $t$,
\begin{equation}\label{eq:hotf-information-transfer}
\begin{gathered}
\Big|\sqrt{2\cI_N(t)}-\Big(N\int\eta_t^2\rho_{\mathrm{sc}}\Big)^{1/2}\Big|\le C_2\,cE\,(1+t)\sqrt N\,e^{-2gt},\\
\max_i|e_i(t)|\le C_2\,cE\,(1+t)+2C_1ce^{-2gt},
\end{gathered}
\end{equation}
with $C_1$ as in \cref{prop:hotf-edge}.
\end{lemma}

\begin{proof}
We first compare the Lagrange multipliers. Let $\Upsilon_N(y)=\int_0^1(y-c\ell_N)^{-1}d\omega$, which is decreasing on $(c\lambda_1,\infty)$, and $\Upsilon(y)=\int_0^1(y-c\gamma)^{-1}d\omega$, which is decreasing on $(2c,\infty)$. Then $\Upsilon_N(z)=1$, and $\Upsilon(1+c^2)=1$ by \eqref{eq:hotf-sc-multiplier}. The inequalities $c\ell_N\le c\gamma+cE$ and $1+c^2>2c$ imply that $\Upsilon_N(1+c^2+cE)\le\Upsilon(1+c^2)=1$, and then $z\le1+c^2+cE$. If $1+c^2-cE\le c\lambda_1$, then $z>c\lambda_1\ge1+c^2-cE$. Otherwise, $c\ell_N\ge c\gamma-cE$ gives $\Upsilon_N(1+c^2-cE)\ge\Upsilon(1+c^2)=1$, and again $z\ge1+c^2-cE$. This proves $|z-(1+c^2)|\le cE$. For small $\omega$, we have $\lambda_1=\ell_N(\omega)\le\gamma(\omega)+E\le2+E$. Together with $z\ge1+c^2-cE$, this gives $d=z-c\lambda_1\ge g-2cE\ge g/2$, where we used $2cE\le(1-c_1)^2/2\le g/2$. Let $p_N(\omega)=z-c\ell_N(\omega)$, the step function of the precisions $p_i$. Then
\begin{equation}\label{eq:hotf-precision-transfer}
|p_N(\omega)-p(\gamma(\omega))|\le|z-(1+c^2)|+c|\ell_N(\omega)-\gamma(\omega)|\le2cE .
\end{equation}

Next, we write the relative errors through the operators of \cref{lem:hotf-energy}. Let $d_0=(1-c_1)^2/2$ and $d_*=g-2cE$. Since $2cE\le(1-c_1)^2/2\le g/2$, we have $d_*\ge g/2\ge d_0$. On $(0,1)$, we have $g\le p\circ\gamma\le(1+c)^2\le4$, and by \eqref{eq:hotf-precision-transfer}, we have $d_*\le p_N\le4+2cE\le5$. Further, $\int_0^1p_N^{-1}\,d\omega=N^{-1}\sum_ip_i^{-1}=1$ by the definition of $z$, and $\int_0^1(p\circ\gamma)^{-1}\,d\omega=\int p^{-1}\rho_{\mathrm{sc}}=1$ by \eqref{eq:hotf-sc-multiplier}. By these bounds, \cref{lem:hotf-energy} applies to $p_N$ and to $p\circ\gamma$, with $d_*$ in place of $d$ and with $s=5$. Let $H_1=H_{p_N}$ and $H_2=H_{p\circ\gamma}$. Since $2c\ell_N=2z-2p_N$ and $2c\gamma=2(1+c^2)-2p\circ\gamma$, the operators of \eqref{hp-linear-system} satisfy $\mathcal L_{\ell_N}f=H_1f+2zf$ and $\mathcal L_\gamma f=H_2f+2(1+c^2)f$ for $f\in L^\infty(0,1)$. The partial sums of the exponential series of $t\mathcal L_{\ell_N}$, applied to $\ind$, converge in $L^\infty(0,1)$ to $M^{\ell_N}_t$. Since the norm of $L^\infty(0,1)$ dominates that of $L^2(0,1)$, they also converge to $M^{\ell_N}_t$ in $L^2(0,1)$, where their limit is $e^{2zt}e^{tH_1}\ind$. Let $h_j(t)=e^{tH_j}\ind$ and $\bar h_j(t)=\langle\ind,h_j(t)\rangle$ for $j=1,2$. By \eqref{hp-linear-system}, we have
\[
M^{\ell_N}_t=e^{2zt}h_1(t),\qquad\bar M^{\ell_N}_t=e^{2zt}\bar h_1(t),\qquad v^{\ell_N}_t=\frac{h_1(t)}{\bar h_1(t)},
\]
and in the same way $v^\gamma_t=h_2(t)/\bar h_2(t)$. By the definition of $H_1$, we have $p_Nh_1(t)=-H_1h_1(t)/2+\bar h_1(t)\ind$, and similarly for $H_2$. Recall from the discussion before \cref{lem:hotf-positive} that $v^{\ell_N}_t$ is the step function of $(v_i(t))_i$, and that $v^\gamma_t=v_t\circ\gamma$. Using also the definition \eqref{eq:hotf-continuum-precision} of $\eta_t$, we find
\[
e_N(t,\cdot)=p_Nv^{\ell_N}_t-\ind=-\frac{H_1e^{tH_1}\ind}{2\bar h_1(t)},\qquad
\eta_t\circ\gamma=(p\circ\gamma)\,v^\gamma_t-\ind=-\frac{H_2e^{tH_2}\ind}{2\bar h_2(t)} .
\]

We now check the hypotheses of \cref{lem:hotf-transient}. Let $q_1=p_N^{-1}$ and $q_2=(p\circ\gamma)^{-1}$, and let $u_j=q_j/\|q_j\|_2$. By \cref{lem:hotf-energy}, the operators $H_j$ are self-adjoint, $\|H_j\|\le12$, $H_ju_j=0$, and $\langle f,H_jf\rangle\le-2d_*\|f\|_2^2$ whenever $\langle f,u_j\rangle=0$. Also $1\le\|q_j\|_2\le d_0^{-1}$, and $\bar h_j(t)\ge\|q_j\|_2^{-2}\ge d_0^2$ for all $t\ge0$. Since $q_1$ and $q_2$ are positive, we have $\langle u_1,u_2\rangle>0$. By \eqref{eq:hotf-precision-transfer},
\[
\|H_1-H_2\|\le2\|p_N-p\circ\gamma\|_\infty\le4cE,\qquad
\|q_1-q_2\|_2\le\Big\|\frac{p\circ\gamma-p_N}{p_N\,(p\circ\gamma)}\Big\|_\infty\le\frac{2cE}{d_0^2} .
\]
Further,
\[
u_1-u_2=\frac{q_1-q_2}{\|q_1\|_2}+\frac{\|q_2\|_2-\|q_1\|_2}{\|q_1\|_2}\,u_2 ,
\]
and the triangle inequality and $\|q_1\|_2\ge1$ give $\|u_1-u_2\|_2\le2\|q_1-q_2\|_2\le4cE/d_0^2$.

We apply \cref{lem:hotf-transient} with $B=12$, with $d_*$ in place of $d$, with $x=\ind$, for which $m_j(t)=\bar h_j(t)$, and with $\delta=d_0^2$. Using the formulas for $e_N(t,\cdot)$ and $\eta_t\circ\gamma$ above, we find
\[
\begin{split}
\big\|e_N(t,\cdot)-\eta_t\circ\gamma\big\|_2&\le\frac12\Big(\frac{20\cdot13^2\cdot4cE\,(1+d_0^{-2})}{d_0^2}+\frac{12\cdot4cE}{d_0^4}\Big)(1+t)e^{-2d_*t}\\
&\le\frac{2^{14}cE}{d_0^4}\,(1+t)\,e^{-2d_*t}.
\end{split}
\]
In the last inequality, we used $d_0\le1/2$. Since $4cEt\le1$, we have $e^{-2d_*t}=e^{-2gt}e^{4cEt}\le e\cdot e^{-2gt}$. This proves \eqref{hp-finite-transfer} for every $C_2\ge2^{14}e\,d_0^{-4}$. The lower bound $d_*=g-2cE$ for the precisions, rather than $g/2$, is what gives the factor $e^{-2gt}$.

Next, note that $2\cI_N(t)=\sum_ie_i(t)^2=N\|e_N(t,\cdot)\|_2^2$ and $\int\eta_t^2\rho_{\mathrm{sc}}=\|\eta_t\circ\gamma\|_2^2$. The first bound in \eqref{eq:hotf-information-transfer} follows from \eqref{hp-finite-transfer} and the triangle inequality in $L^2(0,1)$.

It remains to prove the second bound in \eqref{eq:hotf-information-transfer}. We do not deduce it from \eqref{hp-finite-transfer}, which controls only the norm in $L^2(0,1)$, but from the positivity of the evolution. Equation \eqref{hp-positive-comparison}, with $a=\ell_N$ and $a'=\gamma$, implies that $|v^{\ell_N}_t/v^\gamma_t-1|\le e^{4cEt}-1\le4e\,cEt$, where we used $4cEt\le1$. Further, \eqref{eq:hotf-precision-transfer} and $p\ge g$ give $|p_N/(p\circ\gamma)-1|\le2cE/g\le1/2$. Now
\[
1+e_N(t,\cdot)=p_Nv^{\ell_N}_t=\big(1+\eta_t\circ\gamma\big)\,\frac{p_N}{p\circ\gamma}\,\frac{v^{\ell_N}_t}{v^\gamma_t},
\]
and $|(1+\alpha)(1+\beta)-1|\le|\alpha|+2|\beta|$ for $|\alpha|\le1$. Using $|\eta_t|\le2C_1$ from \cref{prop:hotf-edge}, we find, for every $\omega\in(0,1)$,
\[
|e_N(t,\omega)-\eta_t(\gamma(\omega))|\le(1+2C_1)\Big(\frac{2cE}g+8e\,cEt\Big)\le C_\infty\,cE\,(1+t),
\]
with $C_\infty=(1+2C_1)\max\{2(1-c_1)^{-2},8e\}$. Together with $\sup_\lambda|\eta_t(\lambda)|\le2C_1ce^{-2gt}$ from \cref{prop:hotf-edge}, this gives the second bound in \eqref{eq:hotf-information-transfer} for every $C_2\ge C_\infty$. We take $C_2=\max\{2^{14}e\,d_0^{-4},C_\infty\}$, which depends only on $c_1$.
\end{proof}

The comparison in \cref{lem:hotf-transfer} is made at the actual times $t$, which grow with $N$; no limit $N\to\infty$ at fixed time is interchanged with the limit $t\to\infty$. At the times $t=T_N+u/g$ of \cref{hp-fixed-profile}, the information is of order one, and $\sqrt N\,e^{-2gt}$ is of order $(\log N)^{3/4}$. The first error in \eqref{eq:hotf-information-transfer} is then $O(E(\log N)^{7/4})$, and the second is $O(E\log N)+o(1)$, with constants depending on $c$ and $u$. Without the factor $e^{-2gt}$, the first error would be of order $\sqrt N\,E\log N$. For the GOE, at every fixed confidence we have $E\le(C+7)N^{-5/12}$ on the event $F_C$ for $N$ large, by \cref{lem:hotf-grid}. The argument in \cref{sec:hotf-proof} uses the eigenvalues only through this bound, and it applies on any event on which $\|\ell_N-\gamma\|_\infty\le E_N$, for a deterministic sequence $E_N$ with $E_N(\log N)^{7/4}\to0$.

\section{Proof of the main result}\label{sec:hotf-proof}

Fix $c\in(0,1)$, a compact set $K\subset\R$, and $\eta>0$. Choose $C\ge1$ using \cref{sp-goe-rigidity} so that $\PP(F_C)\ge1-\eta$ for all sufficiently large $N$. All constants below depend only on $c$, $K$ and $C$, and they are chosen before $N\to\infty$. All estimates on $F_C$ below are deterministic consequences of the bounds of \cref{lem:hotf-grid}. Let $E_N=(C+7)N^{-5/12}$ and $t_N(u)=T_N+u/g$ for $u\in K$. Since $T_N\sim\log N/(4g)$, for $N$ large we have $1\le t_N(u)\le\log N/(2g)$ for all $u\in K$.

\paragraph{Step 1: the information.}
On $F_C$, we have $\|\ell_N-\gamma\|_\infty\le E_N$ by \cref{lem:hotf-grid}, and for $N$ large, $E_N\le(1-c)^2/4$ and $cE_Nt_N(u)\le1/4$. By the definition \eqref{hp-fixed-center} of $T_N$, we have $\sqrt N\,e^{-2gt_N(u)}=A_c^{-1/2}(\log N)^{3/4}e^{-2u}$. Let $U=\sup\bigl(\{0\}\cup\{|u|:u\in K\}\bigr)$. We apply the first bound in \eqref{eq:hotf-information-transfer} with $c_1=c$, and use $1+t_N(u)\le(1+(2g)^{-1})\log N$ for $N\ge3$. We find
\[
\sup_{u\in K}\Big|\sqrt{2\cI_N(t_N(u))}-\Big(N\int\eta_{t_N(u)}^2\rho_{\mathrm{sc}}\Big)^{1/2}\Big|\le C_2c\big(1+(2g)^{-1}\big)A_c^{-1/2}e^{2U}\,E_N(\log N)^{7/4},
\]
which tends to zero, because $E_N=(C+7)N^{-5/12}$. Next, we evaluate the integral with \cref{prop:hotf-edge}, again with $c_1=c$. We have
\[
4gt_N(u)=\log N-\frac32\log\log N+\log A_c+4u,\qquad Ne^{-4gt_N(u)}=\frac{(\log N)^{3/2}e^{-4u}}{A_c}.
\]
In particular, $4gt_N(u)/\log N\to1$ uniformly in $u\in K$, and $t_N(u)^{-3/2}=(4g)^{3/2}(\log N)^{-3/2}(1+o(1))$. Using \eqref{hp-continuum-information}, we find
\[
\begin{split}
\frac N2\int\eta_{t_N(u)}^2\rho_{\mathrm{sc}}&=\frac N2K_ct_N(u)^{-3/2}e^{-4gt_N(u)}\big(1+o(1)\big)\\
&=\frac{K_c(4g)^{3/2}}{2A_c}\,e^{-4u}\big(1+o(1)\big)=e^{-4u}\big(1+o(1)\big),
\end{split}
\]
uniformly in $u\in K$, where in the last step we used $A_c=4K_cg^{3/2}$. Combining the two displays, we conclude that, on $F_C$,
\begin{equation}\label{eq:hotf-info-limit}
\sup_{u\in K}\big|\cI_N(t_N(u))-e^{-4u}\big|\to0,\qquad \sup_{u\in K}\max_i|e_i(t_N(u))|\to0,
\end{equation}
where the second limit follows from the second, maximum-coordinate bound in \eqref{eq:hotf-information-transfer}, since $E_N\log N\to0$ and $e^{-2gt_N(u)}\to0$ uniformly in $u\in K$.

\paragraph{Step 2: the Bingham comparison law and the Gibbs measure.}
We have $\pi_{N,c}=\mu_q$ and $\mu_t=\mu_{v(t)}$, with $\sum_iq_i=\sum_iv_i(t)=N$ and $v_i(t)=q_i(1+e_i(t))$. Recall from \cref{lem:hotf-transfer} that $d_N\ge g/2$, that is, $\max_iq_i\le2/g$. Together with $\sum_iq_i^2\ge N^{-1}(\sum_iq_i)^2=N$, this gives
\[
\eta_q=\frac{\max_iq_i}{(2\sum_iq_i^2)^{1/2}}\le\frac2{g\sqrt{2N}} .
\]
Combining \eqref{eq:hotf-info-limit} with \cref{lem:hotf-lan-uniform}, we have $\sup_{u\in K}|\|\mu_{t_N(u)}-\pi_{N,c}\|_{\TV}-\mathcal G(\cI_N(t_N(u)))|\to0$ on $F_C$. Further, \eqref{eq:hotf-G-lipschitz} and \eqref{eq:hotf-info-limit} imply that $\mathcal G(\cI_N(t_N(u)))\to\mathcal G(e^{-4u})=\Psi(u)$ uniformly in $u\in K$. We conclude that
\[
\sup_{u\in K}\big|\|\mu_{t_N(u)}-\pi_{N,c}\|_{\TV}-\Psi(u)\big|\to0\qquad\text{on }F_C .
\]

\paragraph{Step 3: the time-$t$ law.}
On $F_C$, we have $\|cW_N\|\le3c\le3$ and $d_N\ge g/2$, so that $Nd_N^2\ge Ng^2/4\ge C_{\mathrm w}(3)$ for $N$ large, where $C_{\mathrm w}$ is the constant of \eqref{ht-weighted-bridge-dimension-condition}. Then \cref{ht-bingham-bridge}, with $\Lambda=3$, implies that for all $t\ge0$,
\[
\|\nu_NP_t-\mu_t\|_{\TV}\le C_3d_N^{-2}e^{-d_Nt/2}\le4C_3g^{-2}e^{-gt/4},
\]
where $C_3$ is the constant $C_\Lambda$ of \eqref{ht-bingham-bridge-bound} with $\Lambda=3$. This tends to zero uniformly in $u\in K$, because $t_N(u)\ge T_N-U/g\to\infty$. By the triangle inequality and Step~2, we conclude that $\sup_{u\in K}|D_N(t_N(u))-\Psi(u)|\to0$ on $F_C$.

\paragraph{Step 4: conclusion.}
Every bound in Steps 1--3 is deterministic on $F_C$ and holds for $N$ larger than a constant depending on $c$, $K$ and $C$. Thus, for every $\varepsilon>0$, the limsup of the probability that $\sup_{u\in K}|D_N(T_N+u/g)-\Psi(u)|>\varepsilon$ is at most $\eta$. Sending $\eta\downarrow0$, we obtain $\sup_{u\in K}|D_N(T_N+u/g)-\Psi(u)|\to0$ in probability. Because $gT_N\to\infty$, the distance $D_N$ has cutoff profile $\Psi$ with center $T_N$ and window $1/g$ in the sense of \cref{def:model-cutoff}. By \cref{cot-profile} and \cref{cor:model-profile-cutoff}, we have $g(t_N(\eps)-T_N)\to\Psi^{-1}(\eps)=u_\eps$ in probability for each $\eps\in(0,1)$, and there is cutoff. Finally, $t_N(\eps)/\log N\to(4g)^{-1}$ in probability, because $T_N/\log N\to(4g)^{-1}$.

For finitely many values $c\in(0,1)$, the event $F_C$ does not depend on $c$, and on $F_C$ the bounds above hold for all of them once $N$ exceeds the largest of the corresponding thresholds. This proves the simultaneous statement and completes the proof.

\chapter{Approach to the critical temperature from above}\label{sec:hot-meso}

In this section, we prove \cref{thm:intro-main}(3). Let $c_N=1-\delta_N$, where $\delta_N\to0$ and $M_N=N\delta_N^3\to\infty$. \Cref{mgf-all-mesoscopic-profile} below states that $D_N$ has the cutoff profile $\Psi$ with window $\delta_N^{-2}$ and center
\[
T_N=\frac{\log M_N-\frac32\log\log M_N+\log B_{c_N}}{4\delta_N^2},\qquad B_c=\frac{\sqrt c}{4\sqrt\pi\,(1+c)^2}.
\]
No condition is imposed on the rate at which $M_N$ tends to infinity.

The proof compares the time-$t$ law $\nu_NP_t$ with the Bingham comparison law $\mu_t$ of \cref{sec:heat}, and it has two independent parts. The first part concerns only Gaussian laws conditioned on $S_N$. Both $\mu_t$ and $\pi_{N,c_N}$ are laws of this kind, and by \cref{gp-pinned-lan-quantitative-third} the distance between them is close to $2\Phi(\sqrt{\cI_N(t)}/2)-1$, where $\cI_N(t)$ is the information of the covariance evolution (\cref{def:model-information}). Recall from \cref{mc-exact-info} that $\cI_N(t)$ is determined by the mean $\bar h$ of the heat vector and by its second derivative. In \cref{sec:hotm-information}, we compute $\bar h$ and $\bar h''$ at times of order $\delta_N^{-2}\log M_N$. At such times only the precisions within a distance of order $\delta_N^2/\log M_N$ of the smallest precision matter. We describe them through a rescaled spectral measure (\cref{mc-measure-theorem}). This gives the asymptotics of $\cI_N$ (\cref{mc-information}) and the profile of $\mu_t$ (\cref{mc-proxy-profile}). The second part, in \cref{sec:hotm-comparison}, is deterministic. For a matrix whose precisions near the smallest precision $d$ are spaced like the eigenvalues of the GOE near the edge, \cref{mgf-global-bridge} bounds $\|\nu_NP_t-\mu_t\|_{\TV}$ by $Ce^{-(d-2/N)t}$ for $t\le C_Td^{-1}\log M$, where $M=Nd^{3/2}$. The constant $C$ does not depend on $N$ or $d$, and the bound holds as soon as $M$ exceeds a fixed threshold. We combine the two parts in \cref{sec:hotm-proof}.

We use the following earlier results. From \cref{sec:model}, we use the properties of $\Psi$ (\cref{cot-profile}), \cref{lem:model-localization}, and \cref{cor:model-profile-cutoff}; from \cref{sec:spectral}, \cref{sp-canonical-saddle,sp-raw-gap-resolvent,sp-fixed-confidence-geometry,mc-raw-edge-measure}; and from \cref{sec:conditioning,sec:likelihood}, \cref{prop:cond-bingham,gp-pinned-lan-quantitative-third}. From \cref{sec:heat}, we use the covariance evolution together with \cref{hi3-finite-heat,hi3-information-envelopes,iw-all-time-heat,mc-exact-info,pr-real-measure-transfer}; from \cref{sec:comparison}, \cref{ht-forward-defect,pc-centered-defect-transfer,rp-general-flux}; and from \cref{sec:process}, \cref{hfk-pointwise-fk,iw-chemical-occupation,iw-early-pin-simultaneous-centers,hmr-main}. \Cref{mgf-global-bridge} is used again in \cref{sec:outer-hot}, where $M$ stays fixed while $N\to\infty$, and its statement is therefore nonasymptotic.

\section{Setting and main result}\label{sec:hotm-setting}

\paragraph{The covariance evolution.}
Let $A$ be a real symmetric $N\times N$ matrix with precisions $p_1\le\cdots\le p_N$ and Lagrange multiplier $z$ (\cref{def:model-multiplier}). Recall that $q_i=1/p_i$, $\sum_iq_i=N$, and $d=p_1$. We work in the eigencoordinates of $A$. As in \cref{sec:heat}, we let
\[
H=-2\diag(p_1,\dots,p_N)+\frac2N\ind\ind^\T,\qquad h(t)=e^{tH}\ind,\qquad \bar h(t)=\frac1N\sum_{i=1}^Nh_i(t),
\]
so that $h_i'(t)=-2p_ih_i(t)+2\bar h(t)$. The variances of the covariance evolution of $A$ are $v_i(t)=h_i(t)/\bar h(t)$, and the Bingham comparison law at time $t$ is $\mu_t=\mu_{v(t)}$, the Gaussian law with variances $v_i(t)$ conditioned on $S_N$ (\cref{prop:cond-bingham}). We have $v_i(0)=1$ and $\mu_0=\nu_N$. The numbers $v_i(t)$ are the variances of the unconditioned Gaussian vector in the definition of $\mu_t$; they need not equal the second moments of $\mu_t$ or those of $\nu_NP_t$. Recall the relative errors and, from \cref{def:model-information}, the information $\cI(t)=\cI(q,v(t))$:
\[
e_i(t)=\frac{v_i(t)}{q_i}-1=p_iv_i(t)-1,\qquad \cI(t)=\frac12\sum_{i=1}^Ne_i(t)^2 .
\]

The matrix $H$ is negative semidefinite, its kernel is spanned by $q=(q_1,\dots,q_N)$, and $-H\ge2d$ on the orthogonal complement of $q$ (the second part of \cref{lem:heat-algebra}). Let $\vartheta=N/\sum_iq_i^2$. We let $\rho$ be the positive measure on $[2d,\infty)$ such that
\begin{equation}\label{eq:hotm-spectral}
\frac1N\ind^\T g(-H)\ind=\vartheta\,g(0)+\int g(x)\,\rho(\dd x)
\end{equation}
for every function $g$ on the spectrum of $-H$; this is the measure $\rho$ of \cref{lem:heat-algebra}. In other words, $\vartheta\delta_0+\rho$ is the spectral measure of $-H$ at the unit vector $N^{-1/2}\ind$, and $\vartheta=(\ind^\T q)^2/(N|q|^2)$ is the mass of its atom at zero. The choice $g(x)=e^{-tx}$ gives
\begin{equation}\label{eq:hotm-U}
\bar h(t)=\vartheta+\int_{[2d,\infty)}e^{-tx}\,\rho(\dd x),\qquad \rho([2d,\infty))=1-\vartheta,
\end{equation}
which is \eqref{mc-positive-measure}, and by \cref{mc-exact-info} we have
\begin{equation}\label{eq:hotm-info}
\cI(t)=\frac{N\,\bar h''(2t)}{8\,\bar h(t)^2}\qquad(t\ge0).
\end{equation}
When $A=c_NW_N$, we write $d_N$, $\vartheta_N$, $\rho_N$, and $\cI_N$ for these quantities.

\paragraph{The regime.}
In \cref{sec:hotm-setting,sec:hotm-information,sec:hotm-proof}, we assume that
\begin{equation}\label{eq:hotm-regime}
c_N=1-\delta_N,\qquad 0<\delta_N<1,\qquad \delta_N\to0,\qquad M_N=N\delta_N^3\to\infty,
\end{equation}
where the sequence $\delta_N$ is deterministic and need not be monotone. We write $\ell_N=\log(2+M_N)$. The matrix is $A=c_NW_N$, its precisions are $p_i=z_N-c_N\lambda_i$, and we set
\[
\gamma_i=p_i-d_N=c_N(\lambda_1-\lambda_i)\qquad(1\le i\le N).
\]
We have $\gamma_1=0$, and almost surely $\gamma_i>0$ for $i\ge2$. Probabilities refer to $W_N$, and $o_\PP$ and $O_\PP$ are as in \cref{sec:model-quantifiers}.

\paragraph{The main result.}
The following theorem is \cref{thm:intro-main}(3). Recall the profile $\Psi(u)=2\Phi(e^{-2u}/2)-1$ from \eqref{hp-universal-profile}.

\begin{theorem}[Profile for the approach from above]\label{mgf-all-mesoscopic-profile}
Assume \eqref{eq:hotm-regime}. For $N$ so large that $M_N>e$, define
\begin{equation}\label{mc-profile-center}
B_c=\frac{\sqrt c}{4\sqrt\pi\,(1+c)^2},\qquad
T_N=\frac{\log M_N-\frac32\log\log M_N+\log B_{c_N}}{4\delta_N^2},\qquad
T_N(u)=T_N+\frac u{\delta_N^2}.
\end{equation}
Then for every $u_0>0$,
\begin{equation}\label{mgf-actual-profile-convergence}
\sup_{|u|\le u_0}\big|D_N\big(T_N(u)\big)-\Psi(u)\big|\longrightarrow0
\end{equation}
in probability. For every $\eps\in(0,1)$,
\begin{equation}\label{mgf-accuracy-offsets}
\delta_N^2\big(t_N(\eps)-T_N\big)\longrightarrow-\frac12\log\Big[2\,\Phi^{-1}\Big(\frac{1+\eps}2\Big)\Big]=\Psi^{-1}(\eps)
\end{equation}
in probability. Further, $4\delta_N^2T_N/\log M_N\to1$, and $D_N$ has cutoff profile $\Psi$ with center $T_N$ and window $\delta_N^{-2}$ in the sense of \cref{def:model-cutoff}; in particular, there is cutoff.
\end{theorem}

The numbers $T_N$ and $\delta_N^{-2}$ are deterministic. As $\delta_N^2T_N\to\infty$, all the times $T_N(u)$ with $|u|\le u_0$ are positive for large $N$. The comparison of $T_N$ with the center at fixed temperature is discussed in \cref{sec:intro-discussion}.

\paragraph{Spectral inputs.}
We use the following consequences of \cref{sec:spectral}. Recall from \eqref{sp-log-precise-saddle} in \cref{sp-canonical-saddle} that
\begin{equation}\label{mc-canonical-input}
\ell_N\,\Big|\frac{d_N}{\delta_N^2}-1\Big|\longrightarrow0,\qquad
\ell_N\,\Big|\frac{1-c_N^2}N\sum_{i=1}^Nq_i^2-1\Big|\longrightarrow0
\end{equation}
in probability. As $1-c_N^2=\delta_N(2-\delta_N)$ and $\vartheta_N=N/\sum_iq_i^2$, we obtain
\begin{equation}\label{eq:hotm-canonical-consequences}
\frac{d_N}{\delta_N^2}\to1,\qquad \frac{Nd_N^{3/2}}{M_N}\to1,\qquad \frac{\vartheta_N}{\sqrt{d_N}}\to2
\end{equation}
in probability. By the third and fourth parts of \cref{sp-raw-gap-resolvent}, we have
\begin{equation}\label{mc-raw-trace}
\frac1N\sum_{i=2}^N\frac1{\gamma_i}=\frac1{c_N}+\frac{\Xi_N}{c_NN^{1/3}},\qquad
\frac1{\delta_N}\Big(\frac1N\sum_{i=2}^N\frac1{\gamma_i}-1\Big)=\frac1{c_N}+\frac{\Xi_N}{c_NM_N^{1/3}}\longrightarrow1,
\end{equation}
where the limit holds in probability. Here $\Xi_N$ is the regularized sum of inverse gaps of \cref{sp-raw-gap-resolvent}, which is tight; its convergence was proved by Landon and Sosoe \cite[Theorem~6.1]{LandonSosoe2022}.
Finally, by \eqref{sp-indexed-raw-gaps} in \cref{sp-fixed-confidence-geometry}, and since $1/2\le c_N\le1$ for large $N$, for every $\eta\in(0,1)$ there exist a constant $K_\eta\ge1$ and events $\mathcal \mathsf G^\eta$ with $\liminf_N\PP(\mathcal \mathsf G^\eta)\ge1-\eta$ on which
\begin{equation}\label{mc-indexed-input}
K_\eta^{-1}\Big(\frac{i-1}N\Big)^{2/3}\le\gamma_i\le K_\eta\Big(\frac{i-1}N\Big)^{2/3}\qquad(2\le i\le N).
\end{equation}
The constant $K_\eta$ depends on $\eta$. As in \cref{sec:model-quantifiers}, we take $N\to\infty$ at fixed $\eta$ and remove the localization at the end with \cref{lem:model-localization}.

\paragraph{Deterministic inputs.}
Two results of \cref{sec:heat,sec:likelihood} about a fixed matrix are used in the following form. Let $K\ge1$, and suppose that $0<d\le1$, $Nd^{3/2}\ge1$, and $K^{-1}((i-1)/N)^{2/3}\le p_i-d\le K((i-1)/N)^{2/3}$ for $2\le i\le N$. By \eqref{hi3-late-coordinate} in \cref{hi3-information-envelopes}, there exists a constant $C_K$, depending only on $K$, such that
\begin{equation}\label{mc-late-input}
|e_i(d^{-1}+s)|\le C_K\,\frac d{p_i}\,(1+ds)\,e^{-2ds}\qquad(s\ge0,\ 1\le i\le N).
\end{equation}
The second input is \cref{gp-pinned-lan-quantitative-third}: there exists a universal constant $\eta_{\mathrm{lik}}>0$, and for every $B<\infty$ a constant $C_B$, with the following property. Let $v,\tilde v$ be variance sequences on $\{1,\dots,N\}$ with $\sum_iv_i=\sum_i\tilde v_i=N$, write $\tilde v_i=v_i(1+\tilde e_i)$, and suppose that $\max_i|\tilde e_i|\le1/4$, $\eta_v\le\eta_{\mathrm{lik}}$, and $I=\frac12\sum_i\tilde e_i^2\le B$. Then
\begin{equation}\label{mc-pin-input}
\Big|\,\|\mu_{\tilde v}-\mu_v\|_{\TV}-\Big(2\Phi\Big(\frac{\sqrt I}2\Big)-1\Big)\Big|\le C_B\Big(\eta_v+\max_i|\tilde e_i|\Big).
\end{equation}
Here $\eta_v=\max_iv_i/(2\sum_jv_j^2)^{1/2}$ is the largest standardized variance of \eqref{gp-standardization}.

\section{The information at a smaller scale}\label{sec:hotm-information}

We now compute the information at times $t$ with $\delta_N^2t\to\infty$. At such a time, the relative error $e_i(t)$ is small unless $p_i-d_N$ is at most of order $1/t$, which is much smaller than $\delta_N^2$. These coordinates correspond to the eigenvalues within a distance of order $1/t$ of $\lambda_1$, and there are of order $Nt^{-3/2}$ of them. Throughout this section, we fix deterministic times $\bar t_N>0$ that satisfy \eqref{mc-time-hypotheses} with $t_N=\bar t_N$, that is,
\[
\delta_N^2\bar t_N\longrightarrow\infty,\qquad \delta_N^2\bar t_N=o\big(M_N^{2/3}\big),
\]
and we set $\bar w_N=d_N\bar t_N$, which is random. Recall from \eqref{mc-scales} that $\bar w_N/(\delta_N^2\bar t_N)\to1$ in probability, that $\bar t_N=o(N^{2/3})$ and $N\bar t_N^{-3/2}\to\infty$, and that $\bar t_N/(N\delta_N)=\delta_N^2\bar t_N/M_N\to0$. In \cref{mc-proxy-profile} below, we take $\bar t_N=T_N$, for which $\delta_N^2\bar t_N\sim\frac14\log M_N$.

\paragraph{Counts at the scale $1/\bar t_N$.}
The eigenvalue counts at this scale are given by \cref{mc-raw-edge-measure}, applied with $t_N=\bar t_N$. Recalling that $c_N(\lambda_1-\lambda_i)=\gamma_i$, we may state it as follows: the positive measures
\begin{equation}\label{eq:hotm-chi}
\omega_N^{\mathrm{gap}}=\frac{\bar t_N^{3/2}}N\sum_{i=1}^N\delta_{\bar t_N\gamma_i}
\end{equation}
on $[0,\infty)$ satisfy, for every continuous function $g$ on $[0,\infty)$ with $\sup_{y\ge0}(1+y)^2|g(y)|<\infty$,
\begin{equation}\label{eq:hotm-chi-limit}
\int g\,\dd\omega_N^{\mathrm{gap}}\longrightarrow\frac1\pi\int_0^\infty g(y)\sqrt y\,\dd y\quad\text{in probability}.
\end{equation}
The atom of $\omega_N^{\mathrm{gap}}$ at zero comes from $i=1$ and has mass $\bar t_N^{3/2}/N$, which tends to zero.

\paragraph{The rescaled transient measure.}
We rescale $\rho_N$ at the same scale. Let $\mathfrak m_N$ be the finite positive measure on $[0,\infty)$ defined by
\begin{equation}\label{mc-nu-definition}
\int g\,\dd\mathfrak m_N=d_N\,\bar t_N^{3/2}\int g\Big(\bar t_N\Big(\frac x2-d_N\Big)\Big)\,\rho_N(\dd x)
\end{equation}
for bounded measurable $g$. It is supported on $[0,\infty)$ because $\rho_N$ is supported on $[2d_N,\infty)$. We substitute $x=2d_N+2y/\bar t_N$ in \eqref{eq:hotm-U}, so that $\bar t_Nx=2\bar w_N+2y$ and $x^2=4d_N^2(1+y/\bar w_N)^2$. We also use $d_N\bar t_N^{3/2}=d_N^{-1/2}\bar w_N^{3/2}$ and $\bar h''(t)=\int x^2e^{-tx}\rho_N(\dd x)$. For every $a>0$, this gives
\begin{equation}\label{eq:hotm-U-measure}
\begin{aligned}
\bar h(a\bar t_N)-\vartheta_N&=\sqrt{d_N}\,\bar w_N^{-3/2}e^{-2a\bar w_N}\int e^{-2ay}\,\mathfrak m_N(\dd y),\\
\bar h''(2a\bar t_N)&=4d_N^{5/2}\,\bar w_N^{-3/2}e^{-4a\bar w_N}\int\Big(1+\frac y{\bar w_N}\Big)^2e^{-4ay}\,\mathfrak m_N(\dd y).
\end{aligned}
\end{equation}
These are exact identities for each $N$.

We say that positive measures $\mathfrak m_N$ on $[0,\infty)$ converge vaguely in probability to $\mathfrak m$ if $\int g\,\dd\mathfrak m_N\to\int g\,\dd\mathfrak m$ in probability for every continuous, compactly supported $g$ on $[0,\infty)$.

\begin{theorem}[The rescaled transient measure]\label{mc-measure-theorem}
Assume \eqref{eq:hotm-regime}, and let $\bar t_N>0$ be deterministic times that satisfy \eqref{mc-time-hypotheses} with $t_N=\bar t_N$. Then, in probability,
\begin{equation}\label{mc-measure-limit}
\mathfrak m_N\longrightarrow\frac{\sqrt y}\pi\,\dd y\quad\text{vaguely},\qquad
\int\frac{\mathfrak m_N(\dd y)}{1+y^2}\longrightarrow\frac1{\sqrt2}.
\end{equation}
Moreover,
\begin{align}
\bar h(\bar t_N)-\vartheta_N&=\frac{\sqrt{d_N}\,\bar w_N^{-3/2}e^{-2\bar w_N}}{4\sqrt{2\pi}}\big(1+o_\PP(1)\big),\label{mc-j-asymptotic}\\
\bar h''(2\bar t_N)&=\frac{d_N^{5/2}\,\bar w_N^{-3/2}e^{-4\bar w_N}}{4\sqrt\pi}\big(1+o_\PP(1)\big).\label{mc-j-derivative}
\end{align}
\end{theorem}

The limit $\pi^{-1}\sqrt y\,\dd y$ is the image of the semicircle density near the edge, $\rho_{\mathrm{sc}}(2-r)\approx\pi^{-1}\sqrt r$, under the rescaling of \eqref{eq:hotm-chi}. We derive \eqref{mc-j-derivative} from the exact formula for $\bar h''$ in \eqref{eq:hotm-U-measure}, and not by differentiating \eqref{mc-j-asymptotic}.

\begin{proof}
The proof has four steps. We first express the transforms $\int(s+y)^{-2}\mathfrak m_N(\dd y)$ through the gaps $\gamma_i$, using an exact identity for the resolvent of $H$ at a negative real argument. We then compute their limits with \eqref{eq:hotm-chi-limit} and \eqref{mc-raw-trace}, identify the limit of $\mathfrak m_N$ with \cref{pr-real-measure-transfer}, and insert the result into \eqref{eq:hotm-U-measure}.

\paragraph{Step 1: a resolvent identity.}
For $\xi\in(-2d_N,0)$, let
\[
\mathsf G(\xi)=\frac1N\sum_{i=1}^N\frac1{p_i+\xi/2},
\]
as in \eqref{eq:heat-GS}; it has no poles on this interval. Such $\xi$ do not lie in $\{0\}\cup[-2p_N,-2d_N]$, and the sixth part of \cref{lem:heat-algebra} gives $\mathsf G(\xi)\ne1$ and
\begin{equation}\label{eq:hotm-resolvent}
\frac{\vartheta_N}\xi+\int\frac{\rho_N(\dd x)}{\xi+x}=\frac{\mathsf G(\xi)}{2\big(1-\mathsf G(\xi)\big)}\qquad(-2d_N<\xi<0).
\end{equation}
For these $\xi$, the left side is $N^{-1}\ind^\T(\xi-H)^{-1}\ind$, a resolvent of the finite matrix $H$ at a negative argument, and not a Laplace transform of $\bar h$.

Both sides of \eqref{eq:hotm-resolvent} are smooth functions of $\xi\in(-2d_N,0)$. Differentiating, and using $\mathsf G'(\xi)=-\frac1{2N}\sum_i(p_i+\xi/2)^{-2}$, we obtain
\begin{equation}\label{eq:hotm-squared-resolvent}
\int\frac{\rho_N(\dd x)}{(\xi+x)^2}=\frac1{4\big(1-\mathsf G(\xi)\big)^2}\,\frac1N\sum_{i=1}^N\frac1{(p_i+\xi/2)^2}-\frac{\vartheta_N}{\xi^2}\qquad(-2d_N<\xi<0).
\end{equation}

\paragraph{Step 2: the squared transforms of $\mathfrak m_N$.}
For $s>0$, write $\mathcal T_N(s)=\int(s+y)^{-2}\mathfrak m_N(\dd y)$, which is finite. Fix $s>0$. On the event $\{\bar w_N>s\}$, whose probability tends to one, we set $\xi_s=-2d_N+2s/\bar t_N$, which lies in $(-2d_N,0)$. Then $p_i+\xi_s/2=\gamma_i+s/\bar t_N$ and $s+\bar t_N(x/2-d_N)=\frac{\bar t_N}2(x+\xi_s)$. Using \eqref{mc-nu-definition} and \eqref{eq:hotm-squared-resolvent}, we find
\begin{equation}\label{mc-real-squared-transform}
\mathcal T_N(s)=\frac{4d_N}{\sqrt{\bar t_N}}\int\frac{\rho_N(\dd x)}{(x+\xi_s)^2}
=\frac{d_N}{\big(1-\mathsf G(\xi_s)\big)^2}\int\frac{\omega_N^{\mathrm{gap}}(\dd y)}{(s+y)^2}-\frac{4d_N\vartheta_N}{\sqrt{\bar t_N}\,\xi_s^2}.
\end{equation}
In the second equality, we used that
\[
\frac1{\sqrt{\bar t_N}}\,\frac1N\sum_{i=1}^N\frac1{(\gamma_i+s/\bar t_N)^2}=\frac{\bar t_N^{3/2}}N\sum_{i=1}^N\frac1{(s+\bar t_N\gamma_i)^2}=\int\frac{\omega_N^{\mathrm{gap}}(\dd y)}{(s+y)^2}.
\]

\paragraph{Step 3: limits of the squared transforms.}
We treat the three factors in \eqref{mc-real-squared-transform} in turn. First, the function $g(y)=(s+y)^{-2}$ satisfies $(1+y)^2g(y)\le\max(1,s^{-2})$, and \eqref{eq:hotm-chi-limit} implies that
\begin{equation}\label{mc-real-raw-square}
\int\frac{\omega_N^{\mathrm{gap}}(\dd y)}{(s+y)^2}\longrightarrow\frac1\pi\int_0^\infty\frac{\sqrt y}{(s+y)^2}\,\dd y=\frac1{2\sqrt s}
\end{equation}
in probability. The value of the integral follows from the substitution $y=sr^2$ and $\int_0^\infty r^2(1+r^2)^{-2}\dd r=\pi/4$.

Second, we show that $(1-\mathsf G(\xi_s))/\delta_N\to-1$ in probability. Separating the term $i=1$, we have
\[
\mathsf G(\xi_s)=\frac{\bar t_N}{Ns}+\frac1N\sum_{i=2}^N\frac1{\gamma_i+s/\bar t_N}.
\]
Fix $\eta\in(0,1)$ and work on $\mathcal \mathsf G^\eta$. The function $\gamma\mapsto b/(\gamma(\gamma+b))$, with $b=s/\bar t_N$, is decreasing on $(0,\infty)$. Using \eqref{mc-indexed-input}, we bound the summand with index $i\ge2$ in the following sum by the value of this function at $K_\eta^{-1}((i-1)/N)^{2/3}$. Comparing this right Riemann sum of a decreasing function with the corresponding integral, we find
\[
\begin{aligned}
0\le\frac1N\sum_{i=2}^N\Big(\frac1{\gamma_i}-\frac1{\gamma_i+b}\Big)
&\le\int_0^1\frac{b\,\dd y}{K_\eta^{-1}y^{2/3}\big(K_\eta^{-1}y^{2/3}+b\big)}\\
&\le\frac32K_\eta^{3/2}\,b\int_0^\infty\frac{r^{-1/2}\,\dd r}{r+b}=\frac{3\pi}2K_\eta^{3/2}\sqrt b .
\end{aligned}
\]
In the second inequality, we substituted $r=K_\eta^{-1}y^{2/3}$ and extended the range of integration. Recall that $\bar t_N/(N\delta_N)=\delta_N^2\bar t_N/M_N$, and note that $\sqrt{s/\bar t_N}/\delta_N=(s/(\delta_N^2\bar t_N))^{1/2}$. We conclude that on $\mathcal \mathsf G^\eta$,
\[
\Big|\frac{\mathsf G(\xi_s)-1}{\delta_N}-\frac1{\delta_N}\Big(\frac1N\sum_{i=2}^N\frac1{\gamma_i}-1\Big)\Big|\le\frac{\delta_N^2\bar t_N}{sM_N}+\frac{3\pi}2K_\eta^{3/2}\Big(\frac s{\delta_N^2\bar t_N}\Big)^{1/2} .
\]
The right side is deterministic and tends to zero by \eqref{mc-time-hypotheses}. Together with \eqref{mc-raw-trace} and \cref{lem:model-localization}, this gives $(\mathsf G(\xi_s)-1)/\delta_N\to1$ in probability. As $d_N/\delta_N^2\to1$ as well, we have
\[
\frac{d_N}{\big(1-\mathsf G(\xi_s)\big)^2}=\frac{d_N/\delta_N^2}{\big((1-\mathsf G(\xi_s))/\delta_N\big)^2}\longrightarrow1
\]
in probability.

Third, on the event $\{\bar w_N\ge2s\}$ we have $|\xi_s|=2d_N(1-s/\bar w_N)\ge d_N$, so that
\[
0\le\frac{4d_N\vartheta_N}{\sqrt{\bar t_N}\,\xi_s^2}\le\frac{4\vartheta_N}{d_N\sqrt{\bar t_N}}=\frac{4\vartheta_N}{\sqrt{d_N}}\,\bar w_N^{-1/2},
\]
which tends to zero in probability by \eqref{eq:hotm-canonical-consequences}, since $\bar w_N\to\infty$. Inserting these three limits into \eqref{mc-real-squared-transform}, we find that for every fixed $s>0$,
\begin{equation}\label{eq:hotm-transform-limit}
\mathcal T_N(s)\longrightarrow\frac1{2\sqrt s}=\int_0^\infty\frac{\mathfrak m(\dd y)}{(s+y)^2}\quad\text{in probability},\qquad \mathfrak m(\dd y)=\frac{\sqrt y}\pi\,\dd y .
\end{equation}

\paragraph{Step 4: identification of the limit.}
The measures $\mathfrak m_N$ and $\mathfrak m$ have finite transforms at $s=1$, and \eqref{eq:hotm-transform-limit} holds for every rational $s\ge1$. \Cref{pr-real-measure-transfer}, in its version for convergence in probability, then implies that $\mathfrak m_N\to\mathfrak m$ vaguely in probability, and that for every continuous $f$ on $[0,1]$,
\begin{equation}\label{eq:hotm-weighted-convergence}
\int\frac{f\big((1+y)^{-1}\big)}{(1+y)^2}\,\mathfrak m_N(\dd y)\longrightarrow\int\frac{f\big((1+y)^{-1}\big)}{(1+y)^2}\,\mathfrak m(\dd y)\quad\text{in probability}.
\end{equation}
The test function $(1+y^2)^{-1}$ has the form in \eqref{eq:hotm-weighted-convergence} with $f(r)=(r^2+(1-r)^2)^{-1}$, which is continuous on $[0,1]$, since $(1+y)^2/(1+y^2)=f((1+y)^{-1})$. This gives the second claim in \eqref{mc-measure-limit}, with the value $\pi^{-1}\int_0^\infty\sqrt y(1+y^2)^{-1}\dd y=1/\sqrt2$. More generally, if $g$ is continuous on $[0,\infty)$ and $(1+y)^2g(y)\to0$ as $y\to\infty$, then $f(r)=r^{-2}g(r^{-1}-1)$ for $r\in(0,1]$ and $f(0)=0$ define a continuous function on $[0,1]$, and by \eqref{eq:hotm-weighted-convergence} we have
\begin{equation}\label{eq:hotm-test-convergence}
\int g\,\dd\mathfrak m_N\longrightarrow\frac1\pi\int_0^\infty g(y)\sqrt y\,\dd y\quad\text{in probability}.
\end{equation}
This applies to $e^{-2y}$ and $e^{-4y}$, and we obtain
\begin{equation}\label{eq:hotm-exponential-tests}
\begin{gathered}
\int e^{-2y}\,\mathfrak m_N(\dd y)\to\frac1\pi\int_0^\infty e^{-2y}\sqrt y\,\dd y=\frac1{4\sqrt{2\pi}},\\
\int e^{-4y}\,\mathfrak m_N(\dd y)\to\frac1\pi\int_0^\infty e^{-4y}\sqrt y\,\dd y=\frac1{16\sqrt\pi}.
\end{gathered}
\end{equation}

The test function in the formula for $\bar h''$ in \eqref{eq:hotm-U-measure} depends on $\bar w_N$. On $\{\bar w_N\ge1\}$, we have $0\le(1+y/\bar w_N)^2-1\le3(y+y^2)/\bar w_N$, which gives
\[
\Big|\int\Big(1+\frac y{\bar w_N}\Big)^2e^{-4y}\,\mathfrak m_N(\dd y)-\int e^{-4y}\,\mathfrak m_N(\dd y)\Big|
\le\frac3{\bar w_N}\sup_{y\ge0}\big((1+y)^2(y+y^2)e^{-4y}\big)\,\mathcal T_N(1).
\]
The right side tends to zero in probability, since $\mathcal T_N(1)\to1/2$ and $\bar w_N\to\infty$. Inserting this and \eqref{eq:hotm-exponential-tests} into \eqref{eq:hotm-U-measure} with $a=1$, we obtain \eqref{mc-j-asymptotic} and \eqref{mc-j-derivative}, since $4\cdot(16\sqrt\pi)^{-1}=(4\sqrt\pi)^{-1}$. This completes the proof.
\end{proof}

\begin{corollary}[Information at a smaller scale]\label{mc-information}
Assume \eqref{eq:hotm-regime}, and let $\bar t_N>0$ be deterministic times that satisfy \eqref{mc-time-hypotheses} with $t_N=\bar t_N$. Then
\begin{equation}\label{mc-information-asymptotic}
\cI_N(\bar t_N)=\frac{Nd_N^{3/2}}{128\sqrt\pi}\,\bar w_N^{-3/2}e^{-4\bar w_N}\big(1+o_\PP(1)\big).
\end{equation}
Moreover, $\max_i|e_i(\bar t_N)|\to0$ in probability, and $\eta_q=\max_iq_i/(2\sum_iq_i^2)^{1/2}=O_\PP(M_N^{-1/2})$.
\end{corollary}

\begin{proof}
By \eqref{mc-j-asymptotic} and $\bar w_N\to\infty$, we have $(\bar h(\bar t_N)-\vartheta_N)/\sqrt{d_N}\to0$ in probability. As $\vartheta_N/\sqrt{d_N}\to2$, we have $\bar h(\bar t_N)=\vartheta_N(1+o_\PP(1))$. Inserting this and \eqref{mc-j-derivative} into \eqref{eq:hotm-info}, we find
\[
\cI_N(\bar t_N)=\frac{N\,d_N^{5/2}\,\bar w_N^{-3/2}e^{-4\bar w_N}}{32\sqrt\pi\,\vartheta_N^2}\big(1+o_\PP(1)\big),
\]
and since $d_N/\vartheta_N^2\to1/4$, this is \eqref{mc-information-asymptotic}.

For the relative errors, fix $\eta\in(0,1)$ and work on the event $\mathcal \mathsf G^\eta\cap\{d_N\le1,\ Nd_N^{3/2}\ge1,\ \bar w_N\ge1\}$, whose probability is at least $1-\eta-o(1)$. On this event, the hypotheses of \eqref{mc-late-input} hold with $K=K_\eta$. Taking $s=\bar t_N-d_N^{-1}\ge0$ in \eqref{mc-late-input}, for which $1+d_Ns=\bar w_N$, and using $d_N\le p_i$, we obtain
\[
\max_i|e_i(\bar t_N)|\le C_{K_\eta}\,e^2\,\bar w_Ne^{-2\bar w_N},
\]
which tends to zero in probability. Removing the localization with \cref{lem:model-localization}, we conclude that $\max_i|e_i(\bar t_N)|\to0$ in probability.

Finally, $\max_iq_i=1/d_N$ and $\sum_iq_i^2=N/\vartheta_N$, so that
\[
\eta_q=\frac1{d_N}\Big(\frac{\vartheta_N}{2N}\Big)^{1/2}=\big(Nd_N^{3/2}\big)^{-1/2}\Big(\frac{\vartheta_N}{2\sqrt{d_N}}\Big)^{1/2}.
\]
The last factor tends to one, and $Nd_N^{3/2}/M_N\to1$, by \eqref{eq:hotm-canonical-consequences}.
\end{proof}

In \eqref{mc-information-asymptotic}, the factor $Nd_N^{3/2}\bar w_N^{-3/2}$ equals $N\bar t_N^{-3/2}$, which is of the order of the number of indices with $\gamma_i\le1/\bar t_N$, and the factor $e^{-4\bar w_N}$ comes from the decay of the relative errors $e_i(t)$ at the rate $2d_N$. The center $T_N$ of \cref{mgf-all-mesoscopic-profile} is the time at which the right side of \eqref{mc-information-asymptotic} is close to one.

\begin{theorem}[The comparison law at the times $T_N(u)$]\label{mc-proxy-profile}
Assume \eqref{eq:hotm-regime}, let $T_N(u)$ be as in \eqref{mc-profile-center}, and let $\mu_t$ be the Bingham comparison law of $c_NW_N$. Then for every $u_0>0$,
\[
\sup_{|u|\le u_0}\Big|\,\big\|\mu_{T_N(u)}-\pi_{N,c_N}\big\|_{\TV}-\Psi(u)\Big|\longrightarrow0\quad\text{in probability}.
\]
\end{theorem}

\begin{proof}
The proof has three steps. We first prove that the information at the times $T_N(u)$ converges to $e^{-4u}$, uniformly in $u$, using one measure $\mathfrak m_N$ for all $u$. We then check the remaining hypotheses of \eqref{mc-pin-input}, and finally we apply it. Fix $u_0>0$, and let $N$ be so large that $M_N>e$ and $T_N(-u_0)>0$.

\paragraph{Step 1: the information.}
Recall that $B_{c_N}\to B_1=1/(16\sqrt\pi)$, so that
\[
\delta_N^2T_N=\frac14\log M_N-\frac38\log\log M_N+\frac14\log B_{c_N}=\frac14\log M_N\,\big(1+o(1)\big).
\]
In particular, $\bar t_N=T_N$ satisfies \eqref{mc-time-hypotheses} with $t_N=T_N$. Let $\mathfrak m_N$ and $\bar w_N=d_NT_N$ be defined with this choice. For $|u|\le u_0$, let $a_N(u)=T_N(u)/T_N=1+u/(\delta_N^2T_N)$. These numbers are deterministic, $\sup_{|u|\le u_0}|a_N(u)-1|\to0$, and $a_N(u)\in[1/2,2]$ for large $N$. Note that $a_N(u)\bar w_N=d_NT_N(u)$. Then the identities \eqref{eq:hotm-U-measure} with $a=a_N(u)$ read
\begin{equation}\label{eq:hotm-uniform-U}
\begin{aligned}
\bar h\big(T_N(u)\big)&=\vartheta_N+\sqrt{d_N}\,\bar w_N^{-3/2}e^{-2d_NT_N(u)}\,\Lambda^{(1)}_N(u),\\
\bar h''\big(2T_N(u)\big)&=4d_N^{5/2}\,\bar w_N^{-3/2}e^{-4d_NT_N(u)}\,\Lambda^{(2)}_N(u),
\end{aligned}
\end{equation}
where
\[
\Lambda^{(1)}_N(u)=\int e^{-2a_N(u)y}\,\mathfrak m_N(\dd y),\qquad
\Lambda^{(2)}_N(u)=\int\Big(1+\frac y{\bar w_N}\Big)^2e^{-4a_N(u)y}\,\mathfrak m_N(\dd y).
\]
The mean value theorem gives $|e^{-2ay}-e^{-2y}|\le2|a-1|ye^{-y}$ and $|e^{-4ay}-e^{-4y}|\le4|a-1|ye^{-2y}$ for $a\ge1/2$ and $y\ge0$, and for $\bar w_N\ge1$ we have $0\le(1+y/\bar w_N)^2-1\le3(y+y^2)/\bar w_N$. Multiplying these bounds by $(1+y)^2$ and integrating against $(1+y)^{-2}\mathfrak m_N(\dd y)$, we find that
\[
\begin{aligned}
&\sup_{|u|\le u_0}\Big|\Lambda^{(1)}_N(u)-\int e^{-2y}\,\dd\mathfrak m_N\Big|+\sup_{|u|\le u_0}\Big|\Lambda^{(2)}_N(u)-\int e^{-4y}\,\dd\mathfrak m_N\Big|\\
&\qquad\le C\Big(\sup_{|u|\le u_0}|a_N(u)-1|+\bar w_N^{-1}\Big)\,\mathcal T_N(1),
\end{aligned}
\]
where $C$ is a numerical constant and $\mathcal T_N(1)=\int(1+y)^{-2}\mathfrak m_N(\dd y)$ as in the proof of \cref{mc-measure-theorem}. The right side tends to zero in probability, because $\mathcal T_N(1)\to1/2$, and \eqref{eq:hotm-exponential-tests} implies that
\begin{equation}\label{eq:hotm-uniform-tests}
\sup_{|u|\le u_0}\Big|\Lambda^{(1)}_N(u)-\frac1{4\sqrt{2\pi}}\Big|\to0,\qquad
\sup_{|u|\le u_0}\Big|\Lambda^{(2)}_N(u)-\frac1{16\sqrt\pi}\Big|\to0
\end{equation}
in probability.

Combining \eqref{eq:hotm-uniform-U} and \eqref{eq:hotm-uniform-tests} with $\sqrt{d_N}/\vartheta_N\to1/2$ and $\bar w_N\to\infty$, we find that $\sup_{|u|\le u_0}|\bar h(T_N(u))/\vartheta_N-1|\to0$ in probability. Inserting \eqref{eq:hotm-uniform-U} into \eqref{eq:hotm-info} and using $d_N/\vartheta_N^2\to1/4$, we find, uniformly for $|u|\le u_0$,
\[
\cI_N\big(T_N(u)\big)=\frac{Nd_N^{3/2}}8\,\bar w_N^{-3/2}e^{-4d_NT_N(u)}\,\Lambda^{(2)}_N(u)\,\big(1+o_\PP(1)\big).
\]
We now replace $d_N$ by $\delta_N^2$ in the exponent. We have $4d_NT_N(u)-4\delta_N^2T_N(u)=(d_N/\delta_N^2-1)(4\delta_N^2T_N+4u)$, and $|4\delta_N^2T_N+4u|\le C\ell_N$ for $|u|\le u_0$. Using \eqref{mc-canonical-input}, we see that the difference is $o_\PP(1)$, uniformly in $|u|\le u_0$. From the definition of $T_N$, we have
\[
e^{-4\delta_N^2T_N(u)}=\frac{(\log M_N)^{3/2}}{M_N\,B_{c_N}}\,e^{-4u}.
\]
Further, $\bar w_N=d_NT_N=\frac14\log M_N\,(1+o_\PP(1))$ and $Nd_N^{3/2}=M_N(1+o_\PP(1))$. Combining these estimates with \eqref{eq:hotm-uniform-tests}, we conclude that uniformly for $|u|\le u_0$,
\[
\begin{aligned}
\cI_N\big(T_N(u)\big)&=\frac{M_N}8\cdot\frac8{(\log M_N)^{3/2}}\cdot\frac{(\log M_N)^{3/2}}{M_N\,B_{c_N}}\,e^{-4u}\cdot\frac1{16\sqrt\pi}\,\big(1+o_\PP(1)\big)\\
&=\frac{e^{-4u}}{16\sqrt\pi\,B_{c_N}}\big(1+o_\PP(1)\big).
\end{aligned}
\]
As $16\sqrt\pi\,B_{c_N}\to1$, this proves
\begin{equation}\label{mc-uniform-information}
\sup_{|u|\le u_0}\big|\cI_N\big(T_N(u)\big)-e^{-4u}\big|\longrightarrow0\quad\text{in probability}.
\end{equation}

\paragraph{Step 2: the relative errors and the largest standardized variance.}
\Cref{mc-information} implies that $\eta_q\to0$ in probability, and $\eta_q$ does not depend on $u$. For the relative errors, fix $\eta\in(0,1)$ and work on $\mathcal \mathsf G^\eta\cap\{d_N\le1,\ Nd_N^{3/2}\ge1,\ d_NT_N(-u_0)\ge1\}$. As in the proof of \cref{mc-information}, \eqref{mc-late-input} yields
\[
\begin{aligned}
\sup_{|u|\le u_0}\max_i\big|e_i\big(T_N(u)\big)\big|&\le C_{K_\eta}e^2\sup_{|u|\le u_0}d_NT_N(u)\,e^{-2d_NT_N(u)}\\
&=C_{K_\eta}e^2\,d_NT_N(-u_0)\,e^{-2d_NT_N(-u_0)},
\end{aligned}
\]
where we used that $r\mapsto re^{-2r}$ is decreasing for $r\ge1/2$. The right side is $o_\PP(1)$, and \cref{lem:model-localization} implies that the supremum over $|u|\le u_0$ of $\max_i|e_i(T_N(u))|$ tends to zero in probability.

\paragraph{Step 3: conclusion.}
Let $B=e^{4u_0}+1$. By Steps 1 and 2, the event that $\eta_q\le\eta_{\mathrm{lik}}$, $\max_i|e_i(T_N(u))|\le1/4$, and $\cI_N(T_N(u))\le B$ for all $|u|\le u_0$ has probability tending to one. On this event we apply \eqref{mc-pin-input} with $v=q$ and $\tilde v=v(T_N(u))$. Both sequences have sum $N$, the relative errors are $\tilde e_i=e_i(T_N(u))$, and $I=\cI_N(T_N(u))$. Recall that $\mu_q=\pi_{N,c_N}$ by \cref{prop:cond-bingham}. Then \eqref{mc-pin-input} gives
\[
\begin{aligned}
&\sup_{|u|\le u_0}\Big|\,\big\|\mu_{T_N(u)}-\pi_{N,c_N}\big\|_{\TV}-\Big(2\Phi\Big(\tfrac12\sqrt{\cI_N(T_N(u))}\Big)-1\Big)\Big|\\
&\qquad\le C_B\Big(\eta_q+\sup_{|u|\le u_0}\max_i\big|e_i\big(T_N(u)\big)\big|\Big),
\end{aligned}
\]
and the right side tends to zero in probability. Finally, $\Phi$ is Lipschitz with constant $(2\pi)^{-1/2}$ and $|\sqrt a-\sqrt b|\le|a-b|^{1/2}$ for $a,b\ge0$, so that
\[
\Big|2\Phi\Big(\tfrac12\sqrt{\cI_N(T_N(u))}\Big)-2\Phi\Big(\tfrac12e^{-2u}\Big)\Big|\le(2\pi)^{-1/2}\big|\cI_N\big(T_N(u)\big)-e^{-4u}\big|^{1/2}.
\]
The supremum over $|u|\le u_0$ of the right side tends to zero in probability, by \eqref{mc-uniform-information}. As $2\Phi(e^{-2u}/2)-1=\Psi(u)$, this completes the proof.
\end{proof}

\section{The time-\texorpdfstring{$t$}{t} law and the Bingham comparison law}\label{sec:hotm-comparison}

In this section, the matrix $A$ is deterministic, and all statements are deterministic. We compare $\nu_NP_t^A$ with the Bingham comparison law $\mu_t$ of $A$ on the whole time interval relevant for the profile. The main result is \cref{mgf-global-bridge}.

\paragraph{Hypotheses and constants.}
Let $A$ be a real symmetric $N\times N$ matrix with precisions $p_1\le\cdots\le p_N$ and Lagrange multiplier $z$, and let $d=p_1$. Fix $K\ge1$ and $d_0\in(0,1)$. We assume that
\begin{equation}\label{eq:hotm-geometry}
0<d\le d_0,\qquad K^{-1}\Big(\frac{i-1}N\Big)^{2/3}\le p_i-d\le K\Big(\frac{i-1}N\Big)^{2/3}\qquad(2\le i\le N),
\end{equation}
and we write
\[
M=Nd^{3/2}.
\]
These are the hypotheses \eqref{hi3-indexed-geometry} of \cref{sec:heat}, together with $d\le d_0$, and they are the hypotheses of the estimates for the unnormalized process in \cref{sec:process}. The largest precision satisfies $p_N\le d_0+K$. Adding a multiple of the identity to $A$ changes neither $L_A$ nor the covariance evolution, and the results below depend on $A$ only through its precisions and its eigenbasis.

We also fix $C_T>0$ and set
\[
T_*=C_T\,d^{-1}\log M,\qquad \bar r=d-\frac2N .
\]
The rate $\bar r$ is the rate in the weighted gradient estimate of \cref{hfk-pointwise-fk}; it is not the rate $r_0$ of \cref{sec:comparison}.
In this section, $C$ denotes a constant that depends only on $K$, $d_0$, and $C_T$, and $M_0$ a threshold with the same dependence; when a constant also depends on a moment order, we say so. Their values may change from line to line. Every statement holds for every $N\ge2$, every matrix $A$ that satisfies \eqref{eq:hotm-geometry} with $M\ge M_0$, and every time in the stated range, with the same constants.

\paragraph{The coefficient differences and the forward equation.}
We use the notation of \cref{sec:hotm-setting} for the covariance evolution of $A$, and let $\zeta(t)=\bar h'(t)/\bar h(t)$. Summing the equations $h_i'=-2p_ih_i+2\bar h$ over $i$, we have $N^{-1}\sum_ip_ih_i=\bar h-\bar h'/2$, and hence $N^{-1}\sum_ip_iv_i(t)=1-\zeta(t)/2$. Writing $\alpha_i=z-p_i$ for the eigenvalues of $A$, the moving multiplier of \cref{sec:heat} is therefore $z(t)=1+N^{-1}\sum_i\alpha_iv_i(t)=z+\zeta(t)/2$. The matrix $C_t=A-B_t$ of \cref{ht-forward-defect}, where $B_t=\diag(b_i(t))$ with $b_i(t)=z(t)-v_i(t)^{-1}$, is diagonal, and its entries are the coefficient differences $C_i(t)=\alpha_i-b_i(t)$. Since $\alpha_i=z-p_i$ and $z(t)=z+\zeta(t)/2$, they satisfy
\begin{equation}\label{eq:hotm-field}
C_i(t)=\frac1{v_i(t)}-p_i-\frac{\zeta(t)}2=\frac{v_i'(t)}{2v_i(t)},\qquad\text{so that}\qquad\sum_{i=1}^NC_i(t)v_i(t)=\frac12\sum_{i=1}^Nv_i'(t)=0.
\end{equation}
For the second expression of $C_i(t)$, note that $v_i'/v_i=h_i'/h_i-\zeta=-2p_i+2/v_i-\zeta$. By \cref{ht-forward-defect}, the forward-equation defect (\cref{def:comp-defect}) of the family $(\mu_t)_{t\ge0}$ is
\[
\begin{gathered}
R_t=-\frac{Q_B(t)Q_C(t)-\mu_t\big(Q_B(t)Q_C(t)\big)}N,\\
Q_B(t)=N-\sum_{i=1}^N\frac{x_i^2}{v_i(t)},\qquad Q_C(t)=\sum_{i=1}^NC_i(t)x_i^2,
\end{gathered}
\]
where we used that $Q_B(t)=x^\T B_tx-N(z(t)-1)$ equals $N-\sum_ix_i^2/v_i(t)$ on $S_N$. In other words,
\begin{equation}\label{eq:hotm-forward}
\partial_t\mu_t=L_A^*\mu_t+R_t\,\mu_t,\qquad \mu_t(R_t)=0,\qquad \mu_0=\nu_N .
\end{equation}

\paragraph{The Poisson equation.}
The law $\mu_t$ is the Gibbs measure $\pi_{B_t}$ of the generator $L_{B_t}$ (\cref{prop:cond-bingham}). By \cref{lem:comp-poisson}, there exists a unique smooth solution $\psi_t$ of
\[
-L_{B_t}\psi_t=R_t,\qquad \mu_t(\psi_t)=0,
\]
and we write $\cE(t)=\mu_t\Gamma(\psi_t)$ for its energy. Recall from \cref{cor:comp-poisson-flux} that for every smooth $g$,
\begin{equation}\label{eq:hotm-flux}
\mu_t(R_tg)=\mu_t\Gamma(\psi_t,g),
\end{equation}
Thus $R_t=-\operatorname{div}_{\mu_t}(\nabla_{S_N}\psi_t)$, where $\operatorname{div}_{\mu_t}j=g_t^{-1}\operatorname{div}_{S_N}(g_tj)$ and $g_t=\dd\mu_t/\dd\nu_N$; its size is measured by $\cE(t)$.

The next lemma restates \cref{rp-general-flux} in terms of a scale $d_*$, which is the square of the parameter $\delta$ there. With $\delta=d_*^{1/2}$, the variance conditions at scale $\delta$ with constants $(c_0,C_0)$ (\cref{def:comp-variance-conditions}) read
\begin{equation}\label{eq:hotm-variance-conditions}
\begin{gathered}
c_0\le v_i\le C_0\,d_*^{-1}\quad(1\le i\le N),\qquad c_0Nd_*^{-1/2}\le\sum_iv_i^2\le C_0Nd_*^{-1/2},\\
\sum_iv_i^3\le C_0Nd_*^{-3/2},\qquad \sum_iv_i^4\le C_0Nd_*^{-5/2},
\end{gathered}
\end{equation}
together with the existence of a set $\mathcal S\subset\{1,\dots,N\}$ with $|\mathcal S|\ge c_0Nd_*^{3/2}$, such that $v_i\ge c_0d_*^{-1}$ for $i\in\mathcal S$ and $\sum_{i\notin\mathcal S}v_i^2\ge c_0\sum_iv_i^2$.

\begin{lemma}[The Poisson equation at a given scale]\label{mgf-general-flux}
Let $0<c_0<1\le C_0$. There exist constants $C_*$ and $M_*^0$, depending only on $c_0$ and $C_0$, with the following property. Let $v$ be a variance sequence on $\{1,\dots,N\}$ with $\sum_iv_i=N$, let $d_*\in(0,1]$ with $M_*=Nd_*^{3/2}\ge M_*^0$, and suppose that $v$ satisfies the variance conditions at scale $d_*^{1/2}$ with constants $(c_0,C_0)$. Let $C_1,\dots,C_N$ be real numbers with $\sum_iC_iv_i=0$, let $Q_B=N-\sum_ix_i^2/v_i$, $Q_C=\sum_iC_ix_i^2$, and $R=-N^{-1}(Q_BQ_C-\mu_v(Q_BQ_C))$, let $\psi$ be the solution of $-L_B\psi=R$ with $\mu_v(\psi)=0$, where $B=-\diag(v_i^{-1})$, and let
\[
I_C=\sum_iC_i^2v_i^2,\qquad J_C=\sum_iC_i^2,\qquad K_C=\sum_iC_i^2v_i .
\]
Then
\[
\mu_v\Gamma(\psi)\le\frac{C_*}{M_*}\Big(K_C+\frac{J_C}{d_*}+d_*I_C\Big).
\]
\end{lemma}

\begin{proof}
This is \cref{rp-general-flux} with $\delta=d_*^{1/2}\in(0,1]$. Indeed, $N\delta^3=M_*$, the conditions \eqref{rp-covariance-hypotheses} and \eqref{eq:comp-soft-set} at scale $\delta$ are \eqref{eq:hotm-variance-conditions} and the conditions on $\mathcal S$, and the bound \eqref{rp-unaligned-energy} is $\frac{C_*}{M_*}(K_C+J_Cd_*^{-1}+d_*I_C)$. The only assumption on the numbers $C_i$ is $\sum_iC_iv_i=0$.
\end{proof}

The proof of \cref{rp-general-flux} uses the lower bound of order $d_*$ on the spectral gap of $L_{B}$ from \cref{ht-many-soft-sharp-gaps}; this is where the set $\mathcal S$ enters. The next lemma turns bounds on the coefficient differences into bounds on the energy $\cE$.

\begin{lemma}[Energy bounds from bounds on the coefficient differences]\label{mgf-field-envelopes}
Assume \eqref{eq:hotm-geometry}. Let $v(t)$, $t\ge0$, be variance sequences with $\sum_iv_i(t)=N$, and let $C_i(t)$ be real numbers with $\sum_iC_i(t)v_i(t)=0$. Suppose that there exist $\Lambda_0\ge1$, $0<c_0<1\le C_0$, and an integer $j\ge0$ such that the following hold.
\begin{enumerate}
\item For $0\le t\le d^{-1}$ and all $i$, $|C_i(t)|\le \Lambda_0(1+t)^{-1}(1+p_it)^{-1}$.
\item For $s\ge0$ and all $i$, $|C_i(d^{-1}+s)|\le \Lambda_0\,d^2p_i^{-1}(1+ds)^je^{-2ds}$.
\item For $t\ge0$ and all $i$, $\Lambda_0^{-1}(1+t)/(1+p_it)\le v_i(t)\le \Lambda_0(1+t)/(1+p_it)$.
\item For $0\le t\le d^{-1}$, the sequence $v(t)$ satisfies the variance conditions at scale $(1+t)^{-1/2}$ with constants $(c_0,C_0)$. For $t\ge d^{-1}$, it satisfies the variance conditions at scale $d^{1/2}$ with the same constants.
\end{enumerate}
For $t\ge0$, let $\psi_t$ be the solution of the Poisson equation of \cref{mgf-general-flux} defined from $v=v(t)$ and $C_i=C_i(t)$, and let $\cE(t)=\mu_{v(t)}\Gamma(\psi_t)$. There exist $C$ and $M_0$, depending only on $K$, $d_0$, $\Lambda_0$, $c_0$, $C_0$, and $j$, such that if $M\ge M_0$, then
\[
\cE(t)\le\frac C{1+t}\quad(0\le t\le d^{-1}),\qquad \cE(d^{-1}+s)\le Cd\,(1+ds)^{2j}e^{-4ds}\quad(s\ge0).
\]
\end{lemma}

\begin{proof}
We first record two sums over the precisions. For every integer $k\ge2$, we claim that
\begin{equation}\label{eq:hotm-indexed-sums}
\sum_{i=1}^N\frac1{(1+p_it)^k}\le C_kN(1+t)^{-3/2}\quad(0\le t\le d^{-1}),\qquad
\sum_{i=1}^N\frac1{p_i^k}\le C_kNd^{3/2-k},
\end{equation}
provided $M\ge2^{3/2}$, where $C_k$ depends only on $K$ and $k$. For the first bound, we note that the summand is decreasing in $p_i$. Using \eqref{eq:hotm-geometry} and comparing a right Riemann sum with an integral, we find for $t>0$ that
\[
\sum_{i=1}^N\frac1{(1+p_it)^k}\le1+N\int_0^\infty\frac{\dd y}{(1+K^{-1}y^{2/3}t)^k}=1+\frac32K^{3/2}\Big(\int_0^\infty\frac{r^{1/2}\,\dd r}{(1+r)^k}\Big)Nt^{-3/2},
\]
where we substituted $r=K^{-1}y^{2/3}t$. The last integral is finite since $k>3/2$. For $t\le1$ the sum is at most $N\le2^{3/2}N(1+t)^{-3/2}$. For $1\le t\le d^{-1}$, we have $t^{-3/2}\le2^{3/2}(1+t)^{-3/2}$, and since $1+t\le2d^{-1}$, also $N(1+t)^{-3/2}\ge2^{-3/2}M\ge1$, which absorbs the term $1$. The second bound follows in the same way from
\[
\sum_{i=1}^N\frac1{p_i^k}\le d^{-k}+N\int_0^\infty\frac{\dd y}{(d+K^{-1}y^{2/3})^k}=d^{-k}+\frac32K^{3/2}\Big(\int_0^\infty\frac{r^{1/2}\,\dd r}{(1+r)^k}\Big)Nd^{3/2-k},
\]
together with $d^{-k}=Nd^{3/2-k}/M$.

Let $0\le t\le d^{-1}$, $d_*=(1+t)^{-1}$, and $M_t=Nd_*^{3/2}=N(1+t)^{-3/2}$. By (i), (iii), and \eqref{eq:hotm-indexed-sums},
\begin{align*}
I_C&\le \Lambda_0^4\sum_i\frac1{(1+p_it)^4}\le CM_t,\\
J_C&\le\frac{\Lambda_0^2}{(1+t)^2}\sum_i\frac1{(1+p_it)^2}\le C(1+t)^{-2}M_t,\\
K_C&\le\frac{\Lambda_0^3}{1+t}\sum_i\frac1{(1+p_it)^3}\le C(1+t)^{-1}M_t,
\end{align*}
where $I_C,J_C,K_C$ are defined from $v(t)$ and $(C_i(t))$ as in \cref{mgf-general-flux}. As $1+t\le2d^{-1}$, we have $M_t\ge2^{-3/2}M$, and $M_t\ge M_*^0$ when $M_0$ is large. Then (iv) and \cref{mgf-general-flux} imply that
\[
\cE(t)\le\frac{C}{M_t}\Big(\frac{M_t}{1+t}+(1+t)\frac{M_t}{(1+t)^2}+\frac{M_t}{1+t}\Big)=\frac{3C}{1+t}.
\]

Let $t=d^{-1}+s$ with $s\ge0$, let $d_*=d$, and write $L_j(s)=(1+ds)^je^{-2ds}$. Using (iii) and $p_it\ge1$, we have $v_i(t)\le \Lambda_0(1+t)/(p_it)\le2\Lambda_0/p_i$. By (ii) and \eqref{eq:hotm-indexed-sums},
\[
\begin{gathered}
I_C\le Cd^4L_j(s)^2\sum_i\frac1{p_i^4}\le CML_j(s)^2,\qquad
J_C\le Cd^4L_j(s)^2\sum_i\frac1{p_i^2}\le Cd^2ML_j(s)^2,\\
K_C\le Cd^4L_j(s)^2\sum_i\frac1{p_i^3}\le CdML_j(s)^2 .
\end{gathered}
\]
With (iv) and \cref{mgf-general-flux} for $M_*=M$, we obtain
\[
\cE(d^{-1}+s)\le\frac CM\big(dM+d^{-1}d^2M+d\,M\big)L_j(s)^2=3Cd\,(1+ds)^{2j}e^{-4ds}.
\]
This completes the proof.
\end{proof}

We now verify the hypotheses of \cref{mgf-field-envelopes} for the covariance evolution.

\begin{lemma}[Coefficient differences along the covariance evolution]\label{mgf-exact-flow-envelopes}
Assume \eqref{eq:hotm-geometry}. There exist $\Lambda_0\ge1$, $0<c_0<1\le C_0$, and $M_0$, depending only on $K$ and $d_0$, such that if $M\ge M_0$, then the variances $v_i(t)$ of the covariance evolution of $A$ and the entries $C_i(t)$ in \eqref{eq:hotm-field} satisfy (i)--(iv) of \cref{mgf-field-envelopes} with $j=1$. Moreover, after enlarging $M_0$, there exists $C$, depending only on $K$ and $d_0$, such that
\begin{equation}\label{eq:hotm-energy}
\cE(t)\le\frac C{1+t}\quad(0\le t\le d^{-1}),\qquad \cE(d^{-1}+s)\le Cd\,(1+ds)^2e^{-4ds}\quad(s\ge0).
\end{equation}
\end{lemma}

\begin{proof}
The proof has five steps: bounds on $\bar h$ and its derivatives, the comparison (iii) of the variances, the bound (i) on the coefficient differences at times $t\le d^{-1}$, the bound (ii) at later times, and the variance conditions (iv). Throughout, $M\ge M_0$, and we write $a(t)=\sqrt d+(1+t)^{-1/2}$. Positive lower-bound constants denoted by $c_*$ depend only on $K$ and $d_0$ and may change from line to line.

\paragraph{Step 1: the function $\bar h$.}
Recall from \cref{iw-all-time-heat} that, for all $t\ge0$ and all $i$,
\begin{equation}\label{eq:hotm-heat-profile}
\bar h(t)\asymp a(t),\qquad h_i(t)\asymp a(t)\,\frac{1+t}{1+p_it},
\end{equation}
where $X\asymp Y$ means $C^{-1}Y\le X\le CY$. Also $\vartheta\asymp\sqrt d$ by \cref{hi3-finite-heat}, and differentiating \eqref{eq:hotm-U}, we have $\bar h^{(n)}(t)=(-1)^n\int x^ne^{-tx}\rho(\dd x)$ for $n\ge1$. For $t\ge1$, we use $x^ne^{-tx}\le(2n/(et))^ne^{-tx/2}$ and $\bar h(t/2)\le C\bar h(t)$, which follows from \eqref{eq:hotm-heat-profile} and $a(t/2)\le\sqrt2\,a(t)$. For $t\le1$, we use that $\rho$ is supported in $[0,\|H\|]$, that $\|H\|\le2p_N+2\le2(d_0+K+1)$, and that $\bar h(t)\ge \bar h(1)\ge c_*$. This gives
\begin{equation}\label{eq:hotm-U-derivatives}
|\bar h^{(n)}(t)|\le C_n(1+t)^{-n}\,\bar h(t)\qquad(t\ge0,\ n=1,2).
\end{equation}
For $t=d^{-1}+s$, we use $e^{-x(d^{-1}+s)}\le e^{-xd^{-1}}e^{-2ds}$ on $[2d,\infty)$ and the previous bound at time $d^{-1}$ to obtain $|\bar h^{(n)}(d^{-1}+s)|\le C_nd^n\bar h(d^{-1}/2)e^{-2ds}\le C_nd^{n+1/2}e^{-2ds}$. Recall that $\zeta=\bar h'/\bar h$. As $\bar h$ is positive and decreasing, we have $\zeta\le0$. By the Cauchy--Schwarz inequality for the measure $\vartheta\delta_0+\rho$, we also have $\bar h''\bar h\ge(\bar h')^2$, that is, $\zeta'\ge0$. Using \eqref{eq:hotm-U-derivatives} and $\bar h\ge\vartheta\ge c_*\sqrt d$, we conclude that
\begin{equation}\label{eq:hotm-zeta}
\begin{gathered}
|\zeta(t)|\le\frac C{1+t},\qquad 0\le\zeta'(t)\le\frac C{(1+t)^2}\qquad(t\ge0),\\
0\le\zeta'(d^{-1}+s)\le Cd^2e^{-2ds}\qquad(s\ge0).
\end{gathered}
\end{equation}

\paragraph{Step 2: the variances.}
The comparison (iii) follows from \eqref{eq:hotm-heat-profile}, since $v_i=h_i/\bar h$. In particular, $c_*\le v_i(t)\le C(1+t)$ for all $t$. For $t\ge d^{-1}$, we have $p_it\ge1$, so that $(1+t)/(1+p_it)$ lies between $1/(2p_i)$ and $2/p_i$; hence $v_i(t)\asymp p_i^{-1}$ and $1+e_i(t)=p_iv_i(t)\ge c_*$.

\paragraph{Step 3: the coefficient differences at times $t\le d^{-1}$.}
Recall from \eqref{eq:hotm-field} that $2C_i(t)=h_i'(t)/h_i(t)-\zeta(t)$. Fix $t\ge1$ and an index $i$ with $p_it\ge1$. For $r\ge0$, let $g(r)=h_i'(r)-\zeta(t)h_i(r)$. Differentiating $h_i'=-2p_ih_i+2\bar h$, we find $g'(r)=-2p_ig(r)+2\bar h(r)(\zeta(r)-\zeta(t))$. Solving this linear equation on $[t/2,t]$ and substituting $r=t-s$, we obtain
\[
h_i'(t)-\zeta(t)h_i(t)=e^{-p_it}g(t/2)+2\int_0^{t/2}e^{-2p_is}\,\bar h(t-s)\big(\zeta(t-s)-\zeta(t)\big)\,\dd s.
\]
We divide by $h_i(t)$. From \eqref{eq:hotm-heat-profile}, we have $h_i(t/2)\le Ch_i(t)$ and, as $1+p_it\le2p_it$, also $\bar h(t/2)\le C\bar h(t)\le Cp_ih_i(t)$. With $|h_i'|\le2p_ih_i+2\bar h$ and \eqref{eq:hotm-zeta}, the first term divided by $h_i(t)$ is at most $C(p_i+t^{-1})e^{-p_it}\le C/(p_it^2)$, where we used $r^2e^{-r}\le C$ and $re^{-r}\le C$ with $r=p_it\ge1$. In the integral, $|\zeta(t-s)-\zeta(t)|\le Cs/t^2$ for $s\le t/2$ by \eqref{eq:hotm-zeta}, and $\bar h(t-s)\le \bar h(t/2)\le Cp_ih_i(t)$. As $\int_0^\infty se^{-2p_is}\dd s=(4p_i^2)^{-1}$, the integral divided by $h_i(t)$ is at most $C/(p_it^2)$. We conclude that
\[
|C_i(t)|\le\frac C{p_it^2}\le\frac{4C}{(1+t)(1+p_it)}\qquad(t\ge1,\ p_it\ge1).
\]
If $t\ge1$ and $p_it<1$, then $2C_i(t)=-2p_i+2\bar h(t)/h_i(t)-\zeta(t)$, where $p_i<t^{-1}$, $\bar h(t)/h_i(t)\le C(1+p_it)/(1+t)\le2C/t$ by \eqref{eq:hotm-heat-profile}, and $|\zeta(t)|\le C/t$. Together, these bounds give $|C_i(t)|\le C/t\le4C(1+t)^{-1}(1+p_it)^{-1}$. If $t<1$, then $|C_i(t)|\le v_i(t)^{-1}+p_i+|\zeta(t)|\le C$, while $(1+t)(1+p_it)\le2(1+d_0+K)$. This proves (i) for $0\le t\le d^{-1}$.

\paragraph{Step 4: the coefficient differences at times $t\ge d^{-1}$.}
Let $t=d^{-1}+s$ with $s\ge0$. The hypotheses of \eqref{mc-late-input} hold by \eqref{eq:hotm-geometry}. Using also $1+e_i(t)\ge c_*$ from Step 2, we find
\begin{equation}\label{eq:hotm-late-precision}
\Big|\frac1{v_i(t)}-p_i\Big|=\frac{p_i|e_i(t)|}{1+e_i(t)}\le Cd\,(1+ds)\,e^{-2ds}.
\end{equation}
Differentiating \eqref{eq:hotm-field} and using $v_i'=2C_iv_i$, we find the linear equation
\[
C_i'(t)=-\frac{2C_i(t)}{v_i(t)}-\frac{\zeta'(t)}2 .
\]
For $0\le s_1\le s_2$, \eqref{eq:hotm-late-precision} implies that $\int_{s_1}^{s_2}2v_i(d^{-1}+r)^{-1}\dd r\ge2p_i(s_2-s_1)-2C\int_0^\infty d(1+dr)e^{-2dr}\dd r=2p_i(s_2-s_1)-\frac32C$. Hence the integrating factor of this equation from $d^{-1}+s_1$ to $d^{-1}+s_2$ is at most $Ce^{-2p_i(s_2-s_1)}$. From (i) at $t=d^{-1}$, we have $|C_i(d^{-1})|\le C(1+d^{-1})^{-1}(1+p_id^{-1})^{-1}\le Cd^2/p_i$. With \eqref{eq:hotm-zeta}, we obtain
\[
\begin{aligned}
|C_i(d^{-1}+s)|&\le C\frac{d^2}{p_i}e^{-2p_is}+C\int_0^se^{-2p_i(s-r)}d^2e^{-2dr}\,\dd r\\
&\le C\frac{d^2}{p_i}e^{-2ds}+Cd^2e^{-2ds}\min\Big\{s,\frac1{2(p_i-d)}\Big\},
\end{aligned}
\]
where the minimum is $s$ if $p_i=d$. In the last step, we wrote $e^{-2p_i(s-r)-2dr}=e^{-2ds}e^{-2(p_i-d)(s-r)}$ and integrated. If $p_i\le2d$, then $d^2s\le2(d^2/p_i)\,ds$. If $p_i>2d$, then $p_i-d>p_i/2$ and $d^2/(2(p_i-d))\le d^2/p_i$. In both cases,
\[
|C_i(d^{-1}+s)|\le C\frac{d^2}{p_i}(1+ds)\,e^{-2ds},
\]
which is (ii) with $j=1$.

\paragraph{Step 5: the variance conditions.}
Let $0\le t\le d^{-1}$, $d_*=(1+t)^{-1}$, and $M_*=N(1+t)^{-3/2}\ge2^{-3/2}M$. We have $c_*\le v_i(t)\le Cd_*^{-1}$ by Step 2, and (iii) and \eqref{eq:hotm-indexed-sums} imply that $\sum_iv_i(t)^k\le C(1+t)^k\sum_i(1+p_it)^{-k}\le CN(1+t)^{k-3/2}$ for $k=2,3,4$; these are the required upper bounds. For the lower bound on $\sum_iv_i^2$ and for the set $\mathcal S$, consider the indices with $i-1\le\epsilon N(1+t)^{-3/2}$, where $\epsilon\in(0,1]$. For such $i$, we have $p_i\le d+K\epsilon^{2/3}(1+t)^{-1}\le(2+K)(1+t)^{-1}$ by \eqref{eq:hotm-geometry} and $d\le2(1+t)^{-1}$, and then $v_i(t)\ge c_*(1+t)$ by (iii). Taking $\epsilon=K^{-3/2}$, we obtain at least $K^{-3/2}M_*$ indices with $v_i(t)\ge c_*(1+t)$, which gives $\sum_iv_i(t)^2\ge c_*N(1+t)^{1/2}$. Let $\mathcal S$ consist of the first $\lceil\epsilon M_*\rceil$ indices, with $\epsilon\le K^{-3/2}$ to be chosen. Then $v_i(t)\ge c_*(1+t)=c_*\,d_*^{-1}$ for $i\in\mathcal S$, and if $\epsilon M_*\ge1$,
\[
\sum_{i\in\mathcal S}v_i(t)^2\le2\epsilon M_*\,C^2(1+t)^2=2\epsilon C^2N(1+t)^{1/2}.
\]
We choose $\epsilon$, depending only on $K$ and $d_0$, so small that the right side is at most half of the lower bound on $\sum_iv_i(t)^2$; then the complement of $\mathcal S$ carries at least half of $\sum_iv_i(t)^2$. The condition $\epsilon M_*\ge1$ holds when $M\ge M_0$.

Let $t\ge d^{-1}$, $d_*=d$, and $M_*=M$. Step 2 and \eqref{eq:hotm-indexed-sums} yield $c_*\le v_i(t)\le C/p_i\le Cd^{-1}$ and $\sum_iv_i(t)^k\le C\sum_ip_i^{-k}\le CNd^{3/2-k}$. The indices with $i-1\le\epsilon M$ satisfy $p_i\le(1+K\epsilon^{2/3})d$, so that $v_i(t)\ge c_*d^{-1}$. The rest of the argument is the same as above. This proves (iv), with constants depending only on $K$ and $d_0$.

Finally, Steps 2--5 and \cref{mgf-field-envelopes} with $j=1$ yield \eqref{eq:hotm-energy}.
\end{proof}

\paragraph{The initial law weighted by $1/\varphi$.}
As in \eqref{eq:comp-vartheta}, let
\[
\varphi(x)=\frac1N\sum_{i=1}^Nq_ix_i^2,\qquad\text{and recall}\qquad \frac1\vartheta=\frac1N\sum_{i=1}^Nq_i^2 ,
\]
which is the value of $\varphi$ at $x_i^2=q_i$. On $S_N$ we have $1/p_N\le\varphi\le1/d$, and computing its tangential gradient, we find
\[
\Gamma(\log\varphi)(x)=\frac4N\Big(\frac{N\sum_iq_i^2x_i^2}{(\sum_iq_ix_i^2)^2}-1\Big)\ge0 .
\]
We write $X=(X_s)_{s\ge0}$ for the diffusion with generator $L_A$, and $\E_x$ and $\E_\mu$ for expectations when $X_0=x$ and when $X_0$ has law $\mu$. The following three estimates are proved in \cref{sec:process} for the unnormalized process $Y$ with quadratic potential coefficients $\rho_i=p_i/2$, the half-precisions. Its normalization $\sqrt NY/|Y|$ is the diffusion $X$ started from $\sqrt NY_0/|Y_0|$, and the quantities below depend only on the path of $X$. For every $\lambda>0$ and $r>0$, there exist $C$ and $M_0$, depending only on $K$, $d_0$, $C_T$, $\lambda$, and $r$, such that if $M\ge M_0$, then for every $u\ge0$,
\begin{align}
\sup_{x\in S_N}\E_x\exp\Big(\lambda\int_0^{T_*}\Gamma(\log\varphi)(X_s)\,\dd s\Big)&\le C,\label{mgf-occupation-input}\\
\E_{\mu_u}\Big[\sup_{0\le s\le T_*}\big(\vartheta\varphi(X_s)\big)^r\Big]&\le C,\label{mgf-maximal-input}\\
\mu_u\Big[\big(\varphi \bar h(u)\big)^r+\big(\varphi \bar h(u)\big)^{-r}\Big]&\le C.\label{mgf-initial-source-input}
\end{align}
The bound \eqref{mgf-occupation-input} is \cref{iw-chemical-occupation}, and \eqref{mgf-maximal-input} is the last bound of \cref{hmr-main}. For \eqref{mgf-initial-source-input}, let $X_0$ have law $\mu_u$ and $Y_i(0)=X_i(0)/\varphi(X_0)^{1/2}$, as in \cref{iw-early-pin-simultaneous-centers}. As $h(0)=\ind$ and $|X_0|^2=N$, we have $\sum_ih_i(0)Y_i(0)^2=N/\varphi(X_0)$. Using \cref{iw-early-pin-simultaneous-centers} at time $0$, we obtain a random variable $C_{\mathrm{init}}\ge1$ with $\E C_{\mathrm{init}}^r\le C_r$ and $C_{\mathrm{init}}^{-1}\le(\varphi(X_0)\bar h(u))^{-1}\le C_{\mathrm{init}}$, which implies \eqref{mgf-initial-source-input}.

The weighted gradient estimate \eqref{eq:hotm-fk} below controls $\varphi\,\Gamma(P_\tau^Af)$ rather than $\Gamma(P_\tau^Af)$. To bound $\mu_u\Gamma(P^A_\tau f)$, we divide by $\varphi$, which replaces the initial law $\mu_u$ by the following law.

\begin{lemma}[The initial law weighted by $1/\varphi$]\label{mgf-weighted-source-transfer}
Assume \eqref{eq:hotm-geometry}. For $u\ge0$, let
\[
Z_u=\mu_u\Big(\frac1{\vartheta\varphi}\Big),\qquad \tilde\mu_u(\dd x)=\frac1{Z_u}\,\frac1{\vartheta\varphi(x)}\,\mu_u(\dd x).
\]
There exist $C$ and $M_0$ such that if $M\ge M_0$, then for every $u\ge0$,
\[
\frac{\bar h(u)}{C\vartheta}\le Z_u\le\frac{C\,\bar h(u)}\vartheta,\qquad \Big\|\frac{\dd\tilde\mu_u}{\dd\mu_u}\Big\|_{L^2(\mu_u)}\le C .
\]
Further, for every $r>0$ and $\lambda>0$, there exist $C_{r,\lambda}$ and $M_0(r,\lambda)$ such that if $M\ge M_0(r,\lambda)$, then for every $u\ge0$,
\[
\E_{\tilde\mu_u}\Big[\sup_{0\le s\le T_*}\big(\vartheta\varphi(X_s)\big)^r\Big]\le C_{r,\lambda},\qquad
\E_{\tilde\mu_u}\exp\Big(\lambda\int_0^{T_*}\Gamma(\log\varphi)(X_s)\,\dd s\Big)\le C_{r,\lambda}.
\]
\end{lemma}

\begin{proof}
We have $Z_u=\vartheta^{-1}\bar h(u)\,\mu_u((\varphi \bar h(u))^{-1})$ and
\[
\frac{\dd\tilde\mu_u}{\dd\mu_u}=\frac{(\varphi \bar h(u))^{-1}}{\mu_u\big((\varphi \bar h(u))^{-1}\big)} .
\]
Using \eqref{mgf-initial-source-input} with $r=1$, we have $\mu_u((\varphi \bar h(u))^{-1})\le C$ and $\mu_u(\varphi \bar h(u))\le C$, and by Jensen's inequality, $\mu_u((\varphi \bar h(u))^{-1})\ge\mu_u(\varphi \bar h(u))^{-1}\ge C^{-1}$. This proves the bounds on $Z_u$. With $r=2$, \eqref{mgf-initial-source-input} implies that the $L^2(\mu_u)$ norm of $\dd\tilde\mu_u/\dd\mu_u$ is at most $C^{1/2}\cdot C$.

Let $\mathcal B\ge0$ be a measurable function of the path $(X_s)_{0\le s\le T_*}$. Conditionally on $X_0$, the law of the path is the same whether $X_0$ has law $\mu_u$ or $\tilde\mu_u$. Using the Cauchy--Schwarz inequality, we find
\[
\E_{\tilde\mu_u}\mathcal B=\E_{\mu_u}\Big[\frac{\dd\tilde\mu_u}{\dd\mu_u}(X_0)\,\mathcal B\Big]\le C\big(\E_{\mu_u}\mathcal B^2\big)^{1/2}.
\]
With $\mathcal B=\sup_{s\le T_*}(\vartheta\varphi(X_s))^r$, the first claim follows from \eqref{mgf-maximal-input} with order $2r$. The second claim holds for every initial law, since \eqref{mgf-occupation-input} is a supremum over initial points.
\end{proof}

We use the weighted gradient estimate of \cref{hfk-pointwise-fk}: for every smooth $g$ on $S_N$, every $x\in S_N$, and every $s\ge0$,
\begin{equation}\label{eq:hotm-fk}
\varphi(x)\,\Gamma(P_s^Ag)(x)\le e^{-2\bar rs}\,\E_x\Big[\exp\Big(2\int_0^s\Gamma(\log\varphi)(X_v)\,\dd v\Big)\varphi(X_s)\,\Gamma(g)(X_s)\Big].
\end{equation}
It follows from the Bochner identity for the Dirichlet form weighted by $\varphi$, in which the curvature term is at least $\bar r$ after a square is completed, together with the Feynman--Kac formula; the term $\Gamma(\log\varphi)$ is what remains of the square. It is controlled along the paths of the diffusion by \eqref{mgf-occupation-input}.

\begin{lemma}[Gradient bounds under the comparison laws]\label{lem:hotm-gradient}
Assume \eqref{eq:hotm-geometry}. There exist $C$ and $M_0$ such that if $M\ge M_0$, then $d/2\le\bar r\le d$, and for every $u\ge0$, every $0<\tau\le T_*$, and every smooth $f:S_N\to[0,1]$,
\begin{equation}\label{mgf-launched-reverse-variance}
\mu_u\Gamma(P_\tau^Af)\le\frac{C\,\bar r\,Z_u}{e^{2\bar r\tau}-1}\le\frac{C\,\bar r\,\bar h(u)}{\vartheta\,(e^{2\bar r\tau}-1)}.
\end{equation}
\end{lemma}

The factor $\bar h(u)$, which is of order $(1+u)^{-1/2}$ for $u\le d^{-1}$, comes from the normalization $Z_u$ of the weighted initial law. In the proof of \cref{mgf-global-bridge}, it makes the contribution of times $u\le d^{-1}$ bounded independently of $d$.

\begin{proof}
Note that $Nd=Md^{-1/2}\ge M$. Then $2/N\le d/2$ when $M\ge4$, and $d/2\le\bar r\le d$. The proof has three steps.

\paragraph{Step 1: integration of \eqref{eq:hotm-fk}.}
Fix $\tau\in(0,T_*]$ and a smooth $f:S_N\to[0,1]$. For $0\le s\le\tau$, we apply \eqref{eq:hotm-fk} to $g=P^A_{\tau-s}f$, multiply by $e^{2\bar rs}$, and integrate over $s\in[0,\tau]$. Since $P_s^AP_{\tau-s}^A=P_\tau^A$, the left side becomes $\varphi(x)\Gamma(P_\tau^Af)(x)(e^{2\bar r\tau}-1)/(2\bar r)$. On the right side, we use $\Gamma(\log\varphi)\ge0$ to bound the exponential by $e^{2\mathcal O_\tau}$ and $\varphi(X_s)$ by $\vartheta^{-1}\varphi^*_\tau$, where
\[
\mathcal O_\tau=\int_0^\tau\Gamma(\log\varphi)(X_v)\,\dd v,\qquad \varphi^*_\tau=\sup_{0\le s\le\tau}\vartheta\varphi(X_s),\qquad \mathcal V_\tau=\int_0^\tau\Gamma\big(P_{\tau-s}^Af\big)(X_s)\,\dd s .
\]
By Tonelli's theorem, we obtain for every $x\in S_N$
\begin{equation}\label{eq:hotm-fk-integrated}
\varphi(x)\,\Gamma(P_\tau^Af)(x)\,\frac{e^{2\bar r\tau}-1}{2\bar r}\le\frac1\vartheta\,\E_x\big[e^{2\mathcal O_\tau}\varphi^*_\tau\,\mathcal V_\tau\big].
\end{equation}

\paragraph{Step 2: the quadratic variation.}
Let $m_s=P_{\tau-s}^Af(X_s)$ for $0\le s\le\tau$. Using Itô's formula and the backward equation $\partial_sP_{\tau-s}^Af=-L_AP_{\tau-s}^Af$, we see that $m$ is a continuous martingale. Its quadratic variation is $[m]_s=2\int_0^s\Gamma(P_{\tau-v}^Af)(X_v)\,\dd v$, because the noise coefficient of the diffusion is $\sqrt2$; see \cite[Chapter~IV, Section~3]{RevuzYor1999}. In particular $[m]_\tau=2\mathcal V_\tau$. As $0\le f\le1$, we have $0\le m_s\le1$ and $\sup_s|m_s-m_0|\le1$, and the Burkholder--Davis--Gundy inequality with exponent $6$ \cite[Chapter~IV, Section~4]{RevuzYor1999} implies that
\begin{equation}\label{eq:hotm-bdg}
\E_x\mathcal V_\tau^3\le C\qquad(x\in S_N),
\end{equation}
where $C$ is a numerical constant. The same bound holds for every initial law.

\paragraph{Step 3: averaging over the initial law.}
We divide \eqref{eq:hotm-fk-integrated} by $\varphi(x)$ and integrate over $x$ with respect to $\mu_u$. By the definition of $\tilde\mu_u$, we have $\int\mu_u(\dd x)\,(\vartheta\varphi(x))^{-1}\E_x[\,\cdot\,]=Z_u\E_{\tilde\mu_u}[\,\cdot\,]$, and hence
\[
\mu_u\Gamma(P_\tau^Af)\,\frac{e^{2\bar r\tau}-1}{2\bar r}\le Z_u\,\E_{\tilde\mu_u}\big[e^{2\mathcal O_\tau}\varphi^*_\tau\mathcal V_\tau\big]
\le Z_u\big(\E_{\tilde\mu_u}e^{6\mathcal O_\tau}\big)^{1/3}\big(\E_{\tilde\mu_u}(\varphi^*_\tau)^3\big)^{1/3}\big(\E_{\tilde\mu_u}\mathcal V_\tau^3\big)^{1/3},
\]
where we used Hölder's inequality with three exponents equal to $3$. The quantities $\mathcal O_\tau$ and $\varphi^*_\tau$ are at most their values at $T_*$, because $\tau\le T_*$. Using \cref{mgf-weighted-source-transfer} with $\lambda=6$ and $r=3$, together with \eqref{eq:hotm-bdg}, we find that the three expectations are bounded by a constant. This proves the first inequality in \eqref{mgf-launched-reverse-variance}, and the second follows from the bound $Z_u\le C\bar h(u)/\vartheta$ of \cref{mgf-weighted-source-transfer}.
\end{proof}

We now prove the main estimate of this section. The constants are chosen in the following order.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Role & Dependence \\
\midrule
$K$, $d_0$, $C_T$ & hypotheses \eqref{eq:hotm-geometry} and time $T_*$ & given \\
$\lambda=6$, $r=3$ & orders in \cref{mgf-weighted-source-transfer} & fixed \\
$M_0$ & threshold for \cref{mgf-exact-flow-envelopes,mgf-weighted-source-transfer,lem:hotm-gradient} & $K$, $d_0$, $C_T$ \\
$C$ & constant in \eqref{mgf-global-bridge-bound} & $K$, $d_0$, $C_T$ \\
$N$, $A$, $t$ & any, with $M\ge M_0$ and $0\le t\le T_*$ & last \\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[{Distance to the Bingham comparison law on $[0,C_Td^{-1}\log M]$}]\label{mgf-global-bridge}
For every $K\ge1$, $d_0\in(0,1)$, and $C_T>0$, there exist constants $C\ge1$ and $M_0\ge4$, depending only on $K$, $d_0$, and $C_T$, with the following property. Let $N\ge2$, and let $A$ be a real symmetric $N\times N$ matrix whose precisions $p_1\le\cdots\le p_N$ satisfy \eqref{eq:hotm-geometry} and $M=Nd^{3/2}\ge M_0$, where $d=p_1$. Let $\mu_t$ be the Bingham comparison law of $A$. Then for $0\le t\le C_Td^{-1}\log M$,
\begin{equation}\label{mgf-global-bridge-bound}
\big\|\nu_NP_t^A-\mu_t\big\|_{\TV}\le\min\big\{1,\,C\,e^{-(d-2/N)t}\big\}.
\end{equation}
\end{theorem}

The bound contains no factor depending on $d$ or on $Nd^2$. At times with $dt\ge\frac18\log M$ and $t\le C_Td^{-1}\log M$, we have $2t/N\le2C_T\log M/(Nd)\le2C_T\log M/M$, and the right side of \eqref{mgf-global-bridge-bound} is at most $Ce^{2C_T}M^{-1/8}$; at $dt=\frac14\log M+O(\log\log M)$ it is $M^{-1/4}(\log M)^{O(1)}$. In both cases it tends to zero as $M\to\infty$, however slowly.

\begin{proof}
We first bound the distance by a Duhamel integral, using part (c) of \cref{pc-centered-defect-transfer}, and then estimate the integral. Let $M\ge M_0$, and let $T_*=C_Td^{-1}\log M$ and $\bar r=d-2/N\in[d/2,d]$ be as above.

\paragraph{Step 1: the Duhamel bound.}
Fix $t\in(0,T_*]$. We apply part (c) of \cref{pc-centered-defect-transfer} to the family $(\mu_u)_{u\ge0}$, whose forward-equation defect is $R_u$ by \eqref{eq:hotm-forward}, and to the semigroup $P^A_t$. By \cref{cor:comp-poisson-flux}, the flux hypothesis \eqref{pc-centered-defect-flux-input} holds with $j_u=\nabla_{S_N}\psi_u$ and with $\mathcal J(u)$ equal to the right side of \eqref{eq:hotm-energy}, that is, $\mathcal J(u)=C(1+u)^{-1}$ for $u\le d^{-1}$ and $\mathcal J(d^{-1}+s)=Cd(1+ds)^2e^{-4ds}$. For the gradient hypothesis, let
\[
\mathcal G(u,\tau)=\frac{C\,\bar r\,\bar h(u)}{\vartheta\,(e^{2\bar r\tau}-1)}\qquad(u,\tau\in(0,t)),
\]
where $C$ is the constant of \cref{lem:hotm-gradient}. For $\tau<t\le T_*$, that lemma states that $\mu_u\Gamma(P^A_\tau f)\le\mathcal G(u,\tau)$ for every smooth $f:S_N\to[0,1]$. Both $\mathcal J$ and $\mathcal G$ are Borel measurable. As $\mu_0=\nu_N$, \eqref{pc-centered-defect-flux-only-bound} gives
\[
\big\|\nu_NP_t^A-\mu_t\big\|_{\TV}\le\int_0^t\sqrt{\mathcal J(u)\,\mathcal G(u,t-u)}\,\dd u .
\]
We have $\mathcal G(u,t-u)=C\bar r\vartheta^{-1}\bar h(u)e^{-2\bar r(t-u)}(1-e^{-2\bar r(t-u)})^{-1}$, which yields
\begin{equation}\label{eq:hotm-duhamel}
\big\|\nu_NP_t^A-\mu_t\big\|_{\TV}\le C\,e^{-\bar rt}\int_0^t\frac{e^{\bar ru}\sqrt{\bar r\vartheta^{-1}\bar h(u)\mathcal J(u)}}{\sqrt{1-e^{-2\bar r(t-u)}}}\,\dd u\qquad(0<t\le T_*).
\end{equation}

\paragraph{Step 2: the numerator.}
We have $\bar r\le d$, $\vartheta^{-1}\le Cd^{-1/2}$ by \cref{hi3-finite-heat}, and $\bar h(u)\le C(\sqrt d+(1+u)^{-1/2})$ by \cref{iw-all-time-heat}. For $0\le u\le d^{-1}$, we have $\sqrt d\le\sqrt2(1+u)^{-1/2}$, $e^{\bar ru}\le e$, and $\mathcal J(u)=C(1+u)^{-1}$. For $u=d^{-1}+s$ with $s\ge0$, we have $\bar h(u)\le C\sqrt d$, $e^{\bar ru}\le e^{1+ds}$, and $\mathcal J(u)=Cd(1+ds)^2e^{-4ds}$. We conclude that
\begin{equation}\label{eq:hotm-numerator}
e^{\bar ru}\sqrt{\bar r\vartheta^{-1}\bar h(u)\mathcal J(u)}\le
\begin{cases}
Cd^{1/4}(1+u)^{-3/4}, & 0\le u\le d^{-1},\\
Cd\,(1+ds)\,e^{-ds}, & u=d^{-1}+s,\ s\ge0.
\end{cases}
\end{equation}
The first line integrates over $[0,d^{-1}]$ to at most $4Cd^{1/4}(1+d^{-1})^{1/4}\le4\cdot2^{1/4}C$, and the second over $s\in[0,\infty)$ to $C\int_0^\infty(1+r)e^{-r}\dd r=2C$. Thus
\begin{equation}\label{eq:hotm-numerator-integral}
\int_0^\infty e^{\bar ru}\sqrt{\bar r\vartheta^{-1}\bar h(u)\mathcal J(u)}\,\dd u\le C .
\end{equation}

\paragraph{Step 3: the denominator.}
Let $2/\bar r\le t\le T_*$, and split the integral in \eqref{eq:hotm-duhamel} at $u=t-1/\bar r$. For $u\le t-1/\bar r$, the denominator is at least $(1-e^{-2})^{1/2}$, and by \eqref{eq:hotm-numerator-integral} this part of the integral is at most $C(1-e^{-2})^{-1/2}$. For $t-1/\bar r\le u\le t$, we have $u\ge1/\bar r\ge d^{-1}$, so the second line of \eqref{eq:hotm-numerator} applies, and since $(1+r)e^{-r}\le1$, the numerator is at most $Cd$. By concavity, $1-e^{-2y}\ge(1-e^{-2})y$ for $0\le y\le1$, and this part of the integral is at most
\[
Cd\int_0^{1/\bar r}\frac{\dd v}{\sqrt{(1-e^{-2})\,\bar rv}}=\frac{2Cd}{\sqrt{1-e^{-2}}\;\bar r}\le\frac{4C}{\sqrt{1-e^{-2}}},
\]
where we used $\bar r\ge d/2$. By \eqref{eq:hotm-duhamel}, we conclude that $\|\nu_NP_t^A-\mu_t\|_{\TV}\le C'e^{-\bar rt}$ for $2/\bar r\le t\le T_*$, with $C'$ depending only on $K$, $d_0$, and $C_T$. If $0\le t<2/\bar r$, then $e^{-\bar rt}>e^{-2}$, and the total variation distance is at most $1\le e^2e^{-\bar rt}$. Taking $C=\max(C',e^2)$ proves \eqref{mgf-global-bridge-bound}.
\end{proof}

\begin{remark}[The parameters $M$ and $M_N$]\label{rem:hotm-M}
In \cref{mgf-global-bridge}, $M=Nd^{3/2}$ is defined from the smallest precision of a fixed matrix, and the estimate holds for every $N$ and every such matrix with $M\ge M_0$. For $A=c_NW_N$ in the regime \eqref{eq:hotm-regime}, $M=Nd_N^{3/2}$ is random, and it is related to the deterministic $M_N=N\delta_N^3$ by $Nd_N^{3/2}/M_N\to1$ in probability, by \eqref{eq:hotm-canonical-consequences}; more precisely, $\ell_N|Nd_N^{3/2}/M_N-1|\to0$. In \cref{sec:outer-hot}, \cref{mgf-global-bridge} is applied to deterministic matrices with $M$ fixed while $N\to\infty$. The estimate requires no relation between $N$ and $d$ beyond $M\ge M_0$, and it therefore applies however slowly $M_N$ tends to infinity.
\end{remark}

\section{Proof of the profile}\label{sec:hotm-proof}

\begin{proof}[Proof of \cref{mgf-all-mesoscopic-profile}]
We first prove \eqref{mgf-actual-profile-convergence}. Fix $u_0>0$ and $\eps_0>0$. The parameters are chosen in the following order.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Role & When it is fixed \\
\midrule
$u_0$, $\eps_0$ & range of offsets and tolerance & first \\
$\eta\in(0,1)$ & confidence of the events $\mathcal \mathsf G^\eta$ in \eqref{mc-indexed-input} & second \\
$K=K_\eta$ & constant in \eqref{mc-indexed-input} & depends on $\eta$ \\
$d_0=1/2$, $C_T=1$ & constants in \eqref{eq:hotm-geometry} and in $T_*$ & absolute \\
$C$, $M_0$ & constants of \cref{mgf-global-bridge} & depend on $K_\eta$ \\
$N\to\infty$ & limit in probability & third \\
$\eta\to0$ & removal of the localization (\cref{lem:model-localization}) & last \\
\bottomrule
\end{tabular}
\end{center}

Let $X_N=\sup_{|u|\le u_0}|D_N(T_N(u))-\Psi(u)|$. Fix $\eta\in(0,1)$, and let $C$ and $M_0$ be the constants of \cref{mgf-global-bridge} for $K=K_\eta$, $d_0=1/2$, and $C_T=1$. Let $\mathcal E_N$ be the intersection of $\mathcal \mathsf G^\eta$ with the event that
\[
d_N\le\frac12,\qquad Nd_N^{3/2}\ge M_0,\qquad \frac18\log M_N\le d_NT_N(u)\le\log\big(Nd_N^{3/2}\big)\quad\text{for all }|u|\le u_0 .
\]
We claim that $\PP(\mathcal \mathsf G^\eta\setminus\mathcal E_N)\to0$. Indeed, by \eqref{eq:hotm-canonical-consequences}, $d_N\to0$ and $Nd_N^{3/2}/M_N\to1$ in probability. Further, $\delta_N^2T_N(u)=\frac14\log M_N(1+o(1))$ uniformly for $|u|\le u_0$, so $d_NT_N(u)/\log M_N=(d_N/\delta_N^2)\,\delta_N^2T_N(u)/\log M_N\to1/4$ in probability, uniformly for $|u|\le u_0$, while $\log(Nd_N^{3/2})/\log M_N\to1$.

On $\mathcal E_N$, the matrix $A=c_NW_N$ satisfies the hypotheses of \cref{mgf-global-bridge}. Indeed, its precisions in increasing order are $p_i=d_N+\gamma_i$, and \eqref{mc-indexed-input} and $d_N\le1/2$ give \eqref{eq:hotm-geometry}. Further $M=Nd_N^{3/2}\ge M_0$, and $0<T_N(u)\le d_N^{-1}\log M$ for $|u|\le u_0$. By \eqref{mgf-global-bridge-bound}, on $\mathcal E_N$,
\[
\sup_{|u|\le u_0}\big\|\nu_NP_{T_N(u)}-\mu_{T_N(u)}\big\|_{\TV}\le C\sup_{|u|\le u_0}e^{-d_NT_N(u)+2T_N(u)/N}\le C\,e^{2T_N(u_0)/N}M_N^{-1/8}.
\]
The number $T_N(u_0)/N$ is deterministic and is at most $C\delta_N^{-2}\log M_N/N=C\delta_N\log M_N/M_N$, which tends to zero. In particular, the supremum is at most $2CM_N^{-1/8}$ on $\mathcal E_N$ for large $N$. Using the triangle inequality, we have
\[
X_N\le\sup_{|u|\le u_0}\big\|\nu_NP_{T_N(u)}-\mu_{T_N(u)}\big\|_{\TV}+\sup_{|u|\le u_0}\Big|\,\big\|\mu_{T_N(u)}-\pi_{N,c_N}\big\|_{\TV}-\Psi(u)\Big| .
\]
For $N$ so large that $2CM_N^{-1/8}<\eps_0/2$, we therefore have
\[
\PP\big(\mathcal \mathsf G^\eta\cap\{X_N>\eps_0\}\big)\le\PP\big(\mathcal \mathsf G^\eta\setminus\mathcal E_N\big)+\PP\Big(\sup_{|u|\le u_0}\Big|\,\big\|\mu_{T_N(u)}-\pi_{N,c_N}\big\|_{\TV}-\Psi(u)\Big|>\frac{\eps_0}2\Big),
\]
and both terms tend to zero, the second by \cref{mc-proxy-profile}. Now \cref{lem:model-localization} implies that $X_N\to0$ in probability, which is \eqref{mgf-actual-profile-convergence}.

The center and the window are deterministic, and
\[
\begin{gathered}
\frac{4\delta_N^2T_N}{\log M_N}=1-\frac{3\log\log M_N}{2\log M_N}+\frac{\log B_{c_N}}{\log M_N}\to1,\\
\frac{\delta_N^{-2}}{T_N}=\frac4{\log M_N-\frac32\log\log M_N+\log B_{c_N}}\to0 .
\end{gathered}
\]
Together with \eqref{mgf-actual-profile-convergence}, this shows that $D_N$ has cutoff profile $\Psi$ with center $T_N$ and window $\delta_N^{-2}$ in the sense of \cref{def:model-cutoff}. Recall from \cref{cot-profile} that $\Psi$ is continuous and strictly decreasing from $1$ to $0$, with $\Psi^{-1}(\eps)=-\frac12\log[2\Phi^{-1}((1+\eps)/2)]$. Then \cref{cor:model-profile-cutoff} implies that $(t_N(\eps)-T_N)/\delta_N^{-2}\to\Psi^{-1}(\eps)$ in probability for every $\eps\in(0,1)$, which is \eqref{mgf-accuracy-offsets}, and there is cutoff.
\end{proof}

\chapter{The infinite-temperature crossover}\label{sec:infinite}

In this section, we let the rescaled inverse temperature $c=c_N$ tend to zero and prove \cref{thm:intro-bounded} and the first case of \cref{thm:intro-main}. The section has a deterministic part and a part about the GOE.

In the deterministic part, \cref{wf-deterministic-theorem}, $G$ is a fixed symmetric matrix of bounded norm, and $A=cG$ with $c$ small. We show that the time-$t$ law $\nu_NP^A_t$ is within $O(c^2)$ of the Bingham comparison law $\mu_t$ uniformly in time, that the information $\cI_N(t)$ of the covariance evolution (\cref{def:model-information}) decays at rate $4+O(c)$, and that $D_N(t)$ is close to $2\Phi(\sqrt{\cI_N(t)}/2)-1$ uniformly in $t\ge0$. The distance is determined by the single function $\cI_N$. If $\cI_N(0)\to\infty$, there is cutoff at the time $\tau_N$ at which $\cI_N(\tau_N)=1$, with a window of order one.

For the GOE, we show in \cref{wf-goe-classification} that $\cI_N(0)$ is asymptotic to $J_N/2$, where $J_N=Nc_N^2$. If $J_N$ stays bounded, the distance relaxes over a bounded time and there is no cutoff. If $J_N\to\infty$, there is cutoff at $\tau_N$. In \cref{wf-explicit-clocks}, we determine $\tau_N$ up to $o(1)$. In the regime $J_N\to\infty$, let $h_N=(c_N/4)\log J_N$ for all sufficiently large $N$. When $h_N$ is bounded, the information at times of order $\log J_N$ is governed by the orthogonal compression of multiplication by the eigenvalues to the subspace of vectors with mean zero, and its semicircle limit is computed with Chebyshev polynomials. The resulting center involves the modified Bessel function $I_1$. When $h_N\to\infty$, the relative errors are concentrated near the spectral edge. The computation of \cref{sec:hot-fixed} holds uniformly for small $c$, and it yields the center of \cref{hp-fixed-profile} evaluated at $c=c_N$. \Cref{tab:inf-regimes} summarizes these results.

We use the covariance evolution of \cref{sec:heat} (\cref{ht-covariance-system}), \cref{ht-small-field-geometry,ht-small-field-direct-comparison}, and the results of \cref{sec:model-profiles}. From \cref{sec:hot-fixed}, we use the uniform form of the likelihood limit (\cref{lem:hotf-lan-uniform}), which rests on \cref{gp-pinned-lan}. About the GOE, the proof of \cref{wf-goe-classification} uses only the norm of $W_N$ and the traces of $W_N$ and $W_N^2$ (\cref{lem:inf-goe-elementary}). The proof of \cref{wf-explicit-clocks} uses in addition the rigidity estimate of \cref{sp-goe-rigidity}, through \cref{lem:hotf-grid}, the computations for the semicircle law (\cref{prop:hotf-edge,lem:hotf-transfer}), and the evolution on vectors with mean zero of \cref{sec:inf-bulk}.

\paragraph{Notation.}
We use the notation of \cref{sec:hot-fixed}: the function $\mathcal G(I)=2\Phi(\sqrt I/2)-1$ of \eqref{eq:hotf-gaussian-tv}, the semicircle quantile function $\gamma$, and the identification of vectors with step functions on $(0,1)$. For $f,f'\in\R^N$, we write $\langle f\rangle=N^{-1}\sum_if_i$, $\langle f,f'\rangle_N=N^{-1}\sum_if_if'_i$, and $\|f\|_{2,N}=\langle f,f\rangle_N^{1/2}$. Let $G$ be a real symmetric $N\times N$ matrix with eigenvalues $\lambda_1\ge\cdots\ge\lambda_N$, let $c\ge0$, and let $A=cG$. We write $D_N(t)=\|\nu_NP^A_t-\pi_A\|_{\TV}$ and define $t_N(\eps)$ by \eqref{model-distance} with this $D_N$. For $A=c_NW_N$, these are the quantities of \cref{sec:model}. We use the Lagrange multiplier $z$, the precisions $p_i$, the variances $q_i$, and the numbers $d$ and $s$ of \cref{def:model-multiplier}, and the covariance evolution of \cref{sec:heat}: the variances $v_i(t)$, the moving multiplier $z(t)$, the Bingham comparison law $\mu_t=\mu_{v(t)}$, the relative errors $e_i(t)=v_i(t)/q_i-1$, and the information $\cI_N(t)=\frac12\sum_ie_i(t)^2$. We write $e(t)=(e_i(t))_i$ and $\bar e(t)=\langle e(t)\rangle$.

\paragraph{Adding a multiple of the identity.}
Replacing $A$ by $A+\tau I$ replaces $z$ by $z+\tau$ and leaves the precisions $p_i$ and the variances $q_i$ unchanged. In \eqref{ht-covariance-ode}, it multiplies $m(t)$ by $e^{2\tau t}$, so that the variances $v_i(t)$ do not change, and neither do $e_i(t)$, $\cI_N(t)$ and $\mu_t=\mu_{v(t)}$. The quantities $D_N$ and $t_N$ do not change either, by \eqref{eq:model-shift}. In the proofs, we may therefore replace $G$ by $G-N^{-1}(\Tr G)I$, which has trace zero and norm at most $2\|G\|$.

\section{Statements}\label{sec:inf-statements}

\begin{theorem}[Small inverse temperature: comparison and information]\label{wf-deterministic-theorem}
Let $M>0$. There exist $c_0\in(0,1)$, $N_0$ and $C$, depending only on $M$, such that the following holds for every $N\ge N_0$, every $c\in[0,c_0]$, and every real symmetric $N\times N$ matrix $G$ with $\|G\|\le M$, where $A=cG$.
\begin{enumerate}
\item For all $t\ge0$,
\begin{equation}\label{wf-all-horizon-bridge}
\|\nu_NP^A_t-\mu_t\|_{\TV}\le Cc^2\min(t,1).
\end{equation}
\item For all $t\ge0$, we have $\max_i|e_i(t)|\le Cce^{-t}$. If $\cI_N(0)=0$, then $\cI_N(t)=0$ for all $t\ge0$. If $\cI_N(0)>0$, then $\cI_N(t)>0$ for all $t\ge0$, and
\begin{equation}\label{wf-information-decay}
-4-Cc\le\frac d{dt}\log\cI_N(t)\le-4+Cc .
\end{equation}
\item For every $\kappa>0$, there exist $c_\kappa\in(0,c_0]$ and $N_\kappa\ge N_0$, depending only on $\kappa$ and $M$, such that if $c\le c_\kappa$ and $N\ge N_\kappa$, then
\begin{equation}\label{wf-all-horizon-information}
\sup_{t\ge0}\big|D_N(t)-\mathcal G(\cI_N(t))\big|\le\kappa .
\end{equation}
\item If $\cI_N(0)>1$, then there exists a unique $\tau_N>0$ with $\cI_N(\tau_N)=1$. It satisfies
\begin{equation}\label{wf-universal-clock}
\frac{\log\cI_N(0)}{4+Cc}\le\tau_N\le\frac{\log\cI_N(0)}{4-Cc},\qquad
\big|\log\cI_N(\tau_N+u)+4u\big|\le Cc|u|\quad(u\ge-\tau_N).
\end{equation}
\item Let $c_N\to0$, and for each $N$ let $G_N$ be a real symmetric $N\times N$ matrix with $\|G_N\|\le M$, such that the information of $A=c_NG_N$ satisfies $\cI_N(0)\to\infty$. Then $\tau_N/\log\cI_N(0)\to1/4$, and for every compact set $K\subset\R$ and every compact interval $I\subset(0,1)$,
\[
\sup_{u\in K}\big|D_N(\tau_N+u)-\Psi(u)\big|\to0,\qquad
\sup_{\eps\in I}\big|t_N(\eps)-\tau_N-u_\eps\big|\to0 .
\]
\end{enumerate}
\end{theorem}

In the last part, the window is of order one while $\tau_N\to\infty$, so there is cutoff for every sequence along which the initial information diverges. The relative bound $\tau_N=\frac14\log\cI_N(0)(1+O(c_N))$ given by \eqref{wf-universal-clock} does not determine $\tau_N$ up to $o(1)$; this is done for the GOE in \cref{wf-explicit-clocks}.

\begin{theorem}[Relaxation and cutoff near infinite temperature for the GOE]\label{wf-goe-classification}
Let $c_N\ge0$ be deterministic with $c_N\to0$, let $J_N=Nc_N^2$, and consider the model with $A=c_NW_N$. All limits below are in probability.
\begin{enumerate}
\item Suppose that $\sqrt N\,c_N\to a\in[0,\infty)$. Then
\begin{equation}\label{wf-bounded-information-profile}
\sup_{t\ge0}\Big|D_N(t)-\Big(2\Phi\Big(\frac{ae^{-2t}}{2\sqrt2}\Big)-1\Big)\Big|\to0,
\end{equation}
and for every $\eps\in(0,1)$,
\begin{equation}\label{wf-bounded-information-time}
t_N(\eps)\to\max\Big\{\frac12\log\frac a{2\sqrt2\,\Phi^{-1}((1+\eps)/2)},\,0\Big\},
\end{equation}
where the limit is zero if $a=0$. If $\eps>2\Phi(a/(2\sqrt2))-1$, then $\PP(t_N(\eps)=0)\to1$. If $c_N=0$, then $\pi_{N,0}=\nu_N$ and $D_N(t)=0$ for all $t\ge0$.
\item Suppose that $J_N\to\infty$. Define
\begin{equation}\label{eq:inf-first-crossing}
\tau_N=\begin{cases}\inf\{t\ge0:\cI_N(t)\le1\}&\text{if }\cI_N(0)>1,\\ 1&\text{if }\cI_N(0)\le1.\end{cases}
\end{equation}
Then
\begin{equation}\label{eq:inf-crossing-probability}
\PP\big(\cI_N(0)>1\text{ and }\tau_N\text{ is the only solution of }\cI_N(t)=1\text{ in }[0,\infty)\big)\longrightarrow1 .
\end{equation}
Moreover, $\tau_N/\log J_N\to1/4$, and for every compact set $K\subset\R$ and every compact interval $I\subset(0,1)$,
\begin{equation}\label{wf-goe-cutoff}
\sup_{\substack{u\in K\\ \tau_N+u\ge0}}\big|D_N(\tau_N+u)-\Psi(u)\big|\to0,\qquad
\sup_{\eps\in I}\big|t_N(\eps)-\tau_N-u_\eps\big|\to0 .
\end{equation}
In particular, $D_N$ has cutoff profile $\Psi$ with center $\tau_N$ and window $1$, and there is cutoff.
\end{enumerate}
\end{theorem}

The time $\tau_N$ in \eqref{eq:inf-first-crossing} is defined for every realization of $W_N$, and $\cI_N(\tau_N)=1$ whenever $\cI_N(0)>1$. Indeed, for every real symmetric matrix $A$, the variances $v_i(t)$ are continuous in $t$, and they converge to $q_i$ as $t\to\infty$ by \eqref{ht-covariance-variance-range}, because $d>0$ (\cref{def:model-multiplier}). Then $\cI_N$ is continuous on $[0,\infty)$, and $\cI_N(t)\to0$ as $t\to\infty$. If $\cI_N(0)>1$, the set $\{t\ge0:\cI_N(t)\le1\}$ is nonempty and closed, and its infimum $\tau_N$ belongs to it. Then $\tau_N>0$ and $\cI_N>1$ on $[0,\tau_N)$, and continuity gives $\cI_N(\tau_N)\ge1$. We conclude that $\cI_N(\tau_N)=1$, and that $\tau_N$ is the smallest solution of $\cI_N(t)=1$ on the event $\{\cI_N(0)>1\}$. The theorem asserts that it is the only solution with probability tending to one; we do not claim uniqueness on all of $\{\cI_N(0)>1\}$. Under the assumptions of the fourth part of \cref{wf-deterministic-theorem}, the solution is unique, and $\tau_N$ is the time given there.

The time $\tau_N$ is a Borel function of $W_N$; this is needed for the limits in probability in the second part. To see this, fix $N$ and $c_N$, and write $\cI_N(W,t)$ for the information at time $t$ when $W$ is a real symmetric $N\times N$ matrix and $A=c_NW$. This function is jointly continuous in $(W,t)$. Indeed, the ordered eigenvalues of $W$ are continuous functions of $W$ \cite[Corollary~A.6]{AndersonGuionnetZeitouni2010}. The Lagrange multiplier is the unique solution $z>c_N\lambda_1$ of \eqref{eq:model-multiplier}, whose left side is continuous in $(z,W)$ and strictly decreasing in $z$ there; bracketing the solution between $z-\epsilon$ and $z+\epsilon$ shows that it depends continuously on $W$. Finally, the solution of \eqref{ht-covariance-ode} depends continuously on the eigenvalues of $A$ and on $t$, and its normalization $\sum_jm_j(t)$ is positive by \cref{ht-covariance-system}. We conclude that $q_i$, $v_i(t)$, and $\cI_N(t)$ are continuous in $(W,t)$. For $r\ge0$, the function $W\mapsto\min_{0\le s\le r}\cI_N(W,s)$ is Borel, because by continuity it is the infimum over a countable dense subset of $[0,r]$. On $\{\cI_N(0)>1\}$, we have $\tau_N\le r$ if and only if $\min_{0\le s\le r}\cI_N(s)\le1$, and on $\{\cI_N(0)\le1\}$, we have $\tau_N\le r$ if and only if $r\ge1$. This proves that $\tau_N$ is Borel. The event in \eqref{eq:inf-crossing-probability} is the intersection of $\{\cI_N(0)>1\}$ with the event that $\cI_N(t)=1$ has exactly one solution, and it is Borel as well. For $m,k\ge1$, the sets of matrices $W$ for which $\cI_N(W,t)=1$ for some $t\in[0,m]$, or for two times $s,t\in[0,m]$ with $|s-t|\ge1/k$, are closed, by joint continuity and the compactness of $[0,m]$. The set of $W$ for which $\cI_N(W,t)=1$ has exactly one solution in $[0,\infty)$ is the union over $m$ of the sets of the first kind, minus the union over $m$ and $k$ of the sets of the second kind.

In \eqref{wf-goe-cutoff}, the supremum is over $u\in K$ with $\tau_N+u\ge0$, and an empty supremum is zero, as in \cref{def:model-cutoff}. Since $\tau_N\to\infty$ in probability, the restriction is void with probability tending to one. The same convention applies to the other suprema of this kind in this section.

At equality $\eps=2\Phi(a/(2\sqrt2))-1$ with $a>0$, the first part gives $t_N(\eps)\to0$ in probability, but not that $t_N(\eps)=0$ with probability tending to one. Along a sequence with $J_N\to J\in[0,\infty]$, the first part applies if $J<\infty$, with $a=\sqrt J$, and the second if $J=\infty$. A cutoff profile with a diverging center therefore appears exactly when $J_N\to\infty$.

For $h\in\R$, let
\begin{equation}\label{eq:inf-bessel}
\mathcal B(h)=\frac12\int_{-2}^2e^{4h\lambda}\rho_{\mathrm{sc}}(\lambda)\,d\lambda=\frac{I_1(8h)}{8h},\qquad \mathcal B(0)=\frac12,
\end{equation}
where $I_1$ is the modified Bessel function of the first kind (\cref{rem:inf-bessel}). The proofs use only the integral.

\begin{theorem}[Explicit centers]\label{wf-explicit-clocks}
In the setting of the second part of \cref{wf-goe-classification}, let $h_N=(c_N/4)\log J_N$ for all $N$ large enough that $J_N>0$.
\begin{enumerate}
\item Suppose that $(h_N)$ is bounded, and let
\begin{equation}\label{wf-bulk-center}
T^{\mathrm{bulk}}_N=\frac14\big[\log J_N+\log\mathcal B(h_N)\big].
\end{equation}
Then $\tau_N-T^{\mathrm{bulk}}_N\to0$ in probability, and \eqref{wf-goe-cutoff} holds with $T^{\mathrm{bulk}}_N$ in place of $\tau_N$. If moreover $h_N\to0$, then $T^{\mathrm{bulk}}_N-\frac14\log(J_N/2)\to0$.
\item Suppose that $h_N\to\infty$. Let $g_N=(1-c_N)^2$ and let $T_N(c_N)$ be the center \eqref{hp-fixed-center} of \cref{hp-fixed-profile} evaluated at $c=c_N$, that is,
\begin{equation}\label{wf-edge-center}
T_N(c_N)=\frac{\log N-\frac32\log\log N+\log A_{c_N}}{4g_N},\qquad A_c=\frac{\sqrt c\,(1-c)^3}{4\sqrt\pi\,(1+c)^2}.
\end{equation}
Then $\tau_N-T_N(c_N)\to0$ in probability, and for every compact set $K\subset\R$ and every compact interval $I\subset(0,1)$, in probability,
\begin{equation}\label{wf-edge-profile}
\sup_{u\in K}\big|D_N(T_N(c_N)+u/g_N)-\Psi(u)\big|\to0,\qquad
\sup_{\eps\in I}\big|g_N\big(t_N(\eps)-T_N(c_N)\big)-u_\eps\big|\to0 .
\end{equation}
\end{enumerate}
\end{theorem}

In the second part, no condition such as $c_N^2\log N\to0$ is imposed, and $g_N$ cannot be replaced by $1$ in the center. Indeed, $g_N^{-1}-1\ge2c_N$ and $c_N\log N\ge4h_N\to\infty$, so replacing $4g_N$ by $4$ in the denominator of \eqref{wf-edge-center} changes the center by an amount that tends to infinity. Sequences along which $h_N$ has several limit points in $[0,\infty]$ are still covered by \cref{wf-goe-classification}, with the center $\tau_N$.

\begin{table}[ht]
\centering
\caption{The regimes of \cref{wf-goe-classification,wf-explicit-clocks}, with $J_N=Nc_N^2$. The parameter $h_N=(c_N/4)\log J_N$ is used only in the regime $J_N\to\infty$, for $N$ large.}\label{tab:inf-regimes}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}llll@{}}
\toprule
Regime & Center & Window & Statement\\
\midrule
$\sqrt N\,c_N\to a<\infty$ & no cutoff & --- & \cref{wf-goe-classification}, part 1\\
$J_N\to\infty$ & $\tau_N$ as defined in \eqref{eq:inf-first-crossing} & $1$ & \cref{wf-goe-classification}, part 2\\
$J_N\to\infty$, $h_N$ bounded & $\frac14[\log J_N+\log\mathcal B(h_N)]$ & $1$ & \cref{wf-explicit-clocks}, part 1\\
$J_N\to\infty$, $h_N\to\infty$ & $T_N(c_N)$ in \eqref{wf-edge-center} & $(1-c_N)^{-2}$ & \cref{wf-explicit-clocks}, part 2\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The Bessel function]\label{rem:inf-bessel}
By \cite[(10.32.2)]{OlverLozierBoisvertClark2010} with $\nu=1$, we have $I_1(x)=\pi^{-1}x\int_{-1}^1\sqrt{1-y^2}\,e^{xy}\,dy$. The substitution $\lambda=2y$ yields $\int e^{s\lambda}\rho_{\mathrm{sc}}(\lambda)\,d\lambda=I_1(2s)/s$ for $s\ne0$, and with $s=4h$ we obtain the second expression in \eqref{eq:inf-bessel}. We also note that $\mathcal B(h)\ge\frac12e^{4h\int\lambda\rho_{\mathrm{sc}}}=\frac12$ by Jensen's inequality, and that $\mathcal B(h)\le\frac12e^{8|h|}$ and $|\mathcal B'(h)|\le4e^{8|h|}$, since $|\lambda|\le2$ on the support of $\rho_{\mathrm{sc}}$.
\end{remark}

\section{Small inverse temperature}\label{sec:inf-small}

The following lemmas concern a matrix $A=cG$ with $\Tr G=0$, $\|G\|\le M$, and $cM\le1/8$. Then $|\lambda_i|\le M$ for all $i$, and $\sum_i\lambda_i=0$. We write $\lambda=(\lambda_i)_i$ for the vector of eigenvalues.

\begin{lemma}[The Lagrange multiplier and the covariance evolution]\label{lem:inf-small}
Let $\Tr G=0$, $\|G\|\le M$, and $cM\le1/8$. Then
\begin{equation}\label{wf-small-field-saddle}
|z-1|\le8c^2M^2,\qquad |q_i-1-c\lambda_i|\le8c^2M^2,\qquad |p_i-1|\le2cM,\qquad |q_i-1|\le2cM,
\end{equation}
and $3/4\le d\le1\le s\le5/4$. For all $t\ge0$ and all $i$,
\begin{equation}\label{wf-small-field-proxy}
|v_i(t)-q_i|\le4cMe^{-2dt},\qquad |e_i(t)|\le5cMe^{-3t/2} .
\end{equation}
\end{lemma}

\begin{proof}
Since $N^{-1}\Tr A=0$ and $\|A\|\le cM\le1/8$, \cref{ht-small-field-geometry} with $\epsilon=\|A\|$ implies that $|z-1|\le8c^2M^2$, $|q_i-1-c\lambda_i|\le8c^2M^2$, and $|d-1|,|s-1|\le2cM\le1/4$. Then $p_i=z-c\lambda_i$ satisfies $|p_i-1|\le8c^2M^2+cM\le2cM$, and similarly $|q_i-1|\le cM+8c^2M^2\le2cM$. We have $|v_i(t)-q_i|\le(s-d)d^{-2}e^{-2dt}$ by \eqref{ht-covariance-variance-range}, and the first bound in \eqref{wf-small-field-proxy} follows from $s-d=c(\lambda_1-\lambda_N)\le2cM$ and $d^{-2}\le16/9$. Finally, $|e_i(t)|=p_i|v_i(t)-q_i|\le\frac54\cdot4cMe^{-2dt}$, and $2d\ge3/2$.
\end{proof}

\begin{lemma}[Relative errors and information]\label{lem:inf-relative}
Let $A$ be a real symmetric matrix. For all $t\ge0$,
\begin{equation}\label{wf-relative-error-ode}
e_i'(t)=-2p_ie_i(t)+2\bar e(t)\big(1+e_i(t)\big),\qquad \sum_iq_ie_i(t)=0,\qquad z(t)=z-\bar e(t),
\end{equation}
and
\begin{equation}\label{eq:inf-info-derivative}
\cI_N'(t)=-2\sum_ip_ie_i(t)^2+2N\bar e(t)^2+2\bar e(t)\sum_ie_i(t)^2 .
\end{equation}
If moreover $A=cG$ with $\Tr G=0$, $\|G\|\le M$, and $cM\le1/8$, then $|\bar e(t)|\le2cM\|e(t)\|_{2,N}$ and $|\cI_N'(t)+4\cI_N(t)|\le16cM\,\cI_N(t)$ for all $t\ge0$.
\end{lemma}

\begin{proof}
We have $\sum_iq_ie_i=\sum_iv_i-\sum_iq_i=N-N=0$. Recall that $z(t)=1+N^{-1}\sum_i\alpha_iv_i(t)$ with $\alpha_i=z-p_i$, and that $p_iv_i=1+e_i$. Using $\sum_iv_i=N$, we find $z(t)=1+z-N^{-1}\sum_i(1+e_i)=z-\bar e$. Recall also from \eqref{ht-covariance-identities} that $v_i'=2+2(\alpha_i-z(t))v_i$, where now $\alpha_i-z(t)=-p_i+\bar e$. Multiplying by $p_i$, we have
\[
e_i'=p_iv_i'=2p_i-2p_i(1+e_i)+2\bar e(1+e_i)=-2p_ie_i+2\bar e(1+e_i),
\]
which proves \eqref{wf-relative-error-ode}. Equation \eqref{eq:inf-info-derivative} follows from $\cI_N'=\sum_ie_ie_i'$ and $\sum_ie_i=N\bar e$.

Now let $A=cG$ as in the second statement. The second identity in \eqref{wf-relative-error-ode} implies that $\bar e=N^{-1}\sum_i(1-q_i)e_i$. We obtain $|\bar e|\le2cM\|e\|_{2,N}$ from \eqref{wf-small-field-saddle} and the Cauchy--Schwarz inequality. We also have $|\bar e|\le2cM\max_i|e_i|\le10c^2M^2$ by \eqref{wf-small-field-proxy}. Recall that $\|e\|_{2,N}^2=2\cI_N/N$. We bound the terms of \eqref{eq:inf-info-derivative} as follows:
\[
\begin{gathered}
\Big|2\sum_ip_ie_i^2-4\cI_N\Big|\le2\max_i|p_i-1|\sum_ie_i^2\le8cM\,\cI_N,\\
2N\bar e^2\le16c^2M^2\cI_N,\qquad
2|\bar e|\sum_ie_i^2\le40c^2M^2\cI_N .
\end{gathered}
\]
As $56c^2M^2\le7cM$, we conclude that $|\cI_N'+4\cI_N|\le15cM\,\cI_N$.
\end{proof}

At bounded times, the relative errors are close to those of a linear evolution with rate two.

\begin{lemma}[Relative errors at bounded times]\label{lem:inf-bounded-time}
Let $\Tr G=0$, $\|G\|\le M$, and $cM\le1/8$. For all $t\ge0$,
\[
\big\|e(t)+ce^{-2t}\lambda\big\|_{2,N}\le24c^2M^2(1+t)e^{-t}.
\]
\end{lemma}

\begin{proof}
We first note that \cref{lem:inf-relative} implies that $\cI_N(s)\le\cI_N(0)e^{-(4-16cM)s}$, that is, $\|e(s)\|_{2,N}\le\|e(0)\|_{2,N}e^{-(2-8cM)s}$. We have $e(0)=(p_i-1)_i$, because $v_i(0)=1$, and $\|e(0)\|_{2,N}\le2cM$ by \eqref{wf-small-field-saddle}. We write \eqref{wf-relative-error-ode} as $e'=-2e+F$ with $F_i=-2(p_i-1)e_i+2\bar e(1+e_i)$. Using \cref{lem:inf-small,lem:inf-relative} and $1+5cM\le2$, we have $\|F\|_{2,N}\le(4cM+8cM)\|e\|_{2,N}=12cM\|e\|_{2,N}$. By variation of constants,
\[
e(t)=e^{-2t}e(0)+\int_0^te^{-2(t-s)}F(s)\,ds .
\]
We have $e(0)=(z-1)\ind-c\lambda$, and therefore $\|e^{-2t}(e(0)+c\lambda)\|_{2,N}=e^{-2t}|z-1|\le8c^2M^2e^{-2t}$. The integral has norm at most
\[
\int_0^te^{-2(t-s)}\,12cM\cdot2cMe^{-(2-8cM)s}\,ds=24c^2M^2e^{-2t}\int_0^te^{8cMs}\,ds\le24c^2M^2\,t\,e^{-(2-8cM)t}.
\]
Adding the two bounds and using $8cM\le1$, we obtain the claim.
\end{proof}

\section{Proof of the deterministic theorem}\label{sec:inf-proof-det}

\begin{proof}[Proof of \cref{wf-deterministic-theorem}]
As explained at the beginning of the section, we may assume that $\Tr G=0$ and $\|G\|\le M'$, with $M'=2M$. Let $\epsilon_0$, $N_0'$ and $C_1$ be the universal constants of \cref{ht-small-field-direct-comparison}. We set $C=\max\{C_1M'^2,16M',5M'\}$, $c_0=\min\{1/2,1/(8M'),\epsilon_0/M',2/C\}$, and $N_0=N_0'$. Let $c\le c_0$ and $N\ge N_0$.

For the first part, we have $\|A-N^{-1}(\Tr A)I\|=\|A\|\le cM'\le\epsilon_0$, and \eqref{wf-all-horizon-bridge} is the first bound of \cref{ht-small-field-direct-comparison}.

For the second part, the bound on $e_i(t)$ is \eqref{wf-small-field-proxy}. We have $|\cI_N'|\le6\cI_N$ by \cref{lem:inf-relative}. If $\cI_N(0)=0$, we obtain $\cI_N\equiv0$ from Gronwall's inequality. If $\cI_N(0)>0$, the same inequality gives $\cI_N(t)\ge\cI_N(0)e^{-6t}>0$, and dividing $|\cI_N'+4\cI_N|\le16cM'\cI_N$ by $\cI_N$ yields \eqref{wf-information-decay}.

For the third part, fix $\kappa>0$, and let $\delta>0$ be given by \cref{lem:hotf-lan-uniform} with $\kappa/2$ in place of $\kappa$. Let $c_\kappa\le c_0$ satisfy $C_1c_\kappa^2M'^2\le\kappa/2$ and $5c_\kappa M'\le\delta$, and $N_\kappa\ge N_0$ with $(4/3)(2N_\kappa)^{-1/2}\le\delta$. Let $c\le c_\kappa$, $N\ge N_\kappa$ and $t\ge0$. Using \eqref{wf-all-horizon-bridge} and the triangle inequality, we have
\[
\big|D_N(t)-\|\mu_t-\pi_A\|_{\TV}\big|\le\|\nu_NP^A_t-\mu_t\|_{\TV}\le\kappa/2 .
\]
We have $\mu_t=\mu_{v(t)}$ and $\pi_A=\mu_q$, with $v_i(t)=q_i(1+e_i(t))$ and $\max_i|e_i(t)|\le5cM'\le\delta$. Note that $\eta_q\le(4/3)(2N)^{-1/2}\le\delta$, because $q_i\le1/d\le4/3$ and $\sum_iq_i^2\ge N$. Then \cref{lem:hotf-lan-uniform} implies that $|\|\mu_t-\pi_A\|_{\TV}-\mathcal G(\cI_N(t))|\le\kappa/2$, and \eqref{wf-all-horizon-information} follows.

For the fourth part, \eqref{wf-information-decay} and $Cc\le2$, which holds since $c\le c_0$, show that $\cI_N$ is continuous and strictly decreasing, with $\cI_N(t)\le\cI_N(0)e^{-2t}\to0$. If $\cI_N(0)>1$, it follows that there exists a unique $\tau_N>0$ with $\cI_N(\tau_N)=1$. We integrate \eqref{wf-information-decay} from $0$ to $\tau_N$ to obtain the first bound in \eqref{wf-universal-clock}, and from $\tau_N$ to $\tau_N+u$ to obtain the second, using $\log\cI_N(\tau_N)=0$.

For the fifth part, \eqref{wf-universal-clock} implies that $\tau_N/\log\cI_N(0)\to1/4$, and in particular that $\tau_N\to\infty$. Fix $\kappa>0$ and a compact set $K$, and let $U=\sup\bigl(\{0\}\cup\{|u|:u\in K\}\bigr)$. For $N$ large, we have $c_N\le c_\kappa$, $N\ge N_\kappa$, and $\tau_N\ge U$. For $u\in K$, we have $\cI_N(\tau_N+u)=e^{-4u+r}$ with $|r|\le Cc_NU$ by \eqref{wf-universal-clock}, and then
\[
\big|\cI_N(\tau_N+u)^{1/2}-e^{-2u}\big|\le e^{2U}\big(e^{Cc_NU/2}-1\big).
\]
Combining this with \eqref{wf-all-horizon-information} and \eqref{eq:hotf-G-lipschitz}, we find $|D_N(\tau_N+u)-\Psi(u)|\le\kappa+e^{2U}(e^{Cc_NU/2}-1)$ for all $u\in K$. As the parameter $\kappa$ is arbitrary, the first limit follows. The function $D_N$ is nonincreasing and tends to zero as $t\to\infty$, by the arguments in the proofs of \cref{lem:model-tv} and \cref{cor:model-profile-cutoff}, which apply to any symmetric matrix $A$. The second limit then follows from the deterministic version of \cref{hp-monotone-profile-transfer}, with $b_n=\tau_N$, $w_n=1$ and $V=\Psi$, and from $\Psi^{-1}(\eps)=u_\eps$ (\cref{cot-profile}).
\end{proof}

\section{Proof of the classification for the GOE}\label{sec:inf-proof-goe}

Throughout the rest of this section, $\lambda_1\ge\cdots\ge\lambda_N$ are the eigenvalues of $W_N$. Let $\bar\lambda=N^{-1}\sum_i\lambda_i=N^{-1}\Tr W_N$, let $\tilde\lambda_i=\lambda_i-\bar\lambda$, and let $\tilde G=W_N-\bar\lambda I$, which has eigenvalues $\tilde\lambda_i$. Let $\sigma_N\ge0$ be defined by
\[
\sigma_N^2=\|\tilde\lambda\|_{2,N}^2=\int_0^1(\ell_N-\bar\lambda)^2\,d\omega .
\]
The proof of \cref{wf-goe-classification} uses the following elementary facts about the GOE, which concern only the norm of $W_N$ and the traces of $W_N$ and $W_N^2$. The rigidity estimate of \cref{sp-goe-rigidity} is used only for the explicit centers, from \cref{sec:inf-bulk} on.

\begin{lemma}[Norm and traces of the GOE]\label{lem:inf-goe-elementary}
Let $m_{2,N}=N^{-1}\Tr(W_N^2)$. For every $N\ge2$,
\[
\begin{gathered}
\E\bar\lambda=0,\qquad\E\bar\lambda^2=\frac2{N^2},\\
\E(m_{2,N}-1)^2\le\frac{18}{N^2} .
\end{gathered}
\]
Moreover, $\PP(\|W_N\|\le3)\to1$. In particular, with $b_N=N^{-1/4}$, the event
\begin{equation}\label{eq:inf-elementary-event}
Q_N=\big\{\|W_N\|\le3,\ |\bar\lambda|\le b_N,\ |m_{2,N}-1|\le b_N\big\}
\end{equation}
satisfies $\PP(Q_N)\to1$. On $Q_N$, we have
\begin{equation}\label{eq:inf-centered-moment}
\Tr\tilde G=0,\qquad\|\tilde G\|\le4,\qquad\sigma_N^2=m_{2,N}-\bar\lambda^2,\qquad|\sigma_N-1|\le2b_N .
\end{equation}
\end{lemma}

\begin{proof}
For a centered Gaussian variable $Y$ with variance $v$, we have $\E Y^2=v$, $\E Y^4=3v^2$, and $\Var(Y^2)=2v^2$. The trace $\Tr W_N=\sum_iW_{ii}$ is a sum of $N$ independent Gaussian variables with mean zero and variance $2/N$. This gives $\E\bar\lambda=0$ and $\E\bar\lambda^2=N^{-2}\cdot N\cdot2/N=2/N^2$. Next,
\[
m_{2,N}=\frac1N\sum_{i=1}^NW_{ii}^2+\frac2N\sum_{i<j}W_{ij}^2 .
\]
Taking expectations, we find $\E m_{2,N}=2/N+(N-1)/N=1+1/N$. The variables $W_{ij}^2$, $i\le j$, are independent, with $\Var(W_{ii}^2)=8/N^2$ and $\Var(W_{ij}^2)=2/N^2$ for $i<j$. Summing these variances, we find
\[
\Var(m_{2,N})=\frac1{N^2}\cdot N\cdot\frac8{N^2}+\frac4{N^2}\cdot\frac{N(N-1)}2\cdot\frac2{N^2}=\frac{8+4(N-1)}{N^3}=\frac{4(N+1)}{N^3},
\]
and $\E(m_{2,N}-1)^2=\Var(m_{2,N})+N^{-2}=5/N^2+4/N^3\le18/N^2$.

For the norm, we use the convergence of the largest eigenvalue of a Wigner matrix to $2$. Let $X_N$ be the real symmetric matrix whose entries $X_{ij}$, $i\le j$, are independent Gaussian variables with mean zero and variance $1/N$, including the diagonal entries. This is a Wigner matrix in the sense of \cite[Section~2.1]{AndersonGuionnetZeitouni2010}, with standard Gaussian entries before scaling, and it satisfies the moment condition of \cite[Theorem~2.1.22]{AndersonGuionnetZeitouni2010}: for a standard Gaussian variable $Y$ and every integer $k\ge1$, we have $\E|Y|^k\le(\E Y^{2k})^{1/2}=((2k-1)!!)^{1/2}\le k^k$. This theorem implies that the largest eigenvalue of $X_N$ converges to $2$ in probability. Applying this also to $-X_N$, which has the law of $X_N$, we find that $\PP(\|X_N\|>5/2)\to0$. Let $Z_1,\dots,Z_N$ be standard Gaussian variables, independent of each other and of $X_N$, and let $Y_N=\diag(Z_i/\sqrt N)$. Then $X_N+Y_N$ has the law of $W_N$, since its diagonal entries have variance $2/N$. By a union bound and Markov's inequality,
\[
\PP\big(\|Y_N\|>1/2\big)\le\sum_{i=1}^N\PP\big(Z_i^4>N^2/16\big)\le N\cdot\frac{16\cdot3}{N^2}=\frac{48}N .
\]
We conclude that $\PP(\|W_N\|>3)\le\PP(\|X_N\|>5/2)+48/N\to0$.

By Chebyshev's inequality and the moment bounds above, we have $\PP(|\bar\lambda|>b_N)\le2N^{-2}b_N^{-2}=2N^{-3/2}$ and $\PP(|m_{2,N}-1|>b_N)\le18N^{-2}b_N^{-2}=18N^{-3/2}$. Together with the bound on the norm, this gives $\PP(Q_N^c)\le\PP(\|W_N\|>3)+20N^{-3/2}\to0$.

Finally, on $Q_N$, we have $\Tr\tilde G=0$ and $\|\tilde G\|\le\|W_N\|+|\bar\lambda|\le3+b_N\le4$. Since $N^{-1}\sum_i\lambda_i^2=m_{2,N}$, expanding the square gives $\sigma_N^2=m_{2,N}-\bar\lambda^2$. Then $|\sigma_N^2-1|\le|m_{2,N}-1|+\bar\lambda^2\le b_N+b_N^2\le2b_N$. As $\sigma_N\ge0$, we have $|\sigma_N-1|=|\sigma_N^2-1|/(\sigma_N+1)\le|\sigma_N^2-1|$, which completes the proof.
\end{proof}

We now work on the event $Q_N$, on which \cref{wf-deterministic-theorem} applies with $G=W_N$ and $M=3$. We write $C$, $c_0$, $c_\kappa$, and $N_\kappa$ for its constants with $M=3$. As explained at the beginning of the section, we may compute $e_i(t)$, $\cI_N(t)$, and $\tau_N$ with the matrix $c_N\tilde G$ in place of $c_NW_N$. By \eqref{eq:inf-centered-moment}, on $Q_N$, \cref{lem:inf-small,lem:inf-relative,lem:inf-bounded-time} apply to $c_N\tilde G$ with $M=4$ once $32c_N\le1$, which holds for all $N$ larger than a threshold depending only on the sequence $(c_N)$. Let $\tilde z$ be the Lagrange multiplier of $c_N\tilde G$.

\paragraph{The initial information.}
We have $e_i(0)=\tilde z-1-c_N\tilde\lambda_i$, because $v_i(0)=1$. Expanding the square and using $\sum_i\tilde\lambda_i=0$, we find
\begin{equation}\label{eq:inf-initial-information}
\cI_N(0)=\frac{c_N^2}2\sum_i\tilde\lambda_i^2+\frac N2(\tilde z-1)^2=\frac{J_N}2\sigma_N^2+\frac N2(\tilde z-1)^2 .
\end{equation}
By \eqref{wf-small-field-saddle} with $M=4$, we have $|\tilde z-1|\le128c_N^2$, and hence
\begin{equation}\label{eq:inf-initial-bounds}
\frac{J_N}2\sigma_N^2\le\cI_N(0)\le\frac{J_N}2\big(\sigma_N^2+2^{14}c_N^2\big).
\end{equation}
These formulas also hold when $c_N=0$.

\begin{proof}[Proof of \cref{wf-goe-classification}]
If $c_N=0$, then $L=\Delta_{S_N}$ and $\pi_{N,0}=\nu_N$ is invariant, so $D_N\equiv0$. We now prove the two parts.

\paragraph{The first part.}
Let $\sqrt N\,c_N\to a\in[0,\infty)$. On $Q_N$ and for $N$ large, we use \cref{lem:inf-bounded-time} for $c_N\tilde G$ with $M=4$, together with $(1+t)e^{-t}\le1$, and find that for all $t\ge0$
\[
\Big|\sqrt{2\cI_N(t)}-\sqrt N\,c_N\sigma_Ne^{-2t}\Big|\le\sqrt N\,\big\|e(t)+c_Ne^{-2t}\tilde\lambda\big\|_{2,N}\le384\sqrt N\,c_N^2 .
\]
Here we used $\sqrt{2\cI_N(t)}=\sqrt N\|e(t)\|_{2,N}$ and $\|c_Ne^{-2t}\tilde\lambda\|_{2,N}=c_N\sigma_Ne^{-2t}$. Using also $|\sigma_N-1|\le2b_N$ from \eqref{eq:inf-centered-moment}, we find that, on $Q_N$ and for $N$ large,
\[
\sup_{t\ge0}\big|\sqrt{2\cI_N(t)}-ae^{-2t}\big|\le R_N,\qquad R_N=384\sqrt N\,c_N^2+\big|\sqrt N\,c_N-a\big|+2b_N\sqrt N\,c_N .
\]
The number $R_N$ does not depend on $W_N$, and it tends to zero, because $\sqrt Nc_N$ is bounded and $\sqrt Nc_N^2=(\sqrt Nc_N)c_N\to0$. Let $D_\infty(t)=\mathcal G(a^2e^{-4t}/2)=2\Phi(ae^{-2t}/(2\sqrt2))-1$. By \eqref{eq:hotf-G-lipschitz},
\[
\sup_{t\ge0}\big|\mathcal G(\cI_N(t))-D_\infty(t)\big|\le2^{-1/2}\sup_{t\ge0}\big|\sqrt{2\cI_N(t)}-ae^{-2t}\big|\le2^{-1/2}R_N .
\]
Fix $\kappa>0$. For $N\ge N_\kappa$ with $c_N\le c_\kappa$, we have $\sup_t|D_N(t)-\mathcal G(\cI_N(t))|\le\kappa$ on $Q_N$, by \eqref{wf-all-horizon-information}. Let $\delta_N=\sup_{t\ge0}|D_N(t)-D_\infty(t)|$. Since $D_N$ is continuous in $t$ (see the proof of \cref{cor:model-profile-cutoff}), the supremum may be taken over rational $t$, and $\delta_N$ is a random variable. Then $\delta_N\le\kappa+2^{-1/2}R_N$ on $Q_N$, for all $N$ larger than a threshold depending only on $\kappa$ and the sequence $(c_N)$. Since $R_N\to0$, we have $\PP(\delta_N>2\kappa)\le\PP(Q_N^c)$ for $N$ large, and $\PP(Q_N^c)\to0$ by \cref{lem:inf-goe-elementary}. As $\kappa$ is arbitrary, $\delta_N\to0$ in probability, which is \eqref{wf-bounded-information-profile}.

We now turn to the mixing times. Fix $\eps\in(0,1)$, and let $s_*$ be the right side of \eqref{wf-bounded-information-time}. If $a>0$, then $D_\infty$ is continuous and strictly decreasing, with $D_\infty(0)=2\Phi(a/(2\sqrt2))-1$ and $D_\infty(t)\to0$, and $D_\infty(s)=\eps$ exactly when $s=\frac12\log(a/(2\sqrt2\Phi^{-1}((1+\eps)/2)))$. Recall that $D_N$ is nonincreasing (\cref{lem:model-tv}). We consider three cases.
\begin{itemize}
\item If $\eps<D_\infty(0)$, then $a>0$ and $s_*>0$. For $h\in(0,s_*)$, we have $D_\infty(s_*-h)>\eps>D_\infty(s_*+h)$. When $\delta_N$ is smaller than both differences, we have $D_N(s_*+h)<\eps$, which gives $t_N(\eps)\le s_*+h$, and $D_N(t)\ge D_N(s_*-h)>\eps$ for all $t\le s_*-h$, which gives $t_N(\eps)\ge s_*-h$.
\item If $\eps>D_\infty(0)$, then $s_*=0$. When $\delta_N<\eps-D_\infty(0)$, we have $D_N(0)<\eps$ and $t_N(\eps)=0$. This also covers the case $a=0$, in which $D_\infty\equiv0$.
\item If $\eps=D_\infty(0)$ and $a>0$, then $s_*=0$. For $h>0$, we have $D_\infty(h)<\eps$, and when $\delta_N<\eps-D_\infty(h)$, we have $t_N(\eps)\le h$.
\end{itemize}
In each case, the convergence $\delta_N\to0$ in probability implies that $t_N(\eps)\to s_*$ in probability, and in the second case $\PP(t_N(\eps)=0)\to1$.

\paragraph{The second part.}
Let $J_N\to\infty$. Then $c_N>0$ for $N$ large. On $Q_N$, \eqref{eq:inf-initial-bounds} and \eqref{eq:inf-centered-moment} imply that
\[
\cI_N(0)\ge\frac{J_N}2(1-2b_N)^2,\qquad\Big|\frac{2\cI_N(0)}{J_N}-1\Big|\le b_N+b_N^2+2^{14}c_N^2 .
\]
Since the right sides do not depend on $W_N$, we have $\cI_N(0)\to\infty$ and $\log\cI_N(0)-\log(J_N/2)\to0$ uniformly on $Q_N$. Let $N$ be so large that $\cI_N(0)>1$ on $Q_N$, $c_N\le c_0$, and $N\ge N_0$. For every matrix in $Q_N$, the fourth part of \cref{wf-deterministic-theorem} then implies that the equation $\cI_N(t)=1$ has exactly one solution in $[0,\infty)$, which is positive and satisfies \eqref{wf-universal-clock}. By the discussion after \cref{wf-goe-classification}, the time $\tau_N$ of \eqref{eq:inf-first-crossing} is a solution of this equation, and it is the only one. We have shown that $Q_N$ is contained in the event in \eqref{eq:inf-crossing-probability} for $N$ large. As $\PP(Q_N)\to1$, this proves \eqref{eq:inf-crossing-probability}.

By \eqref{wf-universal-clock}, the ratio $\tau_N/\log\cI_N(0)$ lies between $(4+Cc_N)^{-1}$ and $(4-Cc_N)^{-1}$ on $Q_N$, for $N$ large. Since $Cc_N\le2$ for $N$ large, we have
\[
\Big|\frac{\tau_N}{\log\cI_N(0)}-\frac14\Big|\le Cc_N\qquad\text{on }Q_N .
\]
Together with $\log\cI_N(0)-\log(J_N/2)\to0$ uniformly on $Q_N$ and $\log J_N\to\infty$, this gives $\sup_{Q_N}|\tau_N/\log J_N-1/4|\to0$. As $\PP(Q_N)\to1$, we have $\tau_N/\log J_N\to1/4$ in probability, and in particular $\tau_N\to\infty$ in probability.

Next, fix a compact set $K\subset\R$ and $\kappa>0$, and let $U=\sup\bigl(\{0\}\cup\{|u|:u\in K\}\bigr)$. For $N$ large, on $Q_N$, we have $\tau_N\ge U$, $c_N\le c_\kappa$, and $N\ge N_\kappa$. For $u\in K$, we have $\cI_N(\tau_N+u)=e^{-4u+r}$ with $|r|\le Cc_NU$, by \eqref{wf-universal-clock}, and then $|\cI_N(\tau_N+u)^{1/2}-e^{-2u}|\le e^{2U}(e^{Cc_NU/2}-1)$. Using \eqref{wf-all-horizon-information} and \eqref{eq:hotf-G-lipschitz} as in the proof of the fifth part of \cref{wf-deterministic-theorem}, we find that, on $Q_N$ and for $N$ large,
\[
\sup_{u\in K}\big|D_N(\tau_N+u)-\Psi(u)\big|\le\kappa+e^{2U}\big(e^{Cc_NU/2}-1\big) .
\]
Here the restriction $\tau_N+u\ge0$ is void, because $\tau_N\ge U$. The left side is a random variable: $\tau_N$ is Borel, $D_N$ is jointly measurable and continuous in $t$ (see the proof of \cref{cor:model-profile-cutoff}), and the supremum may be taken over a countable dense subset of $K$. As $\kappa$ is arbitrary and $\PP(Q_N)\to1$, the first limit in \eqref{wf-goe-cutoff} holds in probability. The center $\tau_N$ is a positive random variable, by the discussion after \cref{wf-goe-classification}, and $1/\tau_N\to0$ in probability. Then $D_N$ has cutoff profile $\Psi$ with center $\tau_N$ and window $1$ in the sense of \cref{def:model-cutoff}, and \cref{cor:model-profile-cutoff} gives the second limit in \eqref{wf-goe-cutoff} and cutoff.
\end{proof}

\section{The center when \texorpdfstring{$h_N$}{h\_N} is bounded}\label{sec:inf-bulk}

For the explicit centers, we use the approximation of the eigenvalues by the semicircle quantiles, in addition to \cref{lem:inf-goe-elementary}. In this section and the next, fix $C_{\mathrm{gr}}\ge1$ and work on the event $F_{C_{\mathrm{gr}}}$ of \cref{sp-goe-rigidity}. Put $E_N=(C_{\mathrm{gr}}+7)N^{-5/12}$. For every $\eta\in(0,1)$, the constant $C_{\mathrm{gr}}$ can be chosen so that $\PP(F_{C_{\mathrm{gr}}})\ge1-\eta$ for all sufficiently large $N$. We keep $C_{\mathrm{gr}}$ fixed until the deterministic estimates are complete, and then let $\eta\downarrow0$. Recall the notation $\bar\lambda$ and $\tilde\lambda_i$ of \cref{sec:inf-proof-goe}. By \cref{lem:hotf-grid}, we have, on $F_{C_{\mathrm{gr}}}$ and for $N$ large,
\begin{equation}\label{eq:inf-rigidity}
\|\ell_N-\gamma\|_\infty\le E_N,\qquad \max_i|\lambda_i|\le3,\qquad |\bar\lambda|\le E_N,\qquad \max_i|\tilde\lambda_i|\le4 .
\end{equation}
The event $F_{C_{\mathrm{gr}}}$ is contained in the event $Q_N$ of \cref{lem:inf-goe-elementary} for $N$ large. Indeed, $\int_0^1\gamma^2\,d\omega=\int\lambda^2\rho_{\mathrm{sc}}(\lambda)\,d\lambda=1$ and $m_{2,N}=\int_0^1\ell_N^2\,d\omega$. Then \eqref{eq:inf-rigidity} implies
\[
|m_{2,N}-1|\le\int_0^1|\ell_N-\gamma|\,|\ell_N+\gamma|\,d\omega\le(4+E_N)E_N\le5E_N .
\]
For $N$ large, we have $5E_N\le b_N$, and also $|\bar\lambda|\le E_N\le b_N$ and $\|W_N\|=\max_i|\lambda_i|\le3$. Every conclusion of the proof of \cref{wf-goe-classification} that holds on $Q_N$ for $N$ large then also holds on $F_{C_{\mathrm{gr}}}$ for $N$ large.

When $c\,t$ is bounded, the relative errors $e(t)$ are of order $ce^{-2t}$, and their profile is obtained from a linear evolution on vectors with mean zero. Let $\Lambda=\diag(\lambda_i)$ act on $\R^N$, let $\Pi f=f-\langle f\rangle\ind$ be the orthogonal projection onto the subspace $\mathcal H_0=\{f:\langle f\rangle=0\}$, and let $\mathcal T=\Pi\Lambda$, restricted to $\mathcal H_0$. For $f,f'\in\mathcal H_0$, we have $\langle f,\mathcal Tf'\rangle_N=\langle f,\Lambda f'\rangle_N=\langle\Lambda f,f'\rangle_N$, so that $\mathcal T$ is self-adjoint on $\mathcal H_0$, with $\|\mathcal T\|\le\max_i|\lambda_i|$. When $\Tr G=0$, the vector $\lambda$ lies in $\mathcal H_0$. The operator $\mathcal T$ is applied only to vectors in $\mathcal H_0$; equations in $\R^N$ are first projected by $\Pi$.

\begin{lemma}[Evolution on vectors with mean zero]\label{lem:inf-compressed}
Let $\Tr G=0$, $\|G\|\le M$, and $0<cM\le1/8$, and let $\hat e(t)=c^{-1}e^{2t}e(t)$. For every $H>0$ and every $t\ge0$ with $ct\le H$,
\begin{equation}\label{wf-compressed-evolution}
\big\|\hat e(t)+e^{2ct\mathcal T}\lambda\big\|_{2,N}\le C_{H,M}\,c,\qquad C_{H,M}=\big(54HM^3+3M^2\big)e^{9MH}.
\end{equation}
\end{lemma}

\begin{proof}
We write $\hat e=\hat e^0+\langle\hat e\rangle\ind$ with $\hat e^0=\Pi\hat e$, derive an equation for $\hat e^0$, and compare it with $\partial_tf=2c\mathcal Tf$.

\paragraph{Step 1: the equation for $\hat e$.}
Since $p_i=1+(z-1)-c\lambda_i$, \eqref{wf-relative-error-ode} reads $e_i'=-2e_i-2(z-1)e_i+2c\lambda_ie_i+2\bar e+2\bar ee_i$. Multiplying by $c^{-1}e^{2t}$ and using $c^{-1}e^{2t}\bar e=\langle\hat e\rangle$, we find
\[
\hat e'=2c\Lambda\hat e+2\langle\hat e\rangle\ind+R_1,\qquad R_1=\big(2\bar e-2(z-1)\big)\hat e .
\]
Recall that $|z-1|\le8c^2M^2$ and $|\bar e|\le10c^2M^2$ (\cref{lem:inf-small,lem:inf-relative}), which give $\|R_1\|_{2,N}\le36c^2M^2\|\hat e\|_{2,N}$. Next, $\sum_iq_i\hat e_i=0$ by \eqref{wf-relative-error-ode}, so that $\langle\hat e\rangle=\langle(\ind-q)\hat e\rangle$, where $q=(q_i)_i$. Using \eqref{wf-small-field-saddle}, we find $|\langle\hat e\rangle|\le2cM\|\hat e\|_{2,N}\le\frac14\|\hat e\|_{2,N}$. Together with $\|\hat e\|_{2,N}\le\|\hat e^0\|_{2,N}+|\langle\hat e\rangle|$, this gives
\begin{equation}\label{eq:inf-mean-part}
|\langle\hat e\rangle|\le2cM\|\hat e\|_{2,N},\qquad \|\hat e\|_{2,N}\le\frac43\|\hat e^0\|_{2,N}.
\end{equation}

\paragraph{Step 2: the projected equation.}
Applying $\Pi$, and using $\Pi\ind=0$ and $\Pi\Lambda\ind=\Pi\lambda=\lambda$, we obtain
\[
(\hat e^0)'=2c\mathcal T\hat e^0+R_2,\qquad R_2=2c\langle\hat e\rangle\lambda+\Pi R_1,\qquad \hat e^0(0)=c^{-1}\Pi\big((z-1)\ind-c\lambda\big)=-\lambda .
\]
Using Step~1 and $\|\lambda\|_{2,N}\le M$, we find $\|R_2\|_{2,N}\le40c^2M^2\|\hat e\|_{2,N}\le54c^2M^2\|\hat e^0\|_{2,N}$. Then $\frac d{dt}\|\hat e^0\|_{2,N}^2\le(4cM+108c^2M^2)\|\hat e^0\|_{2,N}^2\le18cM\|\hat e^0\|_{2,N}^2$, where we used $cM\le1/8$, and therefore
\[
\|\hat e^0(t)\|_{2,N}\le Me^{9cMt}.
\]

\paragraph{Step 3: comparison.}
By variation of constants on $\mathcal H_0$,
\[
\hat e^0(t)+e^{2ct\mathcal T}\lambda=\int_0^te^{2c(t-s)\mathcal T}R_2(s)\,ds .
\]
Since $\|e^{2c(t-s)\mathcal T}\|\le e^{2cM(t-s)}$, the right side has norm at most
\[
\int_0^te^{2cM(t-s)}54c^2M^3e^{9cMs}\,ds\le54c^2M^3te^{9cMt}\le54cM^3He^{9MH}\qquad(ct\le H).
\]
Finally, $\|\hat e-\hat e^0\|_{2,N}=|\langle\hat e\rangle|\le\frac83cM\|\hat e^0\|_{2,N}\le3cM^2e^{9MH}$ by \eqref{eq:inf-mean-part}. Adding the two bounds proves \eqref{wf-compressed-evolution}.
\end{proof}

The limit of $\mathcal T$ for the semicircle law is identified with Chebyshev polynomials.

\begin{lemma}[The compressed multiplication for the semicircle law]\label{lem:inf-chebyshev}
Let $L^2_0(\rho_{\mathrm{sc}})=\{f\in L^2(\rho_{\mathrm{sc}}):\int f\rho_{\mathrm{sc}}=0\}$, and let $\mathcal T_{\mathrm{sc}}f=\lambda f-(\int\lambda f\rho_{\mathrm{sc}})\ind$ for $f\in L^2_0(\rho_{\mathrm{sc}})$. Then $\mathcal T_{\mathrm{sc}}$ is a bounded self-adjoint operator on $L^2_0(\rho_{\mathrm{sc}})$, and for every $h\in\R$,
\[
\big\|e^{2h\mathcal T_{\mathrm{sc}}}\lambda\big\|_{L^2(\rho_{\mathrm{sc}})}^2=\int e^{4h\lambda}\rho_{\mathrm{sc}}(\lambda)\,d\lambda=2\mathcal B(h).
\]
\end{lemma}

\begin{proof}
Self-adjointness follows as for $\mathcal T$. Let $U_n$ be the Chebyshev polynomials of the second kind, and let $u_n(\lambda)=U_n(\lambda/2)$. The $U_n$ are orthogonal on $(-1,1)$ with weight $(1-x^2)^{1/2}$ and $\int_{-1}^1U_n^2(1-x^2)^{1/2}dx=\pi/2$, and they satisfy $U_0=1$, $U_1(x)=2x$ and $U_{n+1}(x)=2xU_n(x)-U_{n-1}(x)$ \cite[Table~18.3.1 and (18.9.1), Table~18.9.1]{OlverLozierBoisvertClark2010}. Substituting $\lambda=2x$, we find that $(u_n)_{n\ge0}$ is orthonormal in $L^2(\rho_{\mathrm{sc}})$, with
\[
u_0=1,\qquad u_1=\lambda,\qquad \lambda u_0=u_1,\qquad \lambda u_n=u_{n+1}+u_{n-1}\quad(n\ge1).
\]
Polynomials are dense in $L^2(\rho_{\mathrm{sc}})$, so $(u_n)_{n\ge0}$ is an orthonormal basis, and $(u_n)_{n\ge1}$ is an orthonormal basis of $L^2_0(\rho_{\mathrm{sc}})$. In these bases, $\mathcal T_{\mathrm{sc}}u_1=u_2$ and $\mathcal T_{\mathrm{sc}}u_n=u_{n+1}+u_{n-1}$ for $n\ge2$, because the projection removes only the multiple of $u_0$. Let $S:L^2(\rho_{\mathrm{sc}})\to L^2_0(\rho_{\mathrm{sc}})$ be the unitary map with $Su_n=u_{n+1}$. Comparing the two recursions, we find $\mathcal T_{\mathrm{sc}}S=S\Lambda_{\mathrm{sc}}$, where $\Lambda_{\mathrm{sc}}$ is multiplication by $\lambda$ on $L^2(\rho_{\mathrm{sc}})$. Hence $e^{4h\mathcal T_{\mathrm{sc}}}=Se^{4h\Lambda_{\mathrm{sc}}}S^{-1}$, and, since $\lambda=u_1=Su_0$,
\[
\big\|e^{2h\mathcal T_{\mathrm{sc}}}\lambda\big\|^2=\langle u_1,e^{4h\mathcal T_{\mathrm{sc}}}u_1\rangle=\langle u_0,e^{4h\Lambda_{\mathrm{sc}}}u_0\rangle=\int e^{4h\lambda}\rho_{\mathrm{sc}}(\lambda)\,d\lambda .
\]
In the first step, we used that $\mathcal T_{\mathrm{sc}}$ is self-adjoint.
\end{proof}

For the GOE, we compare $\mathcal T$ with $\mathcal T_{\mathrm{sc}}$ on the common space $L^2(0,1)$. We write $\mathcal T_N$ for the operator $\mathcal T$ built from the centered eigenvalues $\tilde\lambda_i$.

\begin{lemma}[The information when $c\,t$ is bounded]\label{lem:inf-bulk}
Let $H>0$. On $F_{C_{\mathrm{gr}}}$, for $N$ large, all $c\in(0,1/32]$ and all $h\in[0,H]$,
\begin{equation}\label{eq:inf-bulk-operator}
\Big|\big\|e^{2h\mathcal T_N}\tilde\lambda\big\|_{2,N}-\sqrt{2\mathcal B(h)}\Big|\le2(2+4H)e^{8H}E_N .
\end{equation}
Moreover, there exists $C_H'$ depending only on $H$ such that, on $F_{C_{\mathrm{gr}}}$, for $N$ large, all $c\in(0,1/32]$ and all $t\ge0$ with $ct\le H$, the information of $A=cW_N$ satisfies
\begin{equation}\label{wf-bulk-information}
\Big|\frac{2e^{4t}}{Nc^2}\,\cI_N(t)-2\mathcal B(ct)\Big|\le C_H'\,(c+E_N).
\end{equation}
\end{lemma}

\begin{proof}
Let $\hat\Pi$ be the orthogonal projection onto functions with mean zero in $L^2(0,1)$, and let $\mathcal T_N'=\hat\Pi\Lambda_N\hat\Pi$ and $\mathcal T'=\hat\Pi\Lambda_\gamma\hat\Pi$, where $\Lambda_N$ and $\Lambda_\gamma$ are multiplication by $\ell_N-\bar\lambda$ and by $\gamma$. These are self-adjoint operators on $L^2(0,1)$ of norm at most $4$ and $2$, respectively, by \eqref{eq:inf-rigidity}. The identification of $(\R^N,\langle\cdot,\cdot\rangle_N)$ with step functions is an isometry that commutes with $\Pi$ and $\Lambda$, so that $\|e^{2h\mathcal T_N}\tilde\lambda\|_{2,N}=\|e^{2h\mathcal T_N'}(\ell_N-\bar\lambda)\|_{L^2(0,1)}$. Similarly, the map $F\mapsto F\circ\gamma$ is an isometry from $L^2(\rho_{\mathrm{sc}})$ into $L^2(0,1)$, which maps $L^2_0(\rho_{\mathrm{sc}})$ into functions with mean zero and intertwines $\mathcal T_{\mathrm{sc}}$ with $\mathcal T'$. Using \cref{lem:inf-chebyshev}, we find $\|e^{2h\mathcal T'}\gamma\|_{L^2(0,1)}=\sqrt{2\mathcal B(h)}$.

Next, \eqref{eq:inf-rigidity} implies that $\|\mathcal T'_N-\mathcal T'\|\le\|\ell_N-\bar\lambda-\gamma\|_\infty\le2E_N$. Using the identity $e^X-e^Y=\int_0^1e^{sX}(X-Y)e^{(1-s)Y}ds$ for bounded operators, we find $\|e^{2h\mathcal T_N'}-e^{2h\mathcal T'}\|\le4hE_Ne^{8h}$. Using also $\|\ell_N-\bar\lambda-\gamma\|_{L^2(0,1)}\le2E_N$ and $\|\gamma\|_{L^2(0,1)}=1$, we obtain
\[
\Big|\big\|e^{2h\mathcal T_N'}(\ell_N-\bar\lambda)\big\|-\big\|e^{2h\mathcal T'}\gamma\big\|\Big|\le (2+4h)e^{8h}E_N\le2(2+4H)e^{8H}E_N,
\]
which proves \eqref{eq:inf-bulk-operator}.

For \eqref{wf-bulk-information}, we work with $c\tilde G$, $\tilde G=W_N-\bar\lambda I$, which has the same information, and we apply \cref{lem:inf-compressed} with $M=4$. Since $2\cI_N(t)=N\|e(t)\|_{2,N}^2=Nc^2e^{-4t}\|\hat e(t)\|_{2,N}^2$, the left side of \eqref{wf-bulk-information} equals $|\|\hat e(t)\|_{2,N}^2-2\mathcal B(ct)|$. Combining \eqref{wf-compressed-evolution} with \eqref{eq:inf-bulk-operator} for $h=ct$, we have $|\|\hat e(t)\|_{2,N}-\sqrt{2\mathcal B(ct)}|\le C_{H,4}c+2(2+4H)e^{8H}E_N$. This proves \eqref{wf-bulk-information}, because $\sqrt{2\mathcal B(ct)}\le e^{4H}$.
\end{proof}

\section{Proof of the explicit centers}\label{sec:inf-proof-explicit}

\begin{proof}[Proof of \cref{wf-explicit-clocks}]
Fix $\eta\in(0,1)$ and choose $C_{\mathrm{gr}}$ as in \cref{sec:inf-bulk}, so that $\PP(F_{C_{\mathrm{gr}}})\ge1-\eta$ for all sufficiently large $N$. We work on $F_{C_{\mathrm{gr}}}$, with the notation of \cref{sec:inf-proof-goe,sec:inf-bulk}. Since $F_{C_{\mathrm{gr}}}\subset Q_N$ for $N$ large, the proof of \cref{wf-goe-classification} shows that, on $F_{C_{\mathrm{gr}}}$ and for $N$ large, $\cI_N(0)>1$ and $\tau_N$ is the unique solution of $\cI_N(\tau_N)=1$. The function $\log\cI_N$ is decreasing with derivative at most $-(4-Cc_N)$, by \eqref{wf-information-decay}, and it vanishes at $\tau_N$. This implies that, for every $s\ge0$,
\begin{equation}\label{eq:inf-root-bracket}
|s-\tau_N|\le\frac{|\log\cI_N(s)|}{4-Cc_N} .
\end{equation}
In both regimes, we show that the information at the proposed center plus $u$ (or plus $u/g_N$) tends to $e^{-4u}$, uniformly for $u$ in compact sets.

\paragraph{Bounded $h_N$.}
Let $H=\sup_Nh_N+1$, fix a compact set $K\subset\R$, and let $U=\sup\bigl(\{0\}\cup\{|u|:u\in K\}\bigr)$. For $u\in K$, let $t=T^{\mathrm{bulk}}_N+u$. Using $\frac12\le\mathcal B(h)\le\frac12e^{8h}$ (\cref{rem:inf-bessel}), we have
\[
|c_Nt-h_N|\le\frac{c_N}4|\log\mathcal B(h_N)|+c_NU\le c_N(2H+1+U)\to0 .
\]
For $N$ large, we have $0\le c_Nt\le H$. Note that $J_Ne^{-4t}=e^{-4u}/\mathcal B(h_N)$ by \eqref{wf-bulk-center}. Then \eqref{wf-bulk-information} gives
\[
\cI_N(t)=\frac{J_Ne^{-4t}}2\Big(2\mathcal B(c_Nt)+O_H(c_N+E_N)\Big)=e^{-4u}\,\frac{\mathcal B(c_Nt)}{\mathcal B(h_N)}+O_{H,U}(c_N+E_N).
\]
We also have $|\mathcal B(c_Nt)-\mathcal B(h_N)|\le4e^{8H}|c_Nt-h_N|\to0$ and $\mathcal B(h_N)\ge1/2$, by \cref{rem:inf-bessel}. We conclude that $\sup_{u\in K}|\cI_N(T^{\mathrm{bulk}}_N+u)-e^{-4u}|\to0$ on $F_{C_{\mathrm{gr}}}$. With $u=0$, \eqref{eq:inf-root-bracket} gives $|T^{\mathrm{bulk}}_N-\tau_N|\to0$ on $F_{C_{\mathrm{gr}}}$, which proves the convergence in probability after letting $\eta\downarrow0$. Using \eqref{wf-all-horizon-information} and \eqref{eq:hotf-G-lipschitz}, we also find that $\sup_{u\in K}|D_N(T^{\mathrm{bulk}}_N+u)-\Psi(u)|\to0$ in probability. Because $T^{\mathrm{bulk}}_N\to\infty$, \cref{cor:model-profile-cutoff} then gives the second limit in \eqref{wf-goe-cutoff} with $T^{\mathrm{bulk}}_N$ in place of $\tau_N$. Finally, if $h_N\to0$, then $\mathcal B(h_N)\to\mathcal B(0)=1/2$, and $T^{\mathrm{bulk}}_N-\frac14\log(J_N/2)=\frac14\log(2\mathcal B(h_N))\to0$.

\paragraph{Diverging $h_N$.}
Let $h_N\to\infty$. For $N$ large, $c_N\le1/2$, and since $J_N\le N$, we have $c_N\log N\ge c_N\log J_N=4h_N\to\infty$. For $N$ large, it follows that $c_N\ge1/\log N$ and $|\log c_N|\le\log\log N$. Recalling that $\log A_c=\frac12\log c+3\log(1-c)-2\log(1+c)-\log(4\sqrt\pi)$, we find $|\log A_{c_N}|\le\frac12\log\log N+C_0$ with a universal $C_0$. Fix a compact set $K$, and for $u\in K$ let $t=t_N(u)=T_N(c_N)+u/g_N$. By \eqref{wf-edge-center},
\[
4g_Nt=\log N-\frac32\log\log N+\log A_{c_N}+4u,\qquad Ne^{-4g_Nt}=\frac{(\log N)^{3/2}e^{-4u}}{A_{c_N}} .
\]
The first identity gives $4g_Nt/\log N\to1$ uniformly in $u\in K$. As $g_N\in[1/4,1]$, for $N$ large we have $t\le2\log N$ and $c_Nt\ge c_N\log N/5\to\infty$.

We now use \cref{lem:hotf-transfer,prop:hotf-edge} with $c_1=1/2$. On $F_{C_{\mathrm{gr}}}$, for $N$ large, we have $\|\ell_N-\gamma\|_\infty\le E_N\le1/16$ and $c_NE_Nt\le E_N\log N\le1/4$ for all $u\in K$. Let $U=\sup\bigl(\{0\}\cup\{|u|:u\in K\}\bigr)$. By the second identity in the last display, $\sqrt N\,e^{-2g_Nt}=A_{c_N}^{-1/2}(\log N)^{3/4}e^{-2u}$. Then the first bound in \eqref{eq:hotf-information-transfer}, with $C_2$ the constant of \cref{lem:hotf-transfer} for $c_1=1/2$, together with $1+t\le3\log N$, implies that
\[
\sup_{u\in K}\Big|\sqrt{2\cI_N(t)}-\Big(N\int\eta_t^2\rho_{\mathrm{sc}}\Big)^{1/2}\Big|\le3C_2e^{2U}\,\frac{c_N}{\sqrt{A_{c_N}}}\,E_N(\log N)^{7/4}\le36C_2e^{2U}E_N(\log N)^{7/4},
\]
where $\eta_t$ is the continuum relative error of \cref{sec:hotf-continuum} with $c=c_N$. In the last inequality, we used that $c\,A_c^{-1/2}=2\pi^{1/4}c^{3/4}(1+c)(1-c)^{-3/2}\le6\sqrt2\,\pi^{1/4}c^{3/4}\le12$ for $0<c\le1/2$. The right side tends to zero, because $E_N=(C_{\mathrm{gr}}+7)N^{-5/12}$. No assumption that $A_{c_N}$ is bounded away from zero is needed, since the factor $c_N$ in \eqref{eq:hotf-information-transfer} compensates $A_{c_N}^{-1/2}$. Because $c_Nt\to\infty$ uniformly in $u\in K$, we may use \eqref{hp-continuum-information}, and we find
\[
\begin{split}
\frac N2\int\eta_t^2\rho_{\mathrm{sc}}&=\frac N2K_{c_N}t^{-3/2}e^{-4g_Nt}\big(1+o(1)\big)\\
&=\frac{K_{c_N}(4g_N)^{3/2}}{2A_{c_N}}\,e^{-4u}\big(1+o(1)\big)=e^{-4u}\big(1+o(1)\big),
\end{split}
\]
uniformly in $u\in K$. Here we used $t^{-3/2}=(4g_N)^{3/2}(\log N)^{-3/2}(1+o(1))$ and the identity $A_c=4K_cg^{3/2}$ of \eqref{eq:hotf-constants}, valid for every $c\in(0,1)$. Combining the last two displays, we obtain $\sup_{u\in K}|\cI_N(t_N(u))-e^{-4u}|\to0$ on $F_{C_{\mathrm{gr}}}$.

Taking $u=0$ in \eqref{eq:inf-root-bracket}, we find that $|T_N(c_N)-\tau_N|\to0$ on $F_{C_{\mathrm{gr}}}$, and letting $\eta\downarrow0$ gives the convergence in probability. By \eqref{wf-all-horizon-information} and \eqref{eq:hotf-G-lipschitz}, we also have $\sup_{u\in K}|D_N(T_N(c_N)+u/g_N)-\Psi(u)|\to0$ in probability, which is the first limit in \eqref{wf-edge-profile}. Because $g_NT_N(c_N)\to\infty$, the distance $D_N$ has cutoff profile $\Psi$ with center $T_N(c_N)$ and window $1/g_N$, and \cref{cor:model-profile-cutoff} gives the second limit in \eqref{wf-edge-profile}. This completes the proof.
\end{proof}

\part{Low temperature}\label{part:cold}
\chapter{Fixed low temperature}\label{sec:cold-fixed}

In this section, we determine the total-variation profile of the dynamics at a fixed rescaled inverse temperature $c>1$, which is case (5) of \cref{thm:intro-main}. The result is \cref{cq-full-profile}, with its consequence for cutoff \cref{cq-cutoff-clock}. Both are deduced in \cref{sec:coldf-goe-proof} from a deterministic statement about sequences of spectra, \cref{thm:coldf-deterministic}, whose proof occupies the rest of the section. Along the way, we prove \cref{mesocold-prop:stationary-graph}, which compares the Gibbs measure, written in graph coordinates over the top eigencoordinate, with a product of Gaussian laws. That estimate is uniform in the top fraction $\theta_N$, and \cref{sec:cold-meso} uses it when $\theta_N\to0$.

We use the conventions of \cref{sec:model}: the reflection symmetry \cref{lem:model-symmetry}, the facts on total variation in \cref{lem:model-tv}, the profiles and their properties in \cref{cot-profile}, the passage from pointwise convergence to profiles and mixing times in \cref{hp-monotone-profile-transfer}, and the removal of localizations in \cref{lem:model-localization}. The random-matrix inputs to the proof of \cref{cq-full-profile} are the eigenvalue gaps at fixed confidence (\cref{sp-fixed-confidence-geometry}) and rigidity and convergence at the edge (\cref{sp-goe-rigidity}), from which we deduce a law of large numbers for the inverse gaps (\cref{lem:coldf-inverse-gap-lln}). We also use the representation of the dynamics through the unnormalized process (\cref{cq-ce-source-valid-unshifted-matrix-lift}) and the following results of \cref{sec:scores}: the Bismut-type bound for scores over a final time interval (\cref{csr-thm:reset}), the generator and the scores in graph coordinates and the score of a marginal (\cref{lem:score-chart-generator,lem:score-chart,lem:score-marginal-score}), the Gaussian logarithmic Sobolev inequality \eqref{eq:score-gaussian-lsi}, the time derivative of the conditional relative entropy (\cref{prop:score-entropy-identity}), the bounds on weighted logarithms (\cref{cce-lem:weighted-logs}), the passage from weak convergence to total variation by Gaussian smoothing (\cref{csh-thm:weak-to-tv,csh-lem:convolution-fisher}), and the final comparison of product measures (\cref{ccf-lem:finite-product-closure}).

\section{Results and outline}\label{sec:coldf-results}\label{cq-statements}

\subsection{The main result}

Fix $c>1$ and let $W_N$ be a GOE matrix with eigenvalues $\lambda_1\ge\cdots\ge\lambda_N$. As in \eqref{eq:model-raw} and \eqref{eq:model-cold-parameters}, we set
\[
a_i=\frac c2(\lambda_1-\lambda_i),\qquad
F(x)=\sum_{i=2}^Na_ix_i^2,\qquad
\theta_N=1-\frac1N\sum_{i=2}^N\frac1{2a_i},\qquad
R_N=Na_2,
\]
so that $L=\Delta_{S_N}-\nabla_{S_N}F\cdot\nabla_{S_N}$ and $\pi_{N,c}\propto e^{-F}\nu_N$. Almost surely the eigenvalues are distinct, so $0=a_1<a_2<\cdots<a_N$. Let $\theta=1-1/c$, and define the centers
\begin{equation}\label{eq:coldf-centers}
T_N''=\begin{cases}
\dfrac{\log R_N}{4a_2},&R_N>1,\\
1,&R_N\le1,
\end{cases}
\qquad
T_N=\begin{cases}
\dfrac{\log(2\theta_NR_N)}{4a_2},&\theta_N>0\text{ and }2\theta_NR_N>1,\\
1,&\text{otherwise}.
\end{cases}
\end{equation}
Both centers are positive. The events on which the second formulas are used have probabilities tending to zero (\cref{lem:coldf-goe} below), so that $T_N''=\log R_N/(4a_2)$ and $T_N=\log(2\theta_NR_N)/(4a_2)$ with probability tending to one. For $t<0$ we set $D_N(t)=D_N(0)$, so that expressions such as $D_N(T_N''+u/a_2)$ are defined for all $u\in\R$; this convention does not change the mixing times. Recall the profiles $\cV$ and $\cV_\theta$ from \eqref{eq:model-cauchy-profiles}, and recall from \cref{cot-profile} that $\cV_\theta(u)=\cV(u-\log(2\theta)/4)$.

\begin{theorem}[Profile at fixed low temperature]\label{cq-full-profile}
Fix $c>1$ and let $\theta=1-1/c$. Then $D_N$ has cutoff profile $\cV$ with center $T_N$ and window $a_2^{-1}$, in the sense of \cref{def:model-cutoff}. Equivalently, for every compact set $K\subset\R$,
\begin{equation}\label{eq:coldf-main}
\sup_{u\in K}\big|D_N(T_N''+u/a_2)-\cV_\theta(u)\big|\longrightarrow0
\end{equation}
in probability. For every compact interval $I\subset(0,1)$,
\[
\sup_{\eps\in I}\big|a_2\big(t_N(\eps)-T_N''\big)-\cV_\theta^{-1}(\eps)\big|\to0,
\qquad
\sup_{\eps\in I}\big|a_2\big(t_N(\eps)-T_N\big)-\cV^{-1}(\eps)\big|\to0,
\]
in probability, and $a_2t_N(\eps)/\log N\to1/12$ in probability for every $\eps\in(0,1)$. For finitely many fixed values $c_1,\dots,c_m>1$, these conclusions hold simultaneously for the same matrices $W_N$.
\end{theorem}

The centers are random through the first spectral gap $\lambda_1-\lambda_2$, which is of order $N^{-2/3}$, and through $\theta_N$. By \cref{sp-goe-rigidity}, $N^{2/3}a_2$ converges in distribution to $c\Delta_2/2$, where $\Delta_2$ is almost surely positive and finite (see \cref{lem:coldf-goe}). We make no statement with a deterministic center.

\begin{corollary}[Cutoff at fixed low temperature]\label{cq-cutoff-clock}
Fix $c>1$. For every fixed $\eta\in(0,1)$,
\[
D_N\big((1-\eta)T_N''\big)\to1,\qquad D_N\big((1+\eta)T_N''\big)\to0
\]
in probability. For every $\eps\in(0,1)$, we have $t_N(\eps)=T_N''+O_{\PP}(a_2^{-1})$, and $\log(a_2^{-1})/\log N\to2/3$ in probability. Further, $D_N(T_N''+\omega_N/a_2)\to0$ in probability for every deterministic sequence $\omega_N\to\infty$.
\end{corollary}

The proofs of \cref{cq-full-profile,cq-cutoff-clock} are given in \cref{sec:coldf-goe-proof}.

\subsection{Deterministic hypotheses}

The dynamical estimates of this section are statements about a fixed sequence of spectra. Throughout the section, $N\ge3$, and $0=a_1<a_2\le a_3\le\cdots\le a_N$ are real numbers, which may depend on $N$. We define $F$, $L$, $\pi$, $\theta_N$, and $R_N$ by the formulas above, write $P_t=e^{tL}$, and set
\[
D_N(t)=\|\nu_NP_t-\pi\|_{\TV},\qquad t_N(\eps)=\inf\{t\ge0:D_N(t)\le\eps\},
\]
with $D_N(t)=D_N(0)$ for $t<0$. For the model, these are the quantities of \cref{sec:model}, by \eqref{eq:model-raw} and the reduction to eigencoordinates.

\begin{definition}[Hypotheses at low temperature]\label{def:coldf-hypotheses}
Let $\theta_*\in(0,1)$ and $B,c_*,C_*>0$. We say that $(a_i)$ satisfies $\mathrm H(\theta_*,B,c_*,C_*)$ if
\begin{equation}\label{eq:coldf-H}
\theta_N\ge\theta_*,\qquad a_N\le B,\qquad
a_j\ge c_*(j-1)^{2/3}N^{-2/3}\quad(2\le j\le N),\qquad
a_2\le C_*N^{-2/3}.
\end{equation}
For $k\ge3$, $\varpi>0$, and $D_k\ge1$, we say that $(a_i)$ satisfies $\mathrm H_k(\varpi,D_k)$ if
\begin{equation}\label{eq:coldf-Hk}
\frac{a_3}{a_2}\ge1+\varpi,\qquad \frac{a_k}{a_2}\le D_k.
\end{equation}
A sequence of spectra satisfies these hypotheses if it does so for all sufficiently large $N$, with constants independent of $N$.
\end{definition}

Recall that the first condition in \eqref{eq:coldf-H} says that the Gaussian vector $(Z_i)_{i\ge2}$ with independent coordinates of variances $(2a_i)^{-1}$ has mean squared norm at most $(1-\theta_*)N$. The other conditions give a lower bound of order $((j-1)/N)^{2/3}$ on each $a_j$ and the two-sided bound $c_*N^{-2/3}\le a_2\le C_*N^{-2/3}$; an upper bound on $a_k/a_2$ is imposed separately in $\mathrm H_k(\varpi,D_k)$. The condition $\mathrm H_3(\varpi,D_3)$ is used in two places. Its lower bound separates the third gap from the second, and in \cref{thm:coldf-finite-coordinates} it ensures that the standardized coordinates $x_j$, $j\ge3$, have standard Gaussian limits. Its upper bound controls the singular factor of the Gibbs measure in graph coordinates in \cref{mesocold-prop:stationary-graph}. We record some elementary consequences.

\begin{lemma}[Consequences of the hypotheses]\label{lem:coldf-consequences}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$. Then the following hold.
\begin{enumerate}
\item We have $c_*N^{1/3}\le R_N\le C_*N^{1/3}$, and $F\le BN$ on $S_N$.
\item We have $a_2^2\sum_{j=2}^Na_j^{-2}\le C_0$, where $C_0=(C_*/c_*)^2\sum_{n\ge1}n^{-4/3}$.
\item For every $t>0$, we have $\sum_{j=2}^Ne^{-4a_jt}\le C_1Nt^{-3/2}$, where $C_1$ depends only on $c_*$.
\item We have $\theta_N\le1-(N-1)/(2BN)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first claim follows from $a_2\ge c_*N^{-2/3}$, $a_2\le C_*N^{-2/3}$, and $F(x)\le a_N|x|^2$. For the second, we have $a_2^2a_j^{-2}\le C_*^2c_*^{-2}(j-1)^{-4/3}$. For the third, we note that the function $u\mapsto e^{-4c_*tu^{2/3}N^{-2/3}}$ is decreasing on $[0,\infty)$, which implies that
\[
\sum_{j=2}^Ne^{-4a_jt}\le\sum_{n\ge1}e^{-4c_*tn^{2/3}N^{-2/3}}\le\int_0^\infty e^{-4c_*tu^{2/3}N^{-2/3}}\,du=\frac{3\sqrt\pi}{4}\,(4c_*t)^{-3/2}N,
\]
where we substituted $w=4c_*tu^{2/3}N^{-2/3}$ and used $\int_0^\infty w^{1/2}e^{-w}\,dw=\sqrt\pi/2$. The last claim follows from $a_j\le B$.
\end{proof}

\subsection{The deterministic theorem}

For $u\in\R$, we write
\[
t_u=T_N''+\frac u{a_2}
\]
for the time at offset $u$. Under $\mathrm H(\theta_*,B,c_*,C_*)$, we have $R_N\ge c_*N^{1/3}>1$ for large $N$, and then $t_u=\log R_N/(4a_2)+u/a_2$ and $a_2t_u=\log R_N/4+u\to\infty$. In particular, $t_u>0$ for large $N$.

\begin{theorem}[Deterministic profile]\label{thm:coldf-deterministic}
Let $(a_i)$ be a sequence of spectra satisfying $\mathrm H(\theta_*,B,c_*,C_*)$ and $\mathrm H_3(\varpi,D_3)$, and suppose that $\theta_N\to\theta$ for some $\theta\in(0,1)$. Then the following hold.
\begin{enumerate}
\item For every compact set $K\subset\R$, we have $\sup_{u\in K}|D_N(t_u)-\cV_\theta(u)|\to0$.
\item For every compact interval $I\subset(0,1)$, we have $\sup_{\eps\in I}|a_2(t_N(\eps)-T_N'')-\cV_\theta^{-1}(\eps)|\to0$.
\item Let $T_N$ be as in \eqref{eq:coldf-centers}, so that $T_N=\log(2\theta_NR_N)/(4a_2)$ for large $N$. For every compact set $K\subset\R$ and every compact interval $I\subset(0,1)$, we have $\sup_{u\in K}|D_N(T_N+u/a_2)-\cV(u)|\to0$ and $\sup_{\eps\in I}|a_2(t_N(\eps)-T_N)-\cV^{-1}(\eps)|\to0$.
\end{enumerate}
\end{theorem}

The second part gives exact limits for the differences of mixing times on the scale $a_2^{-1}$: for $0<\eps<\eps'<1$, we have $a_2(t_N(\eps)-t_N(\eps'))\to\cV_\theta^{-1}(\eps)-\cV_\theta^{-1}(\eps')>0$. The proof of \cref{thm:coldf-deterministic} is completed in \cref{sec:coldf-assembly}.

\subsection{Outline of the proof}\label{sec:coldf-outline}

We first describe the mechanism, which is visible in the unnormalized process of \cref{sec:process}. Let $Y$ solve
\begin{equation}\label{eq:coldf-Y}
dY_j=-2a_jY_j\,dt+\sqrt{2/N}\,|Y|\,dB_j,\qquad Y(0)=X_0\sim\nu_N,
\end{equation}
so that $X=\sqrt N\,Y/|Y|$ is the diffusion generated by $L$ and started from $\nu_N$. The first coordinate $Y_1$ is a martingale, because $a_1=0$, while the coordinates $Y_j$, $j\ge2$, are pulled toward zero at rate $2a_j$.
\begin{itemize}
\item \emph{Gaussian approximation at time $t_{\mathrm p}$.} At the time $t_{\mathrm p}=(\log N)/100$, the coordinates $(Y_1(t_{\mathrm p}),Y_2(t_{\mathrm p}))$ are close in total variation to a pair $\theta^{-1/2}(g_1,g_2)$ of independent centered Gaussian variables with variance $\theta^{-1}$. They are built from the initial point and the noise up to time $t_{\mathrm p}$.
\item \emph{Growth of the top coordinate.} The martingale $Y_1$ barely moves after $t_{\mathrm p}$, while $|Y|^2$ relaxes to $Y_1(t_{\mathrm p})^2/\theta_N$. After normalization, the top eigencoordinate carries the fraction $\theta_N$ of the squared norm, and $X_1$ grows from order one to $\sqrt{\theta N}$.
\item \emph{The ratio of the first two coordinates.} The second coordinate decays like $e^{-2a_2t}$. At time $t_u$, its standardized value $\sqrt{2a_2}\,X_2(t_u)$ is approximately
\[
\sqrt{2a_2N\theta_N}\,e^{-2a_2t_u}\,\frac{Y_2(t_{\mathrm p})}{|Y_1(t_{\mathrm p})|}+G
=\sqrt{2\theta_N}\,e^{-2u}\,\frac{Y_2(t_{\mathrm p})}{|Y_1(t_{\mathrm p})|}+G,
\]
where $G$ is a standard Gaussian variable produced by the noise in coordinate $2$ during the last time interval of length of order $a_2^{-1}$, independent of $(g_1,g_2)$. The ratio $g_2/|g_1|$ has the standard Cauchy law, which gives the profile $\cV_\theta$.
\item \emph{The remaining coordinates.} We retain all coordinates $x_j$ with $a_j\le Aa_2$, where $A=16/r$ and $r>0$ is a fixed constant chosen in \cref{sec:coldf-selected}; by \cref{lem:coldf-bounded-head}, their number is bounded. On the support of a cutoff function that vanishes on $\{x_1^2<rN/2\}$, the Gaussian logarithmic Sobolev inequality bounds the conditional relative entropy of the other coordinates given the retained ones by $(32a_2)^{-1}$ times its dissipation. The resulting contraction rate $16a_2$ is four times the rate $4a_2$ that sets the profile, and it absorbs an initial value of order $N$. We show that the conditional law of the coordinates $x_j$ with $a_j>Aa_2$ given the retained ones is close to its equilibrium at time $t_u$.
\end{itemize}

The ratio of two independent centered Gaussian variables is a classical construction of the Cauchy law; see \cite{Marsaglia1965}. The exponential relaxation of the dynamics on the time scale $N^{2/3}$, governed by the random first spectral gap, was identified at zero temperature by Fyodorov, Perret, and Schehr \cite{FyodorovPerretSchehr2015}; see also the study of finite-size effects by Barbier, de Freitas Pimenta, Cugliandolo, and Stariolo \cite{BarbierDeFreitasPimentaCugliandoloStariolo2021}. The hitting-time bounds of orders $N^{2/3}$ and $N^{2/3}\log N$ in \cite[Section~3, Theorem~3.3]{Yu2024} concern gradient descent on the sphere started from the uniform distribution, and the time it needs to reach a fixed overlap with an extreme eigenvector. In a spherical quadratic model with a large spike, Gheissari, Grant, and Yu proved fast mixing from symmetric initial laws at low temperature \cite[Theorem~1.2]{GheissariGrantYu2026}.
The renewal structure of the mean squared norm in \cref{sec:coldf-process} is the finite-dimensional counterpart of the self-consistent equation of Cugliandolo and Dean \cite[(II.4)--(II.7)]{CugliandoloDean1995}.

The proof proceeds in the following steps.
\begin{enumerate}
\item In \cref{sec:coldf-stationary}, we compare the Gibbs measure in graph coordinates with the Gaussian product law $G=\bigotimes_{j\ge2}\cN(0,(2a_j)^{-1})$, including the singular factor $(1-|y|^2/N)^{-1/2}$ of the graph parametrization (\cref{mesocold-prop:stationary-graph}).
\item In \cref{sec:coldf-process}, we compute the mean of $|Y|^2$ through a renewal equation (\cref{lem:coldf-renewal}). In \cref{sec:coldf-entrance}, we deduce that at the time $T_{\mathrm e}=\chi_N/a_2$, with $\chi_N\to\infty$ slowly, the diffusion lies in a fixed spherical cap $\{x_1^2\ge\sigma N\}$ outside an event of small fixed probability (\cref{prop:coldf-entrance}). We also show that the uniformly initialized path, reweighted by a bounded measurable function of its past at entrance, stays in a slightly larger cap for times of order $\log R_N/a_2$ (\cref{prop:coldf-residence}).
\item In \cref{sec:coldf-bounded-head}, we show that for every fixed $A>1$ the number of coordinates $x_j$ with $a_j\le Aa_2$ is bounded (\cref{lem:coldf-bounded-head}). For densities that vanish outside a cap, we prove a logarithmic Sobolev inequality for the conditional relative entropy of the other coordinates given these, with constant of order $(Aa_2)^{-1}$ (\cref{lem:coldf-coarse-lsi}).
\item In \cref{sec:coldf-gaussian}, we prove the Gaussian limit of the first coordinates of $Y(t_{\mathrm p})$ (\cref{prop:coldf-initial-coordinates}). In \cref{sec:coldf-finite}, we prove that $X_1(t_u)^2/N\to\theta$ (\cref{prop:coldf-normalization}) and identify the weak limit of finitely many standardized coordinates (\cref{thm:coldf-finite-coordinates}).
\item In \cref{sec:coldf-selected}, we weight the path law by a smooth function of the position at the time $T_{\mathrm e}$, with values in $[0,1]$, which vanishes outside a cap and has mean at least $1-\eps$. We multiply the endpoint law by a cutoff function that depends only on $x_1^2$ and vanishes outside a larger cap. We describe the density of this law and prove bounds on the cutoff, on the density, and on the scores (\cref{lem:coldf-selected-density,lem:coldf-collar,lem:coldf-cutoff,lem:coldf-scores,lem:coldf-density,lem:coldf-marginal-score}).
\item In \cref{sec:coldf-entropy}, we show that the relative entropy of the conditional law of the coordinates $x_j$ with $a_j>Aa_2$ given the retained ones, under the weighted law multiplied by the cutoff and normalized, with respect to its Gaussian equilibrium, tends to zero at the times $t_u$ (\cref{lem:coldf-initial-entropy,prop:coldf-conditional-entropy}). The initial value is of order $N$, and the contraction rate is $16a_2$.
\item In \cref{sec:coldf-head}, we upgrade the weak limit of finitely many standardized coordinates to convergence in total variation (\cref{prop:coldf-finite-head-tv}), and \cref{cq-hc-head-smoothing} is its case of the second coordinate. In \cref{sec:coldf-assembly}, we combine these estimates and prove \cref{thm:coldf-deterministic}. The number of retained coordinates may depend on $N$, and we pass to subsequences on which it is constant.
\end{enumerate}

\Cref{tab:coldf-parameters} lists the parameters of the proof in the order in which they are chosen. All constants in the estimates below depend only on the parameters chosen before them in the table.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}@{}}
\toprule
Parameter & Role & Depends on\\
\midrule
$\theta_*,B,c_*,C_*$; $\varpi,D_3$ & spectral constants, \eqref{eq:coldf-H}--\eqref{eq:coldf-Hk} & fixed\\
$\eps\in(0,1/8)$ & loss allowed in the weight $\Psi$ of \eqref{eq:coldf-weight} & fixed\\
$h,M$; $\sigma_{\mathrm e},\sigma_0$ & bounds of \cref{prop:coldf-entrance} with loss $\eps/2$; caps $\{x_1^2\ge\sigma_{\mathrm e}N\}$ and $\{x_1^2>\sigma_0N\}$ for the weight & $\eps$, spectral constants\\
$r$ & cutoff cap, \eqref{eq:coldf-r}; residence in $\{x_1^2\ge2rN\}$ & $\sigma_0,\theta_*$\\
$A=16/r$, $M_A$; $J_N$ & threshold for the retained coordinates and bound on their number; last retained index, \eqref{eq:coldf-bounded-head} & $r,c_*,C_*$; $J_N$ also on $N$ and the spectrum\\
$\psi,\chi,\eta$ & cutoff functions in \eqref{eq:coldf-eta} & $r$\\
$1/8$ & Young's inequality for the two gradient terms in the entropy estimate & numerical\\
$u$, or a compact set $K$ & offset of the time $t_u$ & fixed\\
$N\to\infty$ & determines $\chi_N=\sqrt{\log\log N}$, $T_{\mathrm e}=\chi_N/a_2$, $t_0$, $t_1$, $t_{\mathrm p}=(\log N)/100$, and $p_N$ in \eqref{eq:coldf-pN} & all of the above\\
$M_*\to\infty$, $r_0\downarrow0$ & last noise interval and restriction to $\{|Y_1(t_{\mathrm p})|\ge r_0\}$ in \cref{thm:coldf-finite-coordinates} & after $N\to\infty$\\
$\delta\downarrow0$ & loss in the weight used in \cref{prop:coldf-finite-head-tv}; $\delta$ is fixed before $N\to\infty$, and the smoothing scale of \cref{csh-thm:weak-to-tv} tends to zero before $\delta\downarrow0$ & after $N\to\infty$\\
$\eps\downarrow0$ & removal of the weight & last\\
\bottomrule
\end{tabular}
\caption{Parameters in the proof of \cref{thm:coldf-deterministic}, in the order in which they are chosen.}
\label{tab:coldf-parameters}
\end{table}

\subsection{Proof of the main result}\label{sec:coldf-goe-proof}

We now deduce \cref{cq-full-profile,cq-cutoff-clock} from \cref{thm:coldf-deterministic}. The spectral input consists of the eigenvalue gaps at fixed confidence of \cref{sp-fixed-confidence-geometry}, rigidity and convergence at the edge (\cref{sp-goe-rigidity}), and the following law of large numbers for the inverse gaps, which we deduce from them.

\begin{lemma}[A law of large numbers for the inverse gaps]\label{lem:coldf-inverse-gap-lln}
Let $\lambda_1\ge\cdots\ge\lambda_N$ be the eigenvalues of $W_N$. Then
\begin{equation}\label{eq:coldf-inverse-gap-lln}
\frac1N\sum_{i=2}^N\frac1{\lambda_1-\lambda_i}\longrightarrow1\quad\text{in probability}.
\end{equation}
\end{lemma}

The left side of \eqref{eq:coldf-inverse-gap-lln} is defined on the event $\{\lambda_1>\lambda_2\}$, and we set it equal to zero on its complement. Since the ordered eigenvalues are continuous functions of the entries of $W_N$, this defines a random variable. The complement has probability zero, because the eigenvalues of $W_N$ are almost surely distinct: the discriminant of the characteristic polynomial is a nonzero polynomial in the independent entries, whose zero set has Lebesgue measure zero, and the entries have a joint density. The limit $1$ equals $\lim_{E\downarrow2}\mathfrak m_{\mathrm{sc}}(E)$, with $\mathfrak m_{\mathrm{sc}}$ as in \eqref{eq:spec-stieltjes}.

\begin{proof}
We write $I_N$ for the left side of \eqref{eq:coldf-inverse-gap-lln}. Fix $\eta\in(0,1)$, and let $\mathcal G_N^{\eta/2}$ and $c_{\eta/2}$ be as in \cref{sp-fixed-confidence-geometry}. Then $\liminf_N\PP(\mathcal G_N^{\eta/2})\ge1-\eta/2$, and by \eqref{sp-indexed-raw-gaps}, on $\mathcal G_N^{\eta/2}$ and for large $N$,
\begin{equation}\label{eq:coldf-lln-lower}
\lambda_1-\lambda_i\ge c_{\eta/2}(i-1)^{2/3}N^{-2/3}\qquad(2\le i\le N).
\end{equation}
In particular $\lambda_1>\lambda_2$ there. Fix $\alpha\in(0,1/2)$ and let $m=\lfloor\alpha N\rfloor$, so that $m\ge2$ for large $N$. We split the sum defining $I_N$ at the index $m$.

\paragraph{The first indices.} By \eqref{eq:coldf-lln-lower}, on $\mathcal G_N^{\eta/2}$,
\begin{equation}\label{eq:coldf-lln-edge}
0\le\frac1N\sum_{i=2}^m\frac1{\lambda_1-\lambda_i}\le\frac{N^{-1/3}}{c_{\eta/2}}\sum_{k=1}^{m-1}k^{-2/3}\le\frac3{c_{\eta/2}}\Big(\frac mN\Big)^{1/3}\le\frac3{c_{\eta/2}}\,\alpha^{1/3}.
\end{equation}
In the second inequality, we compared the sum with $\int_0^{m-1}s^{-2/3}\,ds=3(m-1)^{1/3}$.

\paragraph{Comparison with the quantiles.} By \cref{sp-goe-rigidity}, choose $C=C_\eta$ and $N_0$ such that the event $F=F_C$ in \eqref{sgl-rigidity-input} has probability at least $1-\eta/2$ for $N\ge N_0$. On $F$, we have $|\lambda_i-\gamma_i|\le C N^{-5/12}$ for all $i$, and \cref{lem:spec-quantiles} with $i=1$ gives $|\lambda_1-2|\le C N^{-5/12}+7N^{-2/3}$. Then
\[
\max_{2\le i\le N}\big|(\lambda_1-\lambda_i)-(2-\gamma_i)\big|\le e_N,\qquad e_N=2C N^{-5/12}+7N^{-2/3}.
\]
For $i>m$, we have $i/N>\alpha$, and \cref{lem:spec-quantiles} gives $2-\gamma_i\ge d_\alpha$ with $d_\alpha=(3\pi\alpha/2)^{2/3}$. For large $N$, we have $e_N\le d_\alpha/2$, so that $\lambda_1-\lambda_i\ge d_\alpha/2$ for $i>m$. Writing the difference of the inverses over a common denominator, we obtain, on $F$ and for large $N$,
\begin{equation}\label{eq:coldf-lln-bulk}
\frac1N\sum_{i=m+1}^N\Big|\frac1{\lambda_1-\lambda_i}-\frac1{2-\gamma_i}\Big|\le\frac{2e_N}{d_\alpha^2}.
\end{equation}

\paragraph{The sum over the quantiles.} The map $x\mapsto\int_x^2\rho_{\mathrm{sc}}(y)\,dy$ is a continuous, strictly decreasing bijection from $[-2,2]$ onto $[0,1]$. Let $Q_{\mathrm{sc}}\colon[0,1]\to[-2,2]$ be its inverse, which is continuous, and let $\phi(s)=(2-Q_{\mathrm{sc}}(s))^{-1}$ for $0<s\le1$. Then $\gamma_i=Q_{\mathrm{sc}}(i/N)$. Since $\rho_{\mathrm{sc}}(x)\le\pi^{-1}\sqrt{2-x}$, we have $s\le2(2-Q_{\mathrm{sc}}(s))^{3/2}/(3\pi)$, that is,
\begin{equation}\label{eq:coldf-lln-quantile}
\phi(s)\le\Big(\frac2{3\pi s}\Big)^{2/3}\qquad(0<s\le1),
\end{equation}
which is the lower bound of \cref{lem:spec-quantiles} for a continuous index. The function $\phi$ is continuous on $[\alpha/2,1]$, and we let $\omega_\alpha$ be its modulus of continuity there. For large $N$, we have $m/N\ge\alpha/2$, and comparing each term $N^{-1}\phi(i/N)$ with $\int_{(i-1)/N}^{i/N}\phi$, we find
\[
\Big|\frac1N\sum_{i=m+1}^N\phi\Big(\frac iN\Big)-\int_{m/N}^1\phi(s)\,ds\Big|\le\omega_\alpha(1/N).
\]
Since $|m/N-\alpha|\le1/N$ and $\phi\le C_\alpha=(4/(3\pi\alpha))^{2/3}$ on $[\alpha/2,1]$ by \eqref{eq:coldf-lln-quantile}, we obtain
\begin{equation}\label{eq:coldf-lln-riemann}
\Big|\frac1N\sum_{i=m+1}^N\frac1{2-\gamma_i}-\int_\alpha^1\phi(s)\,ds\Big|\le\omega_\alpha(1/N)+\frac{C_\alpha}N .
\end{equation}
Substituting $x=Q_{\mathrm{sc}}(s)$, we find
\begin{equation}\label{eq:coldf-lln-integral}
\int_0^1\phi(s)\,ds=\int_{-2}^2\frac{\rho_{\mathrm{sc}}(x)}{2-x}\,dx=1 .
\end{equation}
For the last equality, we substitute $x=2\cos t$ with $0\le t\le\pi$, under which $\rho_{\mathrm{sc}}(x)\,dx/(2-x)$ becomes $\pi^{-1}(1+\cos t)\,dt$, up to orientation. By \eqref{eq:coldf-lln-quantile}, we have
\[
0\le1-\int_\alpha^1\phi(s)\,ds=\int_0^\alpha\phi(s)\,ds\le C_{\mathrm{sc}}\,\alpha^{1/3},\qquad C_{\mathrm{sc}}=3\Big(\frac2{3\pi}\Big)^{2/3}.
\]

\paragraph{Conclusion.} Combining \eqref{eq:coldf-lln-edge}, \eqref{eq:coldf-lln-bulk}, \eqref{eq:coldf-lln-riemann}, and the last display, we find that on $\mathcal G_N^{\eta/2}\cap F$, for large $N$,
\[
|I_N-1|\le\Big(\frac3{c_{\eta/2}}+C_{\mathrm{sc}}\Big)\alpha^{1/3}+\frac{2e_N}{d_\alpha^2}+\omega_\alpha(1/N)+\frac{C_\alpha}N .
\]
Let $\gamma>0$. We choose $\alpha$ such that the first term is less than $\gamma/2$. The other terms are deterministic and tend to zero as $N\to\infty$, and we obtain $\limsup_N\PP(|I_N-1|>\gamma)\le\limsup_N\PP((\mathcal G_N^{\eta/2}\cap F)^c)\le\eta$. As $\eta\in(0,1)$ is arbitrary, this proves \eqref{eq:coldf-inverse-gap-lln}.
\end{proof}

In the proof, the confidence $\eta$ is fixed before the index $m=\lfloor\alpha N\rfloor$, because the first indices are controlled by the lower bounds \eqref{eq:coldf-lln-lower} at fixed confidence; the convergence of the empirical eigenvalue distribution alone would not control them. The constants $c_\eta$ need not be bounded below as $\eta\to0$, and the proof gives no rate of convergence.

\begin{lemma}[Hypotheses for the GOE]\label{lem:coldf-goe}
Fix $c>1$, let $a_i=c(\lambda_1-\lambda_i)/2$, and let $\theta=1-1/c$. Then $\theta_N\to\theta$ in probability, and $N^{2/3}a_2$ and $(N^{2/3}a_2)^{-1}$ are tight. Further, for every $\eta\in(0,1)$ there exist constants $\theta_*\in(0,\theta)$, $B,c_*,C_*,\varpi>0$, and $D_3\ge1$, depending only on $c$ and $\eta$, and events $\mathcal G_N^\eta$ with $\liminf_N\PP(\mathcal G_N^\eta)\ge1-\eta$, such that for all sufficiently large $N$, on $\mathcal G_N^\eta$, the spectrum has distinct eigenvalues and satisfies $\mathrm H(\theta_*,B,c_*,C_*)$ and $\mathrm H_3(\varpi,D_3)$.
\end{lemma}

\begin{proof}
Since $2a_i=c(\lambda_1-\lambda_i)$, we have $\theta_N=1-c^{-1}N^{-1}\sum_{i\ge2}(\lambda_1-\lambda_i)^{-1}$, and \cref{lem:coldf-inverse-gap-lln} implies that $\theta_N\to1-1/c=\theta$ in probability. By the second part of \cref{sp-goe-rigidity}, $N^{2/3}a_2=c\Delta_{2,N}/2\Rightarrow c\Delta_2/2$, where $\Delta_2$ is almost surely positive and finite. This implies that $N^{2/3}a_2$ and its reciprocal are tight; for the reciprocal, we use the portmanteau theorem \cite[Section~2]{Billingsley1999} for the closed sets $[0,1/M]$, $M>0$. In particular, $R_N=N^{1/3}\cdot N^{2/3}a_2\to\infty$ and $\theta_NR_N\to\infty$ in probability, so that the events on which \eqref{eq:coldf-centers} uses the value $1$ have probabilities tending to zero.

Now fix $\eta\in(0,1)$. Let $\mathcal G_N'$ be the events of \cref{sp-fixed-confidence-geometry} with $\eta/3$ in place of $\eta$, and let $c_{\eta/3},C_{\eta/3}$ be the corresponding constants in \eqref{sp-indexed-raw-gaps}. We set
\[
c_*=\frac c2\,c_{\eta/3},\qquad B=C_*=\frac c2\,C_{\eta/3},\qquad\theta_*=\frac\theta2,\qquad D_3=2^{2/3}\frac{C_*}{c_*}.
\]
On $\mathcal G_N'$, for large $N$, we have $c_*(i-1)^{2/3}N^{-2/3}\le a_i\le C_*(i-1)^{2/3}N^{-2/3}$ for $2\le i\le N$. In particular, $a_N\le C_*=B$, $a_2\le C_*N^{-2/3}$, and $a_3/a_2\le D_3$, where $D_3\ge1$ because $C_*\ge c_*$. Further, $a_3/a_2=\Delta_{3,N}/\Delta_{2,N}$ converges in distribution to $\Delta_3/\Delta_2$, by the second part of \cref{sp-goe-rigidity} and the continuous mapping theorem \cite[Section~2]{Billingsley1999}, and $\Delta_3/\Delta_2>1$ almost surely, because the reflected GOE Airy point process is simple. We choose $\varpi>0$ such that $\PP(\Delta_3/\Delta_2\le1+\varpi)<\eta/3$, which is possible because these probabilities decrease to $\PP(\Delta_3/\Delta_2\le1)=0$ as $\varpi\downarrow0$. The portmanteau theorem for the closed set $(-\infty,1+\varpi]$ gives $\limsup_N\PP(a_3/a_2\le1+\varpi)<\eta/3$. Let $\mathcal G_N^\eta$ be the intersection of $\mathcal G_N'$, the events $\{a_3/a_2>1+\varpi\}$ and $\{\theta_N\ge\theta/2\}$, and the event that the eigenvalues are distinct. Since $\PP(\theta_N<\theta/2)\to0$ and the eigenvalues are almost surely distinct, we have $\liminf_N\PP(\mathcal G_N^\eta)\ge1-2\eta/3\ge1-\eta$. These events are measurable, since they are defined by inequalities between the ordered eigenvalues. For large $N$, on $\mathcal G_N^\eta$, the spectrum has distinct eigenvalues and satisfies $\mathrm H(\theta_*,B,c_*,C_*)$ and both inequalities of $\mathrm H_3(\varpi,D_3)$, with constants depending only on $c$ and $\eta$.
\end{proof}

\begin{proof}[Proof of \cref{cq-full-profile}]
Fix $u\in\R$ and $\gamma>0$. We first show that $D_N(t_u)\to\cV_\theta(u)$ in probability. Because $\theta_N\to\theta$ in probability, there exists a deterministic sequence $\zeta_N\downarrow0$ such that $\PP(|\theta_N-\theta|>\zeta_N)\to0$. Fix $\eta\in(0,1)$ and let $E_N=\mathcal G^\eta_N\cap\{|\theta_N-\theta|\le\zeta_N\}$. We claim that $\PP(E_N\cap\{|D_N(t_u)-\cV_\theta(u)|>\gamma\})\to0$. Suppose that this fails. Then there exist $\alpha>0$ and a subsequence $(N_k)$ along which this probability is at least $\alpha$; in particular, the event is nonempty. Recall that $D_N(t)$ depends on $W_N$ only through its eigenvalues (\cref{sec:model-model}). We may therefore choose, for each $k$, a spectrum in this event. The resulting deterministic sequence of spectra, indexed by $N_k$, satisfies $\mathrm H(\theta_*,B,c_*,C_*)$ and $\mathrm H_3(\varpi,D_3)$ with $\theta_{N_k}\to\theta$, and $|D_{N_k}(t_u)-\cV_\theta(u)|>\gamma$ for all $k$. This contradicts the first part of \cref{thm:coldf-deterministic}, whose proof applies verbatim along any subsequence of dimensions. We conclude from \cref{lem:model-localization} that $D_N(t_u)\to\cV_\theta(u)$ in probability.

Next, $D_N$ is nonincreasing (\cref{lem:model-tv}), $D_N(t)\to0$ as $t\to\infty$ (see the proof of \cref{cor:model-profile-cutoff}), and $a_2T_N''=\log R_N/4$ on $\{R_N>1\}$, which tends to infinity in probability by \cref{lem:coldf-goe}. Recall from \cref{cot-profile} that $\cV_\theta$ is continuous and strictly decreasing from $1$ to $0$. Using \cref{hp-monotone-profile-transfer} with $b_N=T_N''$, $w_N=a_2^{-1}$, and $V=\cV_\theta$, we obtain \eqref{eq:coldf-main} and the convergence of $a_2(t_N(\eps)-T_N'')$, uniformly for $\eps\in I$.

For the center $T_N$, we work on the event $\{R_N>1,\ \theta_N>0,\ 2\theta_NR_N>1\}$, whose probability tends to one by \cref{lem:coldf-goe}. On this event, $T_N+u/a_2=t_{u+\ell_N}$ with $\ell_N=\log(2\theta_N)/4$, and $\ell_N\to\log(2\theta)/4$ in probability. By \eqref{eq:coldf-main} applied on a compact neighborhood of $u+\log(2\theta)/4$ and the continuity of $\cV_\theta$, we have $D_N(T_N+u/a_2)\to\cV_\theta(u+\log(2\theta)/4)=\cV(u)$ in probability, where we used the third part of \cref{cot-profile}. On the same event, $a_2T_N=\log(2\theta_NR_N)/4$, which tends to infinity in probability, so that $a_2^{-1}/T_N\to0$. Then \cref{hp-monotone-profile-transfer} with $b_N=T_N$ and $V=\cV$ implies that $D_N$ has cutoff profile $\cV$ with center $T_N$ and window $a_2^{-1}$, together with the convergence of $a_2(t_N(\eps)-T_N)$.

For the last claim, $a_2t_N(\eps)=\log R_N/4+\cV_\theta^{-1}(\eps)+o_{\PP}(1)$ and $\log R_N=(\log N)/3+\log(N^{2/3}a_2)=(\log N)/3+O_{\PP}(1)$ by \cref{lem:coldf-goe}, so $a_2t_N(\eps)/\log N\to1/12$ in probability. Finally, each of the conclusions above is a convergence in probability of a function of $W_N$. For finitely many temperatures, each of them holds separately for the same matrices $W_N$, and they therefore hold simultaneously.
\end{proof}

\begin{proof}[Proof of \cref{cq-cutoff-clock}]
Fix $\eta\in(0,1)$ and $A>0$. As in the proof of \cref{cq-full-profile}, $a_2T_N''\to\infty$ in probability. Then $(1-\eta)T_N''\le t_{-A}$ with probability tending to one, and on this event $D_N((1-\eta)T_N'')\ge D_N(t_{-A})$, because $D_N$ is nonincreasing. Then \eqref{eq:coldf-main} implies that $D_N(t_{-A})\to\cV_\theta(-A)$ in probability, and $\cV_\theta(-A)\to1$ as $A\to\infty$. This proves the first limit, and the second is proved in the same way with $t_A$ (this is the argument of the third part of \cref{hp-monotone-profile-transfer}). The same bracketing with $t_A$ proves the claim for $\omega_N\to\infty$. The statement $t_N(\eps)=T_N''+O_{\PP}(a_2^{-1})$ is part of \cref{cq-full-profile}, and $\log(a_2^{-1})/\log N\to2/3$ because $N^{2/3}a_2$ and its reciprocal are tight (\cref{lem:coldf-goe}).
\end{proof}
\section{The Gibbs measure in graph coordinates}\label{sec:coldf-stationary}

In this section, we compare the Gibbs measure with a Gaussian product law. The comparison is uniform in the top fraction $\theta_N$, which may tend to zero, so that it also applies in \cref{sec:cold-meso}. We use only the spectral quantities, not the dynamics.

\paragraph{Graph coordinates.}
Let $Q_{\{1\}}(x)=(|x_1|,x_2,\dots,x_N)$ be the map that folds the first eigencoordinate (see \cref{sec:model-model}). We identify the closed upper hemisphere $\{x\in S_N:x_1\ge0\}$ with the closed ball $\{y\in\R^{N-1}:|y|^2\le N\}$ through
\[
y=(x_2,\dots,x_N),\qquad x_1=\sqrt{N-|y|^2}.
\]
We call $y$ the graph coordinates and write $y=(y_2,\dots,y_N)$, so that $y_j=x_j$. For a probability measure $\mu$ on $S_N$, we write $\mu^+$ for the image of $\mu$ under $x\mapsto(x_2,\dots,x_N)$; when $\mu$ is invariant under the reflection $R_1$ of the first eigencoordinate, this is the image of $\mu$ under $Q_{\{1\}}$ in graph coordinates, and by the second part of \cref{lem:model-symmetry} we have
\begin{equation}\label{eq:coldf-fold}
\|\mu-\mu'\|_{\TV}=\|\mu^+-\mu'^+\|_{\TV}
\end{equation}
for any two $R_1$-invariant probability measures $\mu,\mu'$ on $S_N$; see also \eqref{eq:score-fold-tv}. On the open upper hemisphere, the surface measure of $S_N$ is $\sqrt N\,x_1^{-1}\,dy$. In particular, $\nu_N^+$ has a Lebesgue density proportional to $(1-|y|^2/N)^{-1/2}$ on $\{|y|^2<N\}$.

Let $G$ be the centered Gaussian measure on $\R^{N-1}$ with independent coordinates of variances $(2a_j)^{-1}$, $2\le j\le N$, that is, $G(dy)=\prod_{j=2}^N\sqrt{a_j/\pi}\,e^{-a_jy_j^2}\,dy_j$. Write
\[
J(y)=\begin{cases}
\big(1-|y|^2/N\big)^{-1/2},&|y|^2<N,\\
0,&|y|^2\ge N,
\end{cases}
\qquad Z_G=\E_G[J].
\]
Recall that $\pi\propto e^{-F}\nu_N$ and $F(x)=\sum_{j\ge2}a_jy_j^2$. It follows that the folded Gibbs measure $\pi^+$ satisfies
\begin{equation}\label{mesocold-eq:stationary-graph}
\frac{d\pi^+}{dG}(y)=\frac{J(y)}{Z_G}.
\end{equation}
This identity is exact; the factor $J$ is the Jacobian of the graph parametrization. Under $G$, the squared radius $S=|y|^2$ has mean $\E_GS=\sum_{j\ge2}(2a_j)^{-1}=(1-\theta_N)N$. When $\theta_N>0$, a typical sample of $G$ lies inside the ball, and the remaining squared radius, about $\theta_NN$, corresponds to the top coordinate. We set
\[
m_N=\theta_NNa_2=\theta_NR_N.
\]

\begin{lemma}[Sums of Gaussian squares]\label{lem:coldf-gaussian-squares}
Assume $a_2^2\sum_{j\ge2}a_j^{-2}\le C_0$, and let $S=|y|^2$ under $G$. Then the following hold.
\begin{enumerate}
\item We have $\E_GS=(1-\theta_N)N$ and $\Var_G(S)=\sum_{j\ge2}a_j^{-2}/2\le C_0/(2a_2^2)$.
\item For $|\lambda|\le a_2/4$, we have
\begin{equation}\label{mesocold-eq:centered-mgf}
\log\E_G\,e^{\lambda(S-\E_GS)}\le\frac{\lambda^2}2\sum_{j\ge2}a_j^{-2}\le\frac{C_0}{32}.
\end{equation}
In particular, $G(|S-\E_GS|>x)\le2e^{C_0/32}e^{-a_2x/4}$ for every $x\ge0$.
\item Let $0\le\lambda\le a_2/4$, and let $G_\lambda(dy)=e^{\lambda|y|^2}G(dy)/\E_Ge^{\lambda S}$. Under $G_\lambda$, the coordinates are independent centered Gaussian variables with variances $(2(a_j-\lambda))^{-1}$, and $S$ has a density bounded by $\sqrt{(a_2-\lambda)(a_3-\lambda)}\le\sqrt{a_2a_3}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $S=\sum_{j\ge2}(2a_j)^{-1}g_j^2$ with independent standard Gaussian variables $g_j$. The first part follows from $\E g^2=1$ and $\Var(g^2)=2$. For the second, the identity $\E e^{sg^2}=(1-2s)^{-1/2}$ for $s<1/2$ gives
\[
\log\E_Ge^{\lambda(S-\E_GS)}=\frac12\sum_{j\ge2}\big[-\log(1-x_j)-x_j\big],\qquad x_j=\frac{\lambda}{a_j}\in[-\tfrac14,\tfrac14].
\]
For $|x|\le1/4$, we have $-\log(1-x)-x=\sum_{n\ge2}x^n/n\le(x^2/2)\sum_{n\ge0}|x|^n\le x^2$. We obtain \eqref{mesocold-eq:centered-mgf}, where in the last step we used $\lambda^2\le a_2^2/16$. The tail bound follows from Markov's inequality applied to $e^{\pm a_2(S-\E_GS)/4}$.

For the third part, the density of $G_\lambda$ is proportional to $\prod_j e^{-(a_j-\lambda)y_j^2}$, and $a_j-\lambda\ge3a_j/4>0$. If $y_j$ has density $\sqrt{p/\pi}\,e^{-py^2}$, then $y_j^2$ has density $\sqrt{p/\pi}\,s^{-1/2}e^{-ps}$ on $(0,\infty)$. With $p_j=a_j-\lambda$, we find that the density of $y_2^2+y_3^2$ at $v>0$ is
\[
\frac{\sqrt{p_2p_3}}{\pi}\int_0^v\frac{e^{-p_2w-p_3(v-w)}}{\sqrt{w(v-w)}}\,dw\le\frac{\sqrt{p_2p_3}}{\pi}\int_0^v\frac{dw}{\sqrt{w(v-w)}}=\sqrt{p_2p_3}.
\]
The density of $S$ is the convolution of this density with the law of the independent variable $\sum_{j\ge4}y_j^2$, and convolution with a probability measure does not increase the supremum of a density.
\end{proof}

\begin{proposition}[The Gibbs measure in graph coordinates]\label{mesocold-prop:stationary-graph}
Let $B,D,C_0>0$, and assume that $\theta_N>0$ and
\begin{equation}\label{eq:coldf-stationary-hyp}
a_N\le B,\qquad a_3\le Da_2,\qquad a_2^2\sum_{j=2}^Na_j^{-2}\le C_0.
\end{equation}
There exist constants $c_0,C'>0$, depending only on $B$, $D$, and $C_0$, such that
\begin{equation}\label{eq:coldf-stationary-bound}
\big|\sqrt{\theta_N}\,Z_G-1\big|+\|\pi^+-G\|_{\TV}\le\frac{C'}{m_N}+C'e^{-c_0m_N}.
\end{equation}
Further, consider a sequence of spectra satisfying \eqref{eq:coldf-stationary-hyp} with fixed constants and $m_N\to\infty$. Then $x_1^2/(\theta_NN)\to1$ in probability under $\pi$, and for every fixed $k\ge2$ the law of $(\sqrt{2a_j}\,x_j)_{j=2}^k$ under $\pi$ converges in total variation to the standard Gaussian law on $\R^{k-1}$.
\end{proposition}

The estimate \eqref{eq:coldf-stationary-bound} is uniform in $\theta_N$: the constants do not depend on a lower bound for the top fraction. The concentration of $S$ alone does not control the singular factor $J$ near the sphere $|y|^2=N$. For this part, we use the bound on the density of $S$ under an exponential tilt from \cref{lem:coldf-gaussian-squares}.

\begin{proof}
Let $W=\sqrt{\theta_N}\,J$, so that $\sqrt{\theta_N}\,Z_G=\E_GW$. On $\{S<N\}$, we have $1-S/N=\theta_N-(S-\E_GS)/N$, so that
\[
W=\Big(1-\frac{S-\E_GS}{\theta_NN}\Big)^{-1/2}.
\]
We bound $\E_G|W-1|$ separately on three events. Here and below, $C$ and $c_0$ denote positive constants depending only on $B$, $D$, and $C_0$.

\paragraph{The central event.} On $\{|S-\E_GS|\le\theta_NN/2\}$, the derivative of $s\mapsto(1-s/(\theta_NN))^{-1/2}$ at $s=S-\E_GS$ is at most $(\theta_NN)^{-1}2^{-1}2^{3/2}\le2/(\theta_NN)$. As $W=1$ at $S=\E_GS$, the first part of \cref{lem:coldf-gaussian-squares} implies that
\[
\E_G\big[|W-1|;\,|S-\E_GS|\le\theta_NN/2\big]\le\frac{2}{\theta_NN}\,\E_G|S-\E_GS|\le\frac{2}{\theta_NN}\Big(\frac{C_0}{2a_2^2}\Big)^{1/2}\le\frac{C}{m_N}.
\]

\paragraph{The lower complement.} On $\{S<\E_GS-\theta_NN/2\}$, we have $1-S/N>3\theta_N/2$, which gives $W\le1$ and $|W-1|\le1$. The probability of this event is at most $Ce^{-m_N/8}$, by the second part of \cref{lem:coldf-gaussian-squares} with $x=\theta_NN/2$.

\paragraph{The upper complement.} Let $\ell=\theta_NN/2$, so that $\E_GS+\ell=N-\ell$. On $\{S\ge N\}$ we have $W=0$, and on $\{N-\ell<S<N\}$ we have $|W-1|\le W+1$. The probability of $\{S>N-\ell\}$ is at most $Ce^{-m_N/8}$, as before. It remains to bound $\E_G[W;\,N-\ell<S<N]$. Let $\lambda=a_2/4$ and let $G_\lambda$ be the tilted measure of \cref{lem:coldf-gaussian-squares}. For a nonnegative function $\phi$,
\[
\E_G[\phi(S)]=\E_G\big[e^{\lambda(S-\E_GS)}\big]\,\E_{G_\lambda}\big[\phi(S)e^{-\lambda(S-\E_GS)}\big]\le e^{C_0/32}\,\E_{G_\lambda}\big[\phi(S)e^{-\lambda(S-\E_GS)}\big].
\]
We use this identity with $\phi(S)=W\ind_{\{N-\ell<S<N\}}$, and we write $S=N-r$ with $0<r<\ell$. Then $S-\E_GS=2\ell-r$ and $W=\sqrt{\theta_NN}\,r^{-1/2}$. The density of $S$ under $G_\lambda$ is at most $\sqrt{a_2a_3}\le\sqrt Da_2$, and we find
\[
\E_G[W;\,N-\ell<S<N]\le e^{C_0/32}\sqrt D\,a_2\sqrt{\theta_NN}\,e^{-\lambda\ell}\int_0^\ell e^{-\lambda(\ell-r)}r^{-1/2}\,dr.
\]
On $[0,\ell/2]$ the integrand is at most $e^{-\lambda\ell/2}r^{-1/2}$, and on $[\ell/2,\ell]$ it is at most $(\ell/2)^{-1/2}e^{-\lambda(\ell-r)}$. The integral is then at most $2\sqrt{\ell}\,e^{-\lambda\ell/2}+\sqrt2\,\ell^{-1/2}\lambda^{-1}$. Using $\lambda\ell=m_N/8$, $a_2\sqrt{\theta_NN}\sqrt\ell=m_N/\sqrt2$, and $a_2\sqrt{\theta_NN}\,\ell^{-1/2}\lambda^{-1}=4\sqrt2$, we obtain
\[
\E_G[W;\,N-\ell<S<N]\le C\big(m_Ne^{-3m_N/16}+e^{-m_N/8}\big)\le Ce^{-c_0m_N}.
\]

\paragraph{Conclusion.} Combining the three bounds, we find
\begin{equation}\label{eq:coldf-W}
\E_G|W-1|\le\frac{C}{m_N}+Ce^{-c_0m_N}.
\end{equation}
This bounds $|\sqrt{\theta_N}Z_G-1|=|\E_G(W-1)|$. For the total-variation distance, by \eqref{mesocold-eq:stationary-graph} and the first part of \cref{lem:model-tv}, we have
\[
\|\pi^+-G\|_{\TV}=\frac12\E_G\Big|\frac{W}{\E_GW}-1\Big|\le\frac{\E_G|W-1|+|\E_GW-1|}{2\,\E_GW}\le\frac{\E_G|W-1|}{\E_GW}.
\]
If $\E_G|W-1|\le1/2$, then $\E_GW\ge1/2$, and the right side is at most $2\E_G|W-1|$. Otherwise, the total-variation distance is at most $1\le2\E_G|W-1|$. In both cases, \eqref{eq:coldf-W} gives \eqref{eq:coldf-stationary-bound} after enlarging $C'$.

\paragraph{The limits as $m_N\to\infty$.} Under $\pi$, we have $x_1^2=N-|y|^2$. Under $G$, the first part of \cref{lem:coldf-gaussian-squares} gives
\[
\E_G\Big|\frac{N-S}{\theta_NN}-1\Big|^2=\frac{\Var_G(S)}{\theta_N^2N^2}\le\frac{C_0}{2m_N^2}\to0.
\]
Using $\|\pi^+-G\|_{\TV}\to0$, we find that the event $\{|x_1^2/(\theta_NN)-1|>\gamma\}$ has $\pi$-probability tending to zero for every $\gamma>0$. The image of $G$ under $y\mapsto(\sqrt{2a_j}\,y_j)_{j=2}^k$ is the standard Gaussian law, and the image of $\pi$ is the image of $\pi^+$, since the map does not involve $x_1$. The second part of \cref{lem:model-tv} implies that the total-variation distance between the two images is at most $\|\pi^+-G\|_{\TV}\to0$.

\end{proof}

The following consequence makes precise the statement that the Gibbs measure places the fraction $\theta_N$ of $|x|^2$ on the top eigencoordinate.

\begin{corollary}[The top fraction under the Gibbs measure]\label{cor:coldf-top-fraction}
Under the hypotheses of \cref{mesocold-prop:stationary-graph}, for every $\gamma>0$,
\begin{equation}\label{eq:coldf-top-fraction}
\pi\Big(\Big|\frac{x_1^2}{\theta_NN}-1\Big|>\gamma\Big)\le\frac{C'}{m_N}+C'e^{-c_0m_N}+\frac{C_0}{2\gamma^2m_N^2}.
\end{equation}
For the GOE model, in either case (F) or case (M) of \cref{sp-condensed-geometry}, the left side of \eqref{eq:coldf-top-fraction} with $\pi=\pi_{N,c_N}$ tends to zero in probability for every $\gamma>0$. In particular, at a fixed temperature $c>1$, we have $\pi_{N,c}(|x_1^2/N-(1-1/c)|>\gamma)\to0$ in probability for every $\gamma>0$.
\end{corollary}

\begin{proof}
Recall that $x_1^2=N-|y|^2$ and $\E_G|y|^2=(1-\theta_N)N$. By Chebyshev's inequality and \cref{lem:coldf-gaussian-squares}, we have $G(|N-|y|^2-\theta_NN|>\gamma\theta_NN)\le\Var_G(|y|^2)/(\gamma\theta_NN)^2\le C_0/(2\gamma^2m_N^2)$. The event in \eqref{eq:coldf-top-fraction} is invariant under $R_1$, and its $\pi$-probability equals its $\pi^+$-probability. Then \eqref{eq:coldf-stationary-bound} implies \eqref{eq:coldf-top-fraction}. For the GOE model, $m_N\to\infty$ in probability by the first part of \cref{sp-condensed-geometry}, and on the events of its second part (intersected with $\{\theta_N>0\}$ in case (M)) the hypotheses \eqref{eq:coldf-stationary-hyp} hold with $D=2^{2/3}C_*/c_*$ and $C_0=4(C_*/c_*)^2$, by \eqref{eq:spec-cold-consequences}. The right side of \eqref{eq:coldf-top-fraction} then tends to zero in probability, by \cref{lem:model-localization}. In case (F), we also use $\theta_N\to1-1/c$ in probability.
\end{proof}

The statement and proof of \cref{mesocold-prop:stationary-graph} use only \eqref{eq:coldf-stationary-hyp}. Under $\mathrm H(\theta_*,B,c_*,C_*)$ and $\mathrm H_3(\varpi,D_3)$, these hold with $D=D_3$ and $C_0$ from \cref{lem:coldf-consequences}, and $m_N\ge\theta_*c_*N^{1/3}$. The following static bounds on a cap give an upper bound on the density of the Gibbs measure in graph coordinates away from the sphere $\{|y|^2=N\}$, which we use in \cref{sec:coldf-selected}.

\begin{lemma}[The Gibbs measure on a cap]\label{lem:coldf-cap-gibbs}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, and let $0<r\le\theta_*/2$. Let $\mathcal C_r=\{x\in S_N:x_1\ge\sqrt{rN}\}$, let $D_r=\{y:|y|^2\le(1-r)N\}$ be its image in graph coordinates, and let $\pi_{\mathcal C_r}$ be the probability measure $\pi$ conditioned on $\mathcal C_r$. Then, for $N$ larger than a constant depending only on the spectral constants and $r$,
\begin{equation}\label{eq:coldf-cap-gibbs}
G(D_r^c)\le e^{C_0/32-m_N/8},\qquad
\frac{d\pi_{\mathcal C_r}}{dG}=\frac{J\ind_{D_r}}{\E_G[J\ind_{D_r}]}\le2r^{-1/2}.
\end{equation}
Further, $Z_G\ge\theta_N\ge\theta_*$, and $d\pi^+/dG\le r^{-1/2}\theta_*^{-1}$ on $D_r$.
\end{lemma}

\begin{proof}
Since $r\le\theta_N/2$, we have $D_r^c\subset\{S-\E_GS>\theta_NN/2\}$, and the first bound follows from \eqref{mesocold-eq:centered-mgf} and Markov's inequality applied to $e^{a_2(S-\E_GS)/4}$. The formula for the density follows from \eqref{mesocold-eq:stationary-graph}. On $D_r$, we have $1\le J\le r^{-1/2}$. This gives $\E_G[J\ind_{D_r}]\ge G(D_r)\ge1/2$ for large $N$, and the bound on the density follows. We also have $G(S\ge N)\le\E_GS/N=1-\theta_N$ by Markov's inequality, which implies $Z_G\ge G(S<N)\ge\theta_N$. The last claim follows from \eqref{mesocold-eq:stationary-graph}.
\end{proof}
\section{The unnormalized process and its mean}\label{sec:coldf-process}

From now on, we assume $\mathrm H(\theta_*,B,c_*,C_*)$ and $N\ge3$. Unless said otherwise, constants denoted $C$ and $c_0$ depend only on $\theta_*$, $B$, $c_*$, and $C_*$, and they may change from line to line.

\paragraph{The unnormalized process.}
We use \cref{cq-ce-source-valid-unshifted-matrix-lift} with the quadratic potential coefficients $\rho_i=a_i$. Let $\mathcal B=(\mathcal B_{ij})_{i,j=1}^N$ be a matrix of independent standard Brownian motions, independent of $X_0\sim\nu_N$, and let $\Phi$ solve the linear matrix equation
\begin{equation}\label{eq:coldf-matrix-flow}
d\Phi=-2D_a\Phi\,dt+\sqrt{2/N}\,d\mathcal B\,\Phi,\qquad \Phi(0)=I,\qquad D_a=\diag(a_1,\dots,a_N).
\end{equation}
By the fifth part of \cref{cq-ce-source-valid-unshifted-matrix-lift}, $\Phi(t)$ is invertible for all $t\ge0$, and $Y=\Phi X_0$ is the unnormalized process with initial value $X_0$, with respect to the filtration $(\mathcal F_t)$ generated by $X_0$ and $\mathcal B$. That is, there exists a standard Brownian motion $B=(B_1,\dots,B_N)$ for this filtration such that $Y$ solves \eqref{eq:coldf-Y}. The first two parts of that lemma imply that $Y$ never vanishes, and $X=\sqrt N\,Y/|Y|$ is the diffusion generated by $L$, started from $\nu_N$; it solves
\begin{equation}\label{eq:coldf-X}
dX_j=\sqrt2\,\big(dB_j-X_jN^{-1}X\cdot dB\big)+\Big[-2a_j+\frac{2F(X)}N-\frac{N-1}N\Big]X_j\,dt.
\end{equation}
In particular, the law of $X_t$ is $\nu_NP_t$. We also know from the first part of the same lemma that $Y$ is a strong solution, and $Y$ and $X$ are adapted to the filtration generated by $X_0$ and $B$. Note that $Y_1$ is a martingale, since $a_1=0$. We write
\[
\mathsf v(t)=\E|Y(t)|^2,\qquad h_i(t)=\E Y_i(t)^2 .
\]
The process $Y$ has moments of all orders at every fixed time, since $|Y(t)|\le\|\Phi(t)\|\sqrt N$ and $\Phi$ solves a linear equation.

\paragraph{The renewal kernel.}
Let
\[
k(t)=\frac2N\sum_{j=2}^Ne^{-4a_jt},\qquad
\Upsilon=\sum_{n\ge1}k^{*n},\qquad
H(t)=1+\int_0^t\Upsilon(s)\,ds,
\]
where $k^{*n}$ is the $n$-fold convolution of $k$ on $[0,\infty)$. Note that $\int_0^\infty k=(2/N)\sum_{j\ge2}(4a_j)^{-1}=1-\theta_N\le1-\theta_*$. In the terminology of renewal theory, $k$ is a defective renewal kernel.

\begin{lemma}[Renewal estimates]\label{lem:coldf-renewal}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$. There exists $C>0$, depending only on $\theta_*$ and $c_*$, such that the following hold.
\begin{enumerate}
\item For $t\ge0$, we have $k(t)\le C(1+t)^{-3/2}$, $\Upsilon(t)\le C(1+t)^{-3/2}$, $\int_t^\infty\Upsilon\le C(1+t)^{-1/2}$, $\int_0^\infty\Upsilon=(1-\theta_N)/\theta_N$, and $H(t)\le1/\theta_N\le1/\theta_*$.
\item We have the identity
\begin{equation}\label{eq:coldf-renewal}
\mathsf v=H+\frac N2\,\Upsilon+\frac2N\,H*\mathsf v,
\end{equation}
and, for $0\le t\le N$,
\begin{equation}\label{eq:coldf-v}
\mathsf v(t)\le Ce^{2t/(\theta_*N)}\big[1+N(1+t)^{-3/2}\big],\qquad \int_0^t\mathsf v(s)\,ds\le C(t+N).
\end{equation}
\item For $1\le t\le N$, we have $|h_1(t)-\theta_N^{-1}|\le C[(1+t)^{-1/2}+t/N]$. For every $i$ and $t\ge0$, we have $0\le h_1(t)-h_i(t)\le4a_ith_1(t)$.
\item The first column $\Phi e_1$ satisfies $\E|\Phi(t)e_1|^2\le\theta_*^{-1}e^{2t/(\theta_*N)}$, and $\E|\Phi_{11}(t)-1|^2\le Ct/N$ for $0\le t\le N$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{First part.} By the third part of \cref{lem:coldf-consequences}, $k(t)\le2C_1t^{-3/2}$, and $k(t)\le2$ for all $t$. Together, these bounds imply $k(t)\le C(1+t)^{-3/2}$. For $n\ge1$, write
\[
k^{*n}(t)=\int_{\{s\in[0,\infty)^n:\,s_1+\cdots+s_n=t\}}\prod_{i=1}^nk(s_i),
\]
where the integral is with respect to the Lebesgue measure in the variables $(s_1,\dots,s_{n-1})$, with $s_n=t-s_1-\cdots-s_{n-1}$. On this simplex at least one coordinate is at least $t/n$. It follows that $k^{*n}(t)$ is at most the sum over $i$ of the integrals over $\{s_i\ge t/n\}$. The integrand is symmetric under permutations of the coordinates, and each of these integrals equals the one with $i=n$. In that integral we bound $k(s_n)\le C(1+t/n)^{-3/2}$ and integrate $s_1,\dots,s_{n-1}$ over $[0,\infty)$. We obtain
\[
k^{*n}(t)\le nC\Big(1+\frac tn\Big)^{-3/2}(1-\theta_N)^{n-1}\le Cn^{5/2}(1+t)^{-3/2}(1-\theta_*)^{n-1},
\]
where we used $1+t/n\ge(1+t)/n$. Summing over $n$, we obtain the bound on $\Upsilon$, and integrating it, we find the bound on $\int_t^\infty\Upsilon$. As $\int k^{*n}=(1-\theta_N)^n$, we have $\int\Upsilon=(1-\theta_N)/\theta_N$, which implies $H(t)\le1+(1-\theta_N)/\theta_N=1/\theta_N$.

\emph{Second part.} Using Itô's formula and \eqref{eq:coldf-Y}, we have $d(Y_j^2)=-4a_jY_j^2\,dt+(2/N)|Y|^2\,dt+dM_j$ with a martingale $M_j$. Taking expectations, and using $\E X_0X_0^\T=I$, we find
\begin{equation}\label{eq:coldf-hi}
h_j(t)=e^{-4a_jt}+\frac2N\int_0^te^{-4a_j(t-s)}\mathsf v(s)\,ds .
\end{equation}
Summing over $j$ and separating $j=1$, for which $a_1=0$, we obtain the renewal equation
\[
\mathsf v=1+\frac N2k+k*\mathsf v+\frac2N\,1*\mathsf v,
\]
where $1*\mathsf v(t)=\int_0^t\mathsf v$. The measure $\delta_0+\Upsilon$ is the convolution inverse of $\delta_0-k$, since $\Upsilon=k+k*\Upsilon$. Convolving the renewal equation with $\delta_0+\Upsilon$, and using $(\delta_0+\Upsilon)*1=H$ and $(\delta_0+\Upsilon)*k=\Upsilon$, we obtain \eqref{eq:coldf-renewal}. The convolutions are well defined, because all terms are nonnegative.

The first part shows that $g=H+(N/2)\Upsilon$ satisfies $g(t)\le C[1+N(1+t)^{-3/2}]$ and $\int_0^tg\le C(t+N)$. Using $H\le1/\theta_*$ in \eqref{eq:coldf-renewal}, we find $\mathsf v(t)\le g(t)+\alpha\int_0^t\mathsf v$ with $\alpha=2/(\theta_*N)$. By Gronwall's inequality,
\[
\mathsf v(t)\le g(t)+\alpha\int_0^te^{\alpha(t-s)}g(s)\,ds\le g(t)+\alpha e^{\alpha t}C(t+N),
\]
and for $t\le N$ we have $\alpha(t+N)\le4/\theta_*$. This proves the first bound in \eqref{eq:coldf-v}. Integrating the same inequality over $[0,t]$ and using $\alpha te^{\alpha t}\le Ce^{2/\theta_*}$ for $t\le N$ gives the second bound.

\emph{Third part.} By \eqref{eq:coldf-hi} with $j=1$ and by \eqref{eq:coldf-renewal},
\[
h_1(t)=1+\frac2N\int_0^t\mathsf v=H(t)+\frac2N\int_0^tH(s)\,ds+\frac4{N^2}\int_0^t(H*\mathsf v)(s)\,ds .
\]
We have $\theta_N^{-1}-H(t)=\int_t^\infty\Upsilon\le C(1+t)^{-1/2}$, the second term is at most $2t/(\theta_*N)$, and the third is at most $(4t/(\theta_*N^2))\int_0^t\mathsf v\le Ct(t+N)/N^2\le Ct/N$ for $t\le N$. This proves the bound on $h_1$. Further, \eqref{eq:coldf-hi} shows that $h_i(t)\le1+(2/N)\int_0^t\mathsf v=h_1(t)$ and $h_i(t)\ge e^{-4a_it}h_1(t)$, so that $0\le h_1-h_i\le(1-e^{-4a_it})h_1\le4a_ith_1$.

\emph{Fourth part.} The column $V=\Phi e_1$ solves $dV=-2D_aV\,dt+\sqrt{2/N}\,d\mathcal BV$ with $V(0)=e_1$. As in the second part, $f_j=\E V_j^2$ satisfies $f_j'=-4a_jf_j+(2/N)f$ with $f=\sum_jf_j$ and $f_j(0)=\ind_{\{j=1\}}$. Then $f=1+k*f+(2/N)1*f$, and convolving with $\delta_0+\Upsilon$ as before, we find $f=H+(2/N)H*f\le\theta_*^{-1}+(2/(\theta_*N))\int_0^tf$. Gronwall's inequality now gives the first claim. The entry $\Phi_{11}=V_1$ is a martingale with $\Phi_{11}(0)=1$ and quadratic variation $(2/N)\int_0^t|V(s)|^2\,ds$, which implies $\E|\Phi_{11}(t)-1|^2=(2/N)\int_0^tf\le Ct/N$ for $t\le N$.
\end{proof}

\section{Entrance into a cap and residence}\label{sec:coldf-entrance}\label{cq-ce}

For $\sigma\in(0,1)$, let $\mathcal C_\sigma=\{x\in S_N:x_1\ge\sqrt{\sigma N}\}$ be the spherical cap around the top eigenvector, and let $-\mathcal C_\sigma=R_1\mathcal C_\sigma$. In this section, we show that the diffusion enters $\mathcal C_\sigma\cup(-\mathcal C_\sigma)$ at a time much smaller than $\log R_N/a_2$, outside an event of small fixed probability (\cref{prop:coldf-entrance}), and that the original uniform-start path, after a bounded reweighting at a deterministic entrance time supported in these caps, stays in a slightly larger cap for times of order $\log R_N/a_2$ (\cref{prop:coldf-residence}).

\begin{proposition}[Entrance into a cap]\label{prop:coldf-entrance}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, let $\chi_N\to\infty$ with $\chi_N=o(\log R_N)$, and let $T_{\mathrm e}=\chi_N/a_2$. For every $\eps>0$ there exist $h>0$ and $M<\infty$ with $h^2<M$, depending only on $\eps$, $\theta_*$, $c_*$, and $C_*$, such that
\begin{equation}\label{eq:coldf-entrance}
\PP\big(|Y_1(T_{\mathrm e})|\ge h,\ |Y(T_{\mathrm e})|^2\le M\big)\ge1-\eps-o(1).
\end{equation}
In particular, $\PP(X_1(T_{\mathrm e})^2\ge\sigma N)\ge1-\eps-o(1)$ with $\sigma=h^2/M$.
\end{proposition}

\begin{proof}
We have $T_{\mathrm e}\ge\chi_NN^{2/3}/C_*$ by \cref{lem:coldf-consequences}, and $T_{\mathrm e}/N=\chi_N/R_N\to0$. It follows that $N(1+T_{\mathrm e})^{-3/2}\le C_*^{3/2}\chi_N^{-3/2}\le C$, and by \eqref{eq:coldf-v}, we have $\E|Y(T_{\mathrm e})|^2\le C_2$ for large $N$, with $C_2$ depending only on $\theta_*$, $c_*$, and $C_*$. Then Markov's inequality gives $\PP(|Y(T_{\mathrm e})|^2>M)\le C_2/M$.

For the first coordinate, we condition on the matrix $\Phi$, which is independent of $X_0$. We have $Y_1(T_{\mathrm e})=\langle\varphi,X_0\rangle$, where $\varphi$ is the first row of $\Phi(T_{\mathrm e})$. For a fixed vector $\varphi\ne0$, rotation invariance of $\nu_N$ shows that $\langle\varphi,X_0\rangle$ has the law of $|\varphi|\,x_1$ under $\nu_N$. The density of $x_1$ under $\nu_N$, for $|x|<\sqrt N$, is
\[
\frac{\Gamma(N/2)}{\Gamma((N-1)/2)\sqrt{\pi N}}\Big(1-\frac{x^2}N\Big)^{(N-3)/2}\le\frac{\Gamma(N/2)}{\Gamma((N-1)/2)\sqrt{\pi N}}\le\frac1{\sqrt{2\pi}},
\]
and we set it equal to zero for $|x|\ge\sqrt N$. For the bounds, we used $N\ge3$ and $\Gamma(z+1/2)\le\sqrt z\,\Gamma(z)$ for $z=(N-1)/2$, which follows from the log-convexity of $\Gamma$. On the event $\{\Phi_{11}(T_{\mathrm e})\ge1/2\}$, we have $|\varphi|\ge1/2$, and then $\PP(|Y_1(T_{\mathrm e})|\le h\mid\Phi)\le4h/\sqrt{2\pi}\le2h$. The fourth part of \cref{lem:coldf-renewal} and Chebyshev's inequality give $\PP(\Phi_{11}(T_{\mathrm e})<1/2)\le4\E|\Phi_{11}(T_{\mathrm e})-1|^2\le CT_{\mathrm e}/N=o(1)$. Combining these bounds, we obtain
\[
\PP\big(|Y_1(T_{\mathrm e})|<h\big)\le2h+o(1).
\]
Let $\eps_0=\min\{\eps,1/2\}$ and choose $h=\eps_0/4$ and $M=\max\{2C_2/\eps_0,1\}$. Then $2h\le\eps_0/2$, $C_2/M\le\eps_0/2$, and $0<h^2/M\le1/64<1$. Thus the probability in \eqref{eq:coldf-entrance} is at least $1-\eps_0-o(1)$, which is positive for large $N$ and implies the stated bound for every $\eps>0$. On the event in \eqref{eq:coldf-entrance}, $X_1(T_{\mathrm e})^2=NY_1(T_{\mathrm e})^2/|Y(T_{\mathrm e})|^2\ge h^2N/M$.
\end{proof}

The estimate \eqref{eq:coldf-entrance} concerns the whole initial law $\nu_N$. It does not assert that a single fixed cap carries all but a vanishing fraction of the mass; the fraction left out is a fixed number $\eps$, which is sent to zero only after $N\to\infty$.

For $K\ge1$, let
\[
U_K=\frac{K\log R_N}{a_2}.
\]
Note that $U_K/N=K\log R_N/R_N\to0$, by \cref{lem:coldf-consequences}.

\begin{proposition}[Residence in a cap]\label{prop:coldf-residence}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, and fix $\sigma\in(0,1)$. Let $\gamma=\theta_*/1024$, $\zeta=32/\theta_*$, and choose $\sigma'$ with
\begin{equation}\label{eq:coldf-sigma-prime}
0<\sigma'<\sigma,\qquad \sigma'\le\min\Big\{\frac{\theta_*}8,\ \frac{\theta_*\sigma}{16(1+\zeta)}\Big\}.
\end{equation}
Let $P$ be the law of the uniformly initialized path \eqref{eq:coldf-Y}, let $T\ge0$ be deterministic, and let $w$ be an $\mathcal F_T$-measurable random variable with $0\le w\le1$ and $\E_Pw>0$. Suppose that $w\ne0$ implies $X_1(T)^2\ge\sigma N$, $P$-almost surely, and set $Q=wP/\E_Pw$. For every $K\ge1$ there exists $c_0>0$, depending only on $K$, $\sigma'$, $\theta_*$, and $B$, such that for $N$ larger than a constant depending on the same quantities and $c_*,C_*$, uniformly in $T$ and $w$,
\begin{equation}\label{eq:coldf-residence}
\begin{gathered}
Q\big(\exists s\in[0,U_K]:X_1(T+s)^2<\sigma'N\big)\le\eps_N,\\
\eps_N=2e^{-c_0R_N/\log R_N}+(N^3+2)e^{-3\theta_*^2R_N/1024}+2(N^3+2)e^{-c_0N^3}.
\end{gathered}
\end{equation}
The reweighting changes the law up to time $T$; the Brownian increments after $T$ remain Brownian under $Q$.
\end{proposition}

Note that $\eps_N$ tends to zero faster than any power of $N$, by \cref{lem:coldf-consequences}. The constant $\sigma'$ depends only on $\sigma$ and $\theta_*$. The proof follows the ratios $X_j/X_1$, $j\ge2$, whose evolution does not contain the radial term $2F(X)/N$ of \eqref{eq:coldf-X}.

\begin{proof}
Under $Q$, restart at $T$ and reflect the first coordinate by $s_T=\operatorname{sgn}X_1(T)$. Since $w$ and $s_T$ are $\mathcal F_T$-measurable, the reflected increments $(s_T(B_1(T+t)-B_1(T)),B_2(T+t)-B_2(T),\dots)$ form a Brownian motion for the restarted filtration. In this proof only, write $X_t$ for this reflected restarted path; then $X_0\in\mathcal C_\sigma$, $Q$-almost surely. Let $\tau=\inf\{t\ge0:X_1(t)\le\sqrt{\sigma'N}\}$ and $U=U_K$. The proof has four steps: an exact formula for the ratios, a bound on an integrating factor, a bound on the noise at a fixed time, and a bound between the points of a fine grid.

\paragraph{Step 1: the ratios.} For $t<\tau$, we have $X_1(t)^2\ge\sigma'N>0$, and we set $r_j=X_j/X_1$ for $j\ge2$ and $\mathcal S=\sum_{j\ge2}r_j^2=(N-X_1^2)/X_1^2$. The covariation of \eqref{eq:coldf-X} is $d\langle X_i,X_k\rangle=2(\delta_{ik}-X_iX_k/N)\,dt$. Itô's formula for the quotient gives
\begin{equation}\label{eq:coldf-ratio}
dr_j=\Big(-2a_j+\frac2{X_1^2}\Big)r_j\,dt+\frac{\sqrt2}{X_1}\,dB_j-\frac{\sqrt2\,r_j}{X_1}\,dB_1 .
\end{equation}
Indeed, the common factor $2F/N-(N-1)/N$ in the drifts of $X_j$ and $X_1$ cancels in the quotient, and so do the terms containing $X\cdot dB$ in the noise. The second-order terms are $-d\langle X_j,X_1\rangle/X_1^2=2X_j/(NX_1)\,dt$ and $X_j\,d\langle X_1\rangle/X_1^3=(2X_j/X_1^3-2X_j/(NX_1))\,dt$, whose sum is $2r_jX_1^{-2}\,dt$. Let $\cE$ solve
\[
d\cE_t=\frac{2}{X_1^2}\cE_t\,dt-\frac{\sqrt2}{X_1}\cE_t\,dB_1,\qquad \cE_0=1,
\]
so that $\log\cE_t=\int_0^tX_1^{-2}\,ds-\int_0^t\sqrt2X_1^{-1}\,dB_1$. Itô's formula shows that $d(1/\cE)=\sqrt2X_1^{-1}\cE^{-1}\,dB_1$, and then that $d(r_j/\cE)=-2a_j(r_j/\cE)\,dt+\sqrt2(X_1\cE)^{-1}\,dB_j$; the drift $2r_j/X_1^2$ cancels against the covariation of $r_j$ and $1/\cE$. Integrating, we obtain, for $t<\tau$,
\begin{equation}\label{eq:coldf-ratio-formula}
r_j(t)=\cE_t\big[e^{-2a_jt}r_j(0)+M_j(t)\big],\qquad
M_j(t)=\int_0^te^{-2a_j(t-s)}\frac{\sqrt2}{X_1(s)\cE_s}\,dB_j(s).
\end{equation}

\paragraph{Step 2: the integrating factor.} Let $\tau_{\cE}=\inf\{t:|\log\cE_t|\ge\gamma\}$ and $\widehat\tau=\tau\wedge\tau_{\cE}$. Before $\tau$, the drift of $\log\cE$ is at most $(\sigma'N)^{-1}$ per unit time and the quadratic variation of its martingale part grows at rate at most $2(\sigma'N)^{-1}$. For large $N$, we have $U/(\sigma'N)\le\gamma/2$. Then, on $\{\tau_{\cE}\le U\wedge\tau\}$, the martingale part reaches $\gamma/2$ in absolute value before time $U\wedge\tau$. We use the exponential inequality for a continuous martingale $m$ with $m_0=0$ and $\langle m\rangle_t\le y$, for $x,y>0$:
\begin{equation}\label{eq:coldf-exp-martingale}
\PP\Big(\sup_{s\le t}|m_s|\ge x\Big)\le2e^{-x^2/(2y)}.
\end{equation}
It follows from Doob's maximal inequality \cite[Chapter~II.1]{RevuzYor1999} applied to the supermartingales $\exp(\pm\lambda m_s-\lambda^2\langle m\rangle_s/2)$, with $\lambda=x/y$.
By \eqref{eq:coldf-exp-martingale},
\[
Q(\tau_{\cE}\le U\wedge\tau)\le2\exp\Big(-\frac{(\gamma/2)^2}{2\cdot2U/(\sigma'N)}\Big)=2\exp\Big(-\frac{\gamma^2\sigma'R_N}{16K\log R_N}\Big).
\]
In \eqref{eq:coldf-ratio-formula} and below, we replace the integrand of $M_j$ by zero after $\widehat\tau$. This defines $M_j(t)$ for all $t$, and \eqref{eq:coldf-ratio-formula} holds for $t<\widehat\tau$. The integrand is predictable and bounded by $\sqrt2e^\gamma(\sigma'N)^{-1/2}$.

\paragraph{Step 3: the noise at a fixed time.} Fix $t\le U$ and a deterministic vector $v=(v_j)_{j\ge2}$. The process $s\mapsto\sum_jv_j\int_0^{s}e^{-2a_j(t-s')}\sqrt2(X_1\cE)^{-1}\ind_{\{s'<\widehat\tau\}}\,dB_j(s')$, $s\le t$, is a continuous martingale, and since the $B_j$ are independent, its quadratic variation at time $t$ is at most $\sum_jd_jv_j^2$, where
\[
d_j=\frac{e^{2\gamma}}{2\sigma'Na_j},\qquad \sum_{j\ge2}d_j=\frac{e^{2\gamma}(1-\theta_N)}{\sigma'},\qquad \max_jd_j=\frac{e^{2\gamma}}{2\sigma'R_N}.
\]
Since the exponential of a continuous martingale minus half its quadratic variation is a supermartingale, we have $\E_Q\exp(\langle v,M(t)\rangle)\le\exp(\sum_jd_jv_j^2/2)$. We use the Gaussian linearization technique of \cite[Theorem~1 and Remark~2]{HsuKakadeZhang2012}. Let $\mathbf g$ be a standard Gaussian vector independent of everything else. For $u_0>0$ and $z\in\R^{N-1}$, we have $e^{u_0|z|^2}=\E_{\mathbf g}e^{\sqrt{2u_0}\langle\mathbf g,z\rangle}$. By Fubini's theorem,
\[
\E_Q e^{u_0|M(t)|^2}\le\E_{\mathbf g}\exp\Big(u_0\sum_jd_j\mathbf g_j^2\Big)=\prod_j(1-2u_0d_j)^{-1/2}
\]
if $2u_0\max_jd_j<1$. The auxiliary vector $\mathbf g$ is used only for this identity; we make no claim about the conditional law of $M(t)$. If $2u_0\max_jd_j\le1/2$, the inequality $-\log(1-x)\le x+x^2$ for $0\le x\le1/2$ gives $\log\E_Q e^{u_0|M(t)|^2}\le u_0\sum_jd_j+2u_0^2\max_jd_j\sum_jd_j$. We choose
\[
u_0=\frac{\theta_*\sigma'R_Ne^{-2\gamma}}{32},\qquad T_0=\frac{e^{2\gamma}(1-\theta_N+\theta_*/8)}{\sigma'}.
\]
Then $2u_0\max_jd_j=\theta_*/32$, $u_0(T_0-\sum_jd_j)=\theta_*^2R_N/256$, and $2u_0^2\max_jd_j\sum_jd_j\le\theta_*^2R_N/1024$. By Markov's inequality,
\begin{equation}\label{eq:coldf-M-tail}
Q\big(|M(t)|^2>T_0\big)\le\exp\Big(-\frac{\theta_*^2R_N}{256}+\frac{\theta_*^2R_N}{1024}\Big)=e^{-3\theta_*^2R_N/1024}.
\end{equation}
Now suppose that $t<\widehat\tau$ and $|M(t)|^2\le T_0$. By \eqref{eq:coldf-ratio-formula} and $(a+b)^2\le(1+\zeta)a^2+(1+\zeta^{-1})b^2$,
\[
\mathcal S(t)\le(1+\zeta)e^{2\gamma}\mathcal S(0)+(1+\zeta^{-1})e^{2\gamma}T_0 .
\]
Since $X_0\in\mathcal C_\sigma$ almost surely under $Q$, we have $\mathcal S(0)\le\sigma^{-1}$, and by \eqref{eq:coldf-sigma-prime} and $e^{2\gamma}\le2$, the first term is at most $\theta_*/(8\sigma')$. For the second term, we use $e^{4\gamma}\le1+\theta_*/128$, which gives $(1+\zeta^{-1})e^{4\gamma}\le(1+\theta_*/32)(1+\theta_*/128)\le1+\theta_*/16$, and $1-\theta_N+\theta_*/8\le1-7\theta_*/8$. The product of the last two bounds is at most $1-\theta_*/2$. We conclude that
\begin{equation}\label{eq:coldf-S-margin}
\mathcal S(t)\le\frac{1-3\theta_*/8}{\sigma'}\le\Big(\frac1{\sigma'}-1\Big)-\frac{\theta_*}{4\sigma'},
\end{equation}
where the last inequality uses $\sigma'\le\theta_*/8$. Recall that the boundary of $\mathcal C_{\sigma'}$ is $\{\mathcal S=1/\sigma'-1\}$. The bound \eqref{eq:coldf-S-margin} is a margin of $\theta_*/(4\sigma')$ below the boundary.

\paragraph{Step 4: between the points of a grid.} By Itô's formula and \eqref{eq:coldf-ratio},
\[
d\mathcal S=\Big[-4\sum_{j\ge2}a_jr_j^2+\frac{6\mathcal S}{X_1^2}+\frac{2(N-1)}{X_1^2}\Big]dt+dM_{\mathcal S},\qquad
d\langle M_{\mathcal S}\rangle=\frac{8(\mathcal S+\mathcal S^2)}{X_1^2}\,dt .
\]
Before $\tau$, we have $\mathcal S\le1/\sigma'$ and $X_1^2\ge\sigma'N$. It follows that the drift is at most a constant $C_{\sigma',B}$ in absolute value and the quadratic variation grows at rate at most $C_{\sigma'}/N$. We consider the stopped process $\mathcal S(t\wedge\widehat\tau)$ and the grid $t_i=iN^{-2}$, $0\le i\le\lfloor UN^2\rfloor+1$, which has at most $N^3+2$ points for large $N$, since $U\le N$. On each interval $[t_i,t_{i+1}]$, the drift changes $\mathcal S(\cdot\wedge\widehat\tau)$ by at most $C_{\sigma',B}N^{-2}\le\theta_*/(16\sigma')$ for large $N$, and \eqref{eq:coldf-exp-martingale} shows that the martingale part deviates from its value at $t_i$ by more than $\theta_*/(16\sigma')$ on $[t_i,t_{i+1}]$ with probability at most $2\exp(-c_0N^3)$. Let $\mathcal A$ be the event on which $\tau_{\cE}>U\wedge\tau$, the bound $|M(t_i)|^2\le T_0$ holds at every grid point $t_i\le U$, and
\[
\sup_{s\in[t_i,t_{i+1}]}\big|\mathcal S(s\wedge\widehat\tau)-\mathcal S(t_i\wedge\widehat\tau)\big|<\frac{\theta_*}{8\sigma'}
\]
for every grid interval. Combining Step 2, \eqref{eq:coldf-M-tail}, and a union bound, we find $Q(\mathcal A^c)\le\eps_N$.

We claim that $\tau>U$ on $\mathcal A$. Suppose that $\tau\le U$. We have $\tau>0$, because $X_0\in\mathcal C_\sigma$ almost surely and $\sigma'<\sigma$. Let $t_i$ be the last grid point with $t_i<\tau$. On $\mathcal A$, we have $\widehat\tau=\tau$, and in particular $t_i<\widehat\tau$, so that \eqref{eq:coldf-S-margin} holds at $t_i$. As $\tau\le t_{i+1}$, we have $\mathcal S(\tau)<\mathcal S(t_i)+\theta_*/(8\sigma')$, and by \eqref{eq:coldf-S-margin}, this implies $\mathcal S(\tau)<1/\sigma'-1$, which contradicts $X_1(\tau)^2=\sigma'N$. We conclude that $Q(\tau\le U)\le Q(\mathcal A^c)\le\eps_N$. If the original path has $X_1(T+s)^2<\sigma'N$ for some $s\le U$, continuity forces $\tau\le U$, which proves \eqref{eq:coldf-residence}.
\end{proof}

\begin{corollary}[Entrance and residence]\label{cor:coldf-entrance-residence}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, let $T_{\mathrm e}$ and $\eps$ be as in \cref{prop:coldf-entrance}, and choose $h,M$ as in its proof. Let $\sigma=h^2/M$, choose $\sigma'$ as in \eqref{eq:coldf-sigma-prime}, and fix $K\ge1$. Then
\[
\PP\big(X_1(T_{\mathrm e})^2\ge\sigma N,\ X_1(t)^2\ge\sigma'N\text{ for all }t\in[T_{\mathrm e},T_{\mathrm e}+U_K]\big)\ge1-\eps-o(1).
\]
On this event, the sign of $X_1$ is constant on $[T_{\mathrm e},T_{\mathrm e}+U_K]$.
\end{corollary}

\begin{proof}
Let $E_N$ be the event in \eqref{eq:coldf-entrance}. It belongs to $\mathcal F_{T_{\mathrm e}}$, has probability at least $1-\min\{\eps,1/2\}-o(1)>0$ for large $N$, and implies $X_1(T_{\mathrm e})^2\ge h^2N/M=\sigma N$. Apply \cref{prop:coldf-residence} to the original uniform-start path with $T=T_{\mathrm e}$ and $w=\ind_{E_N}$. Under the resulting conditional law, the probability of leaving $\{x_1^2\ge\sigma'N\}$ before $T_{\mathrm e}+U_K$ is at most $\eps_N=o(1)$. Multiplying by $\PP(E_N)$ proves the claim. Continuity and the positive lower bound on $X_1^2$ give sign constancy.
\end{proof}
\section{Retained coordinates and a logarithmic Sobolev inequality on a cap}\label{sec:coldf-bounded-head}

In this section, we prove two deterministic facts that \cref{sec:coldf-selected,sec:coldf-entropy} use. For every fixed $A>1$, the number of coordinates $x_j$ with $a_j\le Aa_2$ is bounded under $\mathrm H(\theta_*,B,c_*,C_*)$ (\cref{lem:coldf-bounded-head}). We retain these coordinates. For a density that vanishes outside a cap, the conditional relative entropy of the other coordinates given the retained ones is at most a constant of order $(Aa_2)^{-1}$ times its dissipation (\cref{lem:coldf-coarse-lsi}).

\begin{lemma}[The number of retained coordinates]\label{lem:coldf-bounded-head}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$ and fix $A>1$. There exists an integer $M_A\ge2$, depending only on $A,c_*,C_*$, such that $c_*M_A^{2/3}>AC_*$. Fix one such $M_A$.
For $N>M_A$, let $J_N=\max\{j\in\{2,\dots,N\}:a_j\le Aa_2\}$. Then
\begin{equation}\label{eq:coldf-bounded-head}
2\le J_N\le M_A<N,\qquad a_j\le Aa_2\quad(2\le j\le J_N),\qquad a_j>Aa_2\quad(J_N<j\le N).
\end{equation}
\end{lemma}

\begin{proof}
The set in the definition of $J_N$ contains $2$, because $A>1$. Choose $M_A$ large enough that $c_*M_A^{2/3}>AC_*$. Such an integer exists because $m^{2/3}\to\infty$. With this choice, the hypotheses $\mathrm H(\theta_*,B,c_*,C_*)$ give
\[
a_{M_A+1}\ge c_*M_A^{2/3}N^{-2/3}>AC_*N^{-2/3}\ge Aa_2 .
\]
As the $a_j$ are nondecreasing in $j$, every $j>M_A$ satisfies $a_j>Aa_2$, which implies $J_N\le M_A$. The other claims follow from the monotonicity of the $a_j$ and the definition of $J_N$.
\end{proof}

Every coordinate with $a_j=Aa_2$ is retained, and equal values among the $a_j$ cause no difficulty. The index $J_N$ may depend on $N$ and on the spectrum, and we use only the bound $J_N\le M_A$. The hypotheses $\mathrm H(\theta_*,B,c_*,C_*)$ give no upper bound on $a_k/a_2$ for a prescribed index $k\ge3$, and we do not assume one.

For the second fact, we use the notation of \cref{sec:score-coordinates,sec:score-chart-entropy}. Let $2\le J<N$. As in \cref{sec:scores}, $J$ is the index of the last retained coordinate, and it is unrelated to the function $J(y)$ of \cref{sec:coldf-stationary}, which does not appear in the rest of this section. We split $y=(z,v)$ with $z=(y_2,\dots,y_J)$ and $v=(y_{J+1},\dots,y_N)$, so that $G=G_{\mathrm z}\otimes G_{\mathrm v}$. We use the matrix $\mathfrak g(y)=I-yy^\T/N$, the carr\'e du champ $\Gamma(\varphi)=\nabla\varphi^\T\mathfrak g\nabla\varphi$, and the quantities $\mathscr H(w)$ and $\mathscr D(w)$ of \eqref{eq:score-H-D}. In graph coordinates, we write $q(y)=1-|y|^2/N$, so that $q=x_1^2/N$.

\begin{lemma}[A logarithmic Sobolev inequality on a cap]\label{lem:coldf-coarse-lsi}
Let $2\le J<N$, $A>0$, and $r_0\in(0,1)$, and suppose that $a_j\ge Aa_2$ for $J<j\le N$. Let $w\in C^2(\R^{N-1})$ be a nonnegative probability density with respect to $G$, with compact support in $U_N$, such that $w=0$ on $\{q<r_0\}$. Then $\mathscr H(w)$ and $\mathscr D(w)$, the latter defined by the formula in \eqref{eq:score-H-D}, are finite, and
\begin{equation}\label{eq:coldf-coarse-lsi}
0\le\mathscr H(w)\le\frac1{4Aa_2r_0}\,\mathscr D(w).
\end{equation}
\end{lemma}

\begin{proof}
Let $y\in U_N$ and $b\in\R^{N-1}$. The Cauchy--Schwarz inequality $(y\cdot b)^2\le|y|^2|b|^2$ implies that
\begin{equation}\label{eq:coldf-metric-cap}
b^\T\mathfrak g(y)b=|b|^2-\frac{(y\cdot b)^2}N\ge\Big(1-\frac{|y|^2}N\Big)|b|^2=q(y)|b|^2 .
\end{equation}

We first show that both quantities are finite. Since $\int w\,dG=1$ and $w$ is bounded, we have $\KL(wG\Vert G)=\int w\log w\,dG\le\log\sup w<\infty$, and the chain rule \eqref{eq:score-chain-rule} gives $0\le\mathscr H(w)\le\KL(wG\Vert G)$. Let $M_2>0$ be an upper bound for the operator norm of the Hessian of $w$. For $y$ with $\nabla w(y)\ne0$ and $s\ge0$, Taylor's formula along $-\nabla w(y)/|\nabla w(y)|$ gives $0\le w(y)-s|\nabla w(y)|+M_2s^2/2$, and the choice $s=|\nabla w(y)|/M_2$ yields $|\nabla w|^2\le2M_2w$. In particular, $\nabla w=0$ where $w=0$, and $\int|\nabla w|^2/w\,dG\le2M_2$, where the integrand is zero on $\{w=0\}$. The function $\bar w(z)=\int w(z,v)\,G_{\mathrm v}(dv)$ is of class $C^2$, since $w$ has compact support and we may differentiate under the integral, and the Cauchy--Schwarz inequality on each fiber gives $|\nabla\bar w|^2\le\bar w\int|\nabla_zw|^2/w\,dG_{\mathrm v}$. As $\mathfrak g\le I$ and $\nabla g=\nabla w/w-\nabla\bar w/\bar w$ on $\{w>0\}$, we obtain
\[
\mathscr D(w)\le2\int\frac{|\nabla w|^2}w\,dG+2\int\frac{|\nabla\bar w|^2}{\bar w}\,dG_{\mathrm z}\le4\int\frac{|\nabla w|^2}w\,dG<\infty .
\]

Now fix $z$ with $\bar w(z)>0$, and let $\phi=w(z,\cdot)/\bar w(z)$, a nonnegative function of class $C^2$ with compact support and $\int\phi\,dG_{\mathrm v}=1$. Then $\int\phi\log\phi\,dG_{\mathrm v}=\E_w[g\mid z]$, and $(\partial_{v_i}\phi)^2/\phi=\phi\,(\partial_{v_i}g)^2$ on $\{\phi>0\}$. By the Gaussian logarithmic Sobolev inequality \cite{Gross1975}, in the form \eqref{eq:score-anisotropic-lsi}, which follows from \eqref{eq:score-gaussian-lsi} \cite[Theorem~2.7, (9), p.~5]{Gentil2010} after a diagonal change of variables, and by $a_i\ge Aa_2$ for $i>J$, we have
\[
\E_w[g\mid z]\le\sum_{i>J}\frac1{4a_i}\E_w\big[(\partial_{v_i}g)^2\mid z\big]\le\frac1{4Aa_2}\E_w\big[|\nabla_vg|^2\mid z\big].
\]
Here \eqref{eq:score-anisotropic-lsi}, which is stated for smooth functions, applies to $\phi$, with the integrand on the right set to zero on $\{\phi=0\}$. Indeed, the mollifications $\phi_n$ of $\phi$ are smooth and nonnegative, they are supported in a common compact set, and they converge to $\phi$ in $C^2$, because the derivatives of $\phi$ up to order two are uniformly continuous. Fix $e>0$, and apply \eqref{eq:score-anisotropic-lsi} to $(\phi_n+e)/(c_n+e)$, where $c_n=\int\phi_n\,dG_{\mathrm v}\to1$. The integrands on both sides are bounded uniformly in $n$, since $\phi_n+e\ge e$, and they are constant outside the common support. Dominated convergence then gives the inequality for $(\phi+e)/(1+e)$. As $e\downarrow0$, the left side converges by bounded convergence, because $\phi$ is bounded and $s\log s$ is continuous on $[0,\infty)$. The right side is $\sum_{i>J}(4a_i)^{-1}\int(\partial_{v_i}\phi)^2/((\phi+e)(1+e))\,dG_{\mathrm v}$, and it converges by monotone convergence, since $\nabla\phi=0$ on $\{\phi=0\}$. Since $w=0$ on $\{q<r_0\}$, we have $|\nabla_vg|^2\le|\nabla g|^2\le\Gamma(g)/r_0$ on $\{w>0\}$, by \eqref{eq:coldf-metric-cap}. Multiplying by $\bar w(z)$ and integrating with respect to $G_{\mathrm z}$, we obtain \eqref{eq:coldf-coarse-lsi}. Fibers with $\bar w(z)=0$ contribute zero to both sides.
\end{proof}

For $r\in(0,1)$, we use \cref{lem:coldf-coarse-lsi} with $r_0=r/2$ and $A=16/r$. Then $4Aa_2r_0=32a_2$, and under the hypotheses of the lemma,
\begin{equation}\label{eq:coldf-lsi}
\mathscr H(w)\le\frac1{32a_2}\,\mathscr D(w).
\end{equation}
The constant in \eqref{eq:coldf-coarse-lsi} is cruder than that of \cref{prop:score-conditional-lsi}, which keeps the matrix $A_v$ of \cref{lem:score-schur}. Here we bound $\mathfrak g$ from below by $q$ times the identity, which loses the fixed factor $r_0$, and we compensate for this loss by retaining all coordinates with $a_j\le Aa_2$ for a large $A$. The dissipation $\mathscr D(w)$ contains the derivatives in all variables, and the proof uses only its part in $v$.
\section{Gaussian approximation of the coordinates at time \texorpdfstring{$t_{\mathrm p}$}{tp}}\label{sec:coldf-gaussian}\label{cq-gs}

In this section, we show that at the time
\[
t_{\mathrm p}=\frac{\log N}{100},
\]
finitely many coordinates of the unnormalized process are close in total variation to independent centered Gaussian variables with variance $\theta^{-1}$, and that the first coordinate barely moves afterwards. These Gaussian variables are not the initial coordinates of $X_0$; they are built from $X_0$ and the noise up to time $t_{\mathrm p}$. The proof conditions on the matrix $\Phi$, which is independent of $X_0$, and uses the rotation invariance of $\nu_N$; it does not use a central limit theorem for martingales.

\begin{proposition}[Gaussian approximation at time $t_{\mathrm p}$]\label{prop:coldf-initial-coordinates}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$.
\begin{enumerate}
\item Suppose that $\theta_N\to\theta\in(0,1)$, and let $k\ge1$ be fixed with $a_k\log N\to0$. Then
\begin{equation}\label{eq:coldf-GS}
\big\|\Law\big(Y_1(t_{\mathrm p}),\dots,Y_k(t_{\mathrm p})\big)-\cN(0,\theta^{-1}I_k)\big\|_{\TV}\longrightarrow0 .
\end{equation}
\item For every $K\ge1$ and every $U$ with $t_{\mathrm p}\le U\le U_K$,
\begin{equation}\label{eq:coldf-TS}
\E\sup_{t_{\mathrm p}\le t\le U}\big|Y_1(t)-Y_1(t_{\mathrm p})\big|^2\le C\Big[\frac UN+(1+t_{\mathrm p})^{-1/2}\Big],
\end{equation}
where $C$ depends only on $\theta_*$, $c_*$, and $C_*$. The right side tends to zero.
\end{enumerate}
\end{proposition}

The hypothesis $a_k\log N\to0$ holds for $k\le2$ under $\mathrm H(\theta_*,B,c_*,C_*)$, and for every fixed $k$ under $\mathrm H_k(\varpi,D_k)$ as well, since then $a_k\le D_kC_*N^{-2/3}$. The second part, combined with the first, gives the weak limit $\cN(0,\theta^{-1})$ for $Y_1(t)$ at every later time $t\le U_K$, jointly with $(Y_1(t_{\mathrm p}),\dots,Y_k(t_{\mathrm p}))$. It does not give convergence in total variation at later times.

\begin{proof}[Proof of the first part]
Let $\Sigma=\Phi\Phi^\T$, with entries $\Sigma_{ij}$. As $X_0$ is independent of $\Phi$ and $\E X_0X_0^\T=I$, we have $\E[Y(t)Y(t)^\T\mid\Phi]=\Sigma(t)$, and in particular $\E\Sigma_{ii}(t)=h_i(t)$. The proof has three steps: we bound the second moments of $\Sigma$, show that the first $k\times k$ block of $\Sigma(t_{\mathrm p})$ concentrates around $\theta^{-1}I_k$, and then use the conditional law of $Y$ given $\Phi$.

\paragraph{Step 1: second moments of $\Sigma$.} By Itô's formula and \eqref{eq:coldf-matrix-flow},
\begin{equation}\label{eq:coldf-Sigma}
d\Sigma=\Big[-2(D_a\Sigma+\Sigma D_a)+\frac2N\Tr(\Sigma)I\Big]dt+\sqrt{\frac2N}\big(d\mathcal B\,\Sigma+\Sigma\,d\mathcal B^\T\big).
\end{equation}
The drift term $(2/N)\Tr(\Sigma)I$ comes from $(d\mathcal B\,\Sigma\,d\mathcal B^\T)_{ik}=\delta_{ik}\Tr(\Sigma)\,dt$. Expanding $d\Tr(\Sigma^2)=2\Tr(\Sigma\,d\Sigma)+\Tr(d\Sigma\,d\Sigma)$, the noise contributes four contractions: $\Tr(d\mathcal B\,\Sigma\,d\mathcal B\,\Sigma)$ and $\Tr(\Sigma\,d\mathcal B^\T\Sigma\,d\mathcal B^\T)$ each equal $\Tr(\Sigma^2)\,dt$, and $\Tr(d\mathcal B\,\Sigma^2d\mathcal B^\T)$ and $\Tr(\Sigma\,d\mathcal B^\T d\mathcal B\,\Sigma)$ each equal $N\Tr(\Sigma^2)\,dt$. We obtain
\[
\frac{d}{dt}\E\Tr(\Sigma^2)=\E\Big[-8\Tr(D_a\Sigma^2)+\frac4N(\Tr\Sigma)^2+\Big(4+\frac4N\Big)\Tr(\Sigma^2)\Big].
\]
Note that $\Tr(D_a\Sigma^2)\ge0$, because $a_i\ge0$, and that $(\Tr\Sigma)^2\le N\Tr(\Sigma^2)$. With $\Tr(\Sigma(0)^2)=N$ and $N\ge2$, we obtain $\E\Tr(\Sigma(t)^2)\le Ne^{12t}$. Next, let $\mathcal U_i=(\Sigma^2)_{ii}=\sum_j\Sigma_{ij}^2$. We see from \eqref{eq:coldf-Sigma} that the quadratic variation of $\Sigma_{ij}$ grows at rate $(2/N)(\mathcal U_i+\mathcal U_j)$ for $i\ne j$, and that of $\Sigma_{ii}$ at rate $(8/N)\mathcal U_i$. Summing $d(\Sigma_{ij}^2)$ over $j$, we find that the drift of $\mathcal U_i$ is
\[
-4a_i\mathcal U_i-4\sum_ja_j\Sigma_{ij}^2+\frac4N\Tr(\Sigma)\Sigma_{ii}+\frac2N\big[(N+2)\mathcal U_i+\Tr(\Sigma^2)\big].
\]
Using $\Sigma_{ii}\le\mathcal U_i^{1/2}$, we find $(4/N)\Tr(\Sigma)\Sigma_{ii}\le4(\Tr(\Sigma^2)/N)^{1/2}\mathcal U_i^{1/2}\le2\mathcal U_i+2\Tr(\Sigma^2)/N$. Then $u_i=\E\,\mathcal U_i$ satisfies $u_i'\le6u_i+4e^{12t}$ and $u_i(0)=1$, and Gronwall's inequality gives
\begin{equation}\label{eq:coldf-Ui}
\E\,\mathcal U_i(t)\le2e^{12t}.
\end{equation}
These computations are justified first up to bounded stopping times and then by monotone convergence, since all moments of $\Phi(t)$ are finite.

\paragraph{Step 2: concentration of the covariance.} The diagonal of \eqref{eq:coldf-Sigma} reads
\[
d(\Sigma_{11},\dots,\Sigma_{NN})^\T=\mathsf A(\Sigma_{11},\dots,\Sigma_{NN})^\T dt+d\mathcal M,\qquad \mathsf A=-4D_a+\frac2N\mathbf1\mathbf1^\T,
\]
where $d\mathcal M_i=2\sqrt{2/N}\sum_k\Sigma_{ki}\,d\mathcal B_{ik}$. Since the martingale $\mathcal M_i$ uses only the $i$-th row of $\mathcal B$, we have $\langle\mathcal M_i,\mathcal M_j\rangle=0$ for $i\ne j$, and $d\langle\mathcal M_i\rangle=(8/N)\mathcal U_i\,dt$. The vector $h=(h_i)$ solves $h'=\mathsf Ah$ with $h(0)=\mathbf1$. The off-diagonal entries of $\mathsf A$ are nonnegative, so $e^{t\mathsf A}$ has nonnegative entries; together with $\mathsf A\mathbf1\le2\cdot\mathbf1$ entrywise, this shows that its row sums are at most $e^{2t}$. By variation of constants, the orthogonality of the $\mathcal M_i$, and \eqref{eq:coldf-Ui},
\[
\E|\Sigma_{ii}(t)-h_i(t)|^2=\frac8N\int_0^t\sum_j\big(e^{(t-s)\mathsf A}\big)_{ij}^2\,\E\,\mathcal U_j(s)\,ds\le\frac{16}N\int_0^te^{4(t-s)+12s}\,ds\le\frac{2e^{12t}}N .
\]
For $i\ne j$, the entry $\Sigma_{ij}$ starts at zero and has drift $-2(a_i+a_j)\Sigma_{ij}$, so that
\[
\E\,\Sigma_{ij}(t)^2\le\frac2N\int_0^t\E\big(\mathcal U_i(s)+\mathcal U_j(s)\big)\,ds\le\frac{2e^{12t}}{3N}.
\]
At $t=t_{\mathrm p}$, we have $e^{12t_{\mathrm p}}/N=N^{-22/25}$. Recall from the third part of \cref{lem:coldf-renewal} that $|h_1(t_{\mathrm p})-\theta_N^{-1}|\le C[(1+t_{\mathrm p})^{-1/2}+t_{\mathrm p}/N]$ and $|h_1(t_{\mathrm p})-h_i(t_{\mathrm p})|\le4a_kt_{\mathrm p}h_1(t_{\mathrm p})$ for $i\le k$. Using $\theta_N\to\theta$ and $a_kt_{\mathrm p}\to0$, we conclude that the block $\Sigma_{[k]}=(\Sigma_{ij}(t_{\mathrm p}))_{i,j\le k}$ satisfies
\begin{equation}\label{eq:coldf-block}
\E\big\|\Sigma_{[k]}-\theta^{-1}I_k\big\|_{\mathrm{HS}}^2\longrightarrow0 .
\end{equation}

\paragraph{Step 3: the conditional law given $\Phi$.} Let $\Phi_{[k]}$ be the $k\times N$ matrix formed by the first $k$ rows of $\Phi(t_{\mathrm p})$. As $\Phi(t_{\mathrm p})$ is invertible, the matrix $\Sigma_{[k]}=\Phi_{[k]}\Phi_{[k]}^\T$ is positive definite, and $O=\Sigma_{[k]}^{-1/2}\Phi_{[k]}$ has orthonormal rows. We complete $O$ to an orthogonal matrix. By the rotation invariance of $\nu_N$ and the independence of $X_0$ and $\Phi$, conditionally on $\Phi$ the vector $OX_0$ has the law of $Z_{N,k}=(x_1,\dots,x_k)$ under $\nu_N$. It follows that $\Law(Y_{[k]}(t_{\mathrm p})\mid\Phi)=\Law(\Sigma_{[k]}^{1/2}Z_{N,k})$. Since an invertible linear map preserves total variation, we obtain
\[
\big\|\Law(Y_{[k]}(t_{\mathrm p})\mid\Phi)-\cN(0,\Sigma_{[k]})\big\|_{\TV}=\eps_{N,k},\qquad \eps_{N,k}=\|\Law(Z_{N,k})-\cN(0,I_k)\|_{\TV}.
\]
For $N>k+2$, the law of $Z_{N,k}$ has the density
\[
\frac{\Gamma(N/2)}{\Gamma((N-k)/2)(\pi N)^{k/2}}\Big(1-\frac{|z|^2}N\Big)_+^{(N-k-2)/2},
\]
which converges pointwise to the standard Gaussian density on $\R^k$, since $\Gamma(N/2)/\Gamma((N-k)/2)\sim(N/2)^{k/2}$. Scheffé's lemma then implies $\eps_{N,k}\to0$. This is the classical Gaussian approximation of the coordinates of a uniform point on a high-dimensional sphere; quantitative bounds are in \cite[(1)]{DiaconisFreedman1987}.
Further, for positive definite $\Sigma_1,\Sigma_0$, Pinsker's inequality and the formula for the relative entropy of Gaussian laws give
\[
\|\cN(0,\Sigma_1)-\cN(0,\Sigma_0)\|_{\TV}^2\le\frac14\Big[\Tr(\Sigma_0^{-1}\Sigma_1)-k-\log\det(\Sigma_0^{-1}\Sigma_1)\Big],
\]
and the right side tends to zero as $\Sigma_1\to\Sigma_0$. Using \eqref{eq:coldf-block} and bounded convergence, we find $\E\|\cN(0,\Sigma_{[k]})-\cN(0,\theta^{-1}I_k)\|_{\TV}\to0$. By the convexity of total variation under mixtures, we obtain
\[
\big\|\Law(Y_{[k]}(t_{\mathrm p}))-\cN(0,\theta^{-1}I_k)\big\|_{\TV}\le\eps_{N,k}+\E\big\|\cN(0,\Sigma_{[k]})-\cN(0,\theta^{-1}I_k)\big\|_{\TV}\longrightarrow0,
\]
which proves \eqref{eq:coldf-GS}.
\end{proof}

\begin{proof}[Proof of the second part]
Recall that $Y_1$ is a martingale with $d\langle Y_1\rangle=(2/N)|Y|^2\,dt$. By Doob's inequality in $L^2$ and \eqref{eq:coldf-v}, we have, for $t_{\mathrm p}\le U\le U_K\le N$,
\[
\begin{split}
\E\sup_{t_{\mathrm p}\le t\le U}|Y_1(t)-Y_1(t_{\mathrm p})|^2&\le\frac8N\int_{t_{\mathrm p}}^U\mathsf v(s)\,ds\\
&\le\frac CN\int_{t_{\mathrm p}}^U\big[1+N(1+s)^{-3/2}\big]ds\le C\Big[\frac UN+(1+t_{\mathrm p})^{-1/2}\Big].
\end{split}
\]
The right side tends to zero, since $U_K/N=K\log R_N/R_N\to0$ by \cref{lem:coldf-consequences}.
\end{proof}
\section{The late-time squared norm and finitely many coordinates}\label{sec:coldf-finite}\label{cq-ph}

In this section, we fix
\[
\chi_N=\sqrt{\log\log N},\qquad T_{\mathrm e}=\frac{\chi_N}{a_2},\qquad Z_N=Y_1(t_{\mathrm p}).
\]
Under $\mathrm H(\theta_*,B,c_*,C_*)$, we have $\chi_N=o(\log R_N)$, and \cref{prop:coldf-entrance} applies at the time $T_{\mathrm e}$. Further, $t_{\mathrm p}<T_{\mathrm e}<t_u$ for large $N$, and
\begin{equation}\label{eq:coldf-lags}
a_2(t_u-T_{\mathrm e})=\frac{\log R_N}4+u-\chi_N\longrightarrow\infty,\qquad t_u-T_{\mathrm e}\le U_1
\end{equation}
for every fixed $u$ and large $N$. In this section, ``in probability'' refers to the randomness of the initial point and the noise; the spectra are deterministic.

\begin{proposition}[The squared norm at time $t_u$]\label{prop:coldf-normalization}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, and fix $u\in\R$. Then
\begin{equation}\label{eq:coldf-PN}
|Y(t_u)|^2-\frac{Z_N^2}{\theta_N}\longrightarrow0,\qquad Y_1(t_u)-Z_N\longrightarrow0
\end{equation}
in probability. If, in addition, $\theta_N\to\theta\in(0,1)$, then $X_1(t_u)^2/N\to\theta$ in probability.
\end{proposition}

The first convergence says that the squared norm of the unnormalized process at time $t_u$ is determined by its first coordinate: the remaining coordinates have relaxed, and their total squared norm is the fraction $(1-\theta_N)/\theta_N$ of $Y_1^2$. The proof conditions the path law on the event of \cref{prop:coldf-entrance}, stops the process when it leaves a cap, and solves the renewal equation for $|Y|^2$ along the stopped process.

\begin{proof}
Fix $\eps\in(0,1/4)$, let $h,M$ be as in \cref{prop:coldf-entrance}, let $E_N=\{|Y_1(T_{\mathrm e})|\ge h,\ |Y(T_{\mathrm e})|^2\le M\}$, and choose $\sigma'>0$ so that $2\sigma'$ satisfies \eqref{eq:coldf-sigma-prime} with $\sigma=h^2/M$. Let $U=U_1$. Throughout the proof, $\PP_E$ and $\E_E$ denote probability and expectation conditionally on $E_N$, and $C$ denotes constants depending only on $\eps$ and the spectral constants.

\paragraph{Step 1: the stopped process.} Let $s_N=\operatorname{sgn}Y_1(T_{\mathrm e})$. Since $E_N\in\mathcal F_{T_{\mathrm e}}$ and the increments of $B$ after $T_{\mathrm e}$ are independent of $\mathcal F_{T_{\mathrm e}}$, the process $r\mapsto(s_NY_1,Y_2,\dots,Y_N)(T_{\mathrm e}+r)$ solves \eqref{eq:coldf-Y} under $\PP_E$ with the Brownian motion $r\mapsto(s_NB_1,B_2,\dots,B_N)(T_{\mathrm e}+r)-(s_NB_1,B_2,\dots,B_N)(T_{\mathrm e})$, which we denote by $\bar B$. Let $\tau=\inf\{r\ge0:s_NX_1(T_{\mathrm e}+r)\le\sqrt{\sigma'N}\}$. On $E_N$, the first squared coordinate at $T_{\mathrm e}$ is at least $\sigma N$. Apply \cref{prop:coldf-residence} directly to the original uniform-start path with $T=T_{\mathrm e}$, $w=\ind_{E_N}$, and residence threshold $2\sigma'$. Since hitting the stopping threshold $\sigma'$ entails falling below $2\sigma'$, we obtain
\[
p_N=\PP_E(\tau\le U)\le\eps_N\longrightarrow0 .
\]
We define $\bar Y(r)=(s_NY_1,Y_2,\dots,Y_N)(T_{\mathrm e}+r)$ for $r\le\tau$; for $r>\tau$, let $\bar Y_1(r)=\bar Y_1(\tau)$ and $\bar Y_j(r)=e^{-2a_j(r-\tau)}\bar Y_j(\tau)$ for $j\ge2$. In other words, $\bar Y$ follows the unnormalized process until $\tau$, and afterwards its noise is removed and its first coordinate is frozen. Let $\bar A=|\bar Y|^2$ and $y=\bar Y_1(0)=|Y_1(T_{\mathrm e})|$, so that $h\le y\le\sqrt M$ on $E_N$. Then
\begin{equation}\label{eq:coldf-stopped}
d\bar Y_1=\sqrt{2/N}\,\bar A^{1/2}\ind_{\{r<\tau\}}\,d\bar B_1,\qquad
d\bar Y_j=-2a_j\bar Y_j\,dr+\sqrt{2/N}\,\bar A^{1/2}\ind_{\{r<\tau\}}\,d\bar B_j\quad(j\ge2).
\end{equation}
Before $\tau$, we have $\bar Y_1^2\ge\sigma'\bar A$. After $\tau$, the first coordinate is frozen and the others decrease, which gives $\bar A(r)\le\bar A(\tau)\le\bar Y_1(\tau)^2/\sigma'$. We conclude that
\begin{equation}\label{eq:coldf-stopped-norm}
\bar A(r)\le\frac{\bar Y_1(r)^2}{\sigma'}\qquad(r\ge0).
\end{equation}

\paragraph{Step 2: moments of the first coordinate.} For an integer $\ell\ge1$, Itô's formula, \eqref{eq:coldf-stopped}, and \eqref{eq:coldf-stopped-norm} show that the drift of $\bar Y_1^{2\ell}$ is at most $2\ell(2\ell-1)(\sigma'N)^{-1}\bar Y_1^{2\ell}$. We then have $\E_E\bar Y_1(r)^{2\ell}\le M^\ell e^{2\ell(2\ell-1)r/(\sigma'N)}$ by Gronwall's inequality. As $U/N\to0$, the moments of order up to eight of $\bar Y_1(r)$ and, by \eqref{eq:coldf-stopped-norm}, of $\bar A(r)^{1/2}$ are bounded uniformly for $r\le U$. The process $\bar Y_1^2-y^2$ has drift $(2/N)\bar A\ind_{\{r<\tau\}}$ and a martingale part with quadratic variation $(8/N)\bar A\bar Y_1^2\ind_{\{r<\tau\}}\,dr$. By Doob's inequality in $L^2$ and Minkowski's inequality, we obtain
\begin{equation}\label{eq:coldf-top-stable}
\Big\|\sup_{r\le U}\big|\bar Y_1(r)^2-y^2\big|\Big\|_{L^2(\PP_E)}\le C\Big(\sqrt{\frac UN}+\frac UN\Big).
\end{equation}

\paragraph{Step 3: the renewal equation for the stopped process.} For $j\ge2$, Itô's formula and variation of constants give
\[
\begin{split}
\bar Y_j(r)^2={}&e^{-4a_jr}\bar Y_j(0)^2+\frac2N\int_0^re^{-4a_j(r-w)}\bar A(w)\ind_{\{w<\tau\}}\,dw\\
&+\sqrt{\frac8N}\int_0^re^{-4a_j(r-w)}\bar A(w)^{1/2}\bar Y_j(w)\ind_{\{w<\tau\}}\,d\bar B_j(w).
\end{split}
\]
Summing over $j\ge2$, we obtain
\begin{equation}\label{eq:coldf-stopped-renewal}
\bar A=\bar Y_1^2+\ell_0+k*\bar A+\mathsf n-\mathsf e,
\end{equation}
where $k$ is the kernel of \cref{lem:coldf-renewal} and
\[
\ell_0(r)=\sum_{j\ge2}e^{-4a_jr}\bar Y_j(0)^2\le Me^{-4a_2r},\qquad
\mathsf e(r)=\int_0^rk(r-w)\bar A(w)\ind_{\{\tau\le w\}}\,dw,
\]
and $\mathsf n(r)$ is the sum of the stochastic integrals. The term $\mathsf e$ is present because the noise was removed after $\tau$. Using the independence of the $\bar B_j$ and Step 2, we find
\[
\E_E\,\mathsf n(r)^2=\frac8N\sum_{j\ge2}\int_0^re^{-8a_j(r-w)}\E_E\big[\bar A\bar Y_j^2\ind_{\{w<\tau\}}\big]\,dw\le\frac8N\int_0^r\E_E\bar A(w)^2\,dw\le\frac{CU}N .
\]
Using Hölder's inequality, we find $\|\bar A(w)\ind_{\{\tau\le w\}}\|_{L^2(\PP_E)}\le(\E_E\bar A(w)^4)^{1/4}p_N^{1/4}\le Cp_N^{1/4}$, and Minkowski's inequality and $\int k\le1$ then give $\|\mathsf e(r)\|_{L^2(\PP_E)}\le Cp_N^{1/4}$ for $r\le U$.

\paragraph{Step 4: solving the renewal equation.} Convolving \eqref{eq:coldf-stopped-renewal} with $\delta_0+\Upsilon$, which has total mass $1/\theta_N$, we obtain $\bar A=(\delta_0+\Upsilon)*(\bar Y_1^2+\ell_0+\mathsf n-\mathsf e)$. Recall that $(\delta_0+\Upsilon)*1=H$ and that $\theta_N^{-1}-H(t)=\int_t^\infty\Upsilon\le C(1+t)^{-1/2}$ by \cref{lem:coldf-renewal}. We obtain
\[
\Big\|(\delta_0+\Upsilon)*\bar Y_1^2(t)-\frac{y^2}{\theta_N}\Big\|_{L^2(\PP_E)}\le\frac1{\theta_*}\Big\|\sup_{r\le U}|\bar Y_1(r)^2-y^2|\Big\|_{L^2(\PP_E)}+CM(1+t)^{-1/2}.
\]
Splitting the convolution at $t/2$, we find
\[
(\delta_0+\Upsilon)*\ell_0(t)\le Me^{-4a_2t}+M\int_{t/2}^\infty\Upsilon+\frac M{\theta_*}e^{-2a_2t}\le C\big[e^{-2a_2t}+(1+t)^{-1/2}\big].
\]
The convolutions of $\mathsf n$ and $\mathsf e$ with $\delta_0+\Upsilon$ are bounded in $L^2(\PP_E)$, uniformly for $t\le U$, by $\theta_*^{-1}$ times the bounds of Step 3. Combining these bounds with \eqref{eq:coldf-top-stable}, we obtain, for every $0\le v_N\le U$,
\begin{equation}\label{eq:coldf-PN-quant}
\sup_{v_N\le t\le U}\Big\|\bar A(t)-\frac{y^2}{\theta_N}\Big\|_{L^2(\PP_E)}\le C\Big[\sqrt{\frac UN}+\frac UN+p_N^{1/4}+e^{-2a_2v_N}+(1+v_N)^{-1/2}\Big].
\end{equation}
The supremum is over the values of the norms at fixed times; this is not a bound on the norm of a supremum. If $a_2v_N\to\infty$, then also $v_N\to\infty$, and the right side tends to zero.

\paragraph{Step 5: conclusion.} By \eqref{eq:coldf-lags}, we may take $t=t_u-T_{\mathrm e}$ and $v_N=t$ in \eqref{eq:coldf-PN-quant}. On $E_N\cap\{\tau>U\}$, we have $\bar A(t_u-T_{\mathrm e})=|Y(t_u)|^2$ and $y^2=Y_1(T_{\mathrm e})^2$. Then, for every $\gamma>0$, Markov's inequality and Cauchy--Schwarz imply
\[
\PP\big(E_N\cap\{||Y(t_u)|^2-Y_1(T_{\mathrm e})^2/\theta_N|>\gamma\}\big)\le p_N+\gamma^{-1}\Big\|\bar A(t_u-T_{\mathrm e})-\frac{y^2}{\theta_N}\Big\|_{L^2(\PP_E)}\longrightarrow0 .
\]
Further, \eqref{eq:coldf-TS} gives $\E|Y_1(T_{\mathrm e})-Z_N|^2\to0$ and $\E|Y_1(t_u)-Z_N|^2\to0$, and $\E Y_1(t)^2=h_1(t)\le C$ for $t\le N$ by \cref{lem:coldf-renewal}. It follows that $Y_1(T_{\mathrm e})^2-Z_N^2\to0$ in probability, and
\[
\limsup_N\PP\Big(\Big||Y(t_u)|^2-\frac{Z_N^2}{\theta_N}\Big|>2\gamma\Big)\le\limsup_N\PP(E_N^c)\le\eps .
\]
As $\eps$ is arbitrary, \eqref{eq:coldf-PN} follows. Finally, assume $\theta_N\to\theta$. We know from \cref{prop:coldf-initial-coordinates} with $k=1$ that $Z_N$ converges in distribution to $\cN(0,\theta^{-1})$. For $r_0>0$, on $\{|Z_N|\ge r_0\}$ the ratio $X_1(t_u)^2/N=Y_1(t_u)^2/|Y(t_u)|^2$ differs from $\theta_N$ by a quantity tending to zero in probability, by \eqref{eq:coldf-PN}, and $\limsup_N\PP(|Z_N|<r_0)\le\PP(|\cN(0,\theta^{-1})|\le r_0)$, which tends to zero as $r_0\to0$.
\end{proof}

\begin{theorem}[Finitely many coordinates]\label{thm:coldf-finite-coordinates}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$ and $\theta_N\to\theta\in(0,1)$. Fix $k\ge2$, and if $k\ge3$ assume also $\mathrm H_k(\varpi,D_k)$. Let $G_2,\dots,G_k$ be independent standard Gaussian variables and $C$ an independent standard Cauchy variable. Then for every fixed $u\in\R$,
\begin{equation}\label{eq:coldf-PH}
\big(\sqrt{2a_j}\,X_j(t_u)\big)_{j=2}^k\Longrightarrow\big(G_2+\sqrt{2\theta}\,e^{-2u}C,\,G_3,\dots,G_k\big).
\end{equation}
\end{theorem}

If, in addition, $a_3/a_2$ is bounded uniformly in $N$, then \cref{mesocold-prop:stationary-graph} shows that the same vector under $\pi$ converges in total variation to $(G_2,\dots,G_k)$. This upper bound on $a_3/a_2$ is included in $\mathrm H_3(\varpi,D_3)$ in the main deterministic theorem. Under these hypotheses, since the total-variation distance is at least half the difference of expectations of a function with values in $[-1,1]$, \eqref{eq:coldf-PH} for $k=2$ gives $\liminf_ND_N(t_u)\ge\cV_\theta(u)$. The matching upper bound requires control of all $N$ coordinates, which is the content of \cref{sec:coldf-selected,sec:coldf-entropy,sec:coldf-head,sec:coldf-assembly}.

\begin{proof}
We write $\varkappa_j=a_j/a_2$ for $2\le j\le k$, so that $1\le\varkappa_j\le D_k$ and $\varkappa_j\ge1+\varpi$ for $j\ge3$; for $k=2$, set $D_2=1$. Note that $a_kt_{\mathrm p}\le D_kC_*N^{-2/3}t_{\mathrm p}\to0$. By \cref{prop:coldf-initial-coordinates}, we have
\begin{equation}\label{eq:coldf-seeds}
\big\|\Law\big(Y_1(t_{\mathrm p}),\dots,Y_k(t_{\mathrm p})\big)-\Law\big(\theta^{-1/2}(H_1,\dots,H_k)\big)\big\|_{\TV}\to0,
\end{equation}
where $H_1,\dots,H_k$ are independent standard Gaussian variables. Let $\Lambda_N=\sqrt{\theta_N}\,|Y(t_u)|/|Z_N|$. Then \cref{prop:coldf-normalization} implies that, for every $r_0>0$, $\Lambda_N\to1$ in probability on the event $\{|Z_N|\ge r_0\}$.

\paragraph{Step 1: decomposition.} For $2\le j\le k$, variation of constants in \eqref{eq:coldf-Y} from time $t_{\mathrm p}$ gives
\[
\sqrt{2a_j}\,X_j(t_u)=\frac{\sqrt{2a_jN}\,Y_j(t_u)}{|Y(t_u)|}=\Lambda_N^{-1}\Big[\mathsf S_{j,N}+\frac{\sqrt{\theta_N}}{|Z_N|}\big(I_j^{(1)}+I_j^{(2)}+I_j^{(3)}\big)\Big],
\]
where
\[
\mathsf S_{j,N}=\frac{\sqrt{2a_jN\theta_N}\,e^{-2a_j(t_u-t_{\mathrm p})}\,Y_j(t_{\mathrm p})}{|Z_N|}
=\sqrt{2\theta_N\varkappa_j}\,R_N^{(1-\varkappa_j)/2}e^{-2\varkappa_ju}\,e^{2a_jt_{\mathrm p}}\,\frac{Y_j(t_{\mathrm p})}{|Z_N|},
\]
and $I_j^{(1)},I_j^{(2)},I_j^{(3)}$ are the integrals $\sqrt{4a_j}\int e^{-2a_j(t_u-r)}|Y(r)|\,dB_j(r)$ over the intervals $[t_{\mathrm p},T_{\mathrm e}]$, $[T_{\mathrm e},l_N]$, and $[l_N,t_u]$, with $l_N=t_u-M_*/a_2$ for a fixed $M_*>0$. In the formula for $\mathsf S_{j,N}$, we used $e^{-2a_jt_u}=R_N^{-\varkappa_j/2}e^{-2\varkappa_ju}$ and $\sqrt{2a_jN\theta_N}=\sqrt{2\theta_N\varkappa_j}\,R_N^{1/2}$.

\paragraph{Step 2: the initial terms.} For $j=2$, we have $\mathsf S_{2,N}=\sqrt{2\theta_N}\,e^{-2u}e^{2a_2t_{\mathrm p}}Y_2(t_{\mathrm p})/|Z_N|$. For $j\ge3$, we have $R_N^{(1-\varkappa_j)/2}\le R_N^{-\varpi/2}\to0$, while $e^{-2\varkappa_ju}e^{2a_jt_{\mathrm p}}\le e^{2D_k|u|+1}$ for large $N$. Since $Y_j(t_{\mathrm p})$ is tight by \eqref{eq:coldf-seeds}, we conclude that $\mathsf S_{j,N}\to0$ in probability on $\{|Z_N|\ge r_0\}$ for $j\ge3$.

\paragraph{Step 3: the early noise.} By Itô's isometry and \eqref{eq:coldf-v},
\[
\E|I_j^{(1)}|^2=4a_j\int_{t_{\mathrm p}}^{T_{\mathrm e}}e^{-4a_j(t_u-r)}\mathsf v(r)\,dr\le4a_je^{-4a_j(t_u-T_{\mathrm e})}\,C\big[T_{\mathrm e}+N(1+t_{\mathrm p})^{-1/2}\big].
\]
Recall from \eqref{eq:coldf-lags} that $e^{-4a_j(t_u-T_{\mathrm e})}=R_N^{-\varkappa_j}e^{-4\varkappa_j(u-\chi_N)}$. Using $a_jT_{\mathrm e}=\varkappa_j\chi_N$ and $R_N^{1-\varkappa_j}\le1$, we obtain
\[
\E|I_j^{(1)}|^2\le CD_ke^{4D_k(|u|+\chi_N)}\Big[\frac{\chi_N}{R_N}+(1+t_{\mathrm p})^{-1/2}\Big]\longrightarrow0,
\]
because $e^{4D_k\chi_N}=(\log N)^{4D_k/\chi_N}$ grows more slowly than every positive power of $\log N$. For $T_{\mathrm e}\le r\le T_{\mathrm e}+U_1$, we have $\mathsf v(r)\le C$ by \eqref{eq:coldf-v}, because $N(1+T_{\mathrm e})^{-3/2}\le C$. It follows that
\[
\E|I_j^{(2)}|^2\le4a_jC\int_{-\infty}^{l_N}e^{-4a_j(t_u-r)}\,dr=Ce^{-4\varkappa_jM_*}\le Ce^{-4M_*}.
\]

\paragraph{Step 4: the late noise.} Let $\mathcal G_{j,N}=\sqrt{4a_j}\int_{l_N}^{t_u}e^{-2a_j(t_u-r)}\,dB_j(r)$. These variables are independent centered Gaussian variables with variances $1-e^{-4\varkappa_jM_*}$, and they are independent of $\mathcal F_{l_N}$, in particular of $\mathcal F_{T_{\mathrm e}}$ and of $(Y_1,\dots,Y_k)(t_{\mathrm p})$. We compare $I_j^{(3)}$ with $|Z_N|\theta_N^{-1/2}\mathcal G_{j,N}$. Let $E_N$, $\PP_E$, $\tau$, $\bar A$, $y$, and $U=U_1$ be as in the proof of \cref{prop:coldf-normalization}, for a fixed $\eps$. On $E_N\cap\{\tau>U\}$, we have $I_j^{(3)}=\tilde I_j$, where
\[
\tilde I_j=\sqrt{4a_j}\int_{l_N}^{t_u}e^{-2a_j(t_u-r)}\,\bar A(r-T_{\mathrm e})^{1/2}\ind_{\{r-T_{\mathrm e}<\tau\}}\,dB_j(r)
\]
is the integral with the stopped amplitude. Let $c_{\mathrm e}=y/\sqrt{\theta_N}$, which is $\mathcal F_{T_{\mathrm e}}$-measurable and at most $(M/\theta_*)^{1/2}$ on $E_N$. By Itô's isometry and $4a_j\int_{l_N}^{t_u}e^{-4a_j(t_u-r)}\,dr\le1$,
\[
\begin{split}
\E_E\big|\tilde I_j-c_{\mathrm e}\mathcal G_{j,N}\big|^2&\le\sup_{l_N\le r\le t_u}\E_E\big|\bar A(r-T_{\mathrm e})^{1/2}\ind_{\{r-T_{\mathrm e}<\tau\}}-c_{\mathrm e}\big|^2\\
&\le2\sup_{l_N\le r\le t_u}\E_E\Big|\bar A(r-T_{\mathrm e})-\frac{y^2}{\theta_N}\Big|+\frac{2M}{\theta_*}p_N,
\end{split}
\]
where we used $|\sqrt a-\sqrt b|^2\le|a-b|$ for $a,b\ge0$. As $a_2(l_N-T_{\mathrm e})\to\infty$, the right side tends to zero by \eqref{eq:coldf-PN-quant}. Further, $\mathcal G_{j,N}$ is independent of $\mathcal F_{T_{\mathrm e}}$ and has variance at most one, and we have
\[
\E_E\Big|\Big(c_{\mathrm e}-\frac{|Z_N|}{\sqrt{\theta_N}}\Big)\mathcal G_{j,N}\Big|^2\le\frac{\E|Y_1(T_{\mathrm e})-Z_N|^2}{\theta_*\PP(E_N)}\longrightarrow0,
\]
by \eqref{eq:coldf-TS}. We conclude that $\sqrt{\theta_N}|Z_N|^{-1}I^{(3)}_j-\mathcal G_{j,N}\to0$ in probability on $E_N\cap\{|Z_N|\ge r_0\}$.

\paragraph{Step 5: conclusion.} Combining Steps 1--4, for fixed $\eps$, $r_0$, $M_*$, and $\gamma>0$,
\[
\begin{split}
&\limsup_N\PP\Big(\max_{2\le j\le k}\big|\sqrt{2a_j}X_j(t_u)-\big(\mathsf S_{j,N}\ind_{\{j=2\}}+\mathcal G_{j,N}\big)\big|>\gamma\Big)\\
&\qquad\le\eps+\PP\big(|H_1|\le\sqrt\theta r_0\big)+\frac{Ck}{\gamma^2r_0^2}e^{-4M_*},
\end{split}
\]
where we used that $\mathsf S_{j,N}$ and $\mathcal G_{j,N}$ are tight, Chebyshev's inequality for $I_j^{(2)}$, and the factor $\sqrt{\theta_N}/|Z_N|\le r_0^{-1}$. The vector $(\mathcal G_{j,N})_{2\le j\le k}$ is independent of $(Y_1,Y_2)(t_{\mathrm p})$, and its law is within total-variation distance $Cke^{-4M_*}$ of the standard Gaussian law on $\R^{k-1}$. Using \eqref{eq:coldf-seeds}, $e^{2a_2t_{\mathrm p}}\to1$, and $\theta_N\to\theta$, we see that the variable $\mathsf S_{2,N}$ converges in distribution to $\sqrt{2\theta}\,e^{-2u}H_2/|H_1|$. Testing against bounded Lipschitz functions, letting first $N\to\infty$, then $M_*\to\infty$, then $\gamma\downarrow0$ and $r_0\downarrow0$, and finally $\eps\downarrow0$, we obtain that $(\sqrt{2a_j}X_j(t_u))_{j=2}^k$ converges in distribution to $(G_2+\sqrt{2\theta}e^{-2u}H_2/|H_1|,G_3,\dots,G_k)$, where $G_2,\dots,G_k$ are independent standard Gaussian variables, independent of $(H_1,H_2)$. Finally, the density of $H_2/|H_1|$ at $w\in\R$ is
\[
2\int_0^\infty s\,\phi(s)\phi(ws)\,ds=\frac1\pi\int_0^\infty se^{-(1+w^2)s^2/2}\,ds=\frac1{\pi(1+w^2)},
\]
and $H_2/|H_1|$ has the standard Cauchy law. This proves \eqref{eq:coldf-PH}.
\end{proof}

The Cauchy variable in \eqref{eq:coldf-PH} is the ratio $H_2/|H_1|$ of the Gaussian approximations of the first two coordinates at time $t_{\mathrm p}$, and the Gaussian variable $G_2$ is produced by the noise in the second coordinate during the last time interval $[t_u-M_*/a_2,t_u]$. They are independent because the Brownian increments after time $l_N$ are independent of $\mathcal F_{l_N}$. We never assign a Gaussian law to the stochastic integrals with the random amplitude $|Y(r)|$; they are compared with integrals of deterministic functions after the amplitude has been replaced by an $\mathcal F_{T_{\mathrm e}}$-measurable variable.
\section{The weighted law, the cutoff function, and scores}\label{sec:coldf-selected}\label{cq-sc}

In this section, we weight the path law by a smooth function of the position at the time $T_{\mathrm e}$, introduce a cutoff function, and prove the estimates that \cref{sec:coldf-entropy,sec:coldf-head} use: a formula for the density of the weighted law and its forward equation (\cref{lem:coldf-selected-density}), the probability that the cutoff differs from one and the fourth moments of the coordinates (\cref{lem:coldf-collar}), bounds on the derivatives of the cutoff (\cref{lem:coldf-cutoff}), bounds on the scores (\cref{lem:coldf-scores,lem:coldf-marginal-score}), and an upper bound on the density (\cref{lem:coldf-density}). Throughout the section, we assume $\mathrm H(\theta_*,B,c_*,C_*)$; no bound on $a_3/a_2$ is used.

\paragraph{Times and the weight.}
Fix $\eps\in(0,1/8)$. With $\chi_N=\sqrt{\log\log N}$ and $T_{\mathrm e}=\chi_N/a_2$ as in \cref{sec:coldf-finite}, let
\begin{equation}\label{eq:coldf-times}
t_0=T_{\mathrm e}+\frac1{a_2},\qquad t_1=T_{\mathrm e}+\frac{\log R_N}{a_2},
\end{equation}
and recall that $U_2=2\log R_N/a_2$. For every fixed $u\in\R$, we have $t_0\le t_u\le t_1$ for large $N$, by \eqref{eq:coldf-lags}, and $t_1<T_{\mathrm e}+U_2$. Fix once and for all the smooth transition $\psi(s)=b(s)/(b(s)+b(1-s))$, where $b(s)=e^{-1/s}$ for $s>0$ and $b(s)=0$ for $s\le0$. It satisfies $\psi=0$ on $(-\infty,0]$ and $\psi=1$ on $[1,\infty)$. Only bounds on $\psi'$ and $\psi''$ enter the estimates below.

Let $h,M$ be given by \cref{prop:coldf-entrance} with $\eps/2$ in place of $\eps$, so that they depend only on $\eps$, $\theta_*$, $c_*$, and $C_*$. Let $\sigma_{\mathrm e}=\min\{h^2/M,1/2\}$ and $\sigma_0=\sigma_{\mathrm e}/2$, and write $q(x)=x_1^2/N$. By \cref{prop:coldf-entrance}, we have $\PP(q(X_{T_{\mathrm e}})\ge\sigma_{\mathrm e})\ge1-\eps/2-o(1)$. We define
\begin{equation}\label{eq:coldf-weight}
\Psi_0(x)=\psi\Big(\frac{q(x)}{\sigma_0}-1\Big),\qquad\Psi=\Psi_0(X_{T_{\mathrm e}}),\qquad Z_\Psi=\E\Psi .
\end{equation}
The function $\Psi_0$ is smooth on $S_N$, invariant under $R_1$, equal to one on $\{q\ge\sigma_{\mathrm e}\}$, and equal to zero on $\{q\le\sigma_0\}$. It follows that $Z_\Psi\ge\PP(q(X_{T_{\mathrm e}})\ge\sigma_{\mathrm e})\ge1-\eps$ for large $N$. We write $P$ for the law of the whole process $(X_0,B)$, as in \cref{sec:score-setting}, and we call
\[
Q=\frac{\Psi}{Z_\Psi}\,P
\]
the weighted law. For $t\ge0$, we let $Q_t$ be the law of $X_t$ under $Q$.

The variable $\Psi$ is $\mathcal F_{T_{\mathrm e}}$-measurable. By the Markov property of \eqref{eq:coldf-X}, conditionally on $\mathcal F_{T_{\mathrm e}}$, the process $(X_{T_{\mathrm e}+s})_{s\ge0}$ is the diffusion generated by $L$ started from $X_{T_{\mathrm e}}$, and the increments of $B$ after $T_{\mathrm e}$ are independent of $\mathcal F_{T_{\mathrm e}}$. Both statements remain true under $Q$, because $dQ/dP=\Psi/Z_\Psi$ is $\mathcal F_{T_{\mathrm e}}$-measurable. In particular, $Q_t=Q_{T_{\mathrm e}}P_{t-T_{\mathrm e}}$ for $t\ge T_{\mathrm e}$, and $Q_{T_{\mathrm e}}$ is concentrated on $\{q>\sigma_0\}$. We make no claim about the law of $B$ before $T_{\mathrm e}$ under $Q$. The law of $(X_0,B)$ is invariant under the reflection of the first coordinates of $X_0$ and $B$, which maps $X$ to $R_1X$ and leaves $\Psi$ unchanged. It follows that every $Q_t$ is invariant under $R_1$. By \cref{lem:score-domination}, applied to the law of $X_t$ and the measure $A\mapsto\E[\Psi\ind_{\{X_t\in A\}}]$, and since $0\le\Psi\le1$, we have
\begin{equation}\label{eq:coldf-restriction-loss}
Q_t\le\frac{\nu_NP_t}{Z_\Psi},\qquad\|Q_t-\nu_NP_t\|_{\TV}\le1-Z_\Psi\le\eps .
\end{equation}

\begin{lemma}[The density of the weighted law]\label{lem:coldf-selected-density}
For $t>T_{\mathrm e}$, the law $Q_t$ has a density $\rho_t=dQ_t/d\nu_N$ which is twice continuously differentiable in space and once continuously differentiable in time. The density, its first and second spatial derivatives, and its time derivative are jointly continuous on $(T_{\mathrm e},\infty)\times S_N$. Let $Z_\pi=\int e^{-F}\,d\nu_N$. For $s\ge0$,
\begin{equation}\label{eq:coldf-selected-density}
\frac{dQ_{T_{\mathrm e}}}{d\pi}=\frac{\Psi_0}{Z_\Psi}\,P_{T_{\mathrm e}}\big(Z_\pi e^F\big),\qquad
\frac{dQ_{T_{\mathrm e}+s}}{d\pi}=P_s\Big(\frac{dQ_{T_{\mathrm e}}}{d\pi}\Big).
\end{equation}
In graph coordinates, a nonnegative representative $f_t=dQ_t^+/dG$ has the same $C^2$ spatial and $C^1$ time regularity, with $f_t$, $\nabla f_t$, $\nabla^2f_t$, and $\partial_tf_t$ jointly continuous, hence bounded on compact cylinders in $(T_{\mathrm e},\infty)\times U_N$, and satisfies
\begin{equation}\label{eq:coldf-forward}
\partial_tf_t=L_Gf_t-\operatorname{div}_G\Big(\frac yN\,f_t\Big),\qquad L_G=\operatorname{div}_G(\mathfrak g\nabla),
\end{equation}
with $\mathfrak g$ and $\operatorname{div}_G$ as in \cref{sec:score-chart-entropy}.
\end{lemma}

\begin{proof}
The density of $\nu_N$ with respect to $\pi$ is $Z_\pi e^F$, which is bounded. For bounded measurable $\varphi$, the reversibility of $\pi$ gives $\int\varphi\,d(\nu_NP_{T_{\mathrm e}})=\int P_{T_{\mathrm e}}\varphi\,Z_\pi e^F\,d\pi=\int\varphi\,P_{T_{\mathrm e}}(Z_\pi e^F)\,d\pi$, so that $d(\nu_NP_{T_{\mathrm e}})/d\pi=P_{T_{\mathrm e}}(Z_\pi e^F)$. As $Q_{T_{\mathrm e}}(A)=Z_\Psi^{-1}\E[\Psi_0(X_{T_{\mathrm e}})\ind_{\{X_{T_{\mathrm e}}\in A\}}]$, we obtain the first formula in \eqref{eq:coldf-selected-density}. For $s\ge0$, the identity $Q_{T_{\mathrm e}+s}=Q_{T_{\mathrm e}}P_s$ and reversibility give
\[
\int\varphi\,dQ_{T_{\mathrm e}+s}=\int\frac{dQ_{T_{\mathrm e}}}{d\pi}\,P_s\varphi\,d\pi=\int\varphi\,P_s\Big(\frac{dQ_{T_{\mathrm e}}}{d\pi}\Big)\,d\pi ,
\]
which is the second formula.

For the regularity, let $\sigma_t(A)=\E[\Psi\ind_{\{X_t\in A\}}]=Z_\Psi Q_t(A)$ be the endpoint measure of \cref{lem:score-regularity} with $T=T_{\mathrm e}$, the weight $\Psi$, and $D=S_N$. Apply that lemma to the original uniformly initialized diffusion and choose its density representative $u$, retaining its first time derivative and first two spatial derivatives. Set $\rho_t=u(t,\cdot)/Z_\Psi$. The graph formula in \cref{lem:score-chart} gives $f_t(y)=2\omega_N\rho_t(x^+(y))/(x_1(y)\gamma(y))$ on $U_N$, where $\gamma$ is the density \eqref{eq:score-gaussian} of $G$. The chart map and its prefactor are smooth on $U_N$, so the chain rule gives the asserted spatial derivatives and their joint continuity; the same holds for the time derivative. Let $\varphi\in C^\infty_c(U_N)$. By \eqref{eq:score-forward-chart}, divided by $Z_\Psi$,
\[
\frac d{dt}\int\varphi f_t\,dG=\int f_t\Big(L_G\varphi+\frac yN\cdot\nabla\varphi\Big)\,dG=\int\varphi\Big(L_Gf_t-\operatorname{div}_G\Big(\frac yN\,f_t\Big)\Big)\,dG .
\]
In the second step, we used \eqref{eq:score-chart-ibp} and the divergence theorem for the weighted divergence $\operatorname{div}_G$. Differentiating under the integral on the left, which is allowed by the joint continuity of $\partial_tf_t$ and the compact support of $\varphi$, and using that $\varphi$ is arbitrary, we obtain \eqref{eq:coldf-forward}.
\end{proof}

We work with this representative of the density throughout. The estimates below use only this finite regularity near the support of the cutoff function, and no lower bound on it.

\paragraph{The cap of the cutoff and the residence error.}
Let
\begin{equation}\label{eq:coldf-r}
r=\frac14\min\Big\{\sigma_0,\ \frac{\theta_*}8,\ \frac{\theta_*\sigma_0}{16(1+32/\theta_*)}\Big\},\qquad A=\frac{16}r,
\end{equation}
and let $M_A$ and $J_N$ be as in \cref{lem:coldf-bounded-head}, for $N>M_A$. Then $\sigma'=2r$ satisfies \eqref{eq:coldf-sigma-prime} with $\sigma=\sigma_0$, with the strict inequality $2r<\sigma_0$. Let $c_0>0$ be small enough that the bounds in \cref{prop:coldf-residence} and its ratio construction hold with $\sigma=\sigma_0$, $\sigma'=2r$, for both $K=1$ and $K=2$; it depends only on $r$, $\theta_*$, and $B$. We set
\begin{equation}\label{eq:coldf-pN}
p_N=2\exp\Big(-\frac{c_0c_*N^{1/3}}{\log(C_*N^{1/3})}\Big)+(N^3+2)\,e^{-3\theta_*^2c_*N^{1/3}/1024}+2(N^3+2)\,e^{-c_0N^3}.
\end{equation}
By \cref{lem:coldf-consequences}, we have $c_*N^{1/3}\le R_N\le C_*N^{1/3}$, and therefore, for large $N$, the bound $\eps_N$ of \eqref{eq:coldf-residence} with these parameters satisfies $\eps_N\le p_N$. The sequence $p_N$ does not depend on the spectrum, and $N^bp_N\to0$ for every $b>0$: the first exponent is of order $N^{1/3}/\log N$, and the other two exponentials decay faster than every power of $N$. Here and below, ``for large $N$'' means for $N$ larger than a constant depending only on $\eps$, the spectral constants, and $\psi$.

\paragraph{The cutoff function.}
Let
\begin{equation}\label{eq:coldf-eta}
\chi(s)=\psi\Big(\frac{2s}r-1\Big),\qquad\zeta=\chi\circ q,\qquad\eta=\zeta^8 .
\end{equation}
Then $\chi=0$ on $(-\infty,r/2]$ and $\chi=1$ on $[r,\infty)$, and we have $\|\chi'\|_\infty\le2\|\psi'\|_\infty/r$ and $\|\chi''\|_\infty\le4\|\psi''\|_\infty/r^2$. The functions $\zeta$ and $\eta$ are smooth on $S_N$, invariant under every reflection $R_j$, equal to one on $\{q\ge r\}$, and equal to zero on $\{q\le r/2\}$. They depend only on $x_1^2$, and they do not restrict the other coordinates. Let
\[
\mathcal K=\{q<r\},\qquad M_t=\E_Q\,\eta(X_t),\qquad Q_t^\eta=\frac{\eta\,Q_t}{M_t}.
\]
Outside $\mathcal K$, we have $\eta=1$, and all derivatives of $\eta$ vanish. The probability measure $Q_t^\eta$ is the normalized cutoff-weighted law of \cref{sec:score-setting}, with normalizing mass $M_t$.

\begin{lemma}[The region outside which the cutoff equals one]\label{lem:coldf-collar}
There exists $C>0$, depending only on $\eps$ and the spectral constants, such that for large $N$ and all $t\in[T_{\mathrm e},T_{\mathrm e}+U_2]$,
\begin{equation}\label{eq:coldf-collar}
Q\big(q(X_t)<2r\big)\le p_N,\qquad Q(X_t\in\mathcal K)\le p_N,\qquad1-M_t\le p_N,\qquad Q\big(\eta(X_t)\ne1\big)\le p_N,
\end{equation}
and, for $t\in[T_{\mathrm e},t_1]$ with $s=t-T_{\mathrm e}$, for every $2\le j\le N$,
\begin{equation}\label{eq:coldf-X2-moment}
\E_QX_j(t)^4\le CN^2\big[e^{-8a_js}+(Na_j)^{-2}+p_N\big].
\end{equation}
\end{lemma}

The constant in \eqref{eq:coldf-X2-moment} does not depend on $j$, $N$, or $t$. The bounds \eqref{eq:coldf-collar} hold at each fixed time through $T_{\mathrm e}+U_2$; the fourth-moment bound is asserted only through $t_1=T_{\mathrm e}+\log R_N/a_2$. This shorter interval contains every fixed-offset profile time $t_u$ for all sufficiently large $N$.

\begin{proof}
Apply \cref{prop:coldf-residence} to the original uniform-start path with $T=T_{\mathrm e}$, $w=\Psi$, $\sigma=\sigma_0$, $\sigma'=2r$, and $K=2$. Its support hypothesis holds because $\Psi\ne0$ implies $q(X_{T_{\mathrm e}})>\sigma_0$. The resulting weighted law is exactly $Q$, so the first estimate in \eqref{eq:coldf-collar} follows, with error at most $\eps_N\le p_N$. For the ratio and moment estimates, use the same weighted-path construction over the shorter interval $0\le s\le\log R_N/a_2$. Reflecting the first coordinate by its $\mathcal F_{T_{\mathrm e}}$-measurable sign leaves the later Brownian increments Brownian and changes neither $X_j$ for $j\ge2$ nor any cap event. The construction in the proof of \cref{prop:coldf-residence}, now with $K=1$, supplies an event $\mathcal A$ with $Q(\mathcal A^c)\le p_N$, on which $X_1(T_{\mathrm e}+s)^2\ge2rN$, $|\log\cE_s|\le\gamma$ with $\gamma=\theta_*/1024$, and
\begin{equation}\label{eq:coldf-ratio-after}
\frac{X_j(T_{\mathrm e}+s)}{|X_1(T_{\mathrm e}+s)|}=\cE_s\Big[e^{-2a_js}\,\frac{X_j(T_{\mathrm e})}{|X_1(T_{\mathrm e})|}+M_j(s)\Big],\qquad j\ge2,
\end{equation}
where $\cE$ and the stopped integrals $M_j$ are those of \eqref{eq:coldf-ratio-formula} for the reflected process.

The other three bounds in \eqref{eq:coldf-collar} follow from $\mathcal K\subset\{q<2r\}$, $\{\eta\ne1\}\subset\mathcal K$, and $1-M_t\le Q(\eta(X_t)\ne1)$, which holds because $0\le\eta\le1$.

For the fourth moments, fix $0\le s\le\log R_N/a_2$ and $j\ge2$. As in Step 3 of the proof of \cref{prop:coldf-residence}, with $\sigma'=2r$, the variable $M_j(s)$ is the terminal value of a continuous martingale whose quadratic variation is at most $d_j=e^{2\gamma}/(4rNa_j)$. Under $Q$, the Brownian increments after $T_{\mathrm e}$ remain Brownian, so the third bound in \eqref{eq:score-subgaussian} with $p=2$ directly gives $\E_QM_j(s)^4\le16d_j^2$. We use only this moment bound, and we make no claim about the conditional law of $M_j(s)$. On $\mathcal A$, we have $X_1^2\le N$, $X_j(T_{\mathrm e})^2/X_1(T_{\mathrm e})^2\le\sigma_0^{-1}$, and $e^{4\gamma}\le2$. Using \eqref{eq:coldf-ratio-after} and $(b_1+b_2)^4\le8(b_1^4+b_2^4)$, we find that on $\mathcal A$,
\[
X_j(T_{\mathrm e}+s)^4\le N^2\,\frac{X_j(T_{\mathrm e}+s)^4}{X_1(T_{\mathrm e}+s)^4}\le16N^2\big[\sigma_0^{-2}e^{-8a_js}+M_j(s)^4\big].
\]
On $\mathcal A^c$, we use $X_j^4\le N^2$. Combining these bounds, we obtain
\[
\E_QX_j(T_{\mathrm e}+s)^4\le16N^2\big[\sigma_0^{-2}e^{-8a_js}+16d_j^2\big]+N^2p_N ,
\]
and $16d_j^2=e^{4\gamma}r^{-2}(Na_j)^{-2}\le2r^{-2}(Na_j)^{-2}$. This proves \eqref{eq:coldf-X2-moment}.
\end{proof}

\begin{lemma}[Derivatives of the cutoff]\label{lem:coldf-cutoff}
There exists $C>0$, depending only on $r$, $B$, and $\psi$, such that on $S_N$, for $2\le j\le N$,
\begin{equation}\label{eq:coldf-cutoff-derivatives}
\frac{\Gamma(\eta)}{\eta}\le\frac CN\,\eta^{3/4}\ind_{\mathcal K},\qquad
|L\eta|\le C\eta^{3/4}\ind_{\mathcal K},\qquad
|K_{1j}\eta|\le C\eta^{7/8}\le C\eta^{1/2},
\end{equation}
where the ratio is zero where $\eta=0$, and $K_{1j}=x_1\partial_j-x_j\partial_1$.
\end{lemma}

\begin{proof}
Recall from \eqref{eq:model-sde} that, for a function $f$ smooth near $S_N$, we have $\Gamma(f)=|\Pi(x)\nabla f|^2$ and $Lf=\Tr(\Pi(x)\nabla^2f)-(1-1/N)\ip{x}{\nabla f}-\ip{\Pi(x)\nabla F}{\nabla f}$. For $q$, a direct computation gives
\[
\Gamma(q)=\frac{4q(1-q)}N\le\frac1N,\qquad Lq=\frac2N-2q+\frac{4qF}N,\qquad|Lq|\le2+4B,
\]
where we used $\Pi(x)\nabla F\cdot\nabla q=-4qF/N$, which holds because $(\nabla F)_1=0$ and $x\cdot\nabla F=2F$, and $0\le F\le BN$. Further, $K_{1j}q=-2x_1x_j/N$, so that $|K_{1j}q|\le(x_1^2+x_j^2)/N\le1$. By the chain rule, with $\chi$ and its derivatives evaluated at $q$,
\[
\nabla\eta=8\chi^7\chi'\,\nabla q,\qquad
L\eta=8\chi^7\chi'\,Lq+\big(56\chi^6(\chi')^2+8\chi^7\chi''\big)\Gamma(q),\qquad
K_{1j}\eta=8\chi^7\chi'\,K_{1j}q .
\]
Since $\eta^{3/4}=\chi^6$ and $\eta^{7/8}=\chi^7$, we obtain $\Gamma(\eta)/\eta=64\chi^6(\chi')^2\Gamma(q)\le64\|\chi'\|_\infty^2N^{-1}\eta^{3/4}$,
\[
|L\eta|\le\big(8\|\chi'\|_\infty(2+4B)+56\|\chi'\|_\infty^2+8\|\chi''\|_\infty\big)\eta^{3/4},
\]
and $|K_{1j}\eta|\le8\|\chi'\|_\infty\eta^{7/8}$. In the bound on $L\eta$, we used $\chi^7\le\chi^6$ and $\Gamma(q)\le1$. All these derivatives vanish unless $\chi'(q)\ne0$ or $\chi''(q)\ne0$, which happens only in $\{r/2<q<r\}\subset\mathcal K$. The bounds on $\chi'$ and $\chi''$ stated after \eqref{eq:coldf-eta} complete the proof.
\end{proof}

\begin{lemma}[Scores of the weighted law]\label{lem:coldf-scores}
There exists a numerical constant $C>0$ such that for large $N$, $t\in[t_0,t_1]$, and $1\le i<j\le N$, the law $Q_t$ has a weak $K_{ij}$-score $K_{ij}\log\rho_t$, and
\begin{equation}\label{cq-sc-reset-scores}
\E_Q\big|K_{ij}\log\rho_t(X_t)\big|^4\le CN^2a_j^2 .
\end{equation}
In particular, $\E_Q|K_{12}\log\rho_t(X_t)|^2\le CR_N$.
\end{lemma}

\begin{proof}
We use \cref{csr-thm:reset} with $p=2$, the domain $D=S_N$ (so that there is no killing), $H=N$, the Killing field $K_{ij}$, the final interval $[t-\ell,t]$ with $\ell=1/a_j$, the linear ramp, and the weight $W=\Psi$. We check its hypotheses. The domain $S_N$ is invariant under all rotations, and $x_i^2+x_j^2\le N$ on $S_N$. The process $X$ solves \eqref{eq:coldf-X}, which is \eqref{mc-eq:sr1}, and it is adapted to the filtration $(\mathcal F_s)$ generated by $X_0$ and $\mathcal B$, for which $B$ is a Brownian motion (\cref{sec:coldf-process}). Since $\ell\le1/a_2$ and $t\ge t_0=T_{\mathrm e}+1/a_2$, we have $t-\ell\ge T_{\mathrm e}$. In the notation of \cref{csr-thm:reset}, the weight is $W=\Phi(\xi,X|_{[t-\ell,t]})$ with the $\mathcal F_{t-\ell}$-measurable variable $\xi=\Psi$ and $\Phi(e,\omega)=e$; it takes values in $[0,1]$, and it is unchanged by the rotations, which act only on $[t-\ell,t]$. The normalizing constant is $\E W=Z_\Psi\ge1/2$, and the weighted endpoint law is $Q_t$. With $\Delta=a_j-a_i\le a_j$, \eqref{mc-eq:sr5} implies
\[
\E_Q|K_{ij}\log\rho_t(X_t)|^4\le\frac{C_2}{Z_\Psi}\big[N(\ell^{-1}+\Delta^2\ell)\big]^2\le8C_2N^2a_j^2 ,
\]
where $C_2$ is the constant of \cref{csr-thm:reset} with $p=2$. For $(i,j)=(1,2)$, this is $8C_2R_N^2$, and the Cauchy--Schwarz inequality gives the last claim.
\end{proof}

The bound \eqref{cq-sc-reset-scores} requires no bound on the scores of the law at earlier times: the rotation acts only on the last interval of length $1/a_j$, and it starts from the identity, also when $t-\ell=T_{\mathrm e}$.

\paragraph{Graph coordinates for the weighted law.}
We use the graph coordinates $y=(x_2,\dots,x_N)$ of \cref{sec:coldf-stationary} and the splitting $y=(z,v)$ of \cref{sec:score-coordinates} with $J=J_N$. Thus $z=(x_2,\dots,x_{J_N})$ are the retained coordinates and $v=(x_{J_N+1},\dots,x_N)$ the remaining ones, and $G=G_{\mathrm z}\otimes G_{\mathrm v}$. Recall that $J_N$ is the index of \cref{lem:coldf-bounded-head} with $A=16/r$; it may depend on $N$ and on the spectrum, and $2\le J_N\le M_A$. Recall also from \cref{lem:coldf-selected-density} that $f_t=dQ_t^+/dG$ for $t>T_{\mathrm e}$. Viewed as a function of $y$, $\eta$ is smooth with compact support in $U_N$, since $\eta(y)\ne0$ only if $|y|^2<(1-r/2)N$. Let
\begin{equation}\label{eq:coldf-w}
w_t=\frac{\eta f_t}{M_t},\qquad\bar w_t(z)=\int w_t(z,v)\,G_{\mathrm v}(dv),
\end{equation}
extended by zero outside $U_N$. Then $w_tG=(Q_t^\eta)^+$, and $\bar w_t$ is the density of the law of $z$ under $Q_t^\eta$ with respect to $G_{\mathrm z}$. The function $w_t$ vanishes on $\{q\le r/2\}$.

\begin{lemma}[An upper bound on the density]\label{lem:coldf-density}
For $t\ge T_{\mathrm e}$, we have $dQ_t/d\pi\le e^{BN}/Z_\Psi$ on $S_N$. For $t>T_{\mathrm e}$ and large $N$,
\begin{equation}\label{eq:coldf-density}
f_t\le\frac{e^{BN}}{Z_\Psi\,\theta_*\,(r/2)^{1/2}}\le e^{CN}\qquad\text{on }D_{r/2}=\{y:|y|^2\le(1-r/2)N\},
\end{equation}
with $C$ depending only on $B$, $\theta_*$, and $r$.
\end{lemma}

\begin{proof}
The density of $\nu_N$ with respect to $\pi$ is $Z_\pi e^F$, with $Z_\pi\le1$, and it is at most $e^{BN}$ by \cref{lem:coldf-consequences}. By the reversibility of $\pi$, the density of $\nu_NP_t$ with respect to $\pi$ is $P_t(Z_\pi e^F)\le e^{BN}$, by the positivity of $P_t$ and $P_t1=1$. Then \eqref{eq:coldf-restriction-loss} implies $dQ_t/d\pi\le e^{BN}/Z_\Psi$. Both $Q_t$ and $\pi$ are invariant under $R_1$, and the same bound holds for $dQ_t^+/d\pi^+$. Finally, $r/2\le\theta_*/2$, and \cref{lem:coldf-cap-gibbs} gives $d\pi^+/dG\le(r/2)^{-1/2}\theta_*^{-1}$ on $D_{r/2}$. This proves the first bound in \eqref{eq:coldf-density}, and the second follows from $Z_\Psi\ge1/2$.
\end{proof}

The bound \eqref{eq:coldf-density} is crude, but it holds for $Q_t$ itself, at every time. We use it only through logarithms, where it costs a factor of order $N$.

\paragraph{The score of the retained coordinates.}
For $t\in[t_0,t_1]$, let
\begin{equation}\label{eq:coldf-B}
S_t(z)=z\cdot\nabla_z\log\bar w_t(z),\qquad\mathsf B(t)=\int w_t\,S_t^2\,dG ,
\end{equation}
where $S_t$ is defined on $\{\bar w_t>0\}$. The function $\bar w_t$ is $C^2$, since $w_t$ is $C^2$ with compact support. The quantity $\mathsf B(t)$ is the second moment, under $Q_t^\eta$, of the derivative of $\log\bar w_t$ along the radial vector field $z\cdot\nabla_z$ of the retained coordinates.

\begin{lemma}[The score of the retained coordinates]\label{lem:coldf-marginal-score}
There exists $C>0$, depending only on $\eps$, $\theta_*$, $B$, $c_*$, $C_*$, and $\psi$, such that for large $N$ and all $t\in[t_0,t_1]$,
\begin{equation}\label{cq-sc-reset-marginal-score}
\mathsf B(t)\le C\Big\{1+R_Ne^{-4a_2(t-T_{\mathrm e})}+R_N^2e^{-8a_2(t-T_{\mathrm e})}\Big\}.
\end{equation}
\end{lemma}

The constant depends on the spectral constants also through $A$ and $M_A$, and it is uniform over the index $J_N$ and over the ratios $a_j/a_2$ with $j\le J_N$. We use no convergence of these ratios. The last term in \eqref{cq-sc-reset-marginal-score} comes from the Gaussian reference $G_{\mathrm z}$. It is large at the beginning of the interval, and it is integrated against a contracting factor in \cref{sec:coldf-entropy}.

\begin{proof}
For $2\le j\le N$, let $s_j=K_{1j}\log\rho_t$ be the weak score of \cref{lem:coldf-scores}. The law $Q_t^\eta$ is invariant under $R_1$ and vanishes on $\{x_1^2<rN/2\}$. Since $s_j\in L^2(Q_t)$ and $|K_{1j}\eta|\le C\eta^{1/2}$ (\cref{lem:coldf-cutoff}), \cref{csh-lem:cut-score} with $p=1$ implies that $Q_t^\eta$ has the weak $K_{1j}$-score $s_j+\ind_{\{\eta>0\}}K_{1j}\log\eta$. We apply \eqref{mc-eq:te14} of \cref{lem:score-marginal-score} with $J=J_N$ and $r_0=r/2$. For $2\le j\le J_N$, almost everywhere on $\{\bar w_t>0\}$, we obtain
\begin{equation}\label{eq:coldf-marginal-terms}
z_j\partial_{z_j}\log\bar w_t=\E_w\Big[\frac{z_j}{x_1}\,s_j\circ x^++\frac{z_j}{x_1}\,(K_{1j}\log\eta)\circ x^++\frac{z_j^2}{x_1^2}\,\Big|\,z\Big]+2a_jz_j^2 ,
\end{equation}
where $\E_w[\,\cdot\mid z]$ is the conditional expectation under $w_tG$ and $x_1=x_1(y)$. The term $z_j^2/x_1^2$ comes from the Jacobian $x_1^{-1}$ of the graph coordinates (\cref{lem:score-chart}), and it has a positive sign. The term $2a_jz_j^2$ comes from the Gaussian reference $G_{\mathrm z}$.

Using the conditional Jensen inequality and $(b_1+b_2+b_3+b_4)^2\le4(b_1^2+b_2^2+b_3^2+b_4^2)$, we see that $\int w_t(z_j\partial_{z_j}\log\bar w_t)^2\,dG$ is at most four times the sum of the second moments under $w_tG$ of the four terms. The functions $|s_j|$, $|K_{1j}\eta|$, $x_j^2$, and $x_1^2$ are invariant under $R_1$ (see the discussion after \cref{lem:score-chart}), and these second moments are equal to the corresponding second moments under $Q_t^\eta$. On the support of $\eta$, we have $x_1^2\ge rN/2$, and $Q_t^\eta\le Q_t/M_t\le2Q_t$ for large $N$, by \eqref{eq:coldf-collar}. We write $\E_Q$ for expectations of functions of $X_t$ under $Q$, and recall that $z_j=x_j$.

\emph{The first term.} By the Cauchy--Schwarz inequality, \eqref{eq:coldf-X2-moment}, and \cref{lem:coldf-scores},
\[
\begin{split}
\E_{Q_t^\eta}\frac{x_j^2s_j^2}{x_1^2}&\le\frac4{rN}\big(\E_QX_j^4\big)^{1/2}\big(\E_Q|s_j|^4\big)^{1/2}\\
&\le C\big[Na_je^{-4a_j(t-T_{\mathrm e})}+1+Na_jp_N^{1/2}\big].
\end{split}
\]
\emph{The second term.} Using $K_{1j}q=-2x_1x_j/N$, we find
\[
\frac{z_jK_{1j}\log\eta}{x_1}=-\frac{16z_j^2}N\,\frac{\chi'(q)}{\chi(q)} .
\]
In the second moment under $Q_t^\eta$, the factor $\eta=\chi^8$ cancels the denominator, and this term contributes at most $C\E_QX_j^4/N^2$. \emph{The third term} contributes at most $8\E_QX_j^4/(r^2N^2)$, since $x_1^4\ge r^2N^2/4$ on the support of $\eta$. \emph{The fourth term} contributes at most $8a_j^2\E_QX_j^4$.

For $2\le j\le J_N$, we have $a_2\le a_j\le Aa_2$ by \cref{lem:coldf-bounded-head}, and \eqref{eq:coldf-X2-moment} gives
\[
\frac{\E_QX_j^4}{N^2}+a_j^2\,\E_QX_j^4\le C\big[1+R_N^2e^{-8a_2(t-T_{\mathrm e})}+R_N^2p_N\big]
\]
and
\[
Na_je^{-4a_j(t-T_{\mathrm e})}+Na_jp_N^{1/2}\le A\big[R_Ne^{-4a_2(t-T_{\mathrm e})}+R_Np_N^{1/2}\big].
\]
As $p_N$ tends to zero faster than any power of $N$, the terms $R_Np_N^{1/2}$ and $R_N^2p_N$ are at most one for large $N$. We conclude that, for $2\le j\le J_N$,
\[
\int w_t\big(z_j\partial_{z_j}\log\bar w_t\big)^2\,dG\le C\big\{1+R_Ne^{-4a_2(t-T_{\mathrm e})}+R_N^2e^{-8a_2(t-T_{\mathrm e})}\big\}.
\]
Finally, $S_t=\sum_{j=2}^{J_N}z_j\partial_{z_j}\log\bar w_t$, and the inequality $(\sum_{j=2}^{J_N}b_j)^2\le(J_N-1)\sum_{j=2}^{J_N}b_j^2$ with $J_N\le M_A$ proves \eqref{cq-sc-reset-marginal-score}.
\end{proof}
\section{Conditional relative entropy of the remaining coordinates}\label{sec:coldf-entropy}\label{cq-tl}

In this section, we show that, for the weighted law multiplied by the cutoff and normalized, at the times $t_u$, the conditional law of the remaining coordinates $v=(x_{J_N+1},\dots,x_N)$ given the retained coordinates $z=(x_2,\dots,x_{J_N})$ is close to the Gaussian law $G_{\mathrm v}$ in relative entropy. We use the notation of \cref{sec:coldf-selected}, and for $t\in(T_{\mathrm e},T_{\mathrm e}+U_2)$ we let
\begin{equation}\label{eq:coldf-HD}
g_t=\log w_t-\log\bar w_t,\qquad
\mathscr H(t)=\int w_tg_t\,dG,\qquad
\mathscr D(t)=\int w_t\,\Gamma(g_t)\,dG,
\end{equation}
where, in graph coordinates, $\Gamma(\varphi)=\nabla\varphi^\T(I-yy^\T/N)\nabla\varphi$ is the carré du champ of $L$. Logarithms and their derivatives are evaluated only on $\{w_t>0\}$, and integrands that contain the factor $w_t$ are set to zero elsewhere. These are the quantities \eqref{eq:score-H-D} of \cref{sec:score-entropy}, with $J=J_N$. In particular, $\mathscr H(t)=\KL\big(w_tG\,\big\Vert\,(\bar w_tG_{\mathrm z})\otimes G_{\mathrm v}\big)\in[0,\infty]$ is the conditional relative entropy of the remaining coordinates given $z$, averaged over the law of $z$. Throughout the section, we assume $\mathrm H(\theta_*,B,c_*,C_*)$, and $C$ denotes constants depending only on $\eps$, the spectral constants, and $\psi$.

The argument has three parts. The initial value $\mathscr H(t_0)$ is of order $N$, by the upper bound on the density (\cref{lem:coldf-initial-entropy}). The conditional relative entropy identity of \cref{sec:scores}, together with \cref{lem:coldf-coarse-lsi}, gives a differential inequality with rate $16a_2$. During the time $t_u-t_0$, which is close to $\log R_N/(4a_2)$, this rate multiplies the entropy by about $R_N^{-4}$, and this beats the initial value $N\le c_*^{-3}R_N^3$.

\begin{lemma}[Initial entropy]\label{lem:coldf-initial-entropy}
For large $N$ and every $t\in(T_{\mathrm e},T_{\mathrm e}+U_2)$,
\begin{equation}\label{eq:coldf-initial-entropy}
0\le\mathscr H(t)\le\KL(w_tG\Vert G)\le BN+\log\frac4{\theta_*(r/2)^{1/2}}\le CN .
\end{equation}
In particular, $\mathscr H(t_0)\le CN$.
\end{lemma}

\begin{proof}
We have $M_t\ge1/2$ by \eqref{eq:coldf-collar}, and $\eta$ vanishes outside $D_{r/2}$. Since $Z_\Psi\ge1/2$, \cref{lem:coldf-density} implies that $w_t\le4e^{BN}/(\theta_*(r/2)^{1/2})$. As $\int w_t\,dG=1$, we have $\KL(w_tG\Vert G)=\int w_t\log w_t\,dG\le\log\sup w_t$, which is the third inequality. Here the positive part of $w_t\log w_t$ is integrable because $w_t$ is bounded, and its negative part is bounded by $1/e$. The chain rule \eqref{eq:score-chain-rule} \cite[Theorem~2.5.3 and Section~8.5]{CoverThomas2006} gives $\KL(w_tG\Vert G)=\KL(\bar w_tG_{\mathrm z}\Vert G_{\mathrm z})+\mathscr H(t)$, and both terms on the right are nonnegative. This proves the first two inequalities, and the last follows from $N\ge1$.
\end{proof}

The bound \eqref{eq:coldf-initial-entropy} concerns the weighted law itself, and it uses no comparison with another process. It is of order $N$, which is of order $R_N^3$, and the rate $16a_2$ below compensates for this.

\paragraph{Logarithms.}
Fix $t\in(T_{\mathrm e},T_{\mathrm e}+U_2)$ and let $\bar f=f_t\ind_{D_{r/2}}$. Then $\int\bar f\,dG\le1$, and \cref{lem:coldf-density} gives $\int\bar f^2\,dG\le e^{CN}$. We use \cref{cce-lem:weighted-logs} with $p=2$, its parameter $A$ equal to $N$, $z_0=1/2$, $\alpha_0=1/2$, and the product $G=G_{\mathrm z}\otimes G_{\mathrm v}$. Since $\eta$ vanishes outside $D_{r/2}$, the functions $w_t$, $\bar w_t$, and $g_t$ are the same for $\bar f$ and for $f_t$, and $\int\eta\bar f\,dG=M_t\ge1/2$. We obtain, for $\alpha\in[1/2,1]$,
\begin{equation}\label{eq:coldf-logs}
\int_{\{w_t>0\}}f_t\,\eta^\alpha\big(|g_t|^2+|\log w_t|^2+|\log\bar w_t|^2\big)\,dG\le CN^2 .
\end{equation}
Together with \eqref{eq:coldf-initial-entropy} and $\int f_t\,dG=1$, this gives
\begin{equation}\label{eq:coldf-logs-centered}
\int f_t\,\eta^{1/2}\big(g_t-\mathscr H(t)\big)^2\,dG\le CN^2 .
\end{equation}

\begin{proposition}[Conditional relative entropy at the times $t_u$]\label{prop:coldf-conditional-entropy}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$, fix $\eps\in(0,1/8)$, and let $\mathscr H$ be as in \eqref{eq:coldf-HD}. For every compact set $K\subset\R$, there exist $C_K,N_K<\infty$, depending only on $K$, $\eps$, $\theta_*$, $B$, $c_*$, $C_*$, and $\psi$, such that for $N\ge N_K$ and $u\in K$,
\begin{equation}\label{eq:coldf-conditional-entropy}
0\le\mathscr H(t_u)\le C_K\Big\{R_N^{-1}e^{16\chi_N}+R_N^5p_N^{1/2}\Big\}.
\end{equation}
The right side tends to zero as $N\to\infty$.
\end{proposition}

The bound is uniform over all spectra that satisfy $\mathrm H(\theta_*,B,c_*,C_*)$ with $N\ge N_K$, because $p_N$ does not depend on the spectrum. It concerns the splitting after the coordinate $x_{J_N}$ of \cref{lem:coldf-bounded-head}, and its constants may deteriorate as $\theta_*\to0$.

\begin{proof}
We write $\mathscr H=\mathscr H(t)$, $\mathscr D=\mathscr D(t)$, and $S=S_t$, and we write $\E_w$ for integration against $w_tG$.

\paragraph{Step 1: the entropy identity.} We apply \cref{prop:score-entropy-identity} with $J=J_N$, the domain $D=S_N$ (no killing), the time $T=T_{\mathrm e}$, the weight $\Psi$ of \eqref{eq:coldf-weight}, the function $\zeta=\chi\circ q$ of \eqref{eq:coldf-eta}, $k=8$, and the interval $\mathcal T=(T_{\mathrm e},T_{\mathrm e}+U_2)$. We check its hypotheses. The weight is $\mathcal F_{T_{\mathrm e}}$-measurable with values in $[0,1]$. The endpoint measure at time $T_{\mathrm e}$, $Z_\Psi Q_{T_{\mathrm e}}$, and the domain $S_N$ are invariant under $R_1$. In graph coordinates, $\zeta$ is smooth, takes values in $[0,1]$, and has compact support in $\{|y|^2<N\}=D^+$, since $\zeta(y)\ne0$ only if $|y|^2<(1-r/2)N$. Finally, $M_t\ge1-p_N>0$ on $\mathcal T$, by \eqref{eq:coldf-collar}. The endpoint subprobability measures of \cref{lem:score-regularity} are $Z_\Psi Q_t$, whose densities in graph coordinates are $Z_\Psi f_t$; the quantities $w_t$, $\bar w_t$, $g_t$, $\mathscr H$, $\mathscr D$, and the identity below are unchanged when $f_t$ and $M_t$ are multiplied by the same constant. By \cref{prop:score-entropy-identity}, $\mathscr H(t)$ and $\mathscr D(t)$ are finite for $t\in\mathcal T$, the function $\mathscr H$ is absolutely continuous on $[t_0,t_1]$, and for almost every $t\in\mathcal T$,
\begin{equation}\label{eq:coldf-entropy-identity}
\mathscr H'=-\mathscr D+\frac1N\E_w\big[(1+S)\,v\cdot\nabla_vg\big]+2\E_w\Gamma(g,\log\eta)+\frac1{M_t}\int f_t(g-\mathscr H)\,L\eta\,dG .
\end{equation}
The second term on the right comes from the drift $N^{-1}y\cdot\nabla$, by which the generator in graph coordinates differs from the symmetric operator $L_G$ (see \eqref{mc-eq:te20}); the coefficient one in the factor $1+S$ is the coefficient of this drift. The terms that contain only derivatives in $z$ cancel, because $\int w_t\nabla_zg_t\,dG_{\mathrm v}=0$ for every $z$ with $\bar w_t(z)>0$.

The proof of \cref{prop:score-entropy-identity} uses only the stated $C^2$ spatial and $C^1$ time regularity of $f_t$ near the support of $\zeta$, and no lower bound on $f_t$. For completeness, we recall its steps in the present setting. Fix a compact interval $\mathcal I\subset\mathcal T$ and a compact neighborhood $\mathcal O\subset U_N$ of $D_{r/2}$. By \cref{lem:coldf-selected-density}, the functions $f_t$, $\nabla f_t$, $\nabla^2f_t$, and $\partial_tf_t$ are bounded on $\mathcal I\times\mathcal O$, and $M_t$ is bounded below by a positive constant on $\mathcal I$. Let $d_0$ be the distance from $D_{r/2}$ to the complement of $\mathcal O$, and let $M_2>0$ bound $\nabla^2f_t$ on $\mathcal I\times\mathcal O$. On $D_{r/2}$, Taylor's formula along $-\nabla f_t/|\nabla f_t|$ gives $0\le f_t-\varsigma|\nabla f_t|+M_2\varsigma^2/2$ for $0\le\varsigma\le d_0$. The choice $\varsigma=|\nabla f_t|/M_2$ if this is at most $d_0$, and $\varsigma=d_0$ otherwise, yields $|\nabla f_t|^2\le C'f_t$ on $D_{r/2}$. In this paragraph, the constant $C'$ may depend on $N$ and $\mathcal I$; such constants justify the identity, and they do not enter the estimates below. Expanding $w_t=\zeta^8f_t/M_t$, we deduce that, uniformly for $t\in\mathcal I$,
\begin{equation}\label{eq:coldf-fisher-finite}
\int\frac{|\nabla w_t|^2}{w_t}\,dG<\infty,\qquad
\int\frac{|\nabla\bar w_t|^2}{\bar w_t}\,dG_{\mathrm z}\le\int w_t\,|\nabla_z\log w_t|^2\,dG<\infty .
\end{equation}
Here the first integrand is bounded by constants times $f_t\zeta^6|\nabla\zeta|^2$ and $\zeta^8|\nabla f_t|^2/f_t$, and the second inequality is the Cauchy--Schwarz inequality on each fiber. In particular, $\mathscr D(t)$ is finite. For $0<e\le1$, let $\Phi_e(\varsigma)=(\varsigma+e)\log(\varsigma+e)-\varsigma$, $g_e=\log(w_t+e)-\log(\bar w_t+e)$, and $\mathscr H_e(t)=\int\Phi_e(w_t)\,dG-\int\Phi_e(\bar w_t)\,dG_{\mathrm z}$. Then $\mathscr H_e'=\int\partial_tw_t\,g_e\,dG$. Using \eqref{eq:coldf-forward}, integration by parts with the compactly supported function $\eta g_e$, and $M_t'=\int f_tL\eta\,dG$, we find
\begin{equation}\label{eq:coldf-regularized}
\begin{split}
\mathscr H_e'={}&-\int\Gamma(w_t,g_e)\,dG+\int w_t\,\frac yN\cdot\nabla g_e\,dG+\frac1{M_t}\int f_tg_e\,L\eta\,dG\\
&+\frac2{M_t}\int f_t\,\Gamma(\eta,g_e)\,dG-\frac{M_t'}{M_t}\int w_tg_e\,dG .
\end{split}
\end{equation}
As $e\downarrow0$, the integrands converge pointwise, and they are dominated by means of \eqref{eq:coldf-fisher-finite}, \eqref{eq:coldf-logs} with $\alpha=3/4$, the bound $|L\eta|\le C\zeta^6$, and $|\log(\varsigma+e)|\le|\log\varsigma|+\log2$ for $\varsigma>0$. Here we used that the first derivatives of $f_t$, $w_t$, and $\bar w_t$ vanish where these functions vanish, that $f_t=0$ on $\{\eta>0,\ w_t=0\}$, and that $L\eta=0$ where $\zeta=0$. Integrating \eqref{eq:coldf-regularized} over subintervals of $\mathcal I$ and letting $e\downarrow0$ by dominated convergence, we find that $\mathscr H$ is absolutely continuous on $\mathcal I$, and that its derivative is, almost everywhere, the limit of the right side of \eqref{eq:coldf-regularized}. The identity $\int w_t\nabla_zg_t\,dG_{\mathrm v}=0$ and the expansion of $\Gamma$ in the variables $(z,v)$ turn this limit into \eqref{eq:coldf-entropy-identity}. This is the classical entropy dissipation calculation \cite[Section~5.2]{BakryGentilLedoux2014}, with the additional conditional and cutoff terms, which are derived in the proof of \cref{prop:score-entropy-identity}.

\paragraph{Step 2: the drift term.} On the support of $\eta$, we have $q\ge r/2$, and \eqref{eq:coldf-metric-cap} gives $|\nabla g|^2\le2\Gamma(g)/r$. Since $|v|^2\le N$, we have $|v\cdot\nabla_vg|^2\le2N\Gamma(g)/r$ there. The Cauchy--Schwarz inequality and $xy\le x^2/8+2y^2$ give
\begin{equation}\label{eq:coldf-drift-term}
\begin{split}
\frac1N\big|\E_w[(1+S)\,v\cdot\nabla_vg]\big|&\le\mathscr D^{1/2}\Big(\frac{2\E_w(1+S)^2}{rN}\Big)^{1/2}\\
&\le\frac{\mathscr D}8+\frac{4\E_w(1+S)^2}{rN}\le\frac{\mathscr D}8+\frac CN\big(1+\mathsf B(t)\big).
\end{split}
\end{equation}
In the last step, we used $(1+S)^2\le2+2S^2$ and the definition \eqref{eq:coldf-B}.

\paragraph{Step 3: the terms containing the cutoff.} By the Cauchy--Schwarz inequality, $2xy\le x^2/8+8y^2$, \cref{lem:coldf-cutoff}, $M_t\ge1/2$, and \eqref{eq:coldf-collar},
\begin{equation}\label{eq:coldf-cutoff-term}
2\big|\E_w\Gamma(g,\log\eta)\big|\le\frac{\mathscr D}8+8\E_w\Gamma(\log\eta)=\frac{\mathscr D}8+\frac8{M_t}\int f_t\,\frac{\Gamma(\eta)}\eta\,dG\le\frac{\mathscr D}8+\frac CN\,p_N .
\end{equation}
Here we used that $\mathcal K$ is invariant under $R_1$, so that $\int f_t\ind_{\mathcal K}\,dG=Q(X_t\in\mathcal K)\le p_N$. For the last term in \eqref{eq:coldf-entropy-identity}, we write $\eta^{3/4}=\eta^{1/4}\eta^{1/2}$, and we use \cref{lem:coldf-cutoff}, the Cauchy--Schwarz inequality, \eqref{eq:coldf-logs-centered}, and \eqref{eq:coldf-collar}:
\begin{equation}\label{eq:coldf-generator-term}
\begin{split}
\Big|\frac1{M_t}\int f_t(g-\mathscr H)\,L\eta\,dG\Big|&\le C\Big(\int f_t\eta^{1/2}(g-\mathscr H)^2\,dG\Big)^{1/2}\Big(\int f_t\eta\ind_{\mathcal K}\,dG\Big)^{1/2}\\
&\le CN\,p_N^{1/2}.
\end{split}
\end{equation}
All these estimates concern the same weighted law, and no relative entropy is transferred through a total variation bound.

\paragraph{Step 4: the differential inequality.} Combining \eqref{eq:coldf-entropy-identity}, \eqref{eq:coldf-drift-term}, \eqref{eq:coldf-cutoff-term}, \eqref{eq:coldf-generator-term}, and \cref{lem:coldf-marginal-score}, we obtain, for almost every $t\in[t_0,t_1]$,
\begin{equation}\label{eq:coldf-entropy-ineq}
\mathscr H'\le-\frac34\mathscr D+\frac CN\Big\{1+R_Ne^{-4a_2(t-T_{\mathrm e})}+R_N^2e^{-8a_2(t-T_{\mathrm e})}\Big\}+CN\,p_N^{1/2}.
\end{equation}
For each $t\in[t_0,t_1]$, the function $w_t$ is $C^2$, has compact support in $U_N$, and vanishes on $\{q<r/2\}$, and $a_j>Aa_2$ for $j>J_N$ by \cref{lem:coldf-bounded-head}. Then \eqref{eq:coldf-lsi} implies that $\mathscr D\ge32a_2\mathscr H$, and since $\mathscr H\ge0$, we have $-3\mathscr D/4\le-24a_2\mathscr H\le-16a_2\mathscr H$. We conclude that, for almost every $t\in[t_0,t_1]$,
\begin{equation}\label{eq:coldf-entropy-contraction}
\mathscr H'\le-16a_2\mathscr H+\frac CN\Big\{1+R_Ne^{-4a_2(t-T_{\mathrm e})}+R_N^2e^{-8a_2(t-T_{\mathrm e})}\Big\}+CN\,p_N^{1/2}.
\end{equation}
The threshold $A=16/r$ compensates for the factor $r/2$ lost in \eqref{eq:coldf-metric-cap}. No comparison of metrics finer than \eqref{eq:coldf-metric-cap} is used.

\paragraph{Step 5: integration.} Let $K\subset\R$ be compact, let $u\in K$, and let $S_u=a_2(t_u-T_{\mathrm e})=\log R_N/4+u-\chi_N$. For $N$ larger than a constant depending on $K$, we have $1\le S_u\le\log R_N$, that is, $t_0\le t_u\le t_1$. Since $\mathscr H$ is absolutely continuous on $[t_0,t_1]$, so is $e^{16a_2t}\mathscr H(t)$, and by \eqref{eq:coldf-entropy-contraction} its derivative is at most $e^{16a_2t}$ times the last two terms of \eqref{eq:coldf-entropy-contraction}, almost everywhere. Integrating from $t_0$ to $t_u$, changing variables to $\varsigma=a_2(t-T_{\mathrm e})$, and using $1/(Na_2)=1/R_N$ and \cref{lem:coldf-initial-entropy}, we obtain
\begin{equation}\label{eq:coldf-entropy-integrated}
\begin{split}
\mathscr H(t_u)\le{}&CN\,e^{-16(S_u-1)}+\frac C{R_N}\int_1^{S_u}e^{-16(S_u-\varsigma)}\big(1+R_Ne^{-4\varsigma}+R_N^2e^{-8\varsigma}\big)\,d\varsigma\\
&+\frac{CN}{16a_2}\,p_N^{1/2}.
\end{split}
\end{equation}
Only the inequality \eqref{eq:coldf-entropy-contraction} almost everywhere is used here. Factoring out $e^{-16S_u}$, we see that the three parts of the integral are at most $C/(16R_N)$, $Ce^{-4S_u}/12$, and $CR_Ne^{-8S_u}/8$. By \cref{lem:coldf-consequences}, we have $c_*N^{1/3}\le R_N\le C_*N^{1/3}$, and therefore
\begin{equation}\label{eq:coldf-N-R}
N\le c_*^{-3}R_N^3,\qquad\frac N{a_2}=\frac{N^2}{R_N}\le c_*^{-6}R_N^5 .
\end{equation}
Using $e^{-4S_u}=R_N^{-1}e^{4(\chi_N-u)}$, we find that the first term of \eqref{eq:coldf-entropy-integrated} is at most $Cc_*^{-3}e^{16}R_N^{-1}e^{16(\chi_N-u)}$, that the second and third parts of the integral are at most $CR_N^{-1}e^{4(\chi_N-u)}/12$ and $CR_N^{-1}e^{8(\chi_N-u)}/8$, and that the last term is at most $Cc_*^{-6}R_N^5p_N^{1/2}/16$. As $\chi_N\ge0$ and $|u|$ is bounded on $K$, we obtain \eqref{eq:coldf-conditional-entropy} from these bounds.

Finally, $\log R_N\ge(\log N)/3+\log c_*$ and $16\chi_N=16\sqrt{\log\log N}=o(\log N)$, which implies that $R_N^{-1}e^{16\chi_N}\to0$. Further, $R_N^5p_N^{1/2}\to0$, because $p_N$ tends to zero faster than any power of $N$.
\end{proof}

The rate $16a_2$ in \eqref{eq:coldf-entropy-contraction} is four times the rate $4a_2$ that sets the profile. The initial entropy is of order $N\asymp R_N^3$, and it is multiplied by $e^{-16a_2(t_u-t_0)}=e^{16}R_N^{-4}e^{16(\chi_N-u)}$, which leaves a quantity of order $R_N^{-1}e^{16\chi_N}$. This is why we retain all coordinates with $a_j\le16a_2/r$: the inequality \eqref{eq:coldf-lsi} loses the factor $r/2$ from the metric on the cap, and the threshold restores the rate. The lower bound on $a_3/a_2$ in $\mathrm H_3(\varpi,D_3)$ is not used in this section.
\section{Finitely many coordinates in total variation}\label{sec:coldf-head}\label{cq-hc}

In this section, we upgrade the weak convergence of finitely many standardized coordinates in \cref{thm:coldf-finite-coordinates} to convergence in total variation. The tool is \cref{csh-thm:weak-to-tv}: a weak limit with finite Fisher information, together with laws of bounded Fisher information that are close in total variation, gives convergence in total variation. We obtain such laws from the weighted law of \cref{sec:coldf-selected} and the cutoff, with a loss that is sent to zero after $N\to\infty$. Their Fisher information is bounded through the scores of \cref{lem:coldf-scores}, which use only the last time interval of length $a_j^{-1}$ before $t_u$. The weak limit is a Gaussian convolution, although it has no finite variance.

\begin{proposition}[Finitely many coordinates in total variation]\label{prop:coldf-finite-head-tv}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$ and $\theta_N\to\theta\in(0,1)$. Fix $k\ge2$, and if $k\ge3$ assume also $\mathrm H_k(\varpi,D_k)$. Let $G_2,\dots,G_k$ be independent standard Gaussian variables and $C$ an independent standard Cauchy variable. Then for every fixed $u\in\R$,
\begin{equation}\label{eq:coldf-finite-head-tv}
\Big\|\Law\big((\sqrt{2a_j}\,X_j(t_u))_{j=2}^k\big)-\Law\big(G_2+\sqrt{2\theta}\,e^{-2u}C,G_3,\dots,G_k\big)\Big\|_{\TV}\longrightarrow0 .
\end{equation}
\end{proposition}

Like the other results of \cref{sec:cold-fixed}, \cref{prop:coldf-finite-head-tv} holds along every increasing sequence of dimensions, since its proof uses only limits as $N\to\infty$. No convergence of the ratios $a_j/a_2$ is assumed.

\begin{proof}
Let $\mathbf z_N=(\sqrt{2a_j}\,X_j(t_u))_{j=2}^k$, let $\mu_N$ be its law, and let $\mu$ be the law of $(G_2+\sqrt{2\theta}e^{-2u}C,G_3,\dots,G_k)$. \Cref{thm:coldf-finite-coordinates} implies that $\mu_N\Rightarrow\mu$. The law $\mu$ is the convolution of the standard Gaussian law on $\R^{k-1}$ with the law of $(\sqrt{2\theta}e^{-2u}C,0,\dots,0)$, and \cref{csh-lem:convolution-fisher} implies that $\mathrm{FI}(\mu)\le k-1$; no moment of $C$ is needed (see \cref{rem:score-convolution-limits}). This is the classical Fisher information bound for a Gaussian convolution, related to the Stam--Blachman convolution inequality and its score proof \cite{Stam1959,Blachman1965}. By the second statement of \cref{csh-thm:weak-to-tv}, it suffices to construct, for every $\delta\in(0,1/8)$, probability measures $\widehat\mu_N^\delta$ on $\R^{k-1}$ such that $\limsup_N\|\mu_N-\widehat\mu_N^\delta\|_{\TV}\le\delta$ and $\mathrm{FI}(\widehat\mu_N^\delta)\le C_\delta$ for large $N$, where $C_\delta$ does not depend on $N$.

Fix $\delta\in(0,1/8)$. We repeat the construction of the weight and of the cutoff in \cref{sec:coldf-selected} with $\delta$ in place of $\eps$, and we keep $k$ fixed. This gives a weight $\Psi^\delta$ with mean $Z^\delta\ge1-\delta$, the law $Q^\delta$ with the time marginals $Q^\delta_t$ and their densities $\rho^\delta_t=dQ^\delta_t/d\nu_N$, a cap parameter $r^\delta$, a cutoff $\eta^\delta$ that vanishes on $\{q\le r^\delta/2\}$, its mass $M^\delta_t=\E_{Q^\delta}\eta^\delta(X_t)$, and the sequence $p^\delta_N$ of \eqref{eq:coldf-pN}. Below, $t=t_u$, which lies in $[t_0,t_1]$ for large $N$, and $C_\delta$ denotes constants depending only on $\delta$, $k$, and the spectral constants. Let $\widehat\rho=\eta^\delta Q_t^\delta/M_t^\delta$, and let $\widehat\mu_N^\delta$ be the law of $\mathbf z_N$ under $\widehat\rho$.

\paragraph{Total variation.} The law $\widehat\mu_N^\delta$ is the law of $\mathbf z_N$ under $(U/\E U)P$, where $U=\Psi^\delta\eta^\delta(X_t)$ takes values in $[0,1]$ and $\E U=Z^\delta M^\delta_t$. By \cref{lem:score-domination} and \cref{lem:coldf-collar},
\[
\|\mu_N-\widehat\mu_N^\delta\|_{\TV}\le1-Z^\delta M^\delta_t\le(1-Z^\delta)+(1-M^\delta_t)\le\delta+p^\delta_N ,
\]
and $p^\delta_N\to0$. We do not identify a weak limit of $\widehat\mu_N^\delta$.

\paragraph{Scores.} For $2\le j\le k$, let $s_j=K_{1j}\log\rho^\delta_t$. By \cref{lem:coldf-scores} and the Cauchy--Schwarz inequality, $\E_{Q^\delta}s_j^2\le C_\delta Na_j$. By \cref{csh-lem:cut-score} with $p=1$ and \cref{lem:coldf-cutoff}, the law $\widehat\rho$ has the weak $K_{1j}$-score $\vartheta_j=s_j+\ind_{\{\eta^\delta>0\}}K_{1j}\log\eta^\delta$, and
\[
\E_{\widehat\rho}\vartheta_j^2\le\frac2{M^\delta_t}\big(\E_{Q^\delta}s_j^2+C_\delta\big)\le C_\delta(Na_j+1).
\]

\paragraph{Fisher information.} The law $\widehat\rho$ is invariant under $R_1$ and vanishes on $\{x_1^2<r^\delta N/2\}$. Let $f^+$ be the Lebesgue density of $\widehat\rho^+$, extended by zero outside $U_N$. By the third part of \cref{lem:score-chart}, for $2\le j\le k$, the weak derivative of $f^+$ in $y_j$ is $f^+(\vartheta_j\circ x^+/x_1+y_j/x_1^2)$, and it vanishes where $f^+=0$. We change variables to $(\mathbf z,v)$, with $\mathbf z_j=\sqrt{2a_j}\,y_j$ for $2\le j\le k$ and $v=(y_{k+1},\dots,y_N)$, and we let $\tilde f(\mathbf z,v)=f^+(y)\prod_{j=2}^k(2a_j)^{-1/2}$ be the joint density. Then $\partial_{\mathbf z_j}=(2a_j)^{-1/2}\partial_{y_j}$, and on $\{\tilde f>0\}$,
\[
|\partial_{\mathbf z_j}\log\tilde f|^2\le\frac1{a_j}\Big(\frac{(\vartheta_j\circ x^+)^2}{x_1^2}+\frac{y_j^2}{x_1^4}\Big).
\]
On the support of $\widehat\rho$, we have $x_1^2\ge r^\delta N/2$ and $y_j^2\le N$. Integrating, and using that $|\vartheta_j|$ is invariant under $R_1$ (see the discussion after \cref{lem:score-chart}), we find
\[
\int\tilde f\,|\partial_{\mathbf z_j}\log\tilde f|^2\,d\mathbf z\,dv\le\frac{2\E_{\widehat\rho}\vartheta_j^2}{r^\delta Na_j}+\frac4{(r^\delta)^2Na_j}\le C_\delta\Big(1+\frac1{Na_j}\Big)\le C_\delta ,
\]
since $Na_j\ge R_N\ge1$ for large $N$. Let $p(\mathbf z)=\int\tilde f(\mathbf z,v)\,dv$ be the density of $\widehat\mu_N^\delta$. As in the proof of \cref{csh-lem:graph-fisher}, we have $\partial_jp(\mathbf z)=\int\partial_{\mathbf z_j}\tilde f(\mathbf z,v)\,dv$, and the Cauchy--Schwarz inequality on each fiber gives
\[
\frac{|\partial_jp(\mathbf z)|^2}{p(\mathbf z)}\le\int\tilde f(\mathbf z,v)\,|\partial_{\mathbf z_j}\log\tilde f(\mathbf z,v)|^2\,dv
\]
where $p(\mathbf z)>0$, and $\partial_jp=0$ where $p=0$. Integrating in $\mathbf z$ and summing over $j$, we obtain $\mathrm{FI}(\widehat\mu_N^\delta)\le(k-1)C_\delta$ for large $N$.

Applying the second statement of \cref{csh-thm:weak-to-tv}, we obtain \eqref{eq:coldf-finite-head-tv}. In its proof, the Gaussian smoothing scale is sent to zero after $N\to\infty$ and before $\delta\downarrow0$, and the translation estimate \eqref{eq:score-translation} rests on the Sobolev approximation of \cite[Theorem~9.2, p.~265]{Brezis2011}. The constants $C_\delta$ need not be bounded as $\delta\downarrow0$.
\end{proof}

The weighted laws are used only to obtain laws of bounded Fisher information that are close to $\mu_N$ in total variation. The limit in \eqref{eq:coldf-finite-head-tv} concerns the law of the diffusion started from $\nu_N$. The second coordinate is the case $k=2$.

\begin{theorem}[The second coordinate in total variation]\label{cq-hc-head-smoothing}
Assume $\mathrm H(\theta_*,B,c_*,C_*)$ and $\theta_N\to\theta\in(0,1)$. Let $G$ be a standard Gaussian variable and $C$ an independent standard Cauchy variable. Then for every fixed $u\in\R$,
\begin{equation}\label{eq:coldf-head-tv}
\big\|\Law\big(\sqrt{2a_2}\,X_2(t_u)\big)-\Law\big(G+\sqrt{2\theta}\,e^{-2u}C\big)\big\|_{\TV}\longrightarrow0 .
\end{equation}
\end{theorem}

\begin{proof}
This is the case $k=2$ of \cref{prop:coldf-finite-head-tv}, in which $\mathrm H_k(\varpi,D_k)$ is not assumed.
\end{proof}

\Cref{cq-hc-head-smoothing} concerns the law of $X_2(t_u)$ under the whole initial law $\nu_N$. The weight and the cutoff are used only to obtain a score bound for a law that is close to it in total variation; we do not identify a weak limit of the weighted law.

\section{Proof of the deterministic theorem}\label{sec:coldf-assembly}\label{cq-jp}

\begin{proof}[Proof of \cref{thm:coldf-deterministic}]
\emph{Pointwise convergence.} Fix $u\in\R$ and $\eps\in(0,1/8)$, and use the notation of \cref{sec:coldf-selected,sec:coldf-entropy} with this $\eps$. In particular, $J_N\in\{2,\dots,M_A\}$ is the index of the last retained coordinate. We first show that
\begin{equation}\label{eq:coldf-assembly-subsequence}
\limsup_{N\to\infty,\ N\in\mathcal N_J}\big|D_N(t_u)-\cV_\theta(u)\big|\le2\eps
\end{equation}
for every $J$ such that the set $\mathcal N_J=\{N:J_N=J\}$ is infinite. Fix such a $J$. If $J\ge3$, then $a_3/a_2\ge1+\varpi$ by $\mathrm H_3(\varpi,D_3)$ and $a_J/a_2\le A$ by \cref{lem:coldf-bounded-head}, so that the spectra with $N\in\mathcal N_J$ satisfy $\mathrm H_J(\varpi,A)$. For $N\in\mathcal N_J$, we use \cref{ccf-lem:finite-product-closure} on the product space $\R^{J-1}\times\R^{N-J}$ of the coordinates $(z,v)$, where measures on the ball $\{|y|^2\le N\}$ are extended by zero, with the product probability $G=G_{\mathrm z}\otimes G_{\mathrm v}$ and the following choices:
\begin{itemize}
\item $\rho=(\nu_NP_{t_u})^+$, the law of $(X_2,\dots,X_N)(t_u)$;
\item $\sigma(E)=\E_P\big[\Psi\,\eta(X_{t_u})\ind_{\{(X_2,\dots,X_N)(t_u)\in E\}}\big]$ for Borel sets $E$, which satisfies $\sigma\le\rho$ since $0\le\Psi\eta\le1$, and has mass $Z_\Psi M_{t_u}$, so that $\sigma/(Z_\Psi M_{t_u})=(Q^\eta_{t_u})^+=w_{t_u}G$;
\item the target law $\mu$ of $((2a_j)^{-1/2}\Gamma_j)_{j=2}^J$ for the first factor, where $(\Gamma_2,\dots,\Gamma_J)=(G_2+\sqrt{2\theta}e^{-2u}C,G_3,\dots,G_J)$ with $G_j$ and $C$ as in \cref{prop:coldf-finite-head-tv}, and the folded Gibbs measure $\pi^+$ in the role of $\pi$.
\end{itemize}
With these choices, the relative entropy $H_{\mathrm v}$ in \cref{ccf-lem:finite-product-closure} is $\KL(w_{t_u}G\Vert(\bar w_{t_u}G_{\mathrm z})\otimes G_{\mathrm v})=\mathscr H(t_u)$, and the first marginal $\rho_{\mathrm z}$ of $\rho$ is the law of $(X_2,\dots,X_J)(t_u)$ under the original law $P$, without weight. By \eqref{ccf-eq:finite-profile-closure},
\begin{equation}\label{eq:coldf-assembly}
\Big|\|\rho-\pi^+\|_{\TV}-\|\mu-G_{\mathrm z}\|_{\TV}\Big|\le2(1-Z_\Psi M_{t_u})+\sqrt{\mathscr H(t_u)/2}+\|\rho_{\mathrm z}-\mu\|_{\TV}+\|\pi^+-G\|_{\TV}.
\end{equation}
We identify each term. Both $\nu_NP_{t_u}$ and $\pi$ are invariant under $R_1$, and \eqref{eq:coldf-fold} gives $\|\rho-\pi^+\|_{\TV}=D_N(t_u)$. The map $(y_j)_{j=2}^J\mapsto(\sqrt{2a_j}\,y_j)_{j=2}^J$ is a bijection of $\R^{J-1}$ that maps $G_{\mathrm z}$ to the standard Gaussian law and $\mu$ to the law of $(\Gamma_2,\dots,\Gamma_J)$. For probability measures $\alpha,\alpha'$ on $\R$ and a probability measure $\beta$ on $\R^{J-2}$, we have $\|\alpha\otimes\beta-\alpha'\otimes\beta\|_{\TV}=\|\alpha-\alpha'\|_{\TV}$, as in the proof of \cref{ccf-lem:finite-product-closure}. As $\Gamma_3,\dots,\Gamma_J$ are standard Gaussian variables independent of $\Gamma_2$, we obtain
\begin{equation}\label{eq:coldf-assembly-profile}
\|\mu-G_{\mathrm z}\|_{\TV}=\big\|\Law\big(G_2+\sqrt{2\theta}e^{-2u}C\big)-\Law(G_2)\big\|_{\TV}=\cV_\theta(u).
\end{equation}
Using \eqref{eq:coldf-restriction-loss} and \cref{lem:coldf-collar}, we find $1-Z_\Psi M_{t_u}\le(1-Z_\Psi)+(1-M_{t_u})\le\eps+p_N$. \Cref{prop:coldf-conditional-entropy} implies that $\mathscr H(t_u)\to0$. By \cref{prop:coldf-finite-head-tv} with $k=J$, applied along $\mathcal N_J$, and the invariance of total variation under the above bijection, $\|\rho_{\mathrm z}-\mu\|_{\TV}\to0$ along $\mathcal N_J$; for $J\ge3$, this uses $\mathrm H_J(\varpi,A)$, and with it the lower bound on $a_3/a_2$. Finally, $\|\pi^+-G\|_{\TV}\to0$ by \cref{mesocold-prop:stationary-graph} with $D=D_3$, the constant $C_0$ of \cref{lem:coldf-consequences}, and $m_N=\theta_NR_N\ge\theta_*c_*N^{1/3}$; this uses the upper bound $a_3\le D_3a_2$. We obtain \eqref{eq:coldf-assembly-subsequence}.

The index $J_N$ takes at most $M_A-1$ values. If $\limsup_N|D_N(t_u)-\cV_\theta(u)|$ were larger than $2\eps$, there would exist $\kappa>0$ and an infinite set of dimensions $N$ with $|D_N(t_u)-\cV_\theta(u)|\ge2\eps+\kappa$. One of the values of $J_N$ would be taken for infinitely many of these $N$, which contradicts \eqref{eq:coldf-assembly-subsequence}. We conclude that
\[
\limsup_N\big|D_N(t_u)-\cV_\theta(u)\big|\le2\eps .
\]
All the estimates used here hold with constants fixed after $\eps$ and before $N\to\infty$, and we do not assume that $J_N$ converges. Letting $\eps\downarrow0$, we obtain $D_N(t_u)\to\cV_\theta(u)$ for every fixed $u$.

\emph{Uniform convergence and mixing times.} The function $D_N$ is nonincreasing by the second part of \cref{lem:model-tv}, and $D_N(t)\to0$ as $t\to\infty$, by the argument in the proof of \cref{cor:model-profile-cutoff}, which applies to the generator $L$ of this section. For large $N$, we have $a_2T_N''=\log R_N/4\to\infty$ by \cref{lem:coldf-consequences}, and $\cV_\theta$ is continuous and strictly decreasing from one to zero by \cref{cot-profile}. The deterministic version of \cref{hp-monotone-profile-transfer}, with $b_N=T_N''$, $w_N=a_2^{-1}$, and $V=\cV_\theta$, gives the first two parts of \cref{thm:coldf-deterministic}.

\emph{The recentered profile.} For large $N$, we have $\theta_N>0$ and $2\theta_NR_N>1$, so that $T_N=\log(2\theta_NR_N)/(4a_2)$ and $T_N+u/a_2=t_{u+\ell_N}$ with $\ell_N=\log(2\theta_N)/4\to\log(2\theta)/4$. By the first part and the continuity of $\cV_\theta$, $D_N(T_N+u/a_2)\to\cV_\theta(u+\log(2\theta)/4)=\cV(u)$ for every $u$, where the last identity is the third part of \cref{cot-profile}. As $a_2T_N=\log(2\theta_NR_N)/4\to\infty$, \cref{hp-monotone-profile-transfer} with $b_N=T_N$ and $V=\cV$ gives the third part.
\end{proof}

The proof compares four measures on the same space: the law of the diffusion at time $t_u$ in graph coordinates; the measure obtained from it by weighting with $\Psi\eta(X_{t_u})$, normalized; the product of the marginal of this normalized measure on the retained coordinates $(x_2,\dots,x_{J_N})$ with $G_{\mathrm v}$; and the Gibbs measure in graph coordinates. Relative entropy is used only for the normalized weighted law $Q^\eta_{t_u}$, for which it was estimated directly. The weight is removed in total variation, through \eqref{ccf-eq:finite-profile-closure}, and the marginal on $(x_2,\dots,x_{J_N})$ that enters there is that of the diffusion itself.

\chapter{Approach to the critical temperature from below}\label{sec:cold-meso}\label{sec-mesoscopic-cold}

In this section, we prove case (4) of \cref{thm:intro-main}: when $c_N=1+\epsilon_N$ with $\epsilon_N\to0$ and $N\epsilon_N^3\to\infty$, the distance $D_N$ has the Gaussian--Cauchy profile $\cV$, with the random center $\log(2\theta_NNa_2)/(4a_2)$ and the random window $a_2^{-1}$.
As elsewhere in the paper, the dynamical statements are deterministic.
In \cref{ccf-thm:full-profile}, we prove the profile for every sequence of scaled eigenvalue gaps that satisfy the bounds of \cref{def:coldm-admissible}, provided that the top fraction $\theta$ tends to zero and that $m=\theta Na_2$ tends to infinity.
We deduce the statement for the GOE in \cref{thm:coldm-goe}, and the limits of the mixing times in \cref{ccf-cor:accuracy-cutoff}.
We also show in \cref{ccf-cor:uniform-envelope} that the convergence is uniform over all vectors in $\mathcal A_N$ with $\theta\le1/M$ and $m\ge M$, in the iterated limit in which $N\to\infty$ first and $M\to\infty$ afterwards; this is used in \cref{sec:outer-cold}.

The proof follows the strategy of \cref{sec:cold-fixed} for a fixed temperature $c>1$. Now every estimate must be uniform in the top fraction, which tends to zero, and the errors must be expressed through the parameter $m$ alone, which may diverge arbitrarily slowly.
We use the profile lemmas of \cref{sec:model} (\cref{cot-profile,hp-monotone-profile-transfer}), the spectral geometry at low temperature (\cref{sp-condensed-geometry}), and the unnormalized process (\cref{cd-lift}). We also use the score bounds, Gaussian smoothing, and conditional relative entropy estimates of \cref{sec:scores}, the density bounds of \cref{sec:density} (\cref{thm:dens-main}), two functional inequalities of \cref{sec:inequalities} (\cref{cg-many-soft-pi,cg-three-soft-lsi}), and the comparison of the Gibbs measure with a Gaussian product law in \cref{mesocold-prop:stationary-graph}.

\Cref{sec:coldm-setting} states the hypotheses and the main results, and describes the proof.
\Cref{sec:coldm-means,sec:coldm-moments} estimate the means and all fixed moments of the unnormalized process.
\Cref{sec:coldm-path} shows that the radial part of the unnormalized process is determined, along the time interval that we study, by its first coordinate at an earlier time. \Cref{sec:coldm-residence} gives a Gaussian approximation of the coordinates at an early time $\tau$ and controls the domain visited by the path.
\Cref{sec:coldm-weak} identifies the limit of finitely many coordinates and proves the lower bound on the distance.
\Cref{sec:coldm-renyi} bounds the density of the time-$t$ law at time $\theta^{-2}$, \cref{sec:coldm-entropy} bounds the conditional relative entropy of the remaining coordinates, and \cref{sec:coldm-proofs} proves the main results.

\section{Setting and main results}\label{sec:coldm-setting}\label{mesocold-sec:geometry}

\paragraph{The dynamics.}
Throughout this section, $N\ge3$ and $a=(a_1,\dots,a_N)$ is a deterministic vector with
\[
0=a_1<a_2\le a_3\le\cdots\le a_N .
\]
We consider the diffusion on $S_N$ with generator and invariant measure
\begin{equation}\label{mc-eq:model}
L=\Delta_{S_N}-\nabla_{S_N}F\cdot\nabla_{S_N},\qquad
F(x)=\sum_{i=2}^Na_ix_i^2,\qquad
\pi(dx)=\frac{e^{-F(x)}\,\nu_N(dx)}{\int_{S_N}e^{-F}\,d\nu_N} .
\end{equation}
This is the operator $L_A$ of \eqref{eq:model-general} with $A=-2\diag(a_1,\dots,a_N)$, and by \eqref{eq:model-raw} the model at rescaled inverse temperature $c$ is the case $a_i=c(\lambda_1-\lambda_i)/2$, written in the eigencoordinates.
We write $P_t=e^{tL}$, $\rho_t=\nu_NP_t$ for the time-$t$ law, and $D(t)=\|\rho_t-\pi\|_\TV$ for $t\ge0$. As in \cref{sec:cold-fixed}, we set $D(t)=D(0)$ for $t<0$, so that expressions such as $D(t_m(u))$ below are defined for all $u\in\R$. This convention does not change the mixing times, and $D$ remains nonincreasing on $\R$.
When we consider a sequence of vectors $a$, we add the corresponding index to these symbols.

\paragraph{Spectral hypotheses.}
The following bounds play the role of the spectral hypotheses of the other sections.

\begin{definition}[Scaled-gap bounds and separation of $a_3$ from $a_2$]\label{def:coldm-admissible}\label{cpm-eq:indexed-geometry}
Let $0<c_*\le C_*$.
We say that $a$ satisfies the indexed bounds with constants $(c_*,C_*)$ if
\begin{equation}\label{mc-eq:indexed-geometry}
c_*(i-1)^{2/3}N^{-2/3}\le a_i\le C_*(i-1)^{2/3}N^{-2/3}\qquad(2\le i\le N).
\end{equation}
Let moreover $\varepsilon_*>0$.
We say that $a$ is admissible with constants $(c_*,C_*,\varepsilon_*)$ if
\begin{equation}\label{mc-eq:cp1}
c_*(i-1)^{2/3}N^{-2/3}\le a_i\le C_*(i-1)^{2/3}N^{-2/3}\quad(2\le i\le N),\qquad
\frac{a_3}{a_2}\ge1+\varepsilon_* .
\end{equation}
We write $\mathcal A_N=\mathcal A_N(c_*,C_*,\varepsilon_*)$ for the set of admissible vectors of length $N$.
\end{definition}

By \cref{sp-condensed-geometry}, the eigenvalue gaps of the model satisfy \eqref{mc-eq:cp1} at every fixed confidence.
Note that the upper bound in \eqref{mc-eq:indexed-geometry} with $i=N$ implies that $a_N\le C_*$.

\paragraph{Parameters.}
We write
\begin{equation}\label{mc-eq:scales}
a=a_2,\qquad
\theta=1-\frac1N\sum_{i=2}^N\frac1{2a_i},\qquad
m=\theta Na .
\end{equation}
For the model, these are $a_2$, the top fraction $\theta_N$, and $m_N=\theta_NR_N$ of \eqref{eq:model-cold-parameters}.
A centered Gaussian vector $(x_2,\dots,x_N)$ with independent coordinates of variances $(2a_i)^{-1}$ has mean squared norm $(1-\theta)N$; when $\theta>0$ is small, the Gibbs measure places the small fraction $\theta$ of $|x|^2=N$ on the first coordinate (\cref{mesocold-prop:stationary-graph}).
We will see that $m$ is comparable to $(N\theta^3)^{1/3}$, and that it measures how far the system is from the critical window: for the model, $m_N$ is of order $(N\epsilon_N^3)^{1/3}$.
Finally, for $m>0$ and $u\in\R$ we define
\begin{equation}\label{mc-eq:cp2}
t_m(u)=\frac{\log(2m)}{4a}+\frac ua ,
\end{equation}
and we recall from \eqref{eq:model-cauchy-profiles} that $\cV(u)=\|\Law(G+e^{-2u}C)-\Law(G)\|_\TV$, where $G$ is a standard Gaussian random variable and $C$ is an independent standard Cauchy random variable.

We use the following elementary consequences of the indexed bounds throughout the section.

\begin{lemma}[Consequences of the indexed bounds]\label{lem:coldm-indexed}
Suppose that $a$ satisfies \eqref{mc-eq:indexed-geometry}.
There exists $C\ge1$, depending only on $c_*$ and $C_*$, such that the following hold.
\begin{enumerate}
\item We have $c_*N^{-2/3}\le a\le C_*N^{-2/3}$, and $a_k\le(C_*/c_*)(k-1)^{2/3}a$ for $2\le k\le N$.
\item If $\theta>0$, then
\[
\frac{m^3}{C_*^3}\le N\theta^3\le\frac{m^3}{c_*^3},\qquad
\frac{m^2}{C_*^3}\le\frac{\theta^2}a\le\frac{m^2}{c_*^3},\qquad
m\le C_*N^{1/3}.
\]
\item For every $x>0$,
\[
\min\Big\{N-1,\Big\lfloor N\Big(\frac x{C_*}\Big)^{3/2}\Big\rfloor\Big\}\le\#\{i\ge2:a_i\le x\}\le N\Big(\frac x{c_*}\Big)^{3/2} .
\]
\item For all $t\ge0$, $h>0$, $s>0$, and integers $1\le k\le N-1$,
\begin{gather*}
\sum_{i=2}^Ne^{-4a_it}+\sum_{i=2}^N\frac1{(1+a_it)^2}\le CN(1+t)^{-3/2},\qquad
\sum_{i=2}^N\min\{t,a_i^{-1}\}^2\le CN\sqrt t,\\
\sum_{i=2}^N\frac{\min\{h,a_i^{-1}\}}{a_i}\le CN\sqrt h,\qquad
\sum_{i=2}^N\frac{e^{-a_is}}{a_i}\le\frac{CN}{\sqrt s},\\
\sum_{i\ge k+1}\Big(\frac a{a_i}\Big)^2\le Ck^{-1/3},\qquad
\sum_{i=2}^{k+1}\frac1{a_i}\le CN^{2/3}k^{1/3} .
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
The first part is \eqref{mc-eq:indexed-geometry} with $i=2$ and $i=k$.
For the second part, we have $\theta=m/(Na)$, so that $N\theta^3=m^3/(N^2a^3)$ and $\theta^2/a=m^2/(N^2a^3)$, and the first part implies that $c_*^3\le N^2a^3\le C_*^3$.
Also $\theta\le1$, and $m\le Na\le C_*N^{1/3}$.
For the third part, if $a_i\le x$ then $c_*(i-1)^{2/3}N^{-2/3}\le x$, that is, $i-1\le N(x/c_*)^{3/2}$; conversely, every $i\ge2$ with $i-1\le N(x/C_*)^{3/2}$ satisfies $a_i\le x$.

For the fourth part, the first two bounds at $t=0$ follow from $2(N-1)\le2N$ and $\sum_{i=2}^N\min\{0,a_i^{-1}\}^2=0$. In proving those bounds below, assume $t>0$. We write $j=i-1$ and compare the sums with integrals of decreasing functions of $j$.
For the first sum, using the lower bound in \eqref{mc-eq:indexed-geometry}, we find
\[
\sum_{i\ge2}e^{-4a_it}\le\int_0^\infty e^{-4c_*tN^{-2/3}y^{2/3}}\,dy=\frac{N}{(4c_*t)^{3/2}}\int_0^\infty e^{-x^{2/3}}\,dx ,
\]
and the sum is also at most $N$; the sum of $(1+a_it)^{-2}$ is bounded in the same way by $N(c_*t)^{-3/2}\int_0^\infty(1+x^{2/3})^{-2}\,dx$, which is finite.
For the second sum, the indices with $a_i\le1/t$ number at most $N(c_*t)^{-3/2}$ and contribute at most $t^2$ each, while
\[
\sum_{i:a_i>1/t}a_i^{-2}\le\frac{N^{4/3}}{c_*^2}\sum_{j>N(C_*t)^{-3/2}}j^{-4/3}\le CN\sqrt t
\]
when $N(C_*t)^{-3/2}\ge1$; when $N(C_*t)^{-3/2}<1$, the full sum $\sum_{i\ge2}a_i^{-2}\le4c_*^{-2}N^{4/3}$ is at most $CN\sqrt t$.
The third sum is the same computation with the summand $\min\{h,a_i^{-1}\}a_i^{-1}$, which equals $h/a_i$ when $a_i\le1/h$ and $a_i^{-2}$ otherwise; for the first group we use $\sum_{j\le x}j^{-2/3}\le3x^{1/3}$.
For the fourth sum, we have
\[
\sum_{i\ge2}\frac{e^{-a_is}}{a_i}\le\frac{N^{2/3}}{c_*}\int_0^\infty y^{-2/3}e^{-c_*sN^{-2/3}y^{2/3}}\,dy=\frac{3\sqrt\pi}{2c_*}\,\frac{N^{2/3}}{(c_*sN^{-2/3})^{1/2}}=\frac{CN}{\sqrt s},
\]
where we substituted $x=y^{2/3}$.
For the last two sums, we use $a/a_i\le(C_*/c_*)j^{-2/3}$, $a_i^{-1}\le c_*^{-1}N^{2/3}j^{-2/3}$, $\sum_{j\ge k}j^{-4/3}\le4k^{-1/3}$, and $\sum_{j\le k}j^{-2/3}\le3k^{1/3}$.
\end{proof}

\subsection{Main results}\label{sec:coldm-results}

The first theorem is the deterministic form of the main result.
We recall that $\cV$ is continuous and strictly decreasing from $1$ to $0$ (\cref{cot-profile}).

\begin{theorem}[The profile below the critical temperature]\label{ccf-thm:full-profile}
Fix $0<c_*\le C_*$ and $\varepsilon_*>0$.
For each $n\ge1$, let $a^{(n)}\in\mathcal A_{N_n}(c_*,C_*,\varepsilon_*)$, and let $\theta_n$, $m_n$, $D_n$, and $t_{m_n}(u)$ be the quantities defined above for $a^{(n)}$.
Suppose that $\theta_n>0$ for all $n$, that $\theta_n\to0$, and that $m_n\to\infty$.
Then, for every compact interval $I\subset\R$,
\begin{equation}\label{mc-eq:cp3}
\sup_{u\in I}\big|D_n(t_{m_n}(u))-\cV(u)\big|\longrightarrow0\qquad(n\to\infty).
\end{equation}
\end{theorem}

The hypotheses force $N_n\to\infty$, because $m_n\le C_*N_n^{1/3}$ by \cref{lem:coldm-indexed}, and the times $t_{m_n}(u)$, $u\in I$, are positive for all large $n$; for the finitely many other $n$, the convention $D(t)=D(0)$ for $t<0$ applies.
The dimensions $N_n$ need not be distinct or increasing; this matters for the next corollary, which is proved by applying \cref{ccf-thm:full-profile} along a diagonal sequence.

\begin{corollary}[Uniformity in the gaps]\label{ccf-cor:uniform-envelope}
Fix $0<c_*\le C_*$, $\varepsilon_*>0$, and a nonempty compact interval $I\subset\R$.
For $N\ge3$ and $M\ge1$ with $\log(2M)+4\min I>0$, let
\[
\mathcal E_N(M)=\sup\Big\{\sup_{u\in I}\big|D(t_m(u))-\cV(u)\big|:a\in\mathcal A_N(c_*,C_*,\varepsilon_*),\ 0<\theta\le\frac1M,\ m\ge M\Big\},
\]
where $D$, $\theta$, and $m$ are computed from $a$, and the supremum of the empty set is zero.
The condition on $M$ ensures that $t_m(u)>0$ for $u\in I$ and $m\ge M$.
Then
\begin{equation}\label{mc-eq:cp14}
\lim_{M\to\infty}\limsup_{N\to\infty}\mathcal E_N(M)=0 .
\end{equation}
Moreover, the following holds.
Let $S_0>0$, and for $S\ge S_0$ and $N\ge3$ let $a^{(N,S)}\in\mathcal A_N(c_*,C_*,\varepsilon_*)$, with parameters $\theta_{N,S}>0$ and $m_{N,S}$.
Suppose that for each fixed $S$ we have $\theta_{N,S}\to0$ and $m_{N,S}\to m_S\in(0,\infty)$ as $N\to\infty$, and that $m_S\to\infty$ as $S\to\infty$.
Then
\begin{equation}\label{mc-eq:cp15}
\lim_{S\to\infty}\limsup_{N\to\infty}\sup_{u\in I}\big|D_{N,S}(t_{m_{N,S}}(u))-\cV(u)\big|=0,
\end{equation}
where $D_{N,S}$ and $t_{m_{N,S}}(u)$ are computed from $a^{(N,S)}$, with $D_{N,S}(t)=D_{N,S}(0)$ for $t<0$.
For all sufficiently large fixed $S$, the times $t_{m_{N,S}}(u)$, $u\in I$, are positive for all large $N$.
\end{corollary}

The point of \cref{ccf-cor:uniform-envelope} is the order of the limits.
At a fixed value of $m$ the error need not be small; the corollary states that the error is small in the limit $N\to\infty$, uniformly over $\mathcal A_N$, once $m$ is large and $\theta$ is small.
This is the form in which the result enters the iterated limit of \cref{sec:outer-cold}, where at each fixed outer parameter $S$ the vectors $a^{(N,S)}$ have a finite limit $m_S$ of $m_{N,S}$.

We now turn to the model.
Recall from \eqref{eq:model-cold-parameters} that $a_i=c_N(\lambda_1-\lambda_i)/2$, $\theta_N=1-N^{-1}\sum_{i\ge2}(2a_i)^{-1}$, and $m_N=\theta_NNa_2$.

\begin{theorem}[The profile for the GOE]\label{thm:coldm-goe}
Let $c_N=1+\epsilon_N$, where $\epsilon_N>0$, $\epsilon_N\to0$, and $N\epsilon_N^3\to\infty$.
Almost surely the eigenvalues are distinct, so that $a_2>0$. Let
\[
T_N=\begin{cases}
\dfrac{\log(2m_N)}{4a_2},&\theta_N>0\text{ and }2m_N>1,\\
1,&\text{otherwise},
\end{cases}
\]
and let $D_N(t)=D_N(0)$ for $t<0$.
Then $T_N>0$, $\PP(\theta_N>0,\ 2m_N>1)\to1$, $a_2T_N\to\infty$ in probability, and for every compact interval $I\subset\R$,
\[
\sup_{u\in I}\big|D_N(T_N+u/a_2)-\cV(u)\big|\longrightarrow0\quad\text{in probability}.
\]
In particular, $D_N$ has cutoff profile $\cV$ with center $T_N$ and window $a_2^{-1}$ in the sense of \cref{def:model-cutoff}.
\end{theorem}

\begin{corollary}[Mixing times]\label{ccf-cor:accuracy-cutoff}
The following hold.
\begin{enumerate}
\item In the setting of \cref{ccf-thm:full-profile}, let $T_n=\log(2m_n)/(4a^{(n)}_2)$, which is positive for all large $n$, and let $t_n(\eps)=\inf\{t\ge0:D_n(t)\le\eps\}$.
Then, for every compact interval $I'\subset(0,1)$,
\[
\sup_{\eps\in I'}\Big|a^{(n)}_2\big(t_n(\eps)-T_n\big)-\cV^{-1}(\eps)\Big|\longrightarrow0 ,
\]
and for every fixed $\eta\in(0,1)$, we have $D_n((1-\eta)T_n)\to1$ and $D_n((1+\eta)T_n)\to0$.
Moreover, $(a^{(n)}_2T_n)^{-1}=4/\log(2m_n)\to0$, and for $0<\eps_1<\eps_2<1$,
\[
a^{(n)}_2\big(t_n(\eps_1)-t_n(\eps_2)\big)\longrightarrow\cV^{-1}(\eps_1)-\cV^{-1}(\eps_2)>0 .
\]
\item In the setting of \cref{thm:coldm-goe}, let $t_N(\eps)$ be the mixing time \eqref{model-distance} and $T_N$ as in \cref{thm:coldm-goe}. Then the convergence assertions of the first part hold in probability: $a_2(t_N(\eps)-T_N)\to\cV^{-1}(\eps)$ uniformly for $\eps$ in compact subsets of $(0,1)$, $D_N((1-\eta)T_N)\to1$ and $D_N((1+\eta)T_N)\to0$ for every fixed $\eta\in(0,1)$, $(a_2T_N)^{-1}\to0$, and $a_2(t_N(\eps_1)-t_N(\eps_2))\to\cV^{-1}(\eps_1)-\cV^{-1}(\eps_2)$ for $0<\eps_1<\eps_2<1$, all in probability.
On the event $\{\theta_N>0,\ 2m_N>1\}$, whose probability tends to one, we have $(a_2T_N)^{-1}=4/\log(2m_N)$.
In particular, there is cutoff.
\end{enumerate}
\end{corollary}

\subsection{Outline of the proof}\label{sec:coldm-outline}

We explain the mechanism and then list the steps of the proof.
Let $X$ be the diffusion started from $\nu_N$, and write $X=\sqrt N\,Y/|Y|$, where $Y$ is the unnormalized process of \cref{sec:process}:
\[
dY_i=-2a_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i,\qquad Y(0)\in S_N\text{ uniform}.
\]
The second moment $h_i(t)=\E Y_i(t)^2$ solves a linear equation whose kernel is $k(t)=(2/N)\sum_{i\ge2}e^{-4a_it}$, a defective probability density with total mass $1-\theta$.
Since $a_1=0$, the first coordinate $Y_1$ is a martingale, and its mean square increases to order $\theta^{-1}$.
The mean squared norm $\E|Y(t)|^2$ decreases, like $N(1+t)^{-1/2}$ up to the time $\theta^{-2}$ and like $N\theta^{-2}t^{-3/2}$ afterwards, until a time of order $a^{-1}$. After that time the mean squared norm is of order $\theta^{-2}$, while the mean square of the first coordinate is of order $\theta^{-1}$, so that $X_1^2=NY_1^2/|Y|^2$ is of order $\theta N$.
In the first part of the proof (\cref{sec:coldm-means,sec:coldm-moments}), we estimate these means, and all fixed moments, uniformly in $\theta$.

Let $\tau=m^{\mathfrak a}\theta^{-2}$ for a fixed $\mathfrak a\in(0,1)$, and let $H_i=\sqrt\theta\,Y_i(\tau)$.
We show in \cref{sec:coldm-residence} that, for each fixed $J$, the vector $(H_1,\dots,H_J)$ is close to a standard Gaussian vector.
After a time $T$ of order $a^{-1}\log m$, the process $\theta^2|Y(t)|^2$ stays close to $H_1^2$ along the whole interval $[T,K_0a^{-1}\log m]$, with an error bounded by a negative power of $m$ in every fixed $L^p$ norm (\cref{sec:coldm-path}).
At the time $t=t_m(u)$, the standardized second coordinate is then
\[
\sqrt{2a}\,X_2(t)=\frac{\sqrt{2aN}\,\theta Y_2(t)}{\theta|Y(t)|}\approx\sqrt{2m}\,e^{-2at}\,\frac{H_2}{|H_1|}+\sqrt{4a}\int_T^te^{-2a(t-s)}\,dB_2(s)
\approx e^{-2u}\frac{H_2}{|H_1|}+G_2 ,
\]
where $G_2$ is a standard Gaussian variable independent of $(H_1,H_2)$.
The ratio $H_2/|H_1|$ is approximately a ratio of independent standard Gaussian variables, that is, approximately standard Cauchy.
The coordinates $3\le i\le J$ are approximately independent standard Gaussian variables, because the separation $a_3\ge(1+\varepsilon_*)a$ makes their inherited part $(2m)^{(1-a_i/a)/2}H_i/|H_1|$ negligible.
Under the Gibbs measure, the same coordinates are approximately independent standard Gaussian variables (\cref{mesocold-prop:stationary-graph}).
This identifies the limit of finitely many coordinates and gives the lower bound $\liminf D(t_m(u))\ge\cV(u)$ (\cref{sec:coldm-weak}).

For the upper bound we must control all coordinates at once.
We keep the first $J$ coordinates, where $J$ is fixed so large that $b=a_{J+1}\ge6a$, and we compare the remaining coordinates with independent Gaussian coordinates of variances $(2a_i)^{-1}$.
\Cref{sec:coldm-renyi} shows that the density of the time-$t$ law with respect to the Gibbs measure has all moments of size $e^{O(N\theta^3)}=e^{O(m^3)}$ at time $\theta^{-2}$; this gives the initial conditional relative entropy, of order $m^3$.
The conditional relative entropy of the remaining coordinates then decays at a rate of at least $4\cdot(7/8)\cdot b$ up to errors of order $m^{-1}$ (\cref{sec:coldm-entropy}).
Over the interval from $T$ to $t_m(u)$, of length about $(1/4-1/100)a^{-1}\log m$, the entropy is therefore multiplied by at most $\exp(-4\cdot(7/8)\cdot(b/a)\cdot(24/100)\log m)\le m^{-5}$, since $b/a\ge6$, and this beats the initial value $m^3$.
The entropy estimate is proved for the endpoint measure weighted by the indicator of an event at time $\tau$ and killed on leaving a domain, multiplied by an endpoint cutoff function and normalized; the mass removed by the event restriction, the killing, and the cutoff is controlled in \cref{sec:coldm-residence}.
Finally, the finitely many retained coordinates converge in total variation, by the Gaussian smoothing argument of \cref{sec:scores}, and \cref{sec:coldm-proofs} combines the two estimates with the stationary comparison.

The parameters of the proof of \cref{ccf-thm:full-profile} are chosen in the order of \cref{tab:coldm-parameters}.
All constants depend only on the parameters above them in the table, and every estimate holds for $m\ge m_0$ and $\theta\le1/2$, with a threshold $m_0$ that depends on the same parameters.

\begin{table}[ht]
\centering
\caption{Parameters in the proof of \cref{ccf-thm:full-profile}, in the order in which they are fixed.}\label{tab:coldm-parameters}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
Parameter & Role & Value or dependence\\
\midrule
$c_*,C_*,\varepsilon_*$ & constants of \cref{def:coldm-admissible} & given\\
$J$ & number of retained coordinates, with $a_{J+1}\ge6a$ & $c_*,C_*$\\
$\mathfrak a,\mathfrak b,\zeta,K_0$ & exponents: $\tau=m^{\mathfrak a}\theta^{-2}$, $T=\mathfrak ba^{-1}\log(em)$, cone width $\delta=m^{-\zeta}$; horizon $K_0a^{-1}\log(em)$ & $\mathfrak a=1/10$, $\mathfrak b=\zeta=1/100$, $K_0=1$\\
$\gamma$ & tolerance for the mass removed by the event restriction & fixed; $\gamma\to0$ last\\
$\ell_-,\ell_+$ & the event $\{\ell_-\le|H_1|\le\ell_+,\ |H_i|\le\ell_+\}$ at time $\tau$ & $\gamma,J$\\
$s,L_0,L_1,L$ & cutoff and killing levels & $\ell_\pm,J$\\
$p,B_0$ & moment order in the bound on the mass of the set $\mathcal C$ outside which the cutoff equals one; failure exponent & $p=200$, $B_0=20$\\
$m_0$ & threshold for $m$ & all of the above\\
\bottomrule
\end{tabular}
\end{table}

The moment order $p$ in the table is the order used for the ratio $\xi$ in \cref{cpm-cor:killed-collars}. The proof of \cref{cpm-cor:actual-residence} uses a larger moment order $p_{\mathrm{res}}$ of the path estimate of \cref{cpm-thm:radial-path}, chosen with $2p_{\mathrm{res}}\vartheta\ge B_0$. For the exponents above, $\vartheta=1/800$, and $p_{\mathrm{res}}=8000$ suffices. All these orders are fixed before the threshold for $m$.

The main difficulty compared with \cref{sec:cold-fixed} is that the time scales $\theta^{-2}$ and $a^{-1}$ and the mean square $\theta^{-1}$ of the first coordinate all depend on $\theta$, which tends to zero at an arbitrary rate.
The renewal estimates of \cref{sec:coldm-means} are therefore proved with constants that do not depend on $\theta$, the moment bounds of \cref{sec:coldm-moments} are proved by a comparison that keeps the small deficit $\theta$, and every probability of failure is bounded by an explicit negative power of $m$.

\section{The unnormalized process and its mean}\label{sec:coldm-means}\label{cpm-sec:high-moments-path}

In this section and in \cref{sec:coldm-moments,sec:coldm-path,sec:coldm-residence,sec:coldm-weak}, the vector $a$ satisfies the indexed bounds \eqref{mc-eq:indexed-geometry} with constants $(c_*,C_*)$, and $0<\theta\le1/2$.
We fix $K_0\ge1$ and write
\[
T_{\max}=\frac{K_0\log(em)}a
\]
for the end of the time interval that we study; the times $t_m(u)$ with $u$ in a compact set lie in $[0,T_{\max}]$ once $m$ is large.
We also write
\begin{equation}\label{eq:coldm-f}
f_\theta(t)=(1+t)^{-1/2}\min\big\{1,\,[\theta^2(1+t)]^{-1}\big\}\qquad(t\ge0).
\end{equation}
Unless said otherwise, the constants $C,c_0>0$ depend only on $c_*$, $C_*$, and $K_0$, and the estimates hold for $m\ge m_0$, with a threshold $m_0$ that depends on the same parameters. Positive constants in lower bounds are written $c_1,c_2$, with the same dependence; the letter $c$ alone is the rescaled inverse temperature.
In particular, no constant depends on $\theta$ or on $N$, and the thresholds involve no negative power of $\theta$ and no power of $N$.

\subsection{The unnormalized process}

Let $B=(B_1,\dots,B_N)$ be a standard Brownian motion in $\R^N$, let $g$ be a standard Gaussian vector in $\R^N$ independent of $B$, and let $X_0=\sqrt N\,g/|g|$, which has law $\nu_N$.
Let $Y$ and $Y^G$ be the solutions of
\begin{equation}\label{mc-eq:lift}
dY_i=-2a_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i\qquad(1\le i\le N)
\end{equation}
with $Y(0)=X_0$ and $Y^G(0)=g$, respectively.
By \cref{cd-lift}, applied with the quadratic potential coefficients $\rho_i=a_i$, both solutions exist, are unique, and never vanish, and $X=\sqrt N\,Y/|Y|$ is the diffusion with generator $L$ of \eqref{mc-eq:model} started from $\nu_N$.
Then $\rho_t$ is the law of $X(t)$.
We call $Y$ the unnormalized process with the uniform start, and $Y^G$ the unnormalized process with the Gaussian start.
Moments are easier to compute for the Gaussian start. The next lemma transfers upper bounds to the uniform start.

\begin{lemma}[Gaussian and uniform starts]\label{lem:coldm-gaussian-start}
Almost surely, $Y^G(t)=(|g|/\sqrt N)\,Y(t)$ for all $t\ge0$, and $|g|$ is independent of $(X_0,B)$, hence of the path $Y$.
In particular, if $\Phi\ge0$ is a measurable function of the path such that $\Phi(\lambda y)=\lambda^{2p}\Phi(y)$ for all $\lambda>0$, for some real $p\ge1$, then $\E\Phi(Y)\le\E\Phi(Y^G)$, with equality if $p=1$.
\end{lemma}

\begin{proof}
The drift in \eqref{mc-eq:lift} is linear, and the diffusion coefficient $|y|$ is positively homogeneous of degree one.
By the third part of \cref{cd-lift}, applied with the random variable $\lambda=|g|/\sqrt N$, which is measurable at time zero, the process $\lambda Y$ is the unnormalized process with initial value $\lambda X_0=g$, driven by the same Brownian motion $B$.
Pathwise uniqueness implies that $Y^G=(|g|/\sqrt N)Y$.
The variables $|g|$ and $g/|g|$ are independent by the rotation invariance of $g$, and both are independent of $B$.
We obtain $\E\Phi(Y^G)=\E\big[(|g|^2/N)^p\big]\,\E\Phi(Y)$, and $\E(|g|^2/N)^p\ge(\E|g|^2/N)^p=1$ by Jensen's inequality, with equality if $p=1$.
\end{proof}

\paragraph{The second moments.}
Let $h_i(t)=\E Y_i(t)^2$, and let $\bar h(t)=N^{-1}\sum_ih_i(t)=N^{-1}\E|Y(t)|^2$ be their mean.
The variable $\sup_{s\le t}|Y(s)|$ has finite moments of every order for each $t$, since the coefficients of \eqref{mc-eq:lift} are globally Lipschitz, and the stochastic integrals below are martingales.
By Itô's formula,
\begin{equation}\label{eq:coldm-square}
d\big(Y_i^2\big)=\Big(-4a_iY_i^2+\frac2N|Y|^2\Big)dt+2\sqrt{\frac2N}\,|Y|\,Y_i\,dB_i .
\end{equation}
Recall that $\E X_{0,i}^2=1$. The second moments solve $h'=\mathsf Hh$ with $h(0)=\ind$, where
\begin{equation}\label{eq:coldm-mean-matrix}
\mathsf H=-4\diag(a_1,\dots,a_N)+\frac2N\ind\ind^\T .
\end{equation}
Using \cref{lem:coldm-gaussian-start} with $p=1$, we see that the Gaussian start has the same second moments.
In coordinates, since $a_1=0$,
\begin{equation}\label{eq:coldm-duhamel}
h_1(t)=1+2\int_0^t\bar h(s)\,ds,\qquad
h_i(t)=e^{-4a_it}+2\int_0^te^{-4a_i(t-s)}\bar h(s)\,ds\quad(i\ge2).
\end{equation}
In particular, $h_1$ is nondecreasing.
The difference $h_1-h_i$ vanishes at zero and has derivative $4a_ih_i\ge0$.
Therefore $h_i\le h_1$, and we have
\begin{equation}\label{eq:coldm-ordering}
0\le h_1(t)-h_i(t)=\int_0^t4a_ih_i(s)\,ds\le4a_it\,h_1(t) .
\end{equation}

\paragraph{Renewal kernels.}
For a vector $\kappa=(\kappa_i)_{i\ge2}$ of positive numbers, we define
\begin{equation}\label{mc-eq:bath-heat}
k_\kappa(t)=\frac2N\sum_{i=2}^N\kappa_ie^{-4a_it},\qquad
U_\kappa=\sum_{n\ge1}k_\kappa^{*n},\qquad
\theta_\kappa=1-\int_0^\infty k_\kappa(t)\,dt=1-\frac1N\sum_{i=2}^N\frac{\kappa_i}{2a_i},
\end{equation}
where $k^{*n}$ is the $n$-fold convolution on $[0,\infty)$.
We write $k$, $U$ for the case $\kappa_i=1$ for all $i$, for which $\theta_\kappa=\theta$.
If $\theta_\kappa>0$, the series defining $U_\kappa$ converges in $L^1$, $\int_0^\infty U_\kappa=(1-\theta_\kappa)/\theta_\kappa$, and $U_\kappa$ is the unique locally bounded solution of the renewal equation $U_\kappa=k_\kappa+k_\kappa*U_\kappa$.
Summing the second identity in \eqref{eq:coldm-duhamel} over $i\ge2$, we find $N\bar h-h_1=(N/2)k+k*(N\bar h)$, and convolving with $\delta_0+U$ yields
\begin{equation}\label{eq:coldm-V-renewal}
\bar h=\frac12\,U+\frac1N(\delta_0+U)*h_1 ,
\end{equation}
where we used $k+U*k=U$.
The next lemma collects the properties of these kernels.
Its constants do not depend on $\theta$, and this is what makes all later estimates uniform in the top fraction.

\begin{lemma}[Renewal estimates uniform in the top fraction]\label{lem:coldm-renewal}
Let $K_1\ge1$, and suppose that $1/2\le\kappa_i\le K_1$ for all $i\ge2$ and that $\theta/2\le\theta_\kappa\le\min\{2\theta,2/3\}$.
There exist $C\ge1$ and $c_0\in(0,1]$, depending only on $c_*$, $C_*$, and $K_1$, such that if $m\ge C$, the following hold.
\begin{enumerate}
\item Let $\bar u_i=\sqrt{\kappa_i}$ and $\mathsf H_\kappa=-4\diag(a_2,\dots,a_N)+(2/N)\bar u\bar u^\T$. Then $U_\kappa(t)=(2/N)\,\bar u^\T e^{t\mathsf H_\kappa}\bar u$, and all eigenvalues of the symmetric matrix $\mathsf H_\kappa$ are smaller than $-2a$. In particular, $U_\kappa(t)=\int e^{-zt}\,\mu_\kappa(dz)$ for a finite positive measure $\mu_\kappa$ supported in $(2a,\infty)$, and $U_\kappa$ is positive and nonincreasing.
\item For $t\ge1$, $\int_t^\infty U_\kappa\le C\theta^{-2}t^{-1/2}$.
\item We have $U_\kappa(t)\le Cf_\theta(t)$ for $0\le t\le c_0/a$, and $U_\kappa(t)\le C(N\theta^2)^{-1}e^{-2a(t-c_0/a)}$ for $t\ge c_0/a$. In particular, $U_\kappa(t)\le C\theta^{-2}(1+t)^{-3/2}$ for all $t\ge0$.
\item If $\kappa_i=1$ for all $i$, then $U(t)\ge C^{-1}f_\theta(t)$ for $0\le t\le1/a$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the four parts in order.
Throughout the proof, $C$ denotes a constant depending only on $c_*$, $C_*$, and $K_1$.

\paragraph{Step 1: spectral representation.}
By the Duhamel formula for the rank-one perturbation,
\[
e^{t\mathsf H_\kappa}=e^{-4tD}+\int_0^te^{-4(t-s)D}\,\frac2N\bar u\bar u^\T e^{s\mathsf H_\kappa}\,ds,\qquad D=\diag(a_2,\dots,a_N).
\]
Multiplying by $(2/N)\bar u^\T$ on the left and by $\bar u$ on the right, we find that $\Phi(t)=(2/N)\bar u^\T e^{t\mathsf H_\kappa}\bar u$ solves $\Phi=k_\kappa+k_\kappa*\Phi$, so $\Phi=U_\kappa$.
For $v\in\R^{N-1}$, we have $(\bar u\cdot v)^2\le\sum_i\kappa_i(4a_i)^{-1}\cdot\sum_i4a_iv_i^2$ by the Cauchy--Schwarz inequality, and therefore
\[
v^\T\mathsf H_\kappa v\le-4\sum_ia_iv_i^2\Big(1-\frac2N\sum_i\frac{\kappa_i}{4a_i}\Big)=-4\theta_\kappa\sum_ia_iv_i^2<0\qquad(v\ne0).
\]
This shows that $\mathsf H_\kappa$ is negative definite, and the spectral theorem yields $U_\kappa(t)=\int e^{-zt}\mu_\kappa(dz)$, where $\mu_\kappa$ puts mass $(2/N)\ip{\bar u}{\varphi}^2$ at $z$ for each unit eigenvector $\varphi$ of $-\mathsf H_\kappa$ with eigenvalue $z>0$.
It remains to locate the eigenvalues.
Let $G_\kappa(y)=(2/N)\sum_{i\ge2}\kappa_i(4a_i+y)^{-1}$, which is decreasing in $y>-4a$, with $G_\kappa(0)=1-\theta_\kappa$.
If $-z$ is an eigenvalue of $\mathsf H_\kappa$ with eigenvector $\varphi$ and $z\notin\{4a_i\}$, then $(4D-z)\varphi=(2/N)\bar u(\bar u\cdot\varphi)$, which implies that $\bar u\cdot\varphi\ne0$ and $G_\kappa(-z)=1$.
Using $4a_i-2a\ge2a_i$, we find
\[
G_\kappa(-2a)-G_\kappa(0)=\frac2N\sum_{i\ge2}\frac{2a\kappa_i}{4a_i(4a_i-2a)}\le\frac{K_1a}{2N}\sum_{i\ge2}a_i^{-2}\le\frac C{Na}=\frac{C\theta}m,
\]
by \cref{lem:coldm-indexed}.
Together with $\theta_\kappa\ge\theta/2$, this implies that $G_\kappa(-2a)\le1-\theta/2+C\theta/m<1$ for $m>2C$.
If $0<z\le2a$, then $G_\kappa(-z)\le G_\kappa(-2a)<1$, and $-z$ is not an eigenvalue; the remaining candidates $z=4a_i$ satisfy $z\ge4a$.
Every eigenvalue of $\mathsf H_\kappa$ is therefore smaller than $-2a$.

\paragraph{Step 2: the tail.}
Note that $1-\theta_\kappa\ge1/3$. Then the function $p_\kappa=k_\kappa/(1-\theta_\kappa)$ is a probability density with $p_\kappa(t)\le3K_1k(t)\le C(1+t)^{-3/2}$, by \cref{lem:coldm-indexed}.
For $t\ge1$, its tail beyond $t$ is at most $Ct^{-1/2}$ and its first moment truncated at $t$ is at most $C\sqrt t$.
Let $S_n$ be a sum of $n$ independent random variables $X_1,\dots,X_n$ with density $p_\kappa$.
Bounding separately the event that some $X_j$ exceeds $t$, and the event that the truncated sum exceeds $t$ (by Markov's inequality), we obtain
\[
\PP(S_n>t)\le n\PP(X_1>t)+\frac nt\,\E\big[X_1\ind_{\{X_1\le t\}}\big]\le\frac{Cn}{\sqrt t} .
\]
Using $U_\kappa=\sum_n(1-\theta_\kappa)^np_\kappa^{*n}$, we find $\int_t^\infty U_\kappa=\sum_n(1-\theta_\kappa)^n\PP(S_n>t)\le Ct^{-1/2}\theta_\kappa^{-2}\le4Ct^{-1/2}\theta^{-2}$.

\paragraph{Step 3: the upper bound before time $c_0/a$.}
For $y>0$, the Laplace transform of $U_\kappa$ is $\widehat U_\kappa(y)=G_\kappa(y)/(1-G_\kappa(y))$, by the renewal equation.
Let $C'=2^{2/3}C_*/c_*$, so that $y\ge C'a$ implies $N(y/C_*)^{3/2}\ge2$, and let $C'a\le y\le1$.
By the third part of \cref{lem:coldm-indexed}, at least $\min\{N-1,N(y/C_*)^{3/2}/2\}$ indices $i\ge2$ satisfy $a_i\le y$.
For these indices $4a_i+y\le5y$ and $a_i^{-1}\ge y^{-1}$, and since $\kappa_i\ge1/2$, we find
\[
1-G_\kappa(y)=\theta_\kappa+\frac2N\sum_{i\ge2}\frac{\kappa_iy}{4a_i(4a_i+y)}\ge\theta_\kappa+\frac1N\sum_{i\ge2:\,a_i\le y}\frac1{20a_i}\ge\theta_\kappa+c_2\sqrt y ,
\]
where in the last step we used $y\le1$ when the minimum is $N-1$.
Splitting the sum at $a_i=y$ and using the third and fourth parts of \cref{lem:coldm-indexed}, we also find
\[
-G_\kappa'(y)=\frac2N\sum_i\frac{\kappa_i}{(4a_i+y)^2}\le\frac{2K_1}N\Big(\frac{\#\{i:a_i\le y\}}{y^2}+\sum_{i:a_i>y}\frac1{16a_i^2}\Big)\le\frac C{\sqrt y} .
\]
Since $U_\kappa$ is nonincreasing, for $t>0$,
\[
-\widehat U_\kappa'(1/t)=\int_0^\infty se^{-s/t}U_\kappa(s)\,ds\ge U_\kappa(t)\int_0^tse^{-1}\,ds=\frac{t^2U_\kappa(t)}{2e} .
\]
On the other hand, $-\widehat U_\kappa'=-G_\kappa'/(1-G_\kappa)^2$.
Let $c_0=1/C'$.
For $1\le t\le c_0/a$, the two bounds at $y=1/t$ yield
\[
U_\kappa(t)\le\frac{2eC\,t^{-3/2}}{(\theta_\kappa+c_2t^{-1/2})^2}\le C\min\big\{t^{-1/2},\theta^{-2}t^{-3/2}\big\}\le Cf_\theta(t) .
\]
For $t\le1$, the renewal equation and $k_\kappa\le C$ imply that $U_\kappa(t)\le C+C\int_0^tU_\kappa$, and by Gronwall's inequality $U_\kappa\le C$ on $[0,1]$, while $f_\theta(t)\ge2^{-1/2}$ there because $\theta\le1/2$.

\paragraph{Step 4: the upper bound after time $c_0/a$.}
Let $t_0=c_0/a$.
From Step~1, we have $U_\kappa(t)\le e^{-2a(t-t_0)}U_\kappa(t_0)$ for $t\ge t_0$.
Step~3 gives $U_\kappa(t_0)\le Cf_\theta(t_0)\le C\theta^{-2}(a/c_0)^{3/2}\le C(N\theta^2)^{-1}$, where we used $a^{3/2}\le C_*^{3/2}N^{-1}$.
This is the second bound of the third part.
For the last bound, $f_\theta(t)\le\theta^{-2}(1+t)^{-3/2}$ covers $t\le t_0$, and for $t\ge t_0$ we have $(1+t)^{3/2}e^{-2at}\le Ca^{-3/2}\le CN$.

\paragraph{Step 5: the lower bound.}
Let $\kappa_i=1$ for all $i$.
Let $1\le t\le1/a$.
We claim that at least $c_2Nt^{-3/2}$ indices $i\ge2$ satisfy $a_i\le1/t$.
If $N(tC_*)^{-3/2}\ge1$, this follows from the third part of \cref{lem:coldm-indexed}.
Otherwise, the index $i=2$ qualifies, because $a\le1/t$, and $Nt^{-3/2}<C_*^{3/2}$.
It follows that $k(t)\ge(2/N)e^{-4}\#\{i\ge2:a_i\le1/t\}\ge c_2t^{-3/2}$, and also $k(t)\ge2(N-1)e^{-4C_*}/N\ge c_2$ for $t\le1$.
In particular, the probability density $p=k/(1-\theta)$ satisfies $p(t)\ge k(t)\ge c_2(1+t)^{-3/2}$ on $[0,1/a]$.
Fix $t\in[1,1/a]$ and $n\ge2$.
The density of $S_n$ at $t$ is an integral over the set where the $n$ summands add up to $t$.
Up to a null set, the parts of this set where the $j$th summand is at least $t/2$, for $j=1,\dots,n$, are disjoint, and by symmetry they contribute equally.
On the part with $j=n$, the last summand lies in $[t/2,t]$ and the others add up to at most $t/2$.
We obtain
\[
p^{*n}(t)\ge n\min_{[t/2,t]}p\cdot\PP(S_{n-1}\le t/2)\ge c_2\,n\,t^{-3/2}\PP(S_{n-1}\le t/2) .
\]
Using Step~2, we choose $c_1>0$, depending only on $c_*$ and $C_*$, such that $\PP(S_{n-1}>t/2)\le1/2$ for $n\le1+c_1\sqrt t$.
Let $n_*=\min\{\lfloor1+c_1\sqrt t\rfloor,\lceil1/\theta\rceil\}$.
Using $1-\theta\ge e^{-2\theta}$ and $\theta n_*\le2$, we obtain
\[
U(t)\ge\sum_{n=1}^{n_*}(1-\theta)^np^{*n}(t)\ge c_2\,t^{-3/2}e^{-4}\sum_{n=1}^{n_*}n\ge c_2\,t^{-3/2}\min\{t,\theta^{-2}\}\ge c_2f_\theta(t) .
\]
For $t\le1$, we have $U\ge k\ge c_2\ge c_2f_\theta$.
This completes the proof.
\end{proof}

\subsection{A weighted mean}

The proof of the moment bounds in \cref{sec:coldm-moments} compares the moments with products of the solutions of a linear system in which the coupling coefficients of the first coordinates are increased.
The next lemma bounds these solutions.
Its constants do not depend on the size $C_1$ of the perturbation of the remaining coordinates, which is chosen afterwards in terms of these constants.

\begin{lemma}[Heat estimates uniform under bounded perturbations]\label{cpm-lem:weighted-heat}
Fix $C_0\ge1$ and $C_1\ge0$, let $n_m=\lfloor m\rfloor$, and let $\kappa_i=C_0$ for $1\le i\le n_m$ and $\kappa_i=1+C_1\theta/n_m$ for $i>n_m$.
Let $\omega(t)=(\omega_1(t),\dots,\omega_N(t))$ solve
\[
\omega_i'=-4a_i\omega_i+\frac2N\kappa_i\,\omega_\Sigma,\qquad\omega_\Sigma=\sum_{j=1}^N\omega_j,\qquad\omega_i(0)=1 .
\]
There exist $C\ge1$, depending only on $c_*$, $C_*$, $C_0$, and $K_0$, and $m_0$, depending in addition on $C_1$, such that the following hold for $m\ge m_0$ and $0\le t\le T_{\max}$.
\begin{enumerate}
\item We have $\omega_1(t)\le C/\theta$, $\omega_\Sigma(t)\le C[Nf_\theta(t)+\theta^{-2}]$, and $\int_0^{T_{\max}}\omega_\Sigma\le CN/\theta$.
\item For $i\ge2$,
\[
\omega_i(t)\le
\begin{cases}
C\Big[\dfrac{\sqrt{1+t}}{1+a_it}+\dfrac{\min\{t,a_i^{-1}\}}{N\theta^2}\Big],& t\le\theta^{-2},\\[3mm]
C\Big[\dfrac{e^{-2a_it}}\theta+\dfrac{\min\{t,a_i^{-1}\}}{\theta^2t^{3/2}}+\dfrac{\min\{t,a_i^{-1}\}}{N\theta^2}\Big],& t\ge\theta^{-2}.
\end{cases}
\]
\item The mean satisfies $N\bar h(t)\ge C^{-1}[Nf_\theta(t)+\theta^{-2}]$.
\item We have
\[
N\bar h(t)\le\omega_\Sigma(t)\le CN\bar h(t),\qquad
\omega_i(t)\le Ch_i(t)\quad(1\le i\le N),\qquad
\max_{i>n_m}\frac{\omega_i(t)}{\omega_\Sigma(t)}\le\frac{C\theta}{n_m}.
\]
\end{enumerate}
The case $C_0=1$, $C_1=0$ is $\omega=h$, and then the first two parts hold for the second moments $h_i$ and $N\bar h=\omega_\Sigma$.
\end{lemma}

\begin{proof}
The proof has four steps: we compare the perturbed kernel with the unperturbed one, bound the first coordinate and the total, bound the other coordinates, and finally bound $\bar h$ from below and compare.
Throughout, $C$ denotes a constant depending only on $c_*$, $C_*$, $C_0$, and $K_0$.

\paragraph{Step 1: the perturbed kernel.}
Let $\kappa_b=(\kappa_i)_{i\ge2}$.
Using \cref{lem:coldm-indexed}, we have $\sum_{2\le i\le n_m}a_i^{-1}\le CN^{2/3}n_m^{1/3}$ and $N^{-1/3}=\theta N^{2/3}a/m\le C_*\theta/m$. It follows that
\[
0\le\theta-\theta_{\kappa_b}=\frac1N\sum_{i\ge2}\frac{\kappa_i-1}{2a_i}\le\frac{C_0}N\sum_{2\le i\le n_m}\frac1{a_i}+\frac{C_1\theta}{n_m}\le\frac{C\theta\,n_m^{1/3}}m+\frac{C_1\theta}{n_m},
\]
which is at most $\theta/2$ for $m\ge m_0(C_1)$.
Also $1\le\kappa_i\le C_0+1$ once $C_1\theta/n_m\le1$.
We may therefore use \cref{lem:coldm-renewal} for $\kappa_b$ with $K_1=C_0+1$, and its constants depend only on $c_*$, $C_*$, and $C_0$.
This is the only place where $C_1$ enters, through the threshold $m_0$.

\paragraph{Step 2: the first coordinate and the total.}
As in \eqref{eq:coldm-V-renewal}, summing the equations for $i\ge2$, we find
\[
\omega_\Sigma=W+(\delta_0+U_{\kappa_b})*\omega_1,\qquad W=(\delta_0+U_{\kappa_b})*K_b,\qquad K_b(t)=\sum_{i\ge2}e^{-4a_it},
\]
and $\omega_1=1+(2C_0/N)\int_0^t\omega_\Sigma$.
Because $\kappa_i\ge1$, we have $K_b\le(N/2)k_{\kappa_b}$ and $W\le(N/2)(k_{\kappa_b}+U_{\kappa_b}*k_{\kappa_b})=(N/2)U_{\kappa_b}$.
The function $\omega_1$ is nondecreasing, and $((\delta_0+U_{\kappa_b})*\omega_1)(t)\le\omega_1(t)(1+\int U_{\kappa_b})=\omega_1(t)/\theta_{\kappa_b}\le2\omega_1(t)/\theta$.
We conclude that
\begin{equation}\label{eq:coldm-total-bound}
\omega_\Sigma(t)\le\frac N2U_{\kappa_b}(t)+\frac2\theta\omega_1(t),
\end{equation}
and, integrating,
\[
\omega_1(t)\le1+\frac{C_0}{\theta_{\kappa_b}}+\frac{4C_0}{N\theta}\int_0^t\omega_1(s)\,ds\le\frac{3C_0}\theta+\frac{4C_0}{N\theta}\int_0^t\omega_1(s)\,ds .
\]
Gronwall's inequality implies that $\omega_1(t)\le3C_0\theta^{-1}e^{4C_0t/(N\theta)}$.
For $t\le T_{\max}$, we have $t/(N\theta)\le K_0\log(em)/(aN\theta)=K_0\log(em)/m\le K_0$, and $\omega_1(t)\le C/\theta$.
Inserting this and the third part of \cref{lem:coldm-renewal} into \eqref{eq:coldm-total-bound}, we find $\omega_\Sigma(t)\le C[Nf_\theta(t)+\theta^{-2}]$ for $t\le c_0/a$, and $\omega_\Sigma(t)\le C\theta^{-2}$ for $t\ge c_0/a$.
This proves the first two bounds of the first part.
For the third, we integrate \eqref{eq:coldm-total-bound}: $\int_0^{T_{\max}}\omega_\Sigma\le N/\theta+C\theta^{-2}T_{\max}$, and $\theta^{-2}T_{\max}=(N/\theta)K_0\log(em)/m\le CN/\theta$.

\paragraph{Step 3: the other coordinates.}
Let $i\ge2$.
By variation of constants,
\begin{equation}\label{eq:coldm-coordinate-duhamel}
\omega_i(t)=e^{-4a_it}+\frac{2\kappa_i}N\int_0^te^{-4a_i(t-s)}\omega_\Sigma(s)\,ds .
\end{equation}
Let $t\le\theta^{-2}$.
Then $f_\theta(s)\le(1+s)^{-1/2}$, and splitting the integral at $s=t/2$, we have
\[
\int_0^te^{-4a_i(t-s)}(1+s)^{-1/2}\,ds\le2e^{-2a_it}\sqrt{1+t}+\frac{\sqrt2\min\{t,a_i^{-1}\}}{\sqrt{1+t}}\le\frac{C\sqrt{1+t}}{1+a_it},
\]
where in the last step we used $a_i\le C_*$; the term with $\theta^{-2}$ contributes $\theta^{-2}\min\{t,(4a_i)^{-1}\}$.
This proves the first case of the second part.
Now let $t\ge\theta^{-2}$, and split \eqref{eq:coldm-coordinate-duhamel} at $s=t/2$.
For $s\le t/2$, the exponential is at most $e^{-2a_it}$, and the first part gives $(2\kappa_i/N)\int_0^{T_{\max}}\omega_\Sigma\le C/\theta$.
For $s\in[t/2,t]$, we have $f_\theta(s)\le\theta^{-2}(1+s)^{-3/2}\le3\theta^{-2}t^{-3/2}$, which implies that $\omega_\Sigma(s)\le C[N\theta^{-2}t^{-3/2}+\theta^{-2}]$, and $\int_{t/2}^te^{-4a_i(t-s)}ds\le\min\{t,a_i^{-1}\}$.
Together with $e^{-4a_it}\le e^{-2a_it}\le\theta^{-1}e^{-2a_it}$, this proves the second case.

\paragraph{Step 4: lower bound and comparisons.}
By \eqref{eq:coldm-V-renewal}, we have $\bar h\ge U/2$, and the fourth part of \cref{lem:coldm-renewal} implies that $N\bar h(t)\ge c_1Nf_\theta(t)$ for $t\le1/a$.
Recall from \eqref{eq:coldm-duhamel} that $h_1(s)=1+2\int_0^s\bar h\ge1+\int_0^sU$.
Let $t\ge2$. Since $h_1$ is nondecreasing, \eqref{eq:coldm-V-renewal} implies that
\[
N\bar h(t)\ge h_1(t)+\int_0^{t/2}U(s)h_1(t-s)\,ds\ge h_1(t/2)\Big(1+\int_0^{t/2}U\Big)\ge\Big(1+\int_0^{t/2}U\Big)^2 .
\]
The second part of \cref{lem:coldm-renewal} implies that $1+\int_0^{t/2}U=\theta^{-1}-\int_{t/2}^\infty U\ge\theta^{-1}-C\theta^{-2}t^{-1/2}$. We conclude that $N\bar h(t)\ge(4\theta^2)^{-1}$ for $t\ge C_2\theta^{-2}$, with $C_2$ depending only on $c_*,C_*$.
We now combine these bounds.
For $t\le C_2\theta^{-2}$, we have $f_\theta(t)\ge c_1\theta$, and the second part of \cref{lem:coldm-indexed} implies that $Nf_\theta(t)\ge c_1N\theta\ge c_1\theta^{-2}N\theta^3\ge c_1\theta^{-2}$. Then $N\bar h(t)\ge c_1Nf_\theta(t)\ge c_1[Nf_\theta(t)+\theta^{-2}]$.
For $C_2\theta^{-2}\le t\le1/a$, both lower bounds apply; note that $C_2\theta^{-2}\le1/a$ for large $m$, because $\theta^2/a\ge m^2/C_*^3$.
For $1/a\le t\le T_{\max}$, we have $Nf_\theta(t)\le N\theta^{-2}a^{3/2}\le C_*^{3/2}\theta^{-2}$, and $N\bar h(t)\ge(4\theta^2)^{-1}$.
This proves the third part.

For the fourth part, note that the matrix of the system for $\omega$ is $\mathsf H+(2/N)(\kappa-\ind)\ind^\T$, where $\mathsf H$ is the matrix of \eqref{eq:coldm-mean-matrix}. Since $\kappa_i\ge1$, this matrix dominates $\mathsf H$ entrywise.
The difference $e=\omega-h$ solves $e'=\mathsf He+\phi$ with $e(0)=0$ and $\phi_i=(2/N)(\kappa_i-1)\omega_\Sigma\ge0$, and $e(t)=\int_0^te^{(t-s)\mathsf H}\phi(s)\,ds\ge0$, because $e^{t\mathsf H}$ has nonnegative entries.
We conclude that $\omega\ge h$ componentwise, and in particular $\omega_\Sigma\ge N\bar h$.
Combining the first and third parts, we have $\omega_\Sigma\le C[Nf_\theta+\theta^{-2}]\le CN\bar h$.
Inserting $\omega_\Sigma\le CN\bar h$ into \eqref{eq:coldm-coordinate-duhamel}, and comparing with \eqref{eq:coldm-duhamel}, we obtain $\omega_i\le(C_0+1)Ch_i$ for $i\ge2$; similarly $\omega_1=1+(2C_0/N)\int\omega_\Sigma\le C_0Ch_1$.
Finally, let $i>n_m$, so that $i-1\ge n_m$.
Let $t\le\theta^{-2}$. Then $f_\theta(t)\ge(1+t)^{-1/2}/2$, and using the second and third parts, we find
\[
\frac{\omega_i(t)}{\omega_\Sigma(t)}\le\frac{\omega_i(t)}{N\bar h(t)}\le C\Big[\frac{1+t}{N(1+a_it)}+\frac{\sqrt{1+t}}{N^2\theta^2a_i}\Big]\le\frac C{Na_i}\Big(1+\frac1{N\theta^3}\Big)\le\frac C{Na_i},
\]
where we used $a_i\le C_*$ and $\sqrt{1+t}\le\sqrt2\theta^{-1}$.
Let $t\ge\theta^{-2}$. Then $N\bar h(t)\ge c_1[N\theta^{-2}t^{-3/2}+\theta^{-2}]$, and dividing the three terms of the second part by this bound, we obtain
\[
\frac{\omega_i(t)}{N\bar h(t)}\le C\Big[\frac{\theta t^{3/2}e^{-2a_it}}N+\frac1{Na_i}+\frac1{Na_i}\Big]\le C\Big[\frac\theta{Na_i^{3/2}}+\frac1{Na_i}\Big],
\]
where we used $\sup_tt^{3/2}e^{-2a_it}\le Ca_i^{-3/2}$.
Note that $Na_i^{3/2}\ge c_*^{3/2}n_m$ and $Na_i\ge c_*n_m^{2/3}N^{1/3}$, by \eqref{mc-eq:indexed-geometry}.
Using $N^{1/3}\theta\ge m/C_*$ and $n_m\le m$, we find $(Na_i)^{-1}\le C\theta m^{-1}n_m^{-2/3}\le C\theta/n_m$.
This completes the proof.
\end{proof}

We record the consequences for the second moments $h_i$ and their mean $\bar h$.

\begin{corollary}[Bounds for the mean]\label{lem:coldm-means}
For $m\ge m_0$ and $0\le t\le T_{\max}$, the following hold.
\begin{enumerate}
\item $h_i(t)\le h_1(t)\le\theta^{-1}e^{2t/(N\theta)}\le C/\theta$ for all $i$, and $\theta h_1(t)\ge1-C(\theta^2t)^{-1/2}$ for $t\ge1$.
\item $\bar h(t)\le U(t)/2+C/(N\theta^2)$, and $\int_t^\infty U\le C\theta^{-2}t^{-1/2}$ for $t\ge1$.
\item $C^{-1}[f_\theta(t)+(N\theta^2)^{-1}]\le\bar h(t)\le C[f_\theta(t)+(N\theta^2)^{-1}]$.
\item For $t\ge c_0/a$, we have $\bar h(t)\le C(N\theta^2)^{-1}$ and $h_i(t)\le C[\theta^{-1}e^{-2a_it}+(N\theta^2a_i)^{-1}]$ for $i\ge2$.
\item For $0\le t\le\theta^{-2}$, we have $C^{-1}(1+t)^{-1/2}\le U(t)\le C(1+t)^{-1/2}$ and $C^{-1}(1+t)^{-1/2}\le\bar h(t)\le C[(1+t)^{-1/2}+(N\theta^2)^{-1}]$.
\end{enumerate}
\end{corollary}

\begin{proof}
Using \eqref{eq:coldm-V-renewal} and the monotonicity of $h_1$, we have $\bar h(t)\le U(t)/2+h_1(t)/(N\theta)$.
Integrating and using $1+\int U=\theta^{-1}$, we find $h_1(t)\le\theta^{-1}+(2/(N\theta))\int_0^th_1$, and Gronwall's inequality yields the upper bound in the first part; the bound by $C/\theta$ follows as in Step~2 of the previous proof.
For the lower bound, $\theta h_1(t)\ge\theta(1+\int_0^tU)=1-\theta\int_t^\infty U$, and the second part of \cref{lem:coldm-renewal} applies.
The second part follows from $\bar h\le U/2+h_1/(N\theta)$ and the first part.
The third part is \cref{cpm-lem:weighted-heat} with $C_0=1$ and $C_1=0$.
For the fourth part, $c_0/a\ge\theta^{-2}$ when $m$ is large, and the second case of \cref{cpm-lem:weighted-heat} applies, with $\theta^{-2}t^{-3/2}\min\{t,a_i^{-1}\}\le\theta^{-2}(a/c_0)^{3/2}a_i^{-1}\le C(N\theta^2a_i)^{-1}$; the bound on $\bar h$ is part of Step~2 there.
For the fifth part, $\theta^{-2}\le c_0/a$, and \cref{lem:coldm-renewal} implies that $C^{-1}f_\theta\le U\le Cf_\theta$ on $[0,\theta^{-2}]$, and $(1+t)^{-1/2}/2\le f_\theta(t)\le(1+t)^{-1/2}$ there; the bounds on $\bar h$ follow from the third part and from $\bar h\ge U/2$.
\end{proof}

\section{Moments of all orders}\label{sec:coldm-moments}

The time-$t$ law depends on the unnormalized process through the ratio $Y/|Y|$, and the path estimates of \cref{sec:coldm-path} require moments of $|Y(t)|^2$ and $Y_i(t)^2$ of every fixed order.
The noise amplitude $|Y|$ is random, and the coordinates are not Gaussian. We bound the moments by comparing the exact linear equations they satisfy with an explicit supersolution.
The comparison keeps the small deficit $\theta$: the coupling coefficient of the remaining coordinates exceeds one only by $C_1\theta/n_m$, which the bound of \cref{cpm-lem:weighted-heat} on $\omega_i/\omega_\Sigma$ allows.

\begin{proposition}[All fixed-order moment bounds for the uniform start]\label{cpm-prop:all-moments}
Let $Y$ have the uniform start $Y(0)\sim\nu_N$. For every real $r\ge1$ there exist $C_r$ and $m_0$, depending only on $r$, $c_*$, $C_*$, and $K_0$, such that for $m\ge m_0$, $0\le t\le T_{\max}$, and $1\le i\le N$,
\[
\big\||Y(t)|^2\big\|_r\le C_rN\bar h(t),\qquad
\big\|Y_i(t)^2\big\|_r\le C_rh_i(t),\qquad
\big\||Y(t)|^2Y_i(t)^2\big\|_r\le C_rN\bar h(t)h_i(t),
\]
where $\|\cdot\|_r$ is the norm of $L^r(\PP)$.
\end{proposition}

\begin{proof}
We first prove the bounds directly for $Y$ and integer orders $p\ge2$.

\paragraph{Step 1: the moment equations.}
For a multi-index $n\in\N^N$ with $|n|=n_1+\cdots+n_N=p$, let $S_n(t)=\E\prod_iY_i(t)^{2n_i}$.
For $f(y)=\prod_iy_i^{2n_i}$, we have $y_i\partial_if=2n_if$ and $y_i^2\partial_i^2f=2n_i(2n_i-1)f$.
Applying Itô's formula to $f(Y)$, using \eqref{mc-eq:lift}, and taking expectations, we obtain
\begin{equation}\label{eq:coldm-moment-system}
S_n'=-4(n\cdot a)\,S_n+\frac2N\sum_{i:n_i\ge1}n_i(2n_i-1)\sum_{j=1}^NS_{n-e_i+e_j},
\end{equation}
where $e_i$ is the $i$th unit vector and we used $|Y|^2=\sum_jY_j^2$.
The stochastic integrals have mean zero because $Y$ has finite moments of all orders on bounded time intervals.
The system \eqref{eq:coldm-moment-system} is linear in $(S_n)_{|n|=p}$, and its off-diagonal coefficients are nonnegative.
By independence of Gaussian radius and direction, as in \cref{lem:coldm-gaussian-start}, we have $S_n(0)\le\E\prod_ig_i^{2n_i}=\prod_i(2n_i-1)!!$, with the convention $(-1)!!=1$.

\paragraph{Step 2: a supersolution.}
Let $C_{\mathrm b}$ be the constant of the last bound in the fourth part of \cref{cpm-lem:weighted-heat} for $C_0=2p-1$; it does not depend on $C_1$.
\Cref{cpm-lem:weighted-heat} applies with $C_0=2p-1$ and $C_1=2(p-1)C_{\mathrm b}$. Let $\eta_m=\max_{i>n_m}\omega_i/\omega_\Sigma$, so that $\eta_m\le C_{\mathrm b}\theta/n_m$ on $[0,T_{\max}]$.
Increasing $m_0$, we may assume that $(2p-1)\eta_m\le1$.
Define
\[
\bar S_n(t)=(2p-1)!!\prod_{i=1}^N\omega_i(t)^{n_i}\prod_{i>n_m}(2n_i-1)!! .
\]
We call the indices $i\le n_m$ low indices and the indices $i>n_m$ high indices.
From $\omega_i'=-4a_i\omega_i+(2/N)\kappa_i\omega_\Sigma$, we find
\[
\bar S_n'=-4(n\cdot a)\,\bar S_n+\frac2N\sum_{i:n_i\ge1}n_i\kappa_i\frac{\omega_\Sigma}{\omega_i}\,\bar S_n .
\]
The function $\bar S$ is a supersolution of \eqref{eq:coldm-moment-system} if, for every $n$ and every $i$ with $n_i\ge1$,
\begin{equation}\label{eq:coldm-super-condition}
\kappa_i\frac{\omega_\Sigma}{\omega_i}\ge(2n_i-1)\sum_{j=1}^N\frac{\bar S_{n-e_i+e_j}}{\bar S_n} .
\end{equation}
The ratio $\bar S_{n-e_i+e_j}/\bar S_n$ equals one if $j=i$.
If $j\ne i$, it equals $\omega_j/\omega_i$ times a factor from the double factorials: a factor $(2n_i-1)^{-1}$ if $i$ is a high index, and a factor $2n_j+1$ if $j$ is a high index.

Let $i$ be a high index.
Multiplying by $\omega_i/\omega_\Sigma$, the right side of \eqref{eq:coldm-super-condition} becomes
\begin{align*}
\frac1{\omega_\Sigma}\Big[(2n_i-1)\omega_i+\sum_{j\le n_m}\omega_j+\sum_{j>n_m,\,j\ne i}(2n_j+1)\omega_j\Big]
&=1+\frac2{\omega_\Sigma}\Big(\sum_{j>n_m}n_j\omega_j-\omega_i\Big)\\
&\le1+2(p-1)\eta_m ,
\end{align*}
because $\sum_{j>n_m}n_j\omega_j-\omega_i=\sum_{j>n_m}(n_j-\delta_{ij})\omega_j$ and $\sum_j(n_j-\delta_{ij})\le p-1$.
The cancellation of the factor $2n_i-1$ is what keeps the coefficient of the high indices close to one.
The condition \eqref{eq:coldm-super-condition} holds, because $\kappa_i=1+C_1\theta/n_m\ge1+2(p-1)\eta_m$.

Let $i$ be a low index.
The same computation gives the right side
\[
(2n_i-1)\Big(1+\frac2{\omega_\Sigma}\sum_{j>n_m}n_j\omega_j\Big)\le(2n_i-1)\big(1+2(p-n_i)\eta_m\big)\le2n_i-1+2(p-n_i)=2p-1,
\]
where we used that the high indices carry at most $p-n_i$ units of $n$, and $(2n_i-1)\eta_m\le1$.
Here $\kappa_i=2p-1$, and the condition \eqref{eq:coldm-super-condition} holds.

At time zero, $\bar S_n(0)\ge S_n(0)$, because $\prod_{i\le n_m}(2n_i-1)!!\le(2p-1)!!$: the left side counts the pairings of $2\sum_{i\le n_m}n_i$ points that respect a partition into groups of sizes $2n_i$, and these are among the pairings of $2p$ points.

\paragraph{Step 3: comparison.}
Let $\mathsf A$ be the matrix of the system \eqref{eq:coldm-moment-system}.
Then $\bar S'\ge\mathsf A\bar S$ componentwise, $\bar S(0)\ge S(0)$, and $S'=\mathsf AS$, and the difference satisfies $(\bar S-S)'=\mathsf A(\bar S-S)+\phi$ with $\phi\ge0$.
Since $\mathsf A$ has nonnegative off-diagonal entries, choosing $\lambda$ with $\mathsf A+\lambda I\ge0$ we have $e^{t\mathsf A}=e^{-\lambda t}\sum_kt^k(\mathsf A+\lambda I)^k/k!\ge0$ entrywise, and therefore
\[
\bar S(t)-S(t)=e^{t\mathsf A}\big(\bar S(0)-S(0)\big)+\int_0^te^{(t-s)\mathsf A}\phi(s)\,ds\ge0 .
\]
This proves the comparison principle used here.

\paragraph{Step 4: conclusion.}
The double factorials in $\bar S_n$ are at most $((2p-1)!!)^2$.
Using the multinomial formula and $S\le\bar S$, we obtain
\[
\E|Y(t)|^{2p}=\sum_{|n|=p}\frac{p!}{\prod_in_i!}S_n\le((2p-1)!!)^2\,\omega_\Sigma^p,
\]
and $\E Y_i^{2p}=S_{pe_i}\le((2p-1)!!)^2\omega_i^p$.
Recall that $\omega_\Sigma\le CN\bar h$ and $\omega_i\le Ch_i$, by the fourth part of \cref{cpm-lem:weighted-heat}.
This proves the radial and coordinate bounds for integer orders $p\ge2$; the case $p=1$ follows from the identities $\E|Y|^2=N\bar h$ and $\E Y_i^2=h_i$.
For real $r\ge1$, we increase $r$ to the integer $\lceil r\rceil$ and use $\||Y|^2Y_i^2\|_r\le\||Y|^2\|_{2r}\|Y_i^2\|_{2r}$.
\end{proof}

For $p=2$, these are the fourth-moment bounds
\begin{equation}\label{mc-eq:fourth-moments}
\E|Y(t)|^4\le C\big(N\bar h(t)\big)^2,\qquad
\E\big[|Y(t)|^2Y_i(t)^2\big]\le CN\bar h(t)h_i(t)\qquad(0\le t\le T_{\max}).
\end{equation}

\section{Concentration of the radial part along the path}\label{sec:coldm-path}

At late times, the radial part $|Y(t)|^2$ has size $\theta^{-2}$ and the square of the first coordinate has size $\theta^{-1}$. The first coordinate determines the noise amplitude at late times through $\theta|Y|^2\approx Y_1^2$.
In this section, we show that after a time of order $a^{-1}$ the quantity $\theta^2|Y(t)|^2$ is close to $H_1^2$, where $H_1=\sqrt\theta\,Y_1(\tau)$ is the scaled first coordinate at an earlier time $\tau$, uniformly in $t$ up to time $T_{\max}$.
The difference $\theta^2|Y|^2-H_1^2$ involves the projection of the vector of squares $(Y_i^2)_i$ onto the stable directions of the mean matrix $\mathsf H$; \cref{lem:coldm-projected} collects the properties of the projected kernel, and \cref{cpm-thm:radial-path} proves the concentration.

\subsection{The projected kernel}

The matrix $\mathsf H$ of \eqref{eq:coldm-mean-matrix} has a positive eigenvalue, because $a_1=0$, and this eigenvalue drives the growth of the mean.
We remove the corresponding component.

\begin{lemma}[Projected kernel estimates]\label{lem:coldm-projected}
There exist $C$ and $m_0$, depending only on $c_*$, $C_*$, and $K_0$, such that the following hold for $m\ge m_0$.
\begin{enumerate}
\item The matrix $\mathsf H$ has exactly one positive eigenvalue $\lambda_+$. It is the unique positive solution of $(2/N)\sum_i(4a_i+\lambda)^{-1}=1$, with eigenvector $u=((4a_i+\lambda_+)^{-1})_i$, and all other eigenvalues of $\mathsf H$ are smaller than $-2a$.
Let $\bar\theta=2/(N\lambda_+)$. Then
\[
\theta\le\bar\theta\le\theta\big(1+Cm^{-2}\big),\qquad\lambda_+\le\frac{2a}m .
\]
\item Let $d(t)=e^{t\mathsf H}(\bar\theta\ind-e_1)$, and let $\widetilde U=U_{\tilde\kappa}$ be the resolvent \eqref{mc-eq:bath-heat} with $\tilde\kappa_i=4a_i/(4a_i+\lambda_+)$. Then $d(t)$ is orthogonal to $u$, and
\begin{equation}\label{cpm-eq:projected-exact}
\begin{gathered}
d_i=\bar\theta\,e^{-4a_i\cdot}*(\delta_0+\widetilde U)\quad(i\ge2),\\
d_1(t)=-\bar\theta\int_t^\infty\widetilde U(s)\,ds,\qquad
\sum_{i=1}^Nd_i(t)=\frac{N\bar\theta}2\,\widetilde U(t).
\end{gathered}
\end{equation}
In particular $d_i\ge0$ for $i\ge2$, and $-d_1$ is nonincreasing, with values in $[0,1]$.
\item For $t\ge1/a$, we have $\theta\sum_id_i(t)\le Ce^{-2at}$ and
\begin{equation}\label{cpm-eq:projected-norm}
\|d(t)\|_2\le Ce^{-2at},\qquad|d_1(t)|\le\frac Cm\Big(\sum_{i\ge2}d_i(t)^2\Big)^{1/2}.
\end{equation}
\item We have
\begin{equation}\label{cpm-eq:kernel-energy}
\int_0^{T_{\max}}d_1^2\le C\theta^{-2}\log(em),\qquad
\int_0^\infty d_i^2\le\frac1{8a_i}\quad(i\ge2),\qquad
\int_0^\infty\sum_{i\ge2}\frac{d_i^2}{a_i}\le\frac C{a^2}.
\end{equation}
\item Extend each $d_i$ by zero on $(-\infty,0)$, and write $\|\cdot\|_2$ for the norm of $L^2(\R)$. For $h>0$,
\begin{align}
\|d_i(\cdot+h)-d_i\|_2^2&\le2\min\{h,(4a_i)^{-1}\}\quad(i\ge2),\label{cpm-eq:translation}\\
\sum_{i\ge2}\frac{\|d_i(\cdot+h)-d_i\|_2^2}{a_i}&\le CN\sqrt h\le\frac C{a^2}\sqrt{ah}\quad(0<h\le1/a),\label{cpm-eq:weighted-translation}\\
\|d_1(\cdot+h)-d_1\|_2^2&\le2h.\label{cpm-eq:top-translation}
\end{align}
\item For every $s>0$,
\begin{equation}\label{cpm-eq:analytic-kernel}
\|d'(s)\|_2\le\frac2{es}\,\|d(s/2)\|_2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part, let $\varphi$ be an eigenvector of $\mathsf H$ with eigenvalue $\mu$.
Then $(\mu+4a_i)\varphi_i=(2/N)\ind\cdot\varphi$ for all $i$.
If $\mu\notin\{-4a_i\}$, then $\ind\cdot\varphi\ne0$ and $\Phi(\mu)=1$, where $\Phi(\mu)=(2/N)\sum_i(\mu+4a_i)^{-1}$.
On $(0,\infty)$, $\Phi$ decreases strictly from $+\infty$ to $0$, which implies that there exists exactly one positive eigenvalue $\lambda_+$, with eigenvector $u$; it exists because $e_1^\T\mathsf He_1=2/N>0$.
On $(-4a,0)$, $\Phi$ decreases strictly from $+\infty$ to $-\infty$, and $\mathsf H$ has at most one eigenvalue $\mu_2$ in this interval.
The other eigenvalues are at most $-4a$.
With the notation of the proof of \cref{lem:coldm-renewal}, we have $\Phi(-2a)=-(Na)^{-1}+G_1(-2a)\le-\theta/m+1-\theta+C\theta/m<1$ for $m$ large, and since $\Phi$ is decreasing on $(-4a,0)$, any eigenvalue $\mu_2$ in this interval satisfies $\mu_2<-2a$.
Next, $\Phi(\lambda_+)=1$ implies that $\bar\theta=2/(N\lambda_+)=1-(2/N)\sum_{i\ge2}(4a_i+\lambda_+)^{-1}\ge\theta$, and hence $\lambda_+\le2/(N\theta)=2a/m$.
Also
\[
\bar\theta-\theta=\frac2N\sum_{i\ge2}\frac{\lambda_+}{4a_i(4a_i+\lambda_+)}\le\frac{\lambda_+}{8N}\sum_{i\ge2}a_i^{-2}\le\frac{C}{N^2\theta a^2}=\frac{C\theta}{m^2},
\]
by \cref{lem:coldm-indexed}.

For the second part, the secular equation yields $\sum_iu_i=N/2$ and $u_1=\lambda_+^{-1}=N\bar\theta/2$, and $u\cdot(\bar\theta\ind-e_1)=0$.
The matrix $\mathsf H$ is symmetric. Then the orthogonal complement of $u$ is invariant, and $d(t)\perp u$ for all $t$.
In coordinates, $d_1/\lambda_++\sum_{i\ge2}d_i/(4a_i+\lambda_+)=0$, that is, $d_1=-\sum_{i\ge2}(1-\tilde\kappa_i)d_i$, and $\sum_id_i=\sum_{i\ge2}\tilde\kappa_id_i$.
The vector $d_b=(d_i)_{i\ge2}$ therefore solves $d_b'=[-4\diag(a_2,\dots,a_N)+(2/N)\ind\tilde\kappa^\T]d_b$ with $d_b(0)=\bar\theta\ind$.
As in \eqref{eq:coldm-V-renewal}, the sum $\Omega=\sum_{i\ge2}\tilde\kappa_id_i$ solves $\Omega=(N\bar\theta/2)k_{\tilde\kappa}+k_{\tilde\kappa}*\Omega$, which implies that $\Omega=(N\bar\theta/2)\widetilde U$, and variation of constants gives the first identity in \eqref{cpm-eq:projected-exact}.
The third identity is $\sum_id_i=\Omega$.
Since $d_1'=(2/N)\sum_jd_j=\bar\theta\widetilde U$, $d_1(0)=\bar\theta-1$, and $\int_0^\infty\widetilde U=(1-\theta_{\tilde\kappa})/\theta_{\tilde\kappa}$ with $\theta_{\tilde\kappa}=1-(2/N)\sum_{i\ge2}(4a_i+\lambda_+)^{-1}=\bar\theta$, we obtain the second identity.
The coefficients satisfy $1\ge\tilde\kappa_i\ge1-\lambda_+/(4a)\ge1/2$, and $\theta_{\tilde\kappa}=\bar\theta\in[\theta,2\theta]$ with $\bar\theta\le2/3$ for $m$ large, so \cref{lem:coldm-renewal} applies to $\widetilde U$ with $K_1=1$.

For the third part, the third identity in \eqref{cpm-eq:projected-exact} and \cref{lem:coldm-renewal} give $\theta\sum_id_i(t)\le CN\theta^2(N\theta^2)^{-1}e^{-2a(t-c_0/a)}\le Ce^{-2at}$ for $t\ge c_0/a$.
Let $t_0=c_0/a$.
Splitting the convolution in \eqref{cpm-eq:projected-exact} at $t_0/2$ and using the third part of \cref{lem:coldm-renewal}, we find $d_i(t_0)\le\bar\theta e^{-4a_it_0}+e^{-2a_it_0}+C\theta^{-1}t_0^{-3/2}\min\{t_0,a_i^{-1}\}$.
Using \cref{lem:coldm-indexed} and $a^{3/2}\le C_*^{3/2}/N$, we have $\sum_{i\ge2}e^{-4a_it_0}\le CNt_0^{-3/2}\le C$ and $\sum_{i\ge2}\min\{t_0,a_i^{-1}\}^2\le CN\sqrt{t_0}$.
We obtain $\sum_{i\ge2}d_i(t_0)^2\le C+C\theta^{-2}Nt_0^{-5/2}\le C+C\theta^{-2}a\le C$, since $\theta^2/a\ge m^2/C_*^3$.
Let $P=\diag(\sqrt{\tilde\kappa_i})_{i\ge2}$.
Then $P[-4\diag(a)+(2/N)\ind\tilde\kappa^\T]P^{-1}=\mathsf H_{\tilde\kappa}$, the symmetric matrix of \cref{lem:coldm-renewal}, all of whose eigenvalues are smaller than $-2a$.
Because $\|P\|\,\|P^{-1}\|\le\sqrt2$, we have $\|d_b(t)\|_2\le\sqrt2e^{-2a(t-t_0)}\|d_b(t_0)\|_2\le Ce^{-2at}$ for $t\ge t_0$.
Finally, by the Cauchy--Schwarz inequality, $|d_1|\le\lambda_+(\sum_{i\ge2}(4a_i)^{-2})^{1/2}\|d_b\|_2\le(2a/m)\,Ca^{-1}\|d_b\|_2$.

For the fourth part, by \eqref{cpm-eq:projected-exact}, $\bar\theta(\delta_0+\widetilde U)$ is a probability measure on $[0,\infty)$, since its mass is $\bar\theta(1+(1-\bar\theta)/\bar\theta)=1$.
Using Young's inequality, we have $\|d_i\|_{L^2}\le\|e^{-4a_i\cdot}\|_{L^2}=(8a_i)^{-1/2}$, and summing $a_i^{-1}\|d_i\|^2_{L^2}$ with \cref{lem:coldm-indexed} yields the third bound.
For the first bound, we have $|d_1(t)|\le1$ for every $t\ge0$, and the second part of \cref{lem:coldm-renewal} also gives $|d_1(t)|\le C\theta^{-1}t^{-1/2}$ for $t\ge1$. Consequently $|d_1(t)|\le\min\{1,C\theta^{-1}(1+t)^{-1/2}\}$ for all $t\ge0$, after increasing $C$. Integrating its square gives $\int_0^{T_{\max}}d_1(t)^2\,dt\le C\theta^{-2}\log(e+\theta^2T_{\max})\le C\theta^{-2}\log(em)$, since $\theta^2T_{\max}\le Cm^2\log(em)$.

For the fifth part, because translation commutes with convolution, we have $d_i(\cdot+h)-d_i=\bar\theta(\delta_0+\widetilde U)*(g_i(\cdot+h)-g_i)$ with $g_i(t)=e^{-4a_it}\ind_{\{t\ge0\}}$, and Young's inequality yields
\[
\|d_i(\cdot+h)-d_i\|_2^2\le\|g_i(\cdot+h)-g_i\|_2^2=\int_0^he^{-8a_is}\,ds+\frac{(1-e^{-4a_ih})^2}{8a_i}\le2\min\Big\{h,\frac1{4a_i}\Big\},
\]
where in the last step we used $(1-e^{-x})^2\le\min\{x^2,1\}$.
Summing with the weights $a_i^{-1}$ and using \cref{lem:coldm-indexed}, we obtain \eqref{cpm-eq:weighted-translation}. The second inequality there uses $N\sqrt h=a^{-2}\sqrt{ah}\,Na^{3/2}$.
For \eqref{cpm-eq:top-translation}, on $[-h,0)$ the difference is $d_1(\cdot+h)$, which is bounded by one.
On $[0,\infty)$, the difference $d_1(t+h)-d_1(t)$ lies in $[0,1]$, and its square is at most itself, and $\int_0^\infty(d_1(t+h)-d_1(t))\,dt=\int_0^h|d_1|\le h$.

For the sixth part, $d(s)=e^{(s/2)\mathsf H}d(s/2)$ and $d(s/2)\perp u$.
On the orthogonal complement of $u$, the matrix $\mathsf H$ is symmetric with eigenvalues $-z$, $z>2a$, and $\|\mathsf He^{(s/2)\mathsf H}\varphi\|\le\sup_{z\ge0}ze^{-zs/2}\|\varphi\|=(2/(es))\|\varphi\|$ for $\varphi\perp u$.
\end{proof}

\subsection{A maximal inequality}

The path estimates use a supremum over a time interval of length of order $a^{-1}\log m$.
The following deterministic chaining inequality reduces them to bounds at fixed times and for increments.

\begin{lemma}[Dyadic maximal inequality]\label{cpm-lem:dyadic-maximal}
For every $p>2$ there exists a finite constant $C_p>0$ with the following property. Let $v_0\le v_1$ and $A,B\ge0$, and let $Z$ be a real process with measurable one-time evaluations and almost surely continuous paths on $[v_0,v_1]$. Assume separately that
\[
\|Z(t)\|_{2p}\le A\qquad\text{for every }t\in[v_0,v_1],
\]
and that
\[
\|Z(t+h)-Z(t)\|_{2p}\le Bh^{1/4}\qquad\text{whenever }t,t+h\in[v_0,v_1],\quad0<h\le1.
\]
Let $n=\max\{1,\lceil v_1-v_0\rceil\}$. Then
\[
\Big\|\sup_{v_0\le t\le v_1}|Z(t)|\Big\|_{2p}\le n^{1/(2p)}\big(A+C_pB\big).
\]
\end{lemma}

\begin{proof}
If $v_0=v_1$, the conclusion follows directly from the one-time moment bound and $B\ge0$. Otherwise, divide $[v_0,v_1]$ into $n$ intervals of equal length $0<\ell\le1$ and fix one of them, $[s,s+\ell]$.
For $j\ge1$, let $\Delta_j$ be the maximum of $|Z(s+(k+1)\ell2^{-j})-Z(s+k\ell2^{-j})|$ over $0\le k<2^j$.
Bounding the $2p$-th power of the maximum by the sum of the $2p$-th powers, we have $\E\Delta_j^{2p}\le2^jB^{2p}(\ell2^{-j})^{p/2}$, that is, $\|\Delta_j\|_{2p}\le B2^{j/(2p)-j/4}$.
Every dyadic point $t$ of $[s,s+\ell)$ is reached from $s$ by at most one increment of each level $j$, and therefore $|Z(t)|\le|Z(s)|+\sum_{j\ge1}\Delta_j$.
This holds for all $t\in[s,s+\ell]$ by continuity, and the triangle inequality in $L^{2p}$ bounds the supremum norm by $A$ plus the sum of the increment norms.
The increment bounds form a convergent geometric series because $p>2$; choose $C_p$ to bound its sum.
Finally, the supremum over $[v_0,v_1]$ is the maximum of the $n$ suprema, and bounding the $2p$-th power of the maximum by the sum gives the factor $n^{1/(2p)}$.
\end{proof}

\subsection{Concentration of the radial part}

Fix $\mathfrak a\in(0,1)$.
We define the earlier time and the scaled coordinates at that time,
\begin{equation}\label{eq:coldm-tau}
\tau=\frac{m^{\mathfrak a}}{\theta^2},\qquad H_i=\sqrt\theta\,Y_i(\tau)\quad(1\le i\le N),
\end{equation}
and, for $8\le\chi\le(K_0/2)\log(em)$, the time $T=\chi/a$.
Since $a\tau\le C_*^3m^{\mathfrak a-2}$ by \cref{lem:coldm-indexed}, we have $\tau\le T/2$ for $m\ge m_0$.
Let
\[
\varepsilon_m=m^{-\mathfrak a/2}+\frac{\log(em)}m,\qquad
F_p(m,\chi)=(\log(em))^{1/(2p)}\big(e^{-\chi/4}+m^{-1/2}\big)+\varepsilon_m^{1/2}+m^{-2} .
\]

\begin{theorem}[Concentration of the radial part along the path]\label{cpm-thm:radial-path}
For every integer $p>2$ there exist $C_p$ and $m_0$, depending only on $p$, $\mathfrak a$, $c_*$, $C_*$, and $K_0$, such that for $m\ge m_0$ and every $\chi\in[8,(K_0/2)\log(em)]$,
\begin{equation}\label{cpm-eq:radial-path}
\begin{gathered}
\Big\|\sup_{T\le t\le T_{\max}}\big|\theta^2|Y(t)|^2-H_1^2\big|\Big\|_{2p}\le C_pF_p(m,\chi),\\
\Big\|\sup_{\tau\le t\le T_{\max}}\big|\sqrt\theta\,Y_1(t)-H_1\big|\Big\|_{2p}\le C_p\,\varepsilon_m^{1/2}.
\end{gathered}
\end{equation}
In particular, if $\chi=\mathfrak b\log(em)$ for a fixed $\mathfrak b\in(0,K_0/2]$, then both right sides are at most $C_pm^{-\vartheta}$ for $m\ge m_0$, where $\vartheta=\min\{\mathfrak a,\mathfrak b,1\}/8$ does not depend on $p$, and $C_p,m_0$ depend also on $\mathfrak b$.
\end{theorem}

The proof writes $\bar\theta|Y|^2-Y_1^2$ as a stochastic convolution against the projected kernel $d$ of \cref{lem:coldm-projected}.
We first bound its terms at fixed times and their increments, for the Gaussian start, and apply \cref{cpm-lem:dyadic-maximal}.
Then we transfer the bound to the uniform start, treat the first coordinate, which is a martingale, and replace $\bar\theta$ by $\theta$.

\begin{proof}
Throughout, $C_p$ denotes a constant depending only on $p$, $\mathfrak a$, $c_*$, $C_*$, and $K_0$; $t,t+h\in[T,T_{\max}]$ and $0<ah\le1$.

\paragraph{Step 1: decomposition.}
Let $\mathcal D(t)=\bar\theta|Y^G(t)|^2-Y^G_1(t)^2=(\bar\theta\ind-e_1)\cdot Q(t)$, where $Q_i=(Y^G_i)^2$.
By \eqref{eq:coldm-square}, $dQ=\mathsf HQ\,dt+dM$, where $dM_i=2\sqrt{2/N}\,|Y^G|Y^G_i\,dB_i$ are orthogonal martingales.
By variation of constants and the symmetry of $\mathsf H$,
\begin{gather*}
\theta\mathcal D(t)=\theta\sum_id_i(t)+\mathcal I(t)+\mathcal Z(t),\qquad
\mathcal I(t)=\theta\sum_id_i(t)(g_i^2-1),\\
\mathcal Z(t)=\theta\sqrt{\frac8N}\sum_i\int_0^td_i(t-s)\,|Y^G(s)|\,Y^G_i(s)\,dB_i(s).
\end{gather*}
The process $\mathcal Z$ has continuous paths, since $\mathcal D$ and $d$ are continuous.

\paragraph{Step 2: the mean and the initial term.}
The third part of \cref{lem:coldm-projected} shows that $\theta\sum_id_i(t)\le Ce^{-2at}\le Ce^{-2\chi}$.
For a nonzero vector $v$, the centered Gaussian quadratic form $\sum_iv_i(g_i^2-1)$ satisfies $\log\E e^{\lambda\sum_iv_i(g_i^2-1)}\le2\lambda^2|v|^2$ for $|\lambda|\le(4|v|)^{-1}$, because $-\log(1-x)-x\le x^2$ for $|x|\le1/2$.
It follows that $\E e^{|\sum_iv_i(g_i^2-1)|/(4|v|)}\le2e^{1/8}$, and hence $\|\sum_iv_i(g_i^2-1)\|_{2p}\le C_p|v|$. This last bound also holds for $v=0$, when the quadratic form vanishes.
With \eqref{cpm-eq:projected-norm} and \eqref{cpm-eq:analytic-kernel}, we find $\|\mathcal I(t)\|_{2p}\le C_p\theta\|d(t)\|_2\le C_pe^{-2\chi}$ and
\[
\|\mathcal I(t+h)-\mathcal I(t)\|_{2p}\le C_p\,h\sup_{s\ge t}\|d'(s)\|_2\le C_p\,\frac ht\sup_{s\ge t}\|d(s/2)\|_2\le C_p(ah)e^{-\chi},
\]
where we used $t\ge T=\chi/a$ and $s/2\ge T/2\ge1/a$.

\paragraph{Step 3: the noise at a fixed time.}
Put $R=|g|^2/N$. For every integer $p\ge1$, the Gaussian radial moments satisfy $\E R^{2p}=\prod_{j=0}^{2p-1}(1+2j/N)\le(2p)!$, since $N\ge2$. By \cref{lem:coldm-gaussian-start}, $Y^G=\sqrt R\,Y$ and $R$ is independent of $Y$. Thus \cref{cpm-prop:all-moments} gives the particular Gaussian-start bound needed here:
\begin{equation}\label{eq:coldm-gaussian-mixed-moment}
\big\||Y^G(s)|^2Y_i^G(s)^2\big\|_p=(\E R^{2p})^{1/p}\big\||Y(s)|^2Y_i(s)^2\big\|_p\le C_pN\bar h(s)h_i(s).
\end{equation}
For real $p\ge1$, the same bound follows by increasing $p$ to $\lceil p\rceil$.
For deterministic kernels $v_i(s)$, the Burkholder--Davis--Gundy inequality \cite[Chapter~IV, Theorem~4.1, p.~160]{RevuzYor1999} for continuous local martingales vanishing at zero, Minkowski's inequality, and this bound give
\begin{equation}\label{eq:coldm-bdg}
\begin{aligned}
\Big\|\theta\sqrt{\frac8N}\sum_i\int v_i(s)|Y^G|Y^G_i\,dB_i\Big\|_{2p}^2&\le\frac{C_p\theta^2}N\int\sum_iv_i(s)^2\big\||Y^G(s)|^2Y^G_i(s)^2\big\|_p\,ds\\
&\le C_p\theta^2\int\sum_iv_i(s)^2\,\bar h(s)h_i(s)\,ds .
\end{aligned}
\end{equation}
This uses only the quadratic variation. No Gaussian property of the stochastic integrals is used.
We apply \eqref{eq:coldm-bdg} with $v_i(s)=d_i(t-s)$, $s\le t$, and split the integral at $s=t/2$.
\begin{itemize}
\item For $s\le t/2$, we use $h_i\le h_1$, and \eqref{cpm-eq:projected-norm} implies that $\sum_id_i(t-s)^2\le Ce^{-2at}$. The identity $h_1'=2\bar h$ and \cref{lem:coldm-means} imply that $\int_0^{T_{\max}}\bar hh_1=(h_1(T_{\max})^2-1)/4\le C\theta^{-2}$. This part contributes $C_pe^{-2\chi}$.
\item For $s\ge t/2$, we have $s\ge c_0/a$, so that $\bar h(s)\le C(N\theta^2)^{-1}$, $h_1(s)\le C\theta^{-1}$, and $h_i(s)\le C[\theta^{-1}e^{-2a_is}+(N\theta^2a_i)^{-1}]$, by \cref{lem:coldm-means}. By \eqref{cpm-eq:kernel-energy}, the first coordinate contributes at most $C_p\theta^2(N\theta^3)^{-1}\theta^{-2}\log(em)=C_p\log(em)/(N\theta^3)$; the part $(N\theta^2a_i)^{-1}$ of $h_i$ contributes at most $C_p(N\theta)^{-2}\sum_{i\ge2}a_i^{-2}\le C_p(N\theta a)^{-2}=C_pm^{-2}$; and the part $\theta^{-1}e^{-2a_is}\le\theta^{-1}e^{-a_it}$ contributes at most $C_p(N\theta)^{-1}\sum_{i\ge2}e^{-a_it}/a_i$, which is at most $C_p(N\theta)^{-1}e^{-at/2}\sum_{i\ge2}e^{-a_it/2}/a_i\le C_pm^{-1}e^{-\chi/2}$, by the fourth sum in \cref{lem:coldm-indexed} with $s=t/2\ge1/a$.
\end{itemize}
Recall that $N\theta^3\ge m^3/C_*^3$. We conclude that
\begin{equation}\label{cpm-eq:noise-point}
\|\mathcal Z(t)\|_{2p}^2\le C_p\big[e^{-\chi/2}+m^{-2}+\log(em)/(N\theta^3)\big]\le C_p\big[e^{-\chi/2}+m^{-1}\big].
\end{equation}

\paragraph{Step 4: increments of the noise.}
We extend $d$ by zero on $(-\infty,0)$.
Then $\mathcal Z(t+h)-\mathcal Z(t)$ is the stochastic integral \eqref{eq:coldm-bdg} with $v_i(s)=d_i(t+h-s)-d_i(t-s)$, $0\le s\le t+h$. It includes the new noise on $[t,t+h]$.
We split the integral at $s=T/2$.
\begin{itemize}
\item For $s\le T/2$, we have $t-s\ge T/2$, and \eqref{cpm-eq:analytic-kernel} and \eqref{cpm-eq:projected-norm} give $\|d(t+h-s)-d(t-s)\|_2\le h\sup_{r\ge T/2}\|d'(r)\|_2\le C(ah)e^{-\chi/2}$. As in Step~3, this part contributes $C_p(ah)^2e^{-\chi}$.
\item For $s\ge T/2$, we use the bounds on $\bar h$ and $h_i$ of Step~3 and the translation bounds of \cref{lem:coldm-projected}. The first coordinate contributes $C_p\theta^2(N\theta^3)^{-1}\cdot2h=C_pah/m$, by \eqref{cpm-eq:top-translation}. The part $(N\theta^2a_i)^{-1}$ contributes $C_p(N\theta)^{-2}\sum_{i\ge2}a_i^{-1}\|d_i(\cdot+h)-d_i\|_2^2\le C_p(N\theta a)^{-2}\sqrt{ah}=C_p\sqrt{ah}/m^2$, by \eqref{cpm-eq:weighted-translation}. The part $\theta^{-1}e^{-2a_is}\le\theta^{-1}e^{-a_iT}$ contributes $C_p(N\theta)^{-1}h\sum_{i\ge2}e^{-a_iT}\le C_p(ah/m)e^{-\chi/2}$, by \eqref{cpm-eq:translation} and $\sum_{i\ge2}e^{-a_iT}\le e^{-\chi/2}\sum_{i\ge2}e^{-a_iT/2}\le Ce^{-\chi/2}$.
\end{itemize}
We conclude that
\begin{equation}\label{cpm-eq:noise-increments}
\|\mathcal Z(t+h)-\mathcal Z(t)\|_{2p}^2\le C_p\big[(ah)^2e^{-\chi}+ah/m+\sqrt{ah}/m^2\big].
\end{equation}

\paragraph{Step 5: the supremum for the Gaussian start.}
We apply \cref{cpm-lem:dyadic-maximal} to $s\mapsto\mathcal Z(s/a)$ and $s\mapsto\mathcal I(s/a)$ on $[\chi,aT_{\max}]$, an interval of length at most $K_0\log(em)$.
For $0<h'\le1$, \eqref{cpm-eq:noise-increments} yields the increment bound $C_ph'^{1/4}(e^{-\chi/2}+m^{-1/2})$, and \eqref{cpm-eq:noise-point} gives the pointwise bound $C_p(e^{-\chi/4}+m^{-1/2})$. Step~2 provides the corresponding bounds for $\mathcal I$, with $e^{-\chi}$.
Together with the bound on the mean, we obtain
\[
\Big\|\sup_{T\le t\le T_{\max}}\theta|\mathcal D(t)|\Big\|_{2p}\le C_p(\log(em))^{1/(2p)}\big(e^{-\chi/4}+m^{-1/2}\big).
\]

\paragraph{Step 6: transfer to the uniform start.}
By \cref{lem:coldm-gaussian-start}, $\mathcal D(t)=(|g|^2/N)\,\mathcal D^{\mathrm u}(t)$ for all $t$, where $\mathcal D^{\mathrm u}=\bar\theta|Y|^2-Y_1^2$ is computed for the uniform start, and $|g|$ is independent of the path $Y$.
The functional $\sup_{[T,T_{\max}]}|\mathcal D^{\mathrm u}|^{2p}$ is homogeneous of degree $4p$, and \cref{lem:coldm-gaussian-start} shows that the bound of Step~5 holds for $\mathcal D^{\mathrm u}$.
This transfer involves no inverse moment of $|g|$.

\paragraph{Step 7: the first coordinate.}
The coordinate $Y_1$ is a martingale, because $a_1=0$, and $d\langle Y_1\rangle=(2/N)|Y|^2dt$.
By the Burkholder--Davis--Gundy inequality, \cref{cpm-prop:all-moments}, and $h_1'=2\bar h$,
\[
\Big\|\sup_{\tau\le t\le T_{\max}}\sqrt\theta\,|Y_1(t)-Y_1(\tau)|\Big\|_{2p}^2\le C_p\theta\int_\tau^{T_{\max}}\frac2N\big\||Y(s)|^2\big\|_p\,ds\le C_p\theta\big(h_1(T_{\max})-h_1(\tau)\big).
\]
From \cref{lem:coldm-means}, we have $\theta h_1(T_{\max})\le e^{2T_{\max}/(N\theta)}=e^{2K_0\log(em)/m}\le1+C\log(em)/m$ and $\theta h_1(\tau)\ge1-C(\theta^2\tau)^{-1/2}=1-Cm^{-\mathfrak a/2}$.
This proves the second bound in \eqref{cpm-eq:radial-path}.
Using Doob's inequality, we find $\|\sup_{t\le T_{\max}}\sqrt\theta|Y_1(t)|\|_{4p}\le C_p(\theta h_1(T_{\max}))^{1/2}\le C_p$, and the Cauchy--Schwarz inequality yields
\[
\Big\|\sup_t\big|\theta Y_1(t)^2-H_1^2\big|\Big\|_{2p}\le\Big\|\sup_t|\sqrt\theta Y_1(t)-H_1|\Big\|_{4p}\,\Big\|\sup_t\sqrt\theta|Y_1(t)|+|H_1|\Big\|_{4p}\le C_p\varepsilon_m^{1/2},
\]
where the suprema are over $\tau\le t\le T_{\max}$.

\paragraph{Step 8: conclusion.}
From the definition of $\mathcal D^{\mathrm u}$, we have the exact identity
\[
\theta^2|Y|^2-H_1^2=\frac\theta{\bar\theta}\,\theta\mathcal D^{\mathrm u}+\frac\theta{\bar\theta}\big(\theta Y_1^2-H_1^2\big)+\Big(\frac\theta{\bar\theta}-1\Big)H_1^2 .
\]
Since $\theta\le\bar\theta$, $|\theta/\bar\theta-1|\le Cm^{-2}$, and $\|H_1^2\|_{2p}\le C_p$, Steps~6 and~7 prove the first bound in \eqref{cpm-eq:radial-path}.
No moment of $\sup_t|Y(t)|^2$ is used in this step.
For the last statement, $e^{-\chi/4}=(em)^{-\mathfrak b/4}$, and all powers of $\log(em)$ are absorbed by the margin between $\vartheta$ and $\min\{\mathfrak a,\mathfrak b,1\}/4$.
\end{proof}

We record the consequences at fixed times that are used in \cref{sec:coldm-weak}.

\begin{corollary}[Radial part and first coordinate at fixed times]\label{mesocold-prop:late-radial}
Fix $\mathfrak a\in(0,1)$ and $\mathfrak b\in(0,K_0/2]$, and let $\chi=\mathfrak b\log(em)$.
There exist $C$ and $m_0$, depending only on $\mathfrak a$, $\mathfrak b$, $c_*$, $C_*$, and $K_0$, such that for $m\ge m_0$,
\begin{equation}\label{mesocold-eq:late-top-stability}
\theta\,\E\sup_{\tau\le t\le T_{\max}}|Y_1(t)-Y_1(\tau)|^2\le C\Big[m^{-\mathfrak a/2}+\frac{\log(em)}m\Big],
\end{equation}
and
\[
\sup_{T\le t\le T_{\max}}\Big(\E\big|\theta^2|Y(t)|^2-H_1^2\big|+\E\big|\theta|Y(t)|-|H_1|\big|^2\Big)\le Cm^{-\vartheta}.
\]
\end{corollary}

\begin{proof}
The first bound is Step~7 of the previous proof with the exponent $2$ in place of $2p$.
The second follows from \cref{cpm-thm:radial-path} with $p=3$ and the inequality $|\sqrt x-\sqrt y|^2\le|x-y|$ for $x,y\ge0$.
\end{proof}

\section{Gaussian approximation at time \texorpdfstring{$\tau$}{tau} and the domain of the path}\label{sec:coldm-residence}

In this section, we show that the scaled coordinates $H_1,\dots,H_J$ at the time $\tau$ are close to independent standard Gaussian variables, and that, outside an event whose probability is smaller than any fixed power of $m^{-1}$, the path stays after time $T$ in a domain where the first coordinate carries a fraction of order $\theta$ of the squared norm.
We then define the endpoint measure, weighted by the indicator of an event and killed on leaving a domain, to which the entropy estimate of \cref{sec:scores} is applied, and bound its loss of mass, its moments, and the mass of the set outside which the cutoff function equals one.
We keep the notation \eqref{eq:coldm-tau}.

\subsection{Coordinates at time \texorpdfstring{$\tau$}{tau}}

\begin{lemma}[Gaussian approximation of the coordinates at time $\tau$]\label{cpm-lem:finite-seed}
Fix $\mathfrak a\in(0,1)$ and an integer $J\ge2$, and let
\[
g(m)=m^{-\mathfrak a/2}+m^{-3(1-\mathfrak a)/2}+m^{\mathfrak a-2}.
\]
There exist $C_J$ and $m_0$, depending only on $J$, $\mathfrak a$, $c_*$, and $C_*$, such that for $m\ge m_0$ the following holds.
There exist independent standard Gaussian variables $G^*_1,\dots,G^*_J$, which are functions of $g$ and $B$, such that
\[
\Big(\E\sum_{i=1}^J|H_i-G^*_i|^2\Big)^{1/2}\le C_Jg(m).
\]
Moreover, for $0<\ell_-<\ell_+$, the event
\begin{equation}\label{eq:coldm-event}
E=E_{\ell_-,\ell_+,J}=\big\{\ell_-\le|H_1|\le\ell_+,\ |H_i|\le\ell_+\ (2\le i\le J)\big\}
\end{equation}
satisfies, for every $0<\varepsilon_0<(\ell_+-\ell_-)/2$,
\[
\PP(E)\ge\PP\big(\ell_-+\varepsilon_0\le|G^*_1|\le\ell_+-\varepsilon_0,\ |G^*_i|\le\ell_+-\varepsilon_0\ (2\le i\le J)\big)-\frac{C_Jg(m)^2}{\varepsilon_0^2} .
\]
\end{lemma}

Note that $g(m)\to0$. A prescribed loss of probability can therefore be achieved with fixed $\ell_\pm$ and a finite threshold for $m$.
The approximation by a Gaussian vector is not a statement about the coordinates at the later times $t_m(u)$, where the amplitude $|Y|$ of the noise is random; at time $\tau$, this amplitude is still close to its mean.

\begin{proof}
We work with the Gaussian start, for which $H^G_i=\sqrt\theta\,Y^G_i(\tau)$, and then pass to the uniform start.
The proof has four steps.

\paragraph{Step 1: deterministic bounds on $[0,\tau]$.}
Note that $\tau\le c_0/a$ for $m\ge m_0$, since $a\tau\le C_*^3m^{\mathfrak a-2}$.
We claim that, for $0\le t\le\tau$,
\begin{equation}\label{eq:coldm-seed-means}
\sum_ih_i(t)^2\le C\big[Nf_\theta(t)+\theta^{-2}\big],\qquad N\bar h(t)\,h_i(t)\le CN,\qquad N\bar h(t)\ge c_1Nf_\theta(t).
\end{equation}
The third bound is the third part of \cref{lem:coldm-means}.
For the first, $h_1^2\le C\theta^{-2}$, and we use the coordinate bounds of \cref{cpm-lem:weighted-heat} with $C_0=1$, $C_1=0$.
If $t\le\theta^{-2}$, the sum of $(1+t)(1+a_it)^{-2}$ is at most $CN(1+t)^{-1/2}=CNf_\theta(t)$ by \cref{lem:coldm-indexed}, and the sum of $\min\{t,a_i^{-1}\}^2(N\theta^2)^{-2}$ is at most $C\sqrt t/(N\theta^4)\le C\theta^{-2}/(N\theta^3)$.
If $\theta^{-2}\le t\le\tau$, the three terms give at most $C\theta^{-2}Nt^{-3/2}$, $C\theta^{-4}t^{-3}N\sqrt t\le C\theta^{-2}Nt^{-3/2}$, and $C\sqrt\tau/(N\theta^4)=C\theta^{-2}m^{\mathfrak a/2}/(N\theta^3)\le C\theta^{-2}$; and $\theta^{-2}Nt^{-3/2}\le CNf_\theta(t)$ in this range.
For the second bound in \eqref{eq:coldm-seed-means}, if $t\le\theta^{-2}$ we have $N\bar h(t)\le CN(1+t)^{-1/2}$ and $h_i(t)\le C\sqrt{1+t}+Ct/(N\theta^2)$, whose product is at most $C[N+\sqrt t\,\theta^{-2}]\le C[N+\theta^{-3}]\le CN$; if $t\ge\theta^{-2}$, then $N\bar h(t)\le C[N\theta^{-2}t^{-3/2}+\theta^{-2}]\le C[N\theta+\theta^{-2}]$ and $h_i\le h_1\le C\theta^{-1}$, whose product is at most $CN$, because $N\theta^3\ge1$.

\paragraph{Step 2: the relative variance of the radial part.}
Let $A^G(t)=|Y^G(t)|^2=\ind\cdot Q(t)$, where $Q_i=(Y^G_i)^2$.
As in Step~1 of the proof of \cref{cpm-thm:radial-path}, and since $h(t)=e^{t\mathsf H}\ind$, we have $A^G(t)=\sum_ih_i(t)g_i^2+\sum_i\int_0^th_i(t-s)\,dM_i(s)$.
Since the two terms are uncorrelated and the martingales $M_i$ are orthogonal, we have
\begin{equation}\label{eq:coldm-var-identity}
\Var A^G(t)=2\sum_ih_i(t)^2+\frac8N\sum_i\int_0^th_i(t-s)^2\,\E\big[A^G(s)Y^G_i(s)^2\big]\,ds .
\end{equation}
By \eqref{eq:coldm-gaussian-mixed-moment} with $p=1$ and \eqref{eq:coldm-seed-means}, we have $\E[A^G(s)Y^G_i(s)^2]\le CN\bar h(s)h_i(s)\le CN$, and therefore, using $\int_0^\infty f_\theta\le5\theta^{-1}$, the second term is at most $C\int_0^t[Nf_\theta+\theta^{-2}]\le C[N\theta^{-1}+t\theta^{-2}]$.
We divide by $(N\bar h(t))^2\ge c_1(Nf_\theta(t))^2$.
For $t\le\theta^{-2}$, where $f_\theta(t)\ge c_1\theta$, the four resulting terms are at most $C(N\theta^3)^{-1}+C(N\theta^3)^{-2}$.
For $t=w\theta^{-2}$ with $1\le w\le m^{\mathfrak a}$, where $f_\theta(t)\ge c_1\theta w^{-3/2}$, they are at most $Cw^{3/2}(N\theta^3)^{-1}$, $Cw^3(N\theta^3)^{-1}$, $Cw^3(N\theta^3)^{-1}$, and $Cw^4(N\theta^3)^{-2}$.
Using $N\theta^3\ge m^3/C_*^3$, we conclude that
\begin{equation}\label{eq:coldm-relvar}
\varepsilon'_m=\sup_{0\le t\le\tau}\frac{\Var A^G(t)}{(N\bar h(t))^2}\le C\big[m^{3\mathfrak a-3}+m^{4\mathfrak a-6}\big]\le Cm^{-3(1-\mathfrak a)} .
\end{equation}

\paragraph{Step 3: coupling with a Gaussian process.}
On the same probability space, let
\[
\mathsf G_i(t)=e^{-2a_it}g_i+\sqrt{2/N}\int_0^te^{-2a_i(t-s)}\sqrt{N\bar h(s)}\,dB_i(s) .
\]
These are independent centered Gaussian variables with variances $h_i(t)$, by \eqref{eq:coldm-duhamel}.
Using the mild form $Y^G_i(t)=e^{-2a_it}g_i+\sqrt{2/N}\int_0^te^{-2a_i(t-s)}|Y^G(s)|\,dB_i(s)$, the Itô isometry, and $(\sqrt x-\sqrt y)^2\le(x-y)^2/y$, we obtain
\[
\E|Y^G_i(t)-\mathsf G_i(t)|^2=\frac2N\int_0^te^{-4a_i(t-s)}\E\big(|Y^G(s)|-\sqrt{N\bar h(s)}\big)^2ds\le\varepsilon'_m\,h_i(t) .
\]
Let $G^*_i=\mathsf G_i(\tau)/\sqrt{h_i(\tau)}$, which are independent standard Gaussian variables.
Then
\[
\E|H^G_i-G^*_i|^2\le2\theta\varepsilon'_mh_i(\tau)+2\big(\sqrt{\theta h_i(\tau)}-1\big)^2\le C\varepsilon'_m+2\big(\theta h_i(\tau)-1\big)^2 .
\]
From \cref{lem:coldm-means}, we have $|\theta h_1(\tau)-1|\le Cm^{-\mathfrak a/2}+e^{2\tau/(N\theta)}-1\le C[m^{-\mathfrak a/2}+m^{\mathfrak a-3}]$, and by \eqref{eq:coldm-ordering} and \cref{lem:coldm-indexed}, $\theta|h_1(\tau)-h_i(\tau)|\le4a_i\tau\,\theta h_1(\tau)\le C_Jm^{\mathfrak a-2}$ for $i\le J$.
Combining this with \eqref{eq:coldm-relvar}, we obtain $(\E\sum_{i\le J}|H^G_i-G^*_i|^2)^{1/2}\le C_J[m^{-3(1-\mathfrak a)/2}+m^{-\mathfrak a/2}+m^{\mathfrak a-2}]$.

\paragraph{Step 4: the uniform start.}
Recall from \cref{lem:coldm-gaussian-start} that $H^G=(|g|/\sqrt N)H$, with $|g|$ independent of $H$.
We obtain $\E|H^G-H|^2=\E(|g|/\sqrt N-1)^2\,\E|H|^2\le(2/N)\,\theta\sum_{i\le J}h_i(\tau)\le C_J/N$, where we used $(\sqrt x-1)^2\le(x-1)^2$ and $\Var|g|^2=2N$.
Since $N^{-1/2}\le C_*^{3/2}m^{-3/2}\le Cm^{-3(1-\mathfrak a)/2}$ by \cref{lem:coldm-indexed}, this proves the first claim.
For the second, if $|H_i-G^*_i|\le\varepsilon_0$ for all $i\le J$ and $G^*$ lies in the smaller rectangle, then $E$ holds; and $\PP(\max_i|H_i-G^*_i|>\varepsilon_0)\le C_Jg(m)^2/\varepsilon_0^2$ by Markov's inequality.
\end{proof}

\subsection{Residence of the path}

Fix $\mathfrak b\in(0,1/4)$, let $\chi=\mathfrak b\log(em)$ and $T=\chi/a$, and fix $J\ge2$ and $0<\ell_-<\ell_+$.
We write $|x_{\le J}|^2=\sum_{k\le J}x_k^2$ and let
\begin{equation}\label{eq:coldm-Cres}
C_{\mathrm{res}}=\frac4{3\ell_-^2}\Big[\Big(\frac{5\ell_+}4\Big)^2+(J-1)(\ell_++1)^2\Big].
\end{equation}

\begin{corollary}[Residence of the path]\label{cpm-cor:actual-residence}
For every $B_0>0$ there exist $C$ and $m_0$, depending only on $B_0$, $\ell_\pm$, $J$, $\mathfrak a$, $\mathfrak b$, $c_*$, $C_*$, and $K_0$, such that for $m\ge m_0$,
\[
\PP\Big(E\cap\Big\{\exists t\in[T,T_{\max}]:\ X_1(t)^2\notin\Big[\frac{\theta N}4,4\theta N\Big]\ \text{or}\ |X_{\le J}(t)|^2>C_{\mathrm{res}}\theta N\Big\}\Big)\le Cm^{-B_0} .
\]
The probability of $E$ intersected with the event that $X_1$ changes sign on $[\tau,T_{\max}]$ is also at most $Cm^{-B_0}$.
If $\PP(E)\ge c_1>0$, the same bounds hold for the law conditioned on $E$, with the right sides divided by $c_1$.
\end{corollary}

This is a statement about the path started from $\nu_N$ on the event $E$, which is measurable at time $\tau$. It does not concern other initial laws.

\begin{proof}
Throughout, $C$ denotes a constant depending only on the parameters listed in the statement and on the moment orders chosen below.
By \cref{cpm-thm:radial-path} with $\chi=\mathfrak b\log(em)$, the right sides of \eqref{cpm-eq:radial-path} are at most $C_pm^{-\vartheta}$, where $\vartheta>0$ does not depend on $p$.
Let $\mathcal G_1$ be the event that
\[
\sup_{T\le t\le T_{\max}}\big|\theta^2|Y(t)|^2-H_1^2\big|\le\frac{\ell_-^2}4\qquad\text{and}\qquad\sup_{\tau\le t\le T_{\max}}|\sqrt\theta\,Y_1(t)-H_1|\le\frac{\ell_-}4 .
\]
We have $\PP(\mathcal G_1^c)\le C_pm^{-2p\vartheta}$ by Markov's inequality. We fix the integer $p>2$ with $2p\vartheta\ge B_0$.
On $E\cap\mathcal G_1$, we have $|H_1|\ge\ell_-$, so that $\sqrt\theta Y_1(t)$ has the sign of $H_1$ and $|\sqrt\theta Y_1(t)|\in[3|H_1|/4,5|H_1|/4]$ for $t\in[\tau,T_{\max}]$, and $\theta^2|Y(t)|^2\in[H_1^2-\ell_-^2/4,H_1^2+\ell_-^2/4]$ for $t\in[T,T_{\max}]$.
For these $t$, we find
\[
\frac{X_1(t)^2}{\theta N}=\frac{\theta Y_1(t)^2}{\theta^2|Y(t)|^2}\in\Big[\frac9{16}\cdot\frac{H_1^2}{H_1^2+\ell_-^2/4},\ \frac{25}{16}\cdot\frac{H_1^2}{H_1^2-\ell_-^2/4}\Big]\subset\Big[\frac14,4\Big] .
\]
It remains to bound the coordinates $2\le i\le J$.

\paragraph{The coordinates at time $T$.}
For $2\le i\le J$, the mild form of \eqref{mc-eq:lift} gives $\sqrt\theta Y_i(T)-e^{-2a_i(T-\tau)}H_i=\sqrt{2\theta/N}\int_\tau^Te^{-2a_i(T-s)}|Y(s)|\,dB_i(s)$.
By the Burkholder--Davis--Gundy inequality and \cref{cpm-prop:all-moments}, its $L^{2p}$ norm squared is at most $C_p\theta\int_\tau^Te^{-4a_i(T-s)}\bar h(s)\,ds$.
We split at $s=c_0/a$.
For $s\le c_0/a$, the exponential is at most $Ce^{-4a_iT}$ since $a_i\le C_Ja$, and $2\theta\int_\tau^{c_0/a}\bar h=\theta(h_1(c_0/a)-h_1(\tau))\le C[m^{-\mathfrak a/2}+m^{-1}]$ by \cref{lem:coldm-means}.
For $s\ge c_0/a$, we have $\bar h(s)\le C(N\theta^2)^{-1}$, and the integral is at most $C(N\theta a_i)^{-1}\le C/m$.
We conclude that
\[
\big\|\sqrt\theta Y_i(T)-e^{-2a_i(T-\tau)}H_i\big\|_{2p}^2\le C_p\big[m^{-\mathfrak a/2}e^{-4a_iT}+m^{-1}\big],
\]
and the event $\mathcal G_2$ that $|\sqrt\theta Y_i(T)-e^{-2a_i(T-\tau)}H_i|\le1/2$ for all $2\le i\le J$ satisfies $\PP(\mathcal G_2^c)\le Cm^{-B_0}$, after increasing $p$.
On $E\cap\mathcal G_2$, we have $|\sqrt\theta Y_i(T)|\le\ell_++1/2$.

\paragraph{The coordinates after time $T$.}
Let $T_{\mathrm{amp}}=\inf\{s\ge T:\theta^2|Y(s)|^2>2\ell_+^2\}$, with $T_{\mathrm{amp}}=T$ if $\theta^2|Y(T)|^2>2\ell_+^2$.
For $i\ge2$ and $t\ge T$, define the process with stopped amplitude
\begin{equation}\label{eq:coldm-stopped}
\widetilde Y_i(t)=e^{-2a_i(t-T)}Y_i(T)+M_i(t),\qquad M_i(t)=\sqrt{\frac2N}\int_T^te^{-2a_i(t-s)}|Y(s)|\ind_{\{s<T_{\mathrm{amp}}\}}\,dB_i(s).
\end{equation}
This process is used only for estimates.
On $E\cap\mathcal G_1$, we have $\theta^2|Y|^2\le\ell_+^2+\ell_-^2/4<2\ell_+^2$ on $[T,T_{\max}]$. Then $T_{\mathrm{amp}}>T_{\max}$ and $\widetilde Y_i=Y_i$ on $[T,T_{\max}]$.
The integrand of $\sqrt\theta M_i$ is bounded by $2\ell_+(N\theta)^{-1/2}$.
In the time variable $v=at$, the process $\sqrt\theta M_i(v/a)$ has the form $\int e^{-2(a_i/a)(v-r)}\phi(r)\,dB'(r)$ for a Brownian motion $B'$ and an adapted $\phi$ with $|\phi|\le2\ell_+m^{-1/2}$.
Using the Burkholder--Davis--Gundy inequality, we bound its $L^{2p}$ norm at fixed times by $C_pm^{-1/2}$.
For increments of length $h'\le1$, we write the increment as $(e^{-2(a_i/a)h'}-1)$ times the old value plus the integral over the new interval, which yields the bound $C_pm^{-1/2}(h'+h'^{1/2})\le C_pm^{-1/2}h'^{1/4}$.
Applying \cref{cpm-lem:dyadic-maximal} on an interval of length at most $K_0\log(em)$, we obtain $\|\sup_{[T,T_{\max}]}\sqrt\theta|M_i|\|_{2p}\le C_p(\log(em))^{1/(2p)}m^{-1/2}$.
Let $\mathcal G_3$ be the event that $\sup_{[T,T_{\max}]}\sqrt\theta|M_i|\le1/2$ for $2\le i\le J$; then $\PP(\mathcal G_3^c)\le Cm^{-B_0}$ after increasing $p$.

\paragraph{Conclusion.}
Let $\mathcal G=\mathcal G_1\cap\mathcal G_2\cap\mathcal G_3$, so that $\PP(\mathcal G^c)\le Cm^{-B_0}$.
On $E\cap\mathcal G$, for $t\in[T,T_{\max}]$ and $2\le i\le J$, we have $|\sqrt\theta Y_i(t)|\le|\sqrt\theta Y_i(T)|+\sqrt\theta|M_i(t)|\le\ell_++1$, and therefore
\[
\frac{|X_{\le J}(t)|^2}{\theta N}=\sum_{i\le J}\frac{\theta Y_i(t)^2}{\theta^2|Y(t)|^2}\le\frac{(5\ell_+/4)^2+(J-1)(\ell_++1)^2}{3\ell_-^2/4}=C_{\mathrm{res}} .
\]
This proves the first claim. We have already proved that $X_1$, which has the sign of $Y_1$, does not change sign on $[\tau,T_{\max}]$ on $E\cap\mathcal G_1$.
\end{proof}

\subsection{The endpoint measure weighted by \texorpdfstring{$\ind_E$}{1\_E} and killed on leaving \texorpdfstring{$D$}{D}}

We now define the endpoint subprobability measure to which \cref{cce-thm:consumer} is applied.
Fix $L_0,L_1,L$ with $C_{\mathrm{res}}<L_0<L_1<L$, and let
\[
D=\{x\in S_N:|x_{\le J}|^2<L\theta N\},\qquad T_{\mathrm{exit}}=\inf\{t\ge T:X(t)\notin D\},
\]
with $T_{\mathrm{exit}}=T$ if $X(T)\notin D$.
For $t\ge T$, let
\begin{equation}\label{eq:coldm-sigma}
\sigma_t(A)=\PP\big(E,\ T_{\mathrm{exit}}>t,\ X(t)\in A\big).
\end{equation}
This is the endpoint subprobability measure \eqref{eq:score-sigma} of \cref{sec:score-setting}, weighted by $\Psi=\ind_E$ and killed on leaving $D$.
It is dominated by the time-$t$ law: $\sigma_t\le\rho_t$ as measures.
The weight and the killing change the mass of the measure, not the sample paths.
We also use the weighted ratio of the remaining coordinates to the first ones,
\[
\xi(x)=\frac{a_{J+1}\sum_{i>J}x_i^2/a_i}{|x_{\le J}|^2},
\]
with $\xi(x)=0$ when $|x_{\le J}|=0$, as in \eqref{mc-eq:te2}. We write $\alpha_J=a_{J+1}/a$.

\begin{corollary}[Moments, survival, and the mass where the cutoff may differ from one]\label{cpm-cor:killed-collars}
For every $p\ge1$ and $B_0>0$ there exist $C$ and $m_0$, depending only on $p$, $B_0$, $\ell_\pm$, $J$, $L$, $\mathfrak a$, $\mathfrak b$, $c_*$, $C_*$, and $K_0$, such that the following hold for $m\ge m_0$ and $t\in[T,T_{\max}]$.
\begin{enumerate}
\item The killing loss satisfies
\begin{equation}\label{cpm-eq:killing-loss}
\PP(E,\ T_{\mathrm{exit}}\le T_{\max})\le Cm^{-B_0}.
\end{equation}
\item For $2\le j\le J$,
\begin{equation}\label{cpm-eq:killed-head-moments}
\Big(\int|x_j|^{2p}\,d\sigma_t\Big)^{1/p}\le C\big[\theta Ne^{-4a_j(t-T)}+a_j^{-1}\big]+C\theta Nm^{-B_0/p} .
\end{equation}
If $B_0\ge p$, the last term is at most $Ca_j^{-1}$.
\item For $0<\delta\le1$,
\begin{equation}\label{cpm-eq:endpoint-cone}
\sigma_t\{\xi>\delta/2\}\le Cm^{-B_0}+C\delta^{-p}\big[e^{-2\alpha_J\chi}+m^{-1}\big]^p .
\end{equation}
\item Let $0<s<1/4$, let $0<\delta\le1$, and let
\[
\mathcal C=\{x_1^2<s\theta N\}\cup\{|x_{\le J}|^2>L_0\theta N\}\cup\{\xi>\delta/2\}.
\]
Then $\sigma_t(\mathcal C)\le Cm^{-B_0}+\sigma_t\{\xi>\delta/2\}$, and for every measurable $\varphi:S_N\to[0,1]$ that equals one outside $\mathcal C$,
\[
\int\varphi\,d\sigma_t\ge\PP(E)-Cm^{-B_0}-\sigma_t\{\xi>\delta/2\} .
\]
\end{enumerate}
\end{corollary}

In the third part, the bound concerns each fixed time $t$. It does not state that the path stays in $\{\xi\le\delta/2\}$.
If $\alpha_J\ge\alpha_*>0$ and $\delta=m^{-\zeta}$ with $0<\zeta<\min\{1,2\alpha_*\mathfrak b\}$, the second term in \eqref{cpm-eq:endpoint-cone} is at most $Cm^{-p\min\{2\alpha_*\mathfrak b-\zeta,1-\zeta\}}$, which is smaller than any prescribed power of $m^{-1}$ once $p$ is large.
For example, if $\alpha_J\ge6$ and $\mathfrak b=\zeta=1/100$, then the exponent is $p\min\{11/100,99/100\}$, and with $p=200$ we obtain $m^{-22}$.

\begin{proof}
Let $\mathcal G$ be the event of the proof of \cref{cpm-cor:actual-residence}, for the exponent $B_0$. Recall that $\PP(\mathcal G^c)\le Cm^{-B_0}$.
On $E\cap\mathcal G$, the path satisfies $|X_{\le J}|^2\le C_{\mathrm{res}}\theta N<L\theta N$ on $[T,T_{\max}]$. Then $T_{\mathrm{exit}}>T_{\max}$, and this proves the first part.
We keep the definition of $\sigma_t$, and use the event $\mathcal G$ only to split integrals.

For the second part, let $2\le j\le J$.
On $E\cap\mathcal G$, we have $\theta^2|Y(t)|^2\ge3\ell_-^2/4$ and $Y_j=\widetilde Y_j$. Then $X_j(t)^2=NY_j(t)^2/|Y(t)|^2\le(4N\theta^2/(3\ell_-^2))\widetilde Y_j(t)^2$.
On $E\setminus\mathcal G$, the measure $\sigma_t$ only sees the event $\{T_{\mathrm{exit}}>t\}$, on which $X_j(t)^2\le|X_{\le J}(t)|^2<L\theta N$.
We obtain
\[
\int|x_j|^{2p}\,d\sigma_t\le\Big(\frac{4N\theta^2}{3\ell_-^2}\Big)^p\E|\widetilde Y_j(t)|^{2p}+(L\theta N)^p\,\PP(\mathcal G^c).
\]
By \eqref{eq:coldm-stopped}, the Burkholder--Davis--Gundy inequality with the bounded integrand, and \cref{cpm-prop:all-moments},
\begin{equation}\label{cpm-eq:stopped-ou-moments}
\|M_i(t)^2\|_p\le\frac{C_p\ell_+^2}{N\theta^2a_i},\qquad
\|\widetilde Y_i(t)^2\|_p\le C_p\Big[e^{-4a_i(t-T)}h_i(T)+\frac1{N\theta^2a_i}\Big]\qquad(i\ge2),
\end{equation}
and $h_j(T)\le h_1(T)\le C\theta^{-1}$.
Taking the power $1/p$ proves \eqref{cpm-eq:killed-head-moments}.
If $B_0\ge p$, then $\theta Nm^{-B_0/p}\le\theta N/m=a^{-1}\le C_Ja_j^{-1}$.

For the third part, the normalization cancels in $\xi$:
\[
\xi(X(t))=\frac{a_{J+1}\sum_{i>J}Y_i(t)^2/a_i}{\sum_{i\le J}Y_i(t)^2}.
\]
On $E\cap\mathcal G$, the denominator is at least $Y_1(t)^2\ge9\ell_-^2/(16\theta)$, and $Y_i=\widetilde Y_i$ for all $i\ge2$.
By Minkowski's inequality and \eqref{cpm-eq:stopped-ou-moments},
\[
\Big\|a_{J+1}\theta\sum_{i>J}\frac{\widetilde Y_i(t)^2}{a_i}\Big\|_p\le C_pa_{J+1}\theta\sum_{i>J}\frac1{a_i}\Big[e^{-4a_i(t-T)}h_i(T)+\frac1{N\theta^2a_i}\Big].
\]
Using \cref{lem:coldm-means} and $T\ge c_0/a$, we have $h_i(T)\le C[\theta^{-1}e^{-2a_iT}+(N\theta^2a_i)^{-1}]$.
The terms with $(N\theta^2a_i)^{-1}$ contribute at most $C(a_{J+1}/(N\theta))\sum_{i\ge2}a_i^{-2}\le C\alpha_J/m$, by \cref{lem:coldm-indexed}.
For the terms with $e^{-2a_iT}$, the indices with $a_{J+1}\le a_i\le2a_{J+1}$ number at most $(2C_*/c_*)^{3/2}J$, by \eqref{mc-eq:indexed-geometry}, and each contributes at most $e^{-2a_{J+1}T}$.
For the indices with $a_i>2a_{J+1}$, we have $e^{-2a_iT}\le e^{-2a_{J+1}T}e^{-a_iT}$, and $a_{J+1}\sum_{i\ge2}e^{-a_iT}/a_i\le CNa_{J+1}T^{-1/2}\le C_J$, by the fourth sum in \cref{lem:coldm-indexed} and $T\ge1/a$.
Using $a_{J+1}\le C_Ja$, we have
\[
\Big\|a_{J+1}\theta\sum_{i>J}\frac{\widetilde Y_i(t)^2}{a_i}\Big\|_p\le C\big[e^{-2\alpha_J\chi}+m^{-1}\big],
\]
where we used $a_{J+1}T=\alpha_J\chi$.
Markov's inequality on $E\cap\mathcal G$ and the bound on $\PP(\mathcal G^c)$ give \eqref{cpm-eq:endpoint-cone}.

For the fourth part, on $E\cap\mathcal G$ we have $x_1^2\ge\theta N/4>s\theta N$ and $|x_{\le J}|^2\le C_{\mathrm{res}}\theta N<L_0\theta N$ at time $t$, by \cref{cpm-cor:actual-residence}.
It follows that $\sigma_t(\mathcal C)\le\PP(E\setminus\mathcal G)+\sigma_t\{\xi>\delta/2\}$.
Finally, $\int\varphi\,d\sigma_t\ge\sigma_t(S_N)-\sigma_t(\mathcal C)$ and $\sigma_t(S_N)\ge\PP(E)-\PP(E,T_{\mathrm{exit}}\le T_{\max})$.
\end{proof}

\section{The limit of finitely many coordinates}\label{sec:coldm-weak}\label{mc-subsec:seed-means}\label{mc-subsec:weak-seeds}

In this section, we identify the limit in distribution of finitely many standardized coordinates at the times $t_m(u)$, and we deduce the lower bound on the distance.
For the rest of this section, we fix the following choices of the parameters of \cref{sec:coldm-path,sec:coldm-residence}:
\begin{equation}\label{mc-eq:weak-profile-prefix}
\begin{gathered}
K_0=1,\qquad\mathfrak a=\frac1{10},\qquad\mathfrak b=\frac1{100},\\
\tau=\frac{m^{1/10}}{\theta^2},\qquad\chi=\frac{\log(em)}{100},\qquad T=\frac\chi a,\qquad
H_i=\sqrt\theta\,Y_i(\tau) .
\end{gathered}
\end{equation}
For a fixed $u\in\R$, the time $t_m(u)$ of \eqref{mc-eq:cp2} lies in $[T+1/a,T_{\max}]$ for $m\ge m_0(u)$, because $at_m(u)=\log(2m)/4+u$.
For $J\ge2$, we write $\mathbf z(x)=(\sqrt{2a_2}\,x_2,\dots,\sqrt{2a_J}\,x_J)\in\R^{J-1}$ for the standardized coordinates, as in \eqref{mc-eq:hv2}, and we let
\begin{equation}\label{mc-eq:cp10}
\mu_u=\Law\big(G_2+e^{-2u}C,\,G_3,\dots,G_J\big),
\end{equation}
where $G_2,\dots,G_J$ are independent standard Gaussian variables and $C$ is an independent standard Cauchy variable.

\begin{theorem}[The limit of finitely many coordinates and the lower bound]\label{mesocold-thm:weak-profile}
Let $a^{(n)}$ be as in \cref{ccf-thm:full-profile}.
For every fixed $u\in\R$ and $J\ge2$, the law of $\mathbf z(X(t_{m_n}(u)))$, where $X$ is the diffusion for $a^{(n)}$ started from $\nu_{N_n}$, converges weakly to $\mu_u$.
Moreover, for every compact interval $I\subset\R$,
\[
\sup_{u\in I}\big(\cV(u)-D_n(t_{m_n}(u))\big)_+\longrightarrow0 .
\]
\end{theorem}

We describe the proof.
For $2\le i\le J$, the mild form of \eqref{mc-eq:lift} on $[\tau,t]$ splits $Y_i(t)$ into the inherited part $e^{-2a_i(t-\tau)}Y_i(\tau)$, the noise on $[\tau,T]$, and the noise on $[T,t]$.
After normalization by $|Y(t)|$, the inherited part of the second coordinate is $e^{-2u}H_2/|H_1|$, up to a vanishing error, and the inherited parts of the other coordinates vanish because $a_i\ge(1+\varepsilon_*)a$.
The noise on $[\tau,T]$ is negligible.
On $[T,t]$, we replace the amplitude $\theta|Y(s)|$ of the noise by the variable $|H_1|$, which is measurable at time $\tau$; after division by $\theta|Y(t)|\approx|H_1|$, this noise becomes a centered Gaussian variable independent of $(H_1,\dots,H_J)$.
No Gaussian property of a stochastic integral with random amplitude is used.
We do not claim that $H_2/|H_1|$ has a Cauchy law for finite $N$. It converges in distribution to the ratio of two independent standard Gaussian variables, which is standard Cauchy \cite[Section~1, p.~193]{Marsaglia1965}.

\begin{proof}
We fix $u$ and $J$, drop the index $n$, and write $t=t_m(u)$.
Throughout, $C$ denotes a constant depending only on $u$, $J$, $c_*$, $C_*$, and $\varepsilon_*$, and $\alpha_i=a_i/a$, so that $1\le\alpha_i\le C$ for $i\le J$ and $\alpha_i\ge1+\varepsilon_*$ for $3\le i\le J$.

\paragraph{Step 1: decomposition.}
For $2\le i\le J$, we have $\sqrt{2a_i}X_i(t)=\sqrt{2a_iN}\,\theta Y_i(t)/(\theta|Y(t)|)$, and the mild form of \eqref{mc-eq:lift} gives $\sqrt{2a_iN}\,\theta Y_i(t)=I_i+Q_i+R_i$, where
\begin{gather*}
I_i=\sqrt{2a_iN\theta}\,e^{-2a_i(t-\tau)}H_i,\\
Q_i=\sqrt{4a_i}\int_\tau^Te^{-2a_i(t-s)}\theta|Y(s)|\,dB_i(s),\qquad
R_i=\sqrt{4a_i}\int_T^te^{-2a_i(t-s)}\theta|Y(s)|\,dB_i(s).
\end{gather*}

\paragraph{Step 2: the inherited part.}
Since $2a_iN\theta=2\alpha_im$ and $e^{-2a_it}=(2m)^{-\alpha_i/2}e^{-2\alpha_iu}$, we have
\[
I_i=\sqrt{\alpha_i}\,(2m)^{(1-\alpha_i)/2}e^{-2\alpha_iu}e^{2a_i\tau}H_i .
\]
Here $a_i\tau\le C_*^3\alpha_im^{\mathfrak a-2}\to0$.
For $i=2$, we have $\alpha_2=1$ and $I_2=e^{-2u}e^{2a\tau}H_2$.
For $3\le i\le J$, the coefficient is at most $C(2m)^{-\varepsilon_*/2}\to0$.
By \cref{cpm-lem:finite-seed}, $(H_1,\dots,H_J)$ converges in distribution to a standard Gaussian vector. This sequence is tight, and $I_2-e^{-2u}H_2\to0$ and $I_i\to0$ ($i\ge3$) in probability.

\paragraph{Step 3: the noise on $[\tau,T]$.}
Using the Itô isometry and $\E|Y(s)|^2=N\bar h(s)$, we have
\[
\E Q_i^2=4a_i\theta^2e^{-4a_it}\int_\tau^Te^{4a_is}N\bar h(s)\,ds\le Cm^{1-\alpha_i}\,\theta\int_\tau^Te^{4a_is}\bar h(s)\,ds,
\]
where we used $4a_i\theta^2Ne^{-4a_it}=4\alpha_i\theta m(2m)^{-\alpha_i}e^{-4\alpha_iu}$.
We split the integral at $s=c_0/a$.
For $s\le c_0/a$, we have $e^{4a_is}\le C$ and, by \cref{lem:coldm-means}, $\bar h\le U/2+C(N\theta^2)^{-1}$ and $\theta\int_\tau^\infty U\le C\theta^{-1}\tau^{-1/2}=Cm^{-\mathfrak a/2}$; also $\theta\cdot(N\theta^2)^{-1}c_0/a\le C/m$.
For $c_0/a\le s\le T$, we have $\bar h(s)\le C(N\theta^2)^{-1}$ and $\theta\int^Te^{4a_is}(N\theta^2)^{-1}ds\le Ce^{4a_iT}/(N\theta a_i)\le Cm^{-1}e^{4\alpha_i\chi}$.
Since $\alpha_i\ge1$ and $e^{4\alpha_i\chi}=(em)^{\alpha_i/25}$, we obtain
\[
\E Q_i^2\le C\big[m^{-\mathfrak a/2}+m^{-1}+m^{-\alpha_i}(em)^{\alpha_i/25}\big]\longrightarrow0 .
\]

\paragraph{Step 4: the noise on $[T,t]$.}
The variable $|H_1|$ is measurable at time $\tau<T$; in particular, the process $s\mapsto|H_1|\ind_{\{s\ge T\}}$ is predictable.
Let
\[
\mathsf N_i=\sqrt{4a_i}\int_T^te^{-2a_i(t-s)}\,dB_i(s)\qquad(2\le i\le J).
\]
The variables $\mathsf N_i$ are independent centered Gaussian variables with variances $1-e^{-4a_i(t-T)}$, and they are independent of the $\sigma$-algebra of time $T$, which contains $(H_1,\dots,H_J)$.
Their variances tend to one, because $a_i(t-T)\ge\log(2m)/4-\log(em)/100+u\to\infty$.
By the Itô isometry and \cref{mesocold-prop:late-radial},
\begin{align*}
\E\big(R_i-|H_1|\mathsf N_i\big)^2&=4a_i\int_T^te^{-4a_i(t-s)}\E\big(\theta|Y(s)|-|H_1|\big)^2ds\\
&\le\sup_{T\le s\le T_{\max}}\E\big(\theta|Y(s)|-|H_1|\big)^2\longrightarrow0 .
\end{align*}

\paragraph{Step 5: the limit.}
Let $\Phi_u(\mathsf h,\mathsf n)=(e^{-2u}\mathsf h_2/|\mathsf h_1|+\mathsf n_2,\mathsf n_3,\dots,\mathsf n_J)$ for $\mathsf h\in\R^J$ with $\mathsf h_1\ne0$ and $\mathsf n\in\R^{J-1}$, and let $\mathsf N=(\mathsf N_2,\dots,\mathsf N_J)$.
Fix $\ell\in(0,1)$, and consider the event $\mathcal E_\ell=\{|H_1|\ge\ell,\ |\theta|Y(t)|-|H_1||\le\ell/2\}$, on which $\theta|Y(t)|\ge\ell/2$.
On $\mathcal E_\ell$, Steps~1--4 give, for the coordinate with index $i$,
\begin{align*}
\big(\mathbf z(X(t))-\Phi_u(H,\mathsf N)\big)_i={}&\frac{(I_i-\ind_{\{i=2\}}e^{-2u}H_2)+Q_i+(R_i-|H_1|\mathsf N_i)}{\theta|Y(t)|}\\
&+\Big(\frac{|H_1|}{\theta|Y(t)|}-1\Big)\frac{\ind_{\{i=2\}}e^{-2u}H_2+|H_1|\mathsf N_i}{|H_1|},
\end{align*}
and every term tends to zero in probability, because $\theta|Y(t)|\ge\ell/2$ and $||H_1|/(\theta|Y(t)|)-1|\le2\ell^{-1}|\theta|Y(t)|-|H_1||$.
Then $\PP(|\theta|Y(t)|-|H_1||>\ell/2)\to0$ by \cref{mesocold-prop:late-radial}.
We conclude that, for every $\varepsilon>0$,
\[
\limsup\PP\big(|\mathbf z(X(t))-\Phi_u(H,\mathsf N)|>\varepsilon\big)\le\limsup\PP(|H_1|<\ell)=\PP(|G_1|<\ell),
\]
where $G_1$ is standard Gaussian, and letting $\ell\to0$ shows that $\mathbf z(X(t))-\Phi_u(H,\mathsf N)\to0$ in probability.
The vectors $H$ and $\mathsf N$ are independent, $H$ converges in distribution to a standard Gaussian vector $(G_1',\dots,G_J')$ by \cref{cpm-lem:finite-seed}, and $\mathsf N$ converges in distribution to a standard Gaussian vector $(G_2,\dots,G_J)$.
The map $\Phi_u$ is continuous on $\{\mathsf h_1\ne0\}$, which has full measure for the limit, and the continuous mapping theorem implies that $\Phi_u(H,\mathsf N)\Rightarrow\Phi_u(G',G)$.
The ratio $G_2'/|G_1'|$ has the law of $G_2'/G_1'$, the standard Cauchy law, because $G_2'$ is symmetric and independent of $|G_1'|$; it is also independent of $(G_2,\dots,G_J)$.
We conclude that $\Phi_u(G',G)$ has law $\mu_u$, and Slutsky's lemma proves the first claim.

\paragraph{Step 6: the lower bound.}
Let $\varphi:\R\to[0,1]$ be continuous.
By \cref{mesocold-prop:stationary-graph}, the law of $\sqrt{2a}\,x_2$ under $\pi$ converges in total variation to the standard Gaussian law.
Its hypotheses hold with constants depending only on $c_*$ and $C_*$, by \cref{lem:coldm-indexed}: $a_N\le C_*$, $a_3\le2^{2/3}(C_*/c_*)a$, and $a^2\sum_{i=2}^Na_i^{-2}\le C$.
By the first claim with $J=2$, and the second part of \cref{lem:model-tv},
\[
\liminf D(t)\ge\lim\Big|\E\varphi\big(\sqrt{2a}\,X_2(t)\big)-\E_\pi\varphi\big(\sqrt{2a}\,x_2\big)\Big|=\big|\E\varphi(G+e^{-2u}C)-\E\varphi(G)\big| .
\]
The two limiting laws have continuous densities, and the supremum of the right side over continuous $\varphi$ with values in $[0,1]$ is their total variation distance $\cV(u)$, by the first part of \cref{lem:model-tv} and the density of continuous functions in $L^1(\R)$.
This proves $\liminf D(t_m(u))\ge\cV(u)$ for each $u$.

For the uniformity, fix $\delta>0$ and a mesh $u_0<\dots<u_k$ with $I\subset[u_0,u_k]$ and $\cV(u_j)-\cV(u_{j+1})\le\delta$, which exists because $\cV$ is uniformly continuous on $[u_0,u_k]$ (\cref{cot-profile}).
Since $D$ is nonincreasing, for $u\in[u_j,u_{j+1}]$ we have $D(t_m(u))\ge D(t_m(u_{j+1}))$, and therefore
\[
\cV(u)-D(t_m(u))\le\delta+\max_{0\le j\le k}\big(\cV(u_j)-D(t_m(u_j))\big).
\]
The maximum over the finite mesh has nonpositive limit superior, and $\delta$ is arbitrary.
\end{proof}

\section{Density moment bounds for \texorpdfstring{$t\ge\theta^{-2}$}{t >= theta to the power -2}}\label{sec:coldm-renyi}\label{mc-renyi-section}

In this section, we bound all moments of the density of the time-$t$ law with respect to the Gibbs measure, for $t\ge\theta^{-2}$.
The bound $e^{O(N\theta^3)}=e^{O(m^3)}$ is far from one. It is used in \cref{sec:coldm-entropy} only as the initial value of a conditional relative entropy that then decays.
The proof is an application of \cref{thm:dens-main}, after the quadratic potential is shifted so that it has the form considered in \cref{sec:density}.

\begin{theorem}[Density moment bounds for $t\ge\theta^{-2}$]\label{mc-renyi-thm}
Suppose that $a$ satisfies the indexed bounds \eqref{mc-eq:indexed-geometry} and that $0<\theta\le1/2$.
For every $p>1$ there exist $C_p$ and $m_0$, depending only on $p$, $c_*$, and $C_*$, such that if $m\ge m_0$, then for every $t\ge\theta^{-2}$,
\begin{equation}\label{mc-eq:mr2}
\log\int_{S_N}\Big(\frac{d\rho_t}{d\pi}\Big)^p\,d\pi\le C_pN\theta^3,\qquad \KL(\rho_t\Vert\pi)\le C_2N\theta^3 .
\end{equation}
\end{theorem}

\begin{proof}
Let $\lambda_+$ be the eigenvalue of \cref{lem:coldm-projected}, and let $r_i=a_i+\lambda_+/4$.
The secular equation $(2/N)\sum_i(4a_i+\lambda_+)^{-1}=1$ says that $\sum_i(2r_i)^{-1}=N$, that is, $r=(r_1,\dots,r_N)$ satisfies \eqref{eq:dens-trace}.
On $S_N$, we have $\sum_ir_ix_i^2=F(x)+\lambda_+N/4$, so that the generator, the semigroup, and the Gibbs measure of \eqref{eq:dens-dynamics} are $L$, $P_t$, and $\pi$.
Let $S=\theta^{-2}$.
We verify the hypotheses \textup{(H1)}--\textup{(H5)} of \cref{def:dens-hyp} on $[0,S]$, with a constant $C_{\mathrm H}$ depending only on $c_*$ and $C_*$.
Then \cref{thm:dens-main} yields $\log\int(d\rho_S/d\pi)^pd\pi\le CN(1+S)^{-3/2}\le CN\theta^3$, the monotonicity of the $p$-th moment in $t$, and the bound on the relative entropy with $p=2$.
Throughout, $C$ denotes a constant depending only on $c_*$ and $C_*$.

\paragraph{\textup{(H1)} and \textup{(H4)}.}
We have $\lambda_+\le2a/m$ by \cref{lem:coldm-projected}. Then $\max_ir_i\le C_*+1$ and $\lambda_+S\le2/(N\theta^3)\le2C_*^3/m^3$.
Also $N(1+S)^{-3/2}\ge2^{-3/2}N\theta^3\ge2^{-3/2}m^3/C_*^3\ge1$ for large $m$.
For \textup{(H4)}, the indices $i=1,2,3$ satisfy $r_iS\le(a_3+\lambda_+/4)\theta^{-2}\le C(a/\theta^2)+C/m^3\le C$, by \cref{lem:coldm-indexed}.

\paragraph{\textup{(H3)}.}
For $i\ge2$, we have $r_i\ge a_i\ge c_*((i-1)/N)^{2/3}$, and \cref{lem:dens-count} applies with $k_0=1$ and gives $\sum_i(1+r_it)^{-2}\le1+CN(1+t)^{-3/2}$; the term $1$ is at most $N(1+t)^{-3/2}$ for $t\le S$, by \textup{(H1)}.

\paragraph{\textup{(H2)}.}
The heat vector of \cref{sec:density} for the half-precisions $r$ is $e^{t(\mathsf H-\lambda_+I)}\ind=e^{-\lambda_+t}h(t)$, since $-4\diag(r)+(2/N)\ind\ind^\T=\mathsf H-\lambda_+I$.
For $t\le S$, we have $e^{-\lambda_+t}\in[e^{-1},1]$, and it suffices to prove the bounds of \textup{(H2)} for $\bar h$ and $h_i$.
From the fifth part of \cref{lem:coldm-means}, we have $C^{-1}(1+t)^{-1/2}\le\bar h(t)\le C[(1+t)^{-1/2}+(N\theta^2)^{-1}]$, and $(N\theta^2)^{-1}\le(1+t)^{-1/2}$ for $t\le S$ because $N\theta^3\ge2$.
This proves the bounds on $\bar h$, and the following bounds hold for $t\le S$:
\begin{equation}\label{mc-eq:mr1}
C^{-1}(1+t)^{-1/2}\le U(t)\le C(1+t)^{-1/2},\qquad C^{-1}(1+t)^{-1/2}\le\bar h(t)\le C(1+t)^{-1/2}.
\end{equation}
Since $\lambda_+t\le1$, we have $1+a_it\le1+r_it\le(5/4)(1+a_it)$, and we may replace $r_i$ by $a_i$ in the bounds on $h_i$.
For the upper bound with $i\ge2$, the first case of \cref{cpm-lem:weighted-heat} (with $C_0=1$, $C_1=0$) gives $h_i(t)\le C[\sqrt{1+t}/(1+a_it)+\min\{t,a_i^{-1}\}/(N\theta^2)]$, and $\min\{t,a_i^{-1}\}\le2(1+t)/(1+a_it)$ and $\sqrt{1+t}\le2/\theta$ bound the second term by the first.
For $i=1$, we have $h_1(t)=1+2\int_0^t\bar h\le C\sqrt{1+t}$, by \eqref{mc-eq:mr1}.
For the lower bound, let $\ell_i=\min\{t,(4a_i)^{-1}\}$, with $\ell_1=t$; by \eqref{eq:coldm-duhamel} and \eqref{mc-eq:mr1},
\[
h_i(t)\ge e^{-4a_it}+2\int_{t-\ell_i}^te^{-4a_i(t-s)}\bar h(s)\,ds\ge e^{-4a_it}+\frac{2\ell_i}{Ce}(1+t)^{-1/2}.
\]
If $a_it\le1/4$, the right side is at least $c_1\sqrt{1+t}$; otherwise it is at least $c_1/(a_i\sqrt{1+t})\ge c_1'\sqrt{1+t}/(1+a_it)$, since $a_i(1+t)\le(4C_*+1)a_it$ when $a_it\ge1/4$.
Together, we obtain
\begin{equation}\label{mc-eq:mr3}
C^{-1}\frac{\sqrt{1+t}}{1+r_it}\le e^{-\lambda_+t}h_i(t)\le C\frac{\sqrt{1+t}}{1+r_it}\qquad(0\le t\le S,\ 1\le i\le N).
\end{equation}

\paragraph{\textup{(H5)}.}
Let $v_i(t)$ be the normalized variances of \eqref{eq:dens-heat} for the half-precisions $r$, and $\mu_t=\mu_{v(t)}$ the Bingham comparison law, whose half-precisions are $k_i(t)=(2v_i(t))^{-1}$.
By \textup{(H2)} and the first part of \cref{lem:dens-coefficients}, there exists $C_3\ge1$, depending only on $c_*$ and $C_*$, with $C_3^{-1}(1+t)/(1+r_it)\le v_i(t)\le C_3(1+t)/(1+r_it)$.
In particular, $\max_iv_i(t)\le C_3(1+t)$ and $k_{\min}(t)\ge(2C_3(1+t))^{-1}$, and every index with $r_iS\le1$ satisfies $v_i(t)\ge(1+t)/(2C_3)$, that is, $k_i(t)\le L_{\mathrm H}k_{\min}(t)$ with $L_{\mathrm H}=2C_3^2$.
Let $k_*=\lceil64L_{\mathrm H}^2\rceil+2$.
Using \cref{lem:coldm-indexed}, we have $r_{k_*}S\le C(k_*)^{2/3}a\theta^{-2}+C/m^3\le1$ and $Nk_{\min}(t)\ge N\theta^2/(4C_3)\ge4$ for large $m$.
\Cref{cg-many-soft-pi}, in its form for half-precisions applied to the indices $1,\dots,k_*$, gives $C_{\mathrm P}(\mu_t)\le1/k_{\min}(t)\le2C_3(1+t)$.
The indices $1,2,3$ satisfy $v_i(t)\ge(2C_3^2)^{-1}\max_jv_j(t)$, and \cref{cg-three-soft-lsi} with $\delta=(2C_3^2)^{-1}$ gives
\begin{equation}\label{mc-eq:mr5}
C_{\mathrm{LS}}(\mu_t)\le C_\delta\max_iv_i(t)+C_\delta C_{\mathrm P}(\mu_t)\le C(1+t)\qquad(0\le t\le S).
\end{equation}
This is \textup{(H5)}, and the logarithmic Sobolev inequality refers to the spherical Dirichlet form of $\mu_t$.
The constants $L_{\mathrm H}$ and $k_*$ depend only on $c_*$ and $C_*$, and they are fixed before the threshold for $m$ is chosen.
This completes the proof.
\end{proof}

The proof of \cref{thm:dens-main} compares the time-$t$ law with the comparison law $\mu_{\gamma t}$ at the earlier time $\gamma t$. The coefficients of the comparison law are controlled by \cref{lem:dens-coefficients}, and its exponential moments by \cref{lem:dens-tilt}.
In the present setting, the counting bound \textup{(H3)} contains the extra index $i=1$, with $r_1=\lambda_+/4$ of order $(N\theta)^{-1}$. Its contribution is absorbed because $N(1+S)^{-3/2}$ is of order $N\theta^3\ge1$.

The next corollary bounds the relative entropy of a law obtained from the time-$t$ law by an endpoint cutoff, relative to the Gaussian product law in the chart.
It is not used in the proof of the main results, where the corresponding bound is obtained inside \cref{cce-thm:consumer}.
Let $G$ be the centered Gaussian measure on $\R^{N-1}$ with independent coordinates of variances $(2a_i)^{-1}$, $2\le i\le N$, as in \eqref{eq:score-gaussian}, and for a measure $\rho$ on $S_N$ let $\rho^+$ be its image under $x\mapsto(x_2,\dots,x_N)$.

\begin{corollary}[Relative entropy after an endpoint cutoff]\label{mc-renyi-cut-entropy}
In the setting of \cref{mc-renyi-thm}, let $t\ge\theta^{-2}$, $s>0$, $z_0>0$, and let $\varphi:S_N\to[0,1]$ be measurable and equal to zero on $\{x_1^2<s\theta N\}$, with $Z=\int\varphi\,d\rho_t\ge z_0$.
Let $\rho^\varphi=\varphi\rho_t/Z$.
There exist $C$ and $m_0$, depending only on $s$, $z_0$, $c_*$, and $C_*$, such that for $m\ge m_0$,
\begin{equation}\label{mc-eq:mr9}
D\big((\rho^\varphi)^+\,\big\Vert\,G\big)\le CN\theta^3 .
\end{equation}
In particular, for every splitting $G=G_{\mathrm z}\otimes G_{\mathrm v}$ of the coordinates, the relative entropy of the conditional law of the remaining coordinates given the first ones, averaged over the first ones, is at most $CN\theta^3$.
\end{corollary}

\begin{proof}
We have $\varphi/Z\le1/z_0$, and \cref{mc-renyi-thm} with $p=2$ implies that $\int(d\rho^\varphi/d\pi)^2d\pi\le z_0^{-2}e^{C_2N\theta^3}$. Then $\KL(\rho^\varphi\Vert\pi)\le\log\int(d\rho^\varphi/d\pi)^2d\pi\le C_2N\theta^3+2\log(1/z_0)$ by Jensen's inequality.
By the second part of \cref{lem:model-tv}, applied to the map $x\mapsto(x_2,\dots,x_N)$, we have $\KL((\rho^\varphi)^+\Vert\pi^+)\le \KL(\rho^\varphi\Vert\pi)$. No symmetry of $\varphi$ is needed for this.
Recall from \eqref{mesocold-eq:stationary-graph} that $d\pi^+/dG(y)=(1-|y|^2/N)^{-1/2}/Z_G$, which is at most $(s\theta)^{-1/2}/Z_G\le2s^{-1/2}$ on the support of $(\rho^\varphi)^+$, where $x_1^2=N-|y|^2\ge s\theta N$; here we used $\sqrt\theta Z_G\ge1/2$, which holds for large $m$ by \cref{mesocold-prop:stationary-graph}, whose hypotheses hold by \cref{lem:coldm-indexed}.
We obtain
\[
D\big((\rho^\varphi)^+\Vert G\big)=D\big((\rho^\varphi)^+\Vert\pi^+\big)+\int\log\frac{d\pi^+}{dG}\,d(\rho^\varphi)^+\le C_2N\theta^3+2\log\frac1{z_0}+\log\frac2{\sqrt s},
\]
which is at most $CN\theta^3$, since $N\theta^3\ge1$.
The last claim follows from the chain rule \eqref{eq:score-chain-rule}, which applies because the relative entropy in \eqref{mc-eq:mr9} is finite.
\end{proof}

\section{Conditional relative entropy of the remaining coordinates}\label{sec:coldm-entropy}

In this section, we verify the hypotheses of \cref{cce-thm:consumer} for the endpoint subprobability measures $\sigma_t$ of \eqref{eq:coldm-sigma}, weighted by $\ind_E$ and killed on leaving $D$, and we integrate its differential inequality up to the times $t_m(u)$.
We use the notation of \cref{sec:score-dissipation}: the retained coordinates are $x_1,\dots,x_J$, we write $y=(z,v)$ with $z=(x_2,\dots,x_J)$ and $v=(x_{J+1},\dots,x_N)$, $b=a_{J+1}$, $u=x_1^2/(\theta N)$, $\bar u=|x_{\le J}|^2/(\theta N)$, $\xi$ as in \eqref{mc-eq:te2}, the cutoff function $\eta=\zeta^k$ of \eqref{mc-eq:te3}, and the set $\mathcal C$ of \eqref{mc-eq:te4}, outside which the cutoff equals one.
For $t>T$, $f_t$ is the density of $\sigma_t^+$ with respect to $G=G_{\mathrm z}\otimes G_{\mathrm v}$, $Z_t=\int\eta f_t\,dG$, $w_tG$ with $w_t=\eta f_t/Z_t$ is the image of the normalized cutoff-weighted law $\eta\sigma_t/Z_t$, with normalizing mass $Z_t$, $\bar w_t$ is the density of its first marginal, and $\mathscr H(t)$ and $\mathscr D(t)$ are the conditional relative entropy of the remaining coordinates and its dissipation, as in \eqref{eq:score-H-D} and \eqref{mc-eq:te5}.

\paragraph{The filtration.}
The weights below depend on the unnormalized process.
Let $\mathcal F_s$ be the $\sigma$-algebra generated by $g$ and $(B_r)_{r\le s}$.
The process $B$ is an $(\mathcal F_s)$-Brownian motion, because $g$ is independent of $B$, and $Y$, $Y^G$, and $X=\sqrt NY/|Y|$ are $(\mathcal F_s)$-adapted.
Itô's formula for $\sqrt NY_i/|Y|$ shows that $X$ solves the equation \eqref{mc-eq:sr1} driven by the same Brownian motion $B$, with noise $\sqrt2\,\Pi(X)\,dB$; this is the diffusion of the second part of \cref{cd-lift}.
In particular, the setting of \cref{sec:score-setting} holds with this filtration, and the event $E$ of \eqref{eq:coldm-event}, which is determined by $Y(\tau)$, belongs to $\mathcal F_\tau$.

\begin{lemma}[Mass, collar, and fourth-moment bounds for the entropy estimate]\label{lem:coldm-entropy-hyp}
Let $a$ satisfy the indexed bounds \eqref{mc-eq:indexed-geometry} with $0<\theta\le1/2$, fix $2\le J<N$, suppose that $b=a_{J+1}\ge6a$, and use the parameters \eqref{mc-eq:weak-profile-prefix}: $\mathfrak a=1/10$, $\mathfrak b=\zeta=1/100$, and $K_0=1$.
Fix $0<\ell_-<\ell_+$, let $E$ and $C_{\mathrm{res}}$ be as in \eqref{eq:coldm-event} and \eqref{eq:coldm-Cres}, and set
\[
s=\frac18,\quad L_0=C_{\mathrm{res}}+1,\quad L_1=C_{\mathrm{res}}+2,\quad L=C_{\mathrm{res}}+3,\quad \delta=m^{-1/100},\quad k=16.
\]
Fix the smooth transition
\[
b_0(v)=\begin{cases}e^{-1/v},&v>0,\\0,&v\le0,\end{cases}
\qquad \psi(v)=\frac{b_0(v)}{b_0(v)+b_0(1-v)},
\]
and use the cutoff \eqref{mc-eq:te3} with
\[
\chi_1(v)=\psi(16v-1),\qquad \chi_2(v)=1-\psi(v-C_{\mathrm{res}}-1),\qquad \chi_3(v)=1-\psi(2v-1).
\]
Let $D$ and $\sigma_t$ be as in \eqref{eq:coldm-sigma}, let $\mathcal C$ be as in \eqref{mc-eq:te4}, and write $Z_t=\int\eta\,d\sigma_t$.
There exist $C$ and $m_0$, depending only on $J$, $\ell_\pm$, $c_*$, and $C_*$, such that for $m\ge m_0$ and every $t\in[T+1/a,T_{\max}]$,
\[
Z_t\ge\PP(E)-Cm^{-20},\qquad \sigma_t(\mathcal C)\le Cm^{-20},
\]
and, for $2\le j\le J$,
\[
\Big(\int x_j^4\,d\sigma_t\Big)^{1/2}\le C\big\{\theta Ne^{-4a_j(t-T)}+a_j^{-1}\big\}.
\]
\end{lemma}

\begin{proof}
Apply \cref{cpm-cor:killed-collars} with $B_0=20$ and $p=200$. Since $\alpha_J=b/a\ge6$ and $\mathfrak b=\zeta=1/100$, the example after that corollary bounds the cone term by $Cm^{-22}$. Thus $\sigma_t\{\xi>\delta/2\}\le Cm^{-20}$.
The cutoff $\eta$ takes values in $[0,1]$ and equals one outside $\mathcal C$, by the displayed definitions of $\chi_1,\chi_2,\chi_3$. The fourth part of \cref{cpm-cor:killed-collars} therefore gives both the mass and collar bounds.
The fourth-moment bound is the second part of that corollary with $p=2$ and $B_0=20$; its last term is absorbed into $Ca_j^{-1}$ because $B_0\ge p$.
\end{proof}

We now integrate the conclusion of \cref{cce-thm:consumer} over the time interval from $t_0=T+1/a$ to the times $t_m(u)$.
The integration uses only \eqref{mc-eq:te8}, \eqref{mc-eq:te9}, and the absolute continuity of $\mathscr H$, and it is deterministic.

\begin{corollary}[Scalar entropy bound at the times $t_m(u)$]\label{cce-cor:quantitative}
Fix $\mathfrak b\in(0,1/8)$, $\zeta>0$, $K>0$, $C_0>0$, $\alpha_0>\max\{2,3/(1-4\mathfrak b)\}$, and a compact interval $I=[u_-,u_+]$.
There exist $C$ and $m_0$, depending only on these parameters, with the following property. Let $a>0$ and $m\ge m_0$, let $T=\mathfrak b\log(em)/a$, $t_0=T+1/a$, $t_m(u)=\log(2m)/(4a)+u/a$, and $t_1=t_m(u_+)$.
Suppose that $\mathscr H,D:[t_0,t_1]\to\R$, that $\mathscr H$ is absolutely continuous, that $\mathscr H(t_0)\le C_0m^3$, and that, for every $t\in[t_0,t_1]$,
\[
0\le\mathscr H(t),\qquad 0\le D(t),\qquad 4a\alpha_0\mathscr H(t)\le D(t),
\]
and, for almost every $t\in[t_0,t_1]$,
\[
\mathscr H'(t)\le-D(t)+\frac{C_0a}m+C_0am e^{-8a(t-T)}+C_0am^{5+2\zeta-K/2}.
\]
Then, for every $u\in I$,
\begin{equation}\label{mc-eq:te29}
\mathscr H(t_m(u))\le E_m,\qquad E_m=C\big[m^{3-\alpha_0(1-4\mathfrak b)}+m^{-1+8\mathfrak b}+m^{5+2\zeta-K/2}\big].
\end{equation}
\end{corollary}

For example, with $\mathfrak b=\zeta=1/100$, $K=20$, and $\alpha_0=4$, the three exponents in \eqref{mc-eq:te29} are $3-4\cdot24/25=-21/25$, $-1+8/100=-23/25$, and $5+2/100-10=-249/50$, so that $E_m\le Cm^{-4/5}$.
To apply the corollary to \cref{cce-thm:consumer}, take $D=(1-2\varepsilon)\mathscr D$ and $\delta=m^{-\zeta}$. If $p_*\le C_5m^{-K}$, its conclusions give the scalar hypotheses, with a fixed $C_0$, provided that
\begin{equation}\label{mc-eq:te28}
\alpha_m=\frac{(1-2\varepsilon)\,b}{a\,(1+2L_1\delta/s)}\ge\alpha_0 .
\end{equation}
The values in the example are used in \cref{sec:coldm-proofs}; there $b\ge6a$ and $\varepsilon=1/16$, so that $\alpha_m\ge(7/8)\cdot6/(1+2L_1m^{-1/100}/s)\ge4$ for large $m$.

\begin{proof}
Throughout, $C$ denotes a constant depending only on the parameters listed in the statement.
For $m$ large, $t_m(u_-)>t_0$, since $a(t_m(u_-)-t_0)=\log(2m)/4+u_--\mathfrak b\log(em)-1\to\infty$.
Using $D\ge4a\alpha_0\mathscr H$ in the assumed differential inequality, we obtain, for almost every $t\in[t_0,t_1]$,
\[
\mathscr H'(t)\le-4a\alpha_0\mathscr H(t)+\frac{Ca}m+Came^{-8a(t-T)}+Cam^{5+2\zeta-K/2} .
\]
Since $\mathscr H$ is absolutely continuous, we may multiply by $e^{4a\alpha_0t}$ and integrate from $t_0$ to $t=t_m(u)$:
\[
\mathscr H(t)\le\mathscr H(t_0)e^{-4a\alpha_0(t-t_0)}+\int_{t_0}^te^{-4a\alpha_0(t-r)}\Big[\frac{Ca}m+Came^{-8a(r-T)}+Cam^{5+2\zeta-K/2}\Big]dr .
\]
We bound the four terms.
By the initial bound, $\mathscr H(t_0)\le Cm^3$, and $a(t-t_0)\ge\log(2m)/4+u_--\mathfrak b\log(em)-1$, which bounds the first term by $Cm^{3-\alpha_0(1-4\mathfrak b)}$.
The constant forcing $Ca/m$ contributes at most $C/(4\alpha_0m)$, and the last forcing contributes at most $Cm^{5+2\zeta-K/2}$.
For the third forcing, since $\alpha_0>2$,
\[
Cam\int_{t_0}^te^{-4a\alpha_0(t-r)}e^{-8a(r-T)}\,dr\le\frac{Cm}{4\alpha_0-8}\,e^{-8a(t-T)}\le Cm^{-1+8\mathfrak b},
\]
because $e^{-8a(t-T)}=e^{-2\log(2m)-8u+8\mathfrak b\log(em)}\le Cm^{-2+8\mathfrak b}$.
The term $C/m$ is at most $Cm^{-1+8\mathfrak b}$, and \eqref{mc-eq:te29} follows.

\end{proof}

\section{Proof of the main results}\label{sec:coldm-proofs}\label{ccf-sec:full-profile}

\subsection{The profile under the scaled-gap bounds}

\begin{proof}[Proof of \cref{ccf-thm:full-profile}]
For each $n$, the function $t\mapsto D_n(t)$ is nonincreasing and tends to zero as $t\to\infty$. This follows as in the proof of \cref{cor:model-profile-cutoff}, since $\pi$ is the reversible invariant measure of $P_t$ and $\nu_N$ has a bounded density with respect to $\pi$.
Discarding finitely many $n$, we may assume that $2m_n>1$. Then the centers $b_n=\log(2m_n)/(4a^{(n)}_2)$ and windows $w_n=1/a^{(n)}_2$ are positive and satisfy $b_n/w_n=\log(2m_n)/4\to\infty$, and $\cV$ is continuous and strictly decreasing from one to zero (\cref{cot-profile}).
It therefore suffices, by the deterministic version of \cref{hp-monotone-profile-transfer}, to prove that $D_n(t_{m_n}(u))\to\cV(u)$ for each fixed $u\in\R$.
The lower bound $\liminf_nD_n(t_{m_n}(u))\ge\cV(u)$ is part of \cref{mesocold-thm:weak-profile}, and it remains to prove the upper bound.

We fix $u$, drop the index $n$, and write $t=t_m(u)$.
We choose the parameters in the order of \cref{tab:coldm-parameters}, and all thresholds $m_0$ below depend only on them and on $u$.
All estimates below hold for $n$ large, because $m\to\infty$.

\paragraph{Step 1: parameters.}
Let $J\ge2$ be the smallest integer with $(c_*/C_*)J^{2/3}\ge6$. Since $m\le(C_*/2)N^{1/3}$, we have $N\to\infty$ and thus $J<N$ for large $n$.
By \eqref{mc-eq:indexed-geometry}, $b=a_{J+1}\ge c_*J^{2/3}N^{-2/3}\ge6C_*N^{-2/3}\ge6a$, so that $\alpha_J=b/a\ge6$.
We use the parameters \eqref{mc-eq:weak-profile-prefix}, the exponent $\zeta=1/100$ with $\delta=m^{-1/100}$, and the cutoff power $k=16$.
Fix a tolerance $\gamma\in(0,1/4)$.
Let $0<\ell_-<\ell_+$ and $\varepsilon_0\in(0,(\ell_+-\ell_-)/2)$ be such that a standard Gaussian vector $(G_1,\dots,G_J)$ satisfies $\ell_-+\varepsilon_0\le|G_1|\le\ell_+-\varepsilon_0$ and $|G_i|\le\ell_+-\varepsilon_0$ for $2\le i\le J$ with probability at least $1-\gamma$.
Let $E$ and $C_{\mathrm{res}}$ be as in \eqref{eq:coldm-event} and \eqref{eq:coldm-Cres}, let $s=1/8$, $L_0=C_{\mathrm{res}}+1$, $L_1=C_{\mathrm{res}}+2$, $L=C_{\mathrm{res}}+3$, and use the three fixed cutoff functions of \cref{lem:coldm-entropy-hyp}.
Let $\sigma_t$ be the endpoint subprobability measure \eqref{eq:coldm-sigma}, weighted by $\ind_E$ and killed on leaving $D$, and let $\eta$ be the cutoff function \eqref{mc-eq:te3}.

\paragraph{Step 2: the mass removed by the event restriction and the cutoff.}
For $\mathfrak a=1/10$, the function $g(m)$ of \cref{cpm-lem:finite-seed} is at most $3m^{-1/20}$.
That lemma gives
\begin{equation}\label{mc-eq:cp4}
1-\PP(E)\le\gamma+C_\gamma m^{-1/10} .
\end{equation}
By \cref{lem:coldm-entropy-hyp}, for every $t'\in[T+1/a,T_{\max}]$,
\begin{equation}\label{mc-eq:cp6}
\sigma_{t'}(\mathcal C)\le C_\gamma m^{-20},\qquad
d_{t'}=1-Z_{t'}\le\gamma+C_\gamma m^{-1/10},\qquad Z_{t'}\ge\frac12 .
\end{equation}
Here $C_\gamma$ depends on $\gamma$ through $\ell_\pm$, and on the other parameters of \cref{tab:coldm-parameters}.
The fourth-moment bound of the lemma gives \eqref{mc-eq:te7}. For the density hypothesis \eqref{mc-eq:te1}, note that $T\ge\theta^{-2}$ for large $m$, since $\theta^2T=\chi\theta^2/a\ge\chi m^2/C_*^3\to\infty$, and apply \cref{mc-renyi-thm} with $p=2$.
For \eqref{eq:score-graph-hyp}, the indexed bounds imply the hypotheses of \cref{mesocold-prop:stationary-graph} with $B=C_*$, $D=2^{2/3}C_*/c_*$, and $C_0=4(C_*/c_*)^2$. Thus $\sqrt\theta Z_G\ge1/2$ for large $m$, and \eqref{mesocold-eq:stationary-graph} gives, on $\{x_1^2\ge s\theta N/4\}$,
\[
\frac{d\pi^+}{dG}=\frac{(N/x_1^2)^{1/2}}{Z_G}\le\frac{(s\theta/4)^{-1/2}}{Z_G}\le4s^{-1/2}.
\]
All these are statements about the single family of measures $\sigma_{t'}$, which is dominated by the time-$t'$ law.

\paragraph{Step 3: the remaining coordinates.}
We verify the setting of \cref{sec:score-dissipation} directly. By \cref{lem:coldm-indexed}, $N\theta^3\le c_*^{-3}m^3$ and $a_J\le(C_*/c_*)(J-1)^{2/3}a$. The initial law is $\nu_N$, the time $T$ is deterministic, and $\Psi=\ind_E$ is $\mathcal F_T$-measurable because $\tau<T$. The set $D=\{|x_{\le J}|^2<L\theta N\}$ is invariant under $R_1$, and \eqref{eq:coldm-sigma} is precisely the law weighted by $\Psi$ and killed after $T$ in this set. The law of $(g,B)$ is invariant under $(g,B)\mapsto(R_1g,R_1B)$; by pathwise uniqueness this transformation sends $Y$ to $R_1Y$, while preserving $E$, which depends only on $|Y_i(\tau)|$. Hence $A\mapsto\E[\ind_E\ind_{\{X_T\in A\}}]$ is invariant under $R_1$ as required.
The preceding bounds now verify the hypotheses of \cref{cce-thm:consumer} on $[t_0,t_1]=[T+1/a,t_m(u+1)]$, with $p_*=C_\gamma m^{-20}$ and $z_0=1/2$, for $m$ large. Note that $t_m(u+1)\le T_{\max}$ for large $m$.
Take $\varepsilon=1/16$ and $D_{\mathrm{sc}}=(1-2\varepsilon)\mathscr D$, and apply \cref{cce-cor:quantitative} with scalar dissipation $D=D_{\mathrm{sc}}$, $I=[u-1,u+1]$, $\mathfrak b=\zeta=1/100$, $K=20$, $\alpha_0=4$, and a sufficiently large fixed $C_0$ depending on $\gamma$. The consumer gives the scalar differential and initial bounds, and \eqref{mc-eq:te28} holds for large $m$ by the remark after that corollary, since $\alpha_J\ge6$.
The corollary gives the entropy bound below. By \eqref{eq:score-H-D}, $\mathscr H(t)$ is the relative entropy of $w_tG$ with respect to $(\bar w_tG_{\mathrm z})\otimes G_{\mathrm v}$, so Pinsker's inequality (\cref{lem:model-tv}) gives the second bound:
\begin{equation}\label{mc-eq:cp9}
\mathscr H(t)\le C_\gamma m^{-4/5},\qquad
\big\|w_tG-(\bar w_tG_{\mathrm z})\otimes G_{\mathrm v}\big\|_\TV\le C_\gamma m^{-2/5}.
\end{equation}
The initial entropy $Cm^3$, which comes from the density bound of \cref{mc-renyi-thm}, is removed by the contraction over the interval $[t_0,t]$, whose length is about $(1/4-1/100)a^{-1}\log m$, because $b\ge6a$.

\paragraph{Step 4: the first $J$ coordinates.}
Let $\mu_N$ be the law of $\mathbf z(X(t))$ under the time-$t$ law itself, and let $\mu_u$ be as in \eqref{mc-eq:cp10}.
We verify the hypotheses of \cref{csh-cor:cold-head}, along the sequence of gap vectors $a^{(n)}$.
The bounds \eqref{mc-eq:hv1} hold with $C_J=(C_*/c_*)(J-1)^{2/3}$ and $m\to\infty$, and $t\ge1/a$.
By \cref{mesocold-thm:weak-profile}, $\mu_N\Rightarrow\mu_u$, and $\mu_u$ is the convolution of the law of $(e^{-2u}C,0,\dots,0)$ with the standard Gaussian law on $\R^{J-1}$. \Cref{csh-lem:convolution-fisher} then implies that $\mathrm{FI}(\mu_u)\le J-1$.
Let $\delta'\in(0,1)$ be the tolerance of \cref{csh-cor:cold-head}, and choose $\gamma=\min\{\delta',1/8\}$ in Step~1.
Let $W=\ind_E\ind_{\{T_{\mathrm{exit}}>t\}}$ and $\eta^0=\eta$.
\begin{enumerate}
\item The weight $W$ equals $\Phi(\xi',X|_{[t-1/a,t]})$, where $\xi'=\ind_E\ind_{\{X(r)\in D\text{ for }r\in[T,t-1/a]\}}$ is $\mathcal F_{t-1/a}$-measurable (since $t-1/a\ge T$) and $\Phi(e,\omega)=e\,\ind_{\{\omega_r\in D\text{ for all }r\}}$.
The set $D$ is open, invariant under all rotations of $(x_1,\dots,x_J)$, and contained in $\{|x_{\le J}|^2<L\theta N\}$.
A rotation of the path in the $(1,j)$-plane, $2\le j\le J$, preserves $D$, and therefore $\Phi$ is invariant under these rotations.
The measure $A\mapsto\E[W\ind_{\{X(t)\in A\}}]$ is $\sigma_t$, which is invariant under $R_1$ by the third part of \cref{lem:score-regularity}, because $D$ and $\sigma_T$ are.
\item The function $\eta$ is smooth with values in $[0,1]$, depends on $x_1$ only through $x_1^2$, and vanishes on $\{x_1^2<(s/2)\theta N\}$. Then $|K_{1j}\eta|\le C\eta^{1-1/k}\le C\eta^{1/2}$ by \eqref{mc-eq:te13}.
\item $\E[W\eta(X(t))]=Z_t\ge1-\gamma-C_\gamma m^{-1/10}$, and its limit inferior is at least $1-\delta'$.
\end{enumerate}
Using \cref{csh-cor:cold-head} with $s/2$ in place of $s$, we therefore obtain
\begin{equation}\label{mc-eq:cp11}
\|\mu_N-\mu_u\|_\TV\longrightarrow0 .
\end{equation}
This statement concerns the law of the first coordinates under the time-$t$ law itself, not under the weighted measure $\sigma_t$.

\paragraph{Step 5: combination.}
We use \cref{ccf-lem:finite-product-closure} on $\R^{J-1}\times\R^{N-J}$, with $\rho=\rho_t^+$, the image of the time-$t$ law under $x\mapsto y=(x_2,\dots,x_N)$, extended by zero outside the ball $\{|y|^2<N\}$; with $\sigma=(\eta\sigma_t)^+$, which satisfies $\sigma\le\rho$ and has mass $Z_t$; with $G=G_{\mathrm z}\otimes G_{\mathrm v}$; with $\mu=\widetilde\mu_u$, the law of $(x_2,\dots,x_J)=(\mathbf z_j/\sqrt{2a_j})_{2\le j\le J}$ when $\mathbf z\sim\mu_u$; and with $\pi^+$ in the role of $\pi$.
Note that the relative entropy $H_{\mathrm v}$ of the lemma is $\mathscr H(t)$, by \eqref{eq:score-H-D}.
As the standardization $z\mapsto\mathbf z$ is a bijection, we have $\|\rho_{t,\mathrm z}^+-\widetilde\mu_u\|_\TV=\|\mu_N-\mu_u\|_\TV$ and $\|\widetilde\mu_u-G_{\mathrm z}\|_\TV=\|\mu_u-\cN(0,I_{J-1})\|_\TV=\cV(u)$, where the last identity holds because $\mu_u$ and $\cN(0,I_{J-1})$ differ only in the first coordinate, by a common independent factor.
By \eqref{eq:score-fold-tv}, $\|\rho_t^+-\pi^+\|_\TV=\|\rho_t-\pi\|_\TV=D(t)$, because $\rho_t$ and $\pi$ are invariant under $R_1$ (\cref{lem:model-symmetry}).
Recall from \cref{mesocold-prop:stationary-graph} that $\|\pi^+-G\|_\TV\le C/m+Ce^{-c_1m}$, with $C$ and $c_1>0$ depending only on $c_*$ and $C_*$.
Inserting these bounds and \eqref{mc-eq:cp9} into \eqref{ccf-eq:finite-profile-closure}, we obtain
\begin{equation}\label{mc-eq:cp12}
\big|D(t_m(u))-\cV(u)\big|\le2d_t+C_\gamma m^{-2/5}+\|\mu_N-\mu_u\|_\TV+\frac Cm+Ce^{-c_1m} .
\end{equation}
The limit superior of the right side is at most $2\gamma$ by \eqref{mc-eq:cp6} and \eqref{mc-eq:cp11}.
Since $\delta'\in(0,1)$ is arbitrary and $\gamma\le\delta'$, this proves $D_n(t_{m_n}(u))\to\cV(u)$.
\end{proof}

The proof uses only finite bounds in which the tolerance $\gamma$ and the parameters of \cref{tab:coldm-parameters} are fixed before $m\to\infty$, together with two convergences along the sequence: the weak convergence of \cref{mesocold-thm:weak-profile}, and its upgrade \eqref{mc-eq:cp11}.
No step exchanges these limits.

\subsection{Uniformity and the GOE}\label{ccf-sec:outer-uniformity}

The next lemma converts convergence along every sequence of vectors in $\mathcal A_N$ into the uniform statement \eqref{mc-eq:cp14} and into convergence in probability for the GOE.

\begin{lemma}[From sequences to uniform bounds]\label{lem:coldm-transfer}
Fix $0<c_*\le C_*$ and $\varepsilon_*>0$, and for each $N\ge3$ let $Q_N:\mathcal A_N(c_*,C_*,\varepsilon_*)\to[0,\infty]$.
Suppose that $Q_{N_n}(a^{(n)})\to0$ for every sequence $a^{(n)}\in\mathcal A_{N_n}(c_*,C_*,\varepsilon_*)$ with $\theta_n>0$, $\theta_n\to0$, and $m_n\to\infty$.
Then
\[
\lim_{M\to\infty}\limsup_{N\to\infty}\sup\big\{Q_N(a):a\in\mathcal A_N(c_*,C_*,\varepsilon_*),\ 0<\theta\le1/M,\ m\ge M\big\}=0,
\]
where the supremum of the empty set is zero.
\end{lemma}

\begin{proof}
Suppose the conclusion fails.
Since the quantity inside the limit in $M$ is nonincreasing in $M$, there exists $\varepsilon>0$ such that, for every $M$, the limit superior in $N$ exceeds $\varepsilon$.
We can therefore choose $M_l\to\infty$, dimensions $N_l\to\infty$, and vectors $a^{(l)}\in\mathcal A_{N_l}$ with $0<\theta_l\le1/M_l$, $m_l\ge M_l$, and $Q_{N_l}(a^{(l)})>\varepsilon$.
This sequence satisfies the hypothesis, and $Q_{N_l}(a^{(l)})\not\to0$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{ccf-cor:uniform-envelope}]
We use \cref{lem:coldm-transfer} with $Q_N(a)=\sup\{|D_a(t_m(u))-\cV(u)|:u\in I,\ t_m(u)\ge0\}$ when $\theta>0$, and $Q_N(a)=0$ otherwise; the supremum over an empty set is also set to $0$. Here $D_a$ is the distance for the vector $a$. The hypothesis of the lemma is \cref{ccf-thm:full-profile}, because along a sequence with $m_n\to\infty$ the times $t_{m_n}(u)$, $u\in I$, are positive for large $n$.
If $\log(2M)+4\min I>0$, then all times in the definition of $\mathcal E_N(M)$ are positive, and $\mathcal E_N(M)$ is at most the supremum in the lemma.
This proves \eqref{mc-eq:cp14}.
For \eqref{mc-eq:cp15}, fix $M\ge1$ with $\log(2M)+4\min I>0$.
For every $S$ with $m_S>M$, we have $\theta_{N,S}\le1/M$ and $m_{N,S}\ge M$ for all large $N$, so that the error at $(N,S)$ is at most $\mathcal E_N(M)$, and hence
\[
\limsup_{N\to\infty}\sup_{u\in I}\big|D_{N,S}(t_{m_{N,S}}(u))-\cV(u)\big|\le\limsup_{N\to\infty}\mathcal E_N(M).
\]
This holds for all large $S$, because $m_S\to\infty$.
Letting $S\to\infty$ and then $M\to\infty$ in \eqref{mc-eq:cp14}, we obtain \eqref{mc-eq:cp15}.
\end{proof}

The same argument applies to random families. Let the vectors $a^{(N,S)}$ be random, and let $e_{N,S}=Q_N(a^{(N,S)})$, with the preceding nonnegative-time and empty-supremum conventions. Suppose that for every $\eta>0$ there exist constants $c_*,C_*,\varepsilon_*$, not depending on $N$ and $S$, and events $\mathcal G^\eta_{N,S}$ on which $a^{(N,S)}\in\mathcal A_N(c_*,C_*,\varepsilon_*)$, such that
\[
\limsup_{S\to\infty}\limsup_{N\to\infty}\PP\big((\mathcal G^\eta_{N,S})^c\big)\le\eta,
\]
and suppose that for every fixed $M\ge1$,
\[
\lim_{S\to\infty}\limsup_{N\to\infty}\PP\big(\theta_{N,S}\le0\text{ or }\theta_{N,S}>1/M\text{ or }m_{N,S}<M\big)=0 .
\]
Then $\lim_{S\to\infty}\limsup_{N\to\infty}\PP(e_{N,S}>r)=0$ for every $r>0$.
Indeed, fix $r>0$ and $\eta>0$, and use \eqref{mc-eq:cp14}, with the constants for $\eta$, to choose $M$ with $\log(2M)+4\min I>0$ and $\limsup_N\mathcal E_N(M)<r$. On $\mathcal G^\eta_{N,S}\cap\{0<\theta_{N,S}\le1/M,\ m_{N,S}\ge M\}$, we have $e_{N,S}\le\mathcal E_N(M)<r$ for all large $N$, and therefore $\limsup_S\limsup_N\PP(e_{N,S}>r)\le\eta$. Then let $\eta\to0$. This is a statement in probability, and the limit in $N$ is taken before the limit in $S$.

\begin{proof}[Proof of \cref{thm:coldm-goe}]
By \cref{sp-condensed-geometry}, case (M), we have $\PP(\theta_N>0)\to1$, $\theta_N\to0$, and $m_N\to\infty$ in probability. In particular, the event $\mathcal L_N=\{\theta_N>0,\ 2m_N>1\}$ has probability tending to one, and $a_2T_N=\log(2m_N)/4$ on $\mathcal L_N$, which implies that $a_2T_N\to\infty$ in probability.
In the eigencoordinates, the model is the diffusion \eqref{mc-eq:model} with $a_i=c_N(\lambda_1-\lambda_i)/2$, by \eqref{eq:model-raw}, and $D_N(t)$ is the distance $D(t)$ of this vector $a$.
Fix $\eta\in(0,1)$, and let $\mathcal G_N^\eta$ be the events of the second part of \cref{sp-condensed-geometry}, with constants $c_*,C_*,\varepsilon_*$ depending only on $\eta$; on $\mathcal G_N^\eta$, the vector $a$ belongs to $\mathcal A_N(c_*,C_*,\varepsilon_*)$ for all large $N$.
Fix a compact interval $I$. The assertion is immediate when $I=\emptyset$; assume $I\ne\emptyset$. Fix $\varepsilon>0$, and let $e_N=\sup_{u\in I}|D_N(T_N+u/a_2)-\cV(u)|$, with the convention $D_N(t)=D_N(0)$ for $t<0$.
By \cref{ccf-cor:uniform-envelope}, there exists $M\ge\exp(4\max_I|u|)$ with $\limsup_N\mathcal E_N(M)<\varepsilon$. On the event $\{0<\theta_N\le1/M,\ m_N\ge M\}$, which is contained in $\mathcal L_N$, we have $T_N+u/a_2=t_{m_N}(u)>0$ for $u\in I$. Then $e_N\le\mathcal E_N(M)<\varepsilon$ on $\mathcal G_N^\eta\cap\{0<\theta_N\le1/M,\ m_N\ge M\}$ for all large $N$, and we obtain
\[
\limsup_N\PP\big(\mathcal G_N^\eta\cap\{e_N\ge\varepsilon\}\big)\le\limsup_N\PP\big(\theta_N\le0\text{ or }\theta_N>1/M\text{ or }m_N<M\big)=0,
\]
and \cref{lem:model-localization} shows that $e_N\to0$ in probability.
The center $T_N$ and the window $a_2^{-1}$ are positive, and $a_2^{-1}/T_N=(a_2T_N)^{-1}\to0$ in probability. Since the supremum in \cref{def:model-cutoff} is over a subset of $I$, this proves that $D_N$ has cutoff profile $\cV$ with center $T_N$ and window $a_2^{-1}$.
\end{proof}

\subsection{Mixing times}

\begin{proof}[Proof of \cref{ccf-cor:accuracy-cutoff}]
For the first part, we discard the finitely many $n$ with $2m_n\le1$ and apply the deterministic version of \cref{hp-monotone-profile-transfer} with $b_n=T_n$, $w_n=1/a^{(n)}_2$, and $V=\cV$; its hypotheses were checked at the beginning of the proof of \cref{ccf-thm:full-profile}.
Its second part gives the uniform convergence of $a^{(n)}_2(t_n(\eps)-T_n)$ to $\cV^{-1}(\eps)$ on compact subsets of $(0,1)$.
Since $(1-\eta)T_n=T_n-w_n\cdot\eta\log(2m_n)/4$ and $\eta\log(2m_n)/4\to\infty$, its third part implies that $D_n((1-\eta)T_n)\to1$.
For every fixed $u_0$, we have $(1+\eta)T_n\ge T_n+u_0w_n$ for large $n$, so that $\limsup_nD_n((1+\eta)T_n)\le\lim_nD_n(T_n+u_0w_n)=\cV(u_0)$, and $\cV(u_0)\to0$ as $u_0\to\infty$.
The identity $(a^{(n)}_2T_n)^{-1}=4/\log(2m_n)$ is the definition of $T_n$.
For $0<\eps_1<\eps_2<1$, the uniform convergence implies that $a^{(n)}_2(t_n(\eps_1)-t_n(\eps_2))\to\cV^{-1}(\eps_1)-\cV^{-1}(\eps_2)$, which is positive because $\cV$ is strictly decreasing.

For the second part, \cref{thm:coldm-goe} and \cref{cor:model-profile-cutoff} give the convergence of $a_2(t_N(\eps)-T_N)$ in probability, uniformly for $\eps$ in compact subsets of $(0,1)$, and cutoff. They also give $(a_2T_N)^{-1}\to0$ in probability, and $(a_2T_N)^{-1}=4/\log(2m_N)$ on $\mathcal L_N$ by the definition of $T_N$.
Let $\omega_N=\eta a_2T_N$, which tends to infinity in probability. The identities $(1\pm\eta)T_N=T_N\pm\omega_N/a_2$ hold everywhere, and $(1-\eta)T_N\ge0$.
The third part of \cref{hp-monotone-profile-transfer}, applied with $\omega_N$, implies that $D_N((1-\eta)T_N)\to1$ in probability.
For the last limit, fix $u_0$ and $\varepsilon>0$. Since $D_N$ is nonincreasing on $\R$, we have $D_N((1+\eta)T_N)\le D_N(T_N+u_0/a_2)$ on $\{\omega_N\ge u_0\}$, and
\begin{align*}
\PP\big(D_N((1+\eta)T_N)>\cV(u_0)+\varepsilon\big)&\le\PP\big(\omega_N<u_0\big)\\
&\quad+\PP\big(|D_N(T_N+u_0/a_2)-\cV(u_0)|>\varepsilon\big)\longrightarrow0,
\end{align*}
by \cref{thm:coldm-goe}. Finally, $\cV(u_0)\to0$ as $u_0\to\infty$.
The limit of $a_2(t_N(\eps_1)-t_N(\eps_2))$ follows as in the first part.
\end{proof}

\part{The critical window}\label{part:critical}
\chapter{The critical limit process and the limiting Gibbs law}\label{sec:crit-process}

In this section and the next, we study the dynamics in the critical window $c_N=1+\sigma N^{-1/3}$ on the time scale $N^{2/3}$. The goal of this section is to construct the critical limit process and the limiting Gibbs law, in terms of which \cref{sec:crit-profile} expresses the critical profile $F_\sigma$, and to prove that the rescaled dynamics started from $\nu_N$ converge to its normalization. \Cref{cd-mean} identifies the limit $\psi_R$ of the mean of the rescaled squared norm of the unnormalized process; we call $\psi_R$ the mean function. \Cref{cd-functional} constructs the critical limit process, a countable system of stochastic differential equations whose coordinates share a common random noise amplitude, and shows that finitely many rescaled eigencoordinates of the Langevin diffusion started from $\nu_N$ converge to the corresponding normalized coordinates $\xi_i=U_i/\sqrt Z$. \Cref{cd-pin} identifies the limit $\rho_R$ of the rescaled Gibbs measures, a Gaussian sequence conditioned on a renormalized radial constraint. The uniqueness statement behind \cref{cd-functional} is proved in \cref{cd-clipped-picard}. In \cref{sec:crit-profile}, the proof of the results on the critical profile uses the critical limit process of \cref{cd-functional} and the limiting Gibbs law, and the continuity, positivity, and strict decrease of the profile are proved there with estimates for finite-dimensional semigroups.

We use the unnormalized process of \cref{lem:proc-normalization}, the heat matrix \eqref{cd-heat-matrix} and its estimates in \cref{cd-heat-profiles}, the moment bounds of \cref{cd-lift-moments}, and the countable conditioned Gaussian laws of \cref{sec:conditioning}. All results of this section are deterministic statements about a fixed sequence of half-precisions satisfying the hypotheses of \cref{def:cproc-critical} below; probabilities refer only to the initial point and the driving Brownian motions. For the GOE and every fixed $\eta>0$, \cref{cg-canonical-weyl} gives constants $c_0,C_0$ and events $\mathcal A_N$ with $\liminf_N\PP(\mathcal A_N)\ge1-\eta$ on which the trace condition and the Weyl bounds hold. The inverse scaled half-precisions converge in distribution in $\ell^2$, and their limits have the Weyl asymptotic almost surely. \Cref{sec:crit-profile} applies the deterministic results of this section to the GOE through a localized form of the continuous mapping theorem (\cref{lem:cprof-varying-map}). The results of this section that \cref{sec:crit-profile} uses are \cref{cd-mean,cd-functional,cd-pin}, together with the estimates in their proofs; \cref{cd-mean,cd-pin} are also used in \cref{sec:outer-hot,sec:outer-cold}.

Before entering into details, we describe the critical limit process informally. Its coordinates $U_i$, $i\ge1$, solve
\begin{equation*}
\dd U_i=-2R_iU_i\dd s+\sqrt{2Z}\dd B_i,\qquad U_i(0)=0,
\end{equation*}
where the $B_i$ are independent Brownian motions and the noise amplitude $\sqrt{2Z}$ is common to all coordinates. The ratios $\xi_i=U_i/\sqrt Z$ are the limits of the rescaled eigencoordinates $N^{-1/3}X_i(N^{2/3}s)$. In finite dimension, $Z$ corresponds to the rescaled squared norm $Z_N=N^{-1/3}\sum_i U_{i,N}^2$ of the unnormalized process. We call $Z$ the rescaled squared-norm process. Passing to the limit in this identity coordinate by coordinate is not justified. In the limit, $Z$ is determined by the stochastic Volterra equation \eqref{cd-limiting-system} below. The start is singular: every coordinate starts at zero, while $Z(s)$ is of order $s^{-1/2}$ as $s\downarrow0$ and the weighted norm $\sum_iU_i(s)^2/R_i$ tends to $2$. We explain this in \cref{rem:cproc-entrance}.

\section{Scaled half-precisions and the rescaled unnormalized process}\label{sec:cproc-setting}

\paragraph{Half-precisions.}
Throughout this section, $N$ ranges over an infinite set $\mathcal N$ of integers $N\ge2$, and limits as $N\to\infty$ are taken along $\mathcal N$. For each $N\in\mathcal N$, let $0<r_{1,N}\le\cdots\le r_{N,N}$. The main example is given by the half-precisions $r_{i,N}=p_i/2=(z-\alpha_i)/2$ of a symmetric matrix $A$ with eigenvalues $\alpha_1\ge\cdots\ge\alpha_N$ (\cref{sec:model}). Then $\sum_i(2r_{i,N})^{-1}=\sum_iq_i=N$, and on $S_N$ we have $\sum_ir_{i,N}x_i^2=zN/2-x^\T Ax/2$. The first term is constant on the sphere, so that the generator $L_A$ and the Gibbs measure $\pi_A$ are those of the potential $\sum_ir_{i,N}x_i^2$:
\begin{equation}\label{eq:cproc-generator}
L_A=\Delta_{S_N}-\nabla_{S_N}\Big(\sum_ir_{i,N}x_i^2\Big)\cdot\nabla_{S_N},
\qquad
\pi_A(\dd x)\propto e^{-\sum_ir_{i,N}x_i^2}\,\nu_N(\dd x).
\end{equation}
Conversely, every positive vector $(r_{i,N})$ with $\sum_i(2r_{i,N})^{-1}=N$ is of this form, with $A=-2\diag(r_{i,N})$ and Lagrange multiplier $z=0$. We use \eqref{eq:cproc-generator} to define $L_A$ and $\pi_A$ for every such vector. We write $R_{i,N}=N^{2/3}r_{i,N}$ for the scaled half-precisions, and we set $R_{i,N}^{-1}=0$ for $i>N$.

\begin{definition}[Critical sequences]\label{def:cproc-critical}
Let $0<c_0<C_0<\infty$, and let $R=(R_i)_{i\ge1}$ be a sequence of positive numbers. We say that $(r_{i,N})_{i\le N,\,N\in\mathcal N}$ is a critical sequence with constants $(c_0,C_0)$ and limit $R$ if the following three conditions hold.
\begin{enumerate}
\item For every $N\in\mathcal N$, we have the trace condition
\begin{equation}\label{cd-canonical}
\sum_{i=1}^N\frac{1}{2r_{i,N}}=N.
\end{equation}
\item For every $N\in\mathcal N$, we have the Weyl bounds
\begin{equation}\label{cd-weyl}
c_0\Big(\frac iN\Big)^{2/3}\le r_{i,N}\le C_0\Big(\frac iN\Big)^{2/3},\qquad 1\le i\le N;
\end{equation}
equivalently, $c_0i^{2/3}\le R_{i,N}\le C_0i^{2/3}$ for $1\le i\le N$.
\item The inverse scaled half-precisions converge in $\ell^2$, and the limit has a Weyl asymptotic:
\begin{equation}\label{cd-inverse-convergence}
\lim_{N\to\infty}\sum_{i\ge1}\big|R_{i,N}^{-1}-R_i^{-1}\big|^2=0,
\qquad
\lim_{i\to\infty}\frac{R_i}{i^{2/3}}=\gamma\quad\text{for some }\gamma\in(0,\infty).
\end{equation}
\end{enumerate}
\end{definition}

Let $(r_{i,N})$ be a critical sequence with limit $R$. Since the inverses converge coordinatewise, the Weyl bounds pass to the limit, and $R$ is nondecreasing with
\begin{equation}\label{eq:cproc-weyl-limit}
c_0i^{2/3}\le R_i\le C_0i^{2/3},\qquad i\ge1.
\end{equation}
In the scaled variables, the trace condition \eqref{cd-canonical} reads $\sum_iR_{i,N}^{-1}=2N^{1/3}$. We have $\sum_iR_{i,N}^{-2}\le c_0^{-2}\sum_{i\ge1}i^{-4/3}\le4c_0^{-2}$ by the Weyl bounds, and the same bound holds for $R$. In particular, $\sum_iR_i^{-2}<\infty$, while $\sum_iR_i^{-1}=\infty$ by \eqref{eq:cproc-weyl-limit}.

\paragraph{The critical window.}
For the model with $c_N=1+\sigma N^{-1/3}$, we take $A=c_NW_N$ and $r_{i,N}=p_i/2$, with the Lagrange multiplier $z=z_N(c_N)$. \Cref{cg-canonical-weyl} shows that for every $\eta>0$ there exist constants $c_0,C_0$ and events of probability at least $1-\eta$ for all large $N$ on which \eqref{cd-canonical} and \eqref{cd-weyl} hold, and that the inverse scaled half-precisions converge in distribution in $\ell^2$ to $((R_i^\sigma)^{-1})_{i\ge1}$, where
\begin{equation*}
R_1^\sigma=\frac{\varrho_\sigma}2,\qquad R_i^\sigma=\frac{\Delta_i+\varrho_\sigma}{2}\quad(i\ge2).
\end{equation*}
Here $\Delta_i=\chi_i-\chi_1$, where $(\chi_i)$ is the reflected GOE Airy point process, the limit of $N^{2/3}(2-\lambda_i)$, and $\varrho_\sigma$ is the root of $\mathscr S(\varrho_\sigma)=\sigma$ for the function $\mathscr S$ of \eqref{sp-airy-root-function}.
Almost surely, $\chi_i/(3\pi i/2)^{2/3}\to1$ by \cite[Proposition~1.4(a)]{DuHuang2026}, so that the second assertion of \eqref{cd-inverse-convergence} holds with $\gamma=\gamma_{\mathrm{GOE}}=\frac12(3\pi/2)^{2/3}$.
\Cref{sec:crit-profile} transfers the deterministic results of this section to these random sequences with a localized form of the continuous mapping theorem (\cref{lem:cprof-varying-map}), using the critical spectral conditions with fixed constants at each confidence level. We write $\rho_\sigma=\rho_{R^\sigma}$ for the limiting Gibbs law of \cref{cd-pin} in this case.

\paragraph{The rescaled unnormalized process.}
Let $B_1,\dots,B_N$ be independent standard Brownian motions with respect to a filtration $(\mathcal F_t)_{t\ge0}$, and let $Y$ be the unnormalized process of \cref{lem:proc-normalization} with the quadratic potential coefficients $\rho_i=r_{i,N}$:
\begin{equation}\label{eq:cproc-lift}
\dd Y_i=-2r_{i,N}Y_i\dd t+\sqrt{2/N}\,|Y|\dd B_i,\qquad 1\le i\le N,
\end{equation}
with an $\mathcal F_0$-measurable initial vector $Y(0)\neq0$. Parts (a) and (b) of \cref{lem:proc-normalization}, which allow any $\mathcal F_0$-measurable initial vector that is nonzero almost surely, and \eqref{eq:cproc-generator} imply that \eqref{eq:cproc-lift} has a unique strong solution, that $Y$ never vanishes, and that $X=\sqrt NY/|Y|$ is the Langevin diffusion with generator $L_A$ started from the law of $\sqrt NY(0)/|Y(0)|$. If $Y(0)=g$ is a standard Gaussian vector, then $X$ starts from $\nu_N$. We rescale time by $N^{2/3}$ and define, for $s\ge0$,
\begin{equation}\label{eq:cproc-scaling}
U_{i,N}(s)=N^{-1/6}Y_i(N^{2/3}s),\quad
Z_N(s)=N^{-2/3}|Y(N^{2/3}s)|^2,\quad
B_i^N(s)=N^{-1/3}B_i(N^{2/3}s).
\end{equation}
The $B_i^N$ are independent standard Brownian motions with respect to the filtration $\mathcal F^N_s=\mathcal F_{N^{2/3}s}$. For $i>N$, we set $U_{i,N}=0$ and let $B_i^N$ be further independent Brownian motions, independent of everything else. The rescaled eigencoordinates of the Langevin diffusion are
\begin{equation}\label{eq:cproc-normalized}
N^{-1/3}X_i(N^{2/3}s)=\frac{U_{i,N}(s)}{\sqrt{Z_N(s)}}.
\end{equation}

Let $H=-4\diag(r_{i,N})+\frac2N\mathbf1\mathbf1^\T$ be the heat matrix \eqref{cd-heat-matrix}; this is the matrix $-2\diag(p)+\frac2N\mathbf1\mathbf1^\T$ of \cref{sec:heat} with $p_i=2r_{i,N}$. Let $h(t)=e^{tH}\mathbf1$. We define the scaled kernels and the scaled mean by
\begin{equation}\label{eq:cproc-kernels}
k_{i,N}(s)=N^{-1/3}h_i(N^{2/3}s),
\qquad
\psi_N(s)=N^{-2/3}\sum_{j=1}^Nh_j(N^{2/3}s)=N^{-1/3}\sum_{j=1}^Nk_{j,N}(s).
\end{equation}
In terms of the mean $\bar h(t)=N^{-1}\sum_jh_j(t)$ of \cref{sec:heat}, we have $\psi_N(s)=N^{1/3}\bar h(N^{2/3}s)$. For $i>N$, we set $k_{i,N}=0$; all sums and suprema involving $R_{i,N}k_{i,N}$ are over $1\le i\le N$.
We recall from \cref{sec:heat} that $H$ is symmetric, has nonnegative off-diagonal entries, and is negative semidefinite with kernel spanned by $(r_{i,N}^{-1})_{i\le N}$; that $e^{tH}$ has nonnegative entries; and that $t\mapsto\mathbf1^\T e^{tH}\mathbf1$ is completely monotone, being the Laplace transform of the spectral measure of $-H$ at $\mathbf 1$.

\Cref{tab:cproc-objects} lists the objects of this section, in finite dimension and in the limit.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Finite dimension & Limit \\
\midrule
scaled half-precisions & $R_{i,N}=N^{2/3}r_{i,N}$ & $R_i$, \eqref{cd-inverse-convergence} \\
coordinates & $U_{i,N}(s)=N^{-1/6}Y_i(N^{2/3}s)$ & $U_i(s)$, \cref{cd-functional} \\
rescaled squared norm & $Z_N(s)=N^{-2/3}|Y(N^{2/3}s)|^2$ & $Z(s)=\psi_R(s)+V(s)$ \\
mean function & $\psi_N(s)=\E Z_N(s)$ for $Y(0)=g$ & $\psi_R(s)$, \cref{cd-mean} \\
kernels & $k_{i,N}(s)=N^{-1/3}h_i(N^{2/3}s)$ & $k_i(s)$, \eqref{cd-H-limit} \\
normalized coordinates & $N^{-1/3}X_i(N^{2/3}s)$ & $\xi_i(s)=U_i(s)/\sqrt{Z(s)}$ \\
Gibbs law & law of $(N^{-1/3}x_i)_{i\le N}$ under $\pi_A$ & $\rho_R$, \cref{cd-pin} \\
\bottomrule
\end{tabular}
\caption{The rescaled objects of \cref{sec:crit-process}. Times $s$ are in units of $N^{2/3}$.}
\label{tab:cproc-objects}
\end{table}

The following lemma collects the exact identities satisfied by the rescaled process. It requires only the trace condition.

\begin{lemma}[Exact identities]\label{lem:cproc-exact}
Assume \eqref{cd-canonical}, and let $Y(0)$ be an $\mathcal F_0$-measurable random vector with $Y(0)\ne0$ and $\E|Y(0)|^{2q}<\infty$ for every $q\ge1$. Then the following hold for all $s\ge0$.
\begin{enumerate}
\item We have $\sum_iU_{i,N}(s)^2=N^{1/3}Z_N(s)$, and
\begin{equation}\label{eq:cproc-scaled-sde}
\dd U_{i,N}=-2R_{i,N}U_{i,N}\dd s+\sqrt{2Z_N}\dd B_i^N.
\end{equation}
\item For every $s_0\ge0$,
\begin{multline}\label{eq:cproc-restart-finite}
Z_N(s_0+s)=\sum_{i=1}^Nk_{i,N}(s)U_{i,N}(s_0)^2\\
+\sqrt8\sum_{i=1}^N\int_0^sk_{i,N}(s-v)\sqrt{Z_N(s_0+v)}\,U_{i,N}(s_0+v)\dd B_i^N(s_0+v).
\end{multline}
\item The weighted norm $\|U_N(s)\|_{R_N}^2=\sum_iU_{i,N}(s)^2/R_{i,N}$ is a martingale, and
\begin{equation}\label{eq:cproc-weighted-martingale}
\|U_N(s)\|_{R_N}^2=\|U_N(0)\|_{R_N}^2+\sqrt8\sum_{i=1}^N\int_0^sR_{i,N}^{-1}\sqrt{Z_N(v)}\,U_{i,N}(v)\dd B_i^N(v).
\end{equation}
\item The kernels satisfy
\begin{equation}\label{eq:cproc-finite-duhamel}
k_{i,N}(s)=N^{-1/3}e^{-4R_{i,N}s}+2\int_0^se^{-4R_{i,N}(s-v)}\psi_N(v)\dd v,
\qquad
\sum_{i=1}^N\frac{k_{i,N}(s)}{R_{i,N}}=2.
\end{equation}
\item If $Y(0)=g$ is a standard Gaussian vector, then $\psi_N(s)=\E Z_N(s)$, and
\begin{equation}\label{cd-exact-radial-closure}
Z_N(s)=\psi_N(s)+I_N(s)+\Theta_N(s),
\end{equation}
where
\begin{equation}\label{eq:cproc-IN-ThetaN}
\begin{aligned}
I_N(s)&=N^{-1/3}\sum_{i=1}^Nk_{i,N}(s)(g_i^2-1),\\
\Theta_N(s)&=\sqrt8\sum_{i=1}^N\int_0^sk_{i,N}(s-v)\sqrt{Z_N(v)}\,U_{i,N}(v)\dd B_i^N(v).
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We work in the unscaled time $t$ and write $Q_i=Y_i^2$ and $\mathcal A=|Y|^2=\sum_iQ_i$; we use the letter $\mathcal A$ to distinguish the squared norm from the matrix $A$. Since the coefficients of \eqref{eq:cproc-lift} are globally Lipschitz, we have $\E\sup_{t\le T}|Y(t)|^{2q}<\infty$ for all $q$ and $T$. Every stochastic integral below with a fixed terminal time is square integrable and has mean zero, and the stochastic integrals in \eqref{eq:cproc-weighted-martingale} are true martingales. By It\^o's formula,
\begin{equation}\label{eq:cproc-square-sde}
\dd Q_i=\Big(-4r_{i,N}Q_i+\frac2N\mathcal A\Big)\dd t+2\sqrt{2/N}\,|Y|\,Y_i\dd B_i,
\end{equation}
that is, $\dd Q=HQ\dd t+\dd M$ with $\dd M_i=2\sqrt{2/N}\,|Y|\,Y_i\dd B_i$. It\^o's product rule applied to $e^{-tH}Q(t)$ gives, for $t_0\ge0$ and $t\ge0$,
\begin{equation*}
Q(t_0+t)=e^{tH}Q(t_0)+\int_{t_0}^{t_0+t}e^{(t_0+t-u)H}\dd M(u).
\end{equation*}
We multiply by $\mathbf1^\T$ and use the symmetry of $H$, which gives $\mathbf1^\T e^{tH}=h(t)^\T$. This yields
\begin{equation*}
\mathcal A(t_0+t)=\sum_ih_i(t)Q_i(t_0)+2\sqrt{2/N}\sum_i\int_{t_0}^{t_0+t}h_i(t_0+t-u)\,|Y(u)|\,Y_i(u)\dd B_i(u).
\end{equation*}
We now substitute $t_0=N^{2/3}s_0$, $t=N^{2/3}s$, $u=N^{2/3}(s_0+v)$, and use $|Y|=N^{1/3}\sqrt{Z_N}$, $Y_i=N^{1/6}U_{i,N}$, $h_i=N^{1/3}k_{i,N}$, and $\dd B_i(N^{2/3}\cdot)=N^{1/3}\dd B_i^N$. The powers of $N$ in the stochastic integral are $N^{-2/3}\cdot N^{-1/2}\cdot N^{1/3}\cdot N^{1/3}\cdot N^{1/6}\cdot N^{1/3}=1$, and those in the first term are $N^{-2/3}\cdot N^{1/3}\cdot N^{1/3}=1$. This proves \eqref{eq:cproc-restart-finite}. The identity $\sum_iU_{i,N}^2=N^{1/3}Z_N$ and \eqref{eq:cproc-scaled-sde} follow from the definitions in the same way.

Since $(r_{i,N}^{-1})$ spans the kernel of the symmetric matrix $H$, we have $\sum_ir_{i,N}^{-1}(HQ)_i=0$. Then $\sum_iQ_i/r_{i,N}$ is a martingale with differential $\sum_ir_{i,N}^{-1}\dd M_i$, and rescaling gives \eqref{eq:cproc-weighted-martingale}. For the same reason, $\frac{\dd}{\dd t}\sum_ih_i(t)/r_{i,N}=0$. Hence $\sum_ih_i(t)/r_{i,N}=\sum_ir_{i,N}^{-1}=2N$, where we used \eqref{cd-canonical}. After rescaling, we obtain the second identity in \eqref{eq:cproc-finite-duhamel}. The $i$th coordinate of $h'=Hh$ reads $h_i'=-4r_{i,N}h_i+\frac2N\sum_jh_j$, with $h_i(0)=1$; solving this linear equation and rescaling gives the first identity in \eqref{eq:cproc-finite-duhamel}.

Finally, let $Y(0)=g$. Taking expectations in the identity for $\mathcal A$ with $t_0=0$, and using $\E g_i^2=1$, we find $\E\mathcal A(t)=\sum_ih_i(t)$, that is, $\E Z_N(s)=\psi_N(s)$. With $s_0=0$, the first term of \eqref{eq:cproc-restart-finite} is $N^{-1/3}\sum_ik_{i,N}(s)g_i^2=\psi_N(s)+I_N(s)$, which proves \eqref{cd-exact-radial-closure}.
\end{proof}

We use \eqref{eq:cproc-restart-finite} with $s_0=0$ for the process started from $\nu_N$.

We use the following elementary sums repeatedly. Here and below, $C$ denotes a large constant and $c_*$ a small positive constant; they depend only on the parameters indicated, and their values may change from line to line.

\begin{lemma}[Sums over the scaled half-precisions]\label{lem:cproc-sums}
Let $(R_i)_{i\in I}$ be positive numbers, indexed by $I=\{1,\dots,N\}$ or $I=\{1,2,\dots\}$, with $R_i\ge c_0i^{2/3}$ for all $i\in I$. There exists $C=C(c_0)$ such that for all $t,h>0$,
\begin{gather}
\sum_{i\in I}\frac{e^{-4R_it}}{R_i}\le Ct^{-1/2},\qquad
\sum_{i\in I}e^{-4R_it}\le Ct^{-3/2},\label{eq:cproc-sum-exp}\\
\sum_{i\in I}\frac{1}{(1+R_it)^2}\le Ct^{-3/2},\qquad
\sum_{i\in I}\frac{1}{R_i(1+R_it)^2}\le Ct^{-1/2},\label{eq:cproc-sum-rational}\\
\sum_{i\in I}\frac{\min\{1,R_ih\}^2}{R_i^2}\le C\sqrt h,\qquad
\sum_{i\in I}\frac{\min\{h,R_i^{-1}\}}{R_i}\le C\sqrt h.\label{eq:cproc-sum-increment}
\end{gather}
Moreover, for every $p>2$ there exists $C=C(c_0,p)$ such that for all $J\ge1$,
\begin{equation}\label{eq:cproc-sum-tail}
\sum_{i>J}\frac{\log(2+R_i)}{R_i^3}\le C\frac{\log(2+J)}{J},
\qquad
\sum_{i>J}R_i^{-2+1/p}\le CJ^{-1/3+2/(3p)}.
\end{equation}
\end{lemma}

\begin{proof}
Each summand has the form $f(R_i)$ for a nonnegative nonincreasing function $f$ on $(0,\infty)$. Using $R_i\ge c_0i^{2/3}$, we have
\begin{equation*}
\sum_{i\in I}f(R_i)\le\sum_{i\ge1}f(c_0i^{2/3})\le\int_0^\infty f(c_0x^{2/3})\dd x=\frac32c_0^{-3/2}\int_0^\infty f(y)\,y^{1/2}\dd y,
\end{equation*}
where we substituted $y=c_0x^{2/3}$. For the six functions in \eqref{eq:cproc-sum-exp}--\eqref{eq:cproc-sum-increment}, the last integral equals, respectively, $\sqrt\pi\,(4t)^{-1/2}$, $(\sqrt\pi/2)(4t)^{-3/2}$, $\frac\pi2t^{-3/2}$, $\frac\pi2t^{-1/2}$, $\frac83\sqrt h$, and $4\sqrt h$. For the last two, we split the integral at $y=1/h$. The bounds \eqref{eq:cproc-sum-tail} follow in the same way from $\sum_{i>J}f(c_0i^{2/3})\le\int_J^\infty f(c_0x^{2/3})\dd x$, using $\log(2+c_0x^{2/3})\le C\log(2+x)$ and that $\frac43-\frac2{3p}>1$ for $p>2$.
\end{proof}

\section{Moment and kernel bounds at the critical scale}\label{sec:cproc-bounds}

The next lemma restates the heat estimates of \cref{cd-heat-profiles} and the moment bounds of \cref{cd-lift-moments} in the rescaled variables, and adds bounds on the derivatives of the kernels. Throughout, $N^{-2/3}$ plays the role of a short-time cutoff: in the rescaled time, $s+N^{-2/3}$ corresponds to $(1+t)N^{-2/3}$ in the original time $t=N^{2/3}s$.

\begin{lemma}[Moment and kernel bounds]\label{lem:cproc-bounds}
Let $(r_{i,N})$ satisfy \eqref{cd-canonical} and \eqref{cd-weyl}, and fix $K>0$. There exist $C,c_*>0$, depending only on $c_0,C_0,K$, such that for all $N\in\mathcal N$, $0\le s\le K$, and $1\le i\le N$,
\begin{gather}
\frac{c_*}{\sqrt{s+N^{-2/3}}}\le\psi_N(s)\le\frac{C}{\sqrt{s+N^{-2/3}}},
\qquad
|\psi_N'(s)|\le\frac{C}{(s+N^{-2/3})^{3/2}},\label{eq:cproc-psiN-bounds}\\
\frac{c_*\sqrt{s+N^{-2/3}}}{1+R_{i,N}s}\le k_{i,N}(s)\le\frac{C\sqrt{s+N^{-2/3}}}{1+R_{i,N}s},
\qquad
|k_{i,N}'(s)|\le\frac{C}{\sqrt{s+N^{-2/3}}\,(1+R_{i,N}s)},\label{cd-kernel-bounds}\\
\sum_{j=1}^Nk_{j,N}(s)^2\le\frac{C}{(s+N^{-2/3})^{1/2}},
\qquad
\sum_{j=1}^Nk_{j,N}'(s)^2\le\frac{C}{(s+N^{-2/3})^{5/2}}.\label{eq:cproc-kernel-sums}
\end{gather}
Moreover, for every $p>0$ there exist $C_p$ and $N_0$, depending only on $c_0,C_0,K,p$, such that the following holds. If $Y(0)=g$ is a standard Gaussian vector, then for all $N\ge N_0$, $0\le s\le K$, and $1\le i\le N$,
\begin{equation}\label{cd-scaled-moments}
\begin{gathered}
\|Z_N(s)\|_p\le\frac{C_p}{\sqrt{s+N^{-2/3}}},\qquad
\E Z_N(s)^{-p}\le C_p(s+N^{-2/3})^{p/2},\\
\|U_{i,N}(s)^2\|_p\le\frac{C_p\sqrt{s+N^{-2/3}}}{1+R_{i,N}s},\qquad
\|Z_N(s)U_{i,N}(s)^2\|_p\le\frac{C_p}{1+R_{i,N}s}.
\end{gathered}
\end{equation}
Here $\|F\|_p=(\E|F|^p)^{1/p}$.
\end{lemma}

\begin{proof}
We write $t=N^{2/3}s$, so that $1+t=N^{2/3}(s+N^{-2/3})$ and $r_{i,N}t=R_{i,N}s$.

\paragraph{Step 1: two-sided bounds.}
By \cref{cd-heat-profiles}, uniformly in $0\le t\le KN^{2/3}$, we have $\sum_jh_j(t)\asymp N(1+t)^{-1/2}$ and $h_i(t)\asymp(1+t)^{1/2}(1+r_{i,N}t)^{-1}$, with constants depending only on $c_0,C_0,K$. Multiplying by $N^{-2/3}$ and $N^{-1/3}$, respectively, gives the two-sided bounds in \eqref{eq:cproc-psiN-bounds} and \eqref{cd-kernel-bounds}.

\paragraph{Step 2: the derivative of $\psi_N$.}
The function $\psi_N$ is completely monotone, so $\psi_N(s)=\int e^{-\lambda s}\,\mathfrak m(\dd\lambda)$ for a positive measure $\mathfrak m$ on $[0,\infty)$. Using $\lambda e^{-\lambda s/2}\le 2/(es)$, we find $|\psi_N'(s)|\le 2s^{-1}\psi_N(s/2)$. If $s\ge N^{-2/3}$, then $s+N^{-2/3}\le2s$, and by Step 1 we have $|\psi_N'(s)|\le Cs^{-3/2}\le C(s+N^{-2/3})^{-3/2}$. If $s\le N^{-2/3}$, then $\psi_N'(s)=\mathbf1^\T He^{tH}\mathbf1$ with $t\le1$. Since $e^{tH}$ is a contraction and $\|H\|\le4\max_ir_{i,N}+2\le4C_0+2$, we find $|\psi_N'(s)|\le(4C_0+2)N=(4C_0+2)(N^{-2/3})^{-3/2}$, which is at most $C(s+N^{-2/3})^{-3/2}$.

\paragraph{Step 3: the derivative of $k_{i,N}$.}
Fix $i$ and abbreviate $R=R_{i,N}$ and $k=k_{i,N}$. Differentiating \eqref{eq:cproc-finite-duhamel}, we have $k'=-4Rk+2\psi_N$. Suppose first that $Rs\le1$. Using also $RN^{-2/3}=r_{i,N}\le C_0$, we find $R(s+N^{-2/3})\le1+C_0$, and Step 1 gives
\begin{equation*}
|k'(s)|\le4Rk(s)+2\psi_N(s)\le\frac{4CR(s+N^{-2/3})+2C}{\sqrt{s+N^{-2/3}}}\le\frac{C}{\sqrt{s+N^{-2/3}}},
\end{equation*}
which is the claim, since $1+Rs\le2$. Suppose next that $Rs>1$. Then $s\ge R^{-1}\ge N^{-2/3}/C_0$, which gives $s+N^{-2/3}\le(1+C_0)s$. Since $8R\int_0^se^{-4R(s-v)}\dd v=2(1-e^{-4Rs})$, we may write $2\psi_N(s)=8R\int_0^se^{-4R(s-v)}\psi_N(s)\dd v+2\psi_N(s)e^{-4Rs}$, and \eqref{eq:cproc-finite-duhamel} gives
\begin{equation}\label{eq:cproc-kprime-split}
k'(s)=\big(2\psi_N(s)-4RN^{-1/3}\big)e^{-4Rs}-8R\int_0^se^{-4R(s-v)}\big(\psi_N(v)-\psi_N(s)\big)\dd v.
\end{equation}
This subtraction is the point of the argument: estimating the two terms of $k'=-4Rk+2\psi_N$ separately would lose a factor $Rs$. On $[s/2,s]$, we have $|\psi_N(v)-\psi_N(s)|\le C(s-v)s^{-3/2}$ by Step 2, and $8R\int_0^\infty\ell e^{-4R\ell}\dd\ell=(2R)^{-1}$; this part of the integral is at most $C(Rs^{3/2})^{-1}\le Cs^{-1/2}(1+Rs)^{-1}$. On $[0,s/2]$, we have $0\le\psi_N(v)-\psi_N(s)\le\psi_N(v)$, and $\int_0^{s/2}\psi_N\le C\sqrt s$ by Step 1; this part is at most $CR\sqrt se^{-2Rs}\le Cs^{-1/2}(1+Rs)^{-1}$, because $(Rs)(1+Rs)e^{-2Rs}$ is bounded. For the first term in \eqref{eq:cproc-kprime-split}, we use $\psi_N(s)\le Cs^{-1/2}$ and $N^{-1/3}\le\sqrt{C_0/R}$, which give
\begin{equation*}
\big|2\psi_N(s)-4RN^{-1/3}\big|e^{-4Rs}\le Cs^{-1/2}\big(1+(Rs)^{1/2}\big)e^{-4Rs}\le\frac{C}{\sqrt s\,(1+Rs)}.
\end{equation*}
Combining these bounds with $s\asymp s+N^{-2/3}$ proves the derivative bound in \eqref{cd-kernel-bounds}.

\paragraph{Step 4: the sums.}
Using \eqref{cd-kernel-bounds}, we have $\sum_jk_{j,N}(s)^2\le C(s+N^{-2/3})\sum_j(1+R_{j,N}s)^{-2}$. If $s\ge N^{-2/3}$, then \eqref{eq:cproc-sum-rational} bounds the last sum by $Cs^{-3/2}$, and $s+N^{-2/3}\le2s$. If $s<N^{-2/3}$, then the sum has at most $N=(N^{-2/3})^{-3/2}$ terms. In both cases, the sum is at most $C(s+N^{-2/3})^{-3/2}$, which gives the first bound in \eqref{eq:cproc-kernel-sums}. The second bound follows in the same way from the derivative bound in \eqref{cd-kernel-bounds}.

\paragraph{Step 5: moments.}
Let $Y(0)=g$ and $\mathcal A=|Y|^2$. By \cref{cd-lift-moments}, for every $p>0$ there exist $C_p$ and $N_0$ such that for $N\ge N_0$ and $0\le t\le KN^{2/3}$,
\begin{equation*}
\E\Big[\frac{\mathcal A(t)}{\sum_jh_j(t)}\Big]^p+\E\Big[\frac{\sum_jh_j(t)}{\mathcal A(t)}\Big]^p\le C_p,
\end{equation*}
and, for $p\ge1$, $\|Y_i(t)^2\|_p\le C_ph_i(t)$. Since $Z_N(s)/\psi_N(s)=\mathcal A(t)/\sum_jh_j(t)$, Step 1 implies the first two bounds in \eqref{cd-scaled-moments}. Using $U_{i,N}(s)^2=N^{-1/3}Y_i(t)^2$, we have $\|U_{i,N}(s)^2\|_p\le C_pk_{i,N}(s)$ for $p\ge1$, and the third bound follows from Step 1; for $p<1$ it follows from the case $p=1$. The fourth bound follows from the first and third by the Cauchy--Schwarz inequality, $\|Z_NU_{i,N}^2\|_p\le\|Z_N\|_{2p}\|U_{i,N}^2\|_{2p}$.
\end{proof}

\section{The mean function}\label{sec:cproc-mean}

For a positive sequence $R=(R_i)_{i\ge1}$ with $\sum_iR_i^{-2}<\infty$, we define
\begin{equation}\label{eq:cproc-Lambda}
\Lambda_R(p)=\frac p8\sum_{i\ge1}\frac{1}{R_i(R_i+p/4)}=\frac12\sum_{i\ge1}\Big(\frac1{R_i}-\frac{1}{R_i+p/4}\Big),\qquad p\ge0.
\end{equation}
The function $\Lambda_R$ is finite, continuous, and increasing, with $\Lambda_R(0)=0$. If $\sum_iR_i^{-1}=\infty$, then $\Lambda_R(p)\to\infty$ as $p\to\infty$, by monotone convergence in the second expression. For finite vectors $(R_{i,N})_{i\le N}$, we write $\Lambda_N$ for the same expression with the sum over $i\le N$. We write $\mathcal Lf(p)=\int_0^\infty e^{-ps}f(s)\dd s$ for the Laplace transform.

\begin{lemma}[The mean function]\label{cd-mean}
Let $(r_{i,N})$ be a critical sequence with limit $R$. There exists a unique continuous function $\psi_R\colon(0,\infty)\to(0,\infty)$ such that
\begin{equation}\label{cd-mean-transform}
\int_0^\infty e^{-ps}\psi_R(s)\dd s=\frac{1}{2\Lambda_R(p)},\qquad p>0.
\end{equation}
The function $\psi_R$ is completely monotone. For every $j\ge0$, the derivatives $\psi_N^{(j)}$ converge to $\psi_R^{(j)}$ uniformly on compact subsets of $(0,\infty)$. For every $i\ge1$, $k_{i,N}$ converges uniformly on compact subsets of $[0,\infty)$ to
\begin{equation}\label{cd-H-limit}
k_i(s)=2\int_0^se^{-4R_i(s-v)}\psi_R(v)\dd v.
\end{equation}
Finally, with $\gamma$ as in \eqref{cd-inverse-convergence},
\begin{equation}\label{cd-mean-endpoints}
\lim_{s\downarrow0}\sqrt s\,\psi_R(s)=\psi_*,\qquad\psi_*=\frac{4\gamma^{3/2}}{3\pi^{3/2}},
\qquad\text{and}\qquad
\lim_{s\to\infty}\psi_R(s)=\frac{4}{\sum_iR_i^{-2}}.
\end{equation}
\end{lemma}

The function $\psi_R$ depends only on $R$, and not on the critical sequence converging to $R$. For the GOE value $\gamma_{\mathrm{GOE}}=\frac12(3\pi/2)^{2/3}$, we have $\gamma_{\mathrm{GOE}}^{3/2}=3\pi/2^{5/2}$ and hence $\psi_*=1/\sqrt{2\pi}$.

\begin{proof}
We first derive the Laplace transform of $\psi_N$, then prove compactness of $(\psi_N)$, identify the limit through its transform, and finally compute the two asymptotics in \eqref{cd-mean-endpoints}.

\paragraph{Step 1: the transform of $\psi_N$.}
Let $\bar h(t)=N^{-1}\sum_jh_j(t)$, so that $\psi_N(s)=N^{1/3}\bar h(N^{2/3}s)$, and let
\begin{equation*}
\mathsf G(\lambda)=\frac2N\sum_{i=1}^N\frac{1}{\lambda+4r_{i,N}},\qquad\lambda>0.
\end{equation*}
We recall from \eqref{cd-renewal-resolvent} that the Laplace transform of $\bar h$ is $\mathsf G(\lambda)/(2(1-\mathsf G(\lambda)))$, and
\begin{equation*}
1-\mathsf G(\lambda)=\frac{\lambda}{2N}\sum_{i=1}^N\frac{1}{r_{i,N}(\lambda+4r_{i,N})};
\end{equation*}
the last identity follows from \eqref{cd-canonical} by writing $1=\frac1N\sum_i(2r_{i,N})^{-1}$. Substituting $t=N^{2/3}s$, we find that $\mathcal L\psi_N(p)$ equals $N^{-1/3}$ times the Laplace transform of $\bar h$ at $\lambda=pN^{-2/3}$. At this $\lambda$, we have $1-\mathsf G(\lambda)=N^{-1/3}\Lambda_N(p)$, and therefore
\begin{equation}\label{eq:cproc-LpsiN}
\mathcal L\psi_N(p)=\frac{\mathsf G(pN^{-2/3})}{2\Lambda_N(p)}=\frac{1}{2\Lambda_N(p)}-\frac{1}{2N^{1/3}},\qquad p>0.
\end{equation}

\paragraph{Step 2: convergence of $\Lambda_N$.}
Let $u_{i,N}=R_{i,N}^{-1}$ and $u_i=R_i^{-1}$. Then $\Lambda_N(p)=\frac p8\sum_ig_p(u_{i,N})$ with $g_p(u)=u^2/(1+pu/4)$. A direct computation gives $g_p'(u)=(2u+pu^2/4)(1+pu/4)^{-2}\in[0,2u]$ for $u,p\ge0$. It follows that $|g_p(u)-g_p(w)|\le2\max\{u,w\}|u-w|$, and by the Cauchy--Schwarz inequality we obtain
\begin{equation*}
\Big|\sum_ig_p(u_{i,N})-\sum_ig_p(u_i)\Big|\le2\big(\|u_N\|_{\ell^2}+\|u\|_{\ell^2}\big)\|u_N-u\|_{\ell^2}.
\end{equation*}
Then \eqref{cd-inverse-convergence} implies that $\Lambda_N\to\Lambda_R$ uniformly on bounded subsets of $[0,\infty)$. Then \eqref{eq:cproc-LpsiN} implies that $\mathcal L\psi_N(p)\to(2\Lambda_R(p))^{-1}$ for every $p>0$, uniformly on compact subsets of $(0,\infty)$.

\paragraph{Step 3: compactness.}
Let $f$ be a completely monotone function, $f(s)=\int e^{-\lambda s}\mathfrak m(\dd\lambda)$. Since $f$ is nonincreasing, $f(s)se^{-ps}\le\int_0^se^{-pv}f(v)\dd v\le\mathcal Lf(p)$, so that
\begin{equation}\label{eq:cproc-cm-bounds}
f(s)\le\frac{e^{ps}}{s}\,\mathcal Lf(p),\qquad
|f^{(j)}(s)|=\int\lambda^je^{-\lambda s}\,\mathfrak m(\dd\lambda)\le j!\Big(\frac2s\Big)^jf(s/2),
\end{equation}
where in the second bound we used $\lambda^je^{-\lambda s/2}\le(2j/(es))^j\le j!(2/s)^j$. Using Step 2 and the first bound in \eqref{eq:cproc-cm-bounds} with $p=2/s_0$, we find that $\sup_N\psi_N(s_0/2)<\infty$ for every $s_0>0$; the second bound then shows that every derivative of $\psi_N$ is bounded on $[s_0,\infty)$, uniformly in large $N$. By the Arzel\`a--Ascoli theorem and a diagonal argument, every subsequence of $(\psi_N)$ has a further subsequence along which all derivatives converge uniformly on compact subsets of $(0,\infty)$. Each limit $\psi$ is nonnegative and completely monotone, since $(-1)^j\psi_N^{(j)}\ge0$ for all $j$.

\paragraph{Step 4: identification of the limit.}
Let $\psi$ be such a subsequential limit, and fix $p>0$. For $0<\delta<K$, we split $\mathcal L\psi_N(p)$ into integrals over $[0,\delta]$, $[\delta,K]$, and $[K,\infty)$. Using \eqref{eq:cproc-psiN-bounds}, we have $\int_0^\delta\psi_N\le2C\sqrt{\delta+N^{-2/3}}$. The tail satisfies $\int_K^\infty e^{-ps}\psi_N(s)\dd s\le e^{-pK/2}\mathcal L\psi_N(p/2)$, since $\psi_N$ is nonnegative, and this is at most $Ce^{-pK/2}$ for large $N$ by Step 2. On $[\delta,K]$, $\psi_N\to\psi$ uniformly along the subsequence. Letting $N\to\infty$, then $\delta\downarrow0$ and $K\to\infty$, and using Fatou's lemma for the integrability of $\psi$ near zero, we find that $\mathcal L\psi(p)=(2\Lambda_R(p))^{-1}$ for every $p>0$. A continuous function on $(0,\infty)$ whose Laplace transform is finite on $(0,\infty)$ is determined by it \cite[Section~XIII.1, corollary on p.~433]{Feller1971}.
All subsequential limits therefore coincide, the whole sequence $(\psi_N)$ converges together with all derivatives, and the limit $\psi_R$ is the unique continuous function satisfying \eqref{cd-mean-transform}. It is completely monotone by Step 3, and positive by the second limit in \eqref{cd-mean-endpoints}, which we prove below.

For the kernels, we use \eqref{eq:cproc-finite-duhamel}. For fixed $i$, we have $R_{i,N}\to R_i$, the term $N^{-1/3}e^{-4R_{i,N}s}$ tends to zero uniformly, and the integral $2\int_0^se^{-4R_{i,N}(s-v)}\psi_N(v)\dd v$ converges to $k_i(s)$ uniformly for $s$ in compact subsets of $[0,\infty)$. Indeed, the contribution of $v\in[0,\delta]$ is at most $2\int_0^\delta\psi_N\le C\sqrt{\delta+N^{-2/3}}$ for both $\psi_N$ and $\psi_R$, and on $[\delta,K]$ the integrands converge uniformly.

\paragraph{Step 5: the asymptotic as $s\downarrow0$.}
We first show that
\begin{equation}\label{eq:cproc-Lambda-asymptotic}
\lim_{p\to\infty}\sqrt p\sum_{i\ge1}\frac{1}{R_i(R_i+p/4)}=3\pi\gamma^{-3/2}.
\end{equation}
Fix $\epsilon\in(0,1)$ and choose $i_0$ such that $(1-\epsilon)\gamma i^{2/3}\le R_i\le(1+\epsilon)\gamma i^{2/3}$ for $i\ge i_0$. The terms with $i<i_0$ contribute at most $4p^{-1/2}\sum_{i<i_0}R_i^{-1}\to0$. Since the function $x\mapsto(x(x+p/4))^{-1}$ is decreasing, we may compare the remaining terms, for $a=(1\pm\epsilon)\gamma$, with
\begin{equation*}
\sqrt p\sum_{i\ge i_0}\frac{1}{ai^{2/3}(ai^{2/3}+p/4)}.
\end{equation*}
The summand is decreasing in $i$, so this sum differs from the integral of the same function over $[i_0,\infty)$ by at most its value at $i=i_0$, which tends to zero. The integral over $[0,i_0]$ is at most $\sqrt p\int_0^{i_0}4(apx^{2/3})^{-1}\dd x\to0$. Finally, the substitution $r=ax^{2/3}$ gives
\begin{equation*}
\sqrt p\int_0^\infty\frac{\dd x}{ax^{2/3}(ax^{2/3}+p/4)}=\frac32a^{-3/2}\sqrt p\int_0^\infty\frac{r^{-1/2}\dd r}{r+p/4}=\frac32a^{-3/2}\cdot2\pi=3\pi a^{-3/2},
\end{equation*}
where we used $\int_0^\infty r^{-1/2}(r+b)^{-1}\dd r=\pi b^{-1/2}$ with $b=p/4$. Letting $\epsilon\downarrow0$ proves \eqref{eq:cproc-Lambda-asymptotic}. By \eqref{cd-mean-transform}, we obtain
\begin{equation}\label{eq:cproc-Lpsi-asymptotic}
\mathcal L\psi_R(p)=\frac{1}{2\Lambda_R(p)}\sim C_*p^{-1/2}\quad(p\to\infty),\qquad C_*=\frac{4\gamma^{3/2}}{3\pi}.
\end{equation}
The function $\psi_R$ is nonnegative and nonincreasing. By Karamata's Tauberian theorem for Laplace transforms at infinity \cite[Section~XIII.5, Theorems~2 and~3, p.~445]{Feller1971}, \eqref{eq:cproc-Lpsi-asymptotic} implies that $F(h)=\int_0^h\psi_R(s)\dd s$ satisfies $F(h)\sim C_*h^{1/2}/(\sqrt\pi/2)=2C_*\pi^{-1/2}h^{1/2}$ as $h\downarrow0$.
For completeness, we recall the argument. For $h>0$, let $\nu_h$ be the measure on $[0,\infty)$ with $\nu_h([0,x])=h^{-1/2}F(hx)$. Its Laplace transform at $q>0$ is $h^{-1/2}\mathcal L\psi_R(q/h)$, which tends to $C_*q^{-1/2}$ as $h\downarrow0$, the Laplace transform of the measure $C_*\pi^{-1/2}x^{-1/2}\dd x$. By the extended continuity theorem for Laplace transforms \cite[Section~XIII.1, Theorem~2a, p.~433]{Feller1971}, $\nu_h$ converges vaguely to this measure, which has no atoms; hence $h^{-1/2}F(h)\to2C_*\pi^{-1/2}$. We now pass from $F$ to $\psi_R$ by monotonicity. For $\lambda>1$,
\begin{equation*}
\frac{F(\lambda h)-F(h)}{(\lambda-1)h}\le\psi_R(h)\le\frac{F(h)-F(h/\lambda)}{(1-\lambda^{-1})h}.
\end{equation*}
Multiplying by $\sqrt h$ and letting $h\downarrow0$, the left and right sides tend to $2C_*\pi^{-1/2}(\lambda^{1/2}-1)/(\lambda-1)$ and $2C_*\pi^{-1/2}(1-\lambda^{-1/2})/(1-\lambda^{-1})$. Letting $\lambda\downarrow1$, both tend to $C_*\pi^{-1/2}$. This proves the first limit in \eqref{cd-mean-endpoints}, with $\psi_*=C_*\pi^{-1/2}=4\gamma^{3/2}/(3\pi^{3/2})$.

\paragraph{Step 6: the limit as $s\to\infty$.}
The limit $\ell=\lim_{s\to\infty}\psi_R(s)$ exists because $\psi_R$ is nonincreasing and nonnegative. For $K>0$, we have $p\int_0^Ke^{-ps}\psi_R\le p\int_0^K\psi_R\to0$ as $p\downarrow0$, while $p\int_K^\infty e^{-ps}\psi_R(s)\dd s$ lies between $\ell e^{-pK}$ and $\psi_R(K)e^{-pK}$. Letting $p\downarrow0$ and then $K\to\infty$, we find $\ell=\lim_{p\downarrow0}p\mathcal L\psi_R(p)$. Using monotone convergence, we find that $\Lambda_R(p)/p\to\frac18\sum_iR_i^{-2}$ as $p\downarrow0$. We conclude that $\ell=4/\sum_iR_i^{-2}$, which is positive. This completes the proof.
\end{proof}

The finite-dimensional analog of the second limit in \eqref{cd-mean-endpoints} is the weight of the zero mode of $H$: $\lim_{s\to\infty}\psi_N(s)=4/\sum_iR_{i,N}^{-2}$.

\begin{lemma}[The limiting kernels]\label{lem:cproc-limit-kernels}
Let $(r_{i,N})$ be a critical sequence with limit $R$, and fix $K>0$. There exist $C,c_*>0$, depending only on $c_0,C_0,K$, such that for all $0<t\le K$ and all $i\ge1$,
\begin{gather}
\frac{c_*}{\sqrt t}\le\psi_R(t)\le\frac{C}{\sqrt t},\qquad|\psi_R'(t)|\le\frac{C}{t^{3/2}},\label{eq:cproc-psiR-bounds}\\
\frac{c_*\sqrt t}{1+R_it}\le k_i(t)\le\frac{C\sqrt t}{1+R_it},\qquad|k_i'(t)|\le\frac{C}{\sqrt t\,(1+R_it)},\label{eq:cproc-kernel-limit-bounds}\\
\sum_ik_i(t)^2\le\frac{C}{\sqrt t},\qquad\sum_ik_i'(t)^2\le\frac{C}{t^{5/2}}.\label{eq:cproc-kernel-limit-sums}
\end{gather}
Moreover, for $0<t\le K$ and $u>0$,
\begin{equation}\label{cd-kernel-smoothing}
\sup_{i\ge1}R_ik_i(t)^2\le C,\qquad
\sum_{i\ge1}k_i(t)^2e^{-4R_iu}\le\frac{Ct}{(t+u)^{3/2}},
\end{equation}
and for all $t>0$,
\begin{equation}\label{cd-canonical-weighted-kernel}
\sum_{i\ge1}\frac{k_i(t)}{R_i}=2.
\end{equation}
\end{lemma}

\begin{proof}
The bounds \eqref{eq:cproc-psiR-bounds} and \eqref{eq:cproc-kernel-limit-bounds} follow from \eqref{eq:cproc-psiN-bounds} and \eqref{cd-kernel-bounds} by letting $N\to\infty$, using \cref{cd-mean}, $R_{i,N}\to R_i$, and, for the derivatives, $k_{i,N}'=-4R_{i,N}k_{i,N}+2\psi_N\to-4R_ik_i+2\psi_R=k_i'$. The sums \eqref{eq:cproc-kernel-limit-sums} follow from \eqref{eq:cproc-kernel-limit-bounds}, \eqref{eq:cproc-weyl-limit}, and \eqref{eq:cproc-sum-rational}. The first bound in \eqref{cd-kernel-smoothing} follows from $R_ik_i(t)^2\le C^2R_it(1+R_it)^{-2}\le C^2$. For the second, if $u\le t$, it follows from the first bound in \eqref{eq:cproc-kernel-limit-sums} and $(t+u)^{3/2}\le(2t)^{3/2}$; if $u>t$, it follows from $k_i(t)^2\le C^2t$, \eqref{eq:cproc-sum-exp}, and $u^{-3/2}\le2^{3/2}(t+u)^{-3/2}$. Finally, by \eqref{eq:cproc-finite-duhamel}, $\sum_ik_{i,N}(t)/R_{i,N}=2$ for every $N$. For fixed $t>0$, each term converges to $k_i(t)/R_i$, and by \eqref{cd-kernel-bounds} we have the summable bound $k_{i,N}(t)/R_{i,N}\le C\sqrt{K+1}\,(tR_{i,N}^2)^{-1}\le C\sqrt{K+1}\,t^{-1}c_0^{-2}i^{-4/3}$, uniformly in $N$. We obtain \eqref{cd-canonical-weighted-kernel} by dominated convergence.
\end{proof}

By Tonelli's theorem, $\sum_ik_i(t)/R_i=2\int_0^t\psi_R(v)\Sigma_R(t-v)\dd v$, where
\begin{equation}\label{eq:cproc-Sigma}
\Sigma_R(t)=\sum_{i\ge1}\frac{e^{-4R_it}}{R_i},\qquad t>0.
\end{equation}
In other words, \eqref{cd-canonical-weighted-kernel} states that the mean function solves the Volterra equation $\int_0^t\psi_R(v)\Sigma_R(t-v)\dd v=1$ for $t>0$. In finite dimension, the corresponding object is the renewal equation for $\sum_jh_j$ behind \eqref{cd-renewal-resolvent}. This renewal equation is the finite-dimensional analog of the scalar Volterra equation for the spherical constraint derived by Cugliandolo and Dean \cite[(II.4), (II.6)--(II.7)]{CugliandoloDean1995} for the dynamics with a deterministic Lagrange multiplier in the thermodynamic limit, and the equation above is its rescaled limit at the critical temperature. In our setting, the mean function describes only the mean of the random amplitude $Z$ of the critical limit process.

\section{A clipped system and uniqueness}\label{sec:cproc-clipped}

The critical limit process is obtained in \cref{sec:cproc-construction} as a limit point of the rescaled processes, and its law is identified through a uniqueness statement for the limiting equations. These equations are singular in two ways: the noise amplitude $\sqrt{2Z}$ is not Lipschitz near zero and is unbounded at the entrance, and the equation for $Z$ involves infinitely many stochastic integrals. We first solve a clipped version of the equations, in which the noise amplitude and a weighted norm of the coordinates are truncated, by a contraction argument. We then show that every solution of the untruncated equations agrees with the clipped solutions up to the time at which the truncation becomes active.

\paragraph{The weighted space.}
For a positive sequence $R$, let $E_R$ be the Hilbert space of real sequences $u=(u_i)_{i\ge1}$ with
\begin{equation*}
\|u\|_R^2=\sum_{i\ge1}\frac{u_i^2}{R_i}<\infty.
\end{equation*}
If $R$ satisfies \eqref{eq:cproc-weyl-limit}, then $\|\cdot\|_R$ is equivalent to the norm $(\sum_iu_i^2i^{-2/3})^{1/2}$, with constants depending only on $c_0,C_0$; in particular, the sets $E_R$ coincide for all such $R$. The Borel $\sigma$-field of $E_R$ is the trace of the product $\sigma$-field of $\R^{\N}$, since the coordinates are continuous on $E_R$ and $\|u-w\|_R$ is a supremum of countably many finite sums.

\begin{definition}[Entrance solutions]\label{def:cproc-solution}
Let $R$ be a positive nondecreasing sequence with $R_i/i^{2/3}\to\gamma\in(0,\infty)$, let $\psi=\psi_R$ and $(k_i)$ be the mean and kernels of \cref{cd-mean}, and let $K>0$. Let $(\Omega,\mathcal F,(\mathcal F_t)_{t\in[0,K]},\PP)$ be a filtered probability space satisfying the usual conditions, carrying a sequence $B=(B_i)_{i\ge1}$ of independent $(\mathcal F_t)$-Brownian motions.
An entrance solution on $[0,K]$ is a pair $(U,V)$ of adapted processes, $U=(U_i)_{i\ge1}$, with the following properties. Each $U_i$ is continuous with $U_i(0)=0$. The process $V$ is continuous with $V(0)=0$, and $Z=\psi+V$ is positive on $(0,K]$. For $t\in(0,K]$, $U(t)\in E_R$; the map $t\mapsto U(t)$ is continuous from $(0,K]$ into $E_R$; and $\|U(t)\|_R^2\to2$ as $t\downarrow0$. Finally, for every $t\in[0,K]$, almost surely,
\begin{equation}\label{eq:cproc-entrance-system}
\begin{aligned}
U_i(t)&=\sqrt2\int_0^te^{-2R_i(t-v)}\sqrt{Z(v)}\dd B_i(v),\qquad i\ge1,\\
V(t)&=\sqrt8\sum_{i\ge1}\int_0^tk_i(t-v)\sqrt{Z(v)}\,U_i(v)\dd B_i(v),
\end{aligned}
\end{equation}
where the series converges in probability.
A global entrance solution is a pair defined on $[0,\infty)$ that is an entrance solution on $[0,K]$ for every $K$.
\end{definition}

The stochastic integrals are well defined. We have $\sqrt t\,Z(t)\to\psi_*$ as $t\downarrow0$, because $V$ is continuous with $V(0)=0$; hence $Z$ is integrable on $[0,K]$, and the integrands $k_i(t-v)^2Z(v)U_i(v)^2$ are integrable in $v$ as well.

We introduce the clipping maps. Let $\omega(t)=t^{-1/2}$ for $t>0$, and let $m>1$. We set
\begin{equation}\label{eq:cproc-clip}
a_m(t,z)=\Big(\min\big\{m\,\omega(t),\max\{m^{-1}\omega(t),z\}\big\}\Big)^{1/2},
\qquad
\Pi_mu=\min\Big\{1,\frac{\sqrt m}{\|u\|_R}\Big\}u,
\end{equation}
with $\Pi_m0=0$.
The map $\Pi_m$ is the metric projection of $E_R$ onto the closed ball of radius $\sqrt m$.

\begin{lemma}[A clipped system and uniqueness]\label{cd-clipped-picard}
Let $R$ be positive and nondecreasing, with $R_i/i^{2/3}\to\gamma\in(0,\infty)$. Set $\psi=\psi_R$ and let $k_i$ be the kernels \eqref{cd-H-limit}. These objects are defined by \cref{cd-mean}: the construction of \cref{lem:cprof-approx}, with its first-gap assertion omitted when $R_1=R_2$, supplies a critical sequence with limit $R$. In particular, there exist $c_0,C_0>0$ with $c_0i^{2/3}\le R_i\le C_0i^{2/3}$; by \cref{cd-mean,lem:cproc-limit-kernels}, $\sqrt t\,\psi(t)\to\psi_*\in(0,\infty)$, $\sum_ik_i(t)/R_i=2$, and for every $K>0$ there exists $C_K$ such that
\begin{equation}\label{eq:cproc-picard-hypotheses}
k_i(t)\le\frac{C_K\sqrt t}{1+R_it},\qquad|k_i'(t)|\le\frac{C_K}{\sqrt t\,(1+R_it)},\qquad0<t\le K,\ i\ge1.
\end{equation}
Fix $K>0$ and a filtered probability space as in \cref{def:cproc-solution}. There exists $m_0>\max\{2,\psi_*,\psi_*^{-1}\}$, allowed to depend on $R$, $K$, and the filtered Brownian driver fixed above, such that part (a) holds for every $m\ge m_0$.
\begin{enumerate}
\item The clipped system
\begin{equation}\label{cd-picard-system}
\begin{aligned}
U_i^m(t)&=\sqrt2\int_0^te^{-2R_i(t-v)}a_m\big(v,\psi(v)+V^m(v)\big)\dd B_i(v),\\
V^m(t)&=\sqrt8\sum_{i\ge1}\int_0^tk_i(t-v)\,a_m\big(v,\psi(v)+V^m(v)\big)\big(\Pi_mU^m(v)\big)_i\dd B_i(v)
\end{aligned}
\end{equation}
has a solution on $[0,K]$ such that $V^m$ is continuous with $V^m(0)=0$, each $U_i^m$ is continuous with $U_i^m(0)=0$, and the series converges in probability in $C([0,K])$. The map $t\mapsto U^m(t)$ is continuous from $(0,K]$ into $E_R$, and $\|U^m(t)\|_R^2\to2$ as $t\downarrow0$. Any two such solutions are indistinguishable.
\item There exist $m_{\mathrm{can}}>\max\{2,\psi_*,\psi_*^{-1}\}$ and Borel maps $\mathfrak T_n$, $n\ge0$, from countable Wiener space $C([0,K])^{\N}$ to $C([0,K])^{\N}\times C([0,K])$, such that $\mathfrak T_n$ represents a clipped solution on that space at level $m_{\mathrm{can}}+n$. For every filtered Brownian driver there is a deterministic $n_0$, allowed to depend on that driver, such that for every $n\ge n_0$ and every clipped solution on its space at level $m_{\mathrm{can}}+n$,
\[
(U^{m_{\mathrm{can}}+n},V^{m_{\mathrm{can}}+n})=\mathfrak T_n(B)\quad\text{almost surely on }[0,K].
\]
\item There is a Borel map $\mathfrak S$ on the same input and output spaces as in (b) such that every entrance solution $(U,V)$ on $[0,K]$ satisfies $(U,V)=\mathfrak S(B)$ almost surely. In particular, writing $\mathbb W$ for countable Wiener measure, the joint law of $(U,V,B)$ is the image of $\mathbb W$ under $b\mapsto(\mathfrak S(b),b)$.
\end{enumerate}
\end{lemma}

Part (c) is a uniqueness statement only. The existence of an entrance solution is proved in \cref{cd-functional}. No first-gap assumption on $R$ is needed.

\begin{proof}
On the fixed filtered space, choose $m_0>\max\{\psi_*,\psi_*^{-1},2\}$ large enough for the construction below and fix $m\ge m_0$. We first record deterministic bounds (Step 1). We then construct the clipped solution as the fixed point of a contraction on a weighted $L^2$ space of progressively measurable processes (Step 2), show that the fixed point has continuous paths and that the series converge in path space (Steps 3 and 4), and compute the weighted norm at the entrance (Step 5). Step 6 constructs the Borel maps in (b), and Step 7 proves the uniqueness statement (c) by localization. Throughout, $C$ denotes a constant depending only on $c_0,C_0,K,m,\psi$, and the constants $C_K$ in \eqref{eq:cproc-picard-hypotheses}, unless further dependence is indicated; it never depends on the input process.

\paragraph{Step 1: deterministic bounds.}
By \cref{lem:cproc-sums} and \eqref{eq:cproc-picard-hypotheses}, for $0<t<t+h\le K$,
\begin{equation}\label{cd-picard-heat}
\begin{gathered}
\Sigma_R(t)\le Ct^{-1/2},\qquad
\sup_iR_ik_i(t)^2\le C,\qquad
\sup_iR_ik_i'(t)^2\le Ct^{-2},\\
\sup_iR_i|k_i(t+h)-k_i(t)|^2\le C\min\Big\{1,\frac{h^2}{t^2}\Big\},
\end{gathered}
\end{equation}
with $\Sigma_R$ as in \eqref{eq:cproc-Sigma}. For the second and third bounds, we used $R_it(1+R_it)^{-2}\le1$. For the fourth, we used the second bound and $|k_i(t+h)-k_i(t)|\le h\sup_{[t,t+h]}|k_i'|$ together with the third. The clipping maps satisfy
\begin{equation}\label{eq:cproc-clip-bounds}
\begin{gathered}
a_m(t,z)^2\le m\,\omega(t),\qquad
|a_m(t,z)-a_m(t,z')|^2\le\frac{m}{4\omega(t)}|z-z'|^2,\\
\|\Pi_mu\|_R^2\le m,\qquad\|\Pi_mu-\Pi_mw\|_R\le\|u-w\|_R.
\end{gathered}
\end{equation}
The second bound holds because clipping is $1$-Lipschitz and the square root has Lipschitz constant $(4m^{-1}\omega(t))^{-1/2}$ on $[m^{-1}\omega(t),\infty)$, and the last holds because metric projections onto closed convex subsets of a Hilbert space are $1$-Lipschitz. The function $\omega(t)=t^{-1/2}$ is nonincreasing, $\omega(t)^{-1}\le\sqrt K$ on $(0,K]$, and $\int_0^t\omega(v)\dd v=2\sqrt t$.

\paragraph{Step 2: a contraction.}
For $\lambda>0$, let $\mathcal H_\lambda$ be the space of real progressively measurable processes $V$ on $[0,K]$, modulo $\dd t\otimes\dd\PP$-null sets, with
\begin{equation*}
\|V\|_\lambda^2=\int_0^Ke^{-\lambda t}\,\E|V(t)|^2\dd t<\infty.
\end{equation*}
This is an $L^2$ space, hence complete, and the norms $\|\cdot\|_\lambda$ are equivalent for different $\lambda$. Given $V\in\mathcal H_\lambda$, let $U[V]$ be defined by the first line of \eqref{cd-picard-system} with $V$ in place of $V^m$. Since each coordinate $U_i[V]$ is continuous and adapted, the process $\|U[V](t)\|_R^2$ is progressively measurable, and so is the integrand
\begin{equation*}
\zeta_i(v)=a_m\big(v,\psi(v)+V(v)\big)\big(\Pi_mU[V](v)\big)_i.
\end{equation*}
Note that $\sum_i\zeta_i(v)^2/R_i\le m^2\omega(v)$ pathwise, by \eqref{eq:cproc-clip-bounds}. Using \eqref{cd-picard-heat}, we obtain
\begin{equation*}
\sum_i\E\int_0^tk_i(t-v)^2\zeta_i(v)^2\dd v\le\int_0^t\sup_iR_ik_i(t-v)^2\,\E\sum_i\frac{\zeta_i(v)^2}{R_i}\dd v\le Cm^2\int_0^t\omega(v)\dd v\le C.
\end{equation*}
The stochastic integrals in the second line of \eqref{cd-picard-system} are orthogonal in $L^2$, and the series converges in $L^2$; we define $\mathcal T_mV(t)$ as its sum. We show in Step 3 that $\mathcal T_mV$ has a continuous adapted version; in particular, $\mathcal T_mV\in\mathcal H_\lambda$. Changing $V$ on a $\dd t\otimes\dd\PP$-null set changes neither $U[V]$ nor $\mathcal T_mV$. The coordinates satisfy, by It\^o's isometry and \eqref{eq:cproc-clip-bounds},
\begin{equation}\label{eq:cproc-picard-U-size}
\begin{aligned}
\E\big\|U[V](t)\big\|_R^2&=2\int_0^t\Sigma_R(t-v)\,\E a_m\big(v,\psi(v)+V(v)\big)^2\dd v\\
&\le Cm\int_0^t\frac{\omega(v)}{\sqrt{t-v}}\dd v\le C,
\end{aligned}
\end{equation}
The last integral equals $\pi$ for $t>0$. In particular, $U[V](t)\in E_R$ almost surely.

Let $V,\widetilde V\in\mathcal H_\lambda$ and $\Upsilon(v)=\E|V(v)-\widetilde V(v)|^2$. It\^o's isometry and \eqref{eq:cproc-clip-bounds} give
\begin{equation}\label{eq:cproc-picard-U-diff}
\E\big\|U[V](v)-U[\widetilde V](v)\big\|_R^2\le2\int_0^v\Sigma_R(v-w)\frac{m}{4\omega(w)}\Upsilon(w)\dd w\le C\int_0^v\frac{\Upsilon(w)}{\omega(w)\sqrt{v-w}}\dd w.
\end{equation}
In the radial integrand, we write $a\,\Pi_mU-\widetilde a\,\Pi_m\widetilde U=(a-\widetilde a)\,\Pi_mU+\widetilde a\,(\Pi_mU-\Pi_m\widetilde U)$, with the obvious abbreviations. By It\^o's isometry, \eqref{cd-picard-heat}, and \eqref{eq:cproc-clip-bounds},
\begin{equation*}
\begin{aligned}
\E\big|\mathcal T_mV(s)-\mathcal T_m\widetilde V(s)\big|^2
&\le16\int_0^s\sup_iR_ik_i(s-v)^2\,\frac{m^2\Upsilon(v)}{4\omega(v)}\dd v\\
&\quad+16\int_0^s\sup_iR_ik_i(s-v)^2\,m\,\omega(v)\,\E\big\|U[V](v)-U[\widetilde V](v)\big\|_R^2\dd v\\
&\le C\int_0^s\frac{\Upsilon(v)}{\omega(v)}\dd v\\
&\quad+C\int_0^s\omega(v)\int_0^v\frac{\Upsilon(w)}{\omega(w)\sqrt{v-w}}\dd w\dd v.
\end{aligned}
\end{equation*}
Note that $\omega(v)/\omega(w)\le1$ for $w\le v$, because $\omega$ is nonincreasing, and that $\omega^{-1}$ is bounded on $(0,K]$. Exchanging the order of integration in the second term, we find
\begin{equation*}
\E\big|\mathcal T_mV(s)-\mathcal T_m\widetilde V(s)\big|^2\le C\int_0^s\big(1+(s-w)^{1/2}\big)\Upsilon(w)\dd w.
\end{equation*}
We multiply by $e^{-\lambda s}$, integrate over $s\in[0,K]$, and exchange the order of integration once more. Since $\int_0^\infty e^{-\lambda\ell}(1+\ell^{1/2})\dd\ell=\lambda^{-1}+(\sqrt\pi/2)\lambda^{-3/2}$, we obtain
\begin{equation}\label{cd-picard-contraction}
\big\|\mathcal T_mV-\mathcal T_m\widetilde V\big\|_\lambda^2\le C\big(\lambda^{-1}+(\sqrt\pi/2)\lambda^{-3/2}\big)\|V-\widetilde V\|_\lambda^2.
\end{equation}
We fix $\lambda$ so large that the coefficient in \eqref{cd-picard-contraction} is at most $1/4$. By the Banach fixed point theorem, $\mathcal T_m$ has a unique fixed point $V^m\in\mathcal H_\lambda$, and $(U[V^m],V^m)$ solves \eqref{cd-picard-system}. Conversely, the $V$-component of any solution of \eqref{cd-picard-system} with the properties stated in (a) is a fixed point of $\mathcal T_m$, since its integrands are bounded as above. This proves uniqueness up to modification; by continuity, up to indistinguishability. The fixed point on $[0,K]$ restricts to the fixed point on $[0,K']$ for $K'<K$.

\paragraph{Step 3: continuous paths and convergence of the series.}
Let $V\in\mathcal H_\lambda$ be any input and $\zeta_i$ as in Step 2. For $0\le s<s+h\le K$,
\begin{multline*}
\mathcal T_mV(s+h)-\mathcal T_mV(s)=\sqrt8\sum_i\int_0^s\big(k_i(s+h-v)-k_i(s-v)\big)\zeta_i(v)\dd B_i(v)\\
+\sqrt8\sum_i\int_s^{s+h}k_i(s+h-v)\zeta_i(v)\dd B_i(v).
\end{multline*}
By \eqref{cd-picard-heat} and $\sum_i\zeta_i^2/R_i\le m^2\omega$, the quadratic variations of the two terms are bounded pathwise by
\begin{equation*}
C\int_0^s\omega(v)\min\Big\{1,\frac{h^2}{(s-v)^2}\Big\}\dd v\qquad\text{and}\qquad C\int_s^{s+h}\omega(v)\dd v.
\end{equation*}
The second is at most $C\sqrt h$. For the first, if $s\le2h$ we bound the minimum by $1$ and obtain at most $2\sqrt s\le C\sqrt h$. If $s>2h$, the part $v\le s/2$ is at most $h^2(2/s)^2\cdot2\sqrt s\le C\sqrt h$, and the part $v\ge s/2$ is at most $\sqrt{2/s}\int_0^\infty\min\{1,h^2\ell^{-2}\}\dd\ell=2h\sqrt{2/s}\le C\sqrt h$. By the Burkholder--Davis--Gundy inequality \cite[Theorem~IV.4.1 and Corollary~IV.4.2]{RevuzYor1999},
for every $p\ge2$,
\begin{equation}\label{eq:cproc-picard-holder}
\E\big|\mathcal T_mV(s+h)-\mathcal T_mV(s)\big|^p\le C_ph^{p/4},
\end{equation}
uniformly over inputs $V$. Fix $p>4$. By Kolmogorov's continuity criterion \cite[Theorem~I.2.1]{RevuzYor1999},
$\mathcal T_mV$ has a continuous version, with $\E[\,[\mathcal T_mV]_\alpha^p\,]\le C_{p,\alpha}$ for the H\"older seminorm of order $\alpha<1/4-1/p$, and $\mathcal T_mV(0)=0$. The same bounds hold, uniformly in $J$, for the tails $\mathcal T_m^{>J}V$ obtained by restricting the series to $i>J$. At each fixed $s$, It\^o's isometry gives
\begin{equation*}
\E\big|\mathcal T_m^{>J}V(s)\big|^2\le8m^2\int_0^s\sup_{i>J}R_ik_i(s-v)^2\,\omega(v)\dd v\to0\qquad(J\to\infty),
\end{equation*}
by dominated convergence, since $R_ik_i(\ell)^2\le C(R_i\ell)^{-1}$ tends to zero as $i\to\infty$ for each $\ell>0$. Fix $\eta>0$ and a mesh $\delta>0$. On the event that the H\"older seminorm is at most $M$, the supremum of $|\mathcal T_m^{>J}V|$ over $[0,K]$ exceeds $\eta$ only if its value at some point of the grid $\delta\mathbb Z\cap[0,K]$ exceeds $\eta-M\delta^\alpha$. Choosing $M$, then $\delta$, then $J$, we find that $\sup_{[0,K]}|\mathcal T_m^{>J}V|\to0$ in probability. This proves that the series converges in probability in $C([0,K])$. Since the fixed point $V^m$ equals $\mathcal T_mV^m$, it has a continuous version vanishing at zero; replacing it by this version does not change any stochastic integral. Each coordinate $U_i^m$ is continuous, since $U_i^m(t)=\sqrt2e^{-2R_it}\int_0^te^{2R_iv}a_m\dd B_i$, and the last integral is a continuous martingale because $\int_0^Ka_m^2\le m\int_0^K\omega<\infty$. We have $U_i^m(0)=0$.

\paragraph{Step 4: continuity in $E_R$.}
Fix $\delta\in(0,K)$ and put $t_0=\delta/2$. For $t\ge t_0$, write
\begin{equation*}
U_i^m(t)=e^{-2R_i(t-t_0)}U_i^m(t_0)+\mathcal S_i(t),\qquad
\mathcal S_i(t)=\sqrt2\int_{t_0}^te^{-2R_i(t-v)}a_m\dd B_i.
\end{equation*}
By \eqref{eq:cproc-picard-U-size}, $U^m(t_0)\in E_R$ almost surely. The deterministic semigroup orbit $t\mapsto e^{-2R(t-t_0)}U^m(t_0)$ is continuous into $E_R$ by dominated convergence. On $[t_0,K]$, the clipped amplitude satisfies $a_m^2\le m\,\omega(t_0)$. For $t_0\le t<t+h\le K$,
\begin{equation*}
\mathcal S_i(t+h)-\mathcal S_i(t)=\big(e^{-2R_ih}-1\big)\mathcal S_i(t)+\sqrt2\int_t^{t+h}e^{-2R_i(t+h-v)}a_m\dd B_i.
\end{equation*}
By the Burkholder--Davis--Gundy inequality, $\|\mathcal S_i(t)\|_p^2\le C_{p,\delta}/R_i$ and $\|\int_t^{t+h}\cdots\|_p^2\le C_{p,\delta}\min\{h,R_i^{-1}\}$. Using Minkowski's inequality in $L^{p/2}$ and \eqref{eq:cproc-sum-increment}, we obtain
\begin{equation*}
\Big\|\,\|\mathcal S(t+h)-\mathcal S(t)\|_R^2\Big\|_{p/2}\le C_{p,\delta}\sum_i\frac{\min\{1,R_ih\}^2}{R_i^2}+C_{p,\delta}\sum_i\frac{\min\{h,R_i^{-1}\}}{R_i}\le C_{p,\delta}\sqrt h.
\end{equation*}
For $p>4$, Kolmogorov's criterion gives a continuous $E_R$-valued version of $\mathcal S$, whose coordinates are the continuous processes $\mathcal S_i$. Thus $U^m$ is continuous into $E_R$ on $[\delta,K]$. Taking a countable sequence $\delta\downarrow0$ gives continuity from $(0,K]$ into $E_R$.

\paragraph{Step 5: the weighted norm at the entrance.}
Abbreviate $a(v)=a_m(v,\psi(v)+V^m(v))$. By It\^o's formula and variation of constants, for each $i$ and $t>0$,
\begin{equation*}
U_i^m(t)^2=2\int_0^te^{-4R_i(t-v)}a(v)^2\dd v+2\sqrt2\int_0^te^{-4R_i(t-v)}a(v)\,U_i^m(v)\dd B_i(v).
\end{equation*}
We divide by $R_i$ and sum over $i$. For the first terms we use Tonelli's theorem. For the second terms, by the Burkholder--Davis--Gundy inequality and $a^2\le m\,\omega$, we have $\|U_i^m(v)^2\|_p\le C_p\int_0^ve^{-4R_i(v-w)}w^{-1/2}\dd w\le C_p\sqrt v(1+R_iv)^{-1}$, so that $\|a(v)^2U_i^m(v)^2\|_p\le C_p(1+R_iv)^{-1}$; since $\sum_iR_i^{-2}<\infty$, this shows that the stochastic series converges in every $L^p$. We obtain, for each $t>0$, almost surely,
\begin{equation}\label{cd-picard-norm}
\begin{aligned}
\|U^m(t)\|_R^2&=2\int_0^ta(v)^2\,\Sigma_R(t-v)\dd v+\mathcal J(t),\\
\mathcal J(t)&=2\sqrt2\sum_{i\ge1}\int_0^t\frac{e^{-4R_i(t-v)}}{R_i}\,a(v)\,U_i^m(v)\dd B_i(v).
\end{aligned}
\end{equation}
From the same bounds, we obtain $\|\mathcal J(t)\|_p^2\le C_p\sum_iR_i^{-2}\min\{t,R_i^{-1}\log(1+R_it)\}\le C_pt$, and increments with $\|\mathcal J(t+h)-\mathcal J(t)\|_p^2\le C_p\sqrt h$: the fresh part is bounded using $\sum_iR_i^{-2}\le C$, and the old part using \eqref{eq:cproc-sum-increment}. Then $\mathcal J$ has a continuous version with $\mathcal J(0)=0$ by Kolmogorov's criterion. Since $V^m(0)=0$ and $\sqrt v\,\psi(v)\to\psi_*\in(m^{-1},m)$, there exists a random $\tau_0>0$ such that $a(v)^2=\psi(v)+V^m(v)$ for $v\le\tau_0$. For $t\le\tau_0$, Tonelli's theorem and the hypothesis $\sum_ik_i(t)/R_i=2$ give
\begin{equation*}
2\int_0^ta(v)^2\,\Sigma_R(t-v)\dd v=\sum_i\frac{k_i(t)}{R_i}+2\int_0^tV^m(v)\,\Sigma_R(t-v)\dd v=2+O\Big(\sqrt t\sup_{v\le t}|V^m(v)|\Big),
\end{equation*}
where we used $\int_0^t\Sigma_R\le C\sqrt t$. The right side of \eqref{cd-picard-norm} is therefore continuous on $(0,\tau_0]$, as is the left side by Step 4. Both sides agree almost surely at all rational times, hence at all times in $(0,\tau_0]$, and we conclude that $\|U^m(t)\|_R^2\to2$ as $t\downarrow0$.

\paragraph{Step 6: Borel representations.}
Perform (a) on canonical countable Wiener space $C([0,K])^{\N}$, with its usual augmented filtration, and choose one threshold $m_{\mathrm{can}}>\max\{2,\psi_*,\psi_*^{-1}\}$ there. At the countable levels $m_{\mathrm{can}}+n$, choose Borel versions $\mathfrak T_n$ of these canonical solutions.

To transfer the construction, approximate each stochastic integral by elementary adapted integrands. If $F$ is a progressively measurable process on canonical Wiener space with $\E\int_0^K|F|^2<\infty$, then $F$ is an $L^2$ limit of elementary processes whose coefficients are measurable functions of the Wiener paths up to their left endpoints. Substituting $B$ on another filtered space preserves both these elementary integrals and their $L^2$ limits, since $B$ has law $\mathbb W$. Applying this at every Picard iterate and then at their limit pulls each canonical solution back under the Brownian input map; completing the filtration does not change the stochastic integrals. On the other space, (a) supplies its own threshold $m_0$. For all $n$ large enough that $m_{\mathrm{can}}+n\ge m_0$, uniqueness in (a) identifies every clipped solution with $\mathfrak T_n(B)$. This proves (b).

The same approximation argument also shows that the joint law of stochastic integrals of measurable adapted functionals of $(U,V,B)$ is determined by the joint law of $(U,V,B)$, whenever those integrals are well defined. For locally square-integrable integrands, first stop at increasing bounds for their quadratic integrals and then remove the stopping.

\paragraph{Step 7: uniqueness by localization.}
Let $(U,V)$ be an entrance solution, as in \cref{def:cproc-solution}, on the same filtered space as $(U^m,V^m)$. Let $\tau_m$ be the first time $t\in(0,K]$ at which one of the strict inequalities
\begin{equation*}
m^{-1}<\frac{Z(t)}{\omega(t)}<m,\qquad\|U(t)\|_R^2<m
\end{equation*}
fails, with $\tau_m=K$ if none fails. Then $\tau_m>0$ almost surely, because $Z(t)/\omega(t)=\sqrt t\,Z(t)\to\psi_*\in(m^{-1},m)$ and $\|U(t)\|_R^2\to2<m$. The function $Z/\omega$ extends to a positive continuous function on $[0,K]$, and $\|U(t)\|_R^2$ is bounded on $(0,K]$. Then $\tau_m=K$ for all large $m$, almost surely.

For $v<\tau_m$, the clipping is inactive: $\sqrt{Z(v)}=a_m(v,\psi(v)+V(v))$ and $U(v)=\Pi_mU(v)$. We define the stopped processes $(U^{\tau},V^{\tau})$ by inserting the predictable indicator $\ind_{\{v\le\tau_m\}}$ into all stochastic integrands of \eqref{eq:cproc-entrance-system}, keeping the full kernels $e^{-2R_i(t-v)}$ and $k_i(t-v)$. Then $(U^\tau,V^\tau)$ coincides with $(U,V)$ on $[0,\tau_m]$, and it solves the system obtained from \eqref{cd-picard-system} by inserting the same indicator into the stochastic integrands. The clipped solution $(U^m,V^m)$, stopped in the same way, solves the same modified system. All the estimates of Step 2 remain valid with the indicator, and the modified map is again a contraction on $\mathcal H_\lambda$, with both stopped processes as fixed points. By uniqueness of the fixed point, $V^\tau$ and the stopped $V^m$ agree, and by continuity $(U,V)=(U^m,V^m)$ on $[0,\tau_m]$ almost surely. We stress that stopping the process $V$ itself, as $V(t\wedge\tau_m)$, would not preserve the Volterra kernels; this is why we stop the integrands.

Use the countable maps $\mathfrak T_n$ of (b), and define $\mathfrak S(b)$ to be their eventual constant value whenever it exists, and a fixed path otherwise. The eventual-constancy set and the resulting map are Borel, since the output path space is Polish and the sequence is countable. On any filtered space carrying an existing entrance solution, Step 6 identifies the clipped solutions for all sufficiently large indices, and the preceding localization argument makes them equal to $(U,V)$ once $\tau_m=K$. Countably many almost-sure identities can be imposed on one event. Thus the maps are eventually constant at $(U,V)$ almost surely, proving (c). No existence assertion for the untruncated equations is used here.
\end{proof}

\section{Construction of the critical limit process}\label{sec:cproc-construction}

We now construct the critical limit process as the limit of the rescaled unnormalized processes started from a standard Gaussian vector, whose radial normalizations are the Langevin diffusions started from $\nu_N$.

\begin{theorem}[The critical limit process]\label{cd-functional}
Let $(r_{i,N})$ be a critical sequence with limit $R$, let $\psi_R$ and $k_i$ be as in \cref{cd-mean}, and let $Y(0)=g$ be a standard Gaussian vector. Then the following hold.
\begin{enumerate}
\item There exists, on some filtered probability space carrying independent Brownian motions $B=(B_i)_{i\ge1}$, a global entrance solution $(U,V)$ in the sense of \cref{def:cproc-solution}, with $\psi=\psi_R$. That is, with $Z=\psi_R+V$,
\begin{equation}\label{cd-limiting-system}
\begin{aligned}
U_i(s)&=\sqrt2\int_0^se^{-2R_i(s-v)}\sqrt{Z(v)}\dd B_i(v),\qquad i\ge1,\\
V(s)&=\sqrt8\sum_{i\ge1}\int_0^sk_i(s-v)\sqrt{Z(v)}\,U_i(v)\dd B_i(v),\\
\|U(s)\|_R^2&=2+\sqrt8\sum_{i\ge1}\int_0^s\frac{1}{R_i}\sqrt{Z(v)}\,U_i(v)\dd B_i(v),\qquad s>0.
\end{aligned}
\end{equation}
The joint law of $(U,V,B)$ is unique. We call $(U,Z)$ the critical limit process, and $\xi=(\xi_i)_{i\ge1}$, $\xi_i=U_i/\sqrt Z$, the normalized critical limit process.
\item For every $K$, the series in \eqref{cd-limiting-system} converge in probability in $C([0,K])$. The process $s\mapsto\|U(s)\|_R^2$, extended by the value $2$ at $s=0$, is continuous on $[0,\infty)$. Almost surely, $Z(s)>0$ for all $s>0$, and $\sqrt s\,Z(s)\to\psi_*$ as $s\downarrow0$. For every $p>0$, $K>0$, $0<s\le K$, and $i\ge1$,
\begin{equation}\label{eq:cproc-limit-moments}
\begin{gathered}
\|Z(s)\|_p\le\frac{C_p}{\sqrt s},\qquad\E Z(s)^{-p}\le C_ps^{p/2},\\
\|U_i(s)^2\|_p\le\frac{C_p\sqrt s}{1+R_is},\qquad\|Z(s)U_i(s)^2\|_p\le\frac{C_p}{1+R_is},
\end{gathered}
\end{equation}
with $C_p$ as in \eqref{cd-scaled-moments}.
\item As $N\to\infty$,
\begin{equation*}
\big((U_{i,N})_{i\ge1},\,Z_N-\psi_N,\,\|U_N\|_{R_N}^2,\,(B_i^N)_{i\ge1}\big)\Longrightarrow\big((U_i)_{i\ge1},\,V,\,\|U\|_R^2,\,(B_i)_{i\ge1}\big)
\end{equation*}
in law in $C([0,K])^{\N}\times C([0,K])^2\times C([0,K])^{\N}$, with the product topology, for every $K$. In particular, for every $J\ge1$ and $0<s_0<K$,
\begin{equation}\label{cd-angular-functional}
\big(N^{-1/3}X_i(N^{2/3}s)\big)_{i\le J}\Longrightarrow\big(\xi_i(s)\big)_{i\le J}\qquad\text{in law in }C([s_0,K],\R^J).
\end{equation}
\end{enumerate}
\end{theorem}

The denominator $Z$ in $\xi_i=U_i/\sqrt Z$ is random. The coordinates $U_i$ are driven by independent Brownian motions but are not independent Ornstein--Uhlenbeck processes: they share the noise amplitude $\sqrt{2Z}$, and $Z$ depends on all coordinates through the second line of \eqref{cd-limiting-system}.

\begin{remark}[Behavior as $s\downarrow0$]\label{rem:cproc-entrance}
The start of the critical limit process is singular. Each coordinate starts at zero, because $U_{i,N}(0)=N^{-1/6}g_i$. On the other hand, $Z(s)\sim\psi_*s^{-1/2}$ as $s\downarrow0$, and the weighted norm $\|U(s)\|_R^2$ tends to $2$, not to $0$. In finite dimension, $\|U_N(s)\|_{R_N}^2$ is a martingale by \eqref{eq:cproc-weighted-martingale}, with initial value $N^{-1/3}\sum_ig_i^2/R_{i,N}$, which has mean $2$ and variance $2N^{-2/3}\sum_iR_{i,N}^{-2}\to0$. At time zero, the contribution of any fixed finite set of coordinates to this weighted norm tends to zero in every $L^p$, since $U_{i,N}(0)^2/R_{i,N}=N^{-1/3}g_i^2/R_{i,N}$. At a small positive time $s$, the kernel bounds give $\E\,U_i(s)^2/R_i\asymp\sqrt s\,R_i^{-1}(1+R_is)^{-1}$, and the weighted norm is carried by the coordinates whose index is of order $s^{-3/2}$. As $s\downarrow0$ these indices tend to infinity, and $U(s)$ has no limit in $E_R$. The normalized coordinates $\xi_i(s)$ tend to zero as $s\downarrow0$, in agreement with the fact that the coordinates of a uniform point of $S_N$, multiplied by $N^{-1/3}$, are of order $N^{-1/3}$.
\end{remark}

In Step~4 of the proof below, we identify the stochastic integrals of a limit point through the joint laws of the rescaled processes. A stochastic integral is not a continuous function of its integrand and of the driving path, and we use the following elementary lemma, in which only the function $f$ and the approximating functions $S$ are required to be continuous.

\begin{lemma}[Identification from joint laws]\label{lem:cproc-joint-law-identification}
Let $E$ be a Polish space, and let $\mathfrak Y_n$, $n\ge1$, and $\mathfrak Y$ be $E$-valued random variables, defined on possibly different probability spaces, such that the laws of the $\mathfrak Y_n$ converge weakly to the law of $\mathfrak Y$. Let $f\colon E\to\R$ be continuous, and let $\Xi=G(\mathfrak Y)$ for a Borel function $G\colon E\to\R$. Assume that for every $\eps>0$ there exists a continuous function $S\colon E\to\R$ such that
\begin{equation}\label{eq:cproc-joint-law-hypothesis}
\E\big|f(\mathfrak Y_n)-S(\mathfrak Y_n)\big|^2\le\eps\quad\text{for all sufficiently large }n,
\qquad\text{and}\qquad
\E\big|\Xi-S(\mathfrak Y)\big|^2\le\eps.
\end{equation}
Then $\Xi=f(\mathfrak Y)$ almost surely. More precisely, every such pair $(\eps,S)$ satisfies $\E|f(\mathfrak Y)-\Xi|^2\le4\eps$.
\end{lemma}

The first condition in \eqref{eq:cproc-joint-law-hypothesis} concerns only the laws of the $\mathfrak Y_n$. The functions $f$ and $S$ need not be bounded, and $G$ need not be continuous. In Step~4 of the proof of \cref{cd-functional}, $\Xi$ is a stochastic integral of the limit point, and $S$ is a Riemann sum.

\begin{proof}
Fix $\eps$ and $S$ as in the statement. For $L>0$, the function $\Phi_L=\min\{L,|f-S|^2\}$ is bounded and continuous on $E$, and $\Phi_L\le|f-S|^2$. By weak convergence \cite[Section~2]{Billingsley1999}, we have
\begin{equation*}
\E\Phi_L(\mathfrak Y)=\lim_{n\to\infty}\E\Phi_L(\mathfrak Y_n)\le\eps.
\end{equation*}
Letting $L\to\infty$, we find $\E|f(\mathfrak Y)-S(\mathfrak Y)|^2\le\eps$ by the monotone convergence theorem.
Since $|f(\mathfrak Y)-\Xi|^2\le2|f(\mathfrak Y)-S(\mathfrak Y)|^2+2|S(\mathfrak Y)-\Xi|^2$, we obtain $\E|f(\mathfrak Y)-\Xi|^2\le4\eps$. As $\eps>0$ is arbitrary, $\Xi=f(\mathfrak Y)$ almost surely.
\end{proof}

\begin{proof}[Proof of \cref{cd-functional}]
We first prove increment bounds for the rescaled processes, which give tightness (Step 2), and estimates for the coordinates with large index (Step 3). We then identify the equations satisfied by any limit point (Step 4), show that its rescaled squared norm $Z$ is positive (Step 5), and conclude with the uniqueness statement of \cref{cd-clipped-picard} (Step 6). \Cref{tab:cproc-parameters} lists the parameters and the order in which they are chosen.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Role & Order of choice \\
\midrule
$K$ & time horizon & fixed first \\
$p$ & moment order ($p>4$; $p=16$ in Step 5) & fixed with $K$ \\
$\eta$ & accuracy of a probability bound & after $K$ and $p$ \\
$M$ & bound on a H\"older seminorm & after $\eta$ \\
$\delta,h$ & cutoff near the entrance; mesh of a time grid & after $M$ \\
$J$ & number of coordinates treated explicitly & after $\delta$ and $h$ \\
$N$ & dimension & first limit: $N\to\infty$, then $J\to\infty$ \\
\bottomrule
\end{tabular}
\caption{Parameters in the proof of \cref{cd-functional}, in the order used in Step 3. In Step 4, a coordinate or $J$ is fixed first, then $\delta$ and $h$, and $N\to\infty$ is the first limit. In Step 5, $\delta$ is fixed first, and the limits $h\downarrow0$ and then $M\to\infty$ are taken.}
\label{tab:cproc-parameters}
\end{table}

Constants in the estimates for whole sums depend only on $c_0,C_0,K,p$, and on $\delta$ where indicated. Constants in the estimates for a fixed coordinate, and in the arguments of Step~4 for a fixed $J$, may also depend on that coordinate or on $J$. No constant depends on $N$, $h$, or $M$. The moment bounds \eqref{cd-scaled-moments} and the kernel bounds of \cref{lem:cproc-bounds} are used with $K+1$ in place of $K$ and for $N\ge N_0$. We use two standard facts. First, for progressively measurable $f_i$ and $p\ge2$, the Burkholder--Davis--Gundy inequality \cite[Theorem~IV.4.1 and Corollary~IV.4.2]{RevuzYor1999} and Minkowski's inequality in $L^{p/2}$ give
\begin{equation}\label{eq:cproc-bdg}
\Big\|\sum_i\int_a^bf_i(v)\dd B_i^N(v)\Big\|_p^2\le C_p\int_a^b\sum_i\|f_i(v)\|_p^2\dd v.
\end{equation}
Second, by \cref{lem:cond-chaos}, for independent standard Gaussian variables $g_i$ and real numbers $w_i$, of which finitely many are nonzero,
\begin{equation}\label{eq:cproc-chaos}
\Big\|\sum_iw_i(g_i^2-1)\Big\|_p\le C_p\Big(\sum_iw_i^2\Big)^{1/2}.
\end{equation}

\paragraph{Step 1: the exact equations.}
We recall from \cref{lem:cproc-exact} that $U_{i,N}$ satisfies \eqref{eq:cproc-scaled-sde} with $U_{i,N}(0)=N^{-1/6}g_i$, the rescaled squared norm satisfies $Z_N=\psi_N+I_N+\Theta_N$, and the weighted norm satisfies $\|U_N(s)\|_{R_N}^2=\|U_N(0)\|_{R_N}^2+\mathcal M_N(s)$, where
\begin{equation*}
\mathcal M_N(s)=\sqrt8\sum_{i=1}^N\int_0^sR_{i,N}^{-1}\sqrt{Z_N(v)}\,U_{i,N}(v)\dd B_i^N(v).
\end{equation*}
Recall that $\sum_iR_{i,N}^{-1}=2N^{1/3}$. The initial value is therefore $\|U_N(0)\|_{R_N}^2=2+N^{-1/3}\sum_iR_{i,N}^{-1}(g_i^2-1)$. It converges to $2$ in every $L^p$ by \eqref{eq:cproc-chaos} and $\sum_iR_{i,N}^{-2}\le4c_0^{-2}$. For $J\ge1$, we write $\Theta_N^{\le J}$ and $\mathcal M_N^{\le J}$ for the sums over $i\le J$ in $\Theta_N$ and $\mathcal M_N$, and $\Theta_N^{>J}$, $\mathcal M_N^{>J}$ for the remaining sums.

\paragraph{Step 2: increment bounds and tightness.}
We first show that for $0<h\le1$,
\begin{equation}\label{cd-kernel-translation}
\int_0^h\sum_ik_{i,N}(u)^2\dd u+\int_0^K\sum_i\big(k_{i,N}(u+h)-k_{i,N}(u)\big)^2\dd u\le C\sqrt h.
\end{equation}
By \eqref{eq:cproc-kernel-sums}, the first integral is at most $C\int_0^hu^{-1/2}\dd u\le C\sqrt h$, and so is the part $u<h$ of the second. For $u\ge h$, the Cauchy--Schwarz inequality and \eqref{eq:cproc-kernel-sums} give
\begin{equation*}
\sum_i\big(k_{i,N}(u+h)-k_{i,N}(u)\big)^2\le h\int_u^{u+h}\sum_ik_{i,N}'(w)^2\dd w\le Ch^2u^{-5/2},
\end{equation*}
whose integral over $[h,\infty)$ is $\frac23Ch^{1/2}$. This proves \eqref{cd-kernel-translation}.

We next bound the increments of $\Theta_N$. For $0\le s<s+h\le K$, the increment $\Theta_N(s+h)-\Theta_N(s)$ is the sum of a stochastic integral over $[0,s]$ with integrands $\sqrt8(k_{i,N}(s+h-v)-k_{i,N}(s-v))\sqrt{Z_N}U_{i,N}$ and a stochastic integral over $[s,s+h]$ with integrands $\sqrt8k_{i,N}(s+h-v)\sqrt{Z_N}U_{i,N}$. Note that $\|\sqrt{Z_N(v)}U_{i,N}(v)\|_p^2=\|Z_N(v)U_{i,N}(v)^2\|_{p/2}\le C$, by \eqref{cd-scaled-moments}. By \eqref{eq:cproc-bdg} and \eqref{cd-kernel-translation}, for $p\ge2$,
\begin{equation}\label{eq:cproc-Theta-increment}
\big\|\Theta_N(s+h)-\Theta_N(s)\big\|_p\le C_ph^{1/4}.
\end{equation}
The same bound holds for $\Theta_N^{\le J}$ and $\Theta_N^{>J}$, uniformly in $J$. For the initial fluctuation, we find from \eqref{eq:cproc-chaos} and \eqref{eq:cproc-kernel-sums} that $\|I_N(s)\|_p\le C_pN^{-1/3}(\sum_ik_{i,N}(s)^2)^{1/2}\le C_pN^{-1/6}$ and
\begin{equation*}
\big\|I_N(s+h)-I_N(s)\big\|_p\le C_pN^{-1/3}\Big(h^2\sup_{0\le w\le K}\sum_ik_{i,N}'(w)^2\Big)^{1/2}\le C_pN^{1/2}h.
\end{equation*}
Note that $\min\{N^{-1/6},N^{1/2}h\}\le h^{1/4}$ (consider $h\ge N^{-2/3}$ and $h<N^{-2/3}$ separately). We obtain $\|I_N(s+h)-I_N(s)\|_p\le C_ph^{1/4}$. For fixed $i$, \eqref{eq:cproc-scaled-sde}, \eqref{eq:cproc-bdg}, and \eqref{cd-scaled-moments} give
\begin{equation*}
\begin{aligned}
\big\|U_{i,N}(s+h)-U_{i,N}(s)\big\|_p&\le2R_{i,N}\int_s^{s+h}\|U_{i,N}(v)\|_p\dd v+C_p\Big(\int_s^{s+h}\|Z_N(v)\|_{p/2}\dd v\Big)^{1/2}\\
&\le C_{p,i}h^{1/4},
\end{aligned}
\end{equation*}
where we used $R_{i,N}\le C_0i^{2/3}$ and $\int_s^{s+h}(v+N^{-2/3})^{-1/2}\dd v\le2\sqrt h$. Finally, the integrands of $\mathcal M_N$ satisfy $\sum_iR_{i,N}^{-2}\|Z_NU_{i,N}^2\|_{p/2}\le C\sum_iR_{i,N}^{-2}\le C$, and \eqref{eq:cproc-bdg} gives $\|\mathcal M_N(s+h)-\mathcal M_N(s)\|_p\le C_ph^{1/2}$, and the same holds for $\mathcal M_N^{\le J}$.

We fix $p>4$. By Kolmogorov's criterion, each of the processes $U_{i,N}$, $I_N$, $\Theta_N^{\le J}$, $\Theta_N^{>J}$, $\mathcal M_N^{\le J}$, $\mathcal M_N$ has a H\"older seminorm of order $\alpha\in(0,1/4-1/p)$ on $[0,K]$ whose $p$th moment is bounded uniformly in $N$ (and in $J$). Since their initial values are tight, the Arzel\`a--Ascoli theorem implies that each of them is tight in $C([0,K])$. Further, $I_N\to0$ in probability in $C([0,K])$: its values at the points of a finite grid tend to zero in $L^p$, and its H\"older seminorm is bounded in $L^p$.

\paragraph{Step 3: coordinates with large index.}
Fix $\delta\in(0,K)$ and $s\in[\delta,K]$. By It\^o's isometry and \eqref{cd-scaled-moments},
\begin{equation*}
\E\big|\Theta_N^{>J}(s)\big|^2\le C\sum_{i>J}\int_0^s\frac{k_{i,N}(s-v)^2}{1+R_{i,N}v}\dd v.
\end{equation*}
We split the integral at $v=s/2$ and abbreviate $R=R_{i,N}$. For $v\le s/2$, we have $k_{i,N}(s-v)^2\le C_\delta R^{-2}$ by \eqref{cd-kernel-bounds}, and $\int_0^{s/2}(1+Rv)^{-1}\dd v\le R^{-1}\log(1+RK)$. For $v\ge s/2$, we have $(1+Rv)^{-1}\le2(R\delta)^{-1}$ and
\begin{equation*}
\int_0^{s/2}k_{i,N}(u)^2\dd u\le C\int_0^K\frac{u+N^{-2/3}}{(1+Ru)^2}\dd u\le C\Big(\frac{\log(1+RK)}{R^2}+\frac{N^{-2/3}}{R}\Big).
\end{equation*}
Together with \eqref{eq:cproc-sum-tail}, this gives
\begin{equation}\label{cd-radial-tail}
\E\big|\Theta_N^{>J}(s)\big|^2\le C_\delta\sum_{i>J}\Big(\frac{\log(2+R_{i,N})}{R_{i,N}^3}+\frac{N^{-2/3}}{R_{i,N}^2}\Big)\le C_\delta\Big(\frac{\log(2+J)}{J}+N^{-2/3}\Big).
\end{equation}
We now show that
\begin{equation}\label{eq:cproc-Theta-tail-path}
\lim_{J\to\infty}\limsup_{N\to\infty}\PP\Big(\sup_{s\in[0,K]}\big|\Theta_N^{>J}(s)\big|>\eta\Big)=0\qquad\text{for every }\eta>0.
\end{equation}
Let $[\cdot]_\alpha$ denote the H\"older seminorm of Step 2. For $M,\delta,h>0$, we have
\begin{multline*}
\PP\Big(\sup_{[0,K]}|\Theta_N^{>J}|>\eta\Big)\le\PP\big([\Theta_N^{>J}]_\alpha>M\big)+\ind_{\{M\delta^\alpha\ge\eta/2\}}+\ind_{\{Mh^\alpha\ge\eta/2\}}\\
+\sum_{j}\PP\big(|\Theta_N^{>J}(s_j)|>\eta/2\big),
\end{multline*}
where $s_j$ ranges over the grid $(\delta+h\mathbb Z)\cap[\delta,K]$; here we used $\Theta_N^{>J}(0)=0$ for $s\le\delta$. We choose $M$ so that the first term is small uniformly in $N$ and $J$, then $\delta$ and $h$ so that the indicators vanish, and then $J$ so that, by \eqref{cd-radial-tail} and Chebyshev's inequality, the sum is small for all large $N$. This proves \eqref{eq:cproc-Theta-tail-path}. For the weighted norm, Doob's inequality \cite[Chapter~II, (1.7)]{RevuzYor1999}, \eqref{cd-scaled-moments}, and \eqref{eq:cproc-sum-tail} give
\begin{equation}\label{eq:cproc-M-tail}
\E\sup_{s\le K}\big|\mathcal M_N^{>J}(s)\big|^2\le C\sum_{i>J}\frac{1}{R_{i,N}^2}\int_0^K\frac{\dd v}{1+R_{i,N}v}\le C\frac{\log(2+J)}{J}.
\end{equation}

Finally, we bound the weighted norm of the coordinates with large index, uniformly in time. Fix $i>J$ and abbreviate $R=R_{i,N}$. We cover $[\delta,K]$ by at most $KR+1$ intervals $[a,b_a]$, where $b_a=\min\{a+R^{-1},K\}$. On such an interval, we have by \eqref{eq:cproc-scaled-sde} that
\begin{equation*}
\sup_{a\le s\le b_a}|U_{i,N}(s)|\le|U_{i,N}(a)|+\sqrt2\sup_{a\le s\le b_a}\Big|\int_a^se^{2R(v-a)}\sqrt{Z_N(v)}\dd B_i^N(v)\Big|,
\end{equation*}
since $e^{-2R(s-a)}\le1$. By the Burkholder--Davis--Gundy inequality and \eqref{cd-scaled-moments}, the $L^{2p}$ norm of the supremum on the right is at most $C_p(e^4R^{-1}\sup_{\delta\le v\le K}\|Z_N(v)\|_p)^{1/2}\le C_{p,\delta}R^{-1/2}$, and $\|U_{i,N}(a)^2\|_p\le C_p(1+R\delta)^{-1}\le C_{p,\delta}R^{-1}$. Combining these bounds, we find that the $p$th moment of $\sup_{[a,b_a]}U_{i,N}^2$ is at most $(C_{p,\delta}R^{-1})^p$. Bounding the maximum over the intervals by the $\ell^p$ norm, we find $\E\sup_{[\delta,K]}U_{i,N}^2\le C_{p,\delta}(KR+1)^{1/p}R^{-1}$. Summing over $i>J$ and using \eqref{eq:cproc-sum-tail}, we obtain for every fixed $p>2$
\begin{equation}\label{cd-weighted-path-tail}
\E\sup_{\delta\le s\le K}\sum_{i>J}\frac{U_{i,N}(s)^2}{R_{i,N}}\le C_{p,\delta}\sum_{i>J}R_{i,N}^{-2+1/p}\le C_{p,\delta}J^{-1/3+2/(3p)}.
\end{equation}

\paragraph{Step 4: limit points and their equations.}
Let $\mathcal X$ be the countable product of copies of $C([0,\infty))$, with the topology of locally uniform convergence in each factor; it is a Polish space. Consider the $\mathcal X$-valued random variable
\begin{equation*}
\mathfrak X_N=\Big((U_{i,N})_{i\ge1},\,Z_N-\psi_N,\,\|U_N\|_{R_N}^2,\,(\Theta_N^{\le J})_{J\ge1},\,(\mathcal M_N^{\le J})_{J\ge1},\,(B_i^N)_{i\ge1}\Big).
\end{equation*}
Every factor is tight by Step 2, so $(\mathfrak X_N)$ is tight. By Prokhorov's theorem \cite[Theorem~5.1]{Billingsley1999} and Skorokhod's representation theorem \cite[Theorem~6.7]{Billingsley1999}, every subsequence has a further subsequence along which, on some probability space, $\mathfrak X_N\to\mathfrak X$ almost surely, where
\begin{equation*}
\mathfrak X=\Big((U_i)_{i\ge1},\,V,\,\mathcal W,\,(\Theta^{\le J})_{J\ge1},\,(\mathcal M^{\le J})_{J\ge1},\,(B_i)_{i\ge1}\Big).
\end{equation*}
We fix such a subsequence and work on this probability space. Let $(\mathcal G_s)$ be the usual augmentation of the filtration generated by $\mathfrak X$, and let $Z=\psi_R+V$ on $(0,\infty)$. \Cref{cd-mean} implies that $Z_N\to Z$ locally uniformly on $(0,\infty)$, almost surely. Note that $Z\ge0$, and that $V(0)=0$ because $Z_N(0)-\psi_N(0)=I_N(0)\to0$.

\emph{The Brownian motions.} For finite $N$, every component of $\mathfrak X_N(v)$, $v\le s$, is $\mathcal F^N_s$-measurable; this includes the coordinates, the amplitude, the weighted norm, the partial sums $\Theta_N^{\le J}$ and $\mathcal M_N^{\le J}$, and the Brownian motions. The increments of $(B_i^N)_i$ after time $s$ are therefore independent of $(\mathfrak X_N(v))_{v\le s}$. For bounded continuous functions $F$ of finitely many coordinates of $(\mathfrak X_N(v))_{v\le s}$ and $G$ of finitely many increments after $s$, we have $\E[F\,G]=\E[F]\,\E[G]$, and this identity passes to the limit. Let $\mathcal H_s^0$ be the $\sigma$-field generated by $\mathfrak X(v)$, $0\le v\le s$. By a monotone class argument \cite[Chapter~0, Section~2]{RevuzYor1999}, the increments of $B$ after $s$ are independent of $\mathcal H_s^0$. Since the law of $(B_i^N)_{i\ge1}$ does not depend on $N$, the $B_i$ are independent standard Brownian motions.
It remains to replace $\mathcal H_s^0$ by its usual augmentation $\mathcal G_s$ \cite[Chapter~I, Section~4]{RevuzYor1999}. Let $Y$ be a bounded $\mathcal G_s$-measurable random variable, let $t_1,\dots,t_m>s$ and $d\ge1$, let $G$ be a bounded continuous function on $\R^{dm}$, and for $r\in[s,\min_jt_j)$ write $G(r)=G\big((B_i(t_j)-B_i(r))_{i\le d,\,j\le m}\big)$. Let $r_k\downarrow s$ with $r_k<\min_jt_j$. For each $k$, the $\sigma$-field $\mathcal G_s$ is contained in the completion of $\mathcal H^0_{r_k}$, so $Y$ is almost surely equal to an $\mathcal H^0_{r_k}$-measurable random variable, and $\E[Y\,G(r_k)]=\E[Y]\,\E[G(r_k)]$. Letting $k\to\infty$, and using the continuity of $B$ and dominated convergence, we obtain $\E[Y\,G(s)]=\E[Y]\,\E[G(s)]$. By a monotone class argument, this identity extends to bounded measurable functions of the increments.
We conclude that the increments of $B$ after $s$ are independent of $\mathcal G_s$, and that $(B_i)_{i\ge1}$ is a sequence of independent $(\mathcal G_s)$-Brownian motions.

\emph{Moments.} By Fatou's lemma, the bounds \eqref{cd-scaled-moments} pass to the limit and give \eqref{eq:cproc-limit-moments}. The increment bounds of Step 2 also pass to the limit; for instance, $\|V(s+h)-V(s)\|_p\le C_ph^{1/4}$.

\emph{Stochastic integrals.} We identify the stochastic integrals of the limit point through the joint laws of the random variables $\mathfrak X_N$, using \cref{lem:cproc-joint-law-identification}. For $x\in\mathcal X$, we write $u_i$, $\zeta$, $\theta^J$, $m^J$, and $b_i$ for the components of $x$ in the positions of $U_{i,N}$, $Z_N-\psi_N$, $\Theta_N^{\le J}$, $\mathcal M_N^{\le J}$, and $B_i^N$ in $\mathfrak X_N$, and for $v>0$ we let
\begin{equation}\label{eq:cproc-common-amplitude}
q_x(v)=\big(\max\{\psi_R(v)+\zeta(v),0\}\big)^{1/2}.
\end{equation}
For each $v>0$, the map $x\mapsto q_x(v)$ is continuous on $\mathcal X$. Since $Z=\psi_R+V\ge0$, we have $q_{\mathfrak X}(v)=\sqrt{Z(v)}$. For finite $N$, $q_{\mathfrak X_N}(v)$ is the square root of the positive part of $Z_N(v)+\psi_R(v)-\psi_N(v)$. The expression inside the positive part may be negative.

Fix $K>0$ and $s\in(0,K]$. We treat three families of stochastic integrals at once. Each family is given by a constant $c$, a finite set $I$ of indices, deterministic weights $\kappa_{i,N}$ and $\kappa_i$ on $[0,s]$, and a continuous function $f$ on $\mathcal X$:
\begin{enumerate}
\item the coordinates: for fixed $i$, we take $c=\sqrt2$, $I=\{i\}$, $\kappa_{i,N}(v)=e^{-2R_{i,N}(s-v)}$, $\kappa_i(v)=e^{-2R_i(s-v)}$, and $f(x)=u_i(s)$;
\item the rescaled squared norm: for fixed $J$, we take $c=\sqrt8$, $I=\{1,\dots,J\}$, $\kappa_{i,N}(v)=k_{i,N}(s-v)$, $\kappa_i(v)=k_i(s-v)$, and $f(x)=\theta^J(s)$;
\item the weighted norm: for fixed $J$, we take $c=\sqrt8$, $I=\{1,\dots,J\}$, $\kappa_{i,N}=R_{i,N}^{-1}$, $\kappa_i=R_i^{-1}$, and $f(x)=m^J(s)$.
\end{enumerate}
For the coordinates, we set $\beta_{i,N}(v)=\kappa_{i,N}(v)\sqrt{Z_N(v)}$ and $\beta_i(v;x)=\kappa_i(v)\,q_x(v)$. For the two other families, we set $\beta_{i,N}(v)=\kappa_{i,N}(v)\sqrt{Z_N(v)}\,U_{i,N}(v)$ and $\beta_i(v;x)=\kappa_i(v)\,q_x(v)\,u_i(v)$. By \eqref{eq:cproc-scaled-sde} and the definitions of $\Theta_N^{\le J}$ and $\mathcal M_N^{\le J}$ in Step~1, we have
\begin{equation}\label{eq:cproc-observed-finite}
f(\mathfrak X_N)=\iota_N+c\sum_{i\in I}\int_0^s\beta_{i,N}(v)\dd B_i^N(v),
\end{equation}
where $\iota_N=e^{-2R_{i,N}s}N^{-1/6}g_i$ for the coordinates and $\iota_N=0$ for the two other families. Here and below, we evaluate expectations of functions of $\mathfrak X_N$ on the original probability space, with the filtration $(\mathcal F^N_v)$. This is legitimate, since they depend only on the law of $\mathfrak X_N$. We show that $f(\mathfrak X)=\Xi$ almost surely, where
\begin{equation}\label{eq:cproc-proposed-limit}
\Xi=c\sum_{i\in I}\int_0^s\beta_i(v;\mathfrak X)\dd B_i(v).
\end{equation}
We choose a Borel version of $\Xi$ as a function of $\mathfrak X$: elementary adapted integral approximations depend measurably on its paths and Brownian coordinates, and an almost surely convergent subsequence of their probability limits supplies such a version. Set this function to zero on the exceptional set where the chosen approximations do not converge.

For each $i\in I$, the process $\beta_i(\cdot\,;\mathfrak X)$ is continuous and $(\mathcal G_v)$-adapted on $(0,s]$; with the value zero at $v=0$, it is progressively measurable. We have $\E Z(v)\le C_1v^{-1/2}$ and $\E[Z(v)U_i(v)^2]\le C_1$ by \eqref{eq:cproc-limit-moments}, and the weights $\kappa_i$ are bounded on $[0,s]$ by \eqref{eq:cproc-weyl-limit} and \eqref{eq:cproc-kernel-limit-bounds}. By Tonelli's theorem, we find $\E\int_0^s\beta_i(v;\mathfrak X)^2\dd v<\infty$. Then \eqref{eq:cproc-proposed-limit} is a sum of square-integrable It\^o integrals with respect to the $(\mathcal G_v)$-Brownian motions $B_i$ \cite[Chapter~IV, Section~2]{RevuzYor1999}.

The approximating functions are left Riemann sums with the limiting weights. For $0<\delta<s$ and an integer $n\ge K$, let $v_j=\delta+j(s-\delta)/n$ for $0\le j\le n$, let $h=(s-\delta)/n$, so that $h\le1$, and define
\begin{equation*}
S_{\delta,n}(x)=c\sum_{i\in I}\sum_{j=0}^{n-1}\beta_i(v_j;x)\big(b_i(v_{j+1})-b_i(v_j)\big).
\end{equation*}
This is a continuous function on $\mathcal X$, since it is a finite sum of products of continuous functions of the values of $x$ at the times $v_j\ge\delta$. The same function $S_{\delta,n}$ is evaluated at $\mathfrak X_N$ and at $\mathfrak X$. A sum formed with $\psi_N$, $R_{i,N}$, and $k_{i,N}$ would change with $N$, and \cref{lem:cproc-joint-law-identification} would not apply to it. Let $\beta_i^n(v;x)=\beta_i(v_j;x)$ for $v\in(v_j,v_{j+1}]$. The value $\beta_i(v_j;\mathfrak X_N)$ is $\mathcal F^N_{v_j}$-measurable, $\beta_i(v_j;\mathfrak X)$ is $\mathcal G_{v_j}$-measurable, and both are square integrable by the bounds below. Then
\begin{equation*}
S_{\delta,n}(\mathfrak X_N)=c\sum_{i\in I}\int_\delta^s\beta_i^n(v;\mathfrak X_N)\dd B_i^N(v),\qquad
S_{\delta,n}(\mathfrak X)=c\sum_{i\in I}\int_\delta^s\beta_i^n(v;\mathfrak X)\dd B_i(v).
\end{equation*}

We now bound $f(\mathfrak X_N)-S_{\delta,n}(\mathfrak X_N)$ and $\Xi-S_{\delta,n}(\mathfrak X)$ in $L^2$. In the following four estimates, $C$ depends only on $c_0$, $C_0$, $K$, and the coordinate $i$ or the number $J$, and $C_\delta$ depends also on $\delta$. The estimates for finite $N$ hold for all $N$ larger than a threshold depending on the same parameters. We use It\^o's isometry and the orthogonality of stochastic integrals with respect to different Brownian motions throughout.

First, we bound the contribution of the entrance. We have
\begin{equation}\label{eq:cproc-entrance-error}
\begin{aligned}
\E\Big|c\sum_{i\in I}\int_0^\delta\beta_{i,N}(v)\dd B_i^N(v)\Big|^2&=c^2\sum_{i\in I}\int_0^\delta\E\beta_{i,N}(v)^2\dd v\\
&\le\begin{cases}C\delta^{1/2}&\text{for the coordinates},\\ CJ\delta&\text{for the two other families}.\end{cases}
\end{aligned}
\end{equation}
For the coordinates, we used $\kappa_{i,N}\le1$ and $\E Z_N(v)=\psi_N(v)\le Cv^{-1/2}$, from \eqref{eq:cproc-psiN-bounds}. For the two other families, we used $\E[Z_N(v)U_{i,N}(v)^2]\le C$, from \eqref{cd-scaled-moments}, and $\kappa_{i,N}\le C$, from \eqref{cd-kernel-bounds} and $R_{i,N}\ge c_0$. In the same way, using \eqref{eq:cproc-limit-moments} and \eqref{eq:cproc-kernel-limit-bounds}, we find that the integral over $[0,\delta]$ in \eqref{eq:cproc-proposed-limit} satisfies the same bound. These are bounds for second moments, and both are at most $C\delta^{1/2}$.

Second, we show that the coefficients $\beta_i(\cdot\,;\mathfrak X_N)$ and $\beta_i(\cdot\,;\mathfrak X)$ have a common modulus of continuity in $L^2$: for $v,v'\in[\delta,s]$ with $|v-v'|\le h\le1$,
\begin{equation}\label{eq:cproc-coefficient-modulus}
\E\big|\beta_i(v;\mathfrak X_N)-\beta_i(v';\mathfrak X_N)\big|^2\le C_\delta h^{1/4},\qquad
\E\big|\beta_i(v;\mathfrak X)-\beta_i(v';\mathfrak X)\big|^2\le C_\delta h^{1/4}.
\end{equation}
Let $A_N(v)=Z_N(v)+\psi_R(v)-\psi_N(v)$, so that $q_{\mathfrak X_N}(v)=(\max\{A_N(v),0\})^{1/2}$, and let $A(v)=Z(v)$. By \eqref{cd-scaled-moments} and the uniform convergence $\psi_N\to\psi_R$ on $[\delta,K]$ from \cref{cd-mean}, we have $\|A_N(v)\|_2\le C_\delta$ and $\|U_{i,N}(v)\|_4\le C$. The increment $A_N(v)-A_N(v')$ is the sum of $\psi_R(v)-\psi_R(v')$, which is at most $C\delta^{-3/2}h$ in absolute value by \eqref{eq:cproc-psiR-bounds}, and of the increment of $Z_N-\psi_N=I_N+\Theta_N$. Then Step~2 implies that $\|A_N(v)-A_N(v')\|_2\le C_\delta h^{1/4}$ and $\|U_{i,N}(v)-U_{i,N}(v')\|_4\le Ch^{1/4}$. Since $A_N(v)\to A(v)$ and $U_{i,N}(v)\to U_i(v)$ almost surely for each $v$, Fatou's lemma shows that these four bounds also hold for $A$ and $U_i$.
We now argue in the same way in the finite model and in the limit, and drop $N$, $\mathfrak X_N$, and $\mathfrak X$ from the notation. For real $a$ and $b$, we have the elementary inequality
\begin{equation}\label{eq:cproc-sqrt-elementary}
\big|(\max\{a,0\})^{1/2}-(\max\{b,0\})^{1/2}\big|^2\le|a-b|.
\end{equation}
It gives
\begin{gather*}
\E|q(v)-q(v')|^2\le\|A(v)-A(v')\|_2\le C_\delta h^{1/4},\qquad
\|q(v)\|_4^2\le\|A(v)\|_2\le C_\delta,\\
\|q(v)-q(v')\|_4^2\le\|A(v)-A(v')\|_2\le C_\delta h^{1/4}.
\end{gather*}
Writing $q(v)U_i(v)-q(v')U_i(v')=(q(v)-q(v'))U_i(v)+q(v')(U_i(v)-U_i(v'))$ and using Minkowski's and H\"older's inequalities, we find
\begin{equation*}
\begin{aligned}
\|q(v)U_i(v)-q(v')U_i(v')\|_2&\le\|q(v)-q(v')\|_4\|U_i(v)\|_4+\|q(v')\|_4\|U_i(v)-U_i(v')\|_4\\
&\le C_\delta h^{1/8},
\end{aligned}
\end{equation*}
and $\|q(v)U_i(v)\|_2\le\|q(v)\|_4\|U_i(v)\|_4\le C_\delta$. Finally, the weights satisfy $|\kappa_i|\le C$ and $|\kappa_i(v)-\kappa_i(v')|\le Ch^{1/2}$ on $[0,s]$. For the coordinates, this follows from $|\partial_ve^{-2R_i(s-v)}|\le2R_i$ and $h\le h^{1/2}$. For the rescaled squared norm, we have $|k_i'(u)|\le Cu^{-1/2}$ by \eqref{eq:cproc-kernel-limit-bounds}, and hence $|k_i(u+h)-k_i(u)|\le2C\sqrt h$ for all $u\ge0$, including $u=0$. The weights $R_i^{-1}$ are constant. We write $\beta_i(v)-\beta_i(v')$ as $\kappa_i(v)$ times the increment of $q$ or $qU_i$, plus $\kappa_i(v)-\kappa_i(v')$ times the value of $q$ or $qU_i$ at $v'$, and we obtain \eqref{eq:cproc-coefficient-modulus}.

Third, we replace the coefficients of the finite model by the common coefficients. For $z\ge0$ and real $d$, $y$, $\kappa$, and $\kappa'$,
\begin{equation}\label{eq:cproc-coefficient-replacement}
\big|\kappa'\sqrt z\,y-\kappa(\max\{z+d,0\})^{1/2}y\big|^2\le2|\kappa'-\kappa|^2zy^2+2\kappa^2|d|y^2.
\end{equation}
To see this, we write the difference as $(\kappa'-\kappa)\sqrt z\,y+\kappa(\sqrt z-(\max\{z+d,0\})^{1/2})y$ and use \eqref{eq:cproc-sqrt-elementary} with $a=z$ and $b=z+d$. No sign condition on $z+d$ is needed. We apply \eqref{eq:cproc-coefficient-replacement} with $z=Z_N(v)$, $d=\psi_R(v)-\psi_N(v)$, $\kappa'=\kappa_{i,N}(v)$, $\kappa=\kappa_i(v)$, and $y=1$ or $y=U_{i,N}(v)$, so that the left side is $|\beta_{i,N}(v)-\beta_i(v;\mathfrak X_N)|^2$. For $v\ge\delta$, \eqref{cd-scaled-moments} gives $\E[Z_N(v)y^2]\le C_\delta$ and $\E y^2\le C$, and we obtain
\begin{equation}\label{eq:cproc-replacement-error}
\begin{gathered}
\sup_{v\in[\delta,s]}\E\big|\beta_{i,N}(v)-\beta_i(v;\mathfrak X_N)\big|^2\le a_{N,\delta},\\
a_{N,\delta}=C_\delta\Big(\max_{i\in I}\sup_{[\delta,s]}|\kappa_{i,N}-\kappa_i|^2+\sup_{[\delta,s]}|\psi_N-\psi_R|\Big).
\end{gathered}
\end{equation}
We have $a_{N,\delta}\to0$ as $N\to\infty$. Indeed, the mean functions converge uniformly on $[\delta,K]$ by \cref{cd-mean}; $|e^{-2R_{i,N}(s-v)}-e^{-2R_i(s-v)}|\le2K|R_{i,N}-R_i|$, and $R_{i,N}\to R_i$ by \eqref{cd-inverse-convergence}; the kernels $k_{i,N}$ converge to $k_i$ uniformly on $[0,K]$ by \cref{cd-mean}; and $R_{i,N}^{-1}\to R_i^{-1}$.

Fourth, using \eqref{eq:cproc-coefficient-modulus}, we have
\begin{equation}\label{eq:cproc-mesh-error}
\E\Big|c\sum_{i\in I}\int_\delta^s\big(\beta_i(v;\mathfrak X_N)-\beta_i^n(v;\mathfrak X_N)\big)\dd B_i^N(v)\Big|^2\le c^2|I|(s-\delta)C_\delta h^{1/4},
\end{equation}
and the same bound holds with $\mathfrak X$ and $B_i$ in place of $\mathfrak X_N$ and $B_i^N$.

We now combine these estimates. By \eqref{eq:cproc-observed-finite}, the difference $f(\mathfrak X_N)-S_{\delta,n}(\mathfrak X_N)$ is the sum of $\iota_N$, of the integral over $[0,\delta]$ in \eqref{eq:cproc-observed-finite}, of $c\sum_{i\in I}\int_\delta^s(\beta_{i,N}(v)-\beta_i(v;\mathfrak X_N))\dd B_i^N(v)$, and of the integral in \eqref{eq:cproc-mesh-error}. Similarly, $\Xi-S_{\delta,n}(\mathfrak X)$ is the sum of the integral over $[0,\delta]$ in \eqref{eq:cproc-proposed-limit} and of the limiting version of the integral in \eqref{eq:cproc-mesh-error}. Using $(a_1+\dots+a_k)^2\le k(a_1^2+\dots+a_k^2)$, $\E\iota_N^2\le N^{-1/3}$, \eqref{eq:cproc-entrance-error}, \eqref{eq:cproc-replacement-error}, and \eqref{eq:cproc-mesh-error}, we obtain
\begin{equation}\label{eq:cproc-left-sum-errors}
\begin{aligned}
\E\big|f(\mathfrak X_N)-S_{\delta,n}(\mathfrak X_N)\big|^2&\le4N^{-1/3}+C\delta^{1/2}+Ca_{N,\delta}+C_\delta h^{1/4},\\
\E\big|\Xi-S_{\delta,n}(\mathfrak X)\big|^2&\le C\delta^{1/2}+C_\delta h^{1/4}.
\end{aligned}
\end{equation}
Given $\eps>0$, we choose $\delta$ so that $C\delta^{1/2}\le\eps/4$ in \eqref{eq:cproc-left-sum-errors}, then $n$ so large that $C_\delta h^{1/4}\le\eps/4$, and then $N_\eps$ so that $4N^{-1/3}+Ca_{N,\delta}\le\eps/2$ for $N\ge N_\eps$. The cutoff $\delta$ and the mesh $h$ are fixed before $N\to\infty$. Then $S_{\delta,n}$ satisfies \eqref{eq:cproc-joint-law-hypothesis} along our subsequence, with $\mathfrak Y_N=\mathfrak X_N$ and $\mathfrak Y=\mathfrak X$, and \cref{lem:cproc-joint-law-identification} implies that $f(\mathfrak X)=\Xi$ almost surely.

\emph{The coordinates.} Fix $i$ and $s>0$. For the coordinates, we have $f(\mathfrak X)=U_i(s)$, and we have shown that
\begin{equation*}
U_i(s)=\sqrt2\int_0^se^{-2R_i(s-v)}\sqrt{Z(v)}\dd B_i(v)\qquad\text{almost surely}.
\end{equation*}
Moreover, $U_i(0)=\lim_NN^{-1/6}g_i=0$. The right side has the continuous version $\sqrt2e^{-2R_is}\int_0^se^{2R_iv}\sqrt{Z(v)}\dd B_i(v)$, since $\E\int_0^Ke^{4R_iv}Z(v)\dd v<\infty$ by \eqref{eq:cproc-limit-moments}. Both sides are continuous in $s$ and agree almost surely at all rational times, and hence at all times. This proves the first line of \eqref{cd-limiting-system}, almost surely for all $s\ge0$ and $i\ge1$ simultaneously.

\emph{The rescaled squared norm.} Fix $J$ and $s>0$. For the rescaled squared norm, we have $f(\mathfrak X)=\Theta^{\le J}(s)$, and we have shown that
\begin{equation*}
\Theta^{\le J}(s)=\sqrt8\sum_{i\le J}\int_0^sk_i(s-v)\sqrt{Z(v)}\,U_i(v)\dd B_i(v)\qquad\text{almost surely}.
\end{equation*}
As a function of $s$, the right side is a stochastic convolution, not a martingale. The continuous process $\Theta^{\le J}$, which vanishes at $s=0$, is a version of it, and we use this version. Since $V-\Theta^{\le J}=\lim_N(I_N+\Theta_N^{>J})$ almost surely in $C([0,K])$, where on the probability space of the representation $I_N+\Theta_N^{>J}$ stands for the continuous function $Z_N-\psi_N-\Theta_N^{\le J}$ of $\mathfrak X_N$, the bound \eqref{eq:cproc-Theta-tail-path} and $I_N\to0$ give
\begin{equation*}
\PP\Big(\sup_{[0,K]}|V-\Theta^{\le J}|>\eta\Big)\le\liminf_{N\to\infty}\PP\Big(\sup_{[0,K]}|I_N+\Theta_N^{>J}|>\eta\Big)\to0\qquad(J\to\infty).
\end{equation*}
This proves the second line of \eqref{cd-limiting-system}, with convergence of the series in probability in $C([0,K])$.

\emph{The weighted norm.} Fix $J$ and $s>0$. For the weighted norm, we have $f(\mathfrak X)=\mathcal M^{\le J}(s)$, and we have shown that
\begin{equation*}
\mathcal M^{\le J}(s)=\sqrt8\sum_{i\le J}\int_0^sR_i^{-1}\sqrt{Z(v)}\,U_i(v)\dd B_i(v)\qquad\text{almost surely}.
\end{equation*}
As a function of $s$, the right side is a square-integrable martingale, and the continuous process $\mathcal M^{\le J}$, which vanishes at $s=0$, is a version of it. For finite $N$, Step~1 gives $\|U_N(s)\|_{R_N}^2=\|U_N(0)\|_{R_N}^2+\mathcal M_N^{\le J}(s)+\mathcal M_N^{>J}(s)$, and $\|U_N(0)\|_{R_N}^2\to2$ in probability. On the probability space of the representation, the value at zero of the component $\|U_N\|_{R_N}^2$ of $\mathfrak X_N$ converges almost surely to $\mathcal W(0)$, so that $\mathcal W(0)=2$, and $\mathcal M_N^{>J}$ stands for the continuous function $\|U_N\|_{R_N}^2-\|U_N(0)\|_{R_N}^2-\mathcal M_N^{\le J}$ of $\mathfrak X_N$. Then $\mathcal W-2-\mathcal M^{\le J}=\lim_N\mathcal M_N^{>J}$ uniformly on $[0,K]$, almost surely, and Fatou's lemma and \eqref{eq:cproc-M-tail} give
\begin{equation*}
\E\sup_{s\le K}\big|\mathcal W(s)-2-\mathcal M^{\le J}(s)\big|^2\le C\frac{\log(2+J)}{J}.
\end{equation*}
In particular, the series in the third line of \eqref{cd-limiting-system} converges in probability in $C([0,K])$, with sum $\mathcal W-2$. The process $\mathcal W$ is continuous on $[0,\infty)$ with $\mathcal W(0)=2$, and it equals the right side of the third line of \eqref{cd-limiting-system}. It remains to identify $\mathcal W(s)$ with $\|U(s)\|_R^2$ for $s>0$. Fix $0<\delta<K$. For fixed $J$, the process $\sum_{i\le J}U_{i,N}^2/R_{i,N}$ converges uniformly on $[\delta,K]$ to $\sum_{i\le J}U_i^2/R_i$, so
\begin{equation*}
\sup_{[\delta,K]}\Big(\mathcal W-\sum_{i\le J}\frac{U_i^2}{R_i}\Big)=\lim_{N\to\infty}\sup_{[\delta,K]}\sum_{i>J}\frac{U_{i,N}^2}{R_{i,N}}
\end{equation*}
almost surely. Using Fatou's lemma and \eqref{cd-weighted-path-tail}, we see that the expectation of the left side is at most $C_{p,\delta}J^{-1/3+2/(3p)}$. The left side is nonnegative and nonincreasing in $J$, and therefore it tends to zero almost surely as $J\to\infty$. This shows that, almost surely, $U(s)\in E_R$ and $\|U(s)\|_R^2=\mathcal W(s)$ for all $s\in[\delta,K]$, and the series $\sum_iU_i^2/R_i$ converges uniformly on $[\delta,K]$. Since each $U_i$ is continuous, we deduce from the uniform convergence that $s\mapsto U(s)$ is continuous from $[\delta,K]$ into $E_R$. As $\delta$ and $K$ are arbitrary, we find that $U$ is continuous from $(0,\infty)$ into $E_R$, and $\|U(s)\|_R^2=\mathcal W(s)\to2$ as $s\downarrow0$.

\paragraph{Step 5: positivity of $Z$.}
Fix $0<\delta<K$. On $[\delta,K]$, $\psi_R$ has a bounded derivative by \eqref{eq:cproc-psiR-bounds}, and $V$ satisfies $\|V(s+h)-V(s)\|_{p}\le C_ph^{1/4}$ for every $p$. Taking $p=16$ in Kolmogorov's criterion, we find that the H\"older seminorm $[Z]_{1/8}$ of $Z$ on $[\delta,K]$ is almost surely finite. We also have $\E Z(s)^{-16}\le C$ for $s\in[\delta,K]$, by \eqref{eq:cproc-limit-moments}. Let $h\in(0,1)$, and let $s_j$ range over the grid $(\delta+h\mathbb Z)\cap[\delta,K]$, which has at most $K/h+1$ points. If $\min_{[\delta,K]}Z=0$ and $[Z]_{1/8}\le M$, then $Z(s_j)\le Mh^{1/8}$ for some $j$. By Markov's inequality,
\begin{equation*}
\begin{aligned}
\PP\Big(\min_{[\delta,K]}Z=0,\ [Z]_{1/8}\le M\Big)&\le\sum_j\PP\big(Z(s_j)\le Mh^{1/8}\big)\\
&\le\Big(\frac Kh+1\Big)C\,(Mh^{1/8})^{16}\le C(K+1)M^{16}h.
\end{aligned}
\end{equation*}
Letting $h\downarrow0$ and then $M\to\infty$, we find that $\min_{[\delta,K]}Z>0$ almost surely. Since the parameters $\delta$ and $K$ are arbitrary, $Z(s)>0$ for all $s>0$, almost surely. Finally, $\sqrt s\,Z(s)=\sqrt s\,\psi_R(s)+\sqrt s\,V(s)\to\psi_*$ by \eqref{cd-mean-endpoints} and $V(0)=0$.

\paragraph{Step 6: uniqueness and convergence.}
By Steps 4 and 5, $(U,V)$ is a global entrance solution in the sense of \cref{def:cproc-solution}, with $\psi=\psi_R$, on the filtered space $(\mathcal G_s)$. The hypotheses of \cref{cd-clipped-picard} hold for $(R,\psi_R,(k_i))$ by \eqref{eq:cproc-weyl-limit}, \cref{cd-mean}, and \cref{lem:cproc-limit-kernels}. By \cref{cd-clipped-picard}(c), on every interval $[0,K]$, the joint law of $(U,V,B)$ is the image of $\mathbb W$ under $b\mapsto(\mathfrak S(b),b)$, and so it does not depend on the subsequence. The other components of $\mathfrak X$ are determined by $(U,V,B)$: $\mathcal W=\|U\|_R^2$, and $\Theta^{\le J}$ and $\mathcal M^{\le J}$ are stochastic integrals of functionals of $(U,V,B)$, whose laws are determined by the law of $(U,V,B)$ by the argument of Step 6 of the proof of \cref{cd-clipped-picard}. It follows that all subsequential limits of $(\mathfrak X_N)$ have the same law, and the whole sequence converges in law. This proves the existence and uniqueness in (a), the properties in (b), and the first claim in (c). Finally, on $[s_0,K]$ the limit amplitude $Z$ is bounded below by a positive random constant, and $\psi_N\to\psi_R$ uniformly on $[s_0,K]$. The map $(u_1,\dots,u_J,v)\mapsto(u_i/\sqrt{\psi_R+v})_{i\le J}$ is continuous on the set of paths with $\min_{[s_0,K]}(\psi_R+v)>0$. Using \eqref{eq:cproc-normalized} and the continuous mapping theorem (applied on the Skorokhod space, where the convergence is almost sure), we obtain \eqref{cd-angular-functional}.
\end{proof}

\section{The limiting Gibbs law}\label{sec:cproc-stationary-law}

We recall the countable conditioned Gaussian laws of \cref{sec:cond-countable}; at the critical temperature, this construction is due to Du and Huang \cite[Section~2.2]{DuHuang2026}.
Let $v=(v_i)_{i\ge1}$ be a variance sequence, that is, a sequence of positive numbers with $\sum_iv_i^2<\infty$, and suppose that $\sum_iv_i=\infty$. Let $g=(g_i)$ be independent standard Gaussian variables. The series $T_v=\sum_iv_i(g_i^2-1)$ converges in $L^2$ and almost surely, and for $J\ge0$ the tail $\sum_{i>J}v_i(g_i^2-1)$ has a bounded continuous density $p_{v,>J}$, which is strictly positive on $\R$ (\cref{lem:cond-three}); we write $p_v=p_{v,>0}$. The conditioned law $\mu_v$ (\cref{def:cond-countable}) is the unique probability measure on $\R^{\N}$ under which, for every $J\ge1$, the standardized coordinates $z_i=y_i/\sqrt{v_i}$, $i\le J$, have the density
\begin{equation}\label{cd-pin-head-density}
\frac{p_{v,>J}\big(-\sum_{i\le J}v_i(z_i^2-1)\big)}{p_v(0)}\,\prod_{i\le J}\frac{e^{-z_i^2/2}}{\sqrt{2\pi}}
\end{equation}
on $\R^J$ (\cref{lem:cond-consistent,gp-head-density}). Under $\mu_v$, the centered radial series $\sum_i(y_i^2-v_i)$ converges and vanishes almost surely (\cref{prop:cond-constraint}). In other words, $\mu_v$ is the law of a centered Gaussian sequence with variances $v_i$ conditioned on the renormalized radial constraint $\sum_i(y_i^2-v_i)=0$. For a finite variance sequence with $N$ coordinates, $\mu_v$ is the law of a centered Gaussian vector with variances $v_i$ conditioned on $|y|^2=\sum_iv_i$, that is, the Bingham law \eqref{gp-pin-definition}; the analogous marginal-density formula holds for $J\le N-3$, with the density of the finite sum over the remaining coordinates. We write $z_i$ for the standardized coordinates, which are denoted $Z_i$ in \cref{sec:conditioning}, to avoid a clash with the amplitude $Z$.

For a critical sequence with limit $R$, we set
\begin{equation}\label{eq:cproc-pin-variances}
v_i^R=\frac1{2R_i},\qquad v_{i,N}=\frac{1}{2R_{i,N}}\quad(i\le N),\qquad\rho_R=\mu_{v^R}.
\end{equation}
We call $\rho_R$ the limiting Gibbs law. In the critical window, $\rho_\sigma=\rho_{R^\sigma}$ is the law of a Gaussian sequence with variances $\varrho_\sigma^{-1}$ (for $i=1$) and $(\Delta_i+\varrho_\sigma)^{-1}$ (for $i\ge2$), conditioned on the renormalized radial constraint.

\begin{corollary}[The limiting Gibbs law]\label{cd-pin}
Let $(r_{i,N})$ be a critical sequence with limit $R$, and use the notation \eqref{eq:cproc-pin-variances}. Then the following hold.
\begin{enumerate}
\item The law $\rho_R$ is well defined. The density $p_{v^R}$ is continuous and strictly positive on $\R$; in particular, $p_{v^R}(0)>0$. The marginals of $\rho_R$ are given by \eqref{cd-pin-head-density}, and $\sum_i(y_i^2-v_i^R)=0$ $\rho_R$-almost surely.
\item Let $x$ have law $\pi_A$, as in \eqref{eq:cproc-generator}, and let $y^N=(N^{-1/3}x_i)_{i\le N}$. Then $y^N$ has law $\mu_{v_N}$, with $v_N=(v_{i,N})_{i\le N}$. For every $J\ge1$, the law of $(y_i^N)_{i\le J}$ converges in total variation to the law of $(y_i)_{i\le J}$ under $\rho_R$.
\item There exists $N_0$ such that the following holds for every $\mu\in\{\rho_R\}\cup\{\mu_{v_N}:N\ge N_0\}$, with standardized coordinates $z_i=y_i/\sqrt{v_i}$ (where $v=v^R$ or $v=v_N$, respectively). For every $q>0$, $\sup_i\E_\mu|z_i|^q\le C_{q,R}$. For every $p\ge1$ and every real sequence $(w_i)\in\ell^2$, the series $\sum_iw_i(z_i^2-1)$ converges in $L^p(\mu)$, and
\begin{equation}\label{cd-pin-chaos}
\Big\|\sum_iw_i(z_i^2-1)\Big\|_{L^p(\mu)}\le C_{p,R}\Big(\sum_iw_i^2\Big)^{1/2}.
\end{equation}
The constants depend on $q$, $p$, and the sequence $(r_{i,N})$, but not on $N$, $i$, or $w$. More generally, for every $m\ge3$ there exists $N_0(m)$ such that, for $\mu$ as above with $N\ge N_0(m)$, the law of $(z_i)_{i\le m}$ under $\mu$ has density at most $C_{m,R}$ with respect to the standard Gaussian law on $\R^m$.
\item We have $\rho_R(E_R)=1$, and $\E_{\rho_R}\|y\|_R^2\le C_{2,R}\sum_i(2R_i^2)^{-1}<\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
Note that $v^R$ is a variance sequence, by \eqref{eq:cproc-weyl-limit}, with $\sum_i(v_i^R)^2=\frac14\sum_iR_i^{-2}<\infty$ and $\sum_iv_i^R=\infty$. Part (a) follows from \cref{lem:cond-three,lem:cond-consistent,gp-head-density,prop:cond-constraint}; for the positivity of $p_{v^R}$ on all of $\R$, we use that $\sum_iv^R_i=\infty$.

For (b), \cref{prop:cond-bingham} shows that $\pi_A=\mu_q$ in the eigencoordinates, with $q_i=(z-\alpha_i)^{-1}=(2r_{i,N})^{-1}$, and that $N^{-1/3}x$ has law $\mu_{N^{-2/3}q}=\mu_{v_N}$. Using \eqref{cd-inverse-convergence}, we have $\sum_i(v_{i,N}-v_i^R)^2=\frac14\sum_i|R_{i,N}^{-1}-R_i^{-1}|^2\to0$. The second part of \cref{prop:cond-continuity}, with $v^{(N)}=v_N$ and $A=\{1,\dots,J\}$, implies the convergence of $(y_i^N)_{i\le J}$ in total variation.

For (c), let $B=\{1,\dots,m\}$ with $m\ge3$. The first part of \cref{prop:cond-continuity} gives the bound $M(v^R,B)$ on the density of $(z_i)_{i\le m}$ under $\rho_R$ with respect to the standard Gaussian law, the bound $\sup_i\E_{\rho_R}|z_i|^q\le M(v^R,B)\E|G|^q$ for $q\ge1$, and \eqref{cd-pin-chaos} with $C_{p,R}=2C_pM(v^R,B)^{1/p}$, where $G$ is a standard Gaussian variable and $C_p$ is the constant of \cref{lem:cond-chaos}. By the second part of \cref{prop:cond-continuity}, the same bounds hold for $\mu_{v_N}$, $N\ge N_0(m)$, with $M(v^R,B)$ replaced by $2M(v^R,B)$. We take $N_0=N_0(3)$ for the moment bounds and the moment bounds for quadratic statistics; for $q<1$, the moment bound follows from the case $q=1$.

Finally, the first part of \cref{prop:cond-continuity} with $u_i=v_i^R/R_i$ gives $\E_{\rho_R}\|y\|_R^2=\E_{\rho_R}\sum_iu_iz_i^2\le M(v^R,B)\sum_i(2R_i^2)^{-1}$, which proves (d).
\end{proof}

\chapter{The critical profile}\label{sec:crit-profile}

The goal of this section is to prove \cref{thm:intro-critical}, which describes the mixing profile in the critical window $c_N=1+\sigma N^{-1/3}$. The proof has a deterministic part and a probabilistic part. The deterministic part is \cref{cd-profile}. Consider a sequence of half-precisions that satisfies the critical Weyl bounds and a lower bound on the first gap, and whose scaled inverses converge. We show that the total variation distance $D_N(N^{2/3}s)$ then converges, locally uniformly in $s>0$, to the total variation distance $F_R(s)$ between the time-$s$ law of the normalized critical limit process of \cref{sec:crit-process} and the limiting Gibbs law. The limit is continuous, positive, and strictly decreasing, and \cref{cd-quantiles} transfers the convergence to the mixing times at every fixed accuracy. The probabilistic part is \cref{cd-goe-profile}. We transfer the deterministic theorem to the GOE model with a localized form of the continuous mapping theorem (\cref{lem:cprof-varying-map}), applied to Borel maps that send the spectral data to the finite profiles and mixing times. The limiting curves are measurable functions of a single Airy point process, the profile is random, and from the limit of the ratio of two mixing times we deduce that there is no cutoff. Finally, in \cref{cl3-density-clock} we bound the mixing times above and below by multiples of $N^{2/3}\log(1/\eps)$, for every accuracy $\eps\in(0,1/2)$, and in \cref{critical-finite-time-positivity} we deduce the lower bound $F_R(s)\ge c_1e^{-C_1s}$.

The proofs rely on several earlier results. \Cref{sec:process} provides the representation of the dynamics through the unnormalized process (\cref{cd-lift}) and its moments (\cref{cd-lift-moments}), and \cref{sec:heat} provides the heat estimates of \cref{cd-heat-profiles}. \Cref{sec:inequalities} contains the functional inequalities of \cref{cg-many-soft-pi,cg-three-soft-lsi,cg-critical-lsi} and the density bounds of \cref{cg-mean-level-density}. \Cref{sec:density} bounds moments of the density of the time-$t$ law and gives exponential relaxation from positive times (\cref{cl3-actual-source-density,cg-source-l2-decay}). \Cref{sec:crit-process} constructs the critical limit process; finitely many rescaled coordinates converge in law to its normalization (\cref{cd-functional}), and the rescaled Gibbs measures converge to the conditioned Gaussian law of \cref{cd-pin}. \Cref{sec:spectral} establishes the spectral geometry of the GOE in the critical window (\cref{cg-canonical-weyl}). \Cref{tab:cprof-inputs} records the precise statements we use. Conversely, \cref{cd-profile} is used again in \cref{sec:outer-hot,sec:outer-cold}, where the critical profile is studied far from the critical temperature.

\section{Conditions, notation, and main results}\label{sec:cprof-setup}

\subsection{The critical spectral conditions}

Throughout this section $b=N^{2/3}$. We work with the Gibbs measure written through half-precisions: for a vector $r=(r_1,\dots,r_N)$ we set
\begin{equation}\label{eq:cprof-gibbs}
\pi_r(dx)=\frac1{\mathcal Z_r}\exp\Big(-\sum_{i=1}^Nr_ix_i^2\Big)\,\nu_N(dx),
\end{equation}
and we let $(P^r_t)_{t\ge0}$ be the semigroup of the Langevin diffusion with generator $L_r=\Delta_{S_N}-\nabla_{S_N}(\sum_ir_ix_i^2)\cdot\nabla_{S_N}$. For the model with matrix $A=cW_N$, written in an eigenbasis, the half-precisions are $r_i=(z-c\lambda_i)/2$, where $z$ is the Lagrange multiplier (see \eqref{eq:model-precision-form}); since adding a multiple of $|x|^2$ to the potential changes neither the generator nor the Gibbs measure, $\pi_r$ and $P^r_t$ are then the Gibbs measure $\pi_{N,c}$ and the semigroup $P_t$ of \cref{sec:model}. When $r$ is fixed we drop it from the notation and write $\pi_N=\pi_r$, $P_t=P^r_t$, $D_N(t)=\tvnorm{\nu_NP_t-\pi_N}$, and $t_N(\eps)=\inf\{t\ge0:D_N(t)\le\eps\}$.

Recall from \cref{def:spec-critical-conditions} that, for constants $0<c_0\le C_0$ and $\delta>0$, a vector $r=(r_1,\dots,r_N)$ with $0<r_1\le r_2\le\cdots\le r_N$ satisfies the \emph{critical spectral conditions with constants $(c_0,C_0,\delta)$} if
\begin{gather}
\sum_{i=1}^N\frac1{2r_i}=N,\label{eq:cprof-trace}\\
c_0\Big(\frac iN\Big)^{2/3}\le r_i\le C_0\Big(\frac iN\Big)^{2/3}\qquad(1\le i\le N),\label{eq:cprof-weyl}\\
r_2-r_1\ge\delta/b.\label{eq:cprof-gap}
\end{gather}
These are the three conditions in \eqref{cg-weyl-hypotheses}. As in \cref{def:cproc-critical}, \eqref{eq:cprof-trace} is the trace condition and \eqref{eq:cprof-weyl} are the Weyl bounds; we call \eqref{eq:cprof-gap} the first-gap bound. The trace condition and the Weyl bounds suffice for the moment estimates of \cref{sec:process} and for the lower bound of \cref{cg-entrance-lower}; the first-gap bound enters through the functional inequalities of \cref{cg-critical-lsi} and the density estimates of \cref{sec:density}.

As in \cref{def:cproc-critical}, sequences $r_{\cdot,N}=(r_{i,N})_{i\le N}$ of such vectors are indexed by an infinite set $\mathcal N$ of integers, and limits as $N\to\infty$ are taken along $\mathcal N$. We write $R_{i,N}=br_{i,N}$ and set $R_{i,N}^{-1}=0$ for $i>N$. A sequence $(r_{\cdot,N})_{N\in\mathcal N}$ \emph{converges to} a sequence $R=(R_i)_{i\ge1}$ of positive numbers if
\begin{equation}\label{eq:cprof-conv}
\lim_{N\to\infty}\sum_{i\ge1}\big(R_{i,N}^{-1}-R_i^{-1}\big)^2=0
\qquad\text{and}\qquad
\lim_{i\to\infty}\frac{R_i}{i^{2/3}}=\gamma\ \text{ for some }\gamma\in(0,\infty).
\end{equation}
A sequence that satisfies the critical spectral conditions with fixed constants for every $N\in\mathcal N$ and converges to $R$ is a critical sequence with limit $R$ in the sense of \cref{def:cproc-critical}, which in addition satisfies the first-gap bound. For such a sequence, $R$ is nondecreasing and $R_2-R_1\ge\delta$, since $R_{i,N}\to R_i$ for each $i$. We denote by $\mathcal P$ the set of sequences $R=(R_i)_{i\ge1}$ with
\begin{equation}\label{eq:cprof-class}
0<R_1<R_2\le R_3\le\cdots\qquad\text{and}\qquad\lim_{i\to\infty}R_i/i^{2/3}\in(0,\infty).
\end{equation}
Every $R\in\mathcal P$ satisfies $\inf_iR_i/i^{2/3}>0$ and $\sup_iR_i/i^{2/3}<\infty$. The next lemma shows that every $R\in\mathcal P$ is the limit of a sequence satisfying the critical spectral conditions; we use it to define the limiting objects for every $R\in\mathcal P$, and in \cref{sec:cprof-goe} to prove that they depend measurably on $R$.

\begin{lemma}[Finite approximations of a limiting sequence]\label{lem:cprof-approx}
Identify $R\in\mathcal P$ with the sequence $u=(R_i^{-1})_{i\ge1}\in\ell^2$. Then $\mathcal P$ is a Borel subset of $\ell^2$, and there exist Borel maps $R\mapsto r^{(N)}(R)\in\R^N$, $N\ge2$, with the following property. For every $R\in\mathcal P$ there exists $N_1(R)$ such that, for $N\ge N_1(R)$, the vector $r^{(N)}(R)$ satisfies the critical spectral conditions with constants
\begin{equation}\label{eq:cprof-approx-constants}
c_0=\min\Big(1,\inf_i\frac{R_i}{i^{2/3}}\Big),\qquad C_0=\max\Big(2,\sup_i\frac{R_i}{i^{2/3}}\Big),\qquad \delta=R_2-R_1,
\end{equation}
and the sequence $(r^{(N)}(R))_{N}$ converges to $R$.
\end{lemma}

\begin{proof}
The set $\mathcal P$ is Borel, because it is defined by countably many conditions on the coordinates $u_i$ (positivity, monotonicity, and existence of $\lim_ii^{2/3}u_i$ in $(0,\infty)$). Fix $R\in\mathcal P$, let $c_R=\inf_iR_i/i^{2/3}$, and let $M=\lfloor N^{1/2}\rfloor$. Define
\begin{equation*}
\Theta_N=\Big(2N^{1/3}-\sum_{i\le M}R_i^{-1}\Big)^{-1}\sum_{M<i\le N}i^{-2/3}
\end{equation*}
whenever the bracket is positive, let $\hat R_{i,N}=R_i$ for $i\le M$ and $\hat R_{i,N}=\Theta_Ni^{2/3}$ for $M<i\le N$, let $(R_{i,N})_{i\le N}$ be the nondecreasing rearrangement of $(\hat R_{i,N})_{i\le N}$, and set $r^{(N)}_i(R)=R_{i,N}/b$. When the bracket is not positive, set $r^{(N)}(R)=(1/2,\dots,1/2)$. These maps are Borel, since $\Theta_N$ is a continuous function of finitely many coordinates of $u$ on the open set where the bracket is positive, and rearrangement is continuous.

We now verify the critical spectral conditions for large $N$. Recall that $\sum_{i\le n}i^{-2/3}=3n^{1/3}+O(1)$, which gives $\sum_{M<i\le N}i^{-2/3}=3N^{1/3}+O(N^{1/6})$. Further, $\sum_{i\le M}R_i^{-1}\le c_R^{-1}\sum_{i\le M}i^{-2/3}=O(N^{1/6})$. Then $\Theta_N\to3/2$, and $\Theta_N\in[1,2]$ for $N\ge N_1(R)$. By the definition of $\Theta_N$,
\begin{equation*}
\sum_{i\le N}\frac1{2r^{(N)}_i(R)}=\frac b2\Big(\sum_{i\le M}R_i^{-1}+\Theta_N^{-1}\sum_{M<i\le N}i^{-2/3}\Big)=\frac b2\cdot2N^{1/3}=N,
\end{equation*}
which is the trace condition. Before rearrangement we have $c_0i^{2/3}\le\hat R_{i,N}\le C_0i^{2/3}$ for every $i$, with the constants \eqref{eq:cprof-approx-constants}. These bounds survive the rearrangement: at most $i-1$ indices $j$ satisfy $\hat R_{j,N}<c_0i^{2/3}$ (all of them have $j<i$), so the $i$-th smallest value is at least $c_0i^{2/3}$, and at least $i$ indices satisfy $\hat R_{j,N}\le C_0i^{2/3}$ (namely $j\le i$), which bounds the $i$-th smallest value by $C_0i^{2/3}$. Dividing by $b=N^{2/3}$ gives the Weyl bounds. For large $N$ we have $\Theta_N(M+1)^{2/3}\ge(M+1)^{2/3}>R_2$. Then the two smallest entries are $R_1$ and $R_2$, and the first-gap bound holds with $\delta=R_2-R_1$.

Finally, let $\hat u_N$ be the vector $(\hat R_{i,N}^{-1})_{i\le N}$, padded with zeros. Then
\begin{equation*}
\|\hat u_N-u\|_2^2=\sum_{M<i\le N}\big(\Theta_N^{-1}i^{-2/3}-R_i^{-1}\big)^2+\sum_{i>N}R_i^{-2}\le2(1+c_R^{-2})\sum_{i>M}i^{-4/3},
\end{equation*}
which tends to zero. The vector $(R_{i,N}^{-1})_{i\ge1}$ is the nonincreasing rearrangement of $\hat u_N$, and $u$ is nonincreasing. Rearrangement does not increase the $\ell^2$ distance to $u$: for $a\ge b$ and $c\ge d$,
\[
(a-d)^2+(b-c)^2-(a-c)^2-(b-d)^2=2(a-b)(c-d)\ge0.
\]
Successively exchanging inverted pairs therefore shows that sorting the first $N$ entries of $\hat u_N$ can only decrease their squared distance to $(u_i)_{i\le N}$; the entries after $N$ remain zero. Consequently the inverse vectors converge to $u$ in $\ell^2$. The second condition in \eqref{eq:cprof-conv} is part of the definition of $\mathcal P$.
\end{proof}

\subsection{Notation}

We fix the following notation for a vector $r$ satisfying the critical spectral conditions.
\begin{itemize}
\item We write $q_i=(2r_i)^{-1}$ for the variances of the associated conditioned Gaussian law. We have $\sum_iq_i=N$ by \eqref{eq:cprof-trace}, and $\pi_N$ is the law of independent centered Gaussians with variances $q_i$ conditioned on $|x|^2=N$ (\cref{sec:conditioning}).
\item For $t>0$ the law $\nu_NP_t$ has a positive density of class $C^2$ in space and $C^1$ in time with respect to $\pi_N$, by the regularity argument of \cref{lem:dens-derivative}. We write $f_{N,s}=d(\nu_NP_{bs})/d\pi_N$ for $s>0$. By reversibility, $f_{N,s}=P_{bs}f_{N,0}$, where $f_{N,0}=d\nu_N/d\pi_N$. Poincar\'e inequalities stated on smooth functions extend to $H^1$ by smooth approximation on the compact weighted spheres; the integration by parts arguments below require only this $C^2$ spatial regularity.
\item For a probability measure $\mu$ on $S_N$ and $J\le N$, we write $\mu^{\le J}$ for the law of the rescaled first $J$ coordinates $(N^{-1/3}x_i)_{i\le J}$ under $\mu$. For a probability measure $\mu$ on $\R^{\N}$ (with the product Borel $\sigma$-field), $\mu^{\le J}$ is the law of the first $J$ coordinates. We set $D_N^{\le J}(t)=\tvnorm{(\nu_NP_t)^{\le J}-\pi_N^{\le J}}$. Total variation distances do not change under the rescaling.
\item We let $Y$ be the unnormalized process of \cref{cd-lift} with half-precisions $r_i$ and $Y(0)=g$, a standard Gaussian vector, so that $X=\sqrt NY/|Y|$ is the Langevin diffusion started from $\nu_N$. We write $\mathcal A_t=|Y(t)|^2$, as in \cref{sec:process}, and consider the scaled processes
\begin{equation}\label{eq:cprof-scaled}
U_{i,N}(s)=N^{-1/6}Y_i(bs),\qquad Z_N(s)=b^{-1}\mathcal A_{bs},\qquad N^{-1/3}X(bs)=\frac{U_N(s)}{\sqrt{Z_N(s)}}.
\end{equation}
The processes $B_i^{(N)}(s)=b^{-1/2}B_i(bs)$ are independent Brownian motions, and the equation $dY_i=-2r_iY_i\,dt+\sqrt{2/N}\,|Y|\,dB_i$ becomes
\begin{equation}\label{eq:cprof-scaled-sde}
dU_{i,N}=-2R_{i,N}U_{i,N}\,ds+\sqrt{2Z_N}\,dB_i^{(N)}.
\end{equation}
\end{itemize}
Constants denoted $C,C'$ may change from line to line, and small positive constants always carry a subscript, since the letter $c$ alone denotes the rescaled inverse temperature. Unless stated otherwise, constants depend only on $(c_0,C_0,\delta)$ and on the parameters indicated in their subscripts, and never on $N$, $s$, or the conditioning values. A supremum of nonnegative errors over the empty set is defined to be zero.

\subsection{The critical limit process}\label{sec:cprof-limit}

Let $R\in\mathcal P$, and let $(r_{\cdot,N})$ be a sequence that satisfies the critical spectral conditions with fixed constants for every $N\in\mathcal N$ and converges to $R$ (such sequences exist by \cref{lem:cprof-approx}). We use the following objects from \cref{sec:crit-process}. They depend only on $R$, and not on the approximating sequence.

\begin{itemize}
\item \emph{The critical limit process} (\cref{cd-functional}). This is a pair $(U,Z)$ of processes, where $U=(U_i)_{i\ge1}$ is a sequence of continuous processes with $U_i(0)=0$, and $Z$ is continuous on $(0,\infty)$ with $Z(s)>0$ for every $s>0$. Almost surely, $s^{1/2}Z(s)$ converges to a positive constant as $s\downarrow0$. For every $J$ and $0<s_0<s_1$, the processes $(N^{-1/3}X_i(bs))_{i\le J}$, $s\in[s_0,s_1]$, converge in distribution in $C([s_0,s_1],\R^J)$ to $(U_i(s)/\sqrt{Z(s)})_{i\le J}$, by \eqref{cd-angular-functional}. Recall from \cref{cd-functional} that
\begin{equation}\label{eq:cprof-normalized}
\xi(s)=\big(U_i(s)/\sqrt{Z(s)}\big)_{i\ge1},\qquad s>0,
\end{equation}
is the normalized critical limit process. We write $\mu^\infty_s$ for its law on $\R^\N$.
\item \emph{The limiting Gibbs law} (\cref{cd-pin}). The probability measure $\rho_R$ on $\R^\N$ is the Gaussian sequence with variances $(2R_i)^{-1}$ conditioned on the vanishing of its centered radial series; at the critical temperature this law is due to Du and Huang \cite[Section~2.2]{DuHuang2026}. For each $J$, the marginal $\rho_R^{\le J}$ has a density with respect to Lebesgue measure on $\R^J$, and $\pi_N^{\le J}\to\rho_R^{\le J}$ in total variation.
\end{itemize}
We define the \emph{critical mixing profile} by
\begin{equation}\label{eq:cprof-profile}
F_R(s)=\tvnorm{\mu^\infty_s-\rho_R},\qquad s>0,
\end{equation}
the total variation distance on $\R^\N$ between the law of the normalized critical limit process at time $s$ and the limiting Gibbs law.

\Cref{tab:cprof-inputs} lists the results from other sections that the proofs use, with the form in which we use them. The constants in the middle column depend only on the constants of the critical spectral conditions and on the indicated parameters.

\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Result & What is used & Hypotheses\\
\midrule
\cref{cd-lift} & $X=\sqrt NY/|Y|$ is the Langevin diffusion started from the law of $\sqrt NY(0)/|Y(0)|$; with $Y(0)=g$ this law is $\nu_N$ & any real $r$; $Y(0)\ne0$ almost surely, independent of the Brownian motions\\
\cref{cd-heat-profiles} & $\bar h(t)\asymp(1+t)^{-1/2}$ and $h_i(t)\le C(1+t)^{1/2}(1+r_it)^{-1}$ for $0\le t\le Kb$ & \eqref{eq:cprof-trace}, \eqref{eq:cprof-weyl}\\
\cref{cd-lift-moments} & $\E[(N\bar h(t)/\mathcal A_t)^p]\le C_{K,p}$ and $\|Y_i(t)^2\|_p\le C_{K,p}h_i(t)$ for $t\le Kb$, $N\ge N_0$ & \eqref{eq:cprof-trace}, \eqref{eq:cprof-weyl}\\
\cref{cg-mean-level-density} & density of $\sum_iq_iG_i^2$ at its mean is at least $c_{\delta'}m_2^{-1/2}$; with one term removed, the density is at most $C_{\delta'}m_2^{-1/2}$, where $m_2=\sum_iq_i^2$ & three weights $\ge\delta'\max_iq_i$\\
\cref{cg-many-soft-pi} & Poincar\'e constant at most $1/t$ & see \cref{lem:cprof-radius}\\
\cref{cg-three-soft-lsi} & $C_{\mathrm{LS}}\le C_{\delta'}/t+C_{\delta'}C_{\mathrm P}$ & see \cref{lem:cprof-radius}\\
\cref{cg-critical-lsi} & $C_{\mathrm P}(\pi_N)\le K_{\mathrm P}b$ & critical spectral conditions\\
\cref{cl3-actual-source-density} & $\sup_{t\ge s_0b}\|d(\nu_NP_t)/d\pi_N\|_{L^p(\pi_N)}\le C_{p,s_0}$, $N\ge N_0$ & critical spectral conditions\\
\cref{cd-functional,cd-pin} & the critical limit process, convergence of its normalized coordinates, the limiting Gibbs law, and the convergence of $\pi_N^{\le J}$, as listed in \cref{sec:cprof-limit} & critical spectral conditions, convergence to $R$\\
\cref{prop:cond-continuity}; \cref{cd-pin}(c) & for $m\ge3$ and $N\ge N_0(m)$, the law of $(\sqrt{2R_{i,N}}\,N^{-1/3}x_i)_{i\le m}$ under $\pi_N$ has a density with respect to the standard Gaussian law on $\R^m$ that is bounded uniformly in $N$, by domination and continuity in the variance sequence & critical spectral conditions, convergence to $R$\\
\cref{gp-head-density} & marginal densities of a Gaussian law conditioned on a sphere & three remaining coordinates\\
\cref{cg-canonical-weyl} & GOE: critical spectral conditions on events of probability close to one; joint convergence in distribution of the spectral data & $|\sigma|\le M$\\
\bottomrule
\end{tabular}
\caption{Results from other sections used in \cref{sec:crit-profile}. Here $h_i(t)$ and $\bar h(t)=N^{-1}\sum_ih_i(t)$ are the heat quantities of \cref{cd-heat-profiles}, $\mathcal A_t=|Y(t)|^2$, and $G_i$ are independent standard Gaussians.}
\label{tab:cprof-inputs}
\end{table}

\subsection{Main results}

\begin{theorem}[The critical profile along a deterministic sequence]\label{cd-profile}
Let $R\in\mathcal P$, and let $(r_{\cdot,N})_{N\in\mathcal N}$ satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$ for every $N\in\mathcal N$ and converge to $R$. Then
\begin{equation}\label{cd-full-tv-limit}
\lim_{N\to\infty}\sup_{s\in[s_0,s_1]}\big|D_N(bs)-F_R(s)\big|=0\qquad\text{for every }0<s_0<s_1<\infty.
\end{equation}
The function $F_R$ is continuous and strictly decreasing on $(0,\infty)$, it satisfies $F_R(s)>0$ for every $s>0$, and
\begin{equation*}
\lim_{s\downarrow0}F_R(s)=1,\qquad\lim_{s\to\infty}F_R(s)=0.
\end{equation*}
\end{theorem}

Thus $F_R$ is a continuous strictly decreasing bijection from $(0,\infty)$ onto $(0,1)$, and it has a continuous inverse $F_R^{-1}\colon(0,1)\to(0,\infty)$.

\begin{corollary}[Mixing times in the critical window]\label{cd-quantiles}
Under the hypotheses of \cref{cd-profile}, for every compact interval $I\subset(0,1)$,
\begin{equation}\label{cd-quantile-limit}
\lim_{N\to\infty}\sup_{\eps\in I}\big|N^{-2/3}t_N(\eps)-F_R^{-1}(\eps)\big|=0.
\end{equation}
In particular, $F_R^{-1}(\eps)/F_R^{-1}(1-\eps)>1$ for every $\eps\in(0,1/2)$.
\end{corollary}

We now turn to the GOE model, and we recall the limiting spectral objects of \cref{sec:spectral}. Let $\chi_1<\chi_2<\cdots$ be the reflected GOE Airy point process, the limit of $(N^{2/3}(2-\lambda_i))_{i\le k}$ for each fixed $k$ \cite[Theorem~1.1]{RamirezRiderVirag2011}, and let $\Delta_i=\chi_i-\chi_1$. Let $\Xi$ be the regularized inverse-gap statistic of \cref{sp-raw-gap-resolvent}, constructed in \cite[Theorem~6.1]{LandonSosoe2022}, and let
\begin{equation}\label{cd-airy-root-display}
\mathscr S(x)=\Xi+\frac1x+\sum_{i\ge2}\Big(\frac1{x+\Delta_i}-\frac1{\Delta_i}\Big),\qquad x>0,
\end{equation}
as in \eqref{sp-airy-root-function}. By \cref{sp-airy-counts} (see also \cite[Proposition~1.4]{DuHuang2026}), almost surely $\mathscr S$ is continuous and strictly decreasing, with limits $+\infty$ at $0$ and $-\infty$ at $\infty$. For each $\sigma\in\R$, there exists a unique $\varrho_\sigma>0$ with $\mathscr S(\varrho_\sigma)=\sigma$. The limiting scaled half-precisions are those of \eqref{eq:spec-limiting-half-precisions}:
\begin{equation}\label{eq:cprof-airy-rates}
R_1^\sigma=\frac{\varrho_\sigma}2,\qquad R_i^\sigma=\frac{\Delta_i+\varrho_\sigma}2\quad(i\ge2).
\end{equation}
Almost surely the $\chi_i$ are distinct \cite[Proposition~3.5]{RamirezRiderVirag2011} and $\chi_i/(3\pi i/2)^{2/3}\to1$ \cite[Proposition~1.4]{DuHuang2026}. These facts show that $R^\sigma=(R^\sigma_i)_{i\ge1}$ belongs to $\mathcal P$, with $R^\sigma_i/i^{2/3}\to(3\pi/2)^{2/3}/2$. We write $\rho_\sigma=\rho_{R^\sigma}$ and $F_\sigma=F_{R^\sigma}$ on this event, and $F_\sigma(s)=e^{-s}$ on its complement, which has probability zero. By \cref{lem:cprof-measurable} below, $F_\sigma$ and $F_\sigma^{-1}$ are random elements of $C((0,\infty))$ and $C((0,1))$, where these spaces carry the topology of uniform convergence on compact subsets, and they are measurable functions of $(\Xi,(\Delta_i^{-1})_{i\ge2})$. Finally, we use the augmented spectral data $(\Xi_N,\mathbf b_N)$ of \cref{sp-raw-gap-resolvent}: with $\Delta_{i,N}=N^{2/3}(\lambda_1-\lambda_i)$,
\begin{equation}\label{eq:cprof-augmented}
\Xi_N=\sum_{i=2}^N\Delta_{i,N}^{-1}-N^{1/3},\qquad \mathbf b_N=\big(\Delta_{2,N}^{-1},\dots,\Delta_{N,N}^{-1},0,0,\dots\big)\in\ell^2.
\end{equation}

\begin{theorem}[Critical profiles of the GOE model]\label{cd-goe-profile}
Fix $m\ge1$ and $\sigma_1,\dots,\sigma_m\in\R$, and let $c_{N,j}=1+\sigma_jN^{-1/3}$. For each $j$, let $D_{N,j}$ and $t_{N,j}$ be the total variation distance and the mixing time of the Langevin dynamics with $c=c_{N,j}$ and the same matrix $W_N$, started from $\nu_N$ independently of $W_N$. Then, as $N\to\infty$,
\begin{equation}\label{eq:cprof-goe-limit}
\Big(\Xi_N,\mathbf b_N,\big(D_{N,j}(N^{2/3}\,\cdot\,),\,N^{-2/3}t_{N,j}(\cdot)\big)_{j\le m}\Big)
\Longrightarrow
\Big(\Xi,(\Delta_i^{-1})_{i\ge2},\big(F_{\sigma_j},\,F_{\sigma_j}^{-1}\big)_{j\le m}\Big)
\end{equation}
in distribution in $\R\times\ell^2\times\big(C((0,\infty))\times C((0,1))\big)^m$. Moreover, for every $j$ and every $\eps\in(0,1/2)$, with the finite-$N$ quotient defined to be $1$ on the event $\{t_{N,j}(1-\eps)=0\}$,
\begin{equation}\label{eq:cprof-ratio}
\frac{t_{N,j}(\eps)}{t_{N,j}(1-\eps)}\Longrightarrow\frac{F_{\sigma_j}^{-1}(\eps)}{F_{\sigma_j}^{-1}(1-\eps)},
\end{equation}
and the limit is strictly greater than $1$ almost surely. In particular, for each fixed $\sigma$ there is no cutoff.
\end{theorem}

We note that the limit in \eqref{eq:cprof-goe-limit} is a function of a single Airy point process for all $j$. The convergence is stated in distribution: the theorem does not specify a joint coupling across matrix sizes with the limiting Airy point process. Its proof applies \cref{lem:cprof-varying-map} to the joint law of the spectral data, and it uses, at each confidence level, the critical spectral conditions with fixed constants.

\begin{corollary}[Exponential lower bound for the critical profile]\label{critical-finite-time-positivity}
\begin{enumerate}
\item Under the hypotheses of \cref{cd-profile}, there exist $c_1,C_1>0$, depending only on $(c_0,C_0,\delta)$, such that $F_R(s)\ge c_1e^{-C_1s}$ for every $s>0$.
\item For every $\sigma\in\R$, almost surely there exist $c_1,C_1>0$ such that $F_\sigma(s)\ge c_1e^{-C_1s}$ for every $s>0$.
\end{enumerate}
\end{corollary}

\subsection{Outline of the proofs}

To prove \cref{cd-profile}, we first establish pointwise convergence at every positive time (\cref{cd-pointwise-profile}). We combine two bounds.
\begin{enumerate}
\item The coordinates after the first $J$ contribute little to the total variation distance: for $s_0>0$, we have $0\le D_N(bs)-D_N^{\le J}(bs)\le CJ^{-1/3}$ for every $s\ge s_0$ (\cref{cd-averaged-tail}), where $C$ depends on $s_0$ but not on $s$ or $J$. The density $f_{N,s_0/2}$ is bounded in $L^2(\pi_N)$ by \cref{cl3-actual-source-density}, and finite semigroup smoothing bounds the energy of $f_{N,s}$ for $s\ge s_0$ (\cref{cd-finite-smoothing}). We combine this bound with a Poincar\'e inequality for the conditional law of the remaining coordinates, deduced from the logarithmic Sobolev inequality of \cref{cd-tail-lsi}. Its constant is of order $bJ^{-2/3}$ uniformly over all conditioning values. Here $J$ is fixed before $N\to\infty$.
\item For fixed $J$ and $s>0$, the first $J$ rescaled coordinates converge in total variation to their limiting law (\cref{cd-head-current}). Starting from the weak convergence of \cref{cd-functional}, we integrate by parts under $\pi_N$ along fields that move the first $J$ coordinates and compensate in the remaining ones. Gaussian domination of the Gibbs measure bounds the fields and their divergences (\cref{cd-stationary-fields}). Together with the energy estimate, this gives a translation bound uniform in $N$. Mollification and Scheff\'e's lemma then give total variation convergence at the chosen time.
\end{enumerate}
The Gibbs marginals converge in total variation by \cref{cd-pin}, and total variation on $\R^\N$ is the limit of the distances between finite heads (\cref{lem:cprof-product-tv}). Taking $N\to\infty$ and then $J\to\infty$ therefore proves \cref{cd-pointwise-profile}.

Finite semigroup smoothing also gives $\tvnorm{\nu_NP_{bt}-\nu_NP_{bs}}\le L_{s_0}|t-s|$ for $s,t\ge s_0$, uniformly in $N$. Weak convergence of finite heads and \cref{lem:cprof-product-tv} pass this estimate to the limiting laws, so $F_R$ is locally Lipschitz (\cref{lem:cprof-limit-continuity}). Monotonicity and a finite grid then upgrade pointwise convergence to locally uniform convergence. The finite exponential lower bound \eqref{eq:cprof-exp-lower} gives positivity of $F_R$. If $F_R$ were constant on an interval, correlations of the positive and negative parts of the finite density minus one would tend to zero there, while their constant spectral coefficients would tend to a positive number. The uniform finite spectral gap and a Chebyshev-polynomial argument exclude this (\cref{cd-finite-correlation,cd-vanishing-correlations}). The degree is fixed before $N\to\infty$ and tends to infinity afterwards. \Cref{tab:cprof-order} records the other parameter choices.

\begin{table}[!htbp]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Order & Parameter & Depends on\\
\midrule
1 & times $s\ge s_0$, for an anchor $s_0>0$ & --\\
2 & number $J\ge J_0$ of retained coordinates & $R$ (through $J_0$)\\
3 & mollifier scale $\alpha>0$ & chosen after $J$\\
4 & dimension $N\ge N_0(J,s_0)$ & $J$, $s_0$, the sequence $(r_{\cdot,N})$\\
5 & limit $N\to\infty$, then $\alpha\downarrow0$, then $J\to\infty$ & --\\
\bottomrule
\end{tabular}
\caption{Order of the choices in the proofs of \cref{cd-tail-lsi,cd-averaged-tail,cd-head-current,cd-pointwise-profile}: the conditional logarithmic Sobolev inequality, the bound on the remaining coordinates, total variation convergence of the first coordinates, and pointwise convergence of the full profile. The density is bounded in $L^2(\pi_N)$ at the time $s_0/2$. For convergence of the first coordinates alone, any fixed $J\ge1$ is allowed.}
\label{tab:cprof-order}
\end{table}

The lower bounds of \cref{sec:cprof-lower} do not use the profile. We derive them from a finite-dimensional estimate at a short time (\cref{cg-entrance-lower}) and a lower bound for reversible semigroups (\cref{cl3-density-two-time-lower}). In \cref{critical-finite-time-positivity} we pass the finite lower bound to $F_R$ through the pointwise convergence of \cref{cd-pointwise-profile}. Besides \cref{cd-profile}, the proof of \cref{cd-goe-profile} needs measurable dependence of $F_R$ on $R$, which follows from \cref{lem:cprof-approx} and \cref{cd-profile}. We then transfer the joint law of the spectral data to profiles and mixing times with the localized continuous mapping theorem \cref{lem:cprof-varying-map}, using the critical spectral conditions with fixed constants on events of probability close to one (\cref{cg-canonical-weyl}).

\section{General facts about Markov semigroups and densities}\label{sec:cprof-general}

In this section we collect a reversible lower bound, facts about total variation, and a criterion for vanishing spectral correlations. Throughout, $\tvnorm{\mu-\rho}=\sup_B|\mu(B)-\rho(B)|$, which equals $(1/2)\int|f-g|\,d\theta$ if $\mu=f\theta$ and $\rho=g\theta$.

\begin{lemma}[Reversible lower bound from two times]\label{cl3-density-two-time-lower}
Let $(P_t)_{t\ge0}$ be a Markov semigroup with reversible probability measure $\pi$, and let $\mu$ be a probability measure. Let $\ell>0$ and suppose that $\mu P_\ell$ has a density $h_\ell$ with respect to $\pi$ such that $\|h_\ell-1\|_{L^4(\pi)}\le M$, and that $\tvnorm{\mu P_{2\ell}-\pi}\ge d>0$. Then $4d^2\le M^2$, and
\begin{equation}\label{eq:cprof-two-time}
\tvnorm{\mu P_t-\pi}\ge\frac{4d^3}{M^2}\exp\Big(-\frac32\log(1/\vartheta)\,\frac t\ell\Big)\qquad(t\ge0),\qquad \vartheta=\min\Big(\frac12,\frac{4d^2}{M^2}\Big).
\end{equation}
\end{lemma}

\begin{proof}
All norms are in $L^p(\pi)$. Let $f=h_\ell-1$. By reversibility, $\mu P_{\ell+u}=(P_uh_\ell)\pi$ for $u\ge0$, so that
\begin{equation*}
\tvnorm{\mu P_{\ell+u}-\pi}=\frac12\|P_uf\|_1.
\end{equation*}
We set $a_j=\|P_{j\ell}f\|_2^2$ for $j\ge0$. Using that $P_\ell$ is selfadjoint and the Cauchy--Schwarz inequality, we find
\begin{equation*}
a_j=\ip{P_{(j-1)\ell}f}{P_{(j+1)\ell}f}\le\sqrt{a_{j-1}a_{j+1}}\qquad(j\ge1).
\end{equation*}
Further, $a_0\le\|f\|_4^2\le M^2$ and $a_1\ge\|P_\ell f\|_1^2=4\tvnorm{\mu P_{2\ell}-\pi}^2\ge4d^2$. From the last display, we see that $a_{j+1}=0$ would force $a_j=0$. Then all $a_j$ are positive, and the ratios $a_{j+1}/a_j$ are nondecreasing in $j$. As $P_\ell$ is a contraction on $L^2(\pi)$, we have $4d^2\le a_1\le a_0\le M^2$, and $a_{j+1}/a_j\ge a_1/a_0\ge\vartheta$. We conclude that $a_j\ge4d^2\vartheta^{j-1}$ for $j\ge1$.

Recall that $\|g\|_2\le\|g\|_1^{1/3}\|g\|_4^{2/3}$ by H\"older's inequality, and note that $\|P_uf\|_4\le\|f\|_4\le M$ by Jensen's inequality. We obtain $\|P_uf\|_1\ge\|P_uf\|_2^3/M^2$. For $u\ge\ell$ let $j=\lceil u/\ell\rceil$, so that $j\ell\ge u$ and $j-1<u/\ell$. The contraction property of $P_{j\ell-u}$ gives $\|P_uf\|_2^2\ge a_j$, and we find that
\begin{equation*}
\tvnorm{\mu P_{\ell+u}-\pi}\ge\frac{a_j^{3/2}}{2M^2}\ge\frac{4d^3}{M^2}\vartheta^{3(j-1)/2}\ge\frac{4d^3}{M^2}\exp\Big(-\frac32\log(1/\vartheta)\,\frac u\ell\Big).
\end{equation*}
For $t\ge2\ell$ we apply this with $u=t-\ell\le t$. For $t\le2\ell$, the distance is at least its value at time $2\ell$, because it is nonincreasing in time, and this value is at least $d\ge4d^3/M^2$. This proves \eqref{eq:cprof-two-time}.
\end{proof}

The argument uses only the logarithmic convexity of $t\mapsto\|P_tf\|_2^2$ for a reversible semigroup, a consequence of the spectral theorem.

\begin{lemma}[Total variation on a countable product]\label{lem:cprof-product-tv}
Let $\mu$ and $\rho$ be probability measures on $\R^\N$ with its product Borel $\sigma$-field. Then $J\mapsto\tvnorm{\mu^{\le J}-\rho^{\le J}}$ is nondecreasing and converges to $\tvnorm{\mu-\rho}$ as $J\to\infty$.
\end{lemma}

\begin{proof}
Let $\theta=(\mu+\rho)/2$ and $g=d\mu/d\theta-d\rho/d\theta$. Then $|g|\le2$ and $\tvnorm{\mu-\rho}=(1/2)\int|g|\,d\theta$. Let $\mathcal F_J$ be the $\sigma$-field generated by the first $J$ coordinates. The conditional expectation $g_J=\E_\theta[g\mid\mathcal F_J]$ is the difference of the densities of $\mu^{\le J}$ and $\rho^{\le J}$ with respect to $\theta^{\le J}$, evaluated at the first $J$ coordinates. Hence $\tvnorm{\mu^{\le J}-\rho^{\le J}}=(1/2)\int|g_J|\,d\theta$. Conditional Jensen gives $|g_J|\le\E_\theta[|g_{J+1}|\mid\mathcal F_J]$, and monotonicity follows. The $\sigma$-fields $\mathcal F_J$ generate the product $\sigma$-field, and the martingale convergence theorem \cite[Section~14.2]{Williams1991} implies that $g_J\to g$ in $L^1(\theta)$. This proves the convergence.
\end{proof}

\begin{lemma}[Total variation convergence from a translation bound]\label{cd-mollifier-criterion}
Let $J\ge1$, and let $\mu_n$, $n\ge1$, and $\mu$ be Borel probability measures on $\R^J$ such that $\mu_n$ converges weakly to $\mu$. For $w\in\R^J$, let $\tau_w(x)=x+w$, and let $\tau_w\mu$ be the image of $\mu$ under $\tau_w$.
\begin{enumerate}
\item If $\rho_n$, $n\ge1$, and $\rho$ are Borel probability measures on $\R^J$ such that $\rho_n$ converges weakly to $\rho$, then $\tvnorm{\mu-\rho}\le\liminf_{n\to\infty}\tvnorm{\mu_n-\rho_n}$.
\item Suppose that there exist $B<\infty$ and $n_0$ such that
\begin{equation}\label{cd-mollifier-criterion-bound}
\tvnorm{\tau_w\mu_n-\mu_n}\le B|w|\qquad\text{for all }n\ge n_0\text{ and }w\in\R^J.
\end{equation}
Then $\mu$ is absolutely continuous with respect to Lebesgue measure, and $\tvnorm{\mu_n-\mu}\to0$. In particular, if $\mu_n$ has the density $p_n$ and $\mu$ has the density $p$, then $p_n\to p$ in $L^1(\R^J)$.
\end{enumerate}
\end{lemma}

The second part involves no integration in time: it concerns one sequence of measures on $\R^J$ with $J$ fixed. The limit $\mu$ is the given weak limit, and its absolute continuity is part of the conclusion.

\begin{proof}
For the first part, we recall that, for probability measures on $\R^J$, the total variation distance is the supremum of $\mu(\phi)-\rho(\phi)$ over continuous functions $\phi$ with values in $[0,1]$. Indeed, let $E$ be a Borel set. Since the finite measure $\mu+\rho$ is regular \cite[Theorem~1.1]{Billingsley1999}, there exist a closed set $F\subset E$ and an open set $O\supset E$ such that $(\mu+\rho)(O\setminus F)$ is arbitrarily small. A continuous function with values in $[0,1]$ that equals $1$ on $F$ and $0$ off $O$ then approximates $\ind_E$ in $L^1(\mu+\rho)$. For each such $\phi$, the difference $\mu_n(\phi)-\rho_n(\phi)$ converges to $\mu(\phi)-\rho(\phi)$, and $\mu_n(\phi)-\rho_n(\phi)\le\tvnorm{\mu_n-\rho_n}$. Taking the supremum over $\phi$ proves the first part.

For the second part, the maps $\tau_w$ are continuous, and $\tau_w\mu_n$ converges weakly to $\tau_w\mu$. Then the first part and \eqref{cd-mollifier-criterion-bound} imply that
\begin{equation}\label{eq:cprof-limit-translation}
\tvnorm{\tau_w\mu-\mu}\le B|w|\qquad(w\in\R^J).
\end{equation}
Let $\eta$ be a smooth probability density supported in the unit ball, and let $\eta_\alpha(x)=\alpha^{-J}\eta(x/\alpha)$ for $\alpha>0$. For a Borel probability measure $\sigma$ on $\R^J$, the convolution $\sigma*\eta_\alpha$ has the density
\begin{equation*}
q_{\sigma,\alpha}(x)=\int\eta_\alpha(x-y)\,\sigma(dy),
\end{equation*}
which has integral one by Tonelli's theorem. For a Borel function $\phi$ with values in $[0,1]$, we have $(\sigma*\eta_\alpha)(\phi)=\int\eta_\alpha(w)\,(\tau_w\sigma)(\phi)\,dw$, and then
\begin{equation*}
\big|\sigma(\phi)-(\sigma*\eta_\alpha)(\phi)\big|\le\int\eta_\alpha(w)\,\tvnorm{\sigma-\tau_w\sigma}\,dw.
\end{equation*}
Since $|w|\le\alpha$ on the support of $\eta_\alpha$, the bounds \eqref{cd-mollifier-criterion-bound} and \eqref{eq:cprof-limit-translation} imply that
\begin{equation}\label{eq:cprof-mollifier-error}
\tvnorm{\mu_n-\mu_n*\eta_\alpha}\le B\alpha\quad(n\ge n_0),\qquad\tvnorm{\mu-\mu*\eta_\alpha}\le B\alpha.
\end{equation}
Now fix $\alpha>0$. For every $x$, the function $\eta_\alpha(x-\cdot)$ is bounded and continuous, and by weak convergence we have $q_{\mu_n,\alpha}(x)\to q_{\mu,\alpha}(x)$. These functions are probability densities. Writing $|q-q'|=q+q'-2\min(q,q')$ and applying dominated convergence to $\min(q_{\mu_n,\alpha},q_{\mu,\alpha})\le q_{\mu,\alpha}$, we find that $q_{\mu_n,\alpha}\to q_{\mu,\alpha}$ in $L^1(\R^J)$; this is Scheff\'e's lemma \cite[pp.~435--437]{Scheffe1947}, \cite[Section~5.10]{Williams1991}.
Using the triangle inequality and \eqref{eq:cprof-mollifier-error}, we obtain
\begin{equation*}
\limsup_{n\to\infty}\tvnorm{\mu_n-\mu}\le2B\alpha+\lim_{n\to\infty}\frac12\|q_{\mu_n,\alpha}-q_{\mu,\alpha}\|_{L^1(\R^J)}=2B\alpha.
\end{equation*}
As $\alpha$ is arbitrary, $\tvnorm{\mu_n-\mu}\to0$. Finally, let $E$ be a Borel set of Lebesgue measure zero. Then $(\mu*\eta_\alpha)(E)=0$, and \eqref{eq:cprof-mollifier-error} gives $\mu(E)\le B\alpha$ for every $\alpha>0$. Thus $\mu(E)=0$, and $\mu$ is absolutely continuous. The statement about densities follows from \cref{lem:model-tv}.
\end{proof}

\begin{lemma}[Vanishing spectral correlations]\label{cd-vanishing-correlations}
Let $\lambda_0>0$, $M<\infty$, and $0\le t_1<t_2$. For each $n\ge1$, let $c_n$ and $w_{n,j}$, $j\ge1$, be real numbers with $\sum_j|w_{n,j}|\le M$, let $\lambda_{n,j}\ge\lambda_0$ for $j\ge1$, and let
\begin{equation*}
h_n(t)=c_n+\sum_{j\ge1}w_{n,j}e^{-\lambda_{n,j}t}\qquad(t\ge0).
\end{equation*}
If $c_n\to c$ and $h_n(t)\to0$ for every $t\in[t_1,t_2]$, then $c=0$.
\end{lemma}

The coefficients $w_{n,j}$ may have either sign, and we assume no convergence of the $\lambda_{n,j}$ or of the $w_{n,j}$ as $n\to\infty$. The proof uses both the lower bound $\lambda_0$, which is uniform in $n$, and the bound on $\sum_j|w_{n,j}|$.

\begin{proof}
We use the Chebyshev polynomials $T_m$, defined by $T_0=1$, $T_1(x)=x$, and $T_{m+2}(x)=2xT_{m+1}(x)-T_m(x)$ \cite[(18.9.1) and Table~18.9.1]{OlverLozierBoisvertClark2010}. The identity $T_m(\cos\vartheta)=\cos(m\vartheta)$ \cite[(18.5.1)]{OlverLozierBoisvertClark2010} shows that $|T_m(x)|\le1$ for $x\in[-1,1]$.
We also need the lower bound
\begin{equation}\label{eq:cprof-chebyshev-growth}
T_m(x)\ge1+m^2(x-1)\qquad(x\ge1,\ m\ge0).
\end{equation}
To prove it, fix $x\ge1$, and let $d=x-1$ and $\Delta_m=T_{m+1}(x)-T_m(x)$. We show by induction that $T_m(x)\ge1+m^2d$ and $\Delta_m\ge(2m+1)d$. For $m=0$, we have $T_0=1$ and $\Delta_0=d$. If both bounds hold for $m$, then $T_{m+1}(x)=T_m(x)+\Delta_m\ge1+(m+1)^2d$, and the recursion gives $\Delta_{m+1}=\Delta_m+2dT_{m+1}(x)\ge(2m+1)d+2d=(2m+3)d$, since $T_{m+1}(x)\ge1$. This proves \eqref{eq:cprof-chebyshev-growth}.

Fix an integer $m\ge1$, and let $\tau=(t_2-t_1)/m$ and $\kappa=e^{-\lambda_0\tau}\in(0,1)$. We define the polynomial
\begin{equation*}
p_m(z)=\frac{T_m(2z/\kappa-1)}{T_m(2/\kappa-1)}=\sum_{k=0}^ma_kz^k.
\end{equation*}
The denominator is at least $1$ by \eqref{eq:cprof-chebyshev-growth}, and $p_m(1)=1$. For $z\in[0,\kappa]$ we have $2z/\kappa-1\in[-1,1]$, and \eqref{eq:cprof-chebyshev-growth} gives
\begin{equation}\label{eq:cprof-chebyshev-small}
|p_m(z)|\le\frac1{1+m^2(2/\kappa-2)}\le\frac1{1+2m\lambda_0(t_2-t_1)}\qquad(0\le z\le\kappa).
\end{equation}
In the last inequality, we used $2/\kappa-2=2(e^{\lambda_0\tau}-1)\ge2\lambda_0\tau$. Since $\sum_j|w_{n,j}|<\infty$, we may exchange the finite sum over $k$ with the sum over $j$, and we find
\begin{equation*}
\sum_{k=0}^ma_kh_n(t_1+k\tau)=c_np_m(1)+\sum_{j\ge1}w_{n,j}e^{-\lambda_{n,j}t_1}p_m\big(e^{-\lambda_{n,j}\tau}\big).
\end{equation*}
Here $p_m(1)=1$, $e^{-\lambda_{n,j}t_1}\le1$, and $e^{-\lambda_{n,j}\tau}\in(0,\kappa]$. Using \eqref{eq:cprof-chebyshev-small} and $\sum_j|w_{n,j}|\le M$, we obtain
\begin{equation*}
|c_n|\le\sum_{k=0}^m|a_k|\,|h_n(t_1+k\tau)|+\frac M{1+2m\lambda_0(t_2-t_1)}.
\end{equation*}
The times $t_1+k\tau$, $0\le k\le m$, lie in $[t_1,t_2]$, and the coefficients $a_k$ do not depend on $n$. Letting $n\to\infty$, we find that $|c|\le M/(1+2m\lambda_0(t_2-t_1))$. Letting $m\to\infty$, we conclude that $c=0$.
\end{proof}

We do not claim that the coefficients $a_k$ are bounded uniformly in $m$. This is why the degree $m$ is fixed before the limit $n\to\infty$.

\section{Lower bounds on the critical time scale}\label{sec:cprof-lower}

In this section we prove that the total variation distance stays above $3/4$ up to a time of order $b=N^{2/3}$ (\cref{cg-entrance-lower}), and then that it decays no faster than exponentially on the scale $b$ (\cref{cl3-density-clock}). The first estimate needs only the trace condition and the Weyl bounds.

\begin{lemma}[Lower bound at short critical times]\label{cg-entrance-lower}
There exist $s_*\in(0,1]$ and $N_0$, depending only on $c_0$ and $C_0$, such that the following holds. If $N\ge N_0$ and $r$ satisfies \eqref{eq:cprof-trace} and \eqref{eq:cprof-weyl}, then
\begin{equation*}
D_N(s_*b)\ge3/4.
\end{equation*}
\end{lemma}

\begin{proof}
We find an event that has probability at most $1/8$ under $\pi_N$ and probability at least $7/8$ under $\nu_NP_{s_*b}$.

\paragraph{Step 1: the stationary law.} By the Weyl bounds, the variances $q_i=(2r_i)^{-1}$ satisfy
\begin{equation}\label{eq:cprof-q-bounds}
\frac b{2C_0i^{2/3}}\le q_i\le\frac b{2c_0i^{2/3}}.
\end{equation}
In particular, $q_1,q_2,q_3\ge\delta'\max_iq_i$ with $\delta'=c_0/(3^{2/3}C_0)$, and $m_2=\sum_iq_i^2$ satisfies $b^2/(4C_0^2)\le m_2\le b^2/c_0^2$, since $\sum_ii^{-4/3}\le4$. Let $G_1,\dots,G_N$ be independent standard Gaussians, let $\varphi$ be the density of $\sum_iq_iG_i^2$, and let $\varphi_{-1}$ be the density of $\sum_{i\ge2}q_iG_i^2$. Recall that $\pi_N$ is the Gaussian law with variances $q_i$ conditioned on $|x|^2=N=\sum_iq_i$. By \cref{gp-head-density}, which applies since $N\ge4$ (we take $N_0\ge4$), the first coordinate has the density
\begin{equation*}
\pi_N(x_1\in dx)=\frac{\varphi_{-1}(N-x^2)}{\varphi(N)}\,\frac{e^{-x^2/(2q_1)}}{\sqrt{2\pi q_1}}\,dx,\qquad |x|<\sqrt N.
\end{equation*}
Indeed, in the notation of \cref{gp-head-density} with $A=\{1\}$ and $x=\sqrt{q_1}\,z$, the density of the centered sum $\sum_iq_i(G_i^2-1)$ at $0$ is $\varphi(N)$, and the density of $\sum_{i\ge2}q_i(G_i^2-1)$ at $-q_1(z^2-1)$ is $\varphi_{-1}(N-q_1z^2)$.
By \cref{cg-mean-level-density} and the bounds on $m_2$, there exist $c_3,C_3>0$, depending only on $c_0$ and $C_0$, such that $\varphi(N)\ge c_3/b$ and $\sup\varphi_{-1}\le C_3/b$. Inserting these bounds into the last display, we obtain, for every $a\in(0,1)$,
\begin{equation*}
\pi_N\big(x_1^2\le ab\big)\le\frac{C_3}{c_3}\int_{-\sqrt{ab}}^{\sqrt{ab}}\frac{dx}{\sqrt{2\pi q_1}}\le C_1\sqrt a,
\end{equation*}
where we used $q_1\ge b/(2C_0)$. We fix $a\in(0,1)$ with $C_1\sqrt a\le1/8$.

\paragraph{Step 2: the time-$t$ law.} By \cref{cd-lift}, $X(t)=\sqrt NY(t)/|Y(t)|$ has law $\nu_NP_t$. Using the Cauchy--Schwarz inequality and \cref{cd-lift-moments} with $K=1$ and $p=2$, we have, for $N\ge N_0$ and $0\le t\le b$,
\begin{equation*}
\E\big[X_1(t)^2\big]=N\,\E\Big[\frac{Y_1(t)^2}{\mathcal A_t}\Big]\le N\,\|Y_1(t)^2\|_2\,\big\|\mathcal A_t^{-1}\big\|_2\le C\,\frac{h_1(t)}{\bar h(t)}\le C_2(1+t).
\end{equation*}
In the last step we used \cref{cd-heat-profiles}: $h_1(t)\le C(1+t)^{1/2}$ and $\bar h(t)\ge c_4(1+t)^{-1/2}$, where $\bar h(t)=N^{-1}\sum_ih_i(t)$ and $c_4$ depends only on $c_0$ and $C_0$. We now fix $s_*\in(0,1]$ with $2C_2s_*\le a/8$, and we increase $N_0$ so that $s_*b\ge1$ for $N\ge N_0$. By Markov's inequality, we have
\begin{equation*}
\nu_NP_{s_*b}\big(x_1^2>ab\big)\le\frac{C_2(1+s_*b)}{ab}\le\frac{2C_2s_*}a\le\frac18.
\end{equation*}

\paragraph{Step 3: conclusion.} The event $\{x_1^2\le ab\}$ has probability at least $7/8$ under $\nu_NP_{s_*b}$ and at most $1/8$ under $\pi_N$. Hence $D_N(s_*b)\ge3/4$. The choices of $a$, $s_*$, and $N_0$ depend only on $c_0$ and $C_0$.
\end{proof}

\begin{corollary}[Mixing times at every accuracy]\label{cl3-density-clock}
\begin{enumerate}
\item There exist $c_1,C_1,c_2,C_2>0$ and $N_0$, depending only on $(c_0,C_0,\delta)$, such that, if $N\ge N_0$ and $r$ satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$, then
\begin{equation}\label{eq:cprof-exp-lower}
D_N(t)\ge c_1e^{-C_1t/b}\qquad(t\ge0),
\end{equation}
and, for every $\eps\in(0,1/2)$,
\begin{equation}\label{eq:cprof-clock}
c_2\,b\log(1/\eps)\le t_N(\eps)\le C_2\,b\log(1/\eps).
\end{equation}
\item For every $\eta>0$ and $M<\infty$, there exist $C_{\eta,M}$, $N_0$, and events $\mathcal A_N$ with $\liminf_{N\to\infty}\PP(\mathcal A_N)\ge1-\eta$ such that, on $\mathcal A_N$ and for $N\ge N_0$, the mixing times of the GOE model with $c=1+\sigma N^{-1/3}$ satisfy
\begin{equation*}
C_{\eta,M}^{-1}N^{2/3}\log(1/\eps)\le t_N(\eps)\le C_{\eta,M}N^{2/3}\log(1/\eps)
\end{equation*}
simultaneously for all $\sigma\in[-M,M]$ and all $\eps\in(0,1/2)$.
\end{enumerate}
\end{corollary}

The bounds hold for all $\eps\in(0,1/2)$ at once, so they apply to accuracies that depend on $N$.

\begin{proof}
We begin with the lower bound \eqref{eq:cprof-exp-lower}. Let $s_*$ be as in \cref{cg-entrance-lower} and $\ell=s_*b/2$. By \cref{cl3-actual-source-density} with $p=4$ and $s_0=s_*/2$, the density $h_\ell$ of $\nu_NP_\ell$ with respect to $\pi_N$ satisfies $\|h_\ell-1\|_{L^4(\pi_N)}\le\|h_\ell\|_{L^4(\pi_N)}+1\le M_4$, where $M_4$ depends only on $(c_0,C_0,\delta)$. Further, $D_N(2\ell)\ge3/4$ by \cref{cg-entrance-lower}. Then \cref{cl3-density-two-time-lower} with $d=3/4$ implies \eqref{eq:cprof-exp-lower}, with $M=M_4$, $c_1=27/(16M_4^2)$, and $C_1=3\log(1/\vartheta)/s_*$, where $\vartheta=\min(1/2,9/(4M_4^2))$.

For the lower bound in \eqref{eq:cprof-clock}, let $t\ge0$ with $D_N(t)\le\eps$. Then $c_1e^{-C_1t/b}\le\eps$ by \eqref{eq:cprof-exp-lower}, that is, $t\ge(b/C_1)\log(c_1/\eps)$. Taking the infimum over such $t$, we have $t_N(\eps)\ge(b/C_1)\log(c_1/\eps)$. For $\eps\le c_1^2$ we have $\log(c_1/\eps)\ge\log(1/\eps)/2$, and then $t_N(\eps)\ge(b/2C_1)\log(1/\eps)$. For $c_1^2<\eps<1/2$, we note that $D_N(t)\ge D_N(s_*b)\ge3/4$ for $t\le s_*b$. Then $t_N(\eps)\ge s_*b\ge s_*b\log(1/\eps)/\log(c_1^{-2})$; here $c_1<1$, because $M_4^2\ge9/4$ by \cref{cl3-density-two-time-lower}. The two cases together prove the lower bound, with $c_2=\min(1/(2C_1),s_*/\log(c_1^{-2}))$.

For the upper bound, we use the Poincar\'e inequality and the $L^2$ bound on the density at time $b$. Let $K_{\mathrm P}$ be as in \cref{tab:cprof-inputs}, so that $C_{\mathrm P}(\pi_N)\le K_{\mathrm P}b$ by the first part of \cref{cg-critical-lsi}, and let $C_{2,1}$ be the constant of \cref{cl3-actual-source-density} with $p=2$ and $s_0=1$, so that $\|f_{N,1}\|_{L^2(\pi_N)}\le C_{2,1}$. We increase $N_0$ so that both bounds hold for $N\ge N_0$; the constants $K_{\mathrm P}$, $C_{2,1}$, and $N_0$ depend only on $(c_0,C_0,\delta)$. The density $f_{N,1}=d(\nu_NP_b)/d\pi_N$ is of class $C^2$, and $\pi_N(f_{N,1})=1$. By reversibility and the semigroup property, $\nu_NP_{b+u}$ has the density $P_uf_{N,1}$ for $u\ge0$. Let $g=f_{N,1}-1$ and $V(u)=\|P_ug\|_{L^2(\pi_N)}^2$. Since $g$ is of class $C^2$ and $\pi_N(P_ug)=\pi_N(g)=0$, the integration by parts formula \eqref{eq:model-dirichlet} and the Poincar\'e inequality give
\begin{equation*}
V'(u)=-2\int|\nabla_{S_N}P_ug|^2\,d\pi_N\le-\frac2{K_{\mathrm P}b}\,V(u).
\end{equation*}
Then $e^{2u/(K_{\mathrm P}b)}V(u)$ is nonincreasing, and $\|P_ug\|_{L^2(\pi_N)}\le e^{-u/(K_{\mathrm P}b)}\|g\|_{L^2(\pi_N)}$; this is the usual exponential decay in $L^2$ implied by a Poincar\'e inequality \cite[Section~4.2]{BakryGentilLedoux2014}. Then \cref{lem:model-tv} and the Cauchy--Schwarz inequality imply that
\begin{equation}\label{eq:cprof-l2-upper}
D_N(b+u)=\frac12\|P_ug\|_{L^1(\pi_N)}\le\frac12\|f_{N,1}-1\|_{L^2(\pi_N)}\,e^{-u/(K_{\mathrm P}b)}\le C_5e^{-u/(K_{\mathrm P}b)}\qquad(u\ge0),
\end{equation}
where $C_5=(C_{2,1}+1)/2$. In the last step we used $\|1\|_{L^2(\pi_N)}=1$ and the triangle inequality. Note that $C_{2,1}\ge\|f_{N,1}\|_{L^1(\pi_N)}=1$, so that $C_5\ge1$. For $\eps\in(0,1/2)$, let $u_\eps=K_{\mathrm P}b\log(C_5/\eps)\ge0$. Then $D_N(b+u_\eps)\le\eps$ by \eqref{eq:cprof-l2-upper}, and $t_N(\eps)\le b+K_{\mathrm P}b\log(C_5/\eps)$. For $\eps<1/2$ we have $1\le\log(1/\eps)/\log2$ and $\log(C_5/\eps)\le(1+\log C_5/\log 2)\log(1/\eps)$, and the upper bound in \eqref{eq:cprof-clock} follows, with $C_2=1/\log2+K_{\mathrm P}(1+\log C_5/\log2)$.

For the second part, \cref{cg-canonical-weyl} provides, for given $\eta$ and $M$, constants $(c_0,C_0,\delta)$ and events $\mathcal A_N$ with $\liminf_N\PP(\mathcal A_N)\ge1-\eta$ on which, for every $\sigma\in[-M,M]$, the half-precisions of the model in increasing order satisfy the critical spectral conditions with these constants. The constants in the first part depend only on $(c_0,C_0,\delta)$, so the first part, applied for each $\sigma$ on $\mathcal A_N$, proves the claim.
\end{proof}

\section{The remaining coordinates}\label{sec:cprof-tail}

In this section we show that, at every time $s\ge s_0>0$, the total variation distance is determined by the first $J$ coordinates up to an error $O(J^{-1/3})$, with a constant that depends on $s_0$ but not on $s$. There are two inputs. The first is a bound on the energy of the density $f_{N,s}$, which follows from the $L^2$ bound on the density at time $s_0/2$ and the smoothing of the semigroup. The second is a Poincar\'e inequality for the conditional law of the remaining coordinates, which holds for every conditioning value. For $t\ge0$ let $Q_{N,t}=P_{bt}$, whose generator is $bL_r$, and let
\begin{equation*}
\mathcal E_N(u)=b\int_{S_N}|\nabla_{S_N}u|^2\,d\pi_N
\end{equation*}
be its Dirichlet form, defined on the closure of the smooth functions in the norm $(\|u\|_{L^2(\pi_N)}^2+\mathcal E_N(u))^{1/2}$. There is no factor $1/2$ in $\mathcal E_N$, in accordance with \eqref{eq:model-dirichlet}. By reversibility and the semigroup property, $f_{N,s}=Q_{N,s-t}f_{N,t}$ for $s\ge t>0$; indeed, both sides have the same integral against every bounded measurable function.

\begin{lemma}[Finite semigroup smoothing]\label{cd-finite-smoothing}
Let $N\ge2$ and $r\in\R^N$. For every $u\in L^2(\pi_r)$, $t>0$, and $h\ge0$, the function $Q_{N,t}u$ belongs to the domain of $\mathcal E_N$, and
\begin{equation}\label{eq:cprof-smoothing}
\|(Q_{N,h}-I)Q_{N,t}u\|_{L^2(\pi_r)}\le\frac h{et}\|u\|_{L^2(\pi_r)},\qquad\mathcal E_N(Q_{N,t}u)\le\frac1{2t}\|u\|_{L^2(\pi_r)}^2.
\end{equation}
\end{lemma}

These bounds do not depend on $N$ or on $r$.

\begin{proof}
By the elliptic spectral theory recalled after \eqref{sgl-euclidean-ibp} \cite[Section~2, p.~30]{Setti1998}, there exists an orthonormal basis $(e_j)_{j\ge0}$ of $L^2(\pi_r)$ consisting of smooth eigenfunctions of $-bL_r$, with eigenvalues $\lambda_j\ge0$ and $e_0=1$. We write $u=\sum_ju_je_j$. Then $Q_{N,t}u=\sum_je^{-t\lambda_j}u_je_j$, and Parseval's identity \cite[Corollary~5.10]{Brezis2011} gives
\begin{equation*}
\|(Q_{N,h}-I)Q_{N,t}u\|_{L^2(\pi_r)}^2=\sum_j\big(1-e^{-h\lambda_j}\big)^2e^{-2t\lambda_j}u_j^2\le\Big(\sup_{\lambda\ge0}h\lambda e^{-t\lambda}\Big)^2\sum_ju_j^2.
\end{equation*}
Here we used $1-e^{-h\lambda}\le h\lambda$. Since $\sup_{\lambda\ge0}\lambda e^{-t\lambda}=1/(et)$, this proves the first bound. For the second bound, let $S_n=\sum_{j\le n}e^{-t\lambda_j}u_je_j$, which is smooth. By \eqref{sgl-euclidean-ibp} and orthonormality, we have $\mathcal E_N(S_n-S_m)=\sum_{m<j\le n}\lambda_je^{-2t\lambda_j}u_j^2$ for $m<n$. Since $\lambda e^{-2t\lambda}\le1/(2et)$ for $\lambda\ge0$, the partial sums $S_n$ converge to $Q_{N,t}u$ in the norm of the domain of $\mathcal E_N$, and
\begin{equation*}
\mathcal E_N(Q_{N,t}u)=\sum_j\lambda_je^{-2t\lambda_j}u_j^2\le\frac1{2et}\sum_ju_j^2\le\frac1{2t}\|u\|_{L^2(\pi_r)}^2.
\end{equation*}
\end{proof}

We apply \cref{cd-finite-smoothing} to the densities $f_{N,s}$. Fix $s_0>0$. By \cref{cl3-actual-source-density} with $p=2$, there exist $M_{s_0}\ge1$ and $N_{s_0}$, depending only on $s_0$ and $(c_0,C_0,\delta)$, such that $\|f_{N,s}\|_{L^2(\pi_N)}\le M_{s_0}$ for every $s\ge s_0/2$, every $N\ge N_{s_0}$, and every $r$ that satisfies the critical spectral conditions with constants $(c_0,C_0,\delta)$. Let $s\ge s_0$ and $N\ge N_{s_0}$. Applying \cref{cd-finite-smoothing} with $u=f_{N,s_0/2}$ and $t=s-s_0/2\ge s_0/2$, we have
\begin{equation}\label{eq:cprof-positive-energy}
\mathcal E_N(f_{N,s})\le\frac{M_{s_0}^2}{2(s-s_0/2)}\le\frac{M_{s_0}^2}{s_0}\qquad(s\ge s_0,\ N\ge N_{s_0}).
\end{equation}
We use the density at time $s_0/2$, and not at time $s_0$, so that the semigroup acts for a time at least $s_0/2$; no upper bound on $s$ is needed. Similarly, let $s_0\le s\le s'$. The first bound in \eqref{eq:cprof-smoothing}, applied with $u=f_{N,s_0/2}$, the time $s-s_0/2\ge s_0/2$, and $h=s'-s$, gives $\|f_{N,s'}-f_{N,s}\|_{L^2(\pi_N)}\le2M_{s_0}(s'-s)/(es_0)$. Since $\pi_N$ is a probability measure, the $L^1(\pi_N)$ norm is at most the $L^2(\pi_N)$ norm, and \cref{lem:model-tv} gives
\begin{equation}\label{eq:cprof-time-modulus}
\tvnorm{\nu_NP_{bt}-\nu_NP_{bs}}\le L_{s_0}|t-s|,\qquad L_{s_0}=\frac{M_{s_0}}{es_0}\qquad(s,t\ge s_0,\ N\ge N_{s_0}).
\end{equation}

The functional inequalities of \cref{sec:inequalities} are stated on the sphere $S_N$ of squared radius $N$. The conditional laws below live on spheres of arbitrary radius, so we first record the rescaled form. Logarithmic Sobolev and Poincar\'e constants are taken with respect to the tangent gradient of the sphere on which the measure lives.

\begin{lemma}[Spheres of arbitrary radius]\label{lem:cprof-radius}
Fix $\delta'\in(0,1]$. Let $n\ge3$, $S>0$, and let $\pi$ be the probability measure on $\{w\in\R^n:|w|^2=S\}$ with density proportional to $\exp(-\sum_i\omega_iw_i^2)$ with respect to the uniform measure, where $\omega_i>0$ and $\sum_i(2\omega_i)^{-1}=S$. Let $t=\min_i\omega_i$. Suppose that $St\ge4$, that at least $260$ indices satisfy $\omega_i\le2t$, and that three distinct weights $(2\omega_i)^{-1}$ are at least $\delta'\max_j(2\omega_j)^{-1}$. Then
\[
C_{\mathrm P}(\pi)\le1/t,\qquad C_{\mathrm{LS}}(\pi)\le C_{\delta'}/t,
\]
where $C_{\delta'}$ depends only on $\delta'$.
\end{lemma}

\begin{proof}
This is the scaling recorded in \cref{rem:ineq-scaling}; we include the short argument. Let $w=\sqrt{S/n}\,w'$, so that $w'$ lies on the sphere of squared radius $n$. The density becomes proportional to $\exp(-\sum_i\omega'_iw_i'^2)$ with $\omega'_i=(S/n)\omega_i$, and $\sum_i(2\omega'_i)^{-1}=(n/S)\sum_i(2\omega_i)^{-1}=n$. The minimum is $t'=(S/n)t$, and $nt'=St\ge4$. The hypotheses on the ratios $\omega_i/t$ and on the weights are unchanged. For a function $g$ on the sphere of squared radius $S$, let $g'(w')=g(\sqrt{S/n}\,w')$. Then $|\nabla g'|^2=(S/n)|\nabla g|^2$ at corresponding points, while variances and entropies are unchanged. We obtain $C_{\mathrm P}(\pi)=(S/n)C_{\mathrm P}(\pi')$ and $C_{\mathrm{LS}}(\pi)=(S/n)C_{\mathrm{LS}}(\pi')$, where $\pi'$ is the image measure. \Cref{cg-many-soft-pi} with $L=2$ and $k=260$ shows that $C_{\mathrm P}(\pi')\le1/t'$, and then $C_{\mathrm P}(\pi)\le1/t$. Similarly, \cref{cg-three-soft-lsi} implies that $C_{\mathrm{LS}}(\pi')\le C'_{\delta'}/t'+C'_{\delta'}C_{\mathrm P}(\pi')\le2C'_{\delta'}/t'$, where $C'_{\delta'}$ is the constant of that corollary. We conclude that $C_{\mathrm{LS}}(\pi)\le C_{\delta'}/t$ with $C_{\delta'}=2C'_{\delta'}$.
\end{proof}

For $h\in\R^J$ with $|h|^2<N$, we write $\pi_N(\cdot\mid x_{\le J}=h)$ for the conditional law of $(x_i)_{i>J}$ under $\pi_N$ given $x_{\le J}=h$. Conditioned on its first $J$ coordinates, the uniform measure $\nu_N$ is the uniform measure on the sphere $\{z\in\R^{N-J}:|z|^2=N-|h|^2\}$, and the factor $\exp(-\sum_{i\le J}r_ih_i^2)$ is constant on it. Thus $\pi_N(\cdot\mid x_{\le J}=h)$ is the measure on this sphere with density proportional to $\exp(-\sum_{i>J}r_iz_i^2)$.

\begin{lemma}[Logarithmic Sobolev inequality for the remaining coordinates]\label{cd-tail-lsi}
Let $(r_{\cdot,N})$ satisfy the critical spectral conditions with fixed constants for every $N\in\mathcal N$ and converge to $R$, and let $\gamma$ be as in \eqref{eq:cprof-conv}. There exist an absolute constant $C$ and an integer $J_0$, depending on $R$, such that for every $J\ge J_0$ there exists $N_0(J)$ with the following property: for all $N\ge N_0(J)$ and all $h\in\R^J$ with $|h|^2<N$,
\begin{equation}\label{cd-tail-lsi-bound}
C_{\mathrm{LS}}\big(\pi_N(\cdot\mid x_{\le J}=h)\big)\le\frac{C\,b}{\gamma J^{2/3}}.
\end{equation}
\end{lemma}

The order of quantifiers is $\exists J_0\ \forall J\ge J_0\ \exists N_0(J)\ \forall N\ge N_0(J)\ \forall h$; no uniformity in $J$ is claimed for $J$ growing with $N$. The bound holds for every conditioning value, including those for which the remaining sphere is very small.

\begin{proof}
The proof has four steps. We first describe the conditional law through a common shift of the half-precisions, which reduces the claim to a lower bound on its smallest coefficient. In Steps 2 and 3 we identify this lower bound as $N\to\infty$ and then as $J\to\infty$. In Step 4 we apply \cref{lem:cprof-radius}. Throughout the proof, $k=260$.

\paragraph{Step 1: a common shift.} Fix $J$ and $N>J+k$, and let $S=N-|h|^2\in(0,N]$. Adding a constant to all coefficients $r_i$, $i>J$, does not change the conditional law on the sphere $|z|^2=S$. The function $\alpha\mapsto\sum_{i>J}[2(r_i+\alpha)]^{-1}$ decreases continuously from $+\infty$ to $0$ on $(-r_{J+1},\infty)$, because the $r_i$ are nondecreasing. Then there exists a unique $\alpha(S)>-r_{J+1}$ with
\begin{equation*}
\sum_{i>J}\frac1{2(r_i+\alpha(S))}=S,
\end{equation*}
and $\alpha(S)$ is nonincreasing in $S$. With $\omega_i=r_i+\alpha(S)$, the conditional law is the measure of \cref{lem:cprof-radius} with $n=N-J$, and its smallest coefficient is $t(S)=r_{J+1}+\alpha(S)$. Since $S\le N$, we have $\alpha(S)\ge\alpha(N)$. At $S=N$, the trace condition implies that $\sum_{i>J}(2r_i)^{-1}<N$, and then $\alpha(N)<0$. We write $\alpha(N)=-d_{N,J}/b$ with $0<d_{N,J}<R_{J+1,N}$. Multiplying the defining equation by $2/b$ and subtracting the trace condition $\sum_iR_{i,N}^{-1}=2N^{1/3}$, we find that $d_{N,J}$ is the unique root in $(0,R_{J+1,N})$ of
\begin{equation}\label{eq:cprof-root}
G_{N,J}(d)=A_{N,J},\qquad G_{N,J}(d)=\sum_{i>J}\frac d{R_{i,N}(R_{i,N}-d)},\qquad A_{N,J}=\sum_{i\le J}\frac1{R_{i,N}}.
\end{equation}
We have established that, for every $S\in(0,N]$,
\begin{equation}\label{eq:cprof-min-coef}
t(S)\ge t(N)=\frac{R_{J+1,N}-d_{N,J}}b.
\end{equation}

\paragraph{Step 2: the limit $N\to\infty$ at fixed $J$.} Let $G_J(d)=\sum_{i>J}d/(R_i(R_i-d))$ for $0\le d<R_{J+1}$ and $A_J=\sum_{i\le J}R_i^{-1}$. The function $G_J$ is continuous and strictly increasing, with $G_J(0)=0$ and $G_J(d)\to\infty$ as $d\uparrow R_{J+1}$, and there exists a unique $d_J\in(0,R_{J+1})$ with $G_J(d_J)=A_J$. We claim that $d_{N,J}\to d_J$. Note that $R_{i,N}\to R_i$ for each $i$ by \eqref{eq:cprof-conv}, and $A_{N,J}\to A_J$. Fix $0<D<R_{J+1}$ and $u_0$ with $R_{J+1}^{-1}<u_0<D^{-1}$. For large $N$ we have $R_{J+1,N}^{-1}<u_0$, and then all $u=R_{i,N}^{-1}$ and $u=R_i^{-1}$ with $i>J$ lie in $[0,u_0]$. The summand is $g_d(u)=du^2/(1-du)$, and for $d\in[0,D]$ and $u\in[0,u_0]$,
\begin{equation*}
|g_d'(u)|=\frac{du(2-du)}{(1-du)^2}\le\frac{2Du}{(1-Du_0)^2}.
\end{equation*}
Integrating this bound, we have $|g_d(u)-g_d(u')|\le C_D(u+u')|u-u'|$, and the Cauchy--Schwarz inequality together with \eqref{eq:cprof-conv} shows that $G_{N,J}\to G_J$ uniformly on $[0,D]$. Given $0<\zeta<\min\{d_J,R_{J+1}-d_J\}$, we have $G_J(d_J-\zeta)<A_J<G_J(d_J+\zeta)$. For large $N$, uniform convergence gives $G_{N,J}(d_J-\zeta)<A_{N,J}<G_{N,J}(d_J+\zeta)$. Since $G_{N,J}$ is increasing on $[0,R_{J+1,N})$, we obtain $|d_{N,J}-d_J|<\zeta$.

\paragraph{Step 3: the limit $J\to\infty$.} We show that
\begin{equation}\label{eq:cprof-xstar}
\lim_{J\to\infty}\frac{d_J}{\gamma J^{2/3}}=x_*,\qquad\text{where }x_*\in(0,1)\text{ solves }\sqrt{x_*}\operatorname{artanh}\sqrt{x_*}=1.
\end{equation}
Numerically $x_*=0.69481\ldots$; we only use $x_*<1$. Let $\mathcal G(x)=3\sqrt x\operatorname{artanh}\sqrt x$ for $x\in(0,1)$, a continuous increasing function from $0$ to $\infty$. We first show that, uniformly for $x$ in compact subsets of $(0,1)$,
\begin{equation}\label{eq:cprof-riemann}
\frac\gamma{J^{1/3}}\,G_J(\gamma J^{2/3}x)\longrightarrow\int_1^\infty\frac{x\,du}{u^{2/3}(u^{2/3}-x)}=\mathcal G(x).
\end{equation}
To evaluate the integral, we substitute $u=v^3$ and obtain
\begin{equation*}
\int_1^\infty\frac{x\,du}{u^{2/3}(u^{2/3}-x)}=3x\int_1^\infty\frac{dv}{v^2-x}=\frac{3\sqrt x}2\log\frac{1+\sqrt x}{1-\sqrt x}=\mathcal G(x).
\end{equation*}
Fix $0<x_1<x_2<1$ and let $\tau_i=R_i/(\gamma J^{2/3})$. The left side of \eqref{eq:cprof-riemann} equals $J^{-1}\sum_{i>J}x/(\tau_i(\tau_i-x))$. Let $\zeta_J=\sup_{i>J}|R_i/(\gamma i^{2/3})-1|$, which tends to zero. Then $\tau_i=(i/J)^{2/3}(1+O(\zeta_J))$ uniformly in $i>J$. For large $J$, both $\tau_i$ and $(i/J)^{2/3}$ are at least $\tau_0=(1+x_2)/2$ for all $i>J$. For $\tau\ge\tau_0$ and $x\le x_2$ we have $\tau-x\ge c_2\tau$ with $c_2=(1-x_2)/(1+x_2)$, and the derivative of $\tau\mapsto x/(\tau(\tau-x))$ is then at most $2/(c_2^2\tau^3)$ in absolute value. As $|\tau_i-(i/J)^{2/3}|\le C\zeta_J(i/J)^{2/3}$, replacing $\tau_i$ by $(i/J)^{2/3}$ changes the sum by at most
\begin{equation*}
\frac CJ\sum_{i>J}\zeta_J\Big(\frac iJ\Big)^{-4/3}\le C'\zeta_J.
\end{equation*}
The function $\phi_x(u)=x/(u^{2/3}(u^{2/3}-x))$ is decreasing on $[1,\infty)$, so that
\begin{equation*}
\int_{1+1/J}^\infty\phi_x(u)\,du\le\frac1J\sum_{i>J}\phi_x(i/J)\le\int_1^\infty\phi_x(u)\,du,
\end{equation*}
and $\int_1^{1+1/J}\phi_x\le\phi_x(1)/J\le1/(J(1-x_2))$. This proves \eqref{eq:cprof-riemann}. Next, since $R_i\sim\gamma i^{2/3}$ and $\sum_{i\le J}i^{-2/3}\sim3J^{1/3}$, we have $\gamma A_J/J^{1/3}\to3$. Let $0<\zeta<\min\{x_*,1-x_*\}$. The function $\mathcal G$ is increasing with $\mathcal G(x_*)=3$, so $\mathcal G(x_*-\zeta)<3<\mathcal G(x_*+\zeta)$. For large $J$, $\gamma J^{2/3}(x_*+\zeta)<R_{J+1}$ because $R_{J+1}/(\gamma J^{2/3})\to1$, and we deduce from \eqref{eq:cprof-riemann} and $\gamma A_J/J^{1/3}\to3$ that $G_J(\gamma J^{2/3}(x_*-\zeta))<A_J<G_J(\gamma J^{2/3}(x_*+\zeta))$. As $G_J$ is increasing, it follows that $d_J/(\gamma J^{2/3})\in(x_*-\zeta,x_*+\zeta)$, which proves \eqref{eq:cprof-xstar}.

From \eqref{eq:cprof-xstar} and $R_{J+1}/(\gamma J^{2/3})\to1$, we obtain $(R_{J+1}-d_J)/(\gamma J^{2/3})\to1-x_*>0$. Further, $R_{J+k}-R_{J+1}=o(J^{2/3})$ as $J\to\infty$, because $R_{J+k}$ and $R_{J+1}$ are both $\gamma J^{2/3}(1+o(1))$. We choose $J_0$ such that, for all $J\ge J_0$,
\begin{equation}\label{eq:cprof-J0}
R_{J+1}-d_J\ge\frac{1-x_*}2\gamma J^{2/3},\qquad R_{J+k}-R_{J+1}\le\frac{1-x_*}8\gamma J^{2/3}.
\end{equation}
Then, for $J\ge J_0$, Step 2 and the convergence $R_{i,N}\to R_i$ provide $N_0(J)$ such that, for $N\ge N_0(J)$,
\begin{equation}\label{eq:cprof-N0}
R_{J+1,N}-d_{N,J}\ge\frac{1-x_*}4\gamma J^{2/3},\qquad R_{J+k,N}-R_{J+1,N}\le\frac{1-x_*}4\gamma J^{2/3}.
\end{equation}

\paragraph{Step 4: conclusion.} Let $J\ge J_0$, $N\ge N_0(J)$, and $S\in(0,N]$. Combining \eqref{eq:cprof-min-coef} and \eqref{eq:cprof-N0}, we find that $bt(S)\ge(1-x_*)\gamma J^{2/3}/4\ge R_{J+k,N}-R_{J+1,N}$. Then, for $J<i\le J+k$,
\begin{equation*}
\omega_i=t(S)+r_i-r_{J+1}\le t(S)+\frac{R_{J+k,N}-R_{J+1,N}}b\le2t(S).
\end{equation*}
Thus at least $k=260$ coefficients are at most $Lt(S)$ with $L=2$, and $k-2=258\ge64L^2$. Using the defining equation of $\alpha(S)$, we have
\begin{equation*}
St(S)=\frac12\sum_{i>J}\frac{t(S)}{\omega_i}\ge\frac12\sum_{i=J+1}^{J+k}\frac{t(S)}{2t(S)}=\frac k4\ge4.
\end{equation*}
The three weights $(2\omega_i)^{-1}$, $i=J+1,J+2,J+3$, are at least $(4t(S))^{-1}=\max_j(2\omega_j)^{-1}/2$. Now \cref{lem:cprof-radius} with $\delta'=1/2$ implies that
\begin{equation*}
C_{\mathrm{LS}}\big(\pi_N(\cdot\mid x_{\le J}=h)\big)\le\frac{C_{1/2}}{t(S)}\le\frac{4C_{1/2}}{1-x_*}\cdot\frac b{\gamma J^{2/3}},
\end{equation*}
which is \eqref{cd-tail-lsi-bound}.
\end{proof}

\begin{lemma}[The remaining coordinates at positive times]\label{cd-averaged-tail}
Under the hypotheses of \cref{cd-tail-lsi}, let $s_0>0$. There exists $C$, depending only on $s_0$, $\gamma$, and $(c_0,C_0,\delta)$, such that for every $J\ge J_0$ there exists $N_0(J,s_0)$ with
\begin{equation}\label{cd-averaged-tail-bound}
0\le D_N(bs)-D_N^{\le J}(bs)\le CJ^{-1/3}\qquad\text{for all }N\in\mathcal N\text{ with }N\ge N_0(J,s_0)\text{ and all }s\ge s_0.
\end{equation}
\end{lemma}

As in \cref{cd-tail-lsi}, $J$ is fixed before $N\to\infty$, and no uniformity is claimed for $J$ growing with $N$. The bound holds for all $s\ge s_0$ at once.

\begin{proof}
Let $J\ge J_0$, and let $C'$ be the absolute constant in \eqref{cd-tail-lsi-bound}. We choose $N_0(J,s_0)\ge\max\{N_0(J),N_{s_0},J+3\}$, with $N_0(J)$ as in \cref{cd-tail-lsi} and $N_{s_0}$ as in \eqref{eq:cprof-positive-energy}. Fix $N\ge N_0(J,s_0)$ and $s\ge s_0$, and let $\mu=\nu_NP_{bs}$ and $f=f_{N,s}$, which is of class $C^2$.

\paragraph{Step 1: a conditional Poincar\'e inequality.} A logarithmic Sobolev inequality implies a Poincar\'e inequality with half its constant \cite[Section~5.1]{BakryGentilLedoux2014}. In the convention \eqref{eq:model-fi}, this follows by applying the logarithmic Sobolev inequality to $1+\zeta g$ for a smooth function $g$ and letting $\zeta\to0$: we have $\Ent((1+\zeta g)^2)=2\zeta^2\Var(g)+o(\zeta^2)$, while the energy of $1+\zeta g$ is $\zeta^2$ times the energy of $g$. Let $h\in\R^J$ with $|h|^2<N$. By \eqref{cd-tail-lsi-bound}, for every smooth function $g$ on the sphere $\{z\in\R^{N-J}:|z|^2=N-|h|^2\}$,
\begin{equation*}
\Var_{\pi_N(\cdot\mid x_{\le J}=h)}(g)\le\frac{C'b}{2\gamma J^{2/3}}\int|\nabla g|^2\,d\pi_N(\cdot\mid x_{\le J}=h),
\end{equation*}
where $\nabla$ is the tangent gradient of this sphere. This holds for every conditioning value $h$, including those for which the sphere is very small.

\paragraph{Step 2: the conditional variance.} We write $x=(h,z)$ with $h\in\R^J$ and $z\in\R^{N-J}$, we let $\pi_H$ be the law of $h$ under $\pi_N$, and we let $f_H(h)=\E_{\pi_N}[f\mid x_{\le J}=h]$, viewed also as a function on $S_N$. The set $\{|h|^2=N\}$ has $\pi_H$-measure zero, since $N\ge J+3$ (\cref{gp-head-density}). The tangent space of the fiber $\{(h,z):|z|^2=N-|h|^2\}$ at $(h,z)$ consists of the vectors $(0,w)$ with $w\cdot z=0$, which are tangent to $S_N$ at $(h,z)$. The fiber gradient $\nabla_{\mathrm{fib}}f$ is the orthogonal projection of $\nabla_{S_N}f$ onto this subspace, and then $|\nabla_{\mathrm{fib}}f|\le|\nabla_{S_N}f|$. Applying Step 1 to the restriction of $f$ to each fiber, whose tangent gradient is $\nabla_{\mathrm{fib}}f$, and integrating over $\pi_H$, we find
\begin{equation}\label{eq:cprof-conditional-variance}
\|f-f_H\|_{L^2(\pi_N)}^2=\int\Var_{\pi_N(\cdot\mid x_{\le J}=h)}(f)\,\pi_H(dh)\le\frac{C'b}{2\gamma J^{2/3}}\int|\nabla_{S_N}f|^2\,d\pi_N=\frac{C'}{2\gamma J^{2/3}}\,\mathcal E_N(f).
\end{equation}

\paragraph{Step 3: comparison of distances.} Let $\tilde\mu=f_H\,\pi_N$. Since $f_H$ is nonnegative and $\int f_H\,d\pi_N=1$, this is a probability measure. It has the same law of the first $J$ coordinates as $\mu$, and the conditional law of $\pi_N$ given the first $J$ coordinates. Then $\tvnorm{\tilde\mu-\pi_N}=D_N^{\le J}(bs)$, since total variation distances do not change under the rescaling of the coordinates. Using \cref{lem:model-tv}, the triangle inequality, and the fact that projection does not increase total variation, we have
\begin{equation*}
0\le D_N(bs)-D_N^{\le J}(bs)\le\tvnorm{\mu-\tilde\mu}=\frac12\|f-f_H\|_{L^1(\pi_N)}\le\frac12\|f-f_H\|_{L^2(\pi_N)}.
\end{equation*}
Inserting \eqref{eq:cprof-conditional-variance} and \eqref{eq:cprof-positive-energy}, we obtain \eqref{cd-averaged-tail-bound} with $C=(M_{s_0}/2)\big(C'/(2\gamma s_0)\big)^{1/2}$.
\end{proof}

\section{Total variation of finitely many coordinates}\label{sec:cprof-head}

In this section we prove convergence of the first $J$ rescaled coordinates in total variation at every positive time (\cref{cd-head-current}). The proof uses bounds under $\pi_N$ for vector fields that translate the first $J$ coordinates, the energy bound \eqref{eq:cprof-positive-energy}, and mollification at the chosen time.

Let $\nabla_{S_N}$ and $\operatorname{div}_{S_N}$ be the tangent gradient and divergence on $S_N$. For a smooth tangent vector field $V$, we write $\operatorname{div}_{\pi_N}V=\operatorname{div}_{S_N}V-V\cdot\nabla(\sum_ir_ix_i^2)$, so that $\int(V\phi)\,d\pi_N=-\int\phi\operatorname{div}_{\pi_N}V\,d\pi_N$ for smooth $\phi$.

\begin{lemma}[Stationary bounds for the translation fields]\label{cd-stationary-fields}
Let $(r_{\cdot,N})$ satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$ for every $N\in\mathcal N$ and converge to $R$, and fix $J\ge1$. For $N>J$ and $a\le J$, let $\Sigma_1(x)=\sum_{i>J}q_ix_i^2$, let $V_a$ be the vector field on $\{x\in S_N:x_{>J}\ne0\}$ with components
\begin{equation*}
(V_a)_a=1,\qquad(V_a)_i=0\quad(i\le J,\ i\ne a),\qquad(V_a)_i=-\frac{x_aq_ix_i}{\Sigma_1}\quad(i>J),
\end{equation*}
and let $\tilde V_a=N^{1/3}V_a$. There exist $C_J$ and $N_J$ such that, for all $N\in\mathcal N$ with $N\ge N_J$ and all $a\le J$,
\begin{equation}\label{eq:cprof-field-moments}
\big\|\operatorname{div}_{\pi_N}\tilde V_a\big\|_{L^2(\pi_N)}\le C_J,\qquad\int|\tilde V_a|^2\,d\pi_N\le C_Jb.
\end{equation}
The constants $C_J$ and $N_J$ depend on $J$ and on the sequence $(r_{\cdot,N})$, but not on $N$.
\end{lemma}

The bounds \eqref{eq:cprof-field-moments} are integrals under the Gibbs measure $\pi_N$; they do not involve the law of the diffusion at positive times. The set $\{x_{>J}=0\}$ has $\pi_N$-measure zero, and the fields are defined $\pi_N$-almost everywhere.

\begin{proof}
We first compute the divergences of the fields, and we then bound them using moments of the coordinates under $\pi_N$.

\paragraph{Step 1: the divergence.} Note that $x\cdot V_a=x_a-x_a\Sigma_1/\Sigma_1=0$. Then $V_a$ is tangent to every sphere centered at the origin, and $V_a$ is homogeneous of degree zero. For such a field the spherical divergence equals the Euclidean divergence, since the Euclidean divergence equals the spherical divergence plus $\langle\partial_nV_a,n\rangle$ for the unit normal $n=x/|x|$, and $\partial_nV_a=0$ by homogeneity. Let $\Sigma_2(x)=\sum_{i>J}q_i^2x_i^2$. Differentiating, we find
\begin{equation*}
\operatorname{div}V_a=\sum_{i>J}\partial_i(V_a)_i=-x_a\frac{\sum_{i>J}q_i}{\Sigma_1}+2x_a\frac{\Sigma_2}{\Sigma_1^2}.
\end{equation*}
Using $2r_iq_i=1$, we find that on $S_N$ $-V_a\cdot\nabla(\sum_ir_ix_i^2)=-2r_ax_a+x_a\sum_{i>J}x_i^2/\Sigma_1=-2r_ax_a+x_a(N-|x_{\le J}|^2)/\Sigma_1$. Using $\sum_iq_i=N$, we obtain
\begin{equation}\label{cd-horizontal-divergence}
\operatorname{div}_{\pi_N}V_a=-2r_ax_a+x_a\Big\{\frac{\sum_{i\le J}q_i-|x_{\le J}|^2}{\Sigma_1}+\frac{2\Sigma_2}{\Sigma_1^2}\Big\},\qquad|V_a|^2=1+\frac{x_a^2\Sigma_2}{\Sigma_1^2}.
\end{equation}

\paragraph{Step 2: the rescaled fields.} Let $y=N^{-1/3}x$. Then $\tilde V_a$ acts on functions of $y_{\le J}$ as $\partial/\partial y_a$: if $\Phi(x)=\phi(N^{-1/3}x_{\le J})$, then $\tilde V_a\Phi=(\partial_a\phi)(y_{\le J})$. We write
\begin{equation*}
\sigma_1(y)=\sum_{i>J}\frac{y_i^2}{R_{i,N}},\qquad\sigma_2(y)=\sum_{i>J}\frac{y_i^2}{R_{i,N}^2},\qquad H(y)=\sum_{i\le J}y_i^2,
\end{equation*}
and we recall the sum $A_{N,J}=\sum_{i\le J}R_{i,N}^{-1}$ of \eqref{eq:cprof-root}. Recall that $q_i=b/(2R_{i,N})$ and $N^{2/3}=b$. Then $\Sigma_1=b^2\sigma_1/2$, $\Sigma_2=b^3\sigma_2/4$, $\sum_{i\le J}q_i=bA_{N,J}/2$, and $|x_{\le J}|^2=bH$. Substituting into \eqref{cd-horizontal-divergence}, we obtain
\begin{equation}\label{cd-scaled-horizontal}
\operatorname{div}_{\pi_N}\tilde V_a=-2R_{a,N}y_a+2y_a\Big\{\frac{A_{N,J}/2-H}{\sigma_1}+\frac{\sigma_2}{\sigma_1^2}\Big\},\qquad\frac{|\tilde V_a|^2}b=1+\frac{y_a^2\sigma_2}{\sigma_1^2}.
\end{equation}
For instance, $N^{1/3}r_ax_a=br_ay_a=R_{a,N}y_a$, and the term with $\Sigma_2$ becomes $N^{1/3}\cdot2x_a\Sigma_2/\Sigma_1^2=2by_a\cdot(b^3\sigma_2/4)(b^2\sigma_1/2)^{-2}=2y_a\sigma_2/\sigma_1^2$. The other terms are converted in the same way, and the identity for $|\tilde V_a|^2$ follows from $x_a^2=by_a^2$.

\paragraph{Step 3: moments under $\pi_N$.} By \cref{cd-pin}(b), $y$ has law $\mu_{v_N}$ under $\pi_N$, the conditioned Gaussian law with variances $v_{i,N}=(2R_{i,N})^{-1}$. Let $z_i=\sqrt{2R_{i,N}}\,y_i$ be the standardized coordinates. By \cref{cd-pin}(c), whose proof rests on the domination in \cref{prop:cond-continuity}, there exist $N_0$ and $B_1$ such that $\sup_i\int|z_i|^{16}\,d\pi_N\le B_1$ for $N\ge N_0$. By the same result, for every $m\ge3$ there exist $N_0(m)$ and $\mathfrak M_m$ such that, for $N\ge N_0(m)$, the law of $(z_i)_{i\le m}$ under $\pi_N$ has density at most $\mathfrak M_m$ with respect to the standard Gaussian law on $\R^m$. Since $R_{i,N}\ge c_0$ by the Weyl bounds, we have
\begin{equation*}
\sup_i\int|y_i|^{16}\,d\pi_N\le B_0,\qquad\int H^8\,d\pi_N\le J^7\sum_{i\le J}\int|y_i|^{16}\,d\pi_N\le J^8B_0,\qquad B_0=\frac{B_1}{(2c_0)^8}.
\end{equation*}
In the second bound we used $(\sum_{i\le J}y_i^2)^8\le J^7\sum_{i\le J}y_i^{16}$, which follows from H\"older's inequality. For the inverse moments of $\sigma_1$, let $I=\{J+1,\dots,J+19\}$ and $N\ge J+19$. By the Weyl bounds, $R_{i,N}\le D_J=C_0(J+19)^{2/3}$ for $i\in I$, and then
\begin{equation*}
\sigma_1\ge\sum_{i\in I}\frac{y_i^2}{R_{i,N}}=\sum_{i\in I}\frac{z_i^2}{2R_{i,N}^2}\ge\frac1{2D_J^2}\sum_{i\in I}z_i^2.
\end{equation*}
For $N\ge N_0(J+19)$, the law of $(z_i)_{i\in I}$ has density at most $\mathfrak M_{J+19}$ with respect to the standard Gaussian law on $\R^I$, since it is a marginal of the law of $(z_i)_{i\le J+19}$. In particular, $\sigma_1>0$ $\pi_N$-almost everywhere, and
\begin{equation}\label{eq:cprof-inverse-moment}
\int\sigma_1^{-8}\,d\pi_N\le B_J,\qquad B_J=(2D_J^2)^8\,\mathfrak M_{J+19}\,\E\Big(\sum_{i=1}^{19}G_i^2\Big)^{-8},
\end{equation}
where $G_1,\dots,G_{19}$ are independent standard Gaussian variables. The last expectation is finite: by integration in polar coordinates in $\R^{19}$ \cite[Chapter~2, Section~6, (6.3), p.~66]{Simon2014}, it equals
\begin{equation*}
\int_0^\infty\varrho^2e^{-\varrho^2/2}\,d\varrho\,\Big/\int_0^\infty\varrho^{18}e^{-\varrho^2/2}\,d\varrho,
\end{equation*}
since $\varrho^{-16}\varrho^{18}=\varrho^2$. All integrals in this step are under the Gibbs measure $\pi_N$, and no independence of the coordinates under $\pi_N$ is used. Bounds on positive moments alone would not give \eqref{eq:cprof-inverse-moment}; the inverse moment is finite because the law of a block of $19>16$ coordinates is dominated by a Gaussian law.

\paragraph{Step 4: bounds on the fields.} Let $N_J=\max\{N_0,N_0(J+19),J+19\}$, let $N\ge N_J$ and $a\le J$, and let
\begin{equation*}
E_a=1+y_a^8+H^8+\sigma_1^{-8}.
\end{equation*}
The Weyl bounds \eqref{eq:cprof-weyl} imply that $\sigma_2\le c_0^{-1}\sigma_1$, $R_{a,N}\le C_0J^{2/3}$, and $A_{N,J}\le J/c_0$. By the inequality between arithmetic and geometric means and the bound $u^k\le1+u^8$ for $u\ge0$ and $0\le k\le8$, each of the quantities $y_a^2$, $y_a^2\sigma_1^{-1}$, $y_a^2\sigma_1^{-2}$, and $y_a^2H^2\sigma_1^{-2}$ is at most $E_a$. Using \eqref{cd-scaled-horizontal} and $(u_1+u_2+u_3+u_4)^2\le4(u_1^2+u_2^2+u_3^2+u_4^2)$, we find
\begin{equation*}
\big|\operatorname{div}_{\pi_N}\tilde V_a\big|^2\le16R_{a,N}^2y_a^2+\frac{4A_{N,J}^2y_a^2}{\sigma_1^2}+\frac{16y_a^2H^2}{\sigma_1^2}+\frac{16y_a^2\sigma_2^2}{\sigma_1^4}\le L_JE_a,
\end{equation*}
where $L_J=16C_0^2J^{4/3}+4J^2/c_0^2+16+16/c_0^2$. In the last inequality, we used $\sigma_2\le c_0^{-1}\sigma_1$ for the last term. Similarly, $|\tilde V_a|^2/b=1+y_a^2\sigma_2/\sigma_1^2\le1+c_0^{-1}y_a^2\sigma_1^{-1}\le(1+c_0^{-1})E_a$. By Step 3 and $y_a^8\le1+y_a^{16}$, we have
\begin{equation*}
\int E_a\,d\pi_N\le E_J,\qquad E_J=2+B_0+J^8B_0+B_J.
\end{equation*}
This proves \eqref{eq:cprof-field-moments} with $C_J=\max\{(L_JE_J)^{1/2},(1+c_0^{-1})E_J\}$. The fields and their divergences are smooth off the set $\{x_{>J}=0\}$, which has $\pi_N$-measure zero.
\end{proof}

\begin{lemma}[Total variation convergence of the first coordinates]\label{cd-head-current}
Let $(r_{\cdot,N})$ satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$ for every $N\in\mathcal N$ and converge to $R$. Then, for every $J\ge1$ and every $s>0$,
\begin{equation}\label{eq:cprof-head-tv}
\lim_{N\to\infty}\tvnorm{(\nu_NP_{bs})^{\le J}-(\mu^\infty_s)^{\le J}}=0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $J\ge1$ and $s>0$, and choose $s_0\in(0,s]$. Let $N\in\mathcal N$ with $N\ge\max\{N_J,N_{s_0},J+3\}$, with $N_J$ as in \cref{cd-stationary-fields} and $N_{s_0}$ as in \eqref{eq:cprof-positive-energy}. Write $f=f_{N,s}$, which is of class $C^2$, and $\mu^J_{N,s}=(\nu_NP_{bs})^{\le J}$. We establish a translation bound whose constant is independent of $N$.

\paragraph{Step 1: integration by parts.} Let $\phi\in C_c^\infty(\R^J)$ and $\Phi(x)=\phi(N^{-1/3}x_{\le J})$, and let $a\le J$. We show that
\begin{equation}\label{eq:cprof-ibp}
\int f\,(\partial_a\phi)(y_{\le J})\,d\pi_N=-\int\Phi\,\big(f\operatorname{div}_{\pi_N}\tilde V_a+\tilde V_a\cdot\nabla_{S_N}f\big)\,d\pi_N,\qquad y=N^{-1/3}x.
\end{equation}
Both terms on the right are integrable, because $\Phi$ is bounded and each term is a product of two functions in $L^2(\pi_N)$, by \eqref{eq:cprof-field-moments}. No division by $f$ occurs. For $\eta\in(0,1)$, let $\Omega_\eta=\{x\in S_N:|x_{>J}|>\eta\}$. The field $V_a$ is smooth on $\Omega_\eta$, and by the divergence theorem \cite[Chapter~2, Section~4, (4.21)]{Simon2014},
\begin{equation*}
\int_{\Omega_\eta}(V_a\Phi)f\,d\pi_N=-\int_{\Omega_\eta}\Phi\big(f\operatorname{div}_{\pi_N}V_a+V_af\big)\,d\pi_N+\mathcal B_\eta,
\end{equation*}
where the boundary term $\mathcal B_\eta$ is the integral of $\Phi f\,(V_a\cdot n_\eta)$ over $\partial\Omega_\eta$ against the density of $\pi_N$ times the surface measure of $\partial\Omega_\eta$, and $n_\eta$ is the outward unit normal. Since $f$ is of class $C^2$ on the compact manifold $S_N$, $f$ and $\nabla_{S_N}f$ are bounded. Near $\{x_{>J}=0\}$ we have $\Sigma_1\asymp|x_{>J}|^2$. Then $|V_a|=O(|x_{>J}|^{-1})$ and $|\operatorname{div}_{\pi_N}V_a|=O(|x_{>J}|^{-2})$, while $\partial\Omega_\eta$ is the product of spheres $\{|x_{>J}|=\eta\}\times\{|x_{\le J}|^2=N-\eta^2\}$, of area $O(\eta^{N-J-1})$. The term $\mathcal B_\eta$ is therefore $O(\eta^{N-J-2})$, which tends to zero for $N-J>2$, and $|x_{>J}|^{-2}$ is integrable near $\{x_{>J}=0\}$ for the same reason. Letting $\eta\downarrow0$, multiplying by $N^{1/3}$, and using $\tilde V_a\Phi=(\partial_a\phi)(y_{\le J})$, we obtain \eqref{eq:cprof-ibp}.

\paragraph{Step 2: a translation bound.} By \eqref{eq:cprof-ibp}, the Cauchy--Schwarz inequality, and \eqref{eq:cprof-field-moments}, we have
\begin{equation}\label{cd-head-score-bound}
\Big|\int\partial_a\phi\,d\mu^J_{N,s}\Big|\le\|\phi\|_\infty\Big(C_J\|f\|_{L^2(\pi_N)}+(C_Jb)^{1/2}\Big(\int|\nabla_{S_N}f|^2\,d\pi_N\Big)^{1/2}\Big)\le C_{J,s_0}\|\phi\|_\infty,
\end{equation}
where $C_{J,s_0}=M_{s_0}\big(C_J+(C_J/s_0)^{1/2}\big)$. In the last inequality, we used $\|f\|_{L^2(\pi_N)}\le M_{s_0}$ and $b\int|\nabla_{S_N}f|^2\,d\pi_N=\mathcal E_N(f)\le M_{s_0}^2/s_0$, by \eqref{eq:cprof-positive-energy}; the factors $b^{1/2}$ and $b^{-1/2}$ cancel. Let $w\in\R^J$. Since $\phi(y+w)-\phi(y)=\int_0^1\sum_{a\le J}w_a(\partial_a\phi)(y+\theta w)\,d\theta$, applying \eqref{cd-head-score-bound} to the functions $\phi(\cdot+\theta w)$, $\theta\in[0,1]$, we obtain
\begin{equation*}
\Big|\int\phi(y+w)\,\mu^J_{N,s}(dy)-\int\phi(y)\,\mu^J_{N,s}(dy)\Big|\le C_{J,s_0}\|\phi\|_\infty\sum_{a\le J}|w_a|\le C_{J,s_0}J^{1/2}|w|\,\|\phi\|_\infty.
\end{equation*}
For two probability measures on $\R^J$, twice their total variation distance is the supremum of the differences of their integrals of functions $\phi\in C_c^\infty(\R^J)$ with $|\phi|\le1$. Indeed, let $\mu$ and $\nu$ be the two measures. Since finite Borel measures on $\R^J$ are regular \cite[Theorem~1.1]{Billingsley1999} and closed bounded sets are compact, every Borel function with values in $[-1,1]$ is a limit in $L^1(\mu+\nu)$ of continuous compactly supported functions with values in $[-1,1]$. Each of these is a uniform limit of its mollifications, which are smooth, compactly supported, and bounded by one in absolute value \cite[Proposition~4.21]{Brezis2011}. Taking the supremum over such $\phi$, we find
\begin{equation}\label{eq:cprof-head-translation}
\tvnorm{\tau_w\mu^J_{N,s}-\mu^J_{N,s}}\le\frac12C_{J,s_0}J^{1/2}|w|\qquad(w\in\R^J,\ s\ge s_0),
\end{equation}
with $\tau_w$ as in \cref{cd-mollifier-criterion}.

\paragraph{Step 3: passage to total variation.} By \eqref{cd-angular-functional}, $\mu^J_{N,s}$ converges weakly to $(\mu^\infty_s)^{\le J}$. The translation estimate \eqref{eq:cprof-head-translation} has a constant independent of $N$, so \cref{cd-mollifier-criterion}(b) applies to this sequence at the fixed time $s$. It gives \eqref{eq:cprof-head-tv}. Equivalently, at a fixed mollifier scale the weak convergence gives convergence of the mollified densities in $L^1$ by Scheff\'e's lemma; the translation estimate bounds both mollification errors by a constant times the scale, which is then sent to zero.
\end{proof}

\section{Continuity and pointwise convergence}\label{sec:cprof-average}

We now combine the estimates of the last two sections. For $s>0$ and $J\ge1$ let
\begin{equation*}
F_R^{(J)}(s)=\tvnorm{(\mu^\infty_s)^{\le J}-\rho_R^{\le J}}.
\end{equation*}
By \cref{lem:cprof-product-tv},
\begin{equation}\label{cd-product-profile-formula}
F_R(s)=\sup_{J\ge1}F_R^{(J)}(s)=\lim_{J\to\infty}F_R^{(J)}(s).
\end{equation}
Each $F_R^{(J)}$ is lower semicontinuous on $(0,\infty)$, since $s\mapsto(\mu^\infty_s)^{\le J}$ is weakly continuous and total variation is a supremum of differences of integrals of continuous functions with values in $[0,1]$. As a supremum of such functions, $F_R$ is lower semicontinuous, and in particular measurable.

\begin{lemma}[Continuity of the limiting laws]\label{lem:cprof-limit-continuity}
Under the hypotheses of \cref{cd-profile}, for every $s_0>0$ and all $s,t\ge s_0$,
\begin{equation}\label{eq:cprof-profile-lipschitz}
\tvnorm{\mu^\infty_s-\mu^\infty_t}\le L_{s_0}|s-t|,\qquad
|F_R(s)-F_R(t)|\le L_{s_0}|s-t|,
\end{equation}
where $L_{s_0}$ is the constant of \eqref{eq:cprof-time-modulus}. In particular, $F_R$ is continuous on $(0,\infty)$.
\end{lemma}

\begin{proof}
Fix $J\ge1$. Projecting \eqref{eq:cprof-time-modulus} gives
\[
\tvnorm{(\nu_NP_{bs})^{\le J}-(\nu_NP_{bt})^{\le J}}\le L_{s_0}|s-t|.
\]
By \eqref{cd-angular-functional}, both heads converge weakly to the corresponding heads of $\mu^\infty_s$ and $\mu^\infty_t$. Lower semicontinuity of total variation, \cref{cd-mollifier-criterion}(a), passes the same bound to those heads. Its right side does not depend on $J$, so \cref{lem:cprof-product-tv} gives the first inequality in \eqref{eq:cprof-profile-lipschitz}. The second follows from the triangle inequality. This argument uses only weak convergence of the heads and finite semigroup smoothing.
\end{proof}

\begin{proposition}[Pointwise convergence of the profile]\label{cd-pointwise-profile}
Let $R\in\mathcal P$, and let $(r_{\cdot,N})$ satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$ for every $N\in\mathcal N$ and converge to $R$. Then
\begin{equation}\label{eq:cprof-pointwise}
\lim_{N\to\infty}D_N(bs)=F_R(s)\qquad(s>0).
\end{equation}
\end{proposition}

\begin{proof}
Fix $s>0$ and $J\ge J_0$, with $J_0$ as in \cref{cd-tail-lsi}. For all sufficiently large $N$, \cref{cd-averaged-tail} gives
\[
0\le D_N(bs)-D_N^{\le J}(bs)\le C_sJ^{-1/3}.
\]
By the triangle inequality,
\[
|D_N^{\le J}(bs)-F_R^{(J)}(s)|
\le\tvnorm{(\nu_NP_{bs})^{\le J}-(\mu^\infty_s)^{\le J}}
+\tvnorm{\pi_N^{\le J}-\rho_R^{\le J}},
\]
which tends to zero at fixed $J$ by \cref{cd-head-current,cd-pin}. Since $F_R^{(J)}(s)\le F_R(s)$, we obtain
\[
\limsup_{N\to\infty}|D_N(bs)-F_R(s)|
\le C_sJ^{-1/3}+F_R(s)-F_R^{(J)}(s).
\]
Letting $J\to\infty$ and using \eqref{cd-product-profile-formula} proves the result. The dimension limit is taken before the number of retained coordinates tends to infinity.
\end{proof}

\section{Proofs of the deterministic results}\label{sec:cprof-proof}

The proof of strict decrease in \cref{cd-profile} uses the following estimate for the finite-dimensional semigroups $Q_{N,t}=P_{bt}$, with $K_{\mathrm P}$ as in \cref{tab:cprof-inputs}.

\begin{lemma}[Finite semigroup correlations]\label{cd-finite-correlation}
Fix $s>0$. There exist $M\ge1$ and $N_0$, depending only on $s$ and $(c_0,C_0,\delta)$, with the following property. Let $N\ge N_0$, let $r$ satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$, write $f_{N,s}-1=g_+-g_-$ with $g_+=\max(f_{N,s}-1,0)$ and $g_-=\max(1-f_{N,s},0)$, and let
\begin{equation*}
h_N(t)=\ip{g_+}{Q_{N,t}g_-}_{L^2(\pi_N)}\qquad(t\ge0).
\end{equation*}
Then there exist real numbers $w_{N,j}$ and $\lambda_{N,j}\ge1/K_{\mathrm P}$, $j\ge1$, with $\sum_j|w_{N,j}|\le M$, such that
\begin{equation}\label{eq:cprof-correlation-expansion}
h_N(t)=D_N(bs)^2+\sum_{j\ge1}w_{N,j}e^{-\lambda_{N,j}t}\qquad(t\ge0).
\end{equation}
Moreover, for every $u\ge0$,
\begin{equation}\label{eq:cprof-correlation-overlap}
0\le h_N(2u)\le(M^4+1)^{1/3}\big[D_N(bs)-D_N(b(s+u))\big]^{2/3}.
\end{equation}
\end{lemma}

The coefficients $w_{N,j}$ may have either sign. The bounds are uniform over all $r$ that satisfy the critical spectral conditions with constants $(c_0,C_0,\delta)$; the lower bound on $\lambda_{N,j}$ comes from the Poincar\'e inequality on the full sphere.

\begin{proof}
By \cref{cl3-actual-source-density} with $p=4$ and $s_0=s$, there exist $M\ge1$ and $N_0$, depending only on $s$ and $(c_0,C_0,\delta)$, such that $\|f_{N,s}\|_{L^4(\pi_N)}\le M$ for $N\ge N_0$. We increase $N_0$ so that also $C_{\mathrm P}(\pi_N)\le K_{\mathrm P}b$ for $N\ge N_0$. Let $f=f_{N,s}$ and $d_N=D_N(bs)$.

\paragraph{Step 1: the decrease of the distance.} Since $f\ge0$ and $\int f\,d\pi_N=1$, we have $\int g_+\,d\pi_N=\int g_-\,d\pi_N=d_N$ by \cref{lem:model-tv}. Further, $0\le g_+\le f$ and $0\le g_-\le1$. For $u\ge0$, the functions $Q_{N,u}g_\pm$ are nonnegative and have integral $d_N$, and $Q_{N,u}g_+-Q_{N,u}g_-=Q_{N,u}(f-1)=f_{N,s+u}-1$. Using $|a-a'|=a+a'-2\min(a,a')$ and \cref{lem:model-tv}, we find
\begin{equation}\label{eq:cprof-tv-drop}
d_N-D_N(b(s+u))=\int\min(Q_{N,u}g_+,Q_{N,u}g_-)\,d\pi_N.
\end{equation}

\paragraph{Step 2: the correlation and the decrease of the distance.} For $a,a'\ge0$, we have
\begin{equation*}
aa'\le\min(a,a')^{2/3}\big(a^4+a'^4\big)^{1/3}.
\end{equation*}
Indeed, if $a\le a'$, then $(aa')^3=a^3a'^3\le a^2a'^4\le a^2(a^4+a'^4)$, and the other case is symmetric. Since $Q_{N,u}$ is selfadjoint on $L^2(\pi_N)$ and $Q_{N,2u}=Q_{N,u}Q_{N,u}$, we have $h_N(2u)=\int Q_{N,u}g_+\,Q_{N,u}g_-\,d\pi_N\ge0$. H\"older's inequality with exponents $3/2$ and $3$ gives
\begin{equation*}
h_N(2u)\le\Big(\int\min(Q_{N,u}g_+,Q_{N,u}g_-)\,d\pi_N\Big)^{2/3}\Big(\int\big((Q_{N,u}g_+)^4+(Q_{N,u}g_-)^4\big)\,d\pi_N\Big)^{1/3}.
\end{equation*}
By Jensen's inequality for the Markov operator $Q_{N,u}$ and the invariance of $\pi_N$, we have $\int(Q_{N,u}g_+)^4\,d\pi_N\le\int g_+^4\,d\pi_N\le M^4$ and $\int(Q_{N,u}g_-)^4\,d\pi_N\le\int g_-^4\,d\pi_N\le1$. Inserting \eqref{eq:cprof-tv-drop}, we obtain \eqref{eq:cprof-correlation-overlap}.

\paragraph{Step 3: the spectral expansion.} Let $(e_j)_{j\ge0}$ be an orthonormal basis of $L^2(\pi_N)$ of smooth eigenfunctions of $-bL_r$, with eigenvalues $\lambda_{N,j}\ge0$ and $e_0=1$, as in the proof of \cref{cd-finite-smoothing}. For $j\ge1$, $e_j$ is orthogonal to $e_0$, and then $\Var_{\pi_N}(e_j)=1$. The Poincar\'e inequality gives $1\le K_{\mathrm P}b\int|\nabla_{S_N}e_j|^2\,d\pi_N=K_{\mathrm P}\lambda_{N,j}$, that is, $\lambda_{N,j}\ge1/K_{\mathrm P}$. Let $\alpha_j=\ip{g_+}{e_j}$ and $\beta_j=\ip{g_-}{e_j}$, so that $\alpha_0=\beta_0=d_N$. Expanding $Q_{N,t}g_-=\sum_j\beta_je^{-\lambda_{N,j}t}e_j$ in $L^2(\pi_N)$, we have
\begin{equation*}
h_N(t)=\sum_{j\ge0}\alpha_j\beta_je^{-\lambda_{N,j}t}=d_N^2+\sum_{j\ge1}w_{N,j}e^{-\lambda_{N,j}t},\qquad w_{N,j}=\alpha_j\beta_j.
\end{equation*}
By the Cauchy--Schwarz inequality and Parseval's identity, we have
\begin{equation*}
\sum_{j\ge1}|w_{N,j}|\le\|g_+\|_{L^2(\pi_N)}\|g_-\|_{L^2(\pi_N)}\le\|f\|_{L^2(\pi_N)}\le M.
\end{equation*}
In the second inequality, we used $0\le g_+\le f$ and $0\le g_-\le1$. In particular, the series converges absolutely for every $t\ge0$, and this proves \eqref{eq:cprof-correlation-expansion}.
\end{proof}

\begin{proof}[Proof of \cref{cd-profile}]
The proof uses pointwise convergence, finite spectral correlations, and the continuity estimate already established.

\paragraph{Step 1: continuity and monotonicity.} By \cref{lem:cprof-limit-continuity}, $F_R$ is continuous. The convergence \eqref{eq:cprof-pointwise} holds by \cref{cd-pointwise-profile}. Since every function $s\mapsto D_N(bs)$ is nonincreasing, its pointwise limit $F_R$ is nonincreasing.

\paragraph{Step 2: positivity.} By \eqref{eq:cprof-exp-lower}, there exist $c_1,C_1>0$ and $N_0$, depending only on $(c_0,C_0,\delta)$, such that $D_N(bs)\ge c_1e^{-C_1s}$ for all $s\ge0$ and $N\in\mathcal N$ with $N\ge N_0$. This bound was proved in \cref{sec:cprof-lower} without \cref{cd-profile}. Letting $N\to\infty$ and using \eqref{eq:cprof-pointwise}, we obtain
\begin{equation}\label{eq:cprof-profile-lower}
F_R(s)\ge c_1e^{-C_1s}>0\qquad(s>0).
\end{equation}

\paragraph{Step 3: strict decrease.} Suppose that $0<s_1<s_2$ and $F_R(s_1)=F_R(s_2)$. Since $F_R$ is nonincreasing, it is constant on $[s_1,s_2]$. Let $\tau=s_2-s_1$, and let $h_N$, $M$, and $N_0$ be as in \cref{cd-finite-correlation} with $s=s_1$. For $t\in[\tau,2\tau]$, we have $s_1+t/2\le s_2$. Since $D_N$ is nonincreasing, \eqref{eq:cprof-correlation-overlap} with $u=t/2$ implies that
\begin{equation*}
0\le h_N(t)\le(M^4+1)^{1/3}\big[D_N(bs_1)-D_N(bs_2)\big]^{2/3}\qquad(N\ge N_0).
\end{equation*}
By \eqref{eq:cprof-pointwise}, the right side tends to $(M^4+1)^{1/3}[F_R(s_1)-F_R(s_2)]^{2/3}=0$. Thus $h_N(t)\to0$ for every $t\in[\tau,2\tau]$, while the constant term $D_N(bs_1)^2$ in \eqref{eq:cprof-correlation-expansion} tends to $F_R(s_1)^2$. We apply \cref{cd-vanishing-correlations} along the increasing enumeration of $\{N\in\mathcal N:N\ge N_0\}$, with $t_1=\tau$, $t_2=2\tau$, $\lambda_0=1/K_{\mathrm P}$, the coefficients $w_{N,j}$ and rates $\lambda_{N,j}$ of \eqref{eq:cprof-correlation-expansion}, and the bound $M$ on $\sum_j|w_{N,j}|$. It gives $F_R(s_1)^2=0$, which contradicts \eqref{eq:cprof-profile-lower}. We conclude that $F_R(s_2)<F_R(s_1)$ whenever $0<s_1<s_2$. Here $M$ bounds the norm of $f_{N,s_1}$ in $L^4(\pi_N)$. It should not be confused with the bound $M_4$ in the proof of \eqref{eq:cprof-exp-lower}, which concerns the centered density at the time $s_*b/2$.

\paragraph{Step 4: uniform convergence on compact sets and endpoints.} Let $0<s_0<s_1$ and $\zeta>0$. Since $F_R$ is nonincreasing and uniformly continuous on $[s_0,s_1]$, there exist $s_0=u_0<u_1<\cdots<u_k=s_1$ with $F_R(u_{l-1})-F_R(u_l)<\zeta$ for all $l$. For $s\in[u_{l-1},u_l]$, the monotonicity of $D_N$ and of $F_R$ implies that
\begin{equation*}
D_N(bu_l)-F_R(u_l)-\zeta\le D_N(bs)-F_R(s)\le D_N(bu_{l-1})-F_R(u_{l-1})+\zeta.
\end{equation*}
By \eqref{eq:cprof-pointwise} at the finitely many points $u_l$, we find that $\limsup_{N\to\infty}\sup_{s\in[s_0,s_1]}|D_N(bs)-F_R(s)|\le\zeta$. As $\zeta$ is arbitrary, this proves \eqref{cd-full-tv-limit}.

For the limit at zero, \cref{cd-functional} gives $U_1(s)\to0$ and $Z(s)\to\infty$ almost surely, and hence $\xi_1(s)\to0$ almost surely. For $a>0$, let $B_a=\{y:|y_1|<a\}$. Then $F_R(s)\ge\mu^\infty_s(B_a)-\rho_R(B_a)$, so $\liminf_{s\downarrow0}F_R(s)\ge1-\rho_R(B_a)$. Since $\rho_R^{\le1}$ has a density, letting $a\downarrow0$ gives $F_R(0+)=1$.

For the limit at infinity, the finite $L^2$ decay estimate \eqref{eq:cprof-l2-upper} gives $D_N(bs)\le C_5e^{-(s-1)/K_{\mathrm P}}$ for all large $N$ and all $s\ge1$. Passing to the limit in \eqref{eq:cprof-pointwise} yields the same bound for $F_R(s)$, so $F_R(\infty)=0$. This completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{cd-quantiles}]
The assertion for an empty interval is immediate. Let $I=[\eps_1,\eps_2]\subset(0,1)$ be nonempty, and let $[u_1,u_2]=F_R^{-1}(I)$, a compact subinterval of $(0,\infty)$ because $F_R^{-1}$ is continuous. Fix $0<h<u_1/2$. The function
\begin{equation*}
\eps\mapsto\min\Big\{F_R\big(F_R^{-1}(\eps)-h\big)-\eps,\ \eps-F_R\big(F_R^{-1}(\eps)+h\big)\Big\}
\end{equation*}
is continuous and positive on $I$, since $F_R$ is continuous and strictly decreasing; let $\zeta>0$ be its minimum. By \eqref{cd-full-tv-limit} on $[u_1-h,u_2+h]$, for large $N$ we have $|D_N(bs)-F_R(s)|<\zeta$ for all $s$ in this interval. Then, for every $\eps\in I$, $D_N(b(F_R^{-1}(\eps)-h))>\eps$ and $D_N(b(F_R^{-1}(\eps)+h))<\eps$. Since $D_N$ is nonincreasing, the first inequality implies that $t_N(\eps)\ge b(F_R^{-1}(\eps)-h)$, and the second implies that $t_N(\eps)\le b(F_R^{-1}(\eps)+h)$. Thus $\sup_{\eps\in I}|N^{-2/3}t_N(\eps)-F_R^{-1}(\eps)|\le h$ for large $N$. As $h$ is arbitrary, this proves \eqref{cd-quantile-limit}. For $\eps\in(0,1/2)$ we have $\eps<1-\eps$, and since $F_R^{-1}$ is strictly decreasing, $F_R^{-1}(\eps)>F_R^{-1}(1-\eps)>0$.
\end{proof}

\begin{proof}[Proof of the first part of \cref{critical-finite-time-positivity}]
By \eqref{eq:cprof-exp-lower}, with $c_1,C_1$ and $N_0$ depending only on $(c_0,C_0,\delta)$, we have $D_N(bs)\ge c_1e^{-C_1s}$ for all $s\ge0$ and $N\in\mathcal N$ with $N\ge N_0$. Letting $N\to\infty$ and using \eqref{eq:cprof-pointwise} of \cref{cd-pointwise-profile}, we obtain $F_R(s)\ge c_1e^{-C_1s}$ for every $s>0$. The finite bound is proved using only \cref{cg-entrance-lower,cl3-actual-source-density,cl3-density-two-time-lower}, and its passage to the limit uses only \cref{cd-pointwise-profile}. Neither argument uses positivity or strict decrease of the limiting profile.
\end{proof}

\section{The GOE critical window}\label{sec:cprof-goe}

To apply \cref{cd-profile} to the GOE model, we need to know that the finite profiles and the limiting profile are measurable functions of the spectral data. We first treat a fixed dimension.

\begin{lemma}[Profiles in fixed dimension]\label{lem:cprof-finite}
Let $N\ge2$ and $r\in\R^N$, and let $D^r(t)=\tvnorm{\nu_NP^r_t-\pi_r}$ and $t^r(\eps)=\inf\{t\ge0:D^r(t)\le\eps\}$.
\begin{enumerate}
\item The function $t\mapsto D^r(t)$ is continuous and nonincreasing on $[0,\infty)$ and tends to zero at infinity. If the $r_i$ are not all equal, it is positive and strictly decreasing; otherwise it vanishes identically.
\item The function $\eps\mapsto t^r(\eps)$ is continuous on $(0,1)$.
\item The maps $r\mapsto D^r\in C([0,\infty))$ and $r\mapsto t^r\in C((0,1))$ are Borel.
\end{enumerate}
\end{lemma}

\begin{proof}
The density $\varpi=d\pi_r/d\nu_N$ is bounded above and below, and $\nu_N$ satisfies a Poincar\'e inequality with some constant $C_{\nu}$, since the Laplacian on $S_N$ has a spectral gap. For smooth $g$, we have
\begin{equation*}
\Var_{\pi_r}(g)\le\int(g-\nu_N(g))^2\,d\pi_r\le\sup\varpi\,C_\nu\int|\nabla_{S_N}g|^2\,d\nu_N\le\frac{\sup\varpi}{\inf\varpi}\,C_\nu\int|\nabla_{S_N}g|^2\,d\pi_r,
\end{equation*}
so $\pi_r$ satisfies a Poincar\'e inequality with some constant $C_{\mathrm P}$; this is the perturbation argument of Holley and Stroock \cite[Lemma~5.1, pp.~1183--1184]{HolleyStroock1987}. The semigroup $(P^r_t)$ is a strongly continuous semigroup of selfadjoint Markov operators on $L^2(\pi_r)$, and $\|P^r_tg-\pi_r(g)\|_2\le e^{-t/C_{\mathrm P}}\|g-\pi_r(g)\|_2$.

For the first part, let $f_0=d\nu_N/d\pi_r$, which is bounded. Then $D^r(t)=\|P^r_tf_0-1\|_{L^1(\pi_r)}/2$ by reversibility. The continuity of $D^r$ follows from the strong continuity in $L^2(\pi_r)$, its monotonicity from the contraction property, and the bound $D^r(t)\le e^{-t/C_{\mathrm P}}\|f_0-1\|_2/2$ from the spectral gap. If the $r_i$ are all equal, then $\pi_r=\nu_N$ and $D^r\equiv0$. Otherwise $f_0\ne1$ and $D^r(0)>0$. If $D^r(t_0)=0$ for some $t_0>0$, then $P^r_{t_0}(f_0-1)=0$, and the injectivity of $P^r_{t_0}=e^{-t_0\mathcal A}$ forces $f_0=1$, a contradiction. Thus $D^r>0$. For $0\le s<s'$, write $P^r_sf_0-1=g_+-g_-$, where $g_\pm$ are continuous and nonnegative. Their integrals both equal $D^r(s)>0$. The finite diffusion sends every nonzero nonnegative continuous function to a strictly positive function at every positive time. Indeed, its heat equation is uniformly parabolic in each relatively compact coordinate chart of the sphere. The strong maximum principle implies that a zero at a positive time forces zeros at earlier positive times throughout that chart; connectedness propagates this through a chain of overlapping charts. This would contradict preservation of the positive integral. Applying this to $g_+$ and $g_-$ at time $u=s'-s>0$, we obtain
\[
D^r(s')=D^r(s)-\int\min\{P^r_ug_+,P^r_ug_-\}\,d\pi_r<D^r(s).
\]

For the second part, if $D^r\equiv0$ then $t^r\equiv0$. Otherwise $D^r$ is a continuous strictly decreasing bijection from $[0,\infty)$ onto $(0,D^r(0)]$. Then $t^r(\eps)=(D^r)^{-1}(\eps)$ for $\eps\in(0,D^r(0)]$, which is continuous and tends to zero as $\eps\uparrow D^r(0)$, and $t^r(\eps)=0$ for $\eps\ge D^r(0)$.

For the third part, fix $t\ge0$. By \cref{cd-lift}, $\nu_NP^r_t$ is the law of $\sqrt NY^r(t)/|Y^r(t)|$, where $Y^r$ solves $dY_i=-2r_iY_i\,dt+\sqrt{2/N}|Y|\,dB_i$ with $Y(0)=g$. We couple all these solutions by using the same random Gaussian vector $g$, independent of the same Brownian motions $(B_i)$. If $r^{(n)}\to r$, It\^o's isometry and Gronwall's lemma, applied to the Lipschitz equation, give $\E|Y^{r^{(n)}}(t)-Y^r(t)|^2\to0$, where the expectation is over $g$ and the Brownian motions. As $|Y^r(t)|>0$ almost surely, it follows that $\nu_NP^{r^{(n)}}_t\to\nu_NP^r_t$ weakly. The measures $\pi_r$ are also weakly continuous in $r$. Total variation on $S_N$ is the supremum of $\mu(\phi)-\pi(\phi)$ over a countable dense set of continuous $\phi\colon S_N\to[0,1]$ (\cref{lem:model-tv}), and therefore $r\mapsto D^r(t)$ is lower semicontinuous, hence Borel. As $D^r$ is continuous in $t$ and the Borel $\sigma$-field of $C([0,\infty))$ is generated by evaluations at rational times, the map $r\mapsto D^r$ is Borel. Finally, for $\eps\in(0,1)$ and $s\ge0$, we have $t^r(\eps)>s$ if and only if $D^r(s)>\eps$, because $D^r$ is continuous and nonincreasing. We conclude that $r\mapsto t^r(\eps)$ is Borel for every $\eps$, and by continuity in $\eps$, $r\mapsto t^r$ is Borel.
\end{proof}

\begin{lemma}[Measurable dependence of the critical profile]\label{lem:cprof-measurable}
Let the spaces $C((0,\infty))$ and $C((0,1))$ carry the topology of uniform convergence on compact subsets.
\begin{enumerate}
\item The maps $R\mapsto F_R\in C((0,\infty))$ and $R\mapsto F_R^{-1}\in C((0,1))$ are Borel on $\mathcal P$, where $\mathcal P$ is viewed as a Borel subset of $\ell^2$ as in \cref{lem:cprof-approx}.
\item For every $\sigma\in\R$, there exists a Borel map $\Phi^\sigma\colon\R\times\ell^2\to C((0,\infty))\times C((0,1))$ such that, almost surely, $(F_\sigma,F_\sigma^{-1})=\Phi^\sigma\big(\Xi,(\Delta_i^{-1})_{i\ge2}\big)$. In particular, $F_\sigma$ and $F_\sigma^{-1}$ are random elements of these spaces, and they are measurable functions of $(\Xi,(\Delta_i^{-1})_{i\ge2})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $R\in\mathcal P$ let $r^{(N)}(R)$ be the vectors of \cref{lem:cprof-approx}, and define
\begin{equation*}
\Phi_N(R)=\Big(D^{r^{(N)}(R)}\big(N^{2/3}\,\cdot\,\big),\ N^{-2/3}t^{r^{(N)}(R)}(\cdot)\Big)\in C((0,\infty))\times C((0,1)).
\end{equation*}
\Cref{lem:cprof-approx,lem:cprof-finite} show that $\Phi_N$ is Borel on $\mathcal P$; restriction to $(0,\infty)$ and rescaling of time are continuous operations. Fix $R\in\mathcal P$. By \cref{lem:cprof-approx}, the vectors $r^{(N)}(R)$ with $N\ge N_1(R)$ satisfy the hypotheses of \cref{cd-profile} with $\mathcal N=\{N\ge N_1(R)\}$. Then \cref{cd-profile,cd-quantiles} imply that $\Phi_N(R)\to(F_R,F_R^{-1})$, since discarding the finitely many dimensions $N<N_1(R)$ does not affect the limit. A pointwise limit of Borel maps into a metric space is Borel, and the first part follows.

For the second part, let $(\xi,\mathbf b)\in\R\times\ell^2$ with $b_i>0$ for all $i$, where $\mathbf b=(b_i)_{i\ge2}$. For $x>0$, let $\mathscr S_{\xi,\mathbf b}(x)=\xi+x^{-1}-\sum_{i\ge2}xb_i^2/(1+xb_i)$; this is \eqref{cd-airy-root-display} with $b_i=\Delta_i^{-1}$, and for fixed $x$ it is a continuous function of $(\xi,\mathbf b)$, since the series is bounded by $x\|\mathbf b\|_2^2$ and is Lipschitz in $\mathbf b$ on bounded sets. Let
\begin{equation*}
\varrho(\xi,\mathbf b)=\sup\big\{x\in\mathbb Q\cap(0,\infty):\mathscr S_{\xi,\mathbf b}(x)>\sigma\big\},
\end{equation*}
a Borel function with values in $[0,\infty]$, and on the Borel set where $0<\varrho<\infty$ let $u(\xi,\mathbf b)\in\ell^2$ have coordinates $u_1=2/\varrho$ and $u_i=2b_i/(1+\varrho b_i)$ for $i\ge2$. The map $u$ is Borel, because the Borel $\sigma$-field of $\ell^2$ is generated by the coordinates. Let $G$ be the Borel set of $(\xi,\mathbf b)$ for which $u(\xi,\mathbf b)$ is defined and is the inverse sequence of an element $R$ of $\mathcal P$. We set $\Phi^\sigma(\xi,\mathbf b)=(F_R,F_R^{-1})$ on $G$, which is Borel by the first part, and $\Phi^\sigma(\xi,\mathbf b)=(s\mapsto e^{-s},\eps\mapsto\log(1/\eps))$ off $G$. On the event of probability one where $\mathscr S$ is continuous and strictly decreasing from $+\infty$ to $-\infty$, the supremum over rationals equals the root, so that $\varrho(\Xi,(\Delta_i^{-1}))=\varrho_\sigma$ and $u(\Xi,(\Delta_i^{-1}))=((R^\sigma_i)^{-1})_{i\ge1}$ by \eqref{eq:cprof-airy-rates}. Since also $R^\sigma\in\mathcal P$ almost surely, the convention for $F_\sigma$ in \cref{sec:cprof-setup} gives $(F_\sigma,F_\sigma^{-1})=\Phi^\sigma(\Xi,(\Delta_i^{-1}))$ almost surely.
\end{proof}

The proof of \cref{cd-goe-profile} transfers \cref{cd-profile,cd-quantiles} from deterministic sequences to the joint law of the spectral data. The maps that send the spectral data to the finite profiles depend on $N$, and they are continuous only along sequences that satisfy the critical spectral conditions with fixed constants. We use the following localized form of the continuous mapping theorem; compare \cite[Theorem~2.7]{Billingsley1999}.

\begin{lemma}[Convergence for varying measurable maps]\label{lem:cprof-varying-map}
Let $E$ and $G$ be Polish spaces, let $\mu_n$, $n\ge1$, and $\mu$ be Borel probability measures on $E$ such that $\mu_n$ converges weakly to $\mu$, and let $\mathcal D\subset E$ be a Borel set with $\mu(\mathcal D)=1$. Let $f_n,f\colon E\to G$ be Borel maps. Suppose that for every $\eta>0$ there exist Borel sets $A_n^\eta\subset E$, $n\ge1$, with the following two properties.
\begin{enumerate}
\item $\limsup_{n\to\infty}\mu_n(E\setminus A_n^\eta)\le\eta$.
\item For every strictly increasing sequence $(n_k)_{k\ge1}$ of integers, every sequence of points $x_k\in A_{n_k}^\eta$, and every $x\in\mathcal D$ with $x_k\to x$, we have $f_{n_k}(x_k)\to f(x)$.
\end{enumerate}
Then the image of $\mu_n$ under the map $x\mapsto(x,f_n(x))$ converges weakly to the image of $\mu$ under $x\mapsto(x,f(x))$, as probability measures on $E\times G$.
\end{lemma}

Equivalently, if $X_n$ and $X$ are random elements of $E$ with laws $\mu_n$ and $\mu$, then $(X_n,f_n(X_n))$ converges in distribution to $(X,f(X))$; the random elements need not be defined on a common probability space. The sets $A_n^\eta$ may depend on $\eta$, but $\mathcal D$ and $f$ do not, and the points $x_k$ in the second hypothesis need not lie in $\mathcal D$. No continuity of $f_n$ or of $f$ is assumed. If $f_n=f$ for all $n$ and $f$ is continuous at every point of $\mathcal D$, then the hypotheses hold with $A_n^\eta=E$, and the lemma reduces to the continuous mapping theorem.

\begin{proof}
Let $\phi$ be a bounded continuous function on $E\times G$, let $B=\sup|\phi|$, and let $h(x)=\phi(x,f(x))$, a Borel function on $E$ with $|h|\le B$. Fix $\zeta>0$, and let $\theta=\min\{1/2,\zeta/(8+20B)\}$.

\paragraph{Step 1: a continuous approximation.} We claim that there exist a compact set $K\subset\mathcal D$ with $\mu(K)>1-\theta$ and a continuous function $H\colon E\to[-B,B]$ with $H=h$ on $K$. Indeed, $\mu$ is a Radon measure, since $E$ is Polish \cite[Theorem~7.1.7]{Bogachev2007}. By the continuous approximation in Lusin's theorem \cite[Theorem~7.1.13]{Bogachev2007}, which applies to real functions on a metric space, there exists a continuous function $H_0\colon E\to\R$ with $\mu(H_0\ne h)<\theta/2$. Let $H=\max(-B,\min(H_0,B))$. Then $H$ is continuous, $H=h$ wherever $H_0=h$, and the Borel set $\mathcal D\cap\{H=h\}$ has measure greater than $1-\theta/2$. By inner regularity, it contains a compact set $K$ with $\mu(K)>1-\theta$.

\paragraph{Step 2: a uniform estimate near $K$.} Let $A_n=A_n^\theta$. We claim that there exist an integer $k_0\ge1$ and $n_0$ such that
\begin{equation}\label{eq:cprof-varying-near}
\big|\phi(y,f_n(y))-H(y)\big|\le2\theta\qquad\text{whenever }n\ge n_0,\ y\in A_n,\text{ and }d_E(y,K)<1/k_0.
\end{equation}
Otherwise, we can choose recursively $n_k>n_{k-1}$, $y_k\in A_{n_k}$, and $z_k\in K$ such that $d_E(y_k,z_k)<1/k$ and $|\phi(y_k,f_{n_k}(y_k))-H(y_k)|>2\theta$. Since $K$ is compact, a subsequence $z_{k_l}$ converges to some $z\in K\subset\mathcal D$, and then $y_{k_l}\to z$. The integers $n_{k_l}$ are strictly increasing, and by the second hypothesis, $f_{n_{k_l}}(y_{k_l})\to f(z)$. By the continuity of $\phi$ and $H$, the differences $|\phi(y_{k_l},f_{n_{k_l}}(y_{k_l}))-H(y_{k_l})|$ converge to $|h(z)-H(z)|=0$, which contradicts the lower bound $2\theta$. This proves \eqref{eq:cprof-varying-near}. We have not used any continuity of $f$ or of the $f_n$.

\paragraph{Step 3: integration.} Let $U=\{y\in E:d_E(y,K)<1/k_0\}$, an open set containing $K$. Since $\mu(E\setminus U)\le\mu(E\setminus K)<\theta$ and $E\setminus U$ is closed, the portmanteau theorem \cite[Theorem~2.1]{Billingsley1999} implies that $\mu_n(E\setminus U)<2\theta$ for large $n$. The first hypothesis with $\eta=\theta$ implies that also $\mu_n(E\setminus A_n)<2\theta$ for large $n$, and then $\mu_n(E\setminus(A_n\cap U))<4\theta$. For a probability measure $P$, Borel functions $u,v$ with $|u|,|v|\le B$, and a Borel set $S$ on which $|u-v|\le c$, splitting the integral over $S$ and its complement gives
\begin{equation*}
\Big|\int u\,dP-\int v\,dP\Big|\le c+2B\,P(E\setminus S).
\end{equation*}
We apply this with $P=\mu_n$, $u(x)=\phi(x,f_n(x))$, $v=H$, $S=A_n\cap U$, and $c=2\theta$, using \eqref{eq:cprof-varying-near}, and with $P=\mu$, $u=H$, $v=h$, $S=K$, and $c=0$. We obtain, for large $n$,
\begin{equation*}
\Big|\int\phi(x,f_n(x))\,\mu_n(dx)-\int H\,d\mu_n\Big|\le2\theta+8B\theta,\qquad\Big|\int H\,d\mu-\int h\,d\mu\Big|\le2B\theta.
\end{equation*}
Since $H$ is bounded and continuous, $|\int H\,d\mu_n-\int H\,d\mu|<\theta$ for large $n$. Combining the three bounds, we find that
\begin{equation*}
\Big|\int\phi(x,f_n(x))\,\mu_n(dx)-\int\phi(x,f(x))\,\mu(dx)\Big|<(3+10B)\theta<\zeta
\end{equation*}
for large $n$. The order of the choices is $\phi$, $\zeta$, $\theta$, then $K$ and $H$, then the sets $A_n^\theta$, then $k_0$ and $n_0$. As $\zeta$ and $\phi$ are arbitrary, this proves the lemma.
\end{proof}

\begin{proof}[Proof of \cref{cd-goe-profile}]
We apply \cref{lem:cprof-varying-map} to the spectral data and to the maps that send them to the finite profiles and mixing times.

\paragraph{Step 1: spaces and maps.} Let $\mathcal Y=C((0,\infty))\times C((0,1))$, where both spaces carry the topology of uniform convergence on compact subsets. This space is Polish. For instance, $d_+(g,g')=\sum_{k\ge1}2^{-k}\min\{1,\sup_{s\in[1/k,k]}|g(s)-g'(s)|\}$ is a complete metric for this topology on $C((0,\infty))$. The piecewise linear functions with rational breakpoints and rational values on some $[1/k,k]$, extended to be constant outside this interval, form a countable dense set. For $C((0,1))$ we use the intervals $[1/k,1-1/k]$, $k\ge3$, in the same way. Let
\begin{equation*}
E=\R\times\ell^2\times(\ell^2)^m,\qquad G=\mathcal Y^m,
\end{equation*}
which are Polish spaces. Let $M=1+\max_{j\le m}|\sigma_j|$, and let $N>(2M)^3$; then $c_{N,j}>0$ for all $j$, and discarding finitely many $N$ does not affect convergence in distribution. Let $r^{(j)}_N$ be the half-precisions of the model with $c=c_{N,j}$, in increasing order, $R^{(j)}_{i,N}=br^{(j)}_{i,N}$, and $\mathbf v_{N,\sigma_j}=((R^{(j)}_{i,N})^{-1})_{i\le N}$, padded with zeros, as in \cref{cg-canonical-weyl}. We set
\begin{equation*}
X_N=\big(\Xi_N,\mathbf b_N,(\mathbf v_{N,\sigma_j})_{j\le m}\big)\in E.
\end{equation*}
For $v\in\ell^2$ with $v_i>0$ for $i\le N$, let $r(v)\in\R^N$ have the coordinates $r_i(v)=1/(bv_i)$, and let
\begin{equation*}
\Psi_N(v)=\big(s\mapsto D^{r(v)}(bs),\ \eps\mapsto b^{-1}t^{r(v)}(\eps)\big)\in\mathcal Y,
\end{equation*}
in the notation of \cref{lem:cprof-finite}. For the other $v\in\ell^2$, let $\Psi_N(v)=y_*$, where $y_*=(s\mapsto e^{-s},\eps\mapsto\log(1/\eps))$. The map $\Psi_N$ is Borel: the set where $v_i>0$ for $i\le N$ is open, $r(v)$ is continuous on it, the maps $r\mapsto D^r$ and $r\mapsto t^r$ are Borel by \cref{lem:cprof-finite}, and rescaling of time and restriction to $(0,\infty)$ are continuous. We define the Borel map $f_N\colon E\to G$ by $f_N(\xi,\mathbf b,(v^{(j)})_{j\le m})=(\Psi_N(v^{(j)}))_{j\le m}$. By the reduction to eigencoordinates in \cref{sec:model-model} and \eqref{eq:model-precision-form}, we have $D_{N,j}=D^{r^{(j)}_N}$ and $t_{N,j}=t^{r^{(j)}_N}$, and $r(\mathbf v_{N,\sigma_j})=r^{(j)}_N$. Thus
\begin{equation}\label{eq:cprof-goe-finite-curves}
f_N(X_N)=\big(D_{N,j}(N^{2/3}\,\cdot\,),\,N^{-2/3}t_{N,j}(\cdot)\big)_{j\le m}.
\end{equation}
All $m$ curves are computed from the same matrix $W_N$.

\paragraph{Step 2: the limit.} Let $\mathcal U=\{(R_i^{-1})_{i\ge1}:R\in\mathcal P\}$, a Borel subset of $\ell^2$ by \cref{lem:cprof-approx}. For $v=(R_i^{-1})_{i\ge1}\in\mathcal U$, let $\Theta(v)=(F_R,F_R^{-1})$, and for $v\in\ell^2\setminus\mathcal U$, let $\Theta(v)=y_*$. This map is Borel by the first part of \cref{lem:cprof-measurable}. Let
\begin{equation*}
\mathcal D=\R\times\ell^2\times\mathcal U^m,\qquad f\big(\xi,\mathbf b,(v^{(j)})_{j\le m}\big)=\big(\Theta(v^{(j)})\big)_{j\le m}.
\end{equation*}
By the third part of \cref{cg-canonical-weyl}, from which we omit the roots $\varrho_{N,\sigma_j}$, the data $X_N$ converge in distribution to
\begin{equation*}
X=\big(\Xi,\mathbf b,(\mathbf v_{\sigma_j})_{j\le m}\big),\qquad\mathbf b=(\Delta_i^{-1})_{i\ge2},\quad\mathbf v_{\sigma_j}=((R^{\sigma_j}_i)^{-1})_{i\ge1},
\end{equation*}
and all these limits are functions of the same Airy point process. Since $R^{\sigma_j}\in\mathcal P$ almost surely for each $j$, the law $\mu$ of $X$ satisfies $\mu(\mathcal D)=1$. By the convention for $F_\sigma$ in \cref{sec:cprof-setup} and the second part of \cref{lem:cprof-measurable}, we have
\begin{equation}\label{eq:cprof-goe-limit-curves}
f(X)=\big(F_{\sigma_j},F_{\sigma_j}^{-1}\big)_{j\le m}=\big(\Phi^{\sigma_j}(\Xi,\mathbf b)\big)_{j\le m}\qquad\text{almost surely}.
\end{equation}
The inverse vectors $\mathbf v_{\sigma_j}$ in $X$ are functions of $(\Xi,\mathbf b)$, and they add no randomness.

\paragraph{Step 3: sets of good data.} Fix $\eta>0$, and let $\eta_0=\min\{\eta/2,1/2\}$. By the second part of \cref{cg-canonical-weyl}, with confidence $\eta_0$ and with $M$ as above, there exist constants $0<c_\eta\le C_\eta$ and $\delta_\eta>0$, depending only on $\eta$ and $M$, and events $\mathcal B_N^\eta$ with $\liminf_N\PP(\mathcal B_N^\eta)\ge1-\eta_0$, with the following property. On $\mathcal B_N^\eta$, the half-precisions satisfy the critical spectral conditions with constants $(c_\eta,C_\eta,\delta_\eta)$ simultaneously for every $\sigma\in[-M,M]$. Let $A_N^\eta$ be the set of $x=(\xi,\mathbf b,(v^{(j)})_{j\le m})\in E$ such that, for every $j\le m$, we have $v^{(j)}_i>0$ for $i\le N$ and $v^{(j)}_i=0$ for $i>N$, and the vector $r(v^{(j)})$ is nondecreasing and satisfies the critical spectral conditions with constants $(c_\eta,C_\eta,\delta_\eta)$. This is a Borel set: the conditions on the coordinates $i>N$ are countably many closed conditions, and the others are finitely many continuous equalities and inequalities on the open set where $v^{(j)}_i>0$ for $i\le N$. On $\mathcal B_N^\eta$, we have $X_N\in A_N^\eta$. With $\mu_N$ the law of $X_N$, it follows that
\begin{equation*}
\limsup_{N\to\infty}\mu_N(E\setminus A_N^\eta)\le\limsup_{N\to\infty}\PP\big((\mathcal B_N^\eta)^c\big)\le\eta_0\le\eta.
\end{equation*}
The sets $A_N^\eta$ are subsets of the space $E$ of spectral data, and they place no condition on $\xi$ or $\mathbf b$.

\paragraph{Step 4: the deterministic theorem.} Fix $\eta>0$, a strictly increasing sequence $(N_k)_{k\ge1}$, points $x_k\in A_{N_k}^\eta$, and $x\in\mathcal D$ with $x_k\to x$ in $E$. Let $v^{(j)}_k$ and $v^{(j)}$ be the $j$-th inverse vectors of $x_k$ and $x$, and let $R^{(j)}\in\mathcal P$ be the sequence with inverse sequence $v^{(j)}$. For each $j$, the vectors $r(v^{(j)}_k)\in\R^{N_k}$ satisfy the critical spectral conditions with the constants $(c_\eta,C_\eta,\delta_\eta)$ for every $k$, and their scaled inverse vectors, padded with zeros, are the vectors $v^{(j)}_k$. Thus
\begin{equation*}
\sum_{i\ge1}\Big(\big(N_k^{2/3}r_i(v^{(j)}_k)\big)^{-1}-\big(R^{(j)}_i\big)^{-1}\Big)^2=\big\|v^{(j)}_k-v^{(j)}\big\|_{\ell^2}^2\longrightarrow0,
\end{equation*}
with the convention that the finite inverse vector vanishes for $i>N_k$, and the second condition in \eqref{eq:cprof-conv} holds because $R^{(j)}\in\mathcal P$. We may therefore apply \cref{cd-profile,cd-quantiles} with $\mathcal N=\{N_k:k\ge1\}$, and we obtain $\Psi_{N_k}(v^{(j)}_k)\to(F_{R^{(j)}},F_{R^{(j)}}^{-1})$ in $\mathcal Y$ for every $j\le m$. That is, $f_{N_k}(x_k)\to f(x)$ in $G$. This step uses \cref{cd-profile,cd-quantiles} for general critical sequences, and not only for the sequences of \cref{lem:cprof-approx}: the vectors $r(v^{(j)}_k)$ are arbitrary vectors that satisfy the critical spectral conditions with fixed constants.

\paragraph{Step 5: conclusion.} By Steps 2--4, \cref{lem:cprof-varying-map} applies to the laws $\mu_N$ and $\mu$, the set $\mathcal D$, the maps $f_N$ and $f$, and the sets $A_N^\eta$. We obtain that $(X_N,f_N(X_N))$ converges in distribution to $(X,f(X))$ in $E\times G$. We apply the continuous projection $((\xi,\mathbf b,(v^{(j)})_{j\le m}),y)\mapsto(\xi,\mathbf b,y)$ and the continuous mapping theorem \cite[Theorem~2.7]{Billingsley1999}, and we use \eqref{eq:cprof-goe-finite-curves} and \eqref{eq:cprof-goe-limit-curves}. This proves \eqref{eq:cprof-goe-limit}, jointly for all $j\le m$ and jointly with the spectral data.

\paragraph{The ratio.} Fix $j$ and $\eps\in(0,1/2)$. The map $g\mapsto g(\eps)/g(1-\eps)$ on $C((0,1))$, defined to be $1$ when $g(1-\eps)=0$, is continuous at every $g$ with $g(1-\eps)>0$. The finite-$N$ quotient in \eqref{eq:cprof-ratio} is this map applied to $N^{-2/3}t_{N,j}$, with the convention of \cref{cd-goe-profile} on $\{t_{N,j}(1-\eps)=0\}$. Since $N^{-2/3}t_{N,j}(1-\eps)$ converges in distribution to $F_{\sigma_j}^{-1}(1-\eps)$, which is positive almost surely, we have $\PP(t_{N,j}(1-\eps)=0)\to0$, and the convention does not affect the limit. We deduce \eqref{eq:cprof-ratio} from \eqref{eq:cprof-goe-limit} and the continuous mapping theorem \cite[Theorem~2.7]{Billingsley1999}; note that $t_{N,j}(\eps)/t_{N,j}(1-\eps)$ does not change when both times are multiplied by $N^{-2/3}$. The limit is strictly greater than $1$ almost surely by \cref{cd-quantiles}. If there were cutoff in the sense of \cref{def:model-cutoff}, the ratio would converge in probability to $1$, hence in distribution to the point mass at $1$, which is not the law of the limit in \eqref{eq:cprof-ratio}. We conclude that there is no cutoff.
\end{proof}

\begin{proof}[Proof of the second part of \cref{critical-finite-time-positivity}]
Almost surely $R^\sigma\in\mathcal P$. For such an outcome, \cref{lem:cprof-approx} provides a sequence satisfying the critical spectral conditions with constants \eqref{eq:cprof-approx-constants} computed from $R^\sigma$ and converging to $R^\sigma$. The first part of the corollary then shows that $F_\sigma(s)\ge c_1e^{-C_1s}$, with $c_1,C_1$ depending on these constants.
\end{proof}

\begin{proof}[Proof of \cref{thm:intro-critical}]
We use the notation $F_{\sigma}=F_{R^\sigma}$ of \eqref{eq:cprof-airy-rates}. The joint convergence in distribution of the profiles and the mixing times, on a common disorder, was proved in \cref{cd-goe-profile}. Almost surely $R^\sigma\in\mathcal P$. Using \cref{cd-profile} for the sequence of \cref{lem:cprof-approx} that converges to $R^\sigma$, we find that $F_\sigma$ is continuous and strictly decreasing, with $F_\sigma(0+)=1$ and $F_\sigma(\infty)=0$. We obtain the lower bound $F_\sigma(s)\ge c_1e^{-C_1s}$, with random constants, from \cref{critical-finite-time-positivity}. The convergence of the ratio of mixing times and the absence of cutoff were also shown in \cref{cd-goe-profile}. Finally, we obtain the bounds $C_\eta^{-1}N^{2/3}\log(1/\eps)\le t_N(\eps)\le C_\eta N^{2/3}\log(1/\eps)$ for all $\eps\in(0,1/2)$, on events $\mathcal A_N$ with $\liminf_N\PP(\mathcal A_N)\ge1-\eta$ and uniformly for $\sigma$ in a compact set, from the second part of \cref{cl3-density-clock}.
\end{proof}

\chapter{The critical profile far above the critical temperature}\label{sec:outer-hot}

In this section and the next, we prove \cref{thm:intro-outer}, which describes the critical profile $F_\sigma$ as $\sigma\to-\infty$ and as $\sigma\to+\infty$. This section treats the limit $\sigma=-S\to-\infty$. The main result is \cref{oc-full-hot}. It states that for every realization of the reflected GOE Airy point process $(\chi_i)$, the limit of $N^{2/3}(2-\lambda_i)$, outside a null set, we have $F_{-S}(\tau^{\mathrm h}_S+u/S^2)\to\Psi(u)$ locally uniformly in $u$, where
\begin{equation}\label{eq:outh-center}
\tau^{\mathrm h}_S=\frac{\log S^3-\frac32\log\log S^3-\log(16\sqrt\pi)}{4S^2},
\end{equation}
and that the inverse functions converge correspondingly.

The proof combines the convergence theorem of the critical window, which holds along deterministic sequences of half-precisions (\cref{cd-profile,cd-quantiles,cd-mean}), with four finite-dimensional estimates at high temperature whose constants do not depend on the dimension: the comparison of the time-$t$ law with the Bingham comparison law (\cref{mgf-global-bridge}), the likelihood ratio estimate for Gaussian laws conditioned on a common sphere (\cref{gp-pinned-lan-quantitative-third}), the decay of the relative errors of the covariance evolution (\cref{hi3-information-envelopes}), and the formula for the information (\cref{mc-exact-info}). We also use the properties of the GOE Airy point process in \cref{sp-airy-counts,sp-raw-gap-resolvent}, the convergence criterion for positive measures in \cref{pr-real-measure-transfer}, and \cref{cot-profile,hp-monotone-profile-transfer}. The finite approximations of the limiting scaled half-precisions constructed in \cref{oc-approximants} are used again in \cref{sec:outer-cold}.

\section{The order of limits}\label{sec:outh-limits}

The proof first approximates $F_{-S}$ by finite-dimensional diffusions at each fixed $S$, taking the dimension $N$ to infinity. It then lets $S\to\infty$.

This order of limits is different from the one in case (3) of \cref{thm:intro-main}, and neither statement implies the other. If we set $\delta_N=SN^{-1/3}$ in case (3), then $M_N=N\delta_N^3=S^3$, and the center and window of case (3), divided by $N^{2/3}$, converge to $\tau^{\mathrm h}_S$ and $S^{-2}$. However, the theorem behind case (3) assumes $M_N\to\infty$, and it gives no information when $M_N$ stays fixed while $N\to\infty$. Conversely, the critical theorem holds at fixed $\sigma$ and gives no information as $\sigma\to-\infty$.

The link between the two regimes is that several estimates of \cref{part:tools,part:hot} hold at every finite $N$, with constants that depend only on the constant in two-sided bounds on the spacings $p_i-p_1$ of the precisions, and not on $N$ or on $M=Nd^{3/2}$, as soon as $M$ exceeds a fixed threshold. We apply them to finite sequences of precisions that approximate the limiting scaled half-precisions of the critical window and have a fixed large value of $M$, let $N\to\infty$ with $M$ fixed, and let $M\to\infty$ only afterwards. All comparisons with Gaussian laws conditioned on the sphere are made at finite $N$, for the diffusion started from $\nu_N$; in particular, the limiting Gibbs law in the critical window is never compared with an unconditioned Gaussian product law.

\section{Notation and inputs}\label{sec:outh-inputs}

\paragraph{The limiting equation.}
Recall from \cref{sec:spec-critical} the GOE Airy point process $\chi_1<\chi_2<\cdots$, its gaps $\Delta_i=\chi_i-\chi_1$, with $\Delta_1=0$, the regularized inverse-gap statistic $\Xi$, the function $\mathscr S$ of \eqref{sp-airy-root-function}, its roots $\varrho_\sigma$, and the limiting scaled half-precisions $R^\sigma_i=(\Delta_i+\varrho_\sigma)/2$ of \eqref{eq:spec-limiting-half-precisions}. In this section and the next, we regard $\Xi$ and $(\Delta_i)_{i\ge2}$ as deterministic. We fix $\Xi\in\R$ and $0<\Delta_2<\Delta_3<\cdots$, set $\Delta_1=0$ and $t_i=(3\pi i/2)^{2/3}$, and assume that
\begin{gather}
\frac{\Delta_i}{t_i}\longrightarrow1\qquad(i\to\infty),\label{oc-count}\\
\sum_{i\ge1}\frac1{(x+\Delta_i)^2}\sim\frac1{2\sqrt x}\qquad(x\to\infty),\label{oc-trace}\\
\varrho_{-S}=S^2+O(S^{3/4})\qquad(S\to\infty).\label{oc-root}
\end{gather}
For these deterministic data, we define
\begin{equation}\label{eq:outh-saddle}
\mathscr S(x)=\Xi+\frac1x+\sum_{i\ge2}\Big(\frac1{x+\Delta_i}-\frac1{\Delta_i}\Big)\qquad(x>0).
\end{equation}
This is the first expression in \eqref{sp-airy-root-function}; its equality there with a regularized limit of partial sums is used only for the GOE Airy data, and not below. We show that \eqref{eq:outh-saddle} is meaningful under \eqref{oc-count}. Since $\Delta_i/(i-1)^{2/3}$ is positive for $i\ge2$ and converges to $(3\pi/2)^{2/3}$ by \eqref{oc-count}, there exist $0<c_\Delta\le1\le C_\Delta$, depending only on $(\Delta_i)$, such that
\begin{equation}\label{eq:outh-two-sided}
c_\Delta(i-1)^{2/3}\le\Delta_i\le C_\Delta(i-1)^{2/3}\qquad(i\ge2).
\end{equation}
In particular, $\sum_{i\ge2}\Delta_i^{-2}<\infty$. For $x$ in a compact subset of $(0,\infty)$, the bounds $|(x+\Delta_i)^{-1}-\Delta_i^{-1}|\le x\Delta_i^{-2}$ and $|\partial_x(x+\Delta_i)^{-1}|\le\Delta_i^{-2}$ show that the series in \eqref{eq:outh-saddle} and its termwise derivative converge uniformly there. We conclude that $\mathscr S$ is continuously differentiable on $(0,\infty)$, with
\begin{equation}\label{eq:outh-derivative}
-\mathscr S'(x)=\sum_{i\ge1}\frac1{(x+\Delta_i)^2}>0,\qquad
\mathscr S(x)-\mathscr S(y)=\sum_{i\ge1}\Big(\frac1{x+\Delta_i}-\frac1{y+\Delta_i}\Big)\quad(x,y>0).
\end{equation}
As $x\downarrow0$, the term $1/x$ tends to infinity while the rest of the series stays bounded, and thus $\mathscr S(x)\to+\infty$. By \eqref{oc-trace}, the integral of $-\mathscr S'$ over $(1,\infty)$ diverges, and therefore $\mathscr S(x)\to-\infty$ as $x\to\infty$. Then $\mathscr S$ is a decreasing bijection of $(0,\infty)$ onto $\R$, and $\varrho_\sigma=\mathscr S^{-1}(\sigma)$ and $R^\sigma_i=(\Delta_i+\varrho_\sigma)/2$ are defined for every $\sigma\in\R$.

By \cref{sp-goe-rigidity,sp-raw-gap-resolvent,sp-airy-counts}, the GOE Airy point process satisfies \eqref{oc-count}--\eqref{oc-root} almost surely. Indeed, the points are distinct and $\Xi$ is finite almost surely; \eqref{oc-count} follows from $|\chi_k-t_k|\le C\,t_k^{3/8}$ in the first part of \cref{sp-airy-counts}; \eqref{oc-trace} is the case $k=2$ of \eqref{sp-airy-traces}, since $C_2=1/2$; and \eqref{oc-root} is the pathwise outer-root bound of \cref{sp-outer-airy-saddle}. Every statement of this section and the next that is made under \eqref{oc-count}--\eqref{oc-root} therefore holds almost surely for the GOE Airy point process.

\paragraph{The critical theorem along deterministic sequences.}
We use the results of \cref{sec:crit-process,sec:crit-profile} for deterministic sequences of half-precisions, in the terminology of \cref{sec:cprof-setup}. Let $\mathcal P$ be the class \eqref{eq:cprof-class} of sequences $R=(R_i)_{i\ge1}$ with $0<R_1<R_2\le R_3\le\cdots$ and $\lim_iR_i/i^{2/3}\in(0,\infty)$. Let $\mathcal N$ be an infinite set of integers, and for $N\in\mathcal N$ let $0<r_{1,N}\le\cdots\le r_{N,N}$ satisfy the critical spectral conditions \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0,\delta)$ that do not depend on $N$. Let $R_{i,N}=N^{2/3}r_{i,N}$, and suppose that $(r_{\cdot,N})$ converges to $R\in\mathcal P$ in the sense of \eqref{eq:cprof-conv}, that is,
\begin{equation}\label{eq:outh-critical-hypotheses}
\sum_{i\ge1}\big(R_{i,N}^{-1}\ind_{\{i\le N\}}-R_i^{-1}\big)^2\longrightarrow0,\qquad
\lim_{i\to\infty}i^{-2/3}R_i\in(0,\infty).
\end{equation}
The second condition, an exact Weyl asymptotic for the limiting scaled half-precisions, is part of the hypotheses of \cref{cd-profile,cd-mean}; two-sided bounds $R_i\asymp i^{2/3}$ alone do not suffice. Let $P^{(N)}_t$ be the semigroup generated by $\Delta_{S_N}-\nabla_{S_N}(\sum_ir_{i,N}x_i^2)\cdot\nabla_{S_N}$, let $\pi^{(N)}$ be its invariant law, and let $D^{(N)}(t)=\|\nu_NP^{(N)}_t-\pi^{(N)}\|_\TV$ and $t^{(N)}(\eps)=\inf\{t\ge0:D^{(N)}(t)\le\eps\}$. Then \cref{cd-profile,cd-quantiles} state that, as $N\to\infty$ along $\mathcal N$,
\begin{equation}\label{oc-critical-convergence}
D^{(N)}(N^{2/3}s)\longrightarrow F_R(s),\qquad
N^{-2/3}t^{(N)}(\eps)\longrightarrow F_R^{-1}(\eps),
\end{equation}
locally uniformly in $s\in(0,\infty)$ and in $\eps\in(0,1)$, respectively. Here $F_R$ is the critical mixing profile \eqref{eq:cprof-profile}, which is continuous and strictly decreasing on $(0,\infty)$, with $F_R(0+)=1$ and $F_R(\infty)=0$, and $F_R^{-1}$ is its inverse. We set $F_R(0)=1$.

We also need the mean of the covariance evolution. With $p_{i,N}=2r_{i,N}$, let
\[
H_N=-2\diag(p_{1,N},\dots,p_{N,N})+\frac2N\mathbf 1\mathbf 1^\T,\qquad
h_N(t)=e^{tH_N}\mathbf 1,\qquad
\bar h_N(t)=\frac1N\sum_{i=1}^Nh_{N,i}(t),
\]
be the heat matrix, the heat vector, and its mean, as in \eqref{eq:heat-objects}, and let $\psi_N(s)=N^{1/3}\bar h_N(N^{2/3}s)$. By \cref{cd-mean}, every derivative of $\psi_N$ converges uniformly on compact subsets of $(0,\infty)$ to the corresponding derivative of a positive completely monotone function $\psi_R$, which satisfies
\begin{equation}\label{oc-mean-transform}
\int_0^\infty e^{-ps}\psi_R(s)\,ds=\Big(\frac p4\sum_{i\ge1}\frac1{R_i(R_i+p/4)}\Big)^{-1}\qquad(p>0).
\end{equation}
For $\sigma\in\R$, we write $F_\sigma$ for the critical mixing profile $F_{R^\sigma}$, with limiting scaled half-precisions $R^\sigma=(R^\sigma_i)_{i\ge1}$ computed from $\Xi$ and $(\Delta_i)$. Under \eqref{oc-count}, $R^\sigma$ belongs to $\mathcal P$, with $i^{-2/3}R^\sigma_i\to(3\pi/2)^{2/3}/2$. When $\Xi$ and $(\Delta_i)$ come from the GOE Airy point process, $F_\sigma$ is the critical mixing profile of \cref{thm:intro-critical}.

\paragraph{Finite sequences of precisions.}
Let $0<p_1\le p_2\le\cdots\le p_N$ satisfy the trace condition \eqref{eq:heat-trace}, $\sum_ip_i^{-1}=N$. As in \cref{sec:heat}, we write $d=p_1$, $q_i=1/p_i$, and $\vartheta=N/\sum_iq_i^2$ for the weight of the zero eigenvalue. We let $H$, $h(t)$, $\bar h(t)$, $v_i(t)$, $e_i(t)$, and $\cI_N(t)=\sum_ie_i(t)^2/2$ be the heat matrix, the heat vector and its mean, the variances, the relative errors, and the information of \eqref{eq:heat-objects} and \eqref{eq:heat-errors}. We also write $M=Nd^{3/2}$. The matrix $A=-\diag(p_1,\dots,p_N)$ has Lagrange multiplier $0$ and precisions $p_i$, and we write $P_t=P_t^A$, which is generated by $\Delta_{S_N}-\nabla_{S_N}(\sum_ip_ix_i^2/2)\cdot\nabla_{S_N}$, and $\pi=\pi_A$. By \cref{prop:cond-bingham}, $\pi=\mu_q$ is the Gaussian law with variances $q_i$ conditioned on $S_N$, and $\mu_{v(t)}$ is the Bingham comparison law of $A$. We recall that $\mu_{v(t)}$ need not coincide with the time-$t$ law and that $v_i(t)$ need not equal its second moments; the estimates below compare these objects. We say that $p$ satisfies the precision-spacing bounds with constant $K\ge1$ if
\begin{equation}\label{eq:outh-geometry}
K^{-1}\Big(\frac{i-1}N\Big)^{2/3}\le p_i-p_1\le K\Big(\frac{i-1}N\Big)^{2/3}\qquad(2\le i\le N).
\end{equation}
We use the following four results.
\begin{enumerate}
\item By \cref{mgf-global-bridge}, for all $K\ge1$, $d_0\in(0,1)$, and $C_T>0$, there exist $C_{\mathrm{cp}}\ge1$ and $M_0\ge4$, depending only on $K$, $d_0$, and $C_T$, such that if $p$ satisfies the precision-spacing bounds with constant $K$, $0<d\le d_0$, and $M\ge M_0$, then
\begin{equation}\label{oc-finite-bridge}
\|\nu_NP_t-\mu_{v(t)}\|_\TV\le\min\big\{1,C_{\mathrm{cp}}\,e^{-(d-2/N)t}\big\}\qquad(0\le t\le C_Td^{-1}\log M).
\end{equation}
These are the hypotheses \eqref{eq:hotm-geometry} of that theorem. The estimate holds for every $N$; in particular, it applies when $M$ stays fixed as $N\to\infty$.
\item By \cref{hi3-information-envelopes}, for every $K\ge1$ there exists $C_{\mathrm{re}}$, depending only on $K$, such that if $p$ satisfies the precision-spacing bounds with constant $K$, $d\le1$, and $M\ge1$, which are the hypotheses \eqref{hi3-indexed-geometry}, then
\begin{equation}\label{oc-finite-deficit}
|e_i(d^{-1}+\tau)|\le C_{\mathrm{re}}\frac d{p_i}(1+d\tau)e^{-2d\tau}\qquad(\tau\ge0,\ 1\le i\le N).
\end{equation}
\item By \cref{gp-pinned-lan-quantitative-third}, applied with $v=q$ and $\tilde v=v(t)$, which have the same sum $N$, there exist a universal constant $\eta_{\mathrm{lik}}>0$ and, for every $B<\infty$, a constant $C_B$ with the following property. Let $\eta_q=q_1/(2\sum_iq_i^2)^{1/2}$, which is the quantity $\eta_v$ of \eqref{gp-standardization} for $v=q$, since $q_1=\max_iq_i$. If $\max_i|e_i(t)|\le1/4$, $\eta_q\le\eta_{\mathrm{lik}}$, and $\cI_N(t)\le B$, then
\begin{equation}\label{oc-lan}
\Big|\|\mu_{v(t)}-\pi\|_\TV-\Big(2\Phi\big(\sqrt{\cI_N(t)}/2\big)-1\Big)\Big|\le C_B\Big(\eta_q+\max_i|e_i(t)|\Big).
\end{equation}
\item By \cref{mc-exact-info}, we have $\cI_N(t)=N\bar h''(2t)/(8\bar h(t)^2)$ for $t\ge0$, and there exists a finite positive measure $\rho$ on $[2d,\infty)$ such that
\begin{equation}\label{eq:outh-heat-measure}
\bar h(t)=\vartheta+\int_{[2d,\infty)}e^{-\lambda t}\rho(d\lambda)\qquad(t\ge0).
\end{equation}
\end{enumerate}

\section{Finite approximations of the limiting scaled half-precisions}\label{sec:outh-approx}

Let $\xi>0$. The precisions $N^{-2/3}(\Delta_i+\xi)$, $1\le i\le N$, which correspond to the limiting scaled half-precisions $(\Delta_i+\xi)/2$, do not satisfy the trace condition $\sum_ip_i^{-1}=N$. Indeed, by \eqref{eq:outh-partial-trace} below, $N^{-1}\sum_{i\le N}N^{2/3}(\Delta_i+\xi)^{-1}\to(12/\pi^2)^{1/3}\ne1$. The reason is that the gaps $\Delta_i$ grow like $i^{2/3}$ for every $i$, while the eigenvalues of the GOE follow the semicircle law in the bulk of the spectrum. We keep the first half of these precisions and multiply the second half by a factor that restores the trace exactly. This changes no fixed coordinate. We check that the resulting sequences satisfy both the hypotheses of the critical theorem and the precision-spacing bounds \eqref{eq:outh-geometry}, with a constant that does not depend on the shift $\xi$.

\begin{lemma}[Finite approximations of the limiting scaled half-precisions]\label{oc-approximants}\label{lem:outh-approximants}
Assume \eqref{oc-count}. There exists $K\ge1$, depending only on $(\Delta_i)$, with the following property. For every $\xi>0$, there exists $N_0(\xi)$ such that for every $N\ge N_0(\xi)$, with $n=\lfloor N/2\rfloor$, there exist $\gamma_N\in(1,3]$ and a sequence
\begin{equation}\label{eq:outh-approximants}
p_{i,N}=\begin{cases}N^{-2/3}(\Delta_i+\xi),&1\le i\le n,\\ \gamma_NN^{-2/3}(\Delta_i+\xi),&n<i\le N,\end{cases}
\end{equation}
such that the following hold.
\begin{enumerate}
\item We have $\sum_ip_{i,N}^{-1}=N$ and $0<p_{1,N}<p_{2,N}<\cdots<p_{N,N}$. The smallest precision is $p_{1,N}=\xi N^{-2/3}$, and $M=Np_{1,N}^{3/2}=\xi^{3/2}$.
\item The sequence $(p_{i,N})$ satisfies the precision-spacing bounds \eqref{eq:outh-geometry} with constant $K$, and $\max_ip_{i,N}\le K$. Moreover, $N^{2/3}(p_{i,N}-p_{1,N})=\Delta_i$ for $2\le i\le n$, and $\Delta_i\le N^{2/3}(p_{i,N}-p_{1,N})\le5\Delta_i$ for $n<i\le N$.
\item The half-precisions $r_{i,N}=p_{i,N}/2$ satisfy the critical spectral conditions \eqref{cg-weyl-hypotheses} with constants $(c_0,C_0,\delta)$, where $\delta=\Delta_2/2$ and $c_0,C_0$ depend only on $(\Delta_i)$ and $\xi$. With $R_i=(\Delta_i+\xi)/2$, we have $R=(R_i)\in\mathcal P$ and $i^{-2/3}R_i\to(3\pi/2)^{2/3}/2$, and $(r_{\cdot,N})$ converges to $R$ in the sense of \eqref{eq:outh-critical-hypotheses}.
\item The conclusions \eqref{oc-critical-convergence} and \eqref{oc-mean-transform} hold for these sequences with $R=R^{\mathscr S(\xi)}$, and $F_R=F_{\mathscr S(\xi)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $\xi>0$, and let $c_\Delta,C_\Delta$ be as in \eqref{eq:outh-two-sided}.

\paragraph{Step 1: partial traces.}
For $0<a\le1$, let $\Sigma_N(a)=N^{-1/3}\sum_{1\le i\le aN}(\Delta_i+\xi)^{-1}$. We claim that
\begin{equation}\label{eq:outh-partial-trace}
\Sigma_N(a)\longrightarrow\Big(\frac{12a}{\pi^2}\Big)^{1/3}\qquad(N\to\infty).
\end{equation}
Fix $\eps\in(0,1)$. By \eqref{oc-count}, there exists $J$ such that $(1-\eps)t_i\le\Delta_i+\xi\le(1+\eps)t_i$ for $i>J$. The terms with $i\le J$ contribute at most $JN^{-1/3}/\xi$ to $\Sigma_N(a)$. The function $i\mapsto i^{-2/3}$ is decreasing, and comparison with an integral gives $\sum_{i\le aN}i^{-2/3}=3(aN)^{1/3}+O(1)$, so
\[
N^{-1/3}\sum_{J<i\le aN}\frac1{t_i}\longrightarrow\Big(\frac{3\pi}2\Big)^{-2/3}3a^{1/3}=\Big(\frac{12a}{\pi^2}\Big)^{1/3}.
\]
Combining these facts, we find that the limit points of $\Sigma_N(a)$ lie between $(1+\eps)^{-1}(12a/\pi^2)^{1/3}$ and $(1-\eps)^{-1}(12a/\pi^2)^{1/3}$, and $\eps$ is arbitrary. This proves \eqref{eq:outh-partial-trace}.

Let $\Sigma^-_N=\Sigma_N(1/2)$, the sum over $i\le n$, and $\Sigma^+_N=\Sigma_N(1)-\Sigma_N(1/2)$, the sum over $n<i\le N$. Then \eqref{eq:outh-partial-trace} implies that
\[
\Sigma^-_N\longrightarrow\Big(\frac6{\pi^2}\Big)^{1/3}<1,\qquad
\Sigma^-_N+\Sigma^+_N\longrightarrow\Big(\frac{12}{\pi^2}\Big)^{1/3}>1,
\]
where we used $6<\pi^2<12$. Let $\gamma_N=\Sigma^+_N/(1-\Sigma^-_N)$, which is defined once $\Sigma^-_N<1$. Then $\gamma_N$ converges to
\[
\gamma_*=\frac{(12/\pi^2)^{1/3}-(6/\pi^2)^{1/3}}{1-(6/\pi^2)^{1/3}}\approx1.440,
\]
and $\gamma_*>1$ because $(12/\pi^2)^{1/3}>1$. We choose $N_0(\xi)$ such that for $N\ge N_0(\xi)$ we have $1<\gamma_N\le3$, $n\ge3$, $\Delta_n\ge\xi$, and $\xi N^{-2/3}\le1$. This is possible since $\Delta_n\to\infty$.

\paragraph{Step 2: the trace and the order.}
Let $N\ge N_0(\xi)$ and define $p_{i,N}$ by \eqref{eq:outh-approximants}. By the definitions of $\Sigma^\pm_N$ and $\gamma_N$,
\[
\sum_{i=1}^Np_{i,N}^{-1}=N\Big(\Sigma^-_N+\frac{\Sigma^+_N}{\gamma_N}\Big)=N .
\]
The sequence is strictly increasing on $\{1,\dots,n\}$ and on $\{n+1,\dots,N\}$ because $(\Delta_i)$ is, and $p_{n+1,N}=\gamma_NN^{-2/3}(\Delta_{n+1}+\xi)>p_{n,N}$ because $\gamma_N>1$. This proves the first part.

\paragraph{Step 3: the precision-spacing bounds.}
For $2\le i\le n$, we have $N^{2/3}(p_{i,N}-p_{1,N})=\Delta_i$. For $n<i\le N$, we have
\[
N^{2/3}(p_{i,N}-p_{1,N})=\gamma_N\Delta_i+(\gamma_N-1)\xi\in\big[\Delta_i,(2\gamma_N-1)\Delta_i\big]\subset[\Delta_i,5\Delta_i],
\]
where we used $\gamma_N>1$, $\xi\le\Delta_n\le\Delta_i$, and $\gamma_N\le3$. Together with \eqref{eq:outh-two-sided}, this gives
\[
c_\Delta\Big(\frac{i-1}N\Big)^{2/3}\le p_{i,N}-p_{1,N}\le5C_\Delta\Big(\frac{i-1}N\Big)^{2/3}\qquad(2\le i\le N),
\]
and $\max_ip_{i,N}=p_{N,N}\le\xi N^{-2/3}+5C_\Delta\le1+5C_\Delta$. This shows that \eqref{eq:outh-geometry} and the bound $\max_ip_{i,N}\le K$ hold with $K=\max(c_\Delta^{-1},1+5C_\Delta)$, which depends only on $(\Delta_i)$. This proves the second part.

\paragraph{Step 4: the critical conditions.}
Let $r_{i,N}=p_{i,N}/2$. Then $\sum_i(2r_{i,N})^{-1}=N$, and $r_{2,N}-r_{1,N}=\Delta_2/(2N^{2/3})$ because $2\le n$. For $i=1$, we have $r_{1,N}=(\xi/2)(1/N)^{2/3}$. For $i\ge2$, we have $(i-1)^{2/3}\ge2^{-2/3}i^{2/3}$, and Step 3 gives
\[
\frac{c_\Delta}{2^{5/3}}\Big(\frac iN\Big)^{2/3}\le\frac{p_{i,N}-p_{1,N}}2\le r_{i,N}\le\frac{\xi N^{-2/3}+5C_\Delta((i-1)/N)^{2/3}}2\le\frac{\xi+5C_\Delta}2\Big(\frac iN\Big)^{2/3}.
\]
These bounds show that \eqref{cg-weyl-hypotheses} holds with $c_0=\min(\xi/2,2^{-5/3}c_\Delta)$, $C_0=(\xi+5C_\Delta)/2$, and $\delta=\Delta_2/2$.

Let $R_{i,N}=N^{2/3}r_{i,N}$ and $R_i=(\Delta_i+\xi)/2$. Then $R_{i,N}=R_i$ for $i\le n$, and $R_{i,N}=\gamma_NR_i>R_i$ for $n<i\le N$. It follows that $0\le R_i^{-1}-R_{i,N}^{-1}\ind_{\{i\le N\}}\le R_i^{-1}$ for every $i>n$. Since this difference vanishes for $i\le n$, we have
\[
\sum_{i\ge1}\big(R_{i,N}^{-1}\ind_{\{i\le N\}}-R_i^{-1}\big)^2\le\sum_{i>n}R_i^{-2}\le4\sum_{i>n}\Delta_i^{-2}\longrightarrow0 .
\]
Finally, $i^{-2/3}R_i=i^{-2/3}(\Delta_i+\xi)/2\to(3\pi/2)^{2/3}/2$ by \eqref{oc-count}, and $0<R_1<R_2\le R_3\le\cdots$, so that $R\in\mathcal P$. This proves the third part. Since $\varrho_{\mathscr S(\xi)}=\xi$, the limiting scaled half-precisions are $R=R^{\mathscr S(\xi)}$, and the fourth part follows from \eqref{oc-critical-convergence} and \eqref{oc-mean-transform}.
\end{proof}

The constant $K$ in the precision-spacing bounds does not depend on $\xi$, while $N_0(\xi)$ and the constants $c_0,C_0$ of the critical conditions do. Only $K$ enters the estimates \eqref{oc-finite-bridge} and \eqref{oc-finite-deficit}, and only the limit $N\to\infty$ at fixed $\xi$ uses the critical conditions.

\section{The information of the limiting covariance evolution}\label{sec:outh-info}

For $\alpha>0$, let $p_{i,N}$ be the sequences of \cref{oc-approximants} with $\xi=\alpha^2$, so that $d_N=p_{1,N}=\alpha^2N^{-2/3}$ and $M=\alpha^3$. Let $\bar h_N$, $\psi_N$, and $\cI_N$ be the quantities of \cref{sec:outh-inputs} for $p_{i,N}$, let $R_i=(\Delta_i+\alpha^2)/2$, and write $\psi=\psi_R$ for the limit in \eqref{oc-mean-transform}. We measure time in units of $1/d_N$: the time $N^{2/3}s$ corresponds to $w=\alpha^2s=d_NN^{2/3}s$. Accordingly, we define for $w>0$
\begin{equation}\label{eq:outh-scaled}
f_\alpha(w)=\frac1\alpha\,\psi\Big(\frac w{\alpha^2}\Big),\qquad
\omega_\alpha=\Big(\alpha\sum_{i\ge1}\frac1{(\Delta_i+\alpha^2)^2}\Big)^{-1},\qquad
j_\alpha(w)=f_\alpha(w)-\omega_\alpha .
\end{equation}
By \eqref{oc-positive-transient} below, for each fixed $\alpha>0$ and $w_0>0$, we have $0\le j_\alpha(w)\le e^{-2(w-w_0)}j_\alpha(w_0)$ for $w\ge w_0$, and hence $f_\alpha(w)\to\omega_\alpha$ as $w\to\infty$. \Cref{oc-derivative-heat} below gives a relative asymptotic for $j_\alpha(w)$ in the joint regime $\alpha\to\infty$, $w\to\infty$, $w=o(\alpha^2)$. Note that \eqref{oc-trace} implies that $\omega_\alpha\to2$ as $\alpha\to\infty$.

\begin{lemma}[The limiting information]\label{oc-information-limit}
Assume \eqref{oc-count}, and fix $\alpha>0$.
\begin{enumerate}
\item For every $s>0$, as $N\to\infty$,
\begin{equation}\label{oc-information-formula}
\cI_N(N^{2/3}s)\longrightarrow\cI_\alpha(s)=\frac{\psi''(2s)}{8\psi(s)^2}=\frac{\alpha^3j_\alpha''(2\alpha^2s)}{8f_\alpha(\alpha^2s)^2}.
\end{equation}
\item For every $z>0$,
\begin{equation}\label{oc-scaled-transform}
\int_0^\infty e^{-zw}f_\alpha(w)\,dw=\frac\alpha{2\big[\mathscr S(\alpha^2)-\mathscr S\big(\alpha^2(1+z/2)\big)\big]}.
\end{equation}
\item There exists a positive Borel measure $\mathfrak n_\alpha$ on $[0,\infty)$ such that $\int(3+2x)^{-1}\mathfrak n_\alpha(dx)<\infty$ and
\begin{equation}\label{oc-positive-transient}
j_\alpha(w)=e^{-2w}\int_{[0,\infty)}e^{-2wx}\,\mathfrak n_\alpha(dx)\qquad(w>0).
\end{equation}
\item For every real $z>-2$ with $z\ne0$,
\begin{equation}\label{oc-real-transient-resolvent}
\int_{[0,\infty)}\frac{\mathfrak n_\alpha(dx)}{z+2+2x}=\frac\alpha{2\big[\mathscr S(\alpha^2)-\mathscr S\big(\alpha^2(1+z/2)\big)\big]}-\frac{\omega_\alpha}z .
\end{equation}
The right side extends continuously to $z=0$, and the identity holds there as well.
\end{enumerate}
\end{lemma}

The measure $\mathfrak n_\alpha$ need not have finite total mass. The point of \eqref{oc-real-transient-resolvent} is that it holds for negative $z$, where the Laplace transform of $f_\alpha$ itself diverges because $f_\alpha$ tends to $\omega_\alpha>0$. In \cref{oc-derivative-heat} below, we use it at $z$ close to $-2$, and this is how the decay rate $e^{-2w}$ enters.

\begin{proof}
The first part follows from the formula for the information and \cref{cd-mean}, and the second is a computation with \eqref{oc-mean-transform}. In the third part, the fact that $\mathfrak n_\alpha$ lives on $[0,\infty)$ comes from the lower bound $2d_N$ on the nonzero frequencies of the covariance evolution at finite $N$. The fourth part follows from the second and the third by analytic continuation.

\paragraph{Step 1: the information.}
Recall from \cref{mc-exact-info} that $\cI_N(t)=N\bar h_N''(2t)/(8\bar h_N(t)^2)$. Using $\psi_N''(s)=N^{1/3}N^{4/3}\bar h_N''(N^{2/3}s)$, we find
\[
\cI_N(N^{2/3}s)=\frac{N\cdot N^{-5/3}\psi_N''(2s)}{8N^{-2/3}\psi_N(s)^2}=\frac{\psi_N''(2s)}{8\psi_N(s)^2}.
\]
The sequences of \cref{oc-approximants} satisfy the hypotheses of \cref{cd-mean}, which gives the convergence of $\psi_N$ and $\psi_N''$; moreover $\psi>0$. This gives the first expression in \eqref{oc-information-formula}. The second follows from $\psi(s)=\alpha f_\alpha(\alpha^2s)$, $\psi''(2s)=\alpha^5f_\alpha''(2\alpha^2s)$, and $f_\alpha''=j_\alpha''$.

\paragraph{Step 2: the Laplace transform.}
For $R_i=(\Delta_i+\alpha^2)/2$ and $p>0$, we have
\[
\frac p4\cdot\frac1{R_i(R_i+p/4)}=\frac{p}{(\Delta_i+\alpha^2)(\Delta_i+\alpha^2+p/2)}=2\Big(\frac1{\Delta_i+\alpha^2}-\frac1{\Delta_i+\alpha^2+p/2}\Big).
\]
Summing over $i$ and using \eqref{eq:outh-derivative}, we find that the right side of \eqref{oc-mean-transform} equals $(2[\mathscr S(\alpha^2)-\mathscr S(\alpha^2+p/2)])^{-1}$. The substitution $w=\alpha^2s$ gives $\int_0^\infty e^{-zw}f_\alpha(w)\,dw=\alpha\int_0^\infty e^{-z\alpha^2s}\psi(s)\,ds$, and taking $p=\alpha^2z$ proves \eqref{oc-scaled-transform}.

\paragraph{Step 3: the positive measure.}
Let $N\ge N_0(\alpha^2)$, and let $\vartheta_N$ and $\rho_N$ be the weight of the zero eigenvalue and the measure in \eqref{eq:outh-heat-measure} for the sequence $p_{i,N}$; the measure is supported on $[2d_N,\infty)$. Let $\mathfrak n_{\alpha,N}$ be the image of $\alpha^{-1}N^{1/3}\rho_N$ under the map $\lambda\mapsto\lambda/(2d_N)-1$, which maps $[2d_N,\infty)$ to $[0,\infty)$, and define
\[
f_{\alpha,N}(w)=\frac1\alpha\psi_N\Big(\frac w{\alpha^2}\Big),\qquad
\omega_{\alpha,N}=\frac{N^{1/3}\vartheta_N}\alpha,\qquad
j_{\alpha,N}=f_{\alpha,N}-\omega_{\alpha,N}.
\]
Inserting $N^{2/3}w/\alpha^2=w/d_N$ into \eqref{eq:outh-heat-measure}, we have
\begin{equation}\label{eq:outh-finite-transient}
j_{\alpha,N}(w)=\int_{[0,\infty)}e^{-(2+2x)w}\,\mathfrak n_{\alpha,N}(dx)\qquad(w\ge0).
\end{equation}
With $P_{i,N}=N^{2/3}p_{i,N}=2R_{i,N}$ and $q_i=p_{i,N}^{-1}$, we have $\sum_iq_i^2=N^{4/3}\sum_iP_{i,N}^{-2}$, and therefore $\omega_{\alpha,N}=(\alpha\sum_iP_{i,N}^{-2})^{-1}$. By the $\ell^2$ convergence in the third part of \cref{oc-approximants}, we have $\sum_iP_{i,N}^{-2}\to\sum_i(\Delta_i+\alpha^2)^{-2}$ and $\omega_{\alpha,N}\to\omega_\alpha$. Also $f_{\alpha,N}(w)\to f_\alpha(w)$ for every $w>0$, by \cref{cd-mean}. We conclude that $j_{\alpha,N}(w)\to j_\alpha(w)$ for every $w>0$. Note that $j_\alpha$ is continuous on $(0,\infty)$, since $\psi$ is.

Fix $\tau>0$, and let $m_N(dx)=e^{-(2+2x)\tau}\mathfrak n_{\alpha,N}(dx)$, a finite measure on $[0,\infty)$. Using \eqref{eq:outh-finite-transient}, we find that for every $t\ge0$,
\begin{equation}\label{eq:outh-laplace-finite}
\int e^{-(2+2x)t}\,m_N(dx)=j_{\alpha,N}(\tau+t)\longrightarrow j_\alpha(\tau+t).
\end{equation}
Taking $t=0$, we see that the total masses $m_N([0,\infty))=j_{\alpha,N}(\tau)$ are bounded. The family $(m_N)$ is also tight. Indeed, for $L>0$ and $t>0$, we have $1-e^{-(2+2x)t}\ge1-e^{-2Lt}$ for $x\ge L$, so
\[
(1-e^{-2Lt})\,m_N([L,\infty))\le\int\big(1-e^{-(2+2x)t}\big)m_N(dx)=j_{\alpha,N}(\tau)-j_{\alpha,N}(\tau+t).
\]
Letting $N\to\infty$, then $L\to\infty$, and then $t\downarrow0$, and using the continuity of $j_\alpha$ at $\tau$, we find that $\lim_{L\to\infty}\limsup_Nm_N([L,\infty))=0$. Let $b_\tau=j_\alpha(\tau)$, the limit of the total masses. If $b_\tau=0$, then $m_N$ converges weakly to the zero measure. If $b_\tau>0$, then for all large $N$ the probability measures $m_N/m_N([0,\infty))$ are tight, and by Prokhorov's theorem \cite[Theorem~5.1]{Billingsley1999} a subsequence of them converges weakly to a probability measure; multiplying it by $b_\tau$, we find that a subsequence of $(m_N)$ converges weakly to a finite measure $m^{(\tau)}$ on $[0,\infty)$ of mass $b_\tau$.
The function $x\mapsto e^{-(2+2x)t}$ is bounded and continuous, and \eqref{eq:outh-laplace-finite} implies that $\int e^{-(2+2x)t}m^{(\tau)}(dx)=j_\alpha(\tau+t)$ for every $t\ge0$. This determines $m^{(\tau)}$. Indeed, the value at $t=0$ is its total mass. If the mass is positive, we divide by it and cancel the factor $e^{-2t}$; the image of the resulting probability measure under $x\mapsto2x$ has the Laplace transform $t\mapsto e^{2t}j_\alpha(\tau+t)/j_\alpha(\tau)$, and a probability measure on $[0,\infty)$ is determined by its Laplace transform \cite[Section~XIII.1, Theorem~1]{Feller1971}. The case of zero mass is immediate.
For $\tau<\tau'$, the measures $e^{-(2+2x)(\tau'-\tau)}m^{(\tau)}(dx)$ and $m^{(\tau')}$ have the same Laplace transform $t\mapsto j_\alpha(\tau'+t)$, and they are equal by the same argument. We define $\mathfrak n_\alpha(dx)=e^{(2+2x)\tau}m^{(\tau)}(dx)$, which does not depend on $\tau$. For $w>0$ and $\tau<w$, we have
\[
\int e^{-(2+2x)w}\,\mathfrak n_\alpha(dx)=\int e^{-(2+2x)(w-\tau)}\,m^{(\tau)}(dx)=j_\alpha(w),
\]
which is \eqref{oc-positive-transient}. Note that $j_\alpha\ge0$. Using Tonelli's theorem and \eqref{oc-scaled-transform} with $z=1$, we find
\[
\int\frac{\mathfrak n_\alpha(dx)}{3+2x}=\int_0^\infty e^{-w}j_\alpha(w)\,dw\le\int_0^\infty e^{-w}f_\alpha(w)\,dw<\infty .
\]

\paragraph{Step 4: real resolvents.}
Let $G(z)=\int(z+2+2x)^{-1}\mathfrak n_\alpha(dx)$ for $z\in\mathbb C\setminus(-\infty,-2]$. For $z$ in a compact subset $\mathcal K$ of this domain, there exists $c_{\mathcal K}>0$ with $|z+2+2x|\ge c_{\mathcal K}(3+2x)$ for all $x\ge0$, since the ratio $|z+2+2x|/(3+2x)$ is positive and continuous in $(z,x)\in\mathcal K\times[0,\infty]$, with value $1$ at $x=\infty$. By Step 3 and dominated convergence, $G$ is holomorphic on $\mathbb C\setminus(-\infty,-2]$. For real $z>0$, Tonelli's theorem, \eqref{oc-positive-transient}, and \eqref{oc-scaled-transform} give
\[
G(z)=\int_0^\infty e^{-zw}j_\alpha(w)\,dw=\frac\alpha{2\mathcal D(z)}-\frac{\omega_\alpha}z,\qquad
\mathcal D(z)=\mathscr S(\alpha^2)-\mathscr S\big(\alpha^2(1+z/2)\big).
\]
The function $\mathscr S$ extends holomorphically to $\mathbb C\setminus(-\infty,0]$, since the difference series in \eqref{eq:outh-saddle} converges uniformly on compact subsets there by \eqref{eq:outh-two-sided}. Then $\mathcal D$ is holomorphic on $\mathbb C\setminus(-\infty,-2]$. On the real interval $(-2,\infty)$, $\mathcal D$ vanishes only at $z=0$, because $\mathscr S$ is strictly decreasing on $(0,\infty)$, and this zero is simple, with
\[
\mathcal D'(0)=-\frac{\alpha^2}2\mathscr S'(\alpha^2)=\frac{\alpha^2}2\sum_{i\ge1}\frac1{(\Delta_i+\alpha^2)^2}=\frac\alpha{2\omega_\alpha}>0 .
\]
It follows that $\alpha/(2\mathcal D(z))$ has a simple pole at $0$ with residue $\alpha/(2\mathcal D'(0))=\omega_\alpha$, and the right side of \eqref{oc-real-transient-resolvent} has a removable singularity at $0$. Each $z_0\in(-2,\infty)$ is the center of an open disc in $\mathbb C\setminus(-\infty,-2]$ on which this right side is holomorphic, and the union $\Omega$ of these discs is a connected open set containing $(-2,\infty)$. Both sides of \eqref{oc-real-transient-resolvent} are holomorphic on $\Omega$ and agree on $(0,\infty)$, so they agree on $\Omega$ by the identity theorem. This proves \eqref{oc-real-transient-resolvent}, including the value at $z=0$.
\end{proof}

The next lemma computes the decay of $j_\alpha$ and of its second derivative in the regime where $w\to\infty$ but $w/\alpha^2\to0$, which contains the times relevant for the profile. Its proof reads the asymptotics off the real squared resolvents of the measures $\mathfrak n_\alpha$, using \cref{pr-real-measure-transfer}, without differentiating an asymptotic formula.

\begin{lemma}[Decay of the transient part]\label{oc-derivative-heat}
Assume \eqref{oc-count} and \eqref{oc-trace}. Let $\alpha_n\to\infty$ and $w_n\to\infty$ with $w_n/\alpha_n^2\to0$. Then
\begin{align}
j_{\alpha_n}(w_n)&=\big(1+o(1)\big)\frac{e^{-2w_n}w_n^{-3/2}}{4\sqrt{2\pi}},\label{oc-j}\\
j_{\alpha_n}''(2w_n)&=\big(1+o(1)\big)\frac{e^{-4w_n}w_n^{-3/2}}{4\sqrt\pi}.\label{oc-j-second}
\end{align}
Moreover, for every compact $K\subset\R$, these relations hold uniformly in $u\in K$ for $w=w_\alpha^*+u$ as $\alpha\to\infty$, where
\begin{equation}\label{eq:outh-scaled-center}
w_\alpha^*=\frac14\Big(\log\alpha^3-\frac32\log\log\alpha^3-\log(16\sqrt\pi)\Big).
\end{equation}
\end{lemma}

\begin{proof}
We abbreviate $\alpha=\alpha_n$ and $w=w_n$. Let $\nu_n$ be $w^{3/2}$ times the image of $\mathfrak n_\alpha$ under $x\mapsto wx$, a positive measure on $[0,\infty)$. For $s>0$, let $z=-2+2s/w>-2$. Using $z+2+2x=2(s+wx)/w$ and differentiating \eqref{oc-real-transient-resolvent} in $z$, we obtain
\begin{equation}\label{eq:outh-squared-transform}
\int\frac{\nu_n(dy)}{(s+y)^2}=\frac4{\sqrt w}\int\frac{\mathfrak n_\alpha(dx)}{(z+2+2x)^2}=-\frac{\alpha^3\mathscr S'(es)}{\sqrt w\,[\mathscr S(\alpha^2)-\mathscr S(es)]^2}-\frac{4\omega_\alpha}{\sqrt w\,z^2},
\end{equation}
where $e=\alpha^2/w$, so that $\alpha^2(1+z/2)=es$. Here the left side of \eqref{oc-real-transient-resolvent} is differentiated under the integral, which is justified because it is holomorphic, and the second term on the right requires $z\ne0$, that is, $w\ne s$. We note that the left side of \eqref{eq:outh-squared-transform} is finite.

We now let $n\to\infty$ at fixed $s>0$. Then $e\to\infty$, and $z\to-2$. Using \eqref{eq:outh-derivative} and \eqref{oc-trace}, we find $-\mathscr S'(x)=(1+o(1))/(2\sqrt x)$ as $x\to\infty$. Then $-\mathscr S'(es)=(1+o(1))/(2\sqrt{es})$, and integrating $\mathscr S'$ over $[es,\alpha^2]$, we find
\[
\mathscr S(\alpha^2)-\mathscr S(es)=-\big(1+o(1)\big)\big(\alpha-\sqrt{es}\big)=-\big(1+o(1)\big)\alpha,
\]
where we used $\sqrt{es}/\alpha=\sqrt{s/w}\to0$. Also $\omega_\alpha\to2$ and $z^2\to4$. Inserting these into \eqref{eq:outh-squared-transform}, we find
\[
\int\frac{\nu_n(dy)}{(s+y)^2}=\big(1+o(1)\big)\frac{\alpha^3}{2\sqrt{es}\sqrt w\,\alpha^2}+O(w^{-1/2})\longrightarrow\frac1{2\sqrt s},
\]
since $\sqrt{es}\sqrt w=\alpha\sqrt s$. Let $\mu(dy)=\pi^{-1}\sqrt y\,dy$ on $[0,\infty)$. The substitution $y=sr^2$ gives
\[
\int_0^\infty\frac{\sqrt y\,dy}{\pi(s+y)^2}=\frac2{\pi\sqrt s}\int_0^\infty\frac{r^2\,dr}{(1+r^2)^2}=\frac2{\pi\sqrt s}\cdot\frac\pi4=\frac1{2\sqrt s}.
\]
We have shown that the squared Stieltjes transforms of $\nu_n$ converge to that of $\mu$ at every $s>0$; these are the hypotheses of \cref{pr-real-measure-transfer} for $\nu_n$ and $\mu$.

Using \eqref{oc-positive-transient}, differentiation under the integral, and the substitution $y=wx$, we have
\[
j_\alpha(w)=e^{-2w}w^{-3/2}\int e^{-2y}\,\nu_n(dy),\qquad
j_\alpha''(2w)=4e^{-4w}w^{-3/2}\int\Big(1+\frac yw\Big)^2e^{-4y}\,\nu_n(dy).
\]
The differentiation is justified for $w>0$ because $(2+2x)^2e^{-(2+2x)v}\le C_ve^{-(2+2x)v/2}$ and $\int e^{-(2+2x)v/2}\mathfrak n_\alpha(dx)=j_\alpha(v/2)<\infty$. The tests $\varphi(y)=e^{-2y}$, $\varphi(y)=e^{-4y}$, and $\varphi_n(y)=(1+y/w_n)^2e^{-4y}$ are continuous, $\varphi_n\to e^{-4y}$ uniformly on compact intervals, and $(1+y)^2|\varphi_n(y)|\le(1+y)^4e^{-4y}$ once $w_n\ge1$, which tends to zero as $y\to\infty$. By \cref{pr-real-measure-transfer}, we obtain
\begin{equation*}
\begin{aligned}
\int e^{-2y}\,\nu_n(dy)&\longrightarrow\frac1\pi\int_0^\infty\sqrt y\,e^{-2y}\,dy=\frac1{4\sqrt{2\pi}},\\
\int\varphi_n\,d\nu_n&\longrightarrow\frac1\pi\int_0^\infty\sqrt y\,e^{-4y}\,dy=\frac1{16\sqrt\pi},
\end{aligned}
\end{equation*}
where we used $\int_0^\infty\sqrt y\,e^{-ay}\,dy=\sqrt\pi\,a^{-3/2}/2$. This proves \eqref{oc-j} and \eqref{oc-j-second}.

For the last claim, $w=w^*_\alpha+u$ satisfies $w\to\infty$ and $w/\alpha^2\to0$ uniformly in $u\in K$. If the relations were not uniform in $u\in K$, there would exist $\eps>0$, $\alpha_n\to\infty$, and $u_n\in K$ such that one of the relative errors at $w_n=w^*_{\alpha_n}+u_n$ is at least $\eps$ for every $n$. This contradicts the first part applied to the sequences $\alpha_n$ and $w_n$.
\end{proof}

\section{The profile}\label{sec:outh-profile}

We now prove the hot half of \cref{thm:intro-outer}. Recall \eqref{eq:outh-center} and \eqref{eq:outh-scaled-center}. The function $\Psi$ and its inverse $u_\eps=\Psi^{-1}(\eps)$ are those of \eqref{hp-universal-profile}.

\begin{theorem}[The critical profile far above the critical temperature]\label{oc-full-hot}
Assume \eqref{oc-count}--\eqref{oc-root}; in particular, the following holds almost surely for the GOE Airy point process. For every compact $K\subset\R$,
\begin{equation}\label{oc-full-alpha}
\sup_{u\in K}\Big|F_{\mathscr S(\alpha^2)}\Big(\frac{w^*_\alpha+u}{\alpha^2}\Big)-\Psi(u)\Big|\longrightarrow0\qquad(\alpha\to\infty)
\end{equation}
and
\begin{equation}\label{oc-full-S}
\sup_{u\in K}\Big|F_{-S}\Big(\tau^{\mathrm h}_S+\frac u{S^2}\Big)-\Psi(u)\Big|\longrightarrow0\qquad(S\to\infty).
\end{equation}
For every compact $J\subset(0,1)$,
\begin{equation}\label{oc-full-quantile}
\sup_{\eps\in J}\Big|S^2\big(F_{-S}^{-1}(\eps)-\tau^{\mathrm h}_S\big)-u_\eps\Big|\longrightarrow0\qquad(S\to\infty).
\end{equation}
Moreover, $S^2F_{-S}^{-1}(\eps)/\log S\to3/4$ for every $\eps\in(0,1)$.
\end{theorem}

In this section and the next, a supremum of nonnegative errors over the empty set is defined to be zero. In \eqref{oc-full-alpha} and \eqref{oc-full-S}, the parameters $\alpha$ and $S$ are large enough that $\log\log\alpha^3$ and $\log\log S^3$ are defined and all the times are positive.

\begin{proof}
The assertions for empty $K$ or $J$ are immediate under this convention, so we consider nonempty compact sets. The proof has four steps: the asymptotics of the limiting information, the comparison at fixed $\alpha$ and finite $N$, the limit $N\to\infty$ followed by $\alpha\to\infty$, and the change of parameter from $\alpha$ to $S$.

\paragraph{Step 1: the limiting information at the center.}
Let $w=w^*_\alpha+u$ and $s=w/\alpha^2$, and write $\ell=\log\alpha^3$. \Cref{oc-derivative-heat} implies that $j_\alpha(w)\to0$, and since $\omega_\alpha\to2$, we have $f_\alpha(w)\to2$. Inserting this and \eqref{oc-j-second} into \eqref{oc-information-formula}, we obtain
\[
\cI_\alpha(s)=\big(1+o(1)\big)\frac{\alpha^3}{8\cdot4\cdot4\sqrt\pi}\,w^{-3/2}e^{-4w}=\big(1+o(1)\big)\frac{\alpha^3}{128\sqrt\pi}\,w^{-3/2}e^{-4w}.
\]
We have $e^{-4w}=16\sqrt\pi\,\ell^{3/2}\alpha^{-3}e^{-4u}$ and $w^{-3/2}=(1+o(1))8\ell^{-3/2}$ by \eqref{eq:outh-scaled-center}. Hence
\begin{equation}\label{eq:outh-info-limit}
\cI_\alpha\Big(\frac{w^*_\alpha+u}{\alpha^2}\Big)\longrightarrow e^{-4u}\qquad(\alpha\to\infty),
\end{equation}
uniformly in $u\in K$, by the uniformity in \cref{oc-derivative-heat}.

\paragraph{Step 2: the comparison at finite $N$.}
The constants are chosen in the order of \cref{t:outh-choices}. Let $K_{\mathrm{sh}}$ be the constant $K$ of \cref{oc-approximants} in the precision-spacing bounds, which depends only on $(\Delta_i)$. Let $C_{\mathrm{cp}}$ and $M_0$ be the constants of \eqref{oc-finite-bridge} for the constant $K_{\mathrm{sh}}$, $d_0=1/2$, and $C_T=1$, and let $C_{\mathrm{re}}$ be the constant of \eqref{oc-finite-deficit} for $K_{\mathrm{sh}}$. Let $B=1+2\max_{u\in K}e^{-4u}$, and let $C_B$ and $\eta_{\mathrm{lik}}$ be the constants of \eqref{oc-lan}. By \eqref{oc-trace},
\begin{equation}\label{eq:outh-radial-limit}
\frac{\alpha^{-2}}{\big(2\sum_{i\ge1}(\Delta_i+\alpha^2)^{-2}\big)^{1/2}}=\big(1+o(1)\big)\alpha^{-3/2}\qquad(\alpha\to\infty).
\end{equation}
Using \eqref{eq:outh-info-limit} and \eqref{eq:outh-radial-limit}, we choose $\alpha_0\ge1$ such that for all $\alpha\ge\alpha_0$ and $u\in K$, with $w=w^*_\alpha+u$:
\begin{equation}\label{eq:outh-alpha-choice}
\begin{gathered}
\alpha^3\ge M_0,\qquad 1\le w\le\log\alpha^3,\qquad C_{\mathrm{re}}e^2we^{-2w}\le\frac14,\qquad
\cI_\alpha\Big(\frac w{\alpha^2}\Big)\le\frac B2,\\
\frac{\alpha^{-2}}{\big(2\sum_{i\ge1}(\Delta_i+\alpha^2)^{-2}\big)^{1/2}}\le\min\Big(\frac{\eta_{\mathrm{lik}}}2,\frac2{\alpha^{3/2}}\Big).
\end{gathered}
\end{equation}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Order & Choice & Depends on\\
\midrule
1 & $\Xi$, $(\Delta_i)$ satisfying \eqref{oc-count}--\eqref{oc-root}; constant $K_{\mathrm{sh}}$ in \eqref{eq:outh-geometry} & ---\\
2 & $d_0=1/2$, $C_T=1$; constants $C_{\mathrm{cp}}$, $M_0$ in \eqref{oc-finite-bridge} & $K_{\mathrm{sh}}$\\
3 & constant $C_{\mathrm{re}}$ in \eqref{oc-finite-deficit} & $K_{\mathrm{sh}}$\\
4 & compact $K$; $B$; constants $C_B$, $\eta_{\mathrm{lik}}$ in \eqref{oc-lan} & $K$\\
5 & $\alpha\ge\alpha_0$ satisfying \eqref{eq:outh-alpha-choice} & all of the above\\
6 & $u\in K$, and then $N\to\infty$ & $\alpha$\\
7 & $\alpha\to\infty$, and then $S\to\infty$ through $\alpha^2=\varrho_{-S}$ & ---\\
\bottomrule
\end{tabular}
\caption{The order of choices in the proof of \cref{oc-full-hot}. No constant in rows 1--5 depends on $N$, and the constants in rows 1--4 do not depend on $\alpha$.}\label{t:outh-choices}
\end{table}

Fix $\alpha\ge\alpha_0$ and $u\in K$, let $w=w^*_\alpha+u$ and $s=w/\alpha^2$, and let $p_{i,N}$ be the sequences of \cref{oc-approximants} with $\xi=\alpha^2$, for $N\ge N_0(\alpha^2)$ so large that $d_N=\alpha^2N^{-2/3}\le1/2$. Let $t=N^{2/3}s=w/d_N$. We bound the three errors in turn.

First, $p_{i,N}$ satisfies the precision-spacing bounds with constant $K_{\mathrm{sh}}$, $d_N\le1/2$, and $M=\alpha^3\ge M_0$. Since $w\le\log\alpha^3$, we have $t\le d_N^{-1}\log M$, and \eqref{oc-finite-bridge} implies that
\[
\|\nu_NP^{(N)}_t-\mu_{v(t)}\|_\TV\le C_{\mathrm{cp}}e^{-(d_N-2/N)t}=C_{\mathrm{cp}}e^{-w}e^{2sN^{-1/3}}.
\]
Second, since $w\ge1$, we may write $t=d_N^{-1}+\tau$ with $d_N\tau=w-1\ge0$. Since $d_N\le p_{i,N}$, \eqref{oc-finite-deficit} gives
\[
\max_i|e_i(t)|\le C_{\mathrm{re}}\,w\,e^{-2(w-1)}=C_{\mathrm{re}}e^2we^{-2w}\le\frac14 .
\]
Third, with $q_i=p_{i,N}^{-1}$ and $P_{i,N}=N^{2/3}p_{i,N}$, we have
\[
\eta_q=\frac{q_1}{(2\sum_iq_i^2)^{1/2}}=\frac{\alpha^{-2}}{(2\sum_iP_{i,N}^{-2})^{1/2}},
\]
which converges as $N\to\infty$ to the left side of \eqref{eq:outh-radial-limit}, by the $\ell^2$ convergence in \cref{oc-approximants}. Also $\cI_N(t)\to\cI_\alpha(s)\le B/2$, by \eqref{oc-information-formula}. Then there exists $N_1(\alpha,u)$ such that for $N\ge N_1(\alpha,u)$ we have $\eta_q\le\eta_{\mathrm{lik}}$, $\eta_q\le3\alpha^{-3/2}$, and $\cI_N(t)\le B$. Then \eqref{oc-lan} applies, and, since $\pi^{(N)}=\mu_q$, the triangle inequality gives
\begin{equation}\label{eq:outh-finite-comparison}
\Big|D^{(N)}(t)-\Big(2\Phi\big(\sqrt{\cI_N(t)}/2\big)-1\Big)\Big|\le C_{\mathrm{cp}}e^{-w}e^{2sN^{-1/3}}+C_B\big(3\alpha^{-3/2}+C_{\mathrm{re}}e^2we^{-2w}\big)
\end{equation}
for $N\ge N_1(\alpha,u)$.

\paragraph{Step 3: the limits $N\to\infty$ and $\alpha\to\infty$.}
Let $N\to\infty$ in \eqref{eq:outh-finite-comparison}, at fixed $\alpha$ and $u$. By \eqref{oc-critical-convergence} and \cref{oc-approximants}, $D^{(N)}(N^{2/3}s)\to F_{\mathscr S(\alpha^2)}(s)$, and $\cI_N(t)\to\cI_\alpha(s)$. We obtain, for all $\alpha\ge\alpha_0$ and $u\in K$, with $w=w^*_\alpha+u$,
\begin{equation}\label{eq:outh-limit-comparison}
\Big|F_{\mathscr S(\alpha^2)}\Big(\frac w{\alpha^2}\Big)-\Big(2\Phi\big(\sqrt{\cI_\alpha(w/\alpha^2)}/2\big)-1\Big)\Big|\le C_{\mathrm{cp}}e^{-w}+C_B\big(3\alpha^{-3/2}+C_{\mathrm{re}}e^2we^{-2w}\big).
\end{equation}
The right side tends to zero as $\alpha\to\infty$, uniformly in $u\in K$, because $w\ge w^*_\alpha+\min K\to\infty$. By \eqref{eq:outh-info-limit} and the uniform continuity of $I\mapsto2\Phi(\sqrt I/2)-1$ on $[0,B]$, we have $2\Phi(\sqrt{\cI_\alpha(w/\alpha^2)}/2)-1\to2\Phi(e^{-2u}/2)-1=\Psi(u)$ uniformly in $u\in K$. This proves \eqref{oc-full-alpha}.

\paragraph{Step 4: the parameter $S$.}
Let $\alpha_S=\varrho_{-S}^{1/2}$, so that $\mathscr S(\alpha_S^2)=-S$ and $F_{\mathscr S(\alpha_S^2)}=F_{-S}$. We have $\alpha_S^2/S^2=1+O(S^{-5/4})$ by \eqref{oc-root}. In particular, $\alpha_S\to\infty$. Using the definitions \eqref{eq:outh-center} and \eqref{eq:outh-scaled-center}, we have
\[
\alpha_S^2\Big(\tau^{\mathrm h}_S+\frac u{S^2}\Big)-w^*_{\alpha_S}-u
=\Big(\frac{\alpha_S^2}{S^2}-1\Big)\big(S^2\tau^{\mathrm h}_S+u\big)
-\frac14\log\frac{\alpha_S^3}{S^3}+\frac38\log\frac{\log\alpha_S^3}{\log S^3}.
\]
The first term is $O(S^{-5/4}\log S)$ uniformly in $u\in K$, since $S^2\tau^{\mathrm h}_S=O(\log S)$; the second is $O(S^{-5/4})$; and the third is $O(S^{-5/4}/\log S)$. We conclude that $\tau^{\mathrm h}_S+u/S^2=(w^*_{\alpha_S}+u+\eps_S(u))/\alpha_S^2$ with $\sup_{u\in K}|\eps_S(u)|\to0$. Let $K'=K+[-1,1]$. For $S$ large, $|\eps_S|\le1$, and
\begin{multline*}
\sup_{u\in K}\Big|F_{-S}\Big(\tau^{\mathrm h}_S+\frac u{S^2}\Big)-\Psi(u)\Big|\\
\le\sup_{u'\in K'}\Big|F_{\mathscr S(\alpha_S^2)}\Big(\frac{w^*_{\alpha_S}+u'}{\alpha_S^2}\Big)-\Psi(u')\Big|+\sup_{u\in K}\big|\Psi\big(u+\eps_S(u)\big)-\Psi(u)\big| .
\end{multline*}
The first term tends to zero by \eqref{oc-full-alpha} with $K'$ in place of $K$, and the second by the uniform continuity of $\Psi$ on $K'$. This proves \eqref{oc-full-S}.

Finally, we apply the deterministic version of \cref{hp-monotone-profile-transfer} along an arbitrary sequence $S_n\to\infty$, with $D_n=F_{-S_n}$, $b_n=\tau^{\mathrm h}_{S_n}$, $w_n=S_n^{-2}$, and $V=\Psi$. Its hypotheses hold: $F_{-S}$ is nonincreasing with $F_{-S}(\infty)=0$ by \eqref{oc-critical-convergence}, $\Psi$ has the required properties by \cref{cot-profile}, $b_n/w_n=S_n^2\tau^{\mathrm h}_{S_n}\to\infty$, and the pointwise convergence is \eqref{oc-full-S}. As $F_{-S}$ is continuous and strictly decreasing, we have $F_{-S}^{-1}(\eps)=\inf\{s\ge0:F_{-S}(s)\le\eps\}$. The second part of \cref{hp-monotone-profile-transfer} gives \eqref{oc-full-quantile}. The last claim follows from \eqref{oc-full-quantile} and $S^2\tau^{\mathrm h}_S/\log S\to3/4$.
\end{proof}

\chapter{The critical profile far below the critical temperature}\label{sec:outer-cold}

This section treats the limit $\sigma=S\to+\infty$ of the critical mixing profile, which is the second half of \cref{thm:intro-outer}. The main result is \cref{cot-transfer}. It states that for every realization of the reflected GOE Airy point process $(\chi_i)$, the limit of $N^{2/3}(2-\lambda_i)$, outside a null set, we have $F_S(\tau^{\mathrm c}_S+2u/\Delta_2)\to\cV(u)$ locally uniformly in $u$, where
\begin{equation}\label{eq:outc-center}
\tau^{\mathrm c}_S=\frac{\log\big((S-\Xi)\Delta_2\big)}{2\Delta_2},
\end{equation}
and that the inverse functions converge correspondingly.

We use the notation and the conditions \eqref{oc-count}--\eqref{oc-root} of \cref{sec:outh-inputs}, the finite approximations of \cref{oc-approximants}, and the critical theorem in the form \eqref{oc-critical-convergence}. The other inputs are the uniform version of the low-temperature profile theorem (\cref{ccf-cor:uniform-envelope}), the identity for the top fraction in \cref{sp-raw-gap-resolvent}, the properties of $\cV$ in \cref{cot-profile}, and \cref{hp-monotone-profile-transfer}.

The order of limits is the same as in \cref{sec:outer-hot}: first $N\to\infty$ at fixed $S$, then $S\to\infty$. If we set $\epsilon_N=SN^{-1/3}$ in case (4) of \cref{thm:intro-main}, then $N\epsilon_N^3=S^3$ stays bounded, and the profile parameter $m_N=\theta_NNa_2$ converges in distribution to the finite limit $(S-\Xi)\Delta_2/2$. The theorem behind case (4), on the other hand, requires $m_N\to\infty$. What makes the passage possible is that the low-temperature theorem holds uniformly over the vectors of scaled eigenvalue gaps that satisfy the scaled-gap bounds and the separation condition of \cref{def:coldm-admissible} with fixed constants, in the iterated sense $\lim_{L\to\infty}\limsup_{N\to\infty}\sup$ of \eqref{cot-uniform-input} below. This statement gives no bound at a fixed finite value of $m$ and fixed $N$, and none is needed.

\section{Finite approximations at a positive shift}\label{sec:outc-approx}

In the form \eqref{eq:model-raw} of the generator, the low-temperature theorems are stated in terms of the scaled eigenvalue gaps $a_i=(p_i-p_1)/2$ and the top fraction $\theta_N$ of \eqref{eq:model-cold-parameters}. We compute these quantities for the finite approximations of \cref{oc-approximants} with shift $\xi=\varrho_S$.

\begin{lemma}[Scaled eigenvalue gaps and top fraction of the approximations]\label{cot-deficit}
Assume \eqref{oc-count} and \eqref{oc-trace}. Fix $S\in\R$, write $Q_S=S-\Xi$, and let $p_{i,N}$, $N\ge N_0(\varrho_S)$, be the sequences of \cref{oc-approximants} with $\xi=\varrho_S$. Let
\[
a_{i,N}=\frac{p_{i,N}-p_{1,N}}2,\qquad
\theta_N=1-\frac1N\sum_{i=2}^N\frac1{2a_{i,N}},\qquad
m_N=\theta_NNa_{2,N} .
\]
\begin{enumerate}
\item The diffusion generated by $\Delta_{S_N}-\nabla_{S_N}(\sum_ia_{i,N}x_i^2)\cdot\nabla_{S_N}$ is the diffusion with half-precisions $p_{i,N}/2$ of \eqref{oc-critical-convergence}. Moreover, $0=a_{1,N}<a_{2,N}<\cdots<a_{N,N}$, $N^{2/3}a_{2,N}=\Delta_2/2$, $a_{3,N}/a_{2,N}=\Delta_3/\Delta_2$, and
\begin{equation}\label{eq:outc-gap-class}
\frac{c_\Delta}2\Big(\frac{i-1}N\Big)^{2/3}\le a_{i,N}\le\frac{5C_\Delta}2\Big(\frac{i-1}N\Big)^{2/3}\qquad(2\le i\le N),
\end{equation}
with $c_\Delta,C_\Delta$ as in \eqref{eq:outh-two-sided}, which do not depend on $S$.
\item As $N\to\infty$,
\begin{equation}\label{cot-deficit-limit}
N^{1/3}\theta_N\longrightarrow Q_S .
\end{equation}
\item If $Q_S>0$, then, as $N\to\infty$,
\[
m_N\longrightarrow\frac{Q_S\Delta_2}2,\qquad N\theta_N^3\longrightarrow Q_S^3,\qquad
\frac{\log(2m_N)}{4N^{2/3}a_{2,N}}\longrightarrow\tau^{\mathrm c}_S .
\]
\item As $S\to\infty$, we have $\varrho_S\to0$, and $0\le Q_S^{-1}-\varrho_S\le Q_S^{-3}\sum_{i\ge2}\Delta_i^{-2}$ whenever $Q_S>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\xi=\varrho_S$. For the first part, on $S_N$ we have $\sum_ip_{i,N}x_i^2/2=\sum_ia_{i,N}x_i^2+p_{1,N}N/2$, and the constant does not change the generator, by \eqref{eq:model-shift}. The remaining claims follow from the first two parts of \cref{oc-approximants}. Indeed, since the indices $2$ and $3$ are at most $n$, we have $N^{2/3}a_{2,N}=\Delta_2/2$ and $N^{2/3}a_{3,N}=\Delta_3/2$; and $\Delta_i/2\le N^{2/3}a_{i,N}\le5\Delta_i/2$ for all $2\le i\le N$, which gives \eqref{eq:outc-gap-class} by \eqref{eq:outh-two-sided}.

For the second part, let $P_{i,N}=N^{2/3}p_{i,N}$ and $B_{i,N}=P_{i,N}-\xi=2N^{2/3}a_{i,N}$. The trace condition $\sum_ip_{i,N}^{-1}=N$ reads $\sum_iP_{i,N}^{-1}=N^{1/3}$, and $P_{1,N}=\xi$. Hence
\[
N^{1/3}\theta_N=N^{1/3}-\sum_{i=2}^N\frac1{B_{i,N}}
=\frac1\xi-\sum_{i=2}^N\Big(\frac1{B_{i,N}}-\frac1{P_{i,N}}\Big)
=\frac1\xi-\sum_{i=2}^N\frac{\xi}{B_{i,N}(B_{i,N}+\xi)} .
\]
For each fixed $i\ge2$, we have $B_{i,N}=\Delta_i$ once $i\le n$. By the first part, $B_{i,N}\ge\Delta_i$, and the summands are bounded by $\xi\Delta_i^{-2}$, which is summable. By dominated convergence,
\[
N^{1/3}\theta_N\longrightarrow\frac1\xi-\sum_{i\ge2}\frac\xi{\Delta_i(\Delta_i+\xi)}=\mathscr S(\xi)-\Xi=S-\Xi,
\]
where we used \eqref{eq:outh-saddle} and $(\xi+\Delta_i)^{-1}-\Delta_i^{-1}=-\xi/(\Delta_i(\Delta_i+\xi))$.

The third part follows from $m_N=N^{1/3}\theta_N\cdot N^{2/3}a_{2,N}$, $N\theta_N^3=(N^{1/3}\theta_N)^3$, and
\[
\frac{\log(2m_N)}{4N^{2/3}a_{2,N}}=\frac{\log(2m_N)}{2\Delta_2}\longrightarrow\frac{\log(Q_S\Delta_2)}{2\Delta_2}=\tau^{\mathrm c}_S .
\]

For the fourth part, $\varrho_S\to0$ as $S\to\infty$ because $\mathscr S$ is a decreasing bijection of $(0,\infty)$ onto $\R$. The computation in the second part shows that $Q_S=\xi^{-1}-\sum_{i\ge2}\xi/(\Delta_i(\Delta_i+\xi))$. Multiplying by $\xi$, we obtain
\[
Q_S\,\xi=1-\xi^2\sum_{i\ge2}\frac1{\Delta_i(\Delta_i+\xi)} .
\]
The right side is at most one. If $Q_S>0$, this gives $\xi\le Q_S^{-1}$ and $0\le Q_S^{-1}-\xi=Q_S^{-1}\xi^2\sum_{i\ge2}(\Delta_i(\Delta_i+\xi))^{-1}\le Q_S^{-3}\sum_{i\ge2}\Delta_i^{-2}$.
\end{proof}

The fourth part shows that the smallest scaled precision $\varrho_S$ is close to $1/(S-\Xi)$ for large $S$. The second part shows that the top fraction of the approximations is of order $N^{-1/3}$, with $N^{1/3}\theta_N\to S-\Xi$; this agrees with the top fraction of the model in the critical window, by \cref{sp-raw-gap-resolvent}.

\section{The profile}\label{sec:outc-profile}

We use the low-temperature profile theorem in the following uniform form. Fix $0<c_*\le C_*$ and $\eps_*>0$, and let $\mathcal A_N=\mathcal A_N(c_*,C_*,\eps_*)$ be the set of vectors of \cref{def:coldm-admissible}, that is, of vectors satisfying \eqref{mc-eq:cp1}: the vectors $0=a_1<a_2\le\cdots\le a_N$ such that
\[
c_*\Big(\frac{i-1}N\Big)^{2/3}\le a_i\le C_*\Big(\frac{i-1}N\Big)^{2/3}\quad(2\le i\le N),\qquad\frac{a_3}{a_2}\ge1+\eps_* .
\]
For $a\in\mathcal A_N$, let $\theta(a)=1-N^{-1}\sum_{i\ge2}(2a_i)^{-1}$ and $m(a)=\theta(a)Na_2$. When $\theta(a)>0$, define
\[
t_a(u)=\frac{\log(2m(a))}{4a_2}+\frac u{a_2}\qquad(u\in\R),
\]
and let $D^a(t)$ be the total variation distance between $\nu_NP_t^a$ and the invariant law of $P^a_t$, where $P^a_t$ is generated by $\Delta_{S_N}-\nabla_{S_N}(\sum_ia_ix_i^2)\cdot\nabla_{S_N}$. For a nonempty compact interval $I\subset\R$ and $L$ large enough that $\log(2L)+4\min I>0$, so that all the times below are positive, let
\begin{equation}\label{cot-uniform-input}
E_I(L)=\limsup_{N\to\infty}\,\sup\Big\{\sup_{u\in I}\big|D^a\big(t_a(u)\big)-\cV(u)\big|:a\in\mathcal A_N,\ 0<\theta(a)\le\frac1L,\ m(a)\ge L\Big\},
\end{equation}
where the supremum over the empty set is zero. In the notation of \cref{ccf-cor:uniform-envelope}, $E_I(L)=\limsup_N\mathcal E_N(L)$, and \eqref{mc-eq:cp14} states that $E_I(L)\to0$ as $L\to\infty$. This is stronger than \cref{ccf-thm:full-profile} applied to a single sequence with $\theta\to0$ and $m\to\infty$: it bounds the distance, for all large $N$ and uniformly over $\mathcal A_N$, at every fixed large value of $m$.

\begin{theorem}[The critical profile far below the critical temperature]\label{cot-transfer}
Assume \eqref{oc-count}--\eqref{oc-root}; in particular, the following holds almost surely for the GOE Airy point process. For every compact $I\subset\R$,
\begin{equation}\label{cot-outer-equality}
\sup_{u\in I}\Big|F_S\Big(\tau^{\mathrm c}_S+\frac{2u}{\Delta_2}\Big)-\cV(u)\Big|\longrightarrow0\qquad(S\to\infty).
\end{equation}
For every compact $J\subset(0,1)$,
\begin{equation}\label{cot-quantile}
\sup_{\eps\in J}\Big|\frac{\Delta_2}2\big(F_S^{-1}(\eps)-\tau^{\mathrm c}_S\big)-\cV^{-1}(\eps)\Big|\longrightarrow0\qquad(S\to\infty).
\end{equation}
Moreover, $F_S^{-1}(\eps)/\log S\to1/(2\Delta_2)$ for every $\eps\in(0,1)$.
\end{theorem}

Here $S$ is large enough that $S>\Xi$ and that all the times in \eqref{cot-outer-equality} are positive. The center and the window depend on the realization through $\Xi$ and $\Delta_2$.

\begin{proof}
The assertions for empty $I$ or $J$ are immediate under the convention of \cref{sec:outer-hot}. For the profile assertion we may enlarge a nonempty compact $I$ to its compact interval hull, since a supremum over $I$ is no larger than the supremum over that hull. We therefore fix a nonempty compact interval $I$. For the quantile assertion we likewise enlarge a nonempty compact $J\subset(0,1)$ to its compact interval hull, which is still contained in $(0,1)$. By \cref{cot-deficit}, for every $S$ and every $N\ge N_0(\varrho_S)$, the sequence $(a_{i,N})_{i\le N}$ belongs to $\mathcal A_N(c_*,C_*,\eps_*)$ with
\[
c_*=\frac{c_\Delta}2,\qquad C_*=\frac{5C_\Delta}2,\qquad\eps_*=\frac{\Delta_3}{\Delta_2}-1>0 .
\]
These constants depend only on $(\Delta_i)$, and not on $S$; only the dimension $N_0(\varrho_S)$ from which the sequences are defined depends on $S$. Let $D^{(N)}$ be the distance for the corresponding diffusion, which is the same for the gaps $a_{i,N}$ and for the half-precisions $p_{i,N}/2$, by the first part of \cref{cot-deficit}. For $u\in\R$, let
\[
t_N(u)=\frac{\log(2m_N)}{4a_{2,N}}+\frac u{a_{2,N}}
\]
be the time $t_a(u)$ for $a=(a_{i,N})$.

\paragraph{Step 1: the bound at fixed $S$.}
Fix $L$ with $\log(2L)+4\min I>0$, and let $S$ be such that $Q_S=S-\Xi>0$, $Q_S\Delta_2/2>L$, and $\tau^{\mathrm c}_S+2\min I/\Delta_2>0$. The second and third parts of \cref{cot-deficit} give $N^{1/3}\theta_N\to Q_S>0$ and $m_N\to Q_S\Delta_2/2>L$. Then for all large $N$ we have $0<\theta_N\le1/L$ and $m_N\ge L$, so that $(a_{i,N})$ belongs to the set in \eqref{cot-uniform-input}. Therefore
\begin{equation}\label{cot-Nfirst-bound}
\limsup_{N\to\infty}\sup_{u\in I}\big|D^{(N)}\big(t_N(u)\big)-\cV(u)\big|\le E_I(L).
\end{equation}
We note that at fixed $S$ the parameter $m_N$ converges to a finite limit. For this reason \cref{ccf-thm:full-profile} itself does not apply, while the uniform bound \eqref{cot-uniform-input} does.

\paragraph{Step 2: identification of the left side.}
Using the first and third parts of \cref{cot-deficit}, we find
\[
\frac{t_N(u)}{N^{2/3}}=\frac{\log(2m_N)}{2\Delta_2}+\frac{2u}{\Delta_2}\longrightarrow\tau^{\mathrm c}_S+\frac{2u}{\Delta_2},
\]
uniformly in $u\in I$. The limits lie in the compact interval $[\tau^{\mathrm c}_S+2\min I/\Delta_2,\tau^{\mathrm c}_S+2\max I/\Delta_2]\subset(0,\infty)$, and for large $N$ all the times $t_N(u)/N^{2/3}$, $u\in I$, lie in a fixed compact subset $\mathcal K_S$ of $(0,\infty)$. By \cref{oc-approximants}, \eqref{oc-critical-convergence} holds with $F_R=F_S$, since $\xi=\varrho_S$. Thus
\begin{multline*}
\sup_{u\in I}\Big|D^{(N)}\big(t_N(u)\big)-F_S\Big(\tau^{\mathrm c}_S+\frac{2u}{\Delta_2}\Big)\Big|
\le\sup_{s\in\mathcal K_S}\big|D^{(N)}(N^{2/3}s)-F_S(s)\big|\\
+\sup_{u\in I}\Big|F_S\Big(\frac{t_N(u)}{N^{2/3}}\Big)-F_S\Big(\tau^{\mathrm c}_S+\frac{2u}{\Delta_2}\Big)\Big|,
\end{multline*}
and both terms tend to zero, the second by the uniform continuity of $F_S$ on $\mathcal K_S$. Combining this with \eqref{cot-Nfirst-bound}, we obtain
\[
\sup_{u\in I}\Big|F_S\Big(\tau^{\mathrm c}_S+\frac{2u}{\Delta_2}\Big)-\cV(u)\Big|\le E_I(L)
\]
for every $S$ satisfying the three conditions of Step 1.

\paragraph{Step 3: the limits $S\to\infty$ and $L\to\infty$.}
Since $Q_S\to\infty$ and $\tau^{\mathrm c}_S\to\infty$ as $S\to\infty$, the three conditions of Step 1 hold for all large $S$. By Step 2, the left side of \eqref{cot-outer-equality} has $\limsup_{S\to\infty}$ at most $E_I(L)$, for every $L$ with $\log(2L)+4\min I>0$. Letting $L\to\infty$ and using \eqref{mc-eq:cp14}, we obtain \eqref{cot-outer-equality}. Equivalently, after discarding finitely many dimensions at each fixed $S$, Steps 1 and 3 verify the hypotheses of the second statement \eqref{mc-eq:cp15} of \cref{ccf-cor:uniform-envelope} for the family $a^{(N,S)}=(a_{i,N})$, with $m_S=Q_S\Delta_2/2$, and Step 2 identifies its left side.

Finally, we apply the deterministic version of \cref{hp-monotone-profile-transfer} along an arbitrary sequence $S_n\to\infty$, with $D_n=F_{S_n}$, $b_n=\tau^{\mathrm c}_{S_n}$, $w_n=2/\Delta_2$, and $V=\cV$. Its hypotheses hold: $F_S$ is nonincreasing with $F_S(\infty)=0$ by \eqref{oc-critical-convergence}, $\cV$ has the required properties by \cref{cot-profile}, $b_n/w_n=\log(Q_{S_n}\Delta_2)/4\to\infty$, and the pointwise convergence is \eqref{cot-outer-equality}. As $F_S$ is continuous and strictly decreasing, we have $F_S^{-1}(\eps)=\inf\{s\ge0:F_S(s)\le\eps\}$, and the second part of \cref{hp-monotone-profile-transfer} gives \eqref{cot-quantile}. The last claim follows from \eqref{cot-quantile} and $\tau^{\mathrm c}_S/\log S\to1/(2\Delta_2)$, which holds because $Q_S/S\to1$.
\end{proof}

\backmatter
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}